\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Kurt Hensel}
\newcommand{\DestPrefix}{Hensel-1913-}
\newcommand{\PdfTitle}{Kurt Hensel, Zahlentheorie, 1913. Original text with an AI translation into English}
\newcommand{\PdfSubject}{An introduction to number theory built on the p-adic numbers, in German and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{de}
\newcommand{\OrigName}{German}
\newcommand{\OrigBabel}{ngerman}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}
\newcommand{\TocH}[5]{\par\addvspace{12pt}\needspace{4\baselineskip}{\centering\normalfont\small\color{Ink}\textls[80]{#2}\par}\nobreak\vskip 2pt\nobreak{\bfseries\TocLine{1.4em}{}{\Go{\Here-#1}{#3}}{\Go{\Here-p-#5}{#4}}}\nobreak\vskip 2pt\nobreak}
\newcommand{\TocE}[4]{\TocLine{4.2em}{\hskip1.4em\makebox[2.8em][l]{\Go{\Here-s-#1}{#2}}}{#3}{\Go{\Here-p-#4}{#4}}}
\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\MisP}{.30}\newcommand{\MisN}{.29}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{\MisP\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{\MisP\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{\MisN\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[\MisP\linewidth][l]{Print}\hspace{.01\linewidth}\makebox[\MisP\linewidth][l]{Read}\hfill\makebox[\MisN\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\WideNotes}{\renewcommand{\MisP}{.235}\renewcommand{\MisN}{.415}}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\newunicodechar{·}{\ensuremath{\cdot}}
\newunicodechar{±}{\ensuremath{\pm}}
\newunicodechar{–}{--}
\let\epsilon\varepsilon \let\kappa\varkappa \let\phi\varphi \let\rho\varrho
\newcommand{\Abbr}[2]{\ifnum\pdfstrcmp{\Here}{en}=0 #2\else #1\fi}
\newcommand{\so}[1]{\emph{#1}}
\newcommand{\Name}[1]{#1}
\newcommand{\Item}[1]{\ensuremath{\mathrm{#1}}}
\newcommand{\Iref}[1]{\ensuremath{\mathrm{#1}}}
\newcommand{\Eq}[1]{\ensuremath{\mathrm{#1}}}
\newcommand{\Tag}[1]{\tag*{\ensuremath{\mathrm{#1}}}}
\newcommand{\MarginTag}[2][]{\tag*{\ensuremath{\mathrm{#2}}}}
\newcommand{\Ord}[2]{#1#2}
\newcommand{\Ordsup}[2]{#1\textsuperscript{#2}}
\newcommand{\Seite}[2][S.]{\Go{\Here-p-#2}{\Abbr{#1}{p.}~#2}}
\newcommand{\aSeite}[1]{\Go{\Here-p-#1}{\Abbr{a.\,S.}{on p.}~#1}}
\newcommand{\aaO}{\Abbr{a.\,a.\,O.}{loc.\ cit.}}
\renewcommand{\dh}{\Abbr{d.\,h.}{i.e.}}
\newcommand{\ndV}{\Abbr{n.\,d.\,V.}{by hypothesis}}
\newcommand{\sg}{\Abbr{s.\,g.}{so-called}}
\newcommand{\ua}{\Abbr{u.\,a.}{among others}}
\newcommand{\wzbw}[1]{\Abbr{w.\,z.\,b.\,w}{which was to be proved}#1}
\newcommand{\zB}{\Abbr{z.\,B.}{e.g.}}
\newcommand{\ZB}{\Abbr{Z.\,B.}{For example}}
\newcommand{\zT}{\Abbr{z.\,T.}{in part}}
\newcommand{\dbrk}{\displaybreak[1]\\}
\DeclareMathOperator{\ilg}{\mathit{lg}}
\DeclareMathOperator{\Ind}{Ind.\,}
\DeclareMathOperator{\sgn}{sgn}
\providecommand{\lg}{}\renewcommand{\lg}{\operatorname{lg}}
\renewcommand{\mod}{\text{mod}}
\renewcommand{\bar}[2][]{\mkern1.5mu\overline{\mkern-1.5mu#2\mkern-1.5mu}\mkern1.5mu}
\newcommand{\ubar}[2][]{\mkern1.5mu\underline{\mkern-1.5mu#2\mkern-1.5mu}\mkern1.5mu}
\let\oldprod\prod \renewcommand{\prod}{\oldprod\limits}
\let\oldsum\sum \renewcommand{\sum}{\oldsum\limits}
\newcommand{\MathOrd}[1]{#1}
\newcommand{\efrac}[2]{\tfrac{#1}{#2}}
\newcommand{\frakc}{\mathfrak{c}}\newcommand{\frakf}{\mathfrak{f}}\newcommand{\frakx}{\mathfrak{x}}
\newcommand{\frakA}{\mathfrak{A}}\newcommand{\frakB}{\mathfrak{B}}\newcommand{\frakC}{\mathfrak{C}}\newcommand{\frakE}{\mathfrak{E}}\newcommand{\frakL}{\mathfrak{L}}\newcommand{\frakP}{\mathfrak{P}}
\newcommand{\Congr}[2]{\genfrac{\{}{\}}{0pt}{}{#1}{#2}}
\newlength{\TmpLen}\newlength{\ParIndent}
\newcommand{\Strut}[1][12pt]{\rule{0pt}{#1}}
\newcommand{\PadTxt}[3][c]{\settowidth{\TmpLen}{\text{#2}}\makebox[\TmpLen][#1]{#3}}
\newcommand{\PadTo}[3][c]{\settowidth{\TmpLen}{\ensuremath{#2}}\makebox[\TmpLen][#1]{\ensuremath{#3}}}
\newcommand{\Ditto}[1]{\PadTxt{#1}{,,}}
\newcommand{\ColHead}[1]{\multicolumn{1}{c}{\text{#1}\Strut}}
\newcommand{\ColHeadB}[1]{\multicolumn{1}{c|}{\text{#1}\Strut}}
\newcommand{\DotRow}[1]{\multispan{#1}{\dotfill}}
\newcommand{\Z}{\phantom{0}}
\newcommand{\SmDigit}[1]{\PadTo{0}{\scriptstyle #1}}
\newenvironment{Conditions}{\scriptstyle\fontsize{8.5}{10}\selectfont}{}
\newenvironment{MyEnvt}[2]{\begin{list}{}{\setlength{\leftmargin}{#2}\setlength{\itemindent}{1.35em}\setlength{\listparindent}{1.35em}\setlength{\parsep}{0pt}\setlength{\topsep}{5pt plus 3pt}}\item#1\ignorespaces}{\end{list}}
\newenvironment{Theorem}[1][]{\begin{MyEnvt}{#1}{\ParIndent}}{\end{MyEnvt}}
\newenvironment{Definition}[1][]{\begin{MyEnvt}{#1}{\ParIndent}}{\end{MyEnvt}}
\newenvironment{Examples}{\begin{MyEnvt}{}{0pt}}{\end{MyEnvt}}
\newenvironment{Enum}{\begin{list}{}{\setlength{\leftmargin}{2\ParIndent}\setlength{\itemindent}{-\ParIndent}\setlength{\labelsep}{\ParIndent}\setlength{\listparindent}{\ParIndent}\setlength{\parsep}{0pt}\setlength{\topsep}{5pt plus 3pt}\let\OldItem\Item\def\Item##1{\item[\OldItem{##1}]}}\ignorespaces}{\end{list}}
\newcommand{\Axiom}[2]{\par\addvspace{5pt}\Item{#1} \emph{#2}}
\newcommand{\Signature}[2]{\par\medskip\noindent#1\par\noindent\hspace*{\fill}#2\hspace*{1.5em}\par}
\newcommand{\TitleOfPrint}[7]{\par\vskip 22pt{\centering\color{Ink}{\LARGE #1\par}\vskip 14pt{\small #2\par}\vskip 4pt{\large #3\par}\vskip 3pt{\small #4\par}\vskip 16pt{\small #5\par #6\par #7\par}}\vskip 20pt}
\newcommand{\IxM}[2]{\par\noindent\hangindent=1.6em\hangafter=1 #1\enspace#2\par}
\newcommand{\IxS}[2]{\par\noindent\hangindent=3em\hangafter=1\hspace*{1.4em}#1\enspace#2\par}
\newcommand{\IxGap}{\par\vskip 6pt plus 2pt}
\newcommand{\ErrLine}[2]{\par\noindent\makebox[4.6em][l]{\Go{\Here-p-#1}{\Abbr{S.}{P.}~#1}}#2\par}
\newcommand{\PageLabel}[2][]{}

\UnitName{de}{1}{Vorrede}
\UnitName{de}{2}{Inhalt}
\UnitName{de}{3}{1.\ Kapitel}
\UnitName{de}{4}{2.\ Kapitel}
\UnitName{de}{5}{3.\ Kapitel}
\UnitName{de}{6}{4.\ Kapitel}
\UnitName{de}{7}{5.\ Kapitel}
\UnitName{de}{8}{6.\ Kapitel}
\UnitName{de}{9}{7.\ Kapitel}
\UnitName{de}{10}{8.\ Kapitel}
\UnitName{de}{11}{9.\ Kapitel}
\UnitName{de}{12}{10.\ Kapitel}
\UnitName{de}{13}{11.\ Kapitel}
\UnitName{de}{14}{12.\ Kapitel}
\UnitName{de}{15}{Register}
\UnitName{en}{1}{Preface}
\UnitName{en}{2}{Contents}
\UnitName{en}{3}{Chapter~1}
\UnitName{en}{4}{Chapter~2}
\UnitName{en}{5}{Chapter~3}
\UnitName{en}{6}{Chapter~4}
\UnitName{en}{7}{Chapter~5}
\UnitName{en}{8}{Chapter~6}
\UnitName{en}{9}{Chapter~7}
\UnitName{en}{10}{Chapter~8}
\UnitName{en}{11}{Chapter~9}
\UnitName{en}{12}{Chapter~10}
\UnitName{en}{13}{Chapter~11}
\UnitName{en}{14}{Chapter~12}
\UnitName{en}{15}{Index}

\begin{document}
\Drop{cover}{0}{Kurt Hensel}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1913}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Kurt Hensel}\par
\vskip 6mm
\noindent{\fontsize{29}{34}\selectfont\color{Ink}Zahlentheorie\par}
\vskip 5mm
\noindent{\Large\color{Ink}Number Theory}\par
\vskip 8mm\Rule\vskip 7mm
\noindent{\large An introduction to the theory of numbers built on the \(p\)-adic numbers, by the mathematician who introduced them: \(g\)-adic and \(p\)-adic numbers, convergence, exponential function and logarithm in the \(p\)-adic domain, congruences, the law of quadratic reciprocity, and binary and ternary quadratic forms.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{Original text}{German, Berlin and Leipzig 1913}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in German and English}\par\smallskip
\Go{en-2}{The author's table of contents}\par\smallskip
\Go{en-15}{The author's index}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same chapter in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in German and English}
\THead
\URow{1}{}{I--VIII}{Titel, Widmung, Vorrede}{Title, dedication, preface}
\URow{2}{}{IX--XII}{Inhaltsverzeichnis}{Table of contents}
\URow{3}{1}{1--16}{Die elementaren Rechenoperationen und die Zahlbereiche}{The elementary arithmetic operations and the number domains}
\SRow{1-1}{\S~1.}{Gegenstand der Arithmetik. Der Bereich der rationalen Zahlen. Die sieben Grundgesetze des Rechnens}{The subject of arithmetic. The domain of rational numbers. The seven fundamental laws of arithmetic}
\SRow{1-2}{\S~2.}{Die Körper}{Fields}
\SRow{1-3}{\S~3.}{Die Moduln}{Modules}
\SRow{1-4}{\S~4.}{Die Gruppen oder Strahlen}{Groups or rays}
\SRow{1-5}{\S~5.}{Die Ringe}{Rings}
\URow{4}{2}{17--35}{Der Körper der rationalen Zahlen. Die Primzahlen}{The field of rational numbers. Prime numbers}
\SRow{2-1}{\S~1.}{Die Teilbarkeit der Zahlen. Der größte gemeinsame Teiler}{Divisibility of numbers. The greatest common divisor}
\SRow{2-2}{\S~2.}{Bestimmung des größten gemeinsamen Teilers. Das kleinste gemeinsame Vielfache mehrerer Zahlen}{Determination of the greatest common divisor. The least common multiple of several numbers}
\SRow{2-3}{\S~3.}{Die Primzahlen. Die eindeutige Zerlegung der rationalen Zahlen in Primzahlen}{The prime numbers. The unique factorization of rational numbers into primes}
\URow{5}{3}{36--56}{Die Beziehungen aller rationalen Zahlen zu einer Grundzahl~$g$. Die $g$-adische Darstellung der rationalen Zahlen}{The relations of all rational numbers to a base number~$g$. The $g$-adic representation of rational numbers}
\SRow{3-1}{\S~1.}{Die modulo~$g$ ganzen und gebrochenen rationalen Zahlen}{Rational numbers integral and fractional modulo~$g$}
\SRow{3-2}{\S~2.}{Einteilung der modulo~$g$ ganzen Zahlen in Kongruenzklassen und das Rechnen mit diesen Klassen}{Division of the numbers integral modulo~$g$ into congruence classes, and arithmetic with these classes}
\SRow{3-3}{\S~3.}{Die $g$-adischen Entwicklungen der rationalen Zahlen. Ihre Näherungswerte}{The $g$-adic expansions of rational numbers. Their approximate values}
\URow{6}{4}{57--69}{Der Ring $R(g)$ der allgemeinen $g$-adischen Zahlen für eine beliebige Grundzahl~$g$}{The ring $R(g)$ of general $g$-adic numbers for an arbitrary base number~$g$}
\SRow{4-1}{\S~1.}{Definition der allgemeinen $g$-adischen Zahlen}{Definition of general $g$-adic numbers}
\SRow{4-2}{\S~2.}{Die Addition und Multiplikation im Bereich der $g$-adischen Zahlen}{Addition and multiplication in the domain of $g$-adic numbers}
\URow{7}{5}{70--106}{Die Zerlegung des Ringes aller $g$-adischen Zahlen in seine einfachsten Bestandteile}{The decomposition of the ring of all $g$-adic numbers into its simplest parts}
\SRow{5-1}{\S~1.}{Inhalt und Ziel der Untersuchung}{Subject and aim of the investigation}
\SRow{5-2}{\S~2.}{Die Beziehungen zwischen $g$-adischen Zahlen mit verschiedener Grundzahl}{The relations between $g$-adic numbers with different base numbers}
\SRow{5-3}{\S~3.}{Die Zerlegung des Ringes~$R(g)$ in die beiden Ringe $R(P)$ und $R(Q)$}{The decomposition of the ring~$R(g)$ into the two rings $R(P)$ and $R(Q)$}
\SRow{5-4}{\S~4.}{Die Zerlegung des Ringes $R(g)$ in die Ringe~$R(p)$, $R(q)$,~\dots, deren Grundzahlen Primzahlen sind. Die Darstellung der $g$-adischen Zahlen in der additiven und in der multiplikativen Normalform}{The decomposition of the ring $R(g)$ into the rings~$R(p)$, $R(q)$,~\dots, whose base numbers are primes. The representation of the $g$-adic numbers in additive and multiplicative normal form}
\SRow{5-5}{\S~5.}{Die Einteilung der ganzen $g$-adischen Zahlen in Zahlklassen modulo~$g$}{The classification of integral $g$-adic numbers into number classes modulo~$g$}
\SRow{5-6}{\S~6.}{Die Einheiten und die Einheitsklassen. Der Fermatsche Satz für endliche Gruppen}{Units and unit classes. Fermat's theorem for finite groups}
\URow{8}{6}{107--128}{Der Körper~$K(p)$ der $p$-adischen Zahlen, deren Grundzahl eine beliebige Primzahl~ist}{The field~$K(p)$ of $p$-adic numbers whose base number is an arbitrary prime}
\SRow{6-1}{\S~1.}{Die elementaren Rechenoperationen im Körper~$K(p)$ der $p$-adischen Zahlen}{The elementary arithmetic operations in the field~$K(p)$ of the $p$-adic numbers}
\SRow{6-2}{\S~2.}{Die Anordnung der $p$-adischen Zahlen nach ihrer Größe}{The ordering of the $p$-adic numbers by magnitude}
\SRow{6-3}{\S~3.}{Grenzwerte von Reihen $p$-adischer Zahlen}{Limits of sequences of $p$-adic numbers}
\SRow{6-4}{\S~4.}{Die unendlichen Reihen mit $p$-adischen Gliedern und das Kriterium für ihre Konvergenz}{Infinite series with $p$-adic terms and the criterion for their convergence}
\SRow{6-5}{\S~5.}{Die Potenzreihen im Bereich der $p$-adischen Zahlen}{Power series in the domain of the $p$-adic numbers}
\SRow{6-6}{\S~6.}{Der Körper der Potenzreihen mit endlichem Konvergenzbereiche}{The field of power series with a finite domain of convergence}
\SRow{6-7}{\S~7.}{Die unendlichen Produkte}{Infinite products}
\URow{9}{7}{129--152}{Die Elemente der Analysis und Algebra im Gebiete der $p$-adischen Zahlen}{The elements of analysis and algebra in the domain of the $p$-adic numbers}
\SRow{7-1}{\S~1.}{Die veränderlichen Größen. Die Funktionen, Stetigkeit und Differenzierbarkeit. Die $p$-adischen Potenzreihen sind in ihrem Konvergenzbereiche stetige und differenzierbare Funktionen ihres Argumentes}{Variable quantities. Functions, continuity, and differentiability. $p$-adic power series are continuous and differentiable functions of their argument in their domain of convergence}
\SRow{7-2}{\S~2.}{Die Exponentialfunktion im Bereiche der $p$-adischen Zahlen}{The exponential function in the domain of $p$-adic numbers}
\SRow{7-3}{\S~3.}{Der Logarithmus im Bereiche der $p$-adischen Zahlen}{The logarithm in the domain of $p$-adic numbers}
\SRow{7-4}{\S~4.}{Die algebraischen Gleichungen in einem Körper, speziell im Körper der $p$-adischen Zahlen}{Algebraic equations in a field, in particular in the field of $p$-adic numbers}
\URow{10}{8}{153--187}{Die Elemente der Zahlentheorie im Körper der $p$-adischen Zahlen}{The elements of number theory in the field of $p$-adic numbers}
\SRow{8-1}{\S~1.}{Die Einheitswurzeln im Körper der $p$-adischen Zahlen}{The roots of unity in the field of $p$-adic numbers}
\SRow{8-2}{\S~2.}{Die Einheitswurzeln sind die Invarianten der Kongruenzklassen modulo~$p$}{The roots of unity are the invariants of the congruence classes modulo~$p$}
\SRow{8-3}{\S~3.}{Die Logarithmen der $p$-adischen Zahlen}{The logarithms of $p$-adic numbers}
\SRow{8-4}{\S~4.}{Untersuchung der $p$-adischen Zahlen für eine Primzahlpotenz~$p^{k}$ als Modul}{Investigation of $p$-adic numbers with a prime power~$p^{k}$ as modulus}
\SRow{8-5}{\S~5.}{Die primitiven Wurzeln modulo~$p^{k}$. Die Theorie der Indices für eine Primzahlpotenz als Modul}{Primitive roots modulo~$p^{k}$. The theory of indices with a prime power as modulus}
\SRow{8-6}{\S~6.}{Anwendungen: Der Wilsonsche Satz für eine beliebige Primzahlpotenz. Lineare Kongruenzen im $p$-adischen Zahlkörper}{Applications: Wilson's theorem for an arbitrary prime power. Linear congruences in the $p$-adic number field}
\URow{11}{9}{188--227}{Die Elemente der Zahlentheorie im Ringe der $g$-adischen Zahlen}{The elements of number theory in the ring of $g$-adic numbers}
\SRow{9-1}{\S~1.}{Die elementaren Rechenoperationen im Ringe der $g$-adischen Zahlen}{The elementary arithmetic operations in the ring of $g$-adic numbers}
\SRow{9-2}{\S~2.}{Der absolute Betrag, die Einheitswurzel und die Haupteinheit einer $g$-adischen Zahl}{The absolute value, the root of unity, and the principal unit of a $g$-adic number}
\SRow{9-3}{\S~3.}{Die Ordnungszahlen der $g$-adischen Zahlen}{The order numbers of the $g$-adic numbers}
\SRow{9-4}{\S~4.}{Die Anordnung der $g$-adischen Zahlen nach ihrer Größe. Die unendlichen Reihen, speziell die Potenzreihen. Die Exponentialfunktion und der Logarithmus. Der Hauptlogarithmus der $g$-adischen Zahlen}{The ordering of the $g$-adic numbers by magnitude. Infinite series, especially power series. The exponential function and the logarithm. The principal logarithm of the $g$-adic numbers}
\SRow{9-5}{\S~5.}{Die Elemente der Algebra im Ringe der $g$-adischen Zahlen. Die $g$-adischen Einheitswurzeln}{The elements of algebra in the ring of $g$-adic numbers. The $g$-adic roots of unity}
\SRow{9-6}{\S~6.}{Die Logarithmen der $g$-adischen Zahlen}{The logarithms of the $g$-adic numbers}
\SRow{9-7}{\S~7.}{Untersuchung der Zahlen für einen beliebigen zusammengesetzten Modul~$g$}{Investigation of the numbers for an arbitrary composite modulus~$g$}
\SRow{9-8}{\S~8.}{Der Wilsonsche Satz für einen beliebigen Modul~$g$. --- Die Auflösung der allgemeinen linearen Kongruenz modulo~$g$}{Wilson's theorem for an arbitrary modulus~$g$. --- The solution of the general linear congruence modulo~$g$}
\URow{12}{10}{228--258}{Die Auflösung der reinen Gleichungen und der reinen Kongruenzen. Die quadratischen Gleichungen und Kongruenzen}{The solution of pure equations and pure congruences. Quadratic equations and congruences}
\SRow{10-1}{\S~1.}{Die Auflösung der reinen Gleichungen im Ringe der $g$-adischen Zahlen}{The solution of pure equations in the ring of $g$-adic numbers}
\SRow{10-2}{\S~2.}{Die Auflösung der reinen Gleichungen im Körper der $p$-adischen Zahlen}{The solution of pure equations in the field of $p$-adic numbers}
\SRow{10-3}{\S~3.}{Die reinen Kongruenzen für einen beliebigen Modul~$g$}{Pure congruences for an arbitrary modulus~$g$}
\SRow{10-4}{\S~4.}{Die Auflösung der reinen quadratischen Gleichungen}{Solving pure quadratic equations}
\SRow{10-5}{\S~5.}{Die Auflösung der reinen quadratischen Kongruenzen}{Solving pure quadratic congruences}
\URow{13}{11}{259--291}{Das Reziprozitätsgesetz für die quadratischen Reste}{The reciprocity law for quadratic residues}
\SRow{11-1}{\S~1.}{Die quadratischen Reste für einen Primzahlmodul. Das Eulersche Kriterium und das Gausssche Lemma}{Quadratic residues for a prime modulus. Euler's criterion and Gauss's lemma}
\SRow{11-2}{\S~2.}{Die beiden Ergänzungssätze und das quadratische Reziprozitätsgesetz}{The two supplementary theorems and the quadratic reciprocity law}
\SRow{11-3}{\S~3.}{Erster Beweis des quadratischen Reziprozitätsgesetzes}{First proof of the quadratic reciprocity law}
\SRow{11-4}{\S~4.}{Zweiter Beweis für das Reziprozitätsgesetz}{Second proof of the reciprocity law}
\SRow{11-5}{\S~5.}{Das Jacobi-Legendresche Symbol $\left(\dfrac{Q}{P}\right)$}{The Jacobi–Legendre symbol $\left(\dfrac{Q}{P}\right)$}
\SRow{11-6}{\S~6.}{Der Algorithmus zur Bestimmung von~$\sqrt{E}\ (p)$}{The algorithm for determining~$\sqrt{E}\ (p)$}
\URow{14}{12}{292--352}{Die quadratischen Formen}{Quadratic forms}
\SRow{12-1}{\S~1.}{Der Körper~$K(p_{\infty})$ aller reellen Zahlen}{The field~$K(p_{\infty})$ of all real numbers}
\SRow{12-2}{\S~2.}{Die quadratischen Formen und ihre Teiler}{Quadratic forms and their divisors}
\SRow{12-3}{\S~3.}{Die binären quadratischen Formen und ihre Teiler}{Binary quadratic forms and their divisors}
\SRow{12-4}{\S~4.}{Die ternären quadratischen Formen und ihre Teiler}{Ternary quadratic forms and their divisors}
\SRow{12-5}{\S~5.}{Die Darstellung der $p$-adischen Zahlen durch die binären Hauptformen. Das Hilbertsche Symbol. Der allgemeine Dekompositionssatz}{The representation of $p$-adic numbers by binary principal forms. The Hilbert symbol. The general decomposition theorem}
\SRow{12-6}{\S~6.}{Ein Fundamentalsatz für die Theorie der ternären quadratischen Formen}{A fundamental theorem for the theory of ternary quadratic forms}
\SRow{12-7}{\S~7.}{Über die Darstellung der rationalen Zahlen durch binäre Formen}{On the representation of rational numbers by binary forms}
\SRow{12-8}{\S~8.}{Einteilung der binären quadratischen Formen in Geschlechter}{Classification of binary quadratic forms into genera}
\SRow{12-9}{\S~9.}{Beispiele}{Examples}
\URow{15}{}{353--356}{Sachregister und Druckfehler}{Index and errata}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Titel, Widmung, Vorrede}
\Pg{I}\TitleOfPrint{Zahlentheorie}{Von}{Dr.\ Kurt Hensel}{o.\ ö.\ Professor der Mathematik an der Universität Marburg}{Berlin und Leipzig}{G.\ J.\ Göschen'sche Verlagshandlung G.\ m.\ b.\ H.}{1913}
\begin{center}\Pg{III}\large Meiner lieben Frau gewidmet\end{center}

\HEAD{\Pg{V}Vorrede.}
Als die Aufgabe der elementaren Zahlentheorie kann die Aufsuchung der Beziehungen bezeichnet werden, welche zwischen allen rationalen ganzen oder gebrochenen Zahlen~$m$ einerseits und einer beliebig angenommenen festen \Example{36}Grundzahl~$g$ andererseits bestehen. Man kann dieser Aufgabe in ihrem weitesten Umfange dadurch genügen, daß man alle diese Zahlen~$m$ in unendliche \Example{66}Reihen
\[
m = a_{0} + a_{1} g + a_{2} g^{2} + \dots
\]
entwickelt, welche nach ganzen Potenzen dieser Grundzahl fortschreiten. Nur durch die Betrachtung dieser vollständigen Reihen erhält man eine vollkommene Lösung unserer Aufgabe; beschränkt man sich dagegen auf gewisse \Example{4}Anfangsglieder derselben, wie dies gewöhnlich in der Zahlentheorie geschieht, so erhält man angenäherte Resultate, welche für bestimmte Zwecke natürlich von großem Werte sein werden. Niemals aber können durch solche Annäherungen die Beziehungen der zu untersuchenden Zahlen~$m$ zu der Grundzahl~$g$ vollständig und genau ergründet werden.

Aus diesem Grunde habe ich in dem vorliegenden Werke die Untersuchung der Zahlgrößen
\[
A = a_{0} + a_{1} g + a_{2} g^{2} + \dots,
\]
welche ich \so{$g$-\Example{29}adische Zahlen} nenne, mit Vorbedacht in den Vordergrund der Betrachtung gestellt. Für sie kann der Begriff der Gleichheit so definiert werden, daß jede rationale Zahl~$m$ einer einzigen $g$-adischen Zahl gleich ist, welche stets beliebig genau berechnet werden kann, \dh\ so weit, als es der Zweck der betreffenden Untersuchung erfordert. Ebenso läßt sich die Addition und die Multiplikation der $g$-adischen Zahlen so definieren, daß die Summe oder \Pg{VI} das Produkt beliebiger rationaler Zahlen der Summe oder dem Produkte der ihnen gleichen $g$-adischen Zahlen gleich wird.

Man erkennt dann leicht, daß diejenigen unter diesen $g$-adischen Zahlen, welche rationalen Zahlen gleich sind, nur einen Teilbereich von allen $g$-adischen Zahlen bilden. Und zwar steht das \Example{33}größere Reich aller $g$-adischen Zahlen zu demjenigen aller rationalen Zahlen in genau derselben Beziehung, wie bei der Untersuchung der reellen Zahlen nach ihrer Größe der \Example{10}Bereich aller rationalen und irrationalen Zahlen zu demjenigen der rationalen Zahlen. Auch hier können nämlich die allgemeinen $g$-adischen Zahlen als Größen definiert werden, welche zwar nicht selbst rationalen Zahlen gleich zu sein brauchen, welche aber mit jeder vorgegebenen Genauigkeit durch rationale Zahlen approximiert werden können. Und ebenso, wie die eingehende Untersuchung aller rationalen Zahlen nach ihrer Größe erst bei Hinzunahme der irrationalen Zahlen begrifflich und tatsächlich einfach wird, so ergibt die Betrachtung aller rationalen Zahlen in bezug auf eine Grundzahl~$g$ erst bei der Adjunktion aller $g$-adischen Zahlen einheitliche und allgemeine Resultate.

Die Durchführung dieser Untersuchung ergibt nun höchst einfach das interessante Resultat, daß alle $g$-adischen Zahlen einen sog.\ \so{Zahlenring} bilden, daß ihr Bereich nämlich so ausgedehnt und dabei so in sich abgeschlossen ist, daß in ihm die Operationen der Addition, Subtraktion und Multiplikation unbeschränkt und eindeutig in der Weise ausführbar sind, daß sie immer wieder zu $g$-adischen Zahlen führen. Dagegen ist die vierte elementare \Example{63}Rechenoperation, die Division, nur in dem einfachsten Falle ebenfalls immer eindeutig ausführbar, wenn die Grundzahl~$g$ eine \Example{60}Primzahl~$p$ ist; nur dann bilden also alle $p$-adischen Zahlen
\[
a_{0} + a_{1} p + a_{2} p^{2} + \dots
\]
zusammengenommen einen sog.\ \so{Zahlkörper}, in welchem alle vier elementaren Rechenoperationen stets ausgeführt werden können.

In jedem \Example{49}Körper sind nun die elementaren Rechengesetze genau ebenso anwendbar und richtig wie \zB\ in dem speziellen Körper aller rationalen Brüche oder in demjenigen aller reellen rationalen und irrationalen Zahlen. In einem \Example{71}Ringe dagegen gelten wichtige Sätze nicht, besonders der Satz, daß ein Produkt nur dann \Pg{VII} Null sein kann, wenn einer seiner Faktoren gleich Null ist. Es ist deshalb ein Resultat von fundamentaler Bedeutung für die hier auseinandergesetzte Zahlentheorie, daß sich jeder Ring von $g$-adischen Zahlen auf die einfachste Weise aus denjenigen Körpern der $p$-adischen, $q$-adischen,~\dots\ $r$-adischen Zahlen zusammensetzen läßt, deren Grundzahlen $p$,~$q$, \dots\ $r$ die sämtlichen Primteiler von~$g$ sind. Damit sind alle Fragen der Zahlenlehre, welche sich auf zusammengesetzte Grundzahlen beziehen, vollständig und wunderbar einfach auf dieselben Fragen für Primzahlen zurückgeführt, und die \Example{31}ganze Zahlentheorie reduziert sich jetzt auf die Untersuchung eines beliebigen Körpers von $p$-adischen Zahlen.

Es verdient hervorgehoben zu werden, daß die Untersuchung dieser Zahlringe und ihre Reduktion auf die zugehörigen Zahlkörper die einzige Aufgabe ist, welche die gesamte Zahlentheorie, sowohl die hier behandelte elementare, als auch die höhere Theorie der algebraischen Zahlen darbietet. In der Tat sind auch in dieser letzten Theorie nur genau so wie hier gebildete Ringe $g$-adischer Zahlen zu untersuchen, und die sonst einzuführende Theorie der idealen Primfaktoren wird hier ersetzt durch die Zerlegung eines solchen Ringes in die ihn zusammensetzenden Körper, eine Aufgabe, welche schon in diesem Buche vollständig gelöst wird. Bei dieser Auffassung treten also in der höheren Theorie der algebraischen Zahlen absolut keine neuen prinzipiellen Schwierigkeiten auf.

Die Untersuchung der Körper $p$-adischer Zahlen, auf die sich alles reduziert, wird nun dadurch prinzipiell besonders einfach, daß man alle $p$-adischen Zahlen genau ebenso wie die ihrer Größe nach untersuchten reellen Zahlen als Exponenten einer und derselben \Example{8}Basis darstellen kann. Hierdurch reduzieren sich alle Fragen der Multiplikation und Division, welche ja in der Zahlentheorie fast allein behandelt werden und behandelt werden können, auf Fragen der Addition und Subtraktion der zugehörigen \Example{51}Logarithmen, deren Lösung dann völlig selbstverständlich ist. Diese wesentliche Vereinfachung der Arithmetik beruht auf der Möglichkeit, die $p$-adischen Zahlen in bestimmter Weise ihrer "`Größe"' nach so anzuordnen, daß für sie die wesentlichsten \Example{35}Grundgesetze der Analysis in Geltung bleiben, und daß so die \Example{24}Exponentialfunktion und ihre Umkehrung, der Logarithmus, auch in die Arithmetik eingeführt werden können. \Pg{VIII}

Von den Fragen, welche nach der vollständigen Theorie der linearen Gleichungen und \Example{45}Kongruenzen mit diesen neuen Methoden behandelt werden, bezieht sich die erste auf die Auflösung der \Example{67}reinen Gleichungen und der reinen Kongruenzen im Ringe der $g$-adischen Zahlen; diese findet bei der speziellen Behandlung der quadratischen Gleichungen im \Example{70}Reziprozitätsgesetze ihren natürlichen Abschluß. Mit den hier gewonnenen Hilfsmitteln kann dann zweitens in kurzen Zügen eine Darstellung der wichtigsten in diesen Rahmen gehörigen Ergebnisse der Theorie der \Example{11}binären und ternären quadratischen Formen gegeben werden; hier ergeben sich zuletzt die Sätze über die Darstellung der rationalen Zahlen durch binäre Formen für den Bereich einer jeden Primzahl und die auf dieser Grundlage beruhende Einteilung dieser Formen in Geschlechter.

Die in diesem Buche gegebene Darstellung setzt keine Vorkenntnisse voraus und ist so ausführlich gehalten, daß Studierende der Mathematik dasselbe mit vollem Verständnis lesen können. Möchte es mir darüber hinaus gelungen sein, dem Leser auch etwas von der großen Freude an diesem reinsten und, ich möchte sagen, mathematischsten Gebiete der Mathematik zu geben, welche ich selbst bei der mehrjährigen Beschäftigung mit diesen Fragen empfunden habe.

Bei der Redaktion dieses Werkes hat mir Herr stud.\ phil.\ \Name{A.~Fraenkel} in unermüdlicher Arbeit sehr dankenswerte und wertvolle Unterstützung gegeben; bei der Herstellung des Sachregisters hat mir Herr stud.\ phil.\ \Name{Ostrowski} geholfen. Endlich gilt mein Dank den Leitern des G.~J. Göschen'schen Verlages, die mir meine Aufgabe durch verständnisvolles Eingehen auf meine Wünsche und durch ihre bekannte Sorgfalt im Druck und in der Ausstattung wesentlich erleichtert und verschönt haben.

\Signature{\so{Marburg}, den 7.~Juni 1913.}{K. Hensel.}

\setcounter{footnote}{0}\PaperStart{2}{Inhaltsverzeichnis}
\HEAD{\Pg{IX}Inhaltsverzeichnis.}
\TocLine{1.4em}{}{\textbf{\Go{\Here-1}{Vorrede}}}{V--VIII}
\TocH{3}{Erstes Kapitel}{Die elementaren Rechenoperationen und die Zahlbereiche}{1--16}{1}
\TocE{1-1}{\S~1.}{Gegenstand der Arithmetik. Der Bereich der rationalen Zahlen. Die sieben Grundgesetze des Rechnens}{1}
\TocE{1-2}{\S~2.}{Die Körper}{6}
\TocE{1-3}{\S~3.}{Die Moduln}{8}
\TocE{1-4}{\S~4.}{Die Gruppen oder Strahlen}{10}
\TocE{1-5}{\S~5.}{Die Ringe}{13}
\TocH{4}{Zweites Kapitel}{Der Körper der rationalen Zahlen. Die Primzahlen}{17--35}{17}
\TocE{2-1}{\S~1.}{Die Teilbarkeit der Zahlen. Der größte gemeinsame Teiler}{17}
\TocE{2-2}{\S~2.}{Bestimmung des größten gemeinsamen Teilers. Das kleinste gemeinsame Vielfache mehrerer Zahlen}{20}
\TocE{2-3}{\S~3.}{Die Primzahlen. Die eindeutige Zerlegung der rationalen Zahlen in Primzahlen}{28}
\TocH{5}{Drittes Kapitel}{Die Beziehungen aller rationalen Zahlen zu einer Grundzahl~$g$. Die $g$-adische Darstellung der rationalen Zahlen}{36--56}{36}
\TocE{3-1}{\S~1.}{Die modulo~$g$ ganzen und gebrochenen rationalen Zahlen}{36}
\TocE{3-2}{\S~2.}{Einteilung der modulo~$g$ ganzen Zahlen in Kongruenzklassen und das Rechnen mit diesen Klassen}{40}
\TocE{3-3}{\S~3.}{Die $g$-adischen Entwicklungen der rationalen Zahlen. Ihre Näherungswerte}{49}
\TocH{6}{Viertes Kapitel}{Der Ring $R(g)$ der allgemeinen $g$-adischen Zahlen für eine beliebige Grundzahl~$g$}{57--69}{57}
\TocE{4-1}{\S~1.}{Definition der allgemeinen $g$-adischen Zahlen}{57}
\Pg{X}\TocE{4-2}{\S~2.}{Die Addition und Multiplikation im Bereich der $g$-adischen Zahlen}{63}
\TocH{7}{Fünftes Kapitel}{Die Zerlegung des Ringes aller $g$-adischen Zahlen in seine einfachsten Bestandteile}{70--106}{70}
\TocE{5-1}{\S~1.}{Inhalt und Ziel der Untersuchung}{70}
\TocE{5-2}{\S~2.}{Die Beziehungen zwischen $g$-adischen Zahlen mit verschiedener Grundzahl}{72}
\TocE{5-3}{\S~3.}{Die Zerlegung des Ringes~$R(G)$ in die beiden Ringe $R(P)$ und $R(Q)$}{78}
\TocE{5-4}{\S~4.}{Die Zerlegung des Ringes $R(g)$ in die Ringe~$R(p)$, $R(q)$,~\dots, deren Grundzahlen Primzahlen sind. Die Darstellung der $g$-adischen Zahlen in der additiven und in der multiplikativen Normalform}{86}
\TocE{5-5}{\S~5.}{Die Einteilung der ganzen $g$-adischen Zahlen in Zahlklassen modulo~$g$}{92}
\TocE{5-6}{\S~6.}{Die Einheiten und die Einheitsklassen. Der Fermatsche Satz für endliche Gruppen}{99}
\TocH{8}{Sechstes Kapitel}{Der Körper~$K(p)$ der $p$-adischen Zahlen, deren Grundzahl eine beliebige Primzahl~ist}{107--128}{107}
\TocE{6-1}{\S~1.}{Die elementaren Rechenoperationen im Körper~$K(p)$ der $p$-adischen Zahlen}{107}
\TocE{6-2}{\S~2.}{Die Anordnung der $p$-adischen Zahlen nach ihrer Größe}{112}
\TocE{6-3}{\S~3.}{Grenzwerte von Reihen $p$-adischer Zahlen}{114}
\TocE{6-4}{\S~4.}{Die unendlichen Reihen mit $p$-adischen Gliedern und das Kriterium für ihre Konvergenz}{116}
\TocE{6-5}{\S~5.}{Die Potenzreihen im Bereich der $p$-adischen Zahlen}{118}
\TocE{6-6}{\S~6.}{Der Körper der Potenzreihen mit endlichem Konvergenzbereiche}{122}
\TocE{6-7}{\S~7.}{Die unendlichen Produkte}{127}
\TocH{9}{Siebentes Kapitel}{Die Elemente der Analysis und Algebra im Gebiete der $p$-adischen Zahlen}{129--152}{129}
\TocE{7-1}{\S~1.}{Die veränderlichen Größen. Die Funktionen, Stetigkeit und Differenzierbarkeit. Die $p$-adischen Potenzreihen sind in ihrem Konvergenzbereiche stetige und differenzierbare Funktionen ihres Argumentes}{129}
\TocE{7-2}{\S~2.}{Die Exponentialfunktion im Bereiche der $p$-adischen Zahlen}{131}
\Pg{XI}\TocE{7-3}{\S~3.}{Der Logarithmus im Bereiche der $p$-adischen Zahlen}{139}
\TocE{7-4}{\S~4.}{Die algebraischen Gleichungen in einem Körper, speziell im Körper der $p$-adischen Zahlen}{145}
\TocH{10}{Achtes Kapitel}{Die Elemente der Zahlentheorie im Körper der $p$-adischen Zahlen}{153--187}{153}
\TocE{8-1}{\S~1.}{Die Einheitswurzeln im Körper der $p$-adischen Zahlen}{153}
\TocE{8-2}{\S~2.}{Die Einheitswurzeln sind die Invarianten der Kongruenzklassen modulo~$p$}{159}
\TocE{8-3}{\S~3.}{Die Logarithmen der $p$-adischen Zahlen}{161}
\TocE{8-4}{\S~4.}{Untersuchung der $p$-adischen Zahlen für eine Primzahlpotenz~$p^{k}$ als Modul}{168}
\TocE{8-5}{\S~5.}{Die primitiven Wurzeln modulo~$p^{k}$. Die Theorie der Indizes für eine Primzahlpotenz als Modul}{173}
\TocE{8-6}{\S~6.}{Anwendungen: Der Wilsonsche Satz für eine beliebige Primzahlpotenz. Lineare Kongruenzen im $p$-adischen Zahlkörper}{181}
\TocH{11}{Neuntes Kapitel}{Die Elemente der Zahlentheorie im Ringe der $g$-adischen Zahlen}{188--227}{188}
\TocE{9-1}{\S~1.}{Die elementaren Rechenoperationen im Ringe der $g$-adischen Zahlen}{188}
\TocE{9-2}{\S~2.}{Der absolute Betrag, die Einheitswurzel und die Haupteinheit einer $g$-adischen Zahl}{196}
\TocE{9-3}{\S~3.}{Die Ordnungszahlen der $g$-adischen Zahlen}{199}
\TocE{9-4}{\S~4.}{Die Anordnung der $g$-adischen Zahlen nach ihrer Größe. Die unendlichen Reihen, speziell die Potenzreihen. Die Exponentialfunktion und der Logarithmus. Der Hauptlogarithmus der $g$-adischen Zahlen}{202}
\TocE{9-5}{\S~5.}{Die Elemente der Algebra im Ringe der $g$-adischen Zahlen. Die $g$-adischen Einheitswurzeln}{208}
\TocE{9-6}{\S~6.}{Die Logarithmen der $g$-adischen Zahlen}{215}
\TocE{9-7}{\S~7.}{Untersuchung der $g$-adischen Zahlen für einen beliebigen zusammengesetzten Modul}{217}
\TocE{9-8}{\S~8.}{Der Wilsonsche Satz für einen beliebigen Modul~$g$. --- Die Auflösung der allgemeinen linearen Kongruenz modulo~$g$}{223}
\TocH{12}{Zehntes Kapitel}{Die Auflösung der reinen Gleichungen und der reinen Kongruenzen. Die quadratischen Gleichungen und Kongruenzen}{228--258}{228}
\TocE{10-1}{\S~1.}{Die Auflösung der reinen Gleichungen im Ringe der $g$-adischen Zahlen}{228}
\Pg{XII}\TocE{10-2}{\S~2.}{Die Auflösung der reinen Gleichungen im Körper der $p$-adischen Zahlen}{234}
\TocE{10-3}{\S~3.}{Die reinen Kongruenzen für einen beliebigen Modul~$g$}{236}
\TocE{10-4}{\S~4.}{Die Auflösung der reinen quadratischen Gleichungen}{247}
\TocE{10-5}{\S~5.}{Die Auflösung der reinen quadratischen Kongruenzen}{253}
\TocH{13}{Elftes Kapitel}{Das Reziprozitätsgesetz für die quadratischen Reste}{259--291}{259}
\TocE{11-1}{\S~1.}{Die quadratischen Reste für einen Primzahlmodul. Das Eulersche Kriterium und das Gausssche Lemma}{259}
\TocE{11-2}{\S~2.}{Die beiden Ergänzungssätze und das quadratische Reziprozitätsgesetz}{269}
\TocE{11-3}{\S~3.}{Erster Beweis des quadratischen Reziprozitätsgesetzes}{273}
\TocE{11-4}{\S~4.}{Zweiter Beweis für das Reziprozitätsgesetz}{277}
\TocE{11-5}{\S~5.}{Das Jacobi-Legendresche Symbol $\left(\dfrac{Q}{P}\right)$}{281}
\TocE{11-6}{\S~6.}{Der Algorithmus zur Bestimmung von~$\sqrt{E}\ (p)$}{289}
\TocH{14}{Zwölftes Kapitel}{Die quadratischen Formen}{292--352}{292}
\TocE{12-1}{\S~1.}{Der Körper~$K(p_{\infty})$ aller reellen Zahlen}{292}
\TocE{12-2}{\S~2.}{Die quadratischen Formen und ihre Teiler}{294}
\TocE{12-3}{\S~3.}{Die binären quadratischen Formen und ihre Teiler}{300}
\TocE{12-4}{\S~4.}{Die ternären quadratischen Formen und ihre Teiler}{307}
\TocE{12-5}{\S~5.}{Die Darstellung der $p$-adischen Zahlen durch die binären Hauptformen. Das Hilbertsche Symbol. Der allgemeine Dekompositionssatz}{314}
\TocE{12-6}{\S~6.}{Ein Fundamentalsatz für die Theorie der ternären quadratischen Formen}{321}
\TocE{12-7}{\S~7.}{Über die Darstellung der rationalen Zahlen durch binäre Formen}{325}
\TocE{12-8}{\S~8.}{Einteilung der binären quadratischen Formen in Geschlechter}{339}
\TocE{12-9}{\S~9.}{Beispiele}{346}
\par\addvspace{10pt}\TocLine{1.4em}{}{\textbf{\Go{\Here-15}{Sachregister}}}{\Go{\Here-p-353}{353--356}}

\setcounter{footnote}{0}\PaperStart{3}{Erstes Kapitel. Die elementaren Rechenoperationen und die Zahlbereiche.}
\PartTitle{\Pg{1}Erstes Kapitel.}{Die elementaren Rechenoperationen und die Zahlbereiche.}
\Sect{1-1}{\S~1.}{Gegenstand der Arithmetik. Der Bereich der rationalen Zahlen. Die sieben Grundgesetze des Rechnens.}{§ 1. Gegenstand der Arithmetik. Der Bereich der rationalen Zahlen. Die sieben Grundgesetze des Rechnens.}

Die Arithmetik stellt sich die Aufgabe, die Eigenschaften der rationalen ganzen und gebrochenen Zahlen zu ergründen. Ich will diese Zahlen selbst sowie auch die vier elementaren Rechenoperationen der \so{Addition}, \so{Subtraktion}, \so{Multiplikation} und \so{Division}, durch die sie miteinander verknüpft werden, als bekannt voraussetzen.

Ich muß aber gleich hier die \so{sieben Grundgesetze} hervorheben, welche für die Addition und die Multiplikation und damit von selbst für die beiden inversen Operationen, die Subtraktion und die Division, gelten und aus denen alle übrigen die Addition und Multiplikation betreffenden Rechengesetze für die rationalen Zahlen als rein \emph{logische} Folgerungen hergeleitet werden können.

\Axiom{I)}{Das assoziative Gesetz der Addition:} Es gilt für jede Summe von beliebig vielen, \zB\ drei Summanden $a$,~$b$,~$c$:
\[
(a + b) + c = a + (b + c).
\]

Die Klammern können daher bei der Addition als bedeutungslos für das Ergebnis weggelassen werden; es ist $(a + b) + c = a + (b + c) = a + b + c$. \ZB~ist
\[
(3 + 4) + 5 = 3 + (4 + 5) = 3 + 4 + 5,
\]
\Pg{2} \dh\
\[
7 + 5 = 3 + 9.
\]

\Axiom{II)}{Das assoziative Gesetz der Multiplikation:} Es gilt für jedes Produkt von beliebig vielen, \zB\ drei Faktoren $a$,~$b$,~$c$:
\[
(ab)c = a(bc).
\]

Auch hier sind daher Klammern überflüssig; es ist $(ab)c = a(bc) = abc$. \ZB~ist
\[
(3·4)·5 = 3·(4·5) = 3·4·5,
\]
\dh\
\[
12·5 = 3·20.
\]

\Axiom{III)}{Das kommutative Gesetz der Addition:} Es gilt für beliebig viele Summanden:
\begin{gather*}
a + b = b + a, \\
a + b + c = c + b + a = \dots.
\end{gather*}

\Axiom{IV)}{Das kommutative Gesetz der Multiplikation:} Es gilt für beliebig viele Faktoren:
\begin{gather*}
ab = ba, \\
abc = cba = \dots.
\end{gather*}

Nach dem dritten und dem vierten Gesetz kann also in jeder Summe bzw.\ in jedem Produkt die Reihenfolge der Summanden bzw.\ Faktoren beliebig vertauscht werden. So ist \zB\
\begin{gather*}
3 + 4 + 5 = 5 + 4 + 3 = 3 + 5 + 4 = \dots = 12, \\
3·4·5 = 5·4·3 = 3·5·4 = \dots = 60.
\end{gather*}

\Axiom{V)}{Das distributive Gesetz der Addition und Multiplikation:}
\[
a(b + c) = ab + ac.
\]
\ZB~ist
\[
4(3 + 5) = 4·3 + 4·5, \quad\text{\dh}\quad 4·8 = 12 + 20.
\]

\Axiom{VI)}{Das Gesetz der unbeschränkten und eindeutigen Subtraktion:} Sind $a$~und~$b$ beliebige rationale Zahlen, so gibt es stets eine einzige rationale Zahl~$x$, für die
\[
a + x= b
\]
\Pg{3} ist. Diese Zahl~$x$ wird mit $b - a$ bezeichnet und die \so{Differenz} von $b$~und~$a$ genannt; $b$~heißt der \so{\Example{52}Minuendus}, $a$~der \so{Subtrahendus}. Nach dieser \Example{13}Definition ist also allgemein:
\[
a + (b - a) = b.
\]

\ZB~folgt aus
\begin{gather*}
5 + x = 8, \quad\text{bzw.}\quad 8 + y = 5 \\
x = 8 - 5 = 3, \quad\text{bzw.}\quad y = 5 - 8 = -3;
\end{gather*}
ebenso folgt aus
\[
\frac{3}{4} + z = \frac{1}{3},\quad
z = \frac{1}{3} - \frac{3}{4}  = -\frac{5}{12}.
\]

\Axiom{VII)}{Das Gesetz der unbeschränkten und eindeutigen Division:} Ist $a$ irgendeine von Null verschiedene, $b$~eine ganz beliebige rationale Zahl, so gibt es stets eine einzige rationale Zahl~$x$, für die
\[
ax = b
\]
wird. Diese Zahl~$x$ wird mit $\dfrac{b}{a}$ oder $b:a$ bezeichnet und der \so{Quotient} von $b$~und~$a$ genannt; $b$~heißt der \so{Zähler} oder \so{Dividendus}, $a$~der \so{Nenner} oder \so{Divisor}. Nach dieser Definition ist also allgemein, sobald $a$~von Null verschieden ist:
\[
a·\frac{b}{a} = b.
\]

\ZB\ folgt aus
\begin{gather*}
2x = 6, \quad\text{bzw.}\quad \frac{2}{3} y = \frac{7}{12} \\
x = \frac{6}{2} = 3, \quad\text{bzw.}\quad y = \frac{7}{12} : \frac{2}{3} = \frac{7}{8}.
\end{gather*}

Die Zahl Null, welche in dem siebenten Gesetz vorkommt, kann in eindeutiger Weise als diejenige rationale Zahl \Example{12}charakterisiert werden, für die bei \emph{jeder} rationalen Zahl~$a$
\[
\Tag{(1)}
a + 0 = a
\]
gilt, deren Addition zu einer beliebigen rationalen Zahl also diese ungeändert läßt. Man kann daher die Zahl Null als das \so{\Example{19}Einheitselement für die Addition} bezeichnen, wenn man allgemein für eine beliebige \Example{79}Verknüpfungsoperation eine Zahl des \Pg{4} Bereichs, deren Verknüpfung mit jeder beliebigen Zahl desselben diese ungeändert läßt, ein \so{Einheitselement} für die betreffende Operation nennt. Bei dieser Definition \emph{ergibt sich die Existenz der rationalen Zahl~$0$ folgendermaßen allein aus den Grundgesetzen} und zwar \emph{ohne Benutzung des siebenten}:

Zunächst gibt es wegen \Iref{VI)} eine einzige rationale Zahl~$0_{a}$, welche zu einer beliebigen, aber fest gegebenen rationalen Zahl~$a$ hinzugefügt diese ungeändert läßt, für welche also die Gleichung:
\[
\Tag{(1^{a})}
a + 0_{a} = a
\]
gilt, sodaß $0_{a} = a - a$ ist. Für eine andere rationale Zahl~$b$ folgt ebenso die Existenz einer einzigen rationalen Zahl~$0_{b}$, für welche
\[
\Tag{(2)}
b + 0_{b} = b,
\]
also $0_{b} = b - b$ ist. Nun muß stets $0_{a} = 0_{b}$ sein. Wird nämlich eine dritte Zahl~$c$ so gewählt, daß
\[
\Tag{(3)}
a + c = b
\]
ist, was wiederum wegen \Iref{VI)} stets und auf eine einzige Weise möglich ist, so folgt aus~\Eq{(1^{a})} durch Addition von~$c$ auf beiden Seiten und unter Verwendung von \Iref{I)}~und~\Iref{III)}:
\[
(a + c) + 0_{a} = a + c, \quad\text{\dh\ nach~\Eq{(3)}:}\quad b + 0_{a} = b,
\]
also wegen \Eq{(2)}~und~\Iref{VI)}:
\[
0_{a} = 0_{b},
\]
womit die Behauptung bewiesen ist. Man kann daher den gemeinsamen Wert $a - a = b - b = \dots = 0$ setzen.

Ersetzt man ferner in der unter dem fünften Grundgesetz stehenden Gleichung~$c$ durch~$0$, so folgt nach der Definition von~$0$:
\[
a(b + 0) = ab = a·b + a·0,
\]
\dh\ \emph{es muß für jede rationale Zahl~$a$ stets $a·0 = 0$ sein}. Aus diesem Grunde muß im siebenten Grundgesetz~$a$ als von Null verschieden vorausgesetzt werden, da für $a = 0$, wie auch $x$ gewählt werde, stets $0·x = x·0 = 0$ ist, also der in~\Iref{VII)} vorkommende Wert $b$ dann nicht beliebig angenommen werden darf. \Pg{5}

Ähnlich wie vorher die Null kann jetzt die Zahl~$1$ als diejenige eindeutig bestimmte rationale Zahl definiert werden, deren Multiplikation \emph{jede} rationale Zahl~$a$ ungeändert läßt, für die also stets
\[
a·1 = a
\]
ist. Hiernach kann~$1$ in dem oben angegebenen Sinn als \so{das Einheitselement für die Multiplikation} bezeichnet werden. Nach dieser Definition \emph{ergibt sich die Existenz von~$1$ direkt aus den Grundgesetzen (hier unter Benutzung des siebenten)} ganz entsprechend dem vorhin für die Existenz der Null geführten Beweise folgendermaßen: Sind $a$ und $b$ beide von $0$ verschieden, so folgt aus \Iref{VII)} die Existenz je einer eindeutig bestimmten rationalen Zahl $1_{a}$ und~$1_{b}$, für welche
\[
\Tag{(4)}
a·1_{a} = a, \quad
b·1_{b} = b
\]
wird. Ist wieder $c$ so gewählt, daß $ac = b$ ist, so folgt aus der ersten Gleichung~\Eq{(4)} nach Multiplikation beider Seiten mit~$c$ wegen \Iref{II)} und~\Iref{IV)}:
\[
(ac)·1_{a} = ac \quad\text{oder}\quad b·1_{a} = b;
\]
es muß also notwendig für beliebige von $0$ verschiedene rationale Zahlen $a$,~$b$,~\dots\ stets $1_{a} = 1_{b} = \dots = 1$ sein. Aber auch für $a = 0$ ist $0·1 = 0$ nach dem Ergebnis des letzten Absatzes; also ist in der Tat für jedes~$a$\; $a·1 = a$, \wzbw.

Es ist eine sehr reizvolle Aufgabe, die elementaren Rechengesetze direkt als Folgerungen aus den soeben aufgestellten sieben Grundgesetzen herzuleiten. Diese Aufgabe mag dem Leser überlassen bleiben. Es werde hier nur auf den folgenden Satz aufmerksam gemacht, welcher eine unmittelbare Folge jener Gesetze, insbesondere des siebenten, ist.

\begin{Theorem}[\itshape]
Ein Produkt ist dann und nur dann Null, wenn mindestens einer seiner Faktoren Null ist.
\end{Theorem}

Sind nämlich $a$ und $b$ zwei von Null verschiedene rationale Zahlen, so ist $ab$ von $a·0 = 0$ verschieden, weil nach \Iref{VII)} nur eine einzige Zahl~$x$ existiert, für welche $ax = 0$ ist. Daß für jedes rationale~$a$ stets $a·0 = 0·a = 0$ ist, wurde bereits bewiesen. \Pg{6}

Endlich soll hier noch die folgende wichtige Bemerkung angeschlossen werden: Für den Bereich der rationalen Zahlen sind die Addition und die Multiplikation die gewöhnlich so bezeichneten bekannten Operationen, und das Gleiche gilt von den inversen Operationen, der Subtraktion und der Division. Da sich aber alle Gesetze des elementaren Rechnens allein aus den sieben oben angegebenen Grundgesetzen als rein logische Folgerungen ergeben, so bleiben diese Rechengesetze unverändert bestehen, wenn man statt des Bereiches der rationalen Zahlen irgendeinen anderen Bereich betrachtet und Addition und Multiplikation irgendwie anders definiert, vorausgesetzt nur, daß auch für diese anders definierten Operationen jene sieben Grundgesetze gültig bleiben. Von dieser Tatsache wird im folgenden sehr häufig Gebrauch gemacht werden.

\Sect{1-2}{\S~2.}{Die Körper.}{§ 2. Die Körper.}

Der soeben betrachtete Bereich der rationalen Zahlen bietet das erste Beispiel für einen sog.\ \so{Körper}. Wir werden diesem Begriff in der Folge so häufig begegnen, daß es sich empfiehlt, gleich hier eine ganz allgemeine Definition desselben zu geben. Es sei uns ein Bereich
\[
K(a, b, c, \dots)
\]
von irgendwelchen Elementen gegeben (\zB~der vorher betrachtete Bereich aller rationalen Zahlen oder der Bereich aller reellen Zahlen); ferner seien für diese Elemente zwei Verknüpfungsoperationen definiert, die wie vorher Addition und Multiplikation genannt werden sollen und mittels derer aus je zwei beliebigen Elementen des Bereichs~$K$ stets eindeutig abermals ein Element \emph{desselben Bereiches~$K$} gewonnen wird. Gelten dann für diese beiden Operationen die sieben vorher angegebenen Grundgesetze, so soll der Bereich~$K$ ein Körper genannt werden. So bilden die rationalen Zahlen, wenn sie durch die gewöhnlichen elementaren Rechenoperationen, die \Example{81}vier Spezies, miteinander verknüpft werden, den sog.\ \so{Körper der rationalen Zahlen}, dessen Elemente sämtlich offenbar aus dem Einheitselement~$1$ durch sukzessive Anwendung dieser Rechenoperationen erhalten werden können. Aus diesem Grunde soll der Körper der rationalen \Pg{7} Zahlen auch kurz durch~$K(1)$ bezeichnet werden; die am Anfang angegebene Aufgabe der elementaren Arithmetik kann daher als die Untersuchung der Eigenschaften der Elemente von~$K(1)$ definiert werden. Es gibt aber außer~$K(1)$ noch unendlich viele andere Körper, und gerade die Erforschung der Eigenschaften verschiedener solcher Zahlkörper wird später eine unserer Hauptaufgaben bilden.

Der einfachste Körper ist derjenige, welcher aus dem einzigen Elemente Null bei Verwendung der gewöhnlichen Addition und Multiplikation besteht; denn man erkennt leicht, daß für diesen Bereich alle sieben Grundgesetze erfüllt sind, da $0 + 0 = 0$ und $0·0 = 0$ ist. Dieser Körper werde \so{Nullkörper} genannt und durch $K(0)$ bezeichnet. Andere bekannte Körper sind \zB\ der Körper aller reellen Zahlen oder der Körper aller reellen und komplexen Zahlen, beidemal bei Erklärung der Addition und der Multiplikation im gewöhnlichen Sinn. Es ist nicht nötig, daß ein Körper immer aus einer unendlichen Anzahl von Elementen besteht; später werden wir vielmehr auch Körper kennen lernen, welche nur eine endliche Anzahl von Elementen besitzen.

Jeder Körper enthält, wie im §~1 allgemein bewiesen wurde, ein Element Null und, falls er nicht der Nullkörper ist, auch ein von Null verschiedenes Element Eins, also je ein Einheitselement für die Addition und die Multiplikation; ferner gilt nach dem Beweise \aSeite{5} für jeden Körper der Satz, daß ein Produkt~$ab$ stets und nur dann Null ist, wenn mindestens einer der Faktoren Null ist. Beim Beweis dieses letzten Satzes wurde insbesondere von der Gültigkeit des siebenten Grundgesetzes Gebrauch gemacht.

Der hier definierte und an die Spitze der ganzen Betrachtung gestellte Begriff des Körpers ist nur einer von denjenigen allgemeinen Begriffen, deren Einführung in die Arithmetik so fruchtbar geworden ist; allerdings ist er für die Arithmetik wohl auch der wichtigste unter ihnen. Man kann als eine Eigentümlichkeit der Zahlenlehre das Bestreben bezeichnen, die einzelnen Zahlen als Elemente größerer Zahlbereiche zu betrachten, welche, wie die Körper, durch bestimmte Eigenschaften charakterisiert sind, und die Betrachtung der einzelnen Zahlen durch die genaue Ergründung der Eigenschaften jener Bereiche zu ersetzen. \Pg{8}

Bei dieser Auffassung kann jeder Zahlkörper als ein Bereich charakterisiert werden, in welchem alle vier elementaren Rechenoperationen, \dh\ die Addition, Subtraktion, Multiplikation und die Division, unbeschränkt und eindeutig ausführbar sind. Ihnen nahe stehen nun solche Bereiche, innerhalb deren nur gewisse von diesen vier Grundoperationen immer ausführbar sind, andere aber nicht. Ich will gleich hier diejenigen unter diesen Bereichen hervorheben, welche für die Arithmetik besonders wichtig geworden sind.

\Sect{1-3}{\S~3.}{Die Moduln.}{§ 3. Die Moduln.}

Es sei $M(a, b, c, \dots)$ wieder ein Bereich von Elementen, und es sei für sie nur eine einzige Verknüpfungsoperation definiert, welche \so{Addition} genannt werde und mittels derer aus je zwei Elementen $a$~und~$b$ von~$M$ wieder ein Element $c = a + b$ \emph{desselben Bereiches} $M$ hervorgeht. Für diese Addition mögen wieder die drei Grundgesetze gelten, welche für sie unter \Iref{I)},~\Iref{III)} und~\Iref{VI)} im §~1 aufgestellt waren, nämlich:

\Axiom{I')}{Das assoziative Gesetz der Addition:}
\[
(a + b) + c = a + (b + c).
\]

\Axiom{II')}{Das kommutative Gesetz der Addition:} $a + b = b + a$.

\Axiom{III')}{Das Gesetz der unbeschränkten und eindeutigen Subtraktion:} Sind $a$~und~$b$ beliebige Elemente aus~$M$, so gibt es stets in~$M$ ein einziges Element $x = b - a$, für das $a + x = b$ wird.

Jeder solche Zahlbereich~$M$ wird nach \Name{Dedekind} ein \so{\Example{53}\Example{55}Modul} genannt. Aus \Iref{III')} folgt, daß jeder Modul notwendig das Element $a - a = b - b = \dots = 0$ enthält. Jeder Körper ist natürlich ein Modul, aber nicht umgekehrt jeder Modul ein Körper.

Sind \zB\ $a$~und~$b$ zwei beliebige ganze Zahlen, so bilden alle diejenigen ganzen Zahlen einen Modul, welche aus $a$~und~$b$ durch beliebig oft angewandte Addition und Subtraktion entstehen, also die Zahlen $(0, ±a, ±2a, \dots, ±b, ±2b, \dots, ±a ± b, ±a ± 2b,~\dots)$, allgemein also alle Zahlen
\[
(ma + nb),
\]
\Pg{9} wo $m$~und~$n$ unabhängig voneinander alle positiven und negativen ganzzahligen Werte durchlaufen. Ist \zB\ $a = 6$, $b = 10$, so erkennt man leicht, daß in dem Modul $M = (6, 10) = (6m + 10n)$ alle und nur die durch $2$ \Example{76}teilbaren ganzen Zahlen, also alle geraden Zahlen enthalten sind. Ebenso enthält der Modul $(6l + 9m + 15n)$ alle und nur die durch $3$ teilbaren Zahlen, wie man sich leicht überzeugt.

Der einfachste Modul ist auch hier der sog.\ \Example{57}Nullmodul~$M(0)$, welcher aus dem einzigen Elemente~$0$ besteht, denn für ihn sind ja offenbar die Gesetze \Iref{I'},~\Iref{II'},~\Iref{III'} gültig. Jeder andere Modul $M(a, b, \dots)$ muß das Element~$0$ enthalten, da in ihm sicher die Größe $a - a = b - b = \dots = 0$ vorkommt.

Andere spezielle Moduln sind \zB\ der Bereich aller ganzen Zahlen $(0, ±1, ±2, \dots)$, der Bereich aller reellen sowie derjenige aller reellen und komplexen Zahlen, wobei jedesmal die Addition im gewöhnlichen Sinn verstanden wird.

Ist allgemein $M$ ein beliebiger Modul, welcher von dem nur das einzige Element Null enthaltenden \so{Nullmodul} verschieden ist, also außer $0$ noch ein anderes Element~$a$ enthält, so enthält er außer $a$ nach seiner Definition auch alle Elemente
\[
a + a,\quad
a + a + a,\ \dots,\quad
a + a + \dots + a,\ \dots
\]
welche abgekürzt durch die Symbole $2a$,~$3a$,~\dots, $ma$,~\dots\ bezeichnet werden mögen. Enthält $M$ auch die gewöhnlichen positiven Zahlen $1$,~$2$, $3$,~\dots, und darf man die Elemente von~$M$ speziell mit ihnen multiplizieren, so sind jene Summen direkt gleich den Produkten~$m·a$; anderenfalls sind die Symbole~$ma$ nur abgekürzte Bezeichnungen für die in~$M$ vorhandenen Summen $a + a$, $a + a + a$,~\dots\ mit zwei, drei,~\dots\ gleichen Summanden~$a$. Ferner werde das Nullelement, welches nach der soeben gemachten Bemerkung ebenfalls in $M$ vorkommt, durch $0·a$ bezeichnet. Ebenso enthält $M$ nach \Iref{III'} auch das zu $a$ \Example{42}komplementäre Element~$\bar{a}$, für das $a + \bar{a} = 0$ ist und welches wieder durch $-a$ bezeichnet werden möge. Endlich kommen in $M$ auch die aus $-a$ durch wiederholte Addition zu sich selbst erzeugten Elemente
\[
(-a) + (-a),\quad
(-a) + (-a) + (-a),\ \dots
\]
\Pg{10} vor, die kurz durch $-2a$,~$-3a$,~\dots\ bezeichnet werden sollen. Alle diese Elemente~$ma$, wo $m$~eine positive oder negative ganze Zahl oder~$0$ bedeutet, heißen die \so{ganzzahligen \Example{80}Vielfachen von}~$a$. Da ferner nach den soeben gegebenen Definitionen offenbar stets $ma + na = (m + n)a$ ist, so erkennt man auf diese Weise, daß nächst dem Nullmodul die einfachsten Moduln diejenigen~$M(a)$ sind, welche aus allen und nur den ganzzahligen Vielfachen eines einzigen Elementes bestehen, und daß ein Modul, der ein von Null verschiedenes Element~$a$ enthält, notwendig alle ganzzahligen Vielfachen desselben, \dh\ den ganzen Modul~$M(a)$ enthalten muß.

Kommt in $M$ außer allen Elementen~$ma$ noch ein anderes Element~$b$ vor, so enthält $M$ auch alle ganzzahligen Vielfachen~$nb$ von~$b$ und also auch alle Elemente $ma + nb$, welche aus jenen additiv zusammengesetzt werden können; alle diese Elemente $ma + nb$ bilden für sich einen Modul, welcher durch $M(a, b)$ bezeichnet werde. Die Elemente $a$~und~$b$ sollen eine \so{Basis} für diesen Modul $M(a, b)$ genannt werden. Ist $c$ ein weiteres, nicht unter den Elementen $ma + nb$ vorkommendes Element aus~$M$, so enthält $M$ auch alle Elemente $ma + nb + rc$, wo $m$,~$n$,~$r$ unabhängig voneinander alle ganzen Zahlen durchlaufen, \dh\ $M$ enthält den ganzen Modul $M(a, b, c)$, dessen Basis die drei Elemente $a$,~$b$,~$c$ sind. Allgemein bilden alle Elemente von~$M$
\[
e = ma + nb + rc + \dots + sd,
\]
in denen $m$,~$n$, $r$,~\dots~$s$ alle möglichen positiven oder negativen ganzen Zahlen bedeuten und für welche die Produkte $ma$,~\dots\ wie oben definiert sind, einen Modul $M(a, b, c, \dots d)$, und die Elemente $(a, b, \dots d)$ heißen eine Basis für denselben. Jedes Element~$e$ dieses Moduls wird eine \so{homogene lineare Funktion der Elemente} $a$,~$b$,~$c$,~\dots\ \so{mit ganzzahligen Koeffizienten} genannt; also ist \zB\ $4a - 3b - c + 9d$ eine homogene lineare Funktion der Elemente $a$,~$b$,~$c$,~$d$ mit ganzzahligen Koeffizienten.

\Sect{1-4}{\S~4.}{Die Gruppen oder Strahlen.}{§ 4. Die Gruppen oder Strahlen.}

Es sei $G(a, b, c, \dots)$ ein System von Elementen, für die wiederum nur eine einzige Verknüpfunsgoperation\Sic{1} definiert ist, welche aber diesmal \Pg{11} \so{Multiplikation} genannt werden soll, und vermittelst derer aus je zwei Elementen $a$~und~$b$ von~$G$ stets wieder ein eindeutig bestimmtes Element $c = ab$ \emph{desselben Bereiches}~$G$ hervorgehen möge. Für diese Multiplikation sollen wieder die drei Grundgesetze gelten, welche für sie unter \Iref{II)},~\Iref{IV)} und~\Iref{VII)} im §~1 aufgestellt waren (doch soll letzteres Gesetz hier \emph{ausnahmslos} \dh\ für jeden Divisor gelten), nämlich:

\Axiom{I'')}{Das assoziative Gesetz der Multiplikation:} $(ab)c = a(bc)$.

\Axiom{II'')}{Das kommutative Gesetz der Multiplikation:} $ab = ba$.

\Axiom{III'')}{Das Gesetz der unbeschränkten und eindeutigen Division:} Sind $a$~und~$b$ beliebige Elemente aus~$G$, so gibt es in~$G$ stets ein einziges Element $x = \dfrac{b}{a}$, für das $ax = b$ ist.

Jedes solche System~$G$ wird nach \Name{Weber} eine \so{\Example{37}Gruppe}, nach \Name{Fueter} ein \so{\Example{72}Strahl} genannt. Da die hier gemachten Voraussetzungen, abgesehen von der Bezeichnung der Operation (Multiplikation statt Addition), Wort für Wort mit den für den Modul gemachten übereinstimmen, so folgt sofort, daß für die Gruppen genau die nämlichen Sätze gelten müssen wie für die Moduln. Wir würden daher keine Veranlassung haben, jene Sätze getrennt aufzuführen, wenn wir sie nicht auch auf die Untersuchung der rationalen Zahlen anwenden und hierbei von diesen beiden Operationen die eine mit der gewöhnlichen Addition, die andere mit der gewöhnlichen Multiplikation identifizieren wollten. Zunächst sollen daher die für die Moduln schon gefundenen Sätze jetzt für die Gruppen oder Strahlen noch einmal ausgesprochen werden. Bemerkt sei vorher noch, daß jeder Körper bei Ausscheidung seines Nullelements eine Gruppe darstellt, daß aber keineswegs die Umkehrung gilt.

Auch hier würde das einzige Element~$0$ für sich eine Gruppe bilden, da für dieses offenbar die drei Gesetze \Iref{I''},~\Iref{II''},~\Iref{III''} erfüllt sind. Enthält aber eine Gruppe~$G$ auch nur ein von Null verschiedenes Element~$a$, so kann sie niemals die Null enthalten, da ja anderenfalls keine Größe $x$ in~$G$ vorkommen kann, für welche $0·x = a$ ist; das Grundgesetz~\Iref{III''} wäre somit nicht ausnahmslos erfüllt. Aus diesem Grunde wollen wir im folgenden die uneigentliche "`Nullgruppe"' \Pg{12} von der Betrachtung ausschließen. Dann enthält also jede eigentliche Gruppe nur von Null verschiedene Elemente.

Jede Gruppe~$G$ enthält notwendig das Element~$1$, da die Gleichung $ax = a$ eine Lösung $x = \dfrac{a}{a}$ in~$G$ besitzen muß. Das Element~$1$ bildet für sich eine und zwar die einfachste Gruppe. Enthält $G$ außer $1$ noch wenigstens ein anderes Element~$a$, so enthält $G$ auch alle Elemente $aa$,~$aaa$,~\dots, welche hier kürzer durch die Symbole $a^{2}$,~$a^{3}$,~\dots\ bezeichnet werden mögen; ebenso enthält $G$ auch das zu $a$ komplementäre Element~$\bar{a}$, welches durch die Gleichung $a\bar{a} = 1$ eindeutig bestimmt ist und welches einfacher durch $a^{-1}$ oder~$\dfrac{1}{a}$ bezeichnet werde. Außerdem kommen in~$G$ die Produkte $(a^{-1})(a^{-1})$, $(a^{-1})(a^{-1})(a^{-1})$,~\dots\ vor, welche durch $a^{-2}$,~$a^{-3}$,~\dots\ bezeichnet werden sollen. Enthält also $G$ ein von $1$ verschiedenes Element~$a$, so enthält $G$ alle in der Reihe~$(a^{m})$ vorkommenden Elemente, wobei $m$~alle positiven und negativen ganzzahligen Werte einschließlich~$0$ durchläuft und speziell $a^{0} = 1$ angenommen wird. Da bei dieser Definition wiederum offenbar $a^{m}·a^{n} = a^{m+n}$ ist, so bilden diese Elemente auch schon für sich eine Gruppe, welche die \so{zu} $a$ \so{gehörige Untergruppe} $G(a) = (\dots a^{m} \dots)$ heißen soll.

Kommt in $G$ außer den Elementen der Untergruppe~$G(a)$ noch ein anderes Element~$b$ vor, so enthält $G$ auch sämtliche Elemente der ganzen Untergruppe $G(b) = (\dots b^{m} \dots)$ und auch das aus $G(a)$ und~$G(b)$ zusammengesetzte System
\[
G(a, b) =(\dots a^{m}b^{n} \dots),
\]
welches ebenfalls eine Gruppe bildet, da $(a^{m} b^{n}) (a^{m'} b^{n'}) = a^{m+m'} b^{n+n'}$ ist. Hat $G$ allgemeiner die Elemente $a$,~$b$,~\dots~$c$, so enthält $G$ auch die zu diesen Elementen gehörige Untergruppe
\[
G(a, b, \dots c)=(\dots, a^{m}b^{n} \dots c^{r}, \dots),
\]
welche aus allen Potenzprodukten $a^{m}b^{n}\dots c^{r}$ mit positiven oder negativen ganzzahligen oder auch verschwindenden Exponenten besteht.

Beispiele spezieller Gruppen sind das System~$(1, -1)$, ferner das System aller positiven rationalen Zahlen, endlich das System aller \Pg{13} positiven reellen Zahlen, wenn jedesmal die Multiplikation im gewöhnlichen Sinn verstanden wird.

\Sect{1-5}{\S~5.}{Die Ringe.}{§ 5. Die Ringe.}

Es sei $R(a, b, c, \dots)$ ein Bereich von Elementen, für die zwei Verknüpfungsoperationen definiert sind, welche Addition und Multiplikation heißen mögen und vermittelst derer wieder aus irgendwelchen zwei Elementen von $R$ je ein eindeutig bestimmtes Element \emph{desselben Bereiches}~$R$ hervorgeht. Für diese Operationen sollen \emph{alle im §~1 angegebenen Grundgesetze mit Ausnahme des siebenten} gelten, \dh\ die Elemente mögen sich durch die Operationen der Addition, der Subtraktion und der Multiplikation, nicht aber notwendig durch die Division reproduzieren. Jedes solche System wird nach \Name{Hilbert} ein \so{Ring} genannt. Ein Ring enthält notwendig das Element Null, braucht aber nicht das Element Eins zu enthalten, da das siebente Grundgesetz nicht gelten muß. Jeder Körper ist zugleich ein Ring, jeder Ring auch ein Modul, da in ihm ja die Addition und Subtraktion unbeschränkt und eindeutig ausführbar sind; die Umkehrungen gelten aber natürlich nicht.

\ZB~bildet das System aller ganzen Zahlen offenbar einen Ring, weil die Summe, die Differenz und das Produkt von ganzen Zahlen wieder eine ganze Zahl ist. Aber auch das System aller geraden Zahlen oder überhaupt jedes System $(\dots ma \dots)$ aller ganzzahligen Vielfachen einer \emph{ganzen} Zahl~$a$ bildet einen Zahlring; dies ist aber nicht mehr der Fall, wenn $a$~eine gebrochene Zahl darstellt. \ZB\ kommt das Element $\frac{1}{3}·\frac{1}{3} = \frac{1}{9}$ nicht in dem Bereich $(\dots m\frac{1}{3} \dots)$ vor, der daher nur einen Modul bildet.

Auf die folgende Art kann man aus zwei beliebig gegebenen Körpern einen Ring bilden: Es seien
\[
K(a, b, c, \dots) \quad\text{und}\quad K'(a', b', c', \dots)
\]
zwei beliebige Körper; $0$~und~$1$ bzw.\ $0'$~und~$1'$ mögen für sie das Null- und das Einselement bezeichnen. Sind dann $a$,~$b$ bzw.\ $a'$,~$b'$ je zwei beliebige Elemente von $K$~und~$K'$, so sind
\[
a + b,\quad a - b,\quad ab,\quad \frac{a}{b} \quad\text{bzw.}\quad
a\Sic{2} + b',\quad a' - b',\quad a'b',\quad \frac{a'}{b'},
\]
\Pg{14} eindeutig bestimmte Elemente innerhalb $K$ bzw.\ $K'$, mit der Maßgabe, daß bei der Division der Nenner $b$ bzw.\ $b'$ nicht Null sein darf.

Ich bilde nun einen neuen Bereich:
\[
R(A, B, C, \dots) = R(K, K'),
\]
dessen Elemente
\[
A = (a, a'),\quad
B = (b, b'),\ \dots\quad
D = (d, d')
\]
aus allen und nur den Systemen $(d, d')$ bestehen sollen, deren erster und zweiter Bestandteil $d$,~$d'$ je ein beliebiges Element von $K$ bzw.\ $K'$ ist. Zwei Elemente $A = (a, a')$ und $B = (b, b')$ sollen dann und nur dann gleich heißen, wenn sie identisch sind, wenn also
\[
a = b, \quad a' = b'
\]
ist.

Für diesen Bereich definiere ich nun zwei Verknüpfungsoperationen, die Addition und die Multiplikation, durch die beiden folgenden Gleichungen:
\begin{gather*}
A + B = (a + b, a' + b'), \\
AB = (ab, a'b').
\end{gather*}
Dann erkennt man ohne weiteres, daß für diesen Bereich und die so definierten Verknüpfungsoperationen die fünf ersten im §~1 aufgestellten Grundgesetze bestehen, weil sie \ndV~für die Körper $K$~und~$K'$ erfüllt sind. So ist \zB\
\begin{align*}
&A + B = (a + b, a' + b') = (b + a, b' + a') = B + A, \\
&(AB)C = ((ab)c, (a'b')c') = (a(bc), a'(b'c')) = A(BC), \\
&A(B + C) = (a(b + c), a'(b' + c')) = (ab + ac, a'b' + a'c') = AB + AC
\end{align*}
usw. Aber auch das sechste Gesetz ist für $R$ erfüllt. Sind nämlich $A$~und~$B$ beliebige Elemente von~$R$, so gibt es ein einziges Element $X = (x, x')$, für welches:
\[
A + X = B
\]
ist, welches also mit $B - A$ bezeichnet werden kann, nämlich das Element
\[
X = (b - a, b' - a').
\]
Endlich besitzt $R$ je ein Element Null und Eins, nämlich die Systeme \Pg{15}
\[
O = (0,0') \quad\text{und}\quad I = (1,1'),
\]
denn allein für sie ist ja bzw.:
\[
A + O = A \quad\text{und}\quad AI = A.
\]
Hieraus folgt also, daß der Bereich $R(K, K')$ wirklich ein Ring ist, da für ihn die sechs ersten Grundgesetze bestehen. Wir wollen ihn \so{den aus den Körpern $K$~und~$K'$ \Example{44}komponierten Ring} nennen.

Man erkennt aber sofort, daß $R$ sicher kein Körper ist, daß also für seine Elemente nicht auch das siebente Grundgesetz, das der unbeschränkten und eindeutigen Division, besteht. Sind nämlich
\[
A = (a, a'), \quad B = (b, b')
\]
zwei beliebige Elemente von~$R$, so besitzt die Gleichung
\[
\Tag{(1)}
AX = B
\]
dann und nur dann eine Lösung $X = (x, x')$, wenn man zwei Elemente $x$ und $x'$ von $K$ und $K'$ so bestimmen kann, daß:
\[
\Tag{(2)}
(ax, a'x') = (b, b')
\]
ist, daß also die beiden Gleichungen:
\[
\Tag{(2^{a})}
ax = b, \quad a'x' = b'
\]
in $K$ und $K'$ eine Lösung besitzen. Dies ist stets und zwar nur auf eine Weise möglich, wenn weder $a = 0$, noch auch $a' = 0'$ ist; denn dann sind, wie auch $b$ und $b'$ gewählt seien, $x = \dfrac{b}{a}$, $x' = \dfrac{b'}{a'}$ die eindeutig bestimmten Lösungen der beiden Gleichungen~\Eq{(2^{a})}. Die Gleichung~\Eq{(2)} besitzt dann also stets die eindeutig bestimmte Lösung:
\[
\Tag{(2^{b})}
X = \left(\frac{b}{a}, \frac{b'}{a'}\right),
\]
welche wir durch $\dfrac{B}{A}$ bezeichnen, und den \so{Quotienten von $B$~und~$A$} nennen können.

Ist dagegen nur einer der Bestandteile von~$A$, etwa der erste, \Pg{16} gleich Null, der andere $a'$ aber von Null verschieden, so ist $A = (0, a')$ nicht gleich Null, aber trotzdem hat die Gleichung:
\[
AX = B, \quad\text{\dh}\quad (0x, a'x') = (0, a'x') = (b, b')
\]
nur dann eine Lösung, wenn auch in $B = (0, b')$ der erste Bestandteil gleich Null ist, und in diesem Falle hat jene Gleichung nicht eine, sondern unendlich viele Lösungen, da die beiden Gleichungen:
\[
0·x = 0,\quad a'x' = b'
\]
offenbar durch jedes Wertsystem $X = \left(x, \dfrac{b'}{a'}\right)$ befriedigt wird, dessen\Sic{3} erster Bestandteil~$x$ innerhalb $K$ ganz beliebig angenommen werden kann.

\begin{Theorem}
Der Bereich $R(K, K')$ stellt also in der Tat stets einen Ring dar, da in ihm dann und nur dann die Division einer Zahl~$B$ durch eine andere $A$ unbeschränkt und eindeutig ausführbar ist, wenn in dem Divisor $A = (a, a')$ keiner der beiden Bestandteile $a$~und~$a'$ gleich Null ist.
\end{Theorem}

Ich bin absichtlich schon an dieser Stelle etwas ausführlicher auf diese Art der Ringbildung aus zwei beliebigen Zahlkörpern $K$~und~$K'$ eingegangen, weil sich zeigen wird, daß alle in der Zahlentheorie zu betrachtenden Zahlenringe sich im wesentlichen in dieser Weise aus zwei oder mehr Zahlkörpern zusammensetzen lassen, so daß sich die kompliziertere Untersuchung dieser Ringe vollständig und höchst einfach auf die Betrachtung der sie zusammensetzenden Zahlkörper zurückführen lassen wird.

\setcounter{footnote}{0}\PaperStart{4}{Zweites Kapitel. Der Körper der rationalen Zahlen. Die Primzahlen.}
\PartTitle{\Pg{17}Zweites Kapitel.}{Der Körper der rationalen Zahlen. Die Primzahlen.}
\Sect{2-1}{\S~1.}{Die Teilbarkeit der Zahlen. Der größte gemeinsame Teiler.}{§ 1. Die Teilbarkeit der Zahlen. Der größte gemeinsame Teiler.}

Ich wende mich nun zuerst der Untersuchung der rationalen Zahlen oder der Zahlen des Körpers~$K(1)$ zu und betrachte hier besonders ihre Eigenschaften in bezug auf ihre \emph{multiplikative} Zusammensetzung aus einfachen Elementen. Eigentlich sollte man diese Untersuchung für jede der beiden elementaren Rechenoperationen, also sowohl für die additive wie auch für die multiplikative Komposition und Dekomposition führen. Aber die bei der additiven Zerlegung auftretenden Fragen sind entweder zu trivial oder zu schwierig; wir besitzen noch keine eigentlich wissenschaftliche und systematisch aufgebaute additive Zahlentheorie. Dagegen ist die multiplikative Arithmetik von \Name{Gauß} in seinen \textit{Disquisitiones arithmeticae}, die er bereits als 19jähriger Jüngling im wesentlichen vollendet hatte, wundervoll einfach und systematisch entwickelt worden. Mit dieser multiplikativen Zahlentheorie werden wir uns in der Folge beschäftigen. Dabei wollen wir uns vorläufig auf den Bereich $(0, ±1, ±2, \dots)$ der ganzen positiven und negativen Zahlen einschließlich Null beschränken, da ja jede gegebene rationale Zahl als Quotient von zwei ganzen Zahlen auf multiplikativem Wege dargestellt werden kann.

Wie schon oben erwähnt wurde, bilden die ganzen rationalen Zahlen einen Zahlring~$R(1)$, da in ihrem Bereiche die Addition, die \Pg{18} Subtraktion und die Multiplikation unbeschränkt und eindeutig ausführbar ist.

Wir wollen uns die ganzen Zahlen in der üblichen Weise \emph{ihrer Größe nach geordnet} denken und für ihre Vergleichung nach der Größe die Bezeichnungen $a > b$ und $b < a$ im gewöhnlichen Sinn verwenden. Unter dem \so{absoluten Wert} einer Zahl~$a$ verstehen wir die Zahl~$a$ selbst oder die Zahl~$-a$, je nachdem $a$~positiv oder negativ ist; der absolute Wert einer beliebigen positiven oder negativen Zahl ist also stets positiv. Der absolute Wert von~$a$ soll durch $|a|$ bezeichnet werden. So ist \zB\ $|-6| = 6$, $|7| = 7$. Ferner sei $|0| = 0$.

Sind $a$ und $b$ zwei beliebige ganze Zahlen, von denen nur $b$ von Null verschieden sein muß, so kann man $a$ durch $b$ dividieren und erhält dabei neben einem ganzzahligen Quotienten~$m$ einen Divisionsrest~$c$; man kann diesem Rest die Bedingung auferlegen, entweder daß er positiv oder negativ, aber seinem absoluten Werte nach möglichst klein sein, oder daß er einen möglichst kleinen nicht negativen Wert haben soll; doch mag zunächst von einer solchen speziellen Vorschrift abgesehen und nur verlangt werden, daß der Rest~$c$ seinem absoluten Wert nach kleiner als der absolute Wert des Divisors~$b$ sei, wodurch $c$ im allgemeinen zweideutig bestimmt ist. Es besteht also stets eine Gleichung
\[
a = mb + c, \quad\text{wo } |c| < |b|
\]
ist. So ist \zB: für $a = 212$, $b = 13$
\[
212 = 16·13 + 4 = 17·13 - 9,
\]
und beide Male sind die Divisionsreste $c = 4$, $c' = -9$ absolut genommen kleiner als~$13$.

Ist der Divisionsrest $c = 0$, also $a = mb$, so heißt $a$ ein \so{Vielfaches} oder \so{Multiplum} von~$b$, $b$~ein \so{Teiler} von~$a$. Nur dann ist $\dfrac{a}{b} = m$ eine ganze Zahl. Allein in diesem Falle ist die Division im Ringe~$R(1)$ der ganzen Zahlen ausführbar. Es gilt der Satz:

Ist $a$ teilbar durch~$b$, $b$~teilbar durch~$c$, so ist $a$ teilbar durch~$c$. \Pg{19} Denn aus den beiden Beziehungen $a = mb$, $b = nc$ folgt ja $a = (mn)c$.

Ist eine Zahl~$\delta$ in mehreren Zahlen $a$,~$b$,~\dots~$c$ enthalten, so heißt $\delta$~ein \so{gemeinsamer Teiler} von $a$,~$b$,~\dots~$c$. Da zugleich mit $\delta$ auch $-\delta$ gemeinsamer Teiler von $a$ und $b$ ist, so wollen und können wir uns im folgenden immer auf die Betrachtung der positiven Teiler beschränken.

\begin{Examples}
Beispiele: \Item{1)} $24$ und $36$ haben die gemeinsamen Teiler $\delta = 1$, $2$, $3$, $4$, $6$, $12$ und keine anderen.

\Item{2)} $30$, $45$ und $75$ haben die gemeinsamen Teiler $\delta = 1$, $3$, $5$,~$15$.

\Item{3)} $120$, $180$ und $300$ haben die gemeinsamen Teiler $\delta = 1$, $2$, $3$, $4$, $5$, $6$, $10$, $12$, $15$, $20$, $30$,~$60$.
\end{Examples}

Die wichtigste Aufgabe dieses Kapitels ist nun folgende:
\begin{Theorem}
Es sollen alle gemeinsamen Teiler~$\delta$ von beliebig vielen gegebenen ganzen Zahlen $a$,~$b$,~\dots~$c$ gefunden werden.
\end{Theorem}

Ist $\delta$ irgend ein gemeinsamer Teiler von $a$,~$b$,~\dots~$c$, ist also $a = a_{0}\delta$, $b = b_{0}\delta$,~\dots $c = c_{0}\delta$, so ist auch jede Zahl, welche aus $a$,~$b$,~\dots~$c$ durch Addition oder Subtraktion hervorgeht, also jede Zahl
\[
ra + sb + \dots + tc = (ra_{0} + sb_{0} + \dots + tc_{0})\delta
\]
des durch die Basis $a$,~$b$,~\dots~$c$ bestimmten Moduls $M(a, b, \dots c)$ durch $\delta$~teilbar. Wir können also die obige Aufgabe auch so aussprechen:
\begin{Theorem}
Es sollen alle gemeinsamen Teiler~$\delta$ sämtlicher Elemente eines durch die ganzen Zahlen $a$,~$b$,~\dots~$c$ bestimmten Moduls $M(a, b, \dots c)$ gefunden werden.
\end{Theorem}

Jeder solche durch eine beliebige Basis bestimmte ganzzahlige Modul $M(a, b, \dots c)$ ist nun gleich einem \Example{17}eingliedrigen Modul~$M(d)$. Ist nämlich $d$ die kleinste positive Zahl, welche in $M(a, b, \dots c)$ vorkommt, so beweise ich, daß dieser Modul gleich dem eingliedrigen Modul~$M(d)$ ist, welcher aus allen und nur den Vielfachen von $d$ besteht. Einmal nämlich enthält ja $M(a, b, \dots c)$ nach der Definition des Moduls sicher alle Vielfachen von~$d$, da er dieses Element selbst enthält. Zweitens aber kann dieser Modul auch nicht ein einziges Element enthalten, das kein Vielfaches von $d$ \Pg{20} ist; denn ist \zB\ $a$ nicht durch $d$ teilbar, also $a = md + d_{0}$, wo $d_{0}$ positiv und kleiner als $d$ angenommen werden darf, so kann $a$ nicht dem Modul $M(a, b, \dots c, d)$ angehören, weil sonst auch $d_{0} = a - md < d$ ihm angehören müßte, während doch nach Voraussetzung $d$ die kleinste positive Zahl des Moduls ist. Es besteht also der Satz:
\begin{Theorem}
Jeder ganzzahlige Modul $M(a, b, \dots c)$ ist gleich einem eingliedrigen Modul~$M(d)$, dessen Grundelement die kleinste positive Zahl ist, welche in $M(a, b, \dots c)$ vorkommt.
\end{Theorem}

Hiernach sind alle gemeinsamen Teiler~$\delta$ der Zahlen $a$,~$b$,~\dots~$c$ identisch mit den gemeinsamen Teilern aller Zahlen $(0, ±d, ±2d, \dots)$ des eingliedrigen Moduls~$M(d)$, diese aber sind offenbar einfach die sämtlichen Divisoren der einen Zahl~$d$, diese selbst eingeschlossen. $d$~ist demnach der \so{\Example{34}größte gemeinsame Teiler} jener Zahlen. Wir können somit den folgenden \Example{26}Fundamentalsatz aussprechen, der die vollständige Lösung des oben gestellten Problemes ergibt:
\begin{Theorem}
Alle gemeinsamen Teiler von beliebig vielen ganzen Zahlen $a$,~$b$,~\dots~$c$ sind die sämtlichen Divisoren des größten unter ihnen; dieser größte gemeinsame Teiler ist die kleinste positive Zahl, die in dem Modul $M(a, b, \dots c)$ vorkommt. Der größte gemeinsame Teiler~$d$ der Zahlen $a$,~$b$,~\dots~$c$ soll kurz mit $d = (a, b, \dots c)$ bezeichnet werden.
\end{Theorem}

So ist \zB\
\[
12 = (24, 36);\quad
15 = (30, 45, 75);\quad
60 = (120, 180, 300);
\]
man sieht aus den \aSeite{19} gegebenen Beispielen, daß wirklich alle gemeinsamen Teiler \zB\ von $120$, $180$ und $300$ in der Zahl~$60$, ihrem größten gemeinsamen Teiler, enthalten sind und zwar sämtliche Teiler dieses größten gemeinsamen Divisors darstellen.

\Sect{2-2}{\S~2.}{Bestimmung des größten gemeinsamen Teilers. Das kleinste gemeinsame Vielfache mehrerer Zahlen.}{§ 2. Bestimmung des größten gemeinsamen Teilers. Das kleinste gemeinsame Vielfache mehrerer Zahlen.}

Es gibt ein einfaches Verfahren, um die kleinste in einem Modul $M(a, b, \dots c)$ vorkommende positive Zahl~$d$, also den größten gemeinsamen \Pg{21} Teiler von $a$,~$b$,~\dots~$c$ zu bestimmen. Hierzu sei nur noch der folgende, auch sonst in diesem Paragraphen öfters benutzte Satz vorausgeschickt:
\begin{Theorem}
Ein Modul $M(a, b, \dots c)$ bleibt ungeändert, wenn von einem Elemente seiner Basis ein ganzahliges\Sic{4} Vielfaches eines anderen abgezogen oder zu ihm hinzugefügt wird. Es ist also:
\[
M(a, b, \dots c) = M(a', b, \dots c), \quad\text{wenn $a' = a - tb$}
\]
ist.
\end{Theorem}

Da nämlich $a' = a - tb$ dem Modul $M(a, b, \dots c)$ und $a = a' + tb$ dem Modul $M(a', b, \dots c)$ angehört, so stimmt offenbar die Gesamtheit aller durch die Basis $(a, b, \dots c)$ und der durch die Basis $(a', b, \dots c)$ homogen und linear darstellbaren Zahlen überein.

Ist speziell $a = tb$ ein Vielfaches von~$b$, so ist $M(a, b, \dots c) = M(a - tb, b, \dots c) = M(0, b, \dots c)$, und da in jeder Basis das Element~$0$ offenbar fortgelassen werden kann, so ist in diesem Falle:
\[
M(a, b, \dots c) = M(b, \dots c).
\]
\begin{Theorem}
In einem Modul kann also jedes Element seiner Basis einfach fortgelassen werden, welches ein Multiplum eines anderen Basiselementes ist.
\end{Theorem}

Wir denken uns nun die Basiselemente $a$,~$b$, $c$,~\dots~$e$ des Moduls~$M$, die alle positiv angenommen werden können, ihrer Größe nach geordnet, so daß $a < b < c < \dots < e$ ist. Dann kann man zunächst ein geeignetes Vielfaches~$ta$ von $a$~derart finden, daß die Differenz $b' = b - ta$ nicht negativ und kleiner als $a$ wird; in dem nach dem letzten Satz mit dem ursprünglichen übereinstimmenden Modul $M(a, b', c, \dots e)$ ordne man die Elemente $a$,~$b'$,~\dots\ wieder ihrer Größe nach an, wozu nur $b'$ mit $a$ zu vertauschen ist. In dieser Weise fahre man sukzessive fort; ergibt sich einmal die Differenz Null, so kann man diese einfach fortlassen. Da das jeweils kleinste der betrachteten Elemente bei jedem Schritt verkleinert wird, so kann dieses Verfahren nicht ins Unendliche fortgesetzt werden; man muß also nach einer endlichen Zahl von Schritten zu einem dem ursprünglichen Modul \Example{5}äquivalenten System mit nur einem einzigen Element~$d$ gelangen. Dieses Element ist daher der größte gemeinsame Teiler der Zahlen $a$,~$b$, $c$,~\dots~$e$. \Pg{22}

Die Anwendung dieser Methode auf die Bestimmung des größten gemeinsamen Teilers $d = (a, b)$ von nur \emph{zwei} positiven ganzen Zahlen führt auf das altberühmte \so{\Example{21}Euklidische Verfahren} (\Name{Euklid's} Elemente Buch~VII Satz~2). Ist etwa $a > b$, so bilden wir durch sukzessive Division die folgenden Gleichungen:
\[
\Tag{(1)}
\begin{alignedat}{2}
a &= mb &&+ c\\
b &= nc &&+ d\\
c &= pd &&+ e\\
\PadTo{c}{\vdots} & \\
f &= sg &&+ h\\
g &= th;
\end{alignedat}
\]
dann bilden die Zahlen $a$,~$b$ zusammen mit den ganzen positiven Divisionsresten $c$,~$d$,~\dots~$h$ eine abnehmende Reihe positiver Zahlen, welche notwendig abbricht, so daß sich zuletzt der Divisionsrest Null ergibt. Der letzte \emph{positive} Divisionsrest~$h$ ist dann die gesuchte kleinste Zahl des Moduls~$(a, b)$. In der Tat ist, da $c = a - mb$, $d = b - nc$,~\dots $h = f - sg$ alle dem Modul~$(a, b)$ angehören,
\[
M(a, b) = M(a, b, c) = \dots = M(a, b, c, \dots g, h) = M(h);
\]
die letzte Beziehung folgt daraus, daß man aus dem Gleichungssystem~\Eq{(1)} von der letzten Gleichung ausgehend sukzessive erschließen kann, daß $g$,~$f$,~\dots $c$,~$b$,~$a$ Multipla von~$h$ sind.

Ist $d$ der größte gemeinsame Teiler von $a$,~$b$,~\dots~$c$, so läßt sich diese Zahl, da sie dem Modul $M(a, b, \dots c)$ angehört, als homogene lineare Funktion von $a$,~$b$,~\dots~$c$ mit ganzzahligen Koeffizienten darstellen, wobei sich diese Koeffizienten für den besonderen Fall des größten gemeinsamen Teilers von nur zwei Zahlen leicht aus den Gleichungen~\Eq{(1)} des Euklidischen Verfahrens ergeben. Es gilt also der Satz:
\begin{Theorem}
Ist $d$ der größte gemeinsame Teiler von $a$,~$b$,~\dots~$c$, so kann man stets ganze Zahlen $m$,~$n$,~\dots~$r$ so bestimmen, daß die Beziehung
\[
ma + nb + \dots + rc = d
\]
\Pg{23} besteht. Offenbar können diese Multiplikatoren auf unendlich viele verschiedene Arten bestimmt werden.
\end{Theorem}

Da auch jedes Multiplum von~$d$ dem Modul~$M(d)$ angehört, so kann \emph{jede} durch $d$ teilbare Zahl in dieser Form dargestellt werden. Aber auch \emph{nur} die Multipla von~$d$ lassen eine solche Darstellung zu, da ja eine Gleichung von der Form
\[
Ma + Nb + \dots + Rc = D
\]
dann und nur dann besteht, wenn $D$ dem Modul $M(a, b, \dots c)$ angehört; und da dieser Modul gleich dem Modul~$M(d)$ ist, so muß $D$~ein Multiplum von~$d$ sein.

\begin{Examples}
\emph{Beispiel:} Es sei der größte gemeinsame Teiler der Zahlen $1551$ und $984$ gesucht. Das Euklidische Verfahren gestaltet sich folgendermaßen:
\begin{align*}
1551 &= 1·984 + 567\\
984 &= 1·567 + 417\\
567 &= 1·417 + 150\\
417 &= 2·150 + 117\\
150 &= 1·117 + 33\\
117 &= 3·33 + 18\\
33 &= 1·18 + 15\\
18 &= 1·15 + 3\\
15 &= 5·3.
\end{align*}
Daher ist $(1551, 984) = 3$. Kürzer ergibt sich übrigens dieses Resultat, wenn man stets die ihrem absoluten Wert nach kleinsten positiven oder negativen Reste aufsucht. Man erhält dann:
\begin{align*}
1551 &= 2·984 - 417\\
984 &= 2·417 + 150\\
417 &= 3·150 - 33\\
150 &= 5·33 - 15\\
33 &= 2·15 + 3\\
15 &= 5·3.
\end{align*}
Der erhaltene größte gemeinsame Teiler~$3$ läßt sich \zB\ der letzten Gleichungsreihe gemäß in der Form $3 = 93·984 - 59·1551 = 91512 - 91509$ \Pg{24} durch $984$ und $1551$ homogen und linear mit den Koeffizienten $93$ und $-59$ darstellen.
\end{Examples}

Besonders wichtig ist der Fall, daß der größte gemeinsame Teiler der Zahlen $a$,~$b$,~\dots~$c$ den kleinsten möglichen Wert~$1$ hat, daß also der zugehörige Modul $M(a, b, \dots c)$ aus \emph{allen} ganzen Zahlen besteht. Alsdann nennt man jene Zahlen \so{\Example{77}teilerfremd} oder \so{\Example{68}relativ prim}. In diesem Fall allein kann man demnach ganzzahlige Multiplikatoren $m$,~$n$,~\dots~$r$ so bestimmen, daß
\[
\Tag{(2)}
ma + nb + \dots + rc = 1
\]
wird. \ZB\ ist $(12, 15, 10) = 1$, und es besteht die Gleichung $-12·12 + 9·15 + 1·10 = 1$. Da jede ganze Zahl ein Vielfaches von~$1$ ist, so kann man überhaupt jede ganze Zahl als homogene lineare Funktion teilerfremder Zahlen $a$,~$b$,~\dots~$c$ mit ganzzahligen Koeffizienten darstellen.

Ist $(a, b, \dots c) = d$, so daß die Elemente
\[
a = da_{0},\quad
b = db_{0},\ \dots\quad
c = dc_{0}
\]
sämtlich Multipla von $d$ sind, so sind die komplementären Zahlen $a_{0}$,~$b_{0}$,~\dots~$c_{0}$ zueinander teilerfremd; denn hätten diese Zahlen noch einen gemeinsamen Teiler~$d'$, so wäre ja $dd'$ gemeinsamer Teiler von $a$,~$b$,~\dots~$c$ gegen die Voraussetzung, daß $d$ der größte gemeinsame Teiler dieser Zahlen ist.

Wir beweisen nun leicht einige wichtige Folgerungen der gefundenen Sätze über den größten gemeinsamen Teiler.
\begin{Theorem}
Ist $(a, b, \dots c) = d$ und $r$~eine zu $b$,~\dots~$c$ teilerfremde, sonst völlig beliebige ganze Zahl, so ist auch $(ra, b, \dots c) = d$.
\end{Theorem}

Sicher ist zunächst $\bar{d} = (ra, b, \dots c)$ ein Vielfaches von~$d$, da ja wegen der Voraussetzung die Zahlen $ra$,~$b$,~\dots~$c$ sämtlich $d$ enthalten. Da aber $(r, b, \dots c) = 1$ ist, so kann man wie in~\Eq{(2)} eine Reihe ganzer Zahlen $\rho$,~$\beta$,~\dots~$\gamma$ so bestimmen, daß
\[
\rho r + \beta b + \dots + \gamma c = 1
\]
wird, woraus durch Multiplikation mit~$a$ folgt:
\[
\rho (ra) + (\beta a) b + \dots + (\gamma a) c = a.
\]
\Pg{25} Substituiert man diesen Wert in $d = (a, b, \dots c)$, so ergibt sich:
\[
d = (\rho ra + (\beta a)b + \dots + (\gamma a)c, b, \dots c) = (\rho ra, b, \dots c),
\]
weil nach dem auf \Seite{21} oben bewiesenen Satz aus dem ersten Glied die Vielfachen von $b$,~\dots~$c$ fortgelassen werden dürfen. Da schließlich $\bar{d} = (ra, b, \dots c)$ ein Teiler von $(\rho ra, b, \dots c) = d$ sein muß, während dieselbe Zahl sich vorher als Vielfaches von~$d$ erwies, so ist notwendig wirklich $d = \bar{d}$, \wzbw.

Speziell \emph{ist stets $(ra, b) = (a, b)$, sobald $(r, b) = 1$ ist}. Man kann daher bei der Bestimmung des größten gemeinsamen Teilers von zwei ganzen Zahlen aus der einen jeden Faktor fortlassen, der zur andern teilerfremd ist. So ist \zB\ $(840, 256) = (3·5·7·8, 256) = (8, 256) = 8$, weil die Zahlen $3$,~$5$,~$7$ sämtlich zu $256$ relativ prim sind.

Aus diesem Hauptsatz ergeben sich sofort drei wichtige Folgerungen:
\begin{Theorem}
\Item{I)} Das Produkt von zwei zu $c$ teilerfremden Zahlen $a$~und~$b$ ist selbst zu $c$ teilerfremd.
\end{Theorem}

Denn nach dem letzten Satz folgt ja aus $(b, c) = (a, c) = 1$ stets $(ab, c) = (a, c) = 1$. \ZB~ergibt sich aus $(5, 6) = 1$, $(7, 6) = 1$: $(35, 6) = 1$.

\begin{Theorem}
\Item{II)} Ist $r$ teilerfremd zu~$b$, aber $ar$ durch $b$ teilbar, so ist notwendig $a$ durch $b$ teilbar.
\end{Theorem}

Denn nach der Voraussetzung $(ar, b) = b$ folgt aus dem obigen Satze: $b = (ar, b) = (a, b)$. \ZB~ergibt sich aus der Voraussetzung, daß $48 = 3·16$ durch $8$ teilbar ist, daß $8$ in $16$ enthalten sein muß, weil $(3, 8) = 1$ ist.

Durch wiederholte Anwendung des Satzes~\Iref{I)} folgt:
\begin{Theorem}
\Item{III)} Ist von den Zahlen
\[
a, b, c, d, \dots \quad\text{und}\quad a', b', c', d', \dots
\]
jede ungestrichene zu jeder gestrichenen teilerfremd, so sind auch die Produkte
\[
abcd\dots \quad\text{und}\quad a'b'c'd'\dots
\]
\Pg{26} zueinander teilerfremd.
\end{Theorem}

Nimmt man in diesem Satz sämtliche Elemente jeder Zahlenreihe als gleich an, so ergibt sich:
\begin{Theorem}
\Item{IV)} Sind $a$ und $a'$ relativprim\Sic{5}, $m$~und~$m'$ beliebige ganze positive Zahlen, so sind auch stets die Potenzen $a^{m}$~und~$a'^{m'}$ relativ prim.
\end{Theorem}
\ZB~folgt aus $(3, 5) = 1$: $(3^{6}, 5^{4}) = 1$ oder $(729, 625) = 1$.

Aus dem letzten Satz läßt sich noch eine interessante Folgerung ziehen:
\begin{Theorem}
\Item{V)} Die \Ord{$m$}{-te}~Wurzel aus einer ganzen Zahl~$A$ kann niemals eine gebrochene Zahl sein; diese ist also entweder ebenfalls ganz oder irrational.
\end{Theorem}

Wäre nämlich $\sqrt[m]{A} = \dfrac{a}{b}$ eine gebrochene Zahl, so könnten wir Zähler und Nenner als teilerfremd voraussetzen, da anderenfalls $d = (a, b)$ durch das Euklidische Verfahren bestimmt und aus Zähler und Nenner weggehoben werden könnte. Aus der Voraussetzung $\sqrt[m]{A} = \dfrac{a}{b}$ würde sich aber $A = \dfrac{a^{m}}{b^{m}}$ ergeben, so daß $a^{m}$ durch $b^{m}$ teilbar wäre, während doch nach~\Iref{(IV)} $a^{m}$ zu $b^{m}$ teilerfremd sein muß.

In engem Anschluß an die soeben behandelte Frage nach den gemeinsamen Teilern mehrerer Zahlen betrachten wir nun diejenige nach ihren gemeinsamen Vielfachen. Eine Zahl~$\mu$ heißt ein \so{gemeinsames Vielfaches} mehrerer Zahlen $a$,~$b$,~\dots~$c$, wenn sie durch jede von ihnen teilbar, wenn also
\[
\mu = \alpha a = \beta b = \dots = \gamma c
\]
ist. Der Bereich aller gemeinsamen Vielfachen von $a$,~$b$,~\dots~$c$ bildet offenbar einen Modul $M(\mu, \mu', \dots)$; denn sind $\mu$~und~$\mu'$ beide durch jede der Zahlen $a$,~$b$,~\dots~$c$ teilbar, so gilt ja dasselbe von ihrer Summe und ihrer Differenz. Ist aber~$m$ die kleinste positive Zahl dieses Moduls, \dh\ das \so{kleinste gemeinsame Vielfache} von $a$,~$b$,~\dots~$c$, so folgt aus dem auf \Seite{20} oben bewiesenen Satze, daß jedes andere gemeinsame Vielfache ein Multiplum von~$m$ ist. Es besteht also der Satz: \Pg{27}
\begin{Theorem}
Alle gemeinsamen Vielfachen beliebig vieler Zahlen $a$,~$b$,~\dots~$c$ sind die sämtlichen Multipla des kleinsten unter ihnen. Dieses kleinste gemeinsame Vielfache soll durch
\[
m = [a, b, \dots c]
\]
bezeichnet werden.
\end{Theorem}

Nur dieses kleinste gemeinsame Multiplum braucht man also zu bestimmen, und zwar genügt es ersichtlich, dies für den Fall von nur zwei Zahlen $a$,~$b$ zu tun. Diese Frage wird durch den folgenden Satz völlig gelöst:
\begin{Theorem}
Ist $d = (a, b)$ der größte gemeinsame Teiler der Zahlen $a$,~$b$, so gilt für ihr kleinstes gemeinsames Vielfaches $m$ die Gleichung:
\[
m = \frac{ab}{(a, b)} \quad\text{oder}\quad md = ab.
\]
\end{Theorem}

Ist nämlich $a = a_{0}d$, $b = b_{0}d$, wo $(a_{0}, b_{0}) = 1$ ist, so ist eine Zahl~$\mu$ dann und nur dann gemeinsames Multiplum von $a$~und~$b$, wenn $\dfrac{\mu}{a_{0}d}$ und $\dfrac{\mu}{b_{0}d}$ ganze Zahlen sind. Zunächst muß also $\mu$ ein Vielfaches von~$d$ sein: $\mu = \mu_{0}d$, und auch die beiden Quotienten $\dfrac{\mu_{0}}{a_{0}}$ und $\dfrac{\mu_{0}}{b_{0}}$ müssen ganz sein. Da aber $a_{0}$~und~$b_{0}$ teilerfremd sind, so folgt aus $\mu_{0} = ka_{0}$ nach Satz~\Iref{II)} auf \Seite{25}: $k = lb_{0}$, also $\mu_{0} = l(a_{0}b_{0})$, \dh\ $\mu = l(a_{0}b_{0}d) = l\dfrac{ab}{d}$. Das \emph{kleinste} gemeinsame Vielfache folgt hieraus für $l = 1$: $m = \dfrac{ab}{d}$.

\ZB\ ist $(12, 15) = 3$, $[12, 15] = 60$, und es ist wirklich $60·3 = 12·15$.

Sind speziell $a$~und~$b$ teilerfremd, also $d = 1$, so ist das kleinste gemeinsame Vielfache gleich~$ab$. Allgemein sieht man leicht die Richtigkeit des folgenden Satzes ein, dessen einfacher Beweis dem Leser überlassen bleibe:
\begin{Theorem}
Sind $a$,~$b$, $c$,~\dots~$d$ beliebig viele Zahlen, von denen je zwei stets zueinander teilerfremd sind, so ist ihr kleinstes gemeinsames Vielfaches gleich ihrem Produkt.
\end{Theorem}

\Sect{2-3}{\Pg{28}\S~3.}{Die Primzahlen. Die eindeutige Zerlegung der rationalen Zahlen in Primzahlen.}{§ 3. Die Primzahlen. Die eindeutige Zerlegung der rationalen Zahlen in Primzahlen.}

Der Begriff der Teilbarkeit ermöglicht uns die wichtigsten Zahlen der Zahlentheorie, die sog.\ \so{Primzahlen}, zu definieren:
\begin{Definition}
Eine ganze Zahl~$p$, welche außer den selbstverständlichen (uneigentlichen) Teilern $p$~und~$1$ keinen Divisor besitzt, heißt eine Primzahl. Jede andere ganze Zahl, die also mindestens einen \emph{eigentlichen} Teiler hat, wird eine \so{zusammengesetzte Zahl} genannt.
\end{Definition}

Man kann offenbar stets durch eine endliche Zahl von Versuchen feststellen, ob eine vorgelegte Zahl~$a$ eine Primzahl ist oder nicht. Da nämlich ein eigentlicher Teiler von $a$ kleiner als $a$ sein muß, so braucht man höchstens zu probieren, ob $a$ durch eine der Zahlen $2$,~$3$,~\dots~$a - 1$ teilbar ist. Man braucht mit diesen Versuchen sogar nur bis $\sqrt{a}$ bzw.\ bis zur nächst kleineren ganzen Zahl zu gehen; ist nämlich $d$ ein eigentlicher Teiler von~$a$, also $a = dd'$, so kann hier ohne Beschränkung der Allgemeinheit $d \leqq d'$ angenommen werden, da man andernfalls $d$ mit $d'$ vertauschen könnte; aus $d \leqq d'$ folgt aber $a = dd' \geqq d^{2}$, also wirklich $d \leqq \sqrt{a}$. Hat also $a$ keinen zwischen $1$~und~$\sqrt{a}$ (dieses ev.\ eingeschlossen) liegenden Teiler, so ist $a$ eine Primzahl. Um \zB\ zu entscheiden, ob $131$ eine Primzahl ist, hat man nur die Teilbarkeit von~$131$ durch $2$,~$3$,~\dots~$11$ zu prüfen.

Auf dieser Tatsache kann man ein einfaches Verfahren begründen, um aus der Reihe aller ungeraden Zahlen (die geraden Zahlen sind ja mit Ausnahme der Primzahl~$2$ alle zusammengesetzt) alle Primzahlen auszusondern. Es ist dies das sog.\ \emph{Sieb des Eratosthenes} (276--194 v.~Chr.). Um nämlich zu entscheiden, welche positiven ungeraden Zahlen Primzahlen sind, schreibe man alle ungeraden Zahlen der Reihe nach hin und durchstreiche zunächst, von $3^{2} = 9$ ausgehend, jede dritte Zahl, dann von $5^{2} = 25$ ausgehend jede fünfte Zahl usw., allgemein vom Quadrat der nächsten noch nicht durchstrichenen Zahl~$p$ ausgehend jede \Ord{$p$}{-te}~Zahl, wobei allemal die bereits durchstrichenen Zahlen beim Weiterzählen mitzurechnen sind. Hat man \Pg{29} dieses Verfahren bis zu einer Zahl~$b$ durchgeführt, so stellen die undurchstrichen gebliebenen Zahlen alle Primzahlen unter $b^{2}$ dar, wenn man noch die einzige gerade Primzahl~$2$ ihnen hinzufügt. Die Begründung dieses Verfahrens ist so einfach, daß es hierüber keiner Ausführung mehr bedarf.

Im ersten Hundert ergeben sich so die $25$~Primzahlen:
\begin{gather*}
2,\ 3,\ 5,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23,\ 29,\ 31,\ 37,\ 41,\ 43,\ 47,\ 53,\ 59,\ 61,\ 67,\\
71,\ 73,\ 79,\ 83,\ 89,\ 97;
\end{gather*}
im zweiten Hundert findet man $21$~Primzahlen:
\begin{gather*}
101,\ 103,\ 107,\ 109,\ 113,\ 127,\ 131,\ 137,\ 139,\ 149,\ 151,\ 157,\ 163,\ 167,\\
173,\ 179,\ 181,\ 191,\ 193,\ 197,\ 199.
\end{gather*}
Außer den Zahlen $3$,~$5$,~$7$ existieren offenbar keine \emph{drei} benachbarten Primzahlen, da ja von drei aufeinander folgenden ungeraden Zahlen stets eine durch drei teilbar sein muß.

Das Gesetz, nach welchem die so einfach bestimmbaren Primzahlen aufeinander folgen, kennen wir nicht. Sicherlich weist die Reihe aller Primzahlen beliebig große Lücken auf, sobald man sie nur genügend weit verfolgt; denn ist $n$ eine noch so große gegebene Zahl, so ist von den $n - 1$ aufeinander folgenden Zahlen
\[
n! + 2,\quad
n! + 3,\quad
n! + 4,\ \dots \quad
n! + n,
\]
wo $n! = 1·2·3 \dots n$ ist, keine einzige eine Primzahl, da für jedes $i = 2$, $3$,~\dots~$n$ offenbar \zB\ $n! + i$ durch $i$ teilbar ist.

Man hat bei den Primzahlen gewisse merkwürdige Tatsachen beobachtet, deren Beweis mit den heutigen Mitteln unserer Wissenschaft noch nicht gelungen ist, obgleich sie wohl sicher richtig sind. Hier seien nur zwei derartige Sätze erwähnt:
\begin{Theorem}
Jede gerade Zahl kann als Summe zweier Primzahlen dargestellt werden.
\end{Theorem}

Dieses Theorem wurde zuerst von \Name{Goldbach}, dann von \Name{Waring} aufgestellt, aber nicht bewiesen. Die Prüfung der ersten geraden Zahlen, etwa bis~$1000$, lehrt sogar, daß die Anzahl der Darstellungen von~$2n$ in dieser Form, abgesehen von kleineren Schwankungen, \Pg{30} mit wachsendem $n$ beständig zunimmt, wodurch die Wahrscheinlichkeit, daß dieser Satz zutrifft, erhöht wird.

\begin{Theorem}
Jede gerade Zahl kann auf unendlich viele verschiedene Arten als Differenz zweier Primzahlen dargestellt werden. Insbesondere müssen sich daher in der Reihe aller Primzahlen, wie weit man auch in ihr fortschreiten mag, stets noch Paare von Primzahlen finden, wie \zB\ die Paare $(3, 5)$, $(11, 13)$, $(29, 31)$, $(71, 73)$, $(137, 139)$,~\dots, deren Differenz gleich zwei ist, die sich also nur um zwei \Example{18}Einheiten unterscheiden.
\end{Theorem}

Natürlich nimmt aber die Häufigkeit solcher Paare benachbarter Primzahlen um so mehr ab, je weiter man in der Reihe aller Primzahlen fortgeht. So finden sich \zB\ im ersten Hundert neun,\Sic{6} im zweiten nur sieben solche Paare, wie sich aus der Tabelle auf \Seite{29} ergibt.

Besonders merkwürdig ist auch, daß bei mehreren Sätzen über die Primzahlen und ihre Verteilung, deren allgemeiner Nachweis schließlich gelungen ist, doch ein höchst auffallendes Mißverhältnis zwischen der Einfachheit und Verständlichkeit der Theoreme und dem mühsamen Wege und den schwierigen Hilfsmitteln besteht, deren man zu ihrer Herleitung bedurfte.

Daß \emph{die Anzahl aller Primzahlen nicht endlich sein kann}, hat bereits \Name{Euklid} auf die folgende wunderbar einfache und scharfsinnige Art bewiesen: Angenommen, es gäbe nur eine endliche Anzahl von Primzahlen, $2$,~$3$, $5$,~\dots~$p$, so daß $p$ die größte existierende Primzahl wäre, so gibt die Zahl
\[
m = 2·3·5 \dots p + 1
\]
bei der Division durch jede einzelne Primzahl $2$,~$3$,~\dots~$p$ den Rest~$1$; da $m$ demnach durch keine dieser Primzahlen teilbar ist, so muß $m$ entweder selbst eine neue Primzahl sein oder lauter neue Primzahlen enthalten. Dieser Euklidische Beweis ist auch deshalb besonders schön und wertvoll, weil er gleich ein endliches Intervall ergibt, in welchem eine neue Primzahl liegen muß; in der Tat folgt ja unmittelbar aus dem Euklidischen Beweise:
\begin{Theorem}
Ist $p$ eine beliebig gegebene Primzahl, so muß in dem \Pg{31} Intervall von~$p + 1$ bis $2·3·5 \dots p + 1$ (inkl.)\ mindestens \emph{eine} neue Primzahl vorhanden sein.
\end{Theorem}

Es sei hier nur erwähnt, daß es den Bemühungen der Mathematiker gelungen ist, anstatt dieser großen Intervalle wesentlich kleinere aufzufinden. Am schönsten und einfachsten ist wohl in dieser Beziehung der folgende von \Name{Tschebyscheff} herrührende Satz, dessen Beweis aber wesentlich höhere Hilfsmittel erfordert:
\begin{Theorem}
Ist $a$ irgend eine oberhalb von $3{,}5$ gelegene reelle Zahl, so liegt stets zwischen den Grenzen $a$ und $2a - 2$ mindestens eine Primzahl.
\end{Theorem}

\ZB\ muß also zwischen $4$~und~$6$, $5$~und~$8$, $6$~und~$10$, $12$~und~$22$ usw.\ jeweils mindestens eine Primzahl liegen.

Da es nur die einzige gerade Primzahl~$2$ gibt, so besagt der Euklidische Satz über die unendliche Anzahl der Primzahlen, daß insbesondere die Reihe
\[
1,\ 3,\ 5,\ 7,\ 9,\ 11,\ \dots
\]
aller ungeraden Zahlen unendlich viele Primzahlen enthält. Teilt man diese Reihe dadurch in zwei Partialreihen, daß man in ihr von $1$ bzw.\ $3$ ausgehend immer je eine Zahl überspringt, so erhält man die Reihen
\[
1,\ 5,\ 9,\ 13,\ \dots \quad\text{und}\quad 3,\ 7,\ 11,\ 15,\ \dots
\]
aller derjenigen Zahlen, welche durch $4$ geteilt den kleinsten positiven Rest $1$ bzw.\ $3$ lassen, \dh\ alle Zahlen von der Form $4n + 1$ bzw.\ $4n + 3$. Überspringt man in der obigen Reihe aller ungeraden Zahlen in gleicher Weise von $1$,~$3$,~$5$ oder~$7$ ausgehend immer je vier Zahlen\Sic{7} unserer Reihe, so erhält man die vier Partialreihen
\[
1,\ 9,\ 17,\ \dots;\quad
3,\ 11,\ 19,\ \dots;\quad
5,\ 13,\ 21,\ \dots;\quad
7,\ 15,\ 23,\ \dots
\]
der Zahlen von den Formen $8n + 1$, $8n + 3$, $8n + 5$, $8n + 7$. In gleicher Weise kann man die Reihe der ungeraden Zahlen in andere Partialreihen zerlegen. Es liegt nun nahe, zu fragen, ob jede dieser Partialreihen ebenso wie die ganze Reihe der ungeraden Zahlen unendlich viele Primzahlen enthält, oder ob dies nur für gewisse unter ihnen gilt. \Pg{32}

So werden wir darauf geführt, zu untersuchen, unter welchen Bedingungen eine \Example{6}arithmetische Reihe
\[
r,\ r + m,\ r + 2m,\ \dots
\]
unendlich viele Primzahlen enthält. Hierüber verbreitet der folgende, von \Name{Dirichlet} zuerst streng bewiesene Satz volle Klarheit:
\begin{Theorem}
Alle und nur die arithmetischen Reihen $r + km$, für die das Anfangsglied~$r$ und die Differenz~$m$ teilerfremd sind, enthalten unendlich viele Primzahlen.
\end{Theorem}

Daß dies sicher nicht der Fall sein kann, wenn $(r, m) = d > 1$ ist, ist unmittelbar klar, da ja dann jede Zahl der arithmetischen Reihe durch $d$ teilbar ist. Den schwierigen Beweis der positiven Behauptung für den Fall $(r, m) = 1$ hingegen konnte \Name{Dirichlet} nur mit Benützung der Mittel der höheren Analysis führen; sein Ziel ist dabei der Nachweis, daß, wenn $p_{1}$,~$p_{2}$, $p_{3}$,~\dots\ alle Primzahlen der zu untersuchenden arithmetischen Reihe sind, die Summe der Reihe
\[
\frac{1}{p_{1}} + \frac{1}{p_{2}} + \frac{1}{p_{3}} + \dots
\]
ins Unendliche wächst, woraus sich ergibt, daß diese Reihe gewiß unendlich viele Glieder besitzt.

Die wichtigste Eigenschaft der Primzahlen ist aber die, daß sie gewissermaßen die Elemente sind, aus denen sich jede ganze Zahl in eindeutiger Weise multiplikativ zusammensetzen läßt. Daß zunächst jede ganze positive Zahl~$a$ (für die negativen Zahlen kommt ja nur noch die Multiplikation mit~$-1$ dazu) überhaupt in Primzahlen dekomponiert werden kann, sieht man leicht ein: Entweder ist nämlich $a$ eine Primzahl, dann ist der gewünschte Beweis schon geführt; oder aber $a$ hat mindestens einen eigentlichen Teiler~$d$, \dh\ es ist $a = dd'$, dann ist die ursprüngliche Aufgabe auf die andere der Zerlegung der Zahlen $d$~und~$d'$, die beide kleiner als $a$ sind, zurückgeführt. Verfährt man ebenso mit $d$~und~$d'$ usw., so muß man, da bei jedem Schritt jede der vorkommenden Zahlen verkleinert wird, schließlich zu einer Dekomposition von~$a$ in lauter Primzahlen gelangen; für jede zusammengesetzte ganze Zahl kann demnach eine Zerlegung in lauter Primzahlen durch eine endliche Anzahl von \Pg{33} Versuchen gefunden werden. Es wäre aber sehr wohl denkbar, daß man für die nämliche Zahl~$a$ auf andere Weise eine Zerlegung in ganz andere Primzahlen erhalten könnte; wirklich ist dies zwar nicht im Körper der rationalen Zahlen, wohl aber in anderen Körpern der Fall.

Der fundamentale Beweis für die in~$K(1)$ herrschende Eindeutigkeit der Zerlegung läßt sich leicht mit Hilfe der zwei folgenden Sätze führen:
\begin{Theorem}
Eine Primzahl~$p$ ist in einer beliebigen ganzen Zahl~$a$ entweder als Teiler enthalten oder zu ihr teilerfremd.
\end{Theorem}

In der Tat ist ja der größte gemeinsame Teiler $d = (p, a)$ ein Teiler der Primzahl~$p$, es muß also entweder $d = p$ oder $d = 1$ sein. Im ersten Fall ist $p$ in $a$ enthalten, im zweiten zu $a$ teilerfremd.

\begin{Theorem}
Ein Produkt ist dann und nur dann durch eine Primzahl~$p$ teilbar, wenn diese in mindestens einem der Faktoren enthalten ist.
\end{Theorem}

Wäre nämlich $p$ in keiner der Zahlen $a$,~$b$,~\dots~$c$ enthalten, also nach dem letzten Satz $(a, p) = (b, p) = \dots = (c, p) = 1$, so folgte nach Satz~\Iref{III)} auf \Seite{25} $(a·b \dots c, p) = 1$ in Widerspruch mit der Voraussetzung, daß $a·b \dots c$ durch $p$ teilbar ist.

Wir zeigen jetzt, daß eine ganze positive Zahl~$a$ nicht auf zwei verschiedene Arten (abgesehen von multiplikativer Hinzufügung von Einsen) als Produkt von Primzahlen dargestellt werden kann. Wären nämlich einmal zwei verschiedene Primzahlprodukte einander gleich, bestünde also eine Beziehung
\[
pp' \dots p^{(k)} = qq' \dots q^{(l)},
\]
wo nicht alle Primzahlen~$p$ mit allen Primzahlen~$q$ übereinstimmten, so könnte man offenbar voraussetzen, daß kein Faktor~$p$ einem Faktor~$q$ gleich ist; denn solche gleiche Primzahlen könnten ja durch Heben auf beiden Seiten fortgeschafft werden, wobei nach der Voraussetzung noch wenigstens auf einer Seite, etwa der linken, mindestens ein Faktor~$p$ übrig bliebe. Da demnach $p$ in dem rechts übrig gebliebenen Produkt enthalten wäre, so müßte nach dem zuletzt bewiesenen Satze rechts mindestens eine durch $p$ teilbare Zahl~$q$ stehen geblieben sein, welche, da sie selbst als Primzahl keinen \Pg{34} eigentlichen Teiler enthalten könnte, notwendig mit $p$ identisch wäre. Diese Folgerung widerspricht aber der Voraussetzung, nach der alle gleichen Primzahlen bereits ursprünglich auf beiden Seiten fortgeschafft waren; daher war die Annahme, es sei hierbei mindestens ein Faktor auf einer Seite stehen geblieben, notwendig falsch. Bedenkt man noch, daß gleiche Primzahlen bei der Zerlegung einer zusammengesetzten Zahl miteinander vereinigt werden können, so hat man den folgenden, \emph{für die ganze multiplikative Zahlenlehre grundlegenden}
\begin{Theorem}
\textit{Fundamentalsatz:} Jede ganze positive Zahl~$m$ läßt sich stets und nur auf eine einzige Weise als Produkt von Primzahlpotenzen, \dh\ in der Form
\[
m = p^{a} q^{b} \dots r^{c}
\]
darstellen.
\end{Theorem}

Hierbei sind die Exponenten $a$,~$b$,~\dots~$c$ auf ganzzahlige positive Werte beschränkt, ausgenommen den trivialen Fall $m = 1$. Da jede negative Zahl aus einer positiven durch Multiplikation mit~$-1$ entsteht und sich jede gebrochene Zahl eindeutig als Quotient von zwei teilerfremden ganzen Zahlen darstellen läßt, von denen jede in ihre Primfaktoren zerlegt werden kann, so bleibt der soeben bewiesene Fundamentalsatz \emph{für jede positive oder negative rationale Zahl} gültig, sobald man die Exponenten $a$,~$b$,~\dots~$c$ auch ganzzahlige negative Werte annehmen läßt und die eventuelle Hinzufügung von~$-1$ gestattet. So ist~\zB:
\[
1400 = 2^{3}5^{2}7, \quad
-\frac{189}{220} = (-1)·2^{-2}3^{3}5^{-1}7 · 11^{-1}.
\]

Benutzt man die Tatsache, daß sich jede ganze Zahl eindeutig als Produkt von Primzahlpotenzen darstellen läßt, so ergeben sich die im vorigen Paragraphen bewiesenen Sätze über den größten gemeinsamen Teiler und das kleinste gemeinsame Vielfache mehrerer Zahlen höchst einfach. Hier sollen nur noch zwei Sätze über die Teiler einer Zahl bewiesen werden.

\begin{Theorem}
Ist $m = p^{a}q^{b} \dots r^{c}$ die Zerlegung einer beliebigen ganzen positiven Zahl~$m$ in ihre Primfaktoren, so ist die Anzahl aller Teiler von~$m$ ($1$~und~$m$ eingeschlossen) gleich \Pg{35}
\[
(a + 1)(b + 1) \dots (c + 1).
\]
\end{Theorem}

Denn soll $\delta$ ein Teiler von $m$ sein, so muß $\dfrac{m}{\delta}$ ganz sein, \dh\ $\delta$ kann keinen Primteiler von~$m$ in höherer Potenz als $m$ selbst enthalten; $\delta$~muß daher stets die Form besitzen:
\[
\delta = p^{\alpha} q^{\beta} \dots r^{\gamma} \qquad
\begin{Conditions}
\left(
\begin{aligned}
\alpha &= 0,\ 1,\ \dots\ a\\
\beta  &= 0,\ 1,\ \dots\ b\\
\PadTo{\beta}{\vdots} \\
\gamma &= 0,\ 1,\ \dots\ c
\end{aligned}
\right)
\end{Conditions}.
\]
Die Anzahl aller dieser Teiler ist aber in der Tat
\[
(a + 1)(b + 1) \dots (c + 1).
\]
\ZB~besitzt $1080 = 2^{3}·3^{3}·5$ genau $32 = 4·4·2$ verschiedene Teiler.

Auch die Summe $S_{d}(m)$ aller Teiler von~$m$ läßt sich leicht bestimmen. Es ergibt sich nämlich durch eine einfache Überlegung:
\begin{align*}
S_{d}(m)
  &= \sum \delta
   = \sum_{\alpha=0}^{a} \sum_{\beta=0}^{b} \dots \sum_{\gamma=0}^{c} (p^{\alpha}q^{\beta} \dots r^{\gamma})\\
  &= (1 + p + p^{2} + \dots + p^{a})
    (1 + q + \dots + q^{b}) \dots
    (1 + r + \dots + r^{c})\\
  &= \frac{p^{a+1} - 1}{p - 1}
   · \frac{q^{b+1} - 1}{q - 1} \dots
     \frac{r^{c+1} - 1}{r - 1}.
\end{align*}

Wir haben also gefunden:
\begin{Theorem}
Ist $m = p^{a}q^{b} \dots r^{c}$ die Zerlegung einer beliebigen ganzen positiven Zahl~$m$ in ihre Primfaktoren, so ist die Summe aller Teiler von~$m$
\[
S_{d}(m)
  = \frac{p^{a+1} - 1}{p - 1}
  · \frac{q^{b+1} - 1}{q - 1} \dots
    \frac{r^{c+1} - 1}{r - 1}.
\]
\end{Theorem}

\ZB\ ist für $1080 = 2^{3}·3^{3}·5$
\[
S_{d}(1080)
  = \frac{2^{4} - 1}{1}
  · \frac{3^{4} - 1}{2}
  · \frac{5^{2} - 1}{4}
  = 15·40·6 = 3600.
\]

In ähnlicher Weise läßt sich die Summe von beliebig hohen Potenzen sämtlicher Teiler einer gegebenen Zahl sehr leicht berechnen.

\setcounter{footnote}{0}\PaperStart{5}{Drittes Kapitel. Die Beziehungen aller rationalen Zahlen zu einer Grundzahl g. Die g-adische Darstellung der rationalen Zahlen.}
\PartTitle{\Pg{36}Drittes Kapitel.}{Die Beziehungen aller rationalen Zahlen zu einer Grundzahl~$g$. Die $g$-adische Darstellung der rationalen Zahlen.}
\Sect{3-1}{\S~1.}{Die modulo~$g$ ganzen und gebrochenen rationalen Zahlen.}{§ 1. Die modulo g ganzen und gebrochenen rationalen Zahlen.}

Nachdem wir im vorigen Kapitel die Hauptsätze über die multiplikative Zerlegung rationaler Zahlen kennen gelernt haben, sollen jetzt die Beziehungen zwischen allen rationalen Zahlen und einer willkürlich aber fest angenommenen ganzen positiven Zahl $g > 1$, der sog.\ \so{Grundzahl} oder dem \so{Modul},\footnote {Diese Bedeutung des Wortes, das hier eine spezielle \emph{Zahl} bezeichnet, ist zu unterscheiden von der anderen, in §~3 des I.~Kap.\ eingeführten, wo unter Modul ein besonderer \emph{Zahlbereich} verstanden wurde; beide Bedeutungen haben nichts miteinander zu tun.} genauer untersucht werden. Analog der früher gemachten Unterscheidung zwischen ganzen und gebrochenen Zahlen teilen wir auch jetzt die rationalen Zahlen ein in die \Example{54}modulo~$g$ ganzen und gebrochenen Zahlen, definieren aber jetzt wesentlich anders als vorher:
\begin{Definition}
Eine rationale Zahl $A = \dfrac{m}{n}$, die wir uns in der Folge stets in der \Example{64}reduzierten Form (\dh~nach Wegschaffung etwaiger gemeinsamer Teiler in Zähler und Nenner) gegeben denken, heißt \so{modulo~$g$ ganz} oder \so{\Example{27}für den Bereich von~$g$ ganz}, wenn ihr Nenner~$n$ zu $g$ teilerfremd ist, also mit~$g$ keinen einzigen Primteiler gemeinsam hat. Dabei ist natürlich auch die Zahl Null als modulo~$g$ ganz zu betrachten. Jede \Pg{37} andere Zahl~$A$, deren Nenner also mindestens einen der Primteiler von $g$ enthält heißt eine \so{modulo~$g$ gebrochene} Zahl.
\end{Definition}

Ist speziell die Grundzahl~$g$ eine Primzahl~$p$ oder eine Primzahlpotenz~$p^{k}$, so sind alle und nur die reduzierten Brüche modulo~$g$ ganz, deren Nenner nicht $p$ enthält.

Bei dieser Definition der modulo~$g$ ganzen und gebrochenen Zahlen abstrahiert man also von allen Primteilern des Nenners mit alleiniger Ausnahme derjenigen, die in $g$ enthalten sind. Zum Unterschied sollen die bisher betrachteten gewöhnlichen ganzen Zahlen $0$,~$±1$,~$±2$,~\dots\ auch als \so{absolut ganz} bezeichnet werden.

In diesem Kapitel werden die absolut ganzen Zahlen durch kleine, die modulo~$g$ ganzen und gebrochenen Zahlen durch große lateinische Buchstaben bezeichnet werden. Unter einer ganzen Zahl schlechthin soll jetzt immer eine modulo~$g$ ganze Zahl $A = \dfrac{m}{n}$ verstanden werden. Alle absolut ganzen Zahlen sind natürlich auch für \emph{jeden} Modul~$g$ ganz, aber für den Bereich von $g$ kommen zu ihnen eben noch alle unendlich vielen Brüche $A = \dfrac{m}{n}$ hinzu, für welche $(n, g) = 1$ ist.

\ZB~sind die beiden Zahlen $\dfrac{7}{5}$ und $-\dfrac{12}{17}$ modulo~$12$ ganz, weil ihre Nenner weder durch $2$ noch durch $3$ teilbar sind.

\begin{Theorem}
Alle modulo~$g$ ganzen Zahlen bilden ebenso wie alle absolut ganzen Zahlen einen Zahlenring, dessen Elemente sich durch Addition, Subtraktion und Multiplikation wieder erzeugen.
\end{Theorem}

In der Tat, sind $A = \dfrac{m}{n}$ und $A' = \dfrac{m'}{n'}$ modulo~$g$ ganz, so gilt das gleiche für $A + A'$, $A - A'$ und~$AA'$; denn die Nenner der (eventuell noch nicht reduzierten) Brüche
\[
\frac{m}{n} ± \frac{m'}{n'} = \frac{mn' ± nm' }{ nn'} \quad\text{und}\quad
\frac{m}{n}·\frac{m'}{n'} = \frac{mm'}{nn'}
\]
sind ja zu $g$ teilerfremd, wenn dies für $n$~und~$n'$ gilt, um so mehr also die Nenner der hieraus entstehenden reduzierten Brüche. \Pg{38}

\ZB~sind die Zahlen
\[
\frac{7}{5} + \frac{12}{17} = \frac{179}{85}, \quad
\frac{7}{5} - \frac{12}{17} = \frac{59}{85} \quad\text{und}\quad
\frac{7}{5} · \frac{12}{17} = \frac{84}{85}
\]
modulo~$12$ ganz, weil dies von $\dfrac{7}{5}$ und $\dfrac{12}{17}$ gilt.

\begin{Theorem}
Jede modulo~$g$ gebrochene Zahl kann als Quotient von zwei modulo~$g$ ganzen Zahlen dargestellt werden, und zwar kann man es (bei Verzicht auf reduzierte Darstellung) immer so einrichten, daß der Nenner gerade eine Potenz der Grundzahl~$g$ wird.
\end{Theorem}

Schreibt man nämlich eine beliebige gebrochene Zahl~$A$ in der Form $A = \dfrac{m}{\gamma·n}$, wo $\gamma$~das Produkt aller derjenigen Primfaktoren des Nenners darstellt, die auch in $g$ enthalten sind, so daß also $n$ zu $g$ teilerfremd ist, so sei $g^{\nu}$~die niedrigste Potenz von~$g$, welche durch $\gamma$ teilbar ist, und es sei $g^{\nu} = \gamma·\gamma'$. Da man nunmehr~$A$ in der Form
\[
\Tag{(1)}
A = \frac{\;\dfrac{m\gamma'}{n}\;}{g^{\nu}}
  = \frac{G}{g^{\nu}}
\]
schreiben kann, wo $G = \dfrac{m\gamma'}{n}$ modulo~$g$ ganz ist, so ist unsere Behauptung erwiesen. Die Form~\Eq{(1)}, in der jede modulo~$g$ gebrochene Zahl~$A$ dargestellt werden kann, soll die \so{normierte Darstellung von~$A$} heißen.

\ZB~hat $\dfrac{4}{9}$ modulo~$6$ die normierte Darstellung~$\dfrac{16}{6^{2}}$.

\begin{Definition}
Definition: Eine Zahl $E = \dfrac{m}{n}$, die selbst modulo~$g$ ganz ist und deren reziproker Wert $\dfrac{1}{E} = \dfrac{n}{m}$ ebenfalls modulo~$g$ ganz ist, soll eine \so{Einheit für den Bereich von~$g$} genannt werden.
\end{Definition}

Dies entspricht genau der Definition der absoluten Einheiten~$±1$; denn diese und nur sie sind ja zugleich mit ihren Reziproken \Pg{39} absolut ganz. Ein reduzierter Bruch ist hiernach offenbar stets und nur dann eine Einheit modulo~$g$, wenn sowohl sein Zähler als auch sein Nenner zu $g$ teilerfremd ist. Für eine Primzahl $g = p$ als Grundzahl sind also alle und nur die reduzierten Brüche Einheiten modulo~$p$, deren Zähler und Nenner~$p$ nicht enthalten.

\begin{Theorem}
Alle Einheiten modulo~$g$ bilden einen Zahlstrahl oder eine Zahlgruppe, weil das Produkt und der Quotient zweier Einheiten ersichtlich wieder Einheiten sind.
\end{Theorem}

\ZB~sind für den Modul~$12$ die Zahlen $\dfrac{5}{7}$ und $\dfrac{55}{49}$ Einheiten, weil jede der vier Zahlen $5$,~$7$, $55$,~$49$ zu $12$ relativ prim ist. Infolgedessen müssen auch ihr Produkt $\dfrac{275}{343}$ und ihr Quotient $\dfrac{7}{11}$ Einheiten für den Bereich von~$12$ sein; in der Tat enthält auch keiner dieser Zähler und Nenner $2$ oder $3$ als Faktor. Dagegen ist \zB\ $\dfrac{10}{7}$ modulo~$12$ zwar ganz, aber keine Einheit, weil der Zähler mit $12$ den Primfaktor~$2$ gemeinsam hat, der reziproke Wert $\dfrac{7}{10}$ also modulo~$12$ gebrochen ist.

\begin{Definition}
Definition: Von zwei modulo~$g$ ganzen Zahlen $A$~und~$B$ heißt $A$ durch $B$ \so{modulo~$g$ teilbar}, wenn der Quotient $G = \dfrac{A}{B}$ modulo~$g$ ganz ist, wenn also $A = B·G$ ist, wo $G$~eine ganze Zahl darstellt. Dann nennen wir auch $A$ ein \so{Vielfaches} oder \so{Multiplum von~$B$ für den Bereich von~$g$}.
\end{Definition}

Wir werden besonders die Teilbarkeit einer modulo~$g$ ganzen Zahl $A = \dfrac{m}{n}$ durch eine Potenz~$g^{\nu}$ des Moduls zu untersuchen haben. Soll $\dfrac{m}{ng^{\nu}}$ modulo~$g$ ganz sein, wobei nach Voraussetzung $(n, g) = 1$ ist, so muß $m$ durch $g^{\nu}$ teilbar sein. Es ergibt sich also:
\begin{Theorem}
Eine modulo~$g$ ganze Zahl $A = \dfrac{m}{n}$ ist stets und nur dann durch $g^{\nu}$ teilbar, wenn ihr Zähler~$m$ ein Vielfaches von $g^{\nu}$ ist. Ferner ist offenbar jede ganze Zahl~$A$ durch jede Einheit~$E$ modulo~$g$ teilbar.
\end{Theorem}

\Pg{40} Denn ist $A$ ganz, so ist auch $\dfrac{A}{E} = A·\dfrac{1}{E}$ ganz, da $\dfrac{1}{E}$ ganz ist.

So ist \zB\ $\dfrac{4}{7}$ durch $\dfrac{2}{5}$ modulo~$12$ teilbar, nicht aber durch~$\dfrac{3}{5}$, weil $\dfrac{4}{7} : \dfrac{3}{5} = \dfrac{20}{21}$ modulo~$12$ gebrochen ist, da der Nenner~$21$ mit $12$ den Primteiler~$3$ gemeinsam hat; $\dfrac{4}{7} = \dfrac{2}{5}·\dfrac{10}{7}$ ist modulo~$12$ ein Vielfaches von~$\dfrac{2}{5}$. Dagegen ist $\dfrac{11}{7}$ durch $\dfrac{2}{5}$ modulo~$12$ nicht teilbar, wohl aber durch~$\dfrac{1}{5}$, weil $\dfrac{1}{5}$ eine Einheit modulo~$12$ ist.

\Sect{3-2}{\S~2.}{Einteilung der modulo~$g$ ganzen Zahlen in Kongruenzklassen und das Rechnen mit diesen Klassen.}{§ 2. Einteilung der modulo g ganzen Zahlen in Kongruenzklassen und das Rechnen mit diesen Klassen.}

Wir wollen nunmehr die modulo~$g$ ganzen Zahlen nach eben diesem Modul in Klassen, die sog.\ \so{\Example{46}Kongruenzklassen}, einteilen, indem wir \emph{in eine und dieselbe Klasse alle und nur die ganzen Zahlen rechnen, welche sich von einander additiv um ein Vielfaches von $g$ unterscheiden}. So gehören alle Multipla von~$g$ selbst in die nämliche Klasse~$C_{0}$, die sog.\ \so{Nullklasse}; ebenso befinden sich alle Zahlen von der Form $gN + 1$ in derselben Klasse~$C_{1}$, die wir die \so{Einsklasse} nennen wollen, und allgemein gilt:
\begin{Theorem}
In eine und dieselbe Klasse~$C_{A}$ gehören alle und nur die Zahlen von der Form~$gN + A$, wenn $A$~eine beliebige Zahl dieser Klasse bezeichnet, $N$~aber alle modulo~$g$ ganzen Zahlen durchläuft.
\end{Theorem}

Wir wollen nun festsetzen:
\begin{Definition}
Definition: Irgend zwei Zahlen $A$~und~$A'$ der nämlichen Klasse sollen \so{kongruent für den Modul~$g$} heißen, wofür wir schreiben:
\[
\Tag{(1)}
A' \equiv A\ (\mod.~g)\quad
\text{(gelesen: $A'$ ist kongruent $A$ modulo~$g$).}
\]
\end{Definition}

Diese Kongruenz vertritt also lediglich eine Gleichung
\[
\Tag{(1^{a})}
A' = A + Ng,
\]
\Pg{41} in der $N$ eine ganze Zahl ist; oder, was dasselbe ist, sie besagt, daß die Differenz $A' - A$ durch $g$ teilbar ist.

So ist \zB\
\[
7 \equiv 31 \ (\mod.~12),
\]
weil $31 - 7 = 24$ durch $12$ teilbar ist, also $7 = 31 + (-2)·12$ sich in der nämlichen Klasse wie $31$ befindet. Ebenso ist:
\[
  9 \equiv  23 \ (\mod.~7);\quad
-11 \equiv   7 \ (\mod.~9);\quad
-13 \equiv -25 \ (\mod.~6).
\]
Aber auch für die modulo~$12$ ganzen Zahlen $\dfrac{7}{5}$ und $\dfrac{169}{35}$ besteht die Kongruenz
\[
\frac{7}{5} \equiv \frac{169}{35} \ (\mod.~12),
\]
weil ihre Differenz $\dfrac{169}{35} - \dfrac{7}{5} = \dfrac{24}{7} = 12·\dfrac{2}{7}$ ein Multiplum des Moduls~$12$ ist. Ferner ist \zB\
\[
\frac{1}{7} \equiv -2 \ (\mod.~5); \quad
\frac{2}{3} \equiv \frac{12}{13} \ (\mod.~10),
\]
weil $\dfrac{1}{7} + 2 = \dfrac{15}{7}$ durch~$5$, $\dfrac{2}{3} - \dfrac{12}{13} =-\dfrac{10}{39}$ durch $10$ teilbar ist.

\begin{Theorem}
Jede zu einer Einheit kongruente Zahl ist wieder eine Einheit. Eine Klasse~$C_{A}$, welche auch nur eine Einheit enthält, besteht also aus lauter Einheiten. Eine solche Klasse soll \so{eine Einheitsklasse} genannt werden.
\end{Theorem}

In der Tat, ist $A = \dfrac{m}{n}$ eine Einheit, so gilt auch für jede zu $A$ kongruente Zahl
\[
A' = A + Ng = \frac{m}{n} + g·\frac{m'}{n'} = \frac{mn' + gm'n}{nn'}
\]
dasselbe; denn da nach Voraussetzung $(m, g) = (n, g) = (n', g) = 1$ ist, so ist sowohl $(nn', g) = 1$ als auch $(mn' + g·m'n, g) = (mn', g) = 1$, \wzbw.

Beschränken wir uns für den Augenblick auf den Bereich der \emph{absolut} ganzen Zahlen $(0, ±1, ±2, \dots)$, so sind zwei solche \Pg{42} $a$~und~$a'$ nach unserer Definition offenbar stets und nur dann kongruent modulo~$g$, wenn $a' = a + gn$ ist, wo $n$~eine absolut ganze Zahl bedeutet. Da jede absolut ganze Zahl~$a$ auf eine einzige Weise in der Form
\[
a = a_{0} + gn
\]
geschrieben werden kann, wenn $a_{0}$~eine der Zahlen $0$,~$1$, $2$,~\dots~$g - 1$ ist, so folgt, daß jede absolut ganze Zahl einer und nur einer unter diesen $g$ Zahlen kongruent ist. Die absolut ganzen Zahlen zerfallen also modulo~$g$ in genau $g$ Klassen inkongruenter Zahlen, welche jetzt nach den eindeutig bestimmten kleinsten nicht negativen Resten ihrer Elemente durch
\[
\Tag{(2)}
C_{0},\ C_{1},\ C_{2},\ \dots\ C_{g-1}
\]
bezeichnet werden sollen.

Man erkennt aber leicht, daß sich auch alle \emph{modulo~$g$} ganzen Zahlen $A = \dfrac{m}{n}$ vollständig auf diese $g$~Klassen verteilen, daß also \emph{jede solche Zahl~$A$ einer und nur einer Zahl der Reihe $0$,~$1$, $2$,~\dots~$g - 1$ modulo~$g$ kongruent ist}. Da nämlich nach Voraussetzung $(n, g) = 1$ ist, so enthält nach \Seite{24} oben der Modul $M(n, g)$ alle absolut ganzen Zahlen, also sicher auch den Zähler~$m$ von~$A$. Man kann also zwei absolut ganzzahlige Multiplikatoren $\bar{a}_{0}$~und~$m_{0}$ so bestimmen, daß
\[
m = n\bar{a}_{0} + gm_{0},
\]
also
\[
\Tag{(3)}
A = \frac{m}{n} = \bar{a}_{0} + g \frac{m_{0}}{n} = \bar{a}_{0} + gN
\]
ist, wo $N = \dfrac{m_{0}}{n}$ wieder eine modulo~$g$ ganze Zahl ist. Demnach besteht die Kongruenz
\[
\Tag{(3^{a})}
A \equiv \bar{a}_{0} \ (\mod.~g),
\]
\dh\ jede modulo~$g$ ganze Zahl~$A$ ist sicher einer absolut ganzen Zahl~$\bar{a}_{0}$ modulo~$g$ kongruent und zugleich hiermit auch allen und nur den absolut ganzen Zahlen $\bar{a}_{0} + gn$ derjenigen Zahlklasse, \Pg{43} welcher $\bar{a}_{0}$ angehört. Ist $a_{0}$ unter diesen Zahlen die kleinste nicht negative, so ist also auch
\[
\Tag{(3^{b})}
A \equiv a_{0} \ (\mod.~g), \quad\text{\dh}\quad A = a_{0} + N'g,
\]
wo $a_{0}$ der Reihe $0$,~$1$, $2$,~\dots~$g - 1$ angehört. Diese kleinste ganze Zahl~$a_{0}$, der $A$~kongruent ist, ist eindeutig bestimmt, da ja die Zahlen $0$,~$1$,~\dots~$g - 1$ modulo~$g$ inkongruent sind; hiermit ist unsere Behauptung vollständig bewiesen.

So bestehen \zB, wie eine leichte Rechnung lehrt, die Kongruenzen
\begin{alignat*}{2}
\frac{2}{3} &\equiv 4 \ (\mod.~10), \quad&-\frac{1}{3} &\equiv 3 \ (\mod.~10). \\
\frac{3}{8} &\equiv 1 \ (\mod.~5),       &-\frac{1}{8} &\equiv 3 \ (\mod.~5).
\end{alignat*}

Aus dem soeben bewiesenen folgt unmittelbar, daß man die Klassen $C_{0}$, $C_{1}$,~\dots\ $C_{g-1}$ statt durch die kleinsten nicht negativen absolut ganzen Zahlen, die in ihnen vorkommen, auch durch je ein beliebiges ihrer modulo~$g$ ganzen Elemente $r_{0}$, $r_{1}$,~\dots\ $r_{g-1}$ vollständig charakterisieren kann. Auch diese bilden dann ein vollständiges System modulo~$g$ inkongruenter Zahlen oder ein \so{vollständiges \Example{69}Restsystem modulo~$g$}, \dh\ jede modulo~$g$ ganze Zahl ist einer und nur einer dieser Zahlen kongruent.

So bilden \zB\ für den Modul $g = 10$ nicht nur die Zahlen $(0, 1, 2, \dots 9)$, sondern ebensowohl etwa auch die Zahlen
\[
\left(20, 11, 2, -\frac{1}{3}, 4, 75, \frac{12}{7}, -3, -\frac{2}{11}, 99\right)
\]
ein vollständiges Restsystem, da sie modulo~$10$ den Zahlen $(0, 1, 2, \dots 9)$ der Reihe nach kongruent sind.

Das Rechnen mit Kongruenzen gestaltet sich fast ebenso einfach, wie das Rechnen mit Gleichungen. Es bestehen nämlich auch hier die Sätze:
\begin{Theorem}
Kongruentes zu Kongruentem addiert oder von Kongruentem subtrahiert oder mit Kongruentem multipliziert gibt Kongruentes.
\end{Theorem}

\Pg{44} In der Tat, ist
\[
A' \equiv A \quad\text{und}\quad
B' \equiv B \quad\text{für denselben Modul~$g$,}
\]
so daß die Differenzen $A' - A$ und $B' - B$ beide durch $g$ teilbar sind, so sind auch die drei Differenzen
\[
\Tag{(4)}
\hspace*{-2em}
\begin{gathered}[t]
(A' ± B') - (A ± B) = (A' - A) ± (B' - B)\\
A'B' - AB = A'(B' - B) + B(A' - A)
\end{gathered}
\]
Multipla von $g$, \dh\ es gelten für den Modul~$g$ wirklich die Kongruenzen:
\[
A' ± B' \equiv A ± B,\quad
A'B' \equiv AB, \ (\mod.~g)
\]
\wzbw\ Dagegen ist man, was den Quotienten anlangt, nur dann sicher, bei der Division von Kongruentem durch Kongruentes wieder Kongruentes zu erhalten, wenn die Divisoren \emph{Einheiten} modulo~$g$ sind. Ist nämlich modulo~$g$\; $A' \equiv A$ und $B' \equiv B$, wobei~$B$, also auch die kongruente Zahl~$B'$ eine Einheit ist, so ergibt sich wirklich
\[
\Tag{(5)}
\frac{A'}{B'} \equiv \frac{A}{B} \ (\mod.~g),
\]
weil die Differenz
\[
\Tag{(5^{a})}
\frac{A'}{B'} - \frac{A}{B} = \frac{A'B - AB'}{BB'}
  = \frac{1}{B'} (A' - A) - \frac{A}{BB'} (B' - B)
\]
ersichtlich ein Vielfaches von $g$ ist; denn der Voraussetzung wegen sind ja $\dfrac{1}{B'}$ und $\dfrac{A}{BB'}$ modulo~$g$ ganze Zahlen.

\ZB~folgt aus den modulo~$10$ bestehenden Kongruenzen $\dfrac{2}{3} \equiv 34$ und $-2 \equiv 8$ durch Addition, Subtraktion und Multiplikation:
\[
-\frac{4}{3} \equiv 42,\quad
 \frac{8}{3} \equiv 26,\quad
-\frac{4}{3} \equiv 272 \ (\mod.~10),
\]
während die Quotienten $\dfrac{\dfrac{2}{3}}{\;-2\;} = -\dfrac{1}{3}$ und $\dfrac{34}{8} = \dfrac{17}{4}$, von denen der zweite ja modulo~$10$ gebrochen, der erste aber ganz ist, natürlich nicht kongruent sind. Hingegen folgt aus \Pg{45}
\[
\frac{2}{3} \equiv 34 \quad\text{und}\quad
-1 \equiv 9 \ (\mod.~10),
\]
wo $-1$ und also auch $9$ Einheiten sind, die Kongruenz der Quotienten $-\dfrac{2}{3}$ und~$\dfrac{34}{9}$.

Durchläuft $A$ alle Zahlen einer beliebigen, aber fest angenommenen Klasse~$C_{A}$, $B$~alle Zahlen einer anderen festen Kongruenzklasse~$C_{B}$, so sind alle zweifach unendlich vielen Summen $A + B$ nach dem soeben bewiesenen Satz untereinander modulo~$g$ kongruent; alle diese Summen gehören demnach einer und derselben Klasse~$C_{s}$ an, die wir auch als $C_{A+B}$ bezeichnen wollen. Umgekehrt läßt sich auch jedes Element~$S$ der Klasse~$C_{s}$ als Summe von je einer Zahl~$\bar{A}$ aus~$C_{A}$ und $\bar{B}$ aus~$C_{B}$ darstellen; denn ist $A_{0}$ ein beliebiges Element aus~$C_{A}$, $B_{0}$~ein beliebiges Element aus~$C_{B}$, so ist ja nach der Definition von $C_{A+B} = C_{s}$:
\[
S \equiv A_{0} + B_{0}, \quad\text{also}\quad
S = A_{0} + B_{0} + Ng = (A_{0} + Ng) + B_{0} = \bar{A} + \bar{B},
\]
wenn etwa $\bar{A} = A_{0} + Ng$, $\bar{B} = B_{0}$ angenommen wird; es ist also $S$ in der verlangten Weise dargestellt. Auf genau entsprechende Weise ergibt sich, daß auch alle Differenzen $A - B$ und ebenso alle Produkte~$AB$ untereinander modulo~$g$ kongruent sind, also gleichfalls alle einer Klasse~$C_{A-B}$ bzw.\ einer Klasse~$C_{AB}$ angehören, deren sämtliche Elemente auch als Differenzen bzw.\ als Produkte je einer Zahl aus $C_{A}$~und~$C_{B}$ dargestellt werden können.

Ich betrachte jetzt diese $g$~Klassen $C_{0}$, $C_{1}$,~\dots~$C_{g-1}$ selbst als die Elemente eines \emph{Bereiches} $R(C_{0}, C_{1}, \dots C_{g-1})$ und definiere für sie zwei Verknüpfungsoperationen, die ich wieder \so{Addition} und \so{Multiplikation} nennen will:
\begin{Definition}
\Item{1)} Unter der Summe $C_{a} + C_{b}$ zweier Klassen $C_{a}$~und~$C_{b}$ verstehe ich die eindeutig bestimmte Klasse, welche durch alle Summen $A + B$ je einer Zahl~$A$ aus~$C_{a}$ und $B$ aus~$C_{b}$ gebildet wird.

\Item{2)} Unter dem Produkt $C_{a}C_{b}$ zweier Klassen $C_{a}$~und~$C_{b}$ verstehe ich die eindeutig bestimmte Klasse, welche durch alle Produkte~$AB$ je einer Zahl~$A$ aus~$C_{a}$ und $B$ aus~$C_{b}$ gebildet wird.
\end{Definition}

\Pg{46} Diese Definitionen ergeben sofort den folgenden wichtigen Satz:
\begin{Theorem}
Bezeichnet der \Example{40}Index einer Klasse ein beliebiges ihrer Elemente, so gilt:
\[
C_{A} + C_{B} = C_{A+B}, \quad
C_{A}C_{B} = C_{AB};
\]
die hierdurch für den Bereich aller Kongruenzklassen modulo~$g$ festgelegten Operationen der Addition und Multiplikation sind innerhalb dieses Bereiches unbeschränkt und eindeutig ausführbar und genügen den sechs Grundgesetzen \Iref{I)}--\Iref{VI)} in Kap.~I, §~1.
\end{Theorem}

Die ersten Behauptungen dieses Satzes fließen unmittelbar aus den gegebenen Definitionen und den ihnen vorausgegangenen Bemerkungen; aus diesen folgt aber auch die Gültigkeit der Grundgesetze \Iref{I)}--\Iref{VI)}, weil ja denselben Gesetzen die jene Klassen bestimmenden ganzen Zahlen genügen. Hervorgehoben sei nur noch, daß bei Bezeichnung der Klassen durch beliebige ihrer Elemente als Indizes \emph{jede Gleichung zwischen Klassen durch die entsprechende Kongruenz zwischen ihren Indizes ersetzt werden kann und umgekehrt}; dies folgt aus der alsdann allgemein gültigen Beziehung $C_{A} = C_{A+Ng}$ in Verbindung mit den für Addition und Multiplikation getroffenen Definitionen. Insbesondere ergibt sich aus der Gültigkeit des VI.~Grundgesetzes für die Klassenaddition:
\begin{Theorem}
Die Kongruenz
\[
A + X \equiv B \ (\mod.~g)
\]
besitzt immer eine Lösung $X \equiv B - A$ (und also auch unendlich viele modulo~$g$ kongruente Lösungen).
\end{Theorem}

Das siebente Grundgsetz\Sic{8} der unbeschränkten und eindeutigen Division (mit Ausnahme der Division durch das Nullelement) ist hingegen nicht immer erfüllt; denn die Gleichung
\[
C_{A}C_{X} = C_{B}
\]
oder, was dasselbe ist, die Kongruenz $AX \equiv B \ (\mod.~g)$ besitzt ja nach \Seite{44}~\Eq{(5)} nur dann für jedes $C_{B}$ sicher eine Lösung $X \equiv \dfrac{B}{A} \ (\mod.~g)$ oder $C_{X} = C_{B}·\dfrac{1}{C_{A}}$, wenn $A$~eine Einheit modulo~$g$, \dh\ $C_{A}$~eine Einheitsklasse ist. \Pg{47}

\begin{Theorem}
Nur dann besitzt also die Gleichung $C_{A}C_{X} = C_{B}$ für jedes~$C_{B}$ sicher eine eindeutig bestimmte Lösung $C_{X} = \dfrac{C_{B}}{C_{A}}$, also auch die Kongruenz $AX \equiv B \ (\mod.~g)$ eine Lösung $X \equiv \dfrac{B}{A}$, wenn $A$~eine Einheit, \dh\ $C_{A}$ eine Einheitsklasse ist.
\end{Theorem}

Es sollen denn auch stets nur solche Klassenquotienten als definiert zu betrachten sein, deren Nenner Einheitsklassen sind.

Man erkennt leicht, daß für den Fall eines Primzahlmoduls~$p$ sämtliche Klassen mit einziger Ausnahme der Nullklasse Einheitsklassen sind; denn der Nenner einer modulo~$p$ gebrochenen Zahl ist ja notwendig durch $p$ teilbar, \dh\ jede nicht durch $p$ teilbare absolut ganze Zahl, also \zB\ jede der Zahlen $1$,~$2$,~\dots~$p - 1$, ist eine Einheit modulo~$p$. Demnach ist in diesem Fall die Division durch jede Klasse außer der Nullklasse gestattet.

Ist aber $g$ eine zusammengesetzte Zahl, etwa $g = g_{1}·g_{2}$, so sind \zB\ die beiden in der Reihe $1$,~$2$,~\dots~$g - 1$ vorkommenden Zahlen $g_{1}$ und $g_{2}$ keine Einheiten, weil $\dfrac{1}{g_{1}}$ und $\dfrac{1}{g_{2}}$ modulo~$g$ gebrochen sind. Es gibt in diesem Fall also sicher noch außer der Nullklasse Klassen, die keine Einheitsklassen sind. Man erkennt daher, wenn man sich die Definitionen des Körpers und des Rings ins Gedächtnis zurückruft, die Richtigkeit des folgenden Satzes:
\begin{Theorem}
Ist der Modul $g = p$ eine Primzahl, so bildet bei der angegebenen Definition von Addition und Multiplikation der Bereich $R(C_{0}, C_{1}, \dots C_{p-1})$ aller Kongruenzklassen einen Körper, da in ihm die Division mit Ausnahme der Division durch die Nullklasse unbeschränkt und eindeutig ausführbar ist. Daher ist insbesondere das Produkt von zwei modulo~$p$ ganzen Zahlen dann und nur dann nach diesem Modul kongruent Null, wenn dasselbe schon von einem der Faktoren gilt.

Ist der Modul~$g$ hingegen eine zusammengesetzte Zahl, so bildet der Bereich aller Kongruenzklassen nur einen Ring, nicht auch einen Körper. In diesem Fall kann man nur durch die Einheitsklassen unbeschränkt und eindeutig dividieren. Für eine zusammengesetzte Zahl als Modul kann sehr wohl \Pg{48} ein Produkt $g_{1}g_{2}$ von Faktoren, deren keiner durch $g$ teilbar ist, kongruent Null sein.

In beiden Fällen ist die Nullklasse das Nullelement, die Einsklasse das Einheitselement.

Bei beliebigem $g$ bilden die sämtlichen Einheitsklassen eine Gruppe oder einen Strahl in bezug auf die definierte Multiplikation.
\end{Theorem}

Die letzte Behauptung folgt daraus, daß das Produkt und der Quotient zweier Einheiten wieder Einheiten sind.

Hiermit haben wir zum erstenmal Körper, Ringe und Gruppen kennen gelernt, die nur eine \emph{endliche} Zahl von Elementen enthalten.

\begin{Examples}
\emph{Beispiel: Die Kongruenzklassen $C_{0}$, $C_{1}$, $C_{2}$,~\dots\ $C_{11}$ modulo~$12$:} Die Nullklasse~$C_{0}$ enthält alle Vielfachen von~$12$, die Einsklasse~$C_{1}$ alle Zahlen von der Form $12·N + 1$, wo $N$~alle modulo~$12$ ganzen Zahlen durchläuft, also \zB\ auch die Zahl $-\dfrac{5}{7} = 1 + 12·\left(-\dfrac{1}{7}\right)$. Beispiele für die Addition, Subtraktion und Multiplikation der Klassen sind:
\begin{gather*}
C_{3} + C_{5} = C_{8}, \quad
C_{9} + C_{6} = C_{3}; \quad
C_{7} - C_{10} = C_{9};\\
C_{3}C_{4} = C_{0},\quad
C_{5}C_{8} = C_{4}.
\end{gather*}

In Kongruenzform lauten diese Beziehungen:
\[
3 + 5 \equiv 8,\quad
9 + 6 \equiv 3,\quad
7 - 10 \equiv 9,\quad
3·4 \equiv 0,\quad
5·8 \equiv 4 \ (\mod.~12);
\]
$x \equiv 6$ ist also die Lösung der Kongruenz $9 + x \equiv 3 \ (\mod.~12)$.

Einheitsklassen sind $C_{1}$,~$C_{5}$, $C_{7}$,~$C_{11}$; daher hat \zB\ die Kongruenz $5x \equiv 7 \ (\mod.~12)$ bzw.\ die Gleichung $C_{5}C_{x} = C_{7}$ die Lösung
\[
x \equiv \frac{7}{5} \equiv 11 \quad\text{bzw.}\quad
C_{x} = \frac{C_{7}}{C_{5}} = C_{11},
\]
während es keine Klasse~$C_{x}$ gibt, die der Gleichung $C_{x}·C_{9} = C_{2}$ genügt. Dagegen bilden die Klassen $C_{1}$,~$C_{5}$, $C_{7}$,~$C_{11}$ eine Gruppe, weil das Produkt zweier Einheitsklassen wieder eine solche ist. \Pg{49}

Im Gegensatz hierzu bilden die Kongruenzklassen für den Primzahlmodul~$5$: $C_{0}'$,~$C_{1}'$, $C_{2}'$, $C_{3}'$,~$C_{4}'$ einen Körper; \zB\ ist $\dfrac{C_{2}'}{C_{4}'} = {C_{3}'}$, weil $\dfrac{2}{4} \equiv 3 \ (\mod.~5)$ ist.
\end{Examples}

\Sect{3-3}{\S~3.}{Die $g$-adischen Entwicklungen der rationalen Zahlen. Ihre Näherungswerte.}{§ 3. Die g-adischen Entwicklungen der rationalen Zahlen. Ihre Näherungswerte.}

Die im letzten Paragraphen durchgeführten Betrachtungen geben uns die Möglichkeit, für gewisse Untersuchungen eine modulo~$g$ ganze Zahl~$A$ durch ihren kleinsten ganzzahligen nicht negativen Rest~$a_{0}$ für diesen Modul zu ersetzen. Für weitergehende Betrachtungen über die Beziehungen von~$A$ zu $g$ würde aber diese Reduktion noch nicht ausreichen; man müßte vielleicht den kleinsten Rest von~$A$ modulo~$g^{2}$ oder~$g^{3}$ oder für eine noch höhere Potenz von~$g$ als Modul kennen. Die allgemeinste Frage dieser Art kann nun durch die folgende Darstellung von~$A$ für den Bereich von~$g$ beantwortet werden:

Es sei $a_{0}$ der kleinste nicht negative ganzzahlige Rest von~$A$ modulo~$g$; dann besteht, wie wir in~\Eq{(3^{b})} auf \Seite{43} sahen, die folgende eindeutig bestimmte Gleichung:
\[
\Tag{(1)}
A = a_{0} + gA_{1},
\]
wo $A_{1}$ wieder modulo~$g$ ganz ist. Daher gilt für $A_{1}$ eine genau ebenso gebildete Gleichung. Schreitet man in derselben Weise fort, so erhält man eine Reihe von Gleichungen:
\[
\Tag{(1^{a})}
\begin{alignedat}{2}
A_{1} &= a_{1} &&+ gA_{2}\\
A_{2} &= a_{2} &&+ gA_{3}\\
\PadTo{A_{\rho}}{\vdots}\\
A_{\rho} &= a_{\rho} &&+ gA_{\rho+1}
\end{alignedat}.
\]
Multipliziert man die Gleichungen \Eq{(1)}~und~\Eq{(1^{a})} bzw.\ mit $1$,~$g$, $g^{2}$,~\dots~$g^{\rho}$ und addiert sie, so heben sich die Produkte $A_{1}g$, $A_{2}g^{2}$,~\dots~$A_{\rho} g^{\rho}$ auf beiden Seiten fort, und man erhält die folgende Darstellung jeder beliebigen modulo~$g$ ganzen Zahl:
\[
\Tag{(2)}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots + a_{\rho}g^{\rho} + A_{\rho+1}g^{\rho+1},
\]
\Pg{50} wo die Koeffizienten~$a_{i}$ eindeutig bestimmte Zahlen der Reihe $0$,~$1$, $2$,~\dots~$g - 1$ sind, und $A_{\rho+1}$~eine modulo~$g$ ganze Zahl bedeutet. Also:
\begin{Theorem}
Jede modulo~$g$ ganze Zahl läßt sich für den Bereich von $g$ in eindeutiger Weise nach positiven ganzen Potenzen von $g$ mit modulo~$g$ reduzierten Koeffizienten entwickeln und zwar mit einem Reste, der bei genügend weiter Fortsetzung der Reihe durch eine beliebig hohe Potenz von~$g$ teilbar ist.
\end{Theorem}

Es erübrigt noch, die Eindeutigkeit dieser Darstellung nachzuweisen. Gäbe es zwei verschiedene Darstellungen
\[
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots + a_{\rho}g^{\rho} + A_{\rho+1}g^{\rho+1}
\]
und
\[
A = a'_{0} + a'_{1}g + a'_{2}g^{2} + \dots  + a'_{\rho}g^{\rho} + A'_{\rho+1}g^{\rho+1}
\]
derselben Zahl~$A$, so folgte durch Subtraktion
\begin{gather*}
0 = (a_{0} - a'_{0})
  + (a_{1} - a'_{1})g
  + (a_{2} - a'_{2})g^{2} + \dots
  + (a_{\rho} - a'_{\rho})g^{\rho}\\
  + (A_{\rho+1} - A'_{\rho+1})g^{\rho+1};
\end{gather*}
wäre hier $a_{k} - a'_{k}$ der erste von Null verschiedene Koeffizient, so müßte $(a_{k} - a'_{k})g^{k}$ durch $g^{k+1}$ teilbar sein, woraus sich gegen die Voraussetzung $a_{k} = a'_{k}$ ergäbe, da ja alle Koeffizienten $a_{i}$ und $a'_{i}$ der Reihe $0$,~$1$,~\dots~$g - 1$ angehören. Es kann also nicht zwei verschiedene derartige Darstellungen für die nämliche Zahl geben.

\begin{Theorem}
Auch die modulo~$g$ gebrochenen Zahlen können in entsprechender Weise nach Potenzen von $g$ entwickelt werden, nur daß dann jede Reihe mit einer endlichen Anzahl von Gliedern beginnt, die negative ganzzahlige Potenzen von $g$ enthalten:
\begin{align*}
\Tag{(3)}
B &= \frac{b_{-\nu}}{g^{\nu}}
   + \frac{b_{-(\nu-1)}}{g^{\nu-1}} + \dots
   + \frac{b_{-1}}{g}\\
  &+ b_{0} + b_{1}g + \dots
   + b_{\rho} g^{\rho}
   + B_{\rho+1}g^{\rho+1}.
\end{align*}
\end{Theorem}

Ist nämlich $B = \dfrac{A}{g^{\nu}}$ die normierte Darstellung einer modulo~$g$ gebrochenen Zahl (vgl.\ \Seite{38} unten), und entwickelt man die modulo~$g$ ganze Zahl~$A$ für sich bis zu einem Restglied genügend \Pg{51} hoher Ordnung, so erhält man nach Division durch $g^{\nu}$ die obige Entwicklung, welche ebenso wie diejenige von $A$ eindeutig ist.

Wir wollen nunmehr die Kongruenz zweier Zahlen für eine \emph{beliebige auch negative} Potenz von $g$ als Modul genau so definieren, wie dies auf \Seite{40} unten für die beliebig gewählte Zahl~$g$ geschah:
\begin{Theorem}
Zwei Zahlen $A$~und~$B$ heißen \so{kongruent für den Modul~$g^{\rho}$}, oder es besteht für sie die Kongruenz:
\[
\Tag{(3)}
A \equiv B \ (\mod.~g^{\rho}),
\]
wo $\rho$~eine absolut ganze positive oder auch negative Zahl bedeutet, wenn die Differenz~$A - B$ durch $g^{\rho}$ teilbar ist, wenn also
\[
\Tag{(3^{a})}
A = B + Ng^{\rho}
\]
gilt, wo $N$~eine modulo~$g$ ganze Zahl bezeichnet.
\end{Theorem}

In der Folge wollen wir, um nicht immer bei der Entwicklung einer Zahl~$A$ in eine nach Potenzen der Grundzahl fortschreitende Reihe an ein Restglied bestimmter Ordnung gebunden zu sein, statt der abbrechenden Reihe mit ihrem Restglied die \emph{beliebig verlängerte Reihe ohne Restglied} betrachten und diese \so{die $g$-adische Entwicklung der Zahl~$A$} oder die \so{$g$-adische Reihe für~$A$} nennen. Wir können daher folgenden Satz aussprechen:
\begin{Theorem}
Jede rationale Zahl~$A$ läßt sich auf eine einzige Weise in eine $g$-adische Reihe
\[
\Tag{(4)}
A = a_{n}g^{n} + a_{n+1}g^{n+1} + a_{n+2}g^{n+2} + \dots
  + a_{n+\rho}g^{n+\rho} + \dots
\]
mit modulo~$g$ reduzierten Koeffizienten entwickeln.
\end{Theorem}

Diese zwischen der Zahl~$A$ und ihrer $g$-adischen Entwicklung definierte Gleichung ist so aufzufassen, daß $A$ sich von dem Aggregate der $\rho + 1$~ersten Glieder obiger Reihe um ein Restglied $A_{n+\rho+1}g^{n+\rho+1}$ unterscheidet, welches für genügend groß gewähltes $\rho$ durch eine beliebig hohe gegebene Potenz von $g$ teilbar ist; für jede noch so hohe positiv ganzzahlige Potenz~$g^{r+1}$ von~$g$ gilt danach eine Kongruenz:
\[
\Tag{(5)}
A \equiv a_{n}g^{n} + a_{n+1}g^{n+1} + \dots + a_{r}g^{r} \ (\mod.~g^{r+1}).
\]

\Pg{52} Ist $A = a$ eine positive absolut ganze Zahl, so bricht ihre $g$-adische Entwicklung nach einer endlichen Zahl von Gliedern ab, \dh\ die Koeffizienten~$a_{k}$ werden von einem bestimmten ab alle Null. Dies folgt unmittelbar aus der Reduktionsgleichung~\Eq{(1)}, welche hier die Form erhält:
\[
a = a_{0} + ga_{1}^{(1)},
\]
weil hier ersichtlich $a_{1}^{(1)}$ wieder eine positive absolut ganze Zahl bedeutet, die \emph{kleiner als} $a$ ist, und das Entsprechende für alle weiteren Gleichungen~\Eq{(1^{a})} gilt. Ebenso haben offenbar alle diejenigen modulo~$g$ gebrochenen Zahlen~$\dfrac{a}{g^{r}}$, deren Zähler in der normierten Form positiv und absolut ganz sind, abbrechende Entwicklungen. Die $g$-adischen Reihen für alle anderen Zahlen hingegen, insbesondere also für diejenigen modulo~$g$ ganzen Zahlen, die negativ oder gebrochen sind, können niemals abbrechen, da ja die abbrechenden $g$-adischen Reihen bestimmte positive ganze Zahlen darstellen.

Wir werden eine $g$-adische Reihe oft auch abgekürzt folgendermaßen bezeichnen:
\[
\Tag{(6)}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots
  = a_{0}\MathOrd{,}a_{1}\,a_{2}\,a_{3} \dots\ (g)
\]
oder, falls eine modulo~$g$ gebrochene Zahl dargestellt wird:
\begin{gather*}
\Tag{(6^{a})}
B = \frac{b_{-\nu}}{g^{\nu}} + \frac{b_{-(\nu-1)}}{g^{\nu-1}} + \dots
  + \frac{b_{-1}}{g} + b_{0} + b_{1}g + \dots \\
  = b_{-\nu}\,b_{-(\nu-1)} \dots b_{-1}\,b_{0}\MathOrd{,}b_{1}\,b_{2} \dots\ (g),
\end{gather*}
sodaß also das Komma immer hinter dem von $g$ freien Gliede~$b_{0}$ steht.

\begin{Examples}
\emph{Beispiele:} Es ist:
\begin{gather*}
5673 = 3 + 7·10 + 6·10^{2} + 5·10^{3}
  = 3\MathOrd{,}7650\dots
  = 3\MathOrd{,}765\ (10).\\
523\,000 = 0\MathOrd{,}00325\ (10);
\end{gather*}
ferner ist
\[
-3 = 7\MathOrd{,}9999 \dots\ (10),
\]
wie sich aus den Identitäten
\[
-3 = 7 + 10·(-1),\
-1 = 9 + 10·(-1),\ \dots\
-1 = 9 + 10·(-1)
\]
\Pg{53} ergibt, aus denen folgt:
\[
-3 = 7 + 10·9 + 10^{2}·9 + \dots  + 10^{\rho}·9 + 10^{\rho+1}·(-1).
\]
Ebenso bestätigt man leicht die Richtigkeit der folgenden Gleichungen:
\begin{align*}
\tfrac{2}{3}   &= 4\MathOrd{,}333\dots                     \ (10).\\
\tfrac{172}{5} &= \tfrac{344}{10} = 44\MathOrd{,}3         \ (10).\\
-\tfrac{7}{5}  &= -\tfrac{14}{10} = 68\MathOrd{,}999\dots  \ (10).\\
-\tfrac{5}{12} &= -\tfrac{15}{36} = 335\MathOrd{,}555\dots \ (6).\\
\tfrac{3}{8}   &= 1\MathOrd{,}\overline{30}\,30\,30\dots   \ (5).\\
216 &= 1\MathOrd{,}331                                     \ (5).\\
-\tfrac{4}{7}  &= \overline{3,02\,142}\,302\,142\dots      \ (5);
\end{align*}
die letzte Gleichung folgt \zB\ aus den Relationen:
\begin{gather*}
-\tfrac{4}{7} = 3 + 5·(-\tfrac{5}{7}),\quad
-\tfrac{5}{7} = 0 + 5·(-\tfrac{1}{7}),\quad
-\tfrac{1}{7} = 2 + 5(-\tfrac{3}{7}),\\
-\tfrac{3}{7} = 1 + 5(-\tfrac{2}{7}),\quad
-\tfrac{2}{7} = 4 + 5(-\tfrac{6}{7}),\quad
-\tfrac{6}{7} = 2 + 5(-\tfrac{4}{7}),\\
-\tfrac{4}{7} = 3 + 5(-\tfrac{5}{7}) \quad\text{usw.}
\end{gather*}
\end{Examples}

Die nämliche Zahl wird in bezug auf verschiedene Grundzahlen gänzlich verschiedene Entwicklungen besitzen, wie folgende Beispiele im Vergleich zu den beiden zuletzt gegebenen lehren:
\begin{align*}
216 &= 0\MathOrd{,}0011011                                 \ (2).\\
-\tfrac{4}{7} &= \overline{2\MathOrd{,}01021}\,201021\dots \ (3).
\end{align*}

Bei der pentadischen Entwicklung von $\dfrac{3}{8}$ und der pentadischen sowie der triadischen Entwicklung von $-\dfrac{4}{7}$ soll der wagerechte Strich andeuten, daß die aus den betreffenden Ziffern gebildete Periode sich immer wiederholt.

Ich habe schon auf \Seite{42} bei der Ableitung der Gleichung~\Eq{(3)} darauf aufmerksam gemacht, daß man bei der Division von $A$ durch $g$ statt des kleinsten nicht negativen absolut ganzen Restes~$a_{0}$, welchem $A$ modulo~$g$ kongruent ist, auch irgendeine zu $a_{0}$ kongruente Zahl~$\bar{a}_{0}$ als Divisionsrest wählen kann. Tut man dies, so ergeben sich statt der Gleichungen \Eq{(1)}~und~\Eq{(1^{a})} \aSeite{49} die allgemeineren \Pg{54}
\[
A = \bar{a}_{0} + g\bar{A}_{1},\quad
\bar{A}_{1} = \bar{a}_{1} + g\bar{A}_{2},\ \dots,
\]
und durch dieselben Schlüsse wie \aaO\ erhält man eine \emph{allgemeinere $g$-\Example{28}adische Darstellung von~$A$}, die sich, falls $A$ modulo~$g$ ganz ist, folgendermaßen schreiben läßt:
\[
\Tag{(7)}
A = \bar{a}_{0} + \bar{a}_{1}g + \bar{a}_{2}g^{2} + \dots + \bar{a}_{\rho}g^{\rho} + \bar{A}_{\rho+1} g^{\rho+1},
\]
wo auch jetzt die Koeffizienten~$\bar{a}_{i}$ modulo~$g$ ganz sind, aber nicht der Reihe $0$,~$1$,~\dots~$g - 1$ anzugehören brauchen. Auch jetzt besteht für jede noch so hohe Potenz von $g$ eine Kongruenz:
\[
\Tag{(7^{a})}
A \equiv \bar{a}_{0} + \bar{a}_{1}g + \dots + \bar{a}_{\rho} g^{\rho} \ (\mod.~g^{\rho+1}).
\]
Wir wollen daher hier ebenfalls $A$ der ins Unendliche verlängert gedachten $g$-adischen Reihe gleichsetzen; die Gleichung
\[
A = \bar{a}_{0} + \bar{a}_{1} g + \bar{a}_{2} g^{2} + \dots \ (g)
\]
soll also wieder besagen, daß sich $A$ von dem Aggregat der $\rho + 1$ ersten Glieder der rechtsstehenden Reihe um ein Restglied $\bar{A}_{\rho+1} g^{\rho+1}$ unterscheidet, welches für genügend großes $\rho$ durch eine vorgegebene beliebig hohe Potenz von $g$ stets noch teilbar ist. Eine solche Reihe, die wir auch hier in der abgekürzten Form
\[
\Tag{(7^{b})}
A = \bar{a}_{0}\MathOrd{,}\bar{a}_{1}\,\bar{a}_{2} \dots \ (g)
\]
schreiben, wollen wir eine \so{nicht reduzierte $g$-adische Reihe für~$A$} oder eine \so{nicht reduzierte $g$-adische Entwicklung von~$A$} nennen, während die bisher behandelte Reihendarstellung, bei der alle Koeffizienten modulo~$g$ reduziert sind, die \so{reduzierte} Darstellung von $A$ heißen soll.

Die zuletzt gegebenen Entwicklungen übertragen sich ersichtlich sofort auch auf die modulo~$g$ gebrochenen Zahlen.

\begin{Definition}
Definition: Ist
\[
A = a_{0} + a_{1}g + \dots + a_{k}g^{k} + \dots
\]
die Darstellung einer beliebigen modulo~$g$ ganzen rationalen Zahl für den Bereich von $g$ in der reduzierten oder auch in einer nicht reduzierten Form, so sollen die rationalen Zahlen
\[
\Tag{(8)}
\begin{gathered}
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1}g,\ \dots \\
A^{(k)} = a_{0} + a_{1}g + \dots + a_{k}g^{k},\ \dots
\end{gathered}
\]
\Pg{55} die \so{\Example{56}Näherungswerte nullter, erster},~\dots\ \Ord{$k$}{-ter} \so{Ordnung} oder kürzer \so{der nullte, erste},~\dots \Ord{$k$}{-te} \so{Näherungswert dieser Entwicklung von~$A$} genannt werden. Daher besteht für jeden \Ord{$k$}{-ten}~Näherungswert $A^{(k)}$ von $A$ die Kongruenz:
\[
\Tag{(9)}
A \equiv A^{(k)} \ (\mod.~g^{k+1}).
\]
Eben diese Näherungswerte sollen auch für jede modulo~$g$ gebrochene Zahl
\[
A = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots
  + \frac{a_{-1}}{g} + a_{0} + a_{1}g + \dots
\]
definiert sein; der einzige Unterschied ist der, daß in diesem Fall auch Näherungswerte negativer Ordnung:
\[
\Tag{(10)}
\begin{gathered}
A^{(-\rho)} = \frac{a_{-\rho}}{g^{\rho}},\quad
A^{(-\rho+1)} = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}},\ \dots \\
A^{(-1)} = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots + \frac{a_{-1}}{g}
\end{gathered}
\]
zu denjenigen nicht negativer Ordnung
\[
\Tag{(10^{a})}
A^{(0)}
  = \frac{a_{-\rho}}{g^{\rho}}
  + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots
  + \frac{a_{-1}}{g} + a_{0} \quad\text{usw.}
\]
hinzutreten. Die Kongruenz~\Eq{(9)} bleibt dann auch für die Werte $k = -\rho$, $k = -(\rho - 1)$,~\dots\ $k = -1$ richtig.
\end{Definition}

\ZB~hat die Zahl $A = 216 = 0\MathOrd{,}0011011\ (2)$ die Näherungswerte
\begin{gather*}
A^{(0)} = A^{(1)} = A^{(2)} =0,\quad
A^{(3)} = 2^{3} = 8,\quad
A^{(4)} = A^{(5)} = 8 + 16 = 24,\\
A^{(6)} = 88,
\end{gather*}
während $A^{(7)}$ und alle weiteren Näherungswerte mit der Zahl $A = 216$ selbst identisch sind. Die Zahl $A = -\dfrac{7}{5} = 68\MathOrd{,}999\dots\ (10)$ besitzt die Näherungswerte
\[
A^{(-1)} = \tfrac{6}{10} = \tfrac{3}{5},\quad
A^{(0)} = \tfrac{3}{5} + 8 = 8\tfrac{3}{5},\quad
A^{(1)} = 98\tfrac{3}{5} \quad\text{usw.;}
\]
wirklich ist~\zB \Pg{56}
\[
98\tfrac{3}{5} \equiv -\tfrac{7}{5} \ (\mod.~10^{2})
\]
weil $98\frac{3}{5} + \frac{7}{5} = 100$ durch $10^{2}$ teilbar ist. Schließlich hat beispielsweise die nichtreduzierte pentadische Darstellung der Null: $A = 0 = 5\MathOrd{,}444\dots\ (5)$ die Näherungswerte
\[
A^{(0)} = 5,\quad
A^{(1)} = 25,\quad
A^{(2)} = 125,\quad
A^{(3)} = 625,\ \dots,
\]
die offenbar durch beliebig hohe Potenzen von $5$ teilbar werden.

\setcounter{footnote}{0}\PaperStart{6}{Viertes Kapitel. Der Ring R(g) der allgemeinen g-adischen Zahlen für eine beliebige Grundzahl g.}
\PartTitle{\Pg{57}Viertes Kapitel.}{Der Ring $R(g)$ der allgemeinen $g$-adischen Zahlen für eine beliebige Grundzahl~$g$.}
\Sect{4-1}{\S~1.}{Definition der allgemeinen $g$-adischen Zahlen.}{§ 1. Definition der allgemeinen g-adischen Zahlen.}

Die bisher durchgeführten Betrachtungen haben gezeigt, daß man jeder rationalen Zahl $A =\dfrac{m}{n}$ eine und bei Verzicht auf ausschließlich reduzierte Darstellungen auch beliebig viele untereinander gleichwertige Reihen $a_{n}g^{n} + a_{n+1}g^{n+1} + \dots$ zuordnen kann, deren Koeffizienten wohldefiniert sind und, soweit man will, berechnet werden können. Diese unendlichen Reihen oder, genauer gesagt, ihre Näherungswerte entsprechend hoher Ordnung geben uns die Möglichkeit, alle Eigenschaften, welche $A$ in bezug auf die Grundzahl~$g$ besitzt, mit jeder gewünschten Genauigkeit zu erkennen. Nun werden wir später sehen, daß wir auch die nicht rationalen, insbesondere die sog.\ algebraischen Zahlen in ihren Beziehungen zur Grundzahl~$g$ in gleicher Weise durch die Näherungswerte jeweils eindeutig bestimmter $g$-adischer Reihen charakterisieren können. Wir wollen daher sogleich an dieser Stelle die \emph{allgemeine Definition der $g$-adischen Zahlen} aufstellen und gleichzeitig nachweisen, daß und wie man mit ihnen, genau wie mit den gewöhnlichen Zahlen rechnen kann, sobald einmal auch für sie die elementaren Rechenoperationen definiert sind.

\begin{Definition}
Definition: Wir wollen von jetzt an jede Reihe
\[
\Tag{(1)}
A = a_{\rho} g^{\rho} + a_{\rho+1}g^{\rho+1} + \dots
\]
\Pg{58} mit beliebigen modulo~$g$ ganzen rationalen Koeffizienten $a_{\rho}$,~$a_{\rho+1}$,~\dots\ eine \so{$g$-adische Zahl} nennen, sobald eine Vorschrift gegeben ist, nach der diese Koeffizienten, soweit man will, berechnet werden können. Auch jetzt wollen wir die abgekürzte Schreibweise
\[
\Tag{(1^{a})}
A = 0\MathOrd{,}0 \dots 0\,a_{\rho}\,a_{\rho+1} \dots
\]
benutzen.
\end{Definition}

So sind die Reihen, die wir jeder rationalen Zahl~$\dfrac{m}{n}$ zuordnen konnten, $g$-adische Zahlen.

Ich unterscheide die \so{reduzierten $g$-adischen Zahlen} von den \so{nicht reduzierten}. Bei den ersteren sollen die Koeffizienten~$a_{i}$ stets modulo~$g$ reduzierte Zahlen sein, also der Reihe $0$,~$1$,~\dots~$g - 1$ angehören, während sie bei den letzteren durch beliebige modulo~$g$ ganze rationale Zahlen gebildet werden können. Eine reduzierte Zahl:
\[
A = a_{\rho} g^{\rho} + a_{\rho+1} g^{\rho+1} + \dots
\]
soll \so{ganz} oder \so{gebrochen} heißen, je nachdem sie mit einer nicht negativen oder einer negativen Potenz von $g$ beginnt, je nachdem also $\rho \geqq 0$ oder $\rho < 0$ ist. Die einer rationalen Zahl~$\dfrac{m}{n}$ zugeordnete $g$-adische Zahl ist also ganz oder gebrochen, je nachdem $\dfrac{m}{n}$ selbst modulo~$g$ ganz oder gebrochen ist.

Bricht man die Entwicklung einer \Example{30}ganzen $g$-adischen Zahl $A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots$ hinter dem ersten, zweiten,~\dots\ $(k + 1)$-ten Gliede ab, so erhält man auch hier eine gesetzmäßige Folge von modulo~$g$ ganzen rationalen Zahlen
\[
\Tag{(2)}
\begin{gathered}
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1}g,\ \dots \\
A^{(k)} = a_{0} + a_{1}g + \dots + a_{k}g^{k},\ \dots,
\end{gathered}
\]
die wir wieder den \so{nullten}, \so{ersten},~\dots \Ord{$k$}{-ten}~\so{Näherungswert der $g$-adischen Zahl~$A$} nennen wollen. Beginnt
\[
A = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots
\]
\Pg{59} mit negativen Potenzen von~$g$, so beginnt auch die Reihe der Näherungswerte $A^{(-\rho)}$,~$A^{(-\rho+1)}$,~\dots\ mit solchen von negativer Ordnung, und alle Näherungswerte
\[
A^{(k)} = \frac{a_{-\rho}}{g^{\rho}} + \dots + a_{k} g^{k}
\]
sind modulo~$g$ gebrochene rationale Zahlen, deren Nenner in der normierten Darstellung $g^{\rho}$ ist. Im folgenden werde ich der Einfachheit wegen öfter ganze $g$-adische Zahlen der Betrachtung zugrunde legen, bemerke aber, daß die abgeleiteten Sätze und ihre Beweise für alle $g$-adischen Zahlen gültig sind.

\begin{Definition}
Definition: Zwei $g$-adische Zahlen
\[
A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots a_{k} \dots \quad\text{und}\quad
A' = a_{0}'\MathOrd{,}a_{1}'\,a_{2}' \dots a_{k}' \dots
\]
heißen \so{kongruent modulo~$g^{k+1}$}, wenn ihre \Ord{$k$}{-ten}~Näherungswerte nach der \aSeite{51} gegebenen Definition modulo~$g^{k+1}$ kongruent sind, wenn also gilt:
\[
A^{(k)} \equiv A'^{(k)} \ (\mod.~g^{k+1}),
\]
oder ausgeschrieben
\[
a_{0} + a_{1}g + \dots + a_{k}g^{k}
  \equiv a_{0}' + a_{1}'g + \dots + a_{k}'g^{k} \ (\mod.~g^{k+1}).
\]
\end{Definition}

Aus dieser Kongruenz folgt sofort, daß sicher dann $A \equiv A' \ (\mod.~g^{k+1})$ ist, wenn $A$~und~$A'$ in ihren $k + 1$~ersten Ziffern übereinstimmen. Ferner erkennt man aus der nämlichen Kongruenz unmittelbar, daß sie, falls sie modulo~$g^{k+1}$ erfüllt ist, auch für jede niedrigere Potenz von $g$ als Modul besteht. Endlich sieht man leicht, daß zwei reduzierte $g$-adische Zahlen auch \emph{nur} dann modulo~$g^{k+1}$ kongruent sein können, wenn ihre $k + 1$~ersten Ziffern bezüglich gleich sind. In der Tat, besteht jene Kongruenz, und sind etwa in den beiden Reihen der $k + 1$ Anfangskoeffizienten $a_{i}$ und $a_{i}'$ die beiden ersten voneinander verschiedenen, so kann man zunächst auf beiden Seiten die $i$~ersten Glieder fortlassen; betrachtet man die sich so ergebende Kongruenz nur modulo~$g^{i+1}$ statt modulo~$g^{k+1}$, so erhält man
\[
a_{i}g^{i} \equiv a_{i}' g^{i} \ (\mod.~g^{i+1}),
\]
\dh\ die Differenz $a_{i}' - a_{i}$ muß durch $g$ teilbar sein. Da nach \Pg{60} Voraussetzung $a_{i}$~und~$a_{i}'$ beide modulo~$g$ reduziert sind, so muß dazu wirklich $a_{i} = a_{i}'$ sein.

Auf diese Betrachtungen gründe ich nun die fundamentale \emph{Definition der Gleichheit zweier $g$-adischen Zahlen:}
\begin{Definition}
Zwei $g$-adische Zahlen sollen dann und nur dann \so{gleich} heißen, wenn sie für jede noch so hohe Potenz der Grundzahl~$g$ kongruent sind.
\end{Definition}
Diese Definition erfüllt ersichtlich die an jede Definition einer Gleichheit zu stellenden Anforderungen, da nach ihre jede\Sic{9} Zahl sich selbst gleich ist, ferner aus $A = B$ stets $B = A$ folgt und schließlich die erklärte Gleichheit auch, wie man sagt, \so{transitiv} ist, insofern sich aus $A = B$ und $B = C$ stets $A = C$ ergibt.

Insbesondere sind hiernach zwei \emph{reduzierte} $g$-adische Zahlen dann und nur dann gleich, wenn sie identisch sind; denn für jedes noch so große $k$ müssen ja nach dem zuletzt Bewiesenen ihre $k$~ersten Koeffizienten bezüglich gleich sein, damit die Zahlen selbst gleich seien.

Es besteht nun der wichtige Satz:
\begin{Theorem}
Jede $g$-adische Zahl ist einer eindeutig bestimmten reduzierten Zahl gleich.
\end{Theorem}

Sei nämlich
\[
\bar{A} = a_{0} + a_{1}g + \dots + a_{k-1}g^{k-1}
  + \bar{a}_{k}g^{k} + \bar{a}_{k+1}g^{k+1} + \dots
\]
beliebig gegeben; $\bar{a}_{k}$~sei die erste Ziffer, die noch nicht reduziert ist. Dann ist nach \Seite{42} Mitte $\bar{a}_{k}$ einer eindeutig bestimmten Zahl~$a_{k}$ aus der Reihe $0$,~$1$,~\dots~$g - 1$ modulo~$g$ kongruent, \dh\ es besteht eine Gleichung
\[
\bar{a}_{k} = a_{k} + \epsilon_{k+1} g,
\]
wo $\epsilon_{k+1}$ rational und modulo~$g$ ganz ist. Setzt man diesen Wert in die Reihe für $\bar{A}$ ein und vereinigt dabei das Produkt~$\epsilon_{k+1}g^{k+1}$ mit dem Glied $\bar{a}_{k+1}g^{k+1}$, so erhält man die neue $g$-adische Zahl
\[
\bar{A}' = a_{0} + a_{1}g + \dots + a_{k}g^{k}
  + (\bar{a}_{k+1} + \epsilon_{k+1}) g^{k+1} + \dots,
\]
die nach unserer Definition gleich $\bar{A}$ ist, weil alle ihre Näherungswerte \Pg{61} bezüglich denen von $\bar{A}$ kongruent sind. Da aber $A'\Sic{10}$ ein reduziertes Glied mehr als $A\Sic{11}$ besitzt, so ergibt sich, da das Verfahren in gleicher Weise beliebig weit fortgesetzt werden kann, in der Tat die Existenz einer reduzierten Zahl, die gleich $\bar{A}$ ist. Mehr als \emph{einer} reduzierten Zahl kann $A\Sic{12}$ aber nicht gleich sein; denn zwei solche reduzierte Zahlen müßten ja auch untereinander gleich sein, und dies ist, wie wir wissen, nur dann möglich, wenn sie in allen ihren Ziffern einzeln übereinstimmen.

Das angegebene Verfahren, durch welches eine nicht reduzierte Zahl in die ihr gleiche reduzierte übergeführt wird, ist praktisch außerordentlich einfach durchzuführen; man erhält der Reihe nach die Gleichungen
\[
\Tag{(3)}
\begin{alignedat}{2}
                 \bar{a}_{k}   &= a_{k}   &&+ \epsilon_{k+1}g \\
\epsilon_{k+1} + \bar{a}_{k+1} &= a_{k+1} &&+ \epsilon_{k+2}g \\
\epsilon_{k+2} + \bar{a}_{k+2} &= a_{k+2} &&+ \epsilon_{k+3}g \quad\text{usw.,}
\end{alignedat}
\]
aus denen sich sukzessive die Koeffizienten $a_{k+1}$,~$a_{k+2}$,~\dots\ der reduzierten Zahl bestimmen, für welche die Gleichung besteht:
\[
a_{0}\MathOrd{,}a_{1}\,a_{2} \dots a_{k-1}\,\bar{a}_{k}\,\bar{a}_{k+1}\,\bar{a}_{k+2} \dots =
a_{0}\MathOrd{,}a_{1}\,a_{2} \dots a_{k-1}\,a_{k}\,a_{k+1}\,a_{k+2} \dots.
\]

Auf Grund der soeben gewonnenen Ergebnisse wollen wir die Definition der ganzen und der gebrochenen $g$-adischen Zahlen so erweitern, daß sie auch für die nicht reduzierten Zahlen gilt:
\begin{Definition}
Eine $g$-adische Zahl heißt \so{ganz} oder \so{gebrochen}, je nachdem die ihr gleiche reduzierte ganz oder gebrochen ist.
\end{Definition}

Jede nicht reduzierte $g$-adische Zahl~$A$ kann durch das soeben angegebene Verfahren so umgeformt werden, daß ihr Anfangsglied eine modulo~$g$ reduzierte Zahl ist.  Da sich dieses bei der weiteren Reduktion nicht mehr ändert, so entscheidet dieses allein darüber, ob $A$ ganz oder gebrochen ist.  Wir können also auch die nicht reduzierten Zahlen~$A$ von vornherein so gegeben denken, daß ihr Anfangsglied modulo $g$ reduziert ist.

\begin{Examples}
\emph{Beispiele} für die Verwandlung von beliebigen $g$-adischen Zahlen in reduzierte: \Pg{62}
\begin{gather*}
8\MathOrd{,}30976
  = 3\MathOrd{,}40976
  = 3\MathOrd{,}40486
  = 3\MathOrd{,}40437
  = 3\MathOrd{,}404321 \ (5). \\
75\MathOrd{,}8295 = 10\MathOrd{,}33301 \ (6). \\
1\MathOrd{,}\,2\,3\,4\,5\,6\,7\,8\,9\,10\,11\,12\,13 \dots
  = 1\MathOrd{,}\overline{2\,3\,4\,0}\,2\,3\,4\,0\,2\,3\,4\,0 \dots \ (5). \\
g\MathOrd{,}g{-}1\ g{-}1\ g{-}1 \dots
  = 0\MathOrd{,}00 \dots 0\,g\,g{-}1\ g{-}1 \dots
  = 0 \ (g). \\
g\MathOrd{,}2g{-}1\ 3g{-}2\ 4g{-}3 \dots = 0 \ (g). \\
g^{2}\MathOrd{,}2g^{2}{-}2g\ 3g^{2}{-}4g{+}1\ 4g^{2}{-}6g{+}2 \dots = 0 \ (g).
\end{gather*}
\end{Examples}
Gleich an dieser Stelle möchte ich darauf hinweisen, wie wichtig es ist, die wenigen einfachen Regeln für das Rechnen mit $g$-adischen Zahlen an möglichst vielen selbstgewählten Beispielen einzuüben. Besonders mag noch einmal die für jede Zahl bestehende Gleichung ausdrücklich hervorgehoben werden:
\[
a_{0}\MathOrd{,}\dots a_{i}\,a_{i+1} \dots
  = a_{0}\MathOrd{,}\dots a_{i}{+}g\ a_{i+1}{-}1 \dots,
\]
welche bei anderer Bezeichnung der Koeffizienten auch so geschrieben werden kann:
\[
b_{0}\MathOrd{,}\dots b_{i}{-}g\ b_{i+1}{+}1 \dots
  = b_{0}\MathOrd{,}\dots b_{i}\,b_{i+1} \dots.
\]
Aus diesen zwei Identitäten können die beiden folgenden, bei allen Reduktionen immer wieder angewandten Sätze abgelesen werden:
\begin{Theorem}
Jede $g$-adische Zahl bleibt ungeändert, wenn man von irgendeiner ihrer Ziffern eine Einheit borgt und dafür die nächstvorhergehende Ziffer um $g$~Einheiten vermehrt. Jede $g$-adische Zahl bleibt ungeändert, wenn man eine ihrer Ziffern um $g$~Einheiten vermindert und dafür die nächstfolgende um eine Einheit vermehrt.
\end{Theorem}

Auch nach der hier gegebenen Definition der Gleichheit zweier $g$-adischen Zahlen ist jede \so{rationale} Zahl~$A$ der ihr in~\Eq{(4)} \aSeite{51} zugeordneten Reihe $a_{n} g^{n} + a_{n+1} g^{n+1} + \dots$ gleich; denn ihre Näherungswerte genügend hoher Ordnung sind den Näherungswerten von~$A$, die ja alle gleich $A$ selbst sind, für jede noch so hohe Potenz von $g$ als Modul kongruent.

Wir wollen endlich noch die vorher gegebene Definition der $g$-adischen Zahlen in der Weise erweitern, daß wir von jetzt an auch jede unendliche Reihe:
\[
A = A_{0} + A_{1}g + A_{2}g^{2} + \dots
\]
\Pg{63} eine \so{$g$-adische Zahl} nennen wollen, deren Koeffizienten $A_{0}$,~$A_{1}$,~\dots\ selber ganze \emph{$g$-adische Zahlen} sind, wenn nur wieder eine Vorschrift gegeben ist, nach der diese Koeffizienten~$A_{i}$, soweit man will, berechnet werden können. Auch für diese Zahlen, können wir die Definition ihrer Näherungswerte
\[
A^{(0)} = A_{0},\quad
A^{(1)} = A_{0} + A_{1}g,\ \dots
\]
ungeändert beibehalten und auch wieder zwei solche Zahlen $A$~und~$A'$ \so{modulo~$p^{k+1}\Sic{13}$ kongruent} nennen, wenn ihre \Ord{$k$}{-ten}~Näherungswerte modulo~$p^{k+1}\Sic{14}$ kongruent sind. Nennen wir also auch jetzt zwei solche Zahlen \so{für den Bereich von $g$ gleich}, wenn sie für jede noch so hohe Potenz von $g$ als Modul kongruent sind, so erkennt man, daß durch diese Erweiterung der Definition einer $g$-adischen Zahl der Bereich dieser Zahlen nicht vergrößert worden ist, daß nämlich auch jede von diesen allgemeineren $g$-adischen Zahlen einer einzigen reduzierten Zahl $a_{0}$,~$a_{1}\,a_{2} \dots$\ für den Bereich von $g$ gleich ist. In der Tat gilt ja auch für jede $g$-adische Zahl $A_{0}$,~$A_{1}$, $A_{2}$,~\dots, welche in den Koeffizienten von $A$ auftritt, \zB\ für~$A_{0}$, stets eine Gleichung von der Form:
\[
A_{0} = a_{0} + g\epsilon_{1},
\]
wo $a_{0}$ eine Zahl der Reihe $0$,~$1$,~\dots~$g - 1$ bedeutet, und wo $\epsilon_{1}$~wieder eine ganze $g$-adische Zahl ist. Wendet man also genau das auf \Seite{60} auseinandergesetzte Verfahren auf diese Zahlen an, so erhält man auch hier eine Reihe von Gleichungen:
\[
A = A_{0}\MathOrd{,}A_{1}\, A_{2} \dots
  = a_{0}\MathOrd{,}A_{1}{+}\epsilon_{1}\ A_{2} \dots
  = a_{0}\MathOrd{,}a_{1}\,A_{2}{+}\epsilon_{2} \dots,
\]
durch welche $A$ sukzessive in eine eindeutig bestimmte reduzierte Zahl übergeführt wird. Alle bisher über die $g$-adischen Zahlen bewiesenen Sätze bleiben hiernach auch für diese allgemeineren Zahlen gültig.

\Sect{4-2}{\S~2.}{Die Addition und Multiplikation im Bereich der $g$-adischen Zahlen.}{§ 2. Die Addition und Multiplikation im Bereich der g-adischen Zahlen.}

Wir definieren die beiden Verknüpfungsoperationen der Addition und der Multiplikation für die $g$-adischen Zahlen folgendermaßen:
\begin{Theorem}
Sind $A$~und~$B$ zwei beliebige $g$-adische Zahlen, so wollen wir unter ihrer \so{Summe} $A + B$ bzw.\ unter ihrem \so{Produkt}~$AB$ \Pg{64} eine Zahl~$C$ bzw.\ $D$ verstehen, deren Näherungswerte genügend hoher Ordnung für jede noch so hohe Potenz der Grundzahl als Modul der Summe bzw.\ dem Produkt der Näherungswerte von $A$~und~$B$ kongruent sind. Es soll also, eine wie große Zahl~$k'$ immer vorgegeben sein mag, möglich sein, die Zahl~$k$ so groß zu bestimmen, daß für die \Ord{$k$}{-ten} und alle späteren Näherungswerte die folgenden Kongruenzen gelten:
\[
\Tag{(1)}
\begin{alignedat}{2}
C^{(k)} &= (A+B)^{(k)} \equiv A^{(k)} + B^{(k)}\quad &&(\mod.~g^{k'}) \\
D^{(k)} &= (A B)^{(k)} \equiv A^{(k)}   B^{(k)}      &&(\mod.~g^{k'}).
\end{alignedat}
\]
\end{Theorem}

Man erkennt hiernach leicht die Richtigkeit des folgenden Fundamentalsatzes:
\begin{Theorem}
Im Bereich der $g$-adischen Zahlen ist die Addition und die Multiplikation unbeschränkt und eindeutig ausführbar.
\end{Theorem}

Zunächst sieht man sehr leicht, daß sich \emph{eine} den Definitionsbedingungen genügende und unbeschränkt ausführbare Art der Addition und Multiplikation für die $g$-adischen Zahlen sofort angeben läßt: Sind nämlich
\[
A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots \quad\text{und}\quad
B = b_{0}\MathOrd{,}b_{1}\,b_{2} \dots
\]
irgend zwei ganze $g$-adische Zahlen, so bestehen für die Zahlen
\[
\Tag{(2)}
\begin{aligned}
C &= (a_{0} + b_{0}) + (a_{1} + b_{1})g + (a_{2} + b_{2})g^{2} + \dots \\
D &= a_{0}b_{0} + (a_{0}b_{1} + a_{1}b_{0})g + (a_{0}b_{2} + a_{1}b_{1} + a_{2}b_{0})g^{2} + \dots
\end{aligned}
\]
für jeden noch so hohen Wert von $k$ offenbar die Beziehungen:
\[
\MarginTag[0.5\baselineskip]{(3)}
\begin{aligned}
C^{(k)} &= (a_{0} + b_{0}) + (a_{1} + b_{1})g + \dots + (a_{k} + b_{k})g^{k} \\
  &= (a_{0} + a_{1}g + \dots + a_{k}g^{k})
   + (b_{0} + b_{1}g + \dots + b_{k}g^{k}) \\
  &= A^{(k)} + B^{(k)} \\
D^{(k)} &= a_{0}b_{0} + (a_{0}b_{1} + a_{1}b_{0})g + \dots
  + (a_{0}b_{k} + a_{1}b_{k-1} + \dots + a_{k}b_{0})g^{k} \\
  &\equiv (a_{0} + a_{1}g + \dots + a_{k}g^{k})
         (b_{0} + b_{1}g + \dots + b_{k}g^{k}) \\
  &= A^{(k)}B^{(k)} \ (\mod.~g^{k+1}).
\end{aligned}
\]
$C$ und $D$ genügen also sicher den an die Summe und das Produkt gestellten Anforderungen, \dh\ es ist:
\[
\Tag{(4)}
C = A + B, \quad D = AB \ (g).
\]

Durch die Kongruenzen~\Eq{(1)} sind ferner die Näherungswerte $C^{(k)}$ und $D^{(k)}$ von $A + B$ und~$AB$ für genügend große Werte von $k$ für \Pg{65} jede noch so hohe Potenz von $g$ als Modul bestimmt, und hieraus allein folgt, daß die soeben definierten Operationen der Addition und Multiplikation nicht bloß unbeschränkt, sondern auch eindeutig sind. In der Tat muß nämlich jede Zahl~$C'$ bzw.\ $D'$, welche nach dieser Definition ebenfalls gleich $A + B$ oder $AB$ ist, gleich $C$ bzw.\ $D$ sein, da ja ihre Näherungswerte genügend hoher Ordnung für jede noch so hohe Potenz von $g$ als Modul denen von $C$ bzw.\ von $D$ kongruent sind. Ebenso folgt aus derselben Überlegung, daß die beiden Fundamentalsätze "`Gleiches zu Gleichem addiert (bzw.\ mit Gleichem multipliziert) gibt Gleiches"' im Bereiche der $g$-adischen Zahlen gültig bleiben.

Sind $A$~und~$B$ gebrochene $g$-adische Zahlen, ist also \zB\
\[
\Tag{(5)}
\begin{alignedat}{4}
A &= \frac{a_{-2}}{g^{2}} &&+ \frac{a_{-1}}{g} &&+ a_{0} &&+ \dots\ (g), \\
B &= \frac{b_{-2}}{g^{2}} &&+ \frac{b_{-1}}{g} &&+ b_{0} &&+ \dots\ (g),
\end{alignedat}
\]
so gelten für die entsprechend wie vorhin gebildeten Zahlen
\[
\MarginTag[0.5\baselineskip]{(6)}
\begin{gathered}
C = \frac{a_{-2} + b_{-2}}{g^{2}}
  + \frac{a_{-1} + b_{-1}}{g}
  + (a_{0} + b_{0}) + (a_{1} + b_{1})g + \dots \\
D = \frac{a_{-2}b_{-2}}{g^{4}}
  + \frac{a_{-2}b_{-1} + a_{-1}b_{-2}}{g^{3}}
  + \frac{a_{-2}b_{0} + a_{-1}b_{-1} + a_{0}b_{-2}}{g^{2}} + \dots
\end{gathered}
\]
offenbar bei jedem noch so hohen Werte von $k$ die Kongruenzen bzw.\ Gleichungen:
\[
\MarginTag[-0.5\baselineskip]{(7)}
\begin{gathered}
C^{(k)} = A^{(k)} + B^{(k)} \\
D^{(k)} = \frac{a_{-2}b_{-2}}{g^{4}} + \dots
  + (a_{-2}b_{k+2} + a_{-1}b_{k+1} + a_{0}b_{k} + \dots + a_{k+2}b_{-2})g^{k} \\
  \equiv \left(\frac{a_{-2}}{g^{2}} + \dots + a_{k}g^{k}\right)
         \left(\frac{b_{-2}}{g^{2}} + \dots + b_{k}g^{k}\right)
  = A^{(k)}B^{(k)} \ (\mod.~g^{k-1});
\end{gathered}
\]
denn in der letzten Relation sind offenbar diejenigen Glieder, welche mit Potenzen~$g^{l}$ von $g$ multipliziert sind, deren Exponent~$l$ kleiner als $k - 1$ ist, auf beiden Seiten identisch, während die höheren Potenzen von $g$ modulo~$g^{k-1}$ fortgelassen werden können. Da aber auch im letzten Fall der Exponent $k' = k - 1$ mit $k$ unbegrenzt wächst, so ist auch hier $C = A + B$, $D = A·B$. \Pg{66}

Man erkennt, daß die Addition und die Multiplikation zweier $g$-adischen Zahlen völlig der Ausführung derselben Operationen für zwei Dezimalbrüche (und übrigens auch für zwei systematische Brüche mit einer von $10$ verschiedenen Grundzahl) entspricht; denn ist
\[
\Tag{(8)}
\begin{alignedat}{4}
\alpha &= a_{0} &&+ a_{1} · 10^{-1} &&+ a_{2} · 10^{-2} &&+ \dots, \\
\beta  &= b_{0} &&+ b_{1} · 10^{-1} &&+ b_{2} · 10^{-2} &&+ \dots,
\end{alignedat}
\]
so ist ja
\[
\Tag{(9)}
\begin{aligned}
\alpha + \beta
  &= (a_{0} + b_{0}) + (a_{1} + b_{1})·10^{-1} + (a_{2} + b_{2})·10^{-2} + \dots, \\
\alpha·\beta
  &= \begin{aligned}[t]
    a_{0}b_{0} &+ (a_{0}b_{1} + a_{1}b_{0})·10^{-1} \\
    &+ (a_{0}b_{2} + a_{1}b_{1} + a_{2}b_{0})10^{-2} + \dots.
  \end{aligned}
\end{aligned}
\]

Will man aber die Summe oder das Produkt, nachdem man eine solche nicht reduzierte Darstellung gewonnen hat, auf die \emph{reduzierte} Form bringen, so muß man bei den $g$-adischen Zahlen von dem ersten Gliede \emph{links} anfangen und nach~\Eq{(3)} auf \Seite{61} sukzessive dieses, dann das zweite, das dritte usw.\ reduzieren, während bekanntlich bei den Dezimalbrüchen die Reduktion gerade umgekehrt bei dem äußersten noch berücksichtigten Gliede \emph{rechts} begonnen und in der Richtung von rechts nach links fortgeführt wird.

\begin{Examples}
\emph{Beispiele:}
\begin{gather*}
\begin{gathered}
\begin{array}{c@{\,}l}
  & 2\MathOrd{,}3102114 \\
+ & 3\MathOrd{,}141202132 \\
\cline{2-2}\Strut
  & 5\MathOrd{,}451413532\\
= & 0\MathOrd{,}012413042
\end{array}
\quad(5)
\end{gathered}
\qquad\qquad
\begin{gathered}
\begin{array}{c@{\,}l}
  &35\MathOrd{,}213024 \\
+ &\Z0\MathOrd{,}0251535 \\
  &\PadTo{00\MathOrd{,}025}{}\SmDigit{1}\Z\SmDigit{1}\SmDigit{1}\SmDigit{1} \\
\cline{2-2}\Strut
  &35\MathOrd{,}23221201
\end{array}
\quad(6)
\end{gathered} \\
\begin{array}{l}
1\MathOrd{,}314 · 0\MathOrd{,}2103 \\
\hline\Strut
\PadTo{1\MathOrd{,}{}}{}2628 \\
\PadTo{1\MathOrd{,}3}{}1314 \\
\PadTo{1\MathOrd{,}314}{}393\,12 \\
\PadTo{1\MathOrd{,}31}{}
  \SmDigit{1}\SmDigit{1}\SmDigit{2}\SmDigit{3}\,\Z\SmDigit{1}\SmDigit{2} \\
\hline\Strut 0\MathOrd{,}221301\,\Z32
\end{array}
\quad (5).
\end{gather*}
\end{Examples}

Im ersten Beispiel wurde die Summe zuerst in der nicht reduzierten Form hingeschrieben und dann erst in die reduzierte übergeführt; im zweiten wurde sie ganz analog der Addition von Dezimalbrüchen gleich in der reduzierten Form geschrieben, indem die bei der Addition der Kolonnen sich ergebenden Multipla von $g$ \Pg{67} gleich auf die nach rechts benachbarten Stellen übergeführt wurden. Ebenso wurde im dritten Beispiele bei Ausführung der Multiplikation verfahren.

Sind speziell $A$~und~$B$\; $g$-adische Darstellungen von zwei \emph{rationalen} Zahlen $\bar{A}$~und~$\bar{B}$, so sind die hier definierten $g$-adischen Zahlen $A + B$ und~$AB$ für den Bereich von $g$ gleich der Summe und dem Produkt jener rationalen Zahlen, da ihre Näherungswerte genügend hoher Ordnung~$k$ für jede noch so hohe Potenz von $g$ als Modul zu $\bar{A}^{(k)} + \bar{B}^{(k)}$ und $\bar{A}^{(k)}\bar{B}^{(k)}$ kongruent sind. \ZB~hatten wir auf \Seite{53}
\[
-3 = 7\MathOrd{,}999\dots\ (10) \quad\text{und}\quad
\tfrac{2}{3} = 4\MathOrd{,}333\dots\ (10),
\]
woraus man erhält:
\[
\begin{gathered}
  \begin{gathered}
    \begin{array}{c@{\,}l@{\,}l}
        &7\MathOrd{,}999&\dots \\
      + &4\MathOrd{,}333&\dots \\
      \cline{2-2}\Strut
        &1\MathOrd{,}333&\dots
    \end{array}
    \ (10)
  \end{gathered}
  \quad\text{und}\quad
  \\
  \rule{0pt}{3\baselineskip}
\end{gathered}
\begin{gathered}
\begin{array}{r@{\,}l}
(7\MathOrd{,}999\dots) & \!\rlap{${}·(4\MathOrd{,}333\dots)$} \\
\hline\Strut
28\MathOrd{,}36\,36\,36&\dots\quad\null \\
             21\,27\,27&\dots \\
                 21\,27&\dots \\
                     21&\dots \\
\SmDigit{2}\,\Z\SmDigit{5}\,\Z\SmDigit{8}& \\
\cline{1-1}\Strut
8\MathOrd{,}\Z\,9\Z\,9\Z\,9&\dots
\end{array}
\quad (10);
\end{gathered}
\]
wirklich ist, wie man sich leicht überzeugt, $1\MathOrd{,}333\dots$ die reduzierte dekadische Entwicklung von $-3 + \frac{2}{3} = -\frac{7}{3}$, $8\MathOrd{,}999\dots$ diejenige von $(-3)·\frac{2}{3} = -2$.

Wir können nun leicht beweisen, daß der Bereich der $g$-adischen Zahlen im Sinne des Kap.~1 §~5 einen Zahlenring bildet, da in ihm die Addition, Subtraktion und Multiplikation unbeschränkt und eindeutig ausführbar ist.

Man bemerkt zunächst, daß der Bereich der $g$-adischen Zahlen in den Elementen $0$~und~$1$ je ein Einheitselement für die Addition und die Multiplikation besitzt; in der Tat ist für jede $g$-adische Zahl~$A$
\[
A + 0 = A \ (g), \quad A·1 = A \ (g).
\]

Nunmehr folgt leicht:
\begin{Theorem}
Für die innerhalb des Bereichs der $g$-adischen Zahlen definierte \Pg{68} Addition und Multiplikation gelten die ersten sechs der zu Beginn des ersten Kapitels aufgestellten Grundgesetze.
\end{Theorem}

Daß für beide Operationen das kommutative und das \Example{7}assoziative Gesetz gilt, und daß auch das distributive Gesetz
\[
A(B + C) = AB + AC
\]
erfüllt ist, folgt ja unmittelbar aus der Definition der Addition und der Multiplikation in Verbindung mit der Tatsache, daß die Kongruenzen für eine beliebige Potenz von $g$ als Modul jene Gesetze befriedigen.

Aber auch die Gültigkeit des sechsten Gesetzes von der unbeschränkten und eindeutigen Subtraktion im Bereich der $g$-adischen Zahlen kann jetzt leicht bewiesen werden. Sind nämlich
\[
A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots \quad\text{und}\quad
B = b_{0}\MathOrd{,}b_{1}\,b_{2} \dots
\]
zwei beliebige, der Kürze halber als ganz angenommene $g$-adische Zahlen, so gibt es zunächst sicher stets überhaupt eine Zahl
\[
\Tag{(10)}
X = (b_{0} - a_{0}) + (b_{1} - a_{1})g + (b_{2} - a_{2})g^{2} + \dots,
\]
welche der Bedingung
\[
\Tag{(11)}
A + X = B
\]
genügt und die daher durch $B - A$ bezeichnet und die \so{Differenz} von $B$~und~$A$ genannt werde. Speziell ist für $B = 0$:
\[
X = -A = -a_{0} - a_{1}g - a_{2}g^{2} - \dots
\]
eine $g$-adische Zahl, für die $A + (-A) = 0$ ist. Hieraus schließt man aber leicht, daß die durch~\Eq{(11)} definierte Zahl~$X$ eindeutig bestimmt ist. Genügen nämlich $X$~und~$X'$ beide der Gleichung~\Eq{(11)}, so folgt
\[
A + X = A + X'
\]
oder nach Addition von $A' = -A$ auf beiden Seiten:
\begin{gather*}
(A' + A) + X = (A' + A) + X', \quad\text{\dh}\\
X = X', \quad\text{\wzbw.}
\end{gather*}

\Pg{69} Für die rechnerische Ausführung der Subtraktion sei bemerkt, daß oft die Hinzufügung einer nichtreduzierten Darstellung der Null, \zB\ $0\MathOrd{,}00\dots 0\,g\,g{-}1\ g{-}1 \dots\ (g)$, zum Minuendus nützlich oder nötig ist. \ZB~ist
\[
\begin{gathered}
  \begin{gathered}
    \begin{array}{c@{\,}l}
          &4\MathOrd{,}35452 \\
        - &0\MathOrd{,}2531  \\
        \cline{2-2}\Strut
          &4\MathOrd{,}10142
    \end{array}
    \quad(6)
  \end{gathered}
  \\
  \rule{0pt}{\baselineskip}
\end{gathered}
\qquad\qquad
\begin{gathered}
\begin{array}{c@{\,}ll}
  &\SmDigit{0}\MathOrd{,}\SmDigit{0}\SmDigit{5}\SmDigit{4}
                         \SmDigit{4}\SmDigit{4}\SmDigit{4}
                         \SmDigit{4}\SmDigit{4}\SmDigit{4}
                         \SmDigit{4}\SmDigit{4}&\SmDigit{4}\dots \\
  &2\MathOrd{,}123102114 \\
- &0\MathOrd{,}03141202132 \\
\cline{2-2}
= &2\MathOrd{,}14613453712&44 \dots\Strut \\
= &2\MathOrd{,}14123404222&44 \dots
\end{array}
\quad(5).
\end{gathered}
\]

Bei der ersten Aufgabe kann die von links nach rechts auszuführende Subtraktion der einzelnen entsprechenden Ziffern direkt ausgeführt werden; bei der zweiten ist dies schon bei der dritten Ziffer nicht möglich. Wir addieren daher vorher zum Minuendus die darüber geschriebene Zahl $0\MathOrd{,}0544\dots$, welche ja gleich Null ist, und können nun für jede Ziffer die Subtraktion ausführen; der so sich ergebende Ausdruck für die Differenz erscheint aber im allgemeinen in nicht reduzierter Form und ist dann erst in die reduzierte Form überzuführen.

\setcounter{footnote}{0}\PaperStart{7}{Fünftes Kapitel. Die Zerlegung des Ringes aller g-adischen Zahlen in seine einfachsten Bestandteile.}
\PartTitle{\Pg{70}Fünftes Kapitel.}{Die Zerlegung des Ringes aller $g$-adischen Zahlen in seine einfachsten Bestandteile.}
\Sect{5-1}{\S~1.}{Inhalt und Ziel der Untersuchung.}{§ 1. Inhalt und Ziel der Untersuchung.}

Bis jetzt wurde die beliebig angenommene Grundzahl~$g$ bei der ganzen Untersuchung festgehalten. Wir werden aber sehen, daß sich die systematische Untersuchung der Eigenschaften aller $g$-adischen Zahlen wesentlich vereinfacht, wenn wir dieselben Zahlen in einem alsbald näher zu definierenden Sinn für den Bereich gewisser Grundzahlen, die Teiler von $g$ sind, untersuchen.

Ist nämlich
\[
g = PQ
\]
irgend eine Zerlegung der Grundzahl~$g$ in zwei Faktoren, so können wir jeder $g$-adischen Zahl, \dh\ jeder Zahl des Ringes~$R(g)$
\[
A_{g} = a_{0} + a_{1}g + a_{2}g^{2} + \dots
  = a_{0} + a_{1}(PQ) + a_{2}(PQ)^{2} + \dots
\]
je eine eindeutig bestimmte Zahl
\begin{alignat*}{3}
\bar{A}_{P} &= a_{0} + (a_{1}Q)P &&+ (a_{2}Q^{2})P^{2} &&+ \dots \ (P)\\
\bar{A}_{Q} &= a_{0} + (a_{1}P)Q &&+ (a_{2}P^{2})Q^{2} &&+ \dots \ (Q)
\end{alignat*}
der beiden Ringe $R(P)$ und $R(Q)$ zuordnen, welche wir als \so{die Werte von $A_{g}$ für den Bereich von $P$ und für den Bereich von~$Q$} bezeichnen wollen. Sind ferner die beiden Faktoren $P$~und~$Q$ teilerfremd, so werden wir in diesem Kapitel zeigen, daß auch umgekehrt zu jedem System $(\bar{A}_{P}, \bar{A}_{Q})$ von zwei beliebig \Pg{71} angenommenen $P$-adischen und $Q$-adischen Zahlen eine einzige $g$-adische Zahl~$A_{g}$ gehört, deren Werte für den Bereich von~$P$ und von~$Q$ bzw.\ gleich $\bar{A}_{P}$ und $\bar{A}_{Q}$ sind. Aus diesem Grunde können wir jede Zahl~$A_{g}$ folgendermaßen bezeichnen:
\[
A_{g} = (\bar{A}_{P}, \bar{A}_{Q}).
\]

Sind dann
\[
A_{g} = (\bar{A}_{P}, \bar{A}_{Q}), \quad
B_{g} = (\bar{B}_{P}, \bar{B}_{Q})
\]
irgendwelche in dieser Form bezeichnete $g$-adische Zahlen, so können und werden wir ohne jede Rechnung zeigen, daß für ihre Summen und ihr Produkt\Sic{15} die beiden Gleichungen bestehen:
\begin{align*}
A_{g} + B_{g} &= (\bar{A}_{P} + \bar{B}_{P}, \bar{A}_{Q} + \bar{B}_{Q})\\
A_{g}   B_{g} &= (\bar{A}_{P}   \bar{B}_{P}, \bar{A}_{Q}   \bar{B}_{Q}).
\end{align*}

Also ist der Ring~$R(g)$ in genau derselben Weise aus den beiden Ringen $R(P)$ und $R(Q)$ komponiert, wie dies für den aus den Körpern $K$~und~$K'$ komponierten Ring~$R(K, K')$ \aSeite{14} flgde.\ der Fall war. Hieraus folgt, daß man, anstatt den Ring~$R(g)$ zu untersuchen, die beiden einfacheren Ringe $R(P)$ und $R(Q)$ betrachten kann, deren Grundzahlen \Example{41}komplementäre teilerfremde Divisoren von $g$ sind. Dieselbe Zerlegung kann man weiter auf die neuen Zahlringe $R(P)$ und $R(Q)$ anwenden und damit so lange fortfahren, bis die Grundzahlen aller so sich ergebenden Zahlringe Primzahlpotenzen~$p^{s}$ geworden sind. Von diesen einfachsten Zahlringen $R(p^{s})$ werde ich endlich zeigen, daß in ihnen nicht bloß die Addition, Subtraktion und Multiplikation, sondern auch die Division unbeschränkt und eindeutig ausführbar ist; diese sind also Zahlkörper, in welchen alle vier elementaren Rechenoperationen ausgeführt werden können; und so läßt sich die Frage nach den Eigenschaften aller Zahlringe von $g$-adischen Zahlen vollständig ersetzen durch die Betrachtung gewisser Zahlkörper, welche keine prinzipiellen Schwierigkeiten darbietet. So reduziert sich \zB\ die Theorie der hexadischen Zahlen
\[
A_{6} = a_{0} + a_{1}·6 + a_{2}·6^{2} + \dots
\]
auf diejenige der dyadischen und der triadischen Zahlen \Pg{72}
\begin{align*}
\bar{B}_{2} &= b_{0} + b_{1}·2 + b_{2}·2^{2} + \dots
\intertext{und}
\bar{C}_{3} &= c_{0} + c_{1}·3 + c_{2}·3^{2} + \dots.
\end{align*}

So ist \zB\ die hexadische Zahl $1\MathOrd{,}50321$ eindeutig bestimmt durch ihren dyadischen Wert $1\MathOrd{,}1100100110101$ und ihren triadischen Wert $1\MathOrd{,}10110021$, was wir durch die Gleichung ausdrücken:
\[
1\MathOrd{,}50321_{6}
  = (1\MathOrd{,}1100100110101_{2},\ 1\MathOrd{,}10110021_{3}).
\]

Ebenso bestehen für die beiden dekadischen Zahlen
\[
5\MathOrd{,}213023\dots_{10} \quad\text{und}\quad 2\MathOrd{,}110100\dots_{10}
\]
die beiden Gleichungen
\begin{align*}
5\MathOrd{,}213023\dots_{10}
  &= (1\MathOrd{,}010110\dots_{2},\ 0\MathOrd{,}000000\dots_{5})\\
2\MathOrd{,}110100\dots_{10}
  &= (0\MathOrd{,}000000\dots_{2},\ 2\MathOrd{,}240130\dots_{5}).
\end{align*}

\Sect{5-2}{\S~2.}{Die Beziehungen zwischen $g$-adischen Zahlen mit verschiedener Grundzahl.}{§ 2. Die Beziehungen zwischen g-adischen Zahlen mit verschiedener Grundzahl.}

Der soeben angedeuteten Reduktion unserer Aufgabe schicke ich zunächst einige fast selbstverständliche Bemerkungen über die Beziehungen $g$-adischer Zahlen mit verschiedener Grundzahl voraus.

Ist
\[
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots
\]
eine beliebige, nur der Einfachheit wegen als ganz angenommene $g$-adische Zahl, und sind
\[
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1}g,\ \dots
\]
ihre sukzessiven Näherungswerte, so ist allgemein
\[
A^{(i)} - A^{(i-1)} = a_{i}g^{i} \quad(i = 1, 2, \dots),
\]
so daß man folgende Darstellung der Zahl~$A$ durch ihre Näherungswerte erhält:
\[
A = A^{(0)} + (A^{(1)} - A^{(0)}) + (A^{(2)} - A^{(1)}) + \dots.
\]
Ebensogut kann man $A$ \zB\ auch durch die Näherungswerte \Pg{73}
\[
A^{(2)},\quad A^{(5)},\quad A^{(8)},\quad A^{(11)},\ \dots
\]
in der Form
\begin{gather*}
A = A^{(2)} + (A^{(5)} - A^{(2)}) + (A^{(8)} - A^{(5)}) + \dots \\
  = (a_{0} + a_{1}g + a_{2}g^{2})
  + (a_{3} + a_{4}g + a_{5}g^{2})g^{3}
  + (a_{6} + a_{7}g + a_{8}g^{2})g^{6} + \dots,
\end{gather*}
\dh\ als eine Zahl mit der Grundzahl~$g^{3}$ darstellen, wie aus der Definition der Gleichheit unmittelbar folgt. Allgemeiner findet man in dieser Weise eine Darstellung von $A$ durch die Näherungswerte
\[
A^{(k-1)},\quad A^{(2k-1)},\quad A^{(3k-1)},\ \dots,
\]
wo $k$ irgendeine ganze positive Zahl bezeichnet, in der Form
\begin{gather*}
A = A^{(k-1)} + (A^{(2k-1)} - A^{(k-1)}) + (A^{(3k-1)} - A^{(2k-1)}) + \dots \\
  = (a_{0} + a_{1}g + \dots + a_{k-1}g^{k-1})
  + (a_{k} + a_{k+1}g + \dots + a_{2k-1}g^{k-1})g^{k} \\
  + (a_{2k} + a_{2k+1}g + \dots + a_{3k-1}g^{k-1})g^{2k} + \dots;
\end{gather*}
hierdurch ist also die $g$-adische Zahl~$A$ als eine nach Potenzen der Grundzahl~$g^{k}$ fortschreitende Reihe dargestellt.

Umgekehrt kann selbstverständlich jede $g^{k}$-adische Zahl
\[
A = a^{(0)} + a^{(1)}g^{k} + a^{(2)}g^{2k} + \dots
\]
als eine nach Potenzen von $g$ fortschreitende Reihe mit nicht reduzierten Koeffizienten angesehen werden, in der insbesondere die Koeffizienten von $g$,~$g^{2}$,~\dots~$g^{k-1}$, $g^{k+1}$,~\dots\ sämtlich Null sind, und diese kann dann in ihre reduzierte Form übergeführt werden. Es folgt daher speziell:
\begin{Theorem}
Ist die Grundzahl $g = p^{k}$ eine Primzahlpotenz, so können alle Zahlen mit der Grundzahl~$p^{k}$
\[
A = a_{0} + a_{1}p^{k} + a_{2}p^{2k} + \dots
\]
auch als $p$-adische Zahlen, \dh\ in der Form
\[
A = a^{(0)} + a^{(1)}p + a^{(2)}p^{2} + \dots
\]
dargestellt werden.
\end{Theorem}

\ZB~kann man die Zahl
\[
800 = 8 + 7·9 + 0·9^{2} + 1·9^{3} = 8,701 \ (9)
\]
\Pg{74} auch schreiben als
\[
800 = (2 + 2·3) + (1 + 2·3)3^{2} + (0 + 0·3)·3^{4} + 1·3^{6} = 2\MathOrd{,}212001 \ (3);
\]
ebenso folgt aus der Darstellung von $-\frac{1}{15}$ für die Grundzahl~$25$
\[
-\tfrac{1}{15}
  = \tfrac{15}{25} + 16 + 16·25 + 16·25^{2} + \dots
  = 15\,16\MathOrd{,}16\,16\,16\dots\ (25)
\]
die pentadische Darstellung von~$-\frac{1}{15}$:
\begin{gather*}
-\tfrac{1}{15}
  = (0 + 3·5)·5^{-2} + (1+ 3·5) + (1 + 3·5)5^{2} + \dots \\
  = 31\MathOrd{,}3131 \dots\ (5).
\end{gather*}

Sind ferner $g$~und~$g'$ zwei Grundzahlen, welche beide die nämlichen Primfaktoren $p$,~$q$,~\dots~$r$, nur in verschiedenen Potenzen enthalten, so gibt es sicher eine niedrigste Potenz~$g^{k}$ von~$g$, die durch $g'$ teilbar ist, und ebenso eine niedrigste Potenz~$g'^{k'}$ von~$g'$, die ein Vielfaches von $g$ ist. Dann erkennt man sofort, daß jede $g$-adische Zahl~$A$ auch als $g'$-adische Zahl und umgekehrt jede $g'$-adische als $g$-adische Zahl dargestellt werden kann; denn es ist ja
\begin{gather*}
A = A^{(k-1)} + (A^{(2k-1)} - A^{(k-1)}) + (A^{(3k-1)} - A^{(2k-1)}) + \dots \\
  = a_{0}' + a_{1}'g' + a_{2}'g'^{2} + \dots,
\end{gather*}
weil jede der oben stehenden Differenzen
\[
(A^{(2k-1)} - A^{(k-1)}),\quad
(A^{(3k-1)} - A^{(2k-1)}),\ \dots,
\]
bzw.\ durch $g^{k}$,~$g^{2k}$,~\dots, also durch $g'$,~$g'^{2}$~\dots\ teilbar ist; umgekehrt ist ebenso für eine $g'$-adische Zahl~$A'$:
\begin{gather*}
A' = A'^{(k'-1)} + (A'^{(2k'-1)} - A'^{(k'-1)})
  + (A'^{(3k'-1)} - A'^{(2k'-1)}) + \dots \\
  = a_{0} + a_{1}g + a_{2}g^{2} + \dots,
\end{gather*}
\dh\ $A'$ ist auch als $g$-adische Zahl darstellbar. Hieraus ziehen wir die praktisch wichtige Folgerung:
\begin{Theorem}
Bei der Untersuchung beliebiger $g$-adischer Zahlen kann man statt der Grundzahl $g = p^{h}q^{k} \dots r^{l}$ diejenige \Example{65}reduzierte Grundzahl $g_{0} = pq \dots r$ nehmen, welche dieselben Primfaktoren wie~$g$, aber jeden nur in der ersten Potenz enthält.
\end{Theorem}

\ZB~ist zu $12 = 2^{2}·3$ die in diesem Sinn zugehörige reduzierte Zahl $2·3 = 6$; es ist $12^{1}$ teilbar durch~$6$, also $k = 1$. Daher ist \zB\ \Pg{75}
\begin{align*}
-\tfrac{5}{12}
  &= 7·12^{-1} + 11 + 11·12 + 11·12^{2} + \dots \\
  &= 21·6^{-2} + 11 + 22·6 + 44·6^{2} + \dots \\
  &= \begin{aligned}[t]
    (3 + 3·6) 6^{-2} + (5 + 1·6) &+ (4 + 3·6)·6 \\
    &\quad+ (2 + 1·6 + 1·6^{2}) 6^{2} + \dots
  \end{aligned} \\
  &= 3·6^{-2} + 3·6^{-1} + 5 + 5·6 + 5·6^{2} + \dots;
\end{align*}
man kann also an Stelle der Zahl $7\,11\MathOrd{,}\,11\,11\dots\ (12)$ ebensogut die hexadische Zahl $3\,3\,5\MathOrd{,}\,5\,5\dots\ (6)$ untersuchen.

Auf Grund dieser Betrachtungen wollen wir die folgende \emph{erweiterte Definition der Gleichheit zweier Zahlen}
\[
A = a_{0} + a_{1}g + \dots\ (g),\quad
A' = a_{0}' + a_{1}'g' + \dots\ (g')
\]
aufstellen, \emph{deren Grundzahlen $g$~und~$g'$ von einander verschieden sind}. Wir betrachten auch hier die beiden Reihen von Näherungswerten
\begin{alignat*}{3}
A^{(0)}  &= a_{0},       &A^{(1)}  &= a_{0}  + a_{1}g,\quad && \dots \ (g) \\
A'^{(0)} &= a_{0}',\quad &A'^{(1)} &= a_{0}' + a_{1}'g',    && \dots \ (g')
\end{alignat*}
und nennen $A$ und $A'$ \so{gleich für den Bereich von~$g'$}, wenn ihre Näherungswerte genügend hoher Ordnung einander für jede noch so hohe Potenz von $g'$ als Modul kongruent sind. Ebenso sollen $A$~und~$A'$ \so{gleich für den Bereich von~$g$} heißen, wenn die entsprechenden Kongruenzen für jede noch so hohe Potenz von $g$ erfüllt sind.

So sind \zB\ die beiden vorher betrachteten Zahlen
\begin{align*}
A  &= A^{(0)} + (A^{(1)} - A^{(0)}) + (A^{(0)\Sic{16}} - A^{(1)}) + \dots \ (g) \\
A' &= A^{(2)} + (A^{(5)} - A^{(2)}) + (A^{(8)} - A^{(5)}) + \dots \ (g^{3}),
\end{align*}
von denen die erste eine Zahl von der Grundzahl~$g$, die zweite eine solche von der Grundzahl~$g^{3}$ darstellt, nach dieser neuen Definition einander gleich sowohl für den Bereich von $g$ als auch für den von~$g^{3}$; denn ihre Näherungswerte sind bzw.\
\[
A^{(0)},\ A^{(1)},\ A^{(2)},\ A^{(3)},\ \dots \quad\text{und}\quad
A^{(2)},\ A^{(5)},\ A^{(8)},\ A^{(11)},\ \dots
\]
und für eine beliebig hohe Potenz von $g$ sowohl als von $g^{3}$ als Modul werden diese schließlich zueinander kongruent. Ist allgemeiner $g^{k}$ durch $g'$ teilbar, so sind die beiden Zahlen \Pg{76}
\begin{gather*}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots \ (g) \\
A' = A^{(k-1)} + (A^{(2k-1)} - A^{(k-1)}) + (A^{(3k-1)} - A^{(2k-1)}) + \dots \ (g'),
\end{gather*}
von denen die zweite nach dem letzten Resultat für den Bereich von $g'$ einer $g'$-adischen Zahl gleich ist, für diesen Bereich einander gleich, weil die Näherungswerte von $A$~und~$A'$
\begin{gather*}
A^{(0)},\ A^{(1)},\ A^{(2)},\ \dots \\
A^{(k-1)},\ A^{(2k-1)},\ A^{(3k-1)},\ \dots
\end{gather*}
für genügend große Indizes einander für jede noch so hohe Potenz von $g'$ als Modul kongruent werden.

Ein Ring~$R(g)$ von $g$-adischen Zahlen soll ein \so{Teilbereich} eines andern Ringes~$R(g')$ von $g'$-adischen Zahlen heißen\Sic{17}, wenn zu jeder Zahl~$A$ aus $R(g)$ eine ihr für den Bereich von $g'$ gleiche $A'$ innerhalb $R(g')$ gehört. Sind dann $A$~und~$B$ zwei beliebige Zahlen in~$R(g)$ und sind $A'$~und~$B'$ diejenigen Zahlen im Teilbereich~$R(g')$, welche ihnen gleich sind, so sind den Zahlen $A + B$, $A - B$,~$AB$ offenbar die Zahlen $A' + B'$, $A' - B'$,~$A'B'$ in dem Teilbereich beziehlich gleich.

\begin{Theorem}
Ist $R(g)$ ein Teilbereich von $R(g')$ und auch umgekehrt $R(g')$ ein Teilbereich von~$R(g)$, so sollen beide Ringe als \so{gleich} bezeichnet werden; ich schreibe diese Beziehung in der Form:
\[
R(g) = R(g').
\]
\end{Theorem}

Nach dem soeben Dargelegten ist $R(g) = R(g')$, wenn die beiden Grundzahlen $g$~und~$g'$ dieselben Primfaktoren enthalten, wenn also $g^{k}$ durch $g'$ und $g'^{k'}$ durch $g$ teilbar ist. Speziell ist \zB:
\[
R(p^{k}) = R(p),\quad
R(p^{k}q^{l} \dots r^{m}) = R(pq \dots r).
\]

Dagegen ist $R(P)$ ein \emph{eigentlicher} Teilbereich von~$R(g)$, wenn die Grundzahl~$P$ ein Teiler von $g$ ist, der mindestens einen Primfaktor von $g$ nicht enthält. Dann gehört nämlich zu jeder $g$-adischen Zahl~$A$ eine eindeutig bestimmte $P$-adische Zahl~$\alpha$, die jener für den Bereich von $P$ gleich ist. Ist nämlich
\[
g = PQ,
\]
so ist ja: \Pg{77}
\begin{gather*}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots
  = a_{0} + (a_{1} Q) P +(a_{2} Q^{2}) P^{2} + \dots \\
  = \alpha_{0} + \alpha_{1} P + \alpha_{2} P^{2} + \dots
  = \alpha\ (P),
\end{gather*}
wo allgemein $\alpha_{i} = a_{i} Q^{i}$ ist. $\alpha$~ist dann eine eindeutig bestimmte $P$-adische Zahl; denn je zwei zu $A$ für den Bereich von $P$ gleiche Zahlen $\alpha$~und~$\alpha'$ sind ja für diesen Bereich einander gleich, eben weil sie für diesen Bereich beide gleich $A$ sind. Wir wollen~$\alpha$, wie bereits erwähnt wurde, den \so{Wert von $A$ für den Bereich von~$P$} nennen.

Während also zu jeder Zahl~$A$ von $R(g)$ eine ihr gleiche~$\alpha$ aus $R(P)$ gehört, ist das Umgekehrte nicht der Fall; denn eine $P$-adische Zahl
\[
\alpha = \alpha_{0} + \alpha_{1} P + \alpha_{2} P^{2} + \dots
\]
besitzt überhaupt nur dann Näherungswerte, die sich als Näherungswerte einer $g$-adischen Zahl betrachten lassen, wenn mit wachsendem Index~$i$ jedes Glied~$\alpha_{i} P^{i}$ von genügend hoher Ordnung durch jede noch so hohe Potenz von $g = PQ$ teilbar ist; dies ist aber im allgemeinen nicht der Fall, sobald $Q$ auch nur einen nicht in $P$ auftretenden Primfaktor enthält. In diesem Fall ist also wirklich $R(P)$ ein eigentlicher Teilbereich von~$R(g)$. So gehört \zB\ zu der triadischen Zahl
\[
\alpha = 3 + (5·2)·3
  + (3·2^{2})3^{2}
  + (5·2^{3})3^{3}
  + (3·2^{4})3^{4} + \dots
\]
zwar die ihr gleiche hexadische Zahl
\[
A = 3 + 5·6 + 3·6^{2} + 5·6^{3} + 3·6^{4} + \dots,
\]
dagegen existiert zu der triadischen Zahl
\[
\bar{\alpha} = 3 + 5·3 + 3·3^{2} + 5·3^{3} + \dots
\]
keine ihr gleiche hexadische Zahl.

Ebenso gibt es offenbar auch einen eindeutig bestimmten $Q$-adischen Wert der oben angegebenen $g$-adischen Zahl~$A$, nämlich die Zahl
\[
\beta = \beta_{0} + \beta_{1} Q + \beta_{2} Q^{2} + \dots
  = a_{0} + (a_{1} P)Q + (a_{2} P^{2})Q^{2} + \dots,
\]
wo also allgemein $\beta_{i} = a_{i} P^{i}$ ist; dagegen gilt auch hier das Umgekehrte nicht; auch $R(Q)$ ist also ein eigentlicher Teilbereich von~$R(g)$.

\Sect{5-3}{\Pg{78}\S~3.}{Die Zerlegung des Ringes~$R(g)$ in die beiden Ringe $R(P)$ und $R(Q)$.}{§ 3. Die Zerlegung des Ringes R(g) in die beiden Ringe R(P) und R(Q).}

Ich will jetzt untersuchen, in welcher Beziehung die Zahlen eines Ringes~$R(g)$ zu den Zahlen eines eigentlichen Teilbereichs $R(P)$ stehen, dessen Grundzahl~$P$ ein Teiler von $g = PQ$ ist. Hierbei kann ich, ohne die Allgemeinheit der Resultate zu beeinträchtigen, die Annahme machen, daß die beiden komplementären Faktoren $P$~und~$Q$ teilerfremd sind, also keinen Primfaktor gemeinsam haben. Besitzt nämlich~$g$, was wir ja voraussetzen konnten, nur einfache Primfaktoren, so ist jene Annahme für \emph{jede} Zerlegung $g = PQ$ von $g$ erfüllt. Nach dem oben Bewiesenen gehört dann zu jeder Zahl~$A$ aus $R(g)$ eine eindeutig bestimmte $P$-adische Zahl~$\alpha$, welche ihr für den Bereich von $P$ gleich ist, nämlich der Wert von $A$ für den Bereich von~$P$.

Ist umgekehrt im Ring~$R(P)$ eine $P$-adische Zahl
\[
\alpha = \alpha_{0} + \alpha_{1}P + \alpha_{2}P^{2} + \dots
\]
ganz beliebig gegeben, so gibt es, wie wir jetzt beweisen wollen, mindestens eine solche $g$-adische Zahl
\[
X = x_{0} + x_{1}g + x_{2}g^{2} + \dots,
\]
daß $X = \alpha\ (P)$ wird, daß also gerade diese Zahl~$\alpha$ der $P$-adische Wert von $X$ ist. In der Tat, soll
\[
x_{0} + x_{1}PQ + x_{2}P^{2}Q^{2} + \dots
  = \alpha_{0} + \alpha_{1}P + \alpha_{2}P^{2} + \dots \ (P)
\]
sein, so können wir zunächst $x_{0} = \alpha_{0}$ annehmen. Lassen wir dann die beiden gleichen Zahlen $\alpha_{0}$~und~$x_{0}$ fort und dividieren auf beiden Seiten durch~$PQ$, so schreibt sich die obige Gleichung so:
\[
x_{1} + x_{2}PQ + \dots = Q^{-1} (\alpha_{1} + \alpha_{2}P + \dots) \ (P).
\]
Da $(P, Q) = 1$ ist, so ist $Q^{-1}$ eine modulo~$P$ ganze Zahl, kann also als reduzierte ganze $P$-adische Zahl geschrieben werden; multipliziert man dann auf der rechten Seite aus, so erhält man eine $P$-adische Zahl:
\[
\beta_{1} + \beta_{2}P + \dots.
\]
In der sich so ergebenden Gleichung \Pg{79}
\[
x_{1} + x_{2}PQ + \dots = \beta_{1} + \beta_{2}P + \dots \ (P)
\]
kann man wieder $x_{1} = \beta_{1}$ setzen, worauf man durch genau dasselbe Verfahren wie vorher zur Bestimmung der übrigen $x_{i}$ eine neue Gleichung
\[
x_{2} + x_{3}PQ + \dots = \gamma_{2} + \gamma_{3}P + \dots \ (P)
\]
erhält. Fährt man in derselben Weise fort, so kann man die unbekannten Koeffizienten $x_{0}$,~$x_{1}$, $x_{2}$,~\dots, soweit man will, bestimmen, \dh\ man erhält eine wohldefinierte $g$-adische Zahl~$X$, deren $P$-adischer Wert gleich der beliebig angenommenen $P$-adischen Zahl~$\alpha$ ist.

Ebenso kann man natürlich auch eine $g$-adische Zahl~$Y$ finden, deren $Q$-adischer Wert gleich einer beliebig angenommenen $Q$-adischen Zahl $\beta = \beta_{0} + \beta_{1}Q + \dots$ ist.

In beiden Fällen ist aber durch je eine von diesen Forderungen die $g$-adische Zahl~$X$ bzw.\ $Y$~noch keineswegs eindeutig bestimmt; im Gegenteil, ich zeige jetzt, daß man stets eine $g$-adische Zahl~$A$ so wählen kann, daß ihr Wert für den Bereich von $P$ gleich einer ganz beliebig gewählten $P$-adischen Zahl~$\alpha$, ihr Wert für den Bereich von $Q$ gleich einer beliebig gegebenen $Q$-adischen Zahl $\beta$ ist. Erst durch diese beiden Festsetzungen zusammen ist $A$ eindeutig bestimmt. Ich beweise also den merkwürdigen und wichtigen Satz:
\begin{Theorem}
Im Ringe~$R(g)$ der $g$-adischen Zahlen gibt es eine einzige Zahl~$A$, deren Werte für die Teilbereiche $R(P)$ und $R(Q)$ je eine beliebig vorgegebene $P$-adische und $Q$-adische Zahl sind.
\end{Theorem}
Der vollständige Beweis dieses Fundamentalsatzes kann auf denjenigen des folgenden Spezialfalles desselben zurückgeführt werden:
\begin{Theorem}
Im Ringe der $g$-adischen Zahlen gibt es eine Zahl, die für den Bereich von $P$ den Wert~$1$, für den Bereich von $Q$ den Wert~$0$ besitzt. Diese Zahl soll in der Folge durch $1_{P}$ bezeichnet werden.
\end{Theorem}

Eine solche $g$-adische Zahl kann folgendermaßen gebildet werden: Da $(P, Q) = 1$ ist, so kann man nach \Seite{24}~\Eq{(2)} zwei ganzzahlige Multiplikatoren $\lambda$~und~$\mu$ so bestimmen, daß
\[
\mu Q - \lambda P = 1
\]
ist; dann hat man also in \Pg{80}
\[
\xi = 1 + \lambda P = \mu Q
\]
eine Zahl, die den beiden Kongruenzen
\[
\Tag{(1)}
\xi \equiv 1 \ (\mod.~P),\quad
\xi \equiv 0 \ (\mod.~Q)
\]
genügt. Hieraus folgt aber sofort, daß die Zahlen der Reihe
\[
\xi,\ \xi^{g},\ \xi^{g^{2}},\ \xi^{g^{3}},\ \dots
\]
die Eigenschaft haben, daß allgemein die Beziehungen gelten:
\[
\Tag{(2)}
\xi^{g^{i}} \equiv 1 \ (\mod.~P^{i+1}),\quad
\xi^{g^{i}} \equiv 0 \ (\mod.~Q^{i+1}).
\]
Die Richtigkeit der zweiten Serie von Kongruenzen zunächst ist evident, da ja wegen der zweiten Kongruenz~\Eq{(1)} $\xi^{g^{i}}$~sogar durch die viel höhere Potenz $Q^{g^{i}}$ von $Q$ teilbar ist. Den Beweis für das Bestehen der ersten Kongruenzenserie~\Eq{(2)} führen wir induktiv, ausgehend von der bereits bewiesenen ersten Behauptung~\Eq{(1)} für $i = 0$. Es sei also für einen bestimmten Wert $i = k$ schon bewiesen\Sic{18}, daß
\[
\Tag{(3)}
\xi^{g^{k-1}} \equiv 1 \ (\mod.~P^{k})
\]
ist, was sich auch in der Form
\[
\xi^{g^{k-1}} = 1 + h P^{k}
\]
schreiben läßt. Erhebt man diese Gleichung in die \Ordsup{$g$}{-te}${}={}$\Ordsup{$(PQ)$}{-te} Potenz und entwickelt die rechte Seite nach dem binomischen Lehrsatz, so ergibt sich:
\[
\xi^{g^{k}} = (1 + h P^{k})^{PQ}
  = 1 + PQh P^{k} + \frac{PQ(PQ - 1)}{1·2}h^{2}P^{2k} + \dots,
\]
wo rechts alle auf das zweite Glied folgenden Summanden mindestens durch die \Ordsup{$(2k)$}{-te}~Potenz von $P$ teilbar sind. Da aber das zweite Glied rechts durch $P^{k+1}$ teilbar ist und für $k \geqq 1$ stets $2k \geqq k + 1$ gilt, so zieht die Kongruenz~\Eq{(3)} die andere
\[
\xi^{g^{k}} \equiv 1 \ (\mod.~P^{k+1})
\]
nach sich; da vermöge der ersten Kongruenz~\Eq{(1)} die Beziehung~\Eq{(3)} für $k = 1$ richtig ist, so ist in der Tat die Allgemeingültigkeit auch der ersten Kongruenzenserie~\Eq{(2)} nachgewiesen. \Pg{81}

Aus den Potenzen $\xi$,~$\xi^{g}$,~$\xi^{g^{2}}$,~\dots\ von $\xi$ kann man leicht eine $g$-adische Zahl bilden, die für den Bereich von $P$ den Wert Eins, für den Bereich von $Q$ den Wert Null hat, nämlich die Zahl
\[
\Tag{(4)}
1_{P} = \xi + (\xi^{g} - \xi) + (\xi^{g^{2}} - \xi^{g}) + (\xi^{g^{3}} - \xi^{g^{2}}) + \dots.
\]
Daß diese Reihe zunächst überhaupt eine $g$-adische Zahl darstellt, wird nachgewiesen sein, sobald gezeigt ist, daß
\[
\xi^{g} - \xi = g\xi_{1},\quad
\xi^{g^{2}} - \xi^{g} = g^{2}\xi_{2},\ \dots
\]
ist, wo $\xi_{1}$,~$\xi_{2}$,~\dots\ ganze Zahlen bedeuten. Dies ist wirklich der Fall; denn da wegen~\Eq{(2)} für jedes $i \geqq 1$\; $\xi^{g^{i}}$ und $\xi^{g^{i-1}}$ modulo~$P^{i}$ kongruent Eins, modulo~$Q^{i}$ kongruent Null, also jedesmal auch untereinander kongruent sind, so ist ihre Differenz $\xi^{g^{i}} - \xi^{g^{i-1}}$ sowohl durch $P^{i}$ wie durch~$Q^{i}$, also auch durch $P^{i}Q^{i} = g^{i}$ teilbar, \wzbw\ $1_{P}$ läßt sich also in der Form
\[
1_{P} = \xi_{0} + \xi_{1}g + \xi_{2}g^{2} + \dots,
\]
\dh\ als reduzierte oder nicht reduzierte $g$-adische Zahl schreiben. Ferner ist der \Ordsup{$i$}{-te}~Näherungswert von~$1_{P}$
\[
1_{P}^{(i)} = \xi_{0} + \xi_{1} g + \dots + \xi_{i} g^{i}
  = \xi + (\xi^{g} - \xi) + \dots + (\xi^{g^{i}} - \xi^{g^{i-1}}) = \xi^{g^{i}}
\]
nach \Eq{(2)} modulo~$P^{i+1}$ kongruent~$1$, modulo~$Q^{i+1}$ kongruent Null, \dh\ es ist gemäß der Definition der Gleichheit wirklich:
\[
\Tag{(5)}
1_{P} = 1\ (P),\quad
1_{P} = 0\ (Q).
\]

Ganz ebenso läßt sich natürlich eine $g$-adische Zahl~$1_{Q}$ derart bestimmen, daß
\[
\Tag{(5^{a})}
1_{Q} = 0\ (P),\quad
1_{Q} = 1\ (Q)
\]
ist.

Endlich kann man nun auch eine $g$-adische Zahl~$X_{P}$ finden, deren Wert für den Bereich von $P$ gleich einer beliebig gegebenen $P$-adischen Zahl~$\alpha$ ist, während sie für den Bereich von $Q$ den Wert Null hat. Bestimmen wir nämlich nach dem auf \Seite{78}~ff.\ auseinandergesetzten Verfahren eine $g$-adische Zahl~$X$ so, daß $X = \alpha\ (P)$ ist, während über den $Q$-adischen Wert von $X$ nichts festgesetzt wird, so hat die $g$-adische Zahl
\[
X_{P} = X·1_{P}
\]
\Pg{82} die beiden verlangten Eigenschaften; denn es ist ja:
\[
X_{P} = X·1_{P} = \alpha·1 = \alpha\ (P),\quad
X_{P} = X·1_{P} = X·0 = 0\ (Q).
\]

Genau ebenso kann man eine $g$-adische Zahl~$X_{Q}$ bestimmen, die für den Bereich von $P$ gleich Null, für den von $Q$ gleich einer beliebig vorgegebenen $Q$-adischen Zahl $\beta = \beta_{0} + \beta_{1}Q + \dots$ wird.

Die aus diesen beiden $g$-adischen Zahlen additiv zusammengesetzte Zahl $X = X_{P} + X_{Q}$ hat nun offenbar die Eigenschaft, daß ihre Werte für den Bereich von $P$~und~$Q$ bzw.\ gleich $\alpha$~und~$\beta$ sind. In der Tat ist ja:
\[
X = X_{P} + X_{Q} = \alpha + 0 = \alpha\ (P),\quad
X = X_{P} + X_{Q} = 0 + \beta\ (Q).
\]

Es gibt also wirklich stets eine solche $g$-adische Zahl. Mehr als \emph{eine} Zahl, welche diesen beiden Anforderungen genügt, kann es aber nicht geben. Denn wäre $X'$ eine zweite derartige Zahl, so würde ja die Differenz $Y = X - X'$ eine $g$-adische Zahl sein, die für den Bereich von $P$ gleich $\alpha - \alpha = 0$, für den Bereich von $Q$ gleich $\beta - \beta$, also ebenfalls gleich Null wäre. Eine solche Zahl~$Y$ muß aber auch für den Bereich von $g$ gleich Null sein; denn ihre Näherungswerte genügend hoher Ordnung müssen ja für jede noch so hohe Potenz von $P$ sowohl wie von~$Q$, also auch von $PQ = g$, kongruent Null sein, \dh\ es ist wirklich $Y = 0$, also $X = X'\ (g)$, \wzbw\ Speziell sind also die vorher gebildeten $g$-adischen Zahlen $1_{P}$~und~$1_{Q}$ sowie die Zahlen $X_{P}$~und~$X_{Q}$ durch die ihnen auferlegten Bedingungen \emph{eindeutig} bestimmt.

Ist also $A_{g}$ eine beliebige $g$-adische Zahl, und sind $A_{P}$~und~$A_{Q}$ diejenigen eindeutig bestimmten $g$-adischen Zahlen, für welche
\begin{alignat*}{4}
A_{P} &= A_{g}\ &&(P),\quad &A_{P} &= 0      &&(Q) \\
A_{Q} &= 0      &&(P),      &A_{Q} &= A_{g}\ &&(Q)
\end{alignat*}
ist, so ist~$A_{g}$, wie dies schon im §~1 dieses Kapitels ausgeführt wurde, in der Tat folgendermaßen darstellbar
\[
A_{g} = (A_{P}, A_{Q}),
\]
weil $A_{P}$ und $A_{Q}$ gleich den Werten von $A$ für den Bereich von $P$ bzw.\ $Q$ sind. Da aber diese Werte $A_{P}$ und $A_{Q}$ außerdem so gewählt sind, \Pg{83} daß sie für den Bereich von $Q$ bzw.\ von $P$ gleich Null sind, so besteht nach dem soeben geführten Beweise die sehr viel einfachere Gleichung:
\[
A_{g} = A_{P} + A_{Q}.
\]
Sind umgekehrt
\[
\alpha_{P} = a_{0} + a_{1} P + \dots \ (P),\quad
\alpha_{Q} = a'_{0} + a'_{1} Q + \dots \ (Q)
\]
zwei ganz beliebige Zahlen der Ringe $R(P)$ und $R(Q)$, so gibt es ein einziges System $(A_{P}, A_{Q})$ von zwei $g$-adischen Zahlen, für welche
\begin{alignat*}{4}
A_{P} &= \alpha_{P}\ &&(P),\quad &A_{P} &= 0           &&(Q) \\
A_{Q} &= 0           &&(P),      &A_{Q} &= \alpha_{Q}\ &&(Q)
\end{alignat*}
ist, und die aus ihnen durch gewöhnliche Addition gebildete Zahl
\[
A = A_{P} + A_{Q}
\]
ist diejenige eindeutig bestimmte Zahl, deren Werte für den Bereich von $P$ und von $Q$ bzw.\ gleich $\alpha_{P}$ und $\alpha_{Q}$ sind.

Sind endlich
\[
A = A_{P} + A_{Q}, \quad
B = B_{P} + B_{Q}
\]
zwei beliebige $g$-adische Zahlen in dieser \Example{43}Komponentendarstellung, so ergeben sich nach den allgemeinen Rechenregeln im Ringe~$R(g)$ für die Summe, die Differenz und das Produkt dieser beiden Zahlen die Gleichungen:
\[
\Tag{(6)}
\begin{aligned}
A + B &= (A_{P} + B_{P}) + (A_{Q} + B_{Q}) \\
A - B &= (A_{P} - B_{P}) + (A_{Q} - B_{Q}) \\
AB &= (A_{P}B_{P}) + (A_{Q}B_{Q}).
\end{aligned}
\]
Hier ist noch zu bemerken, daß in der letzten Gleichung die beiden Produkte $A_{P}B_{Q}$ und $A_{Q}B_{P}$, welche eigentlich noch auftreten, beide für den Bereich von $g$ Null sind, weil~\zB\
\[
A_{P}B_{Q} = A_{P}·0 = 0\ (P),\quad
A_{P}B_{Q} = 0·B_{Q} = 0\ (Q)
\]
ist.

Ferner erkennt man aber sofort, daß die in~\Eq{(6)} rechts in den Klammern stehenden Zahlen die $P$-~und $Q$-Komponenten bzw.\ von $A + B$, $A - B$ und $AB$ sind, \dh\ daß~\zB\ \Pg{84}
\[
\Tag{(6^{a})}
\begin{aligned}
(A + B)_{P} &= A_{P} + B_{P}, \\
(A - B)_{P} &= A_{P} - B_{P}, \\
   (AB)_{P} &= A_{P}   B_{P}
\end{aligned}
\rlap{\quad (g)}
\]
ist, und die entsprechenden Gleichungen für die $Q$-Komponenten gelten. In der Tat ist~\zB:
\begin{alignat*}{2}
A_{P} + B_{P} &= &A + B\ &(P) \\
A_{P} + B_{P} &= &    0\ &(Q),
\end{alignat*}
und durch diese beiden Gleichungen ist ja die $P$-Komponente $(A + B)_{P}$ eindeutig bestimmt. Aus der Eindeutigkeit der Darstellung der $g$-adischen Zahlen in der Normalform folgt, daß eine Zahl $A = A_{P} + A_{Q}$ dann und nur dann Null ist, wenn beide Komponenten für sich Null sind; und hieraus ergibt sich, daß zwei Zahlen $A = A_{P} + A_{Q}$ und $A' = A'_{P} + A'_{Q}$ nur dann gleich sind, wenn $A_{P} = A'_{P}$, $A_{Q} = A'_{Q}$ ist.

Die Berechnung der $g$-adischen Zahlen $1_{P}$~und~$1_{Q}$ auf mehrere Stellen würde nach der \aSeite{80}~ff.\ angegebenen Methode wegen der hohen Potenzen von $\xi$ schwierig sein. Praktisch viel einfacher erhält man Näherungswerte beliebig hoher Ordnung von $1_{P}$~und~$1_{Q}$ auf folgende Weise: Da die beiden Zahlen $P^{k+1}$ und $Q^{k+1}$ für ein beliebiges $k$ teilerfremd sind, so kann man durch das Euklidische Verfahren zwei ganzzahlige Multiplikatoren $\lambda_{k}$~und~$\mu_{k}$ so bestimmen, daß
\[
\Tag{(7)}
\lambda_{k} P^{k+1} + \mu_{k} Q^{k+1} = 1
\]
ist. Also sind die beiden ganzen Zahlen:
\[
\Tag{(7^{a})}
\begin{alignedat}{4}
1^{(k)}_{P} &= 1 - \lambda_{k} &&P^{k+1} &&= \mu_{k}     &&Q^{k+1} \\
1^{(k)}_{Q} &= 1 - \mu_{k}     &&Q^{k+1} &&= \lambda_{k} &&P^{k+1}
\end{alignedat}
\]
bzw.\ gleich den \Ordsup{$k$}{-ten}~Näherungswerten von $1_{P}$~und~$1_{Q}$; denn aus der obigen Gleichung ergeben sich ja die Kongruenzen:
\begin{alignat*}{4}
1^{(k)}_{P} &\equiv 1\ &&(\mod.~P^{k+1}),\quad &1^{(k)}_{P} &\equiv 0\ &&(\mod.~Q^{k+1}) \\
1^{(k)}_{Q} &\equiv 0\ &&(\mod.~P^{k+1}),      &1^{(k)}_{Q} &\equiv 1\ &&(\mod.~Q^{k+1}).
\end{alignat*}

Ist \zB
\[
g = 10 = 2·5,
\]
\Pg{85} also $P = 2$, $Q = 5$, so ergibt das Euklidische Verfahren für $(2^{5}, 5^{5}) = (32, 3125)$ leicht die Gleichung:
\[
293·2^{5} - 3·5^{5} = 1.
\]
Also bestimmen sich die \Ordsup{$4$}{-ten}~Näherungswerte von $1_{2}$~und~$1_{5}$ aus den Gleichungen:
\begin{alignat*}{2}
1_{2}^{(4)} &= 1 -{}& 293·2^{5} &= -9375 \\
1_{5}^{(4)} &= 1 +{}&   3·5^{5} &= +9376.
\end{alignat*}
Schreibt man also $1_{2}$ und $1_{5}$ als dekadische Zahlen, also in umgekehrter Folge der Ziffern, so erhält man:
\[
\begin{aligned}
1_{2} &= -5\MathOrd{,}7390\dots = +5\MathOrd{,}2609\dots  \\
1_{5} &= +6\MathOrd{,}7390\dots = +6\MathOrd{,}7390\dots.
\end{aligned}
\quad(10)
\]

Es sei zweitens
\[
g = 6 = 2·3, \quad\text{also}\quad P = 2,\ Q = 3;
\]
dann ergibt das Euklidische Verfahren angewandt auf die Zahlen $(2^{7}, 3^{7}) = (128, 2187)$ sofort die Gleichung:
\[
35·3^{7} - 598·2^{7} = 1.
\]

Also erhält man als sechsten Näherungswert von~$1_{2}$
\[
1_{2}^{(6)} = 1 + 598·2^{7} = 76545,
\]
und wenn man diese als hexadische Zahl nach der \aSeite{49} gegebenen Methode schreibt:
\[
\Tag{(8)}
1_{2} = 3\MathOrd{,}\,1\,2\,0\,5\,3\,1\dots\ (6).
\]
Die zweite Einskomponente~$1_{3}$ braucht nicht besonders berechnet zu werden, da ja allgemein immer
\[
1 = 1_{P} + 1_{Q}, \quad\text{also}\quad
1_{Q} = 1 - 1_{P}\ (g)
\]
ist. Also ist in diesem Falle
\[
\Tag{(8^{a})}
1_{3} = 1 - 1_{2} = 4\MathOrd{,}\,4\,3\,5\,0\,2\,4\dots\ (6).
\]

Kennt man die Darstellung
\[
\Tag{(9)}
1 = 1_{P} + 1_{Q}\ (g)
\]
\Pg{86} der Eins in der Normalform, so folgt aus ihr sofort die entsprechende Darstellung jeder anderen $g$-adischen Zahl~$A$ einfach dadurch, daß man die obige Gleichung~\Eq{(9)} mit $A$ multipliziert. Denn in der Gleichung:
\[
A = A·1_{P} + A·1_{Q} \ (g)
\]
ist ja \zB\ $A·1_{P}$ in der Tat gleich~$A_{P}$, weil für dieses Produkt
\[
A·1_{P} = A·1 = A\ (P),\quad
A·1_{P} = A·0 = 0\ (Q)
\]
gilt und durch diese beiden Gleichungen~$A_{P}$ eindeutig bestimmt ist.

So erhält man \zB\ durch einfache Multiplikation der aus \Eq{(8)} und~\Eq{(8^{a})} sich ergebenden Gleichung
\[
1 = 3\MathOrd{,}\,1\,2\,0\,5\,3\,1\dots + 4\MathOrd{,}\,4\,3\,5\,0\,2\,4\dots\ (6)
\]
die folgende Darstellung der Zahl $44 = 2\MathOrd{,}11\ (6)$ in der Normalform:
\[
2\MathOrd{,}11 = 0\MathOrd{,}\,0\,3\,4\,0\,1\,0\dots + 2\MathOrd{,}\,1\,4\,1\,5\,4\,5\dots.\ (6)
\]

\Sect{5-4}{\S~4.}{Die Zerlegung des Ringes $R(g)$ in die Ringe~$R(p)$, $R(q)$,~\dots, deren Grundzahlen Primzahlen sind. Die Darstellung der $g$-adischen Zahlen in der additiven und in der multiplikativen Normalform.}{§ 4. Die Zerlegung des Ringes R(g) in die Ringe R(p), R(q), …, deren Grundzahlen Primzahlen sind. Die Darstellung der g-adischen Zahlen in der additiven und in der multiplikativen Normalform.}

In genau derselben Weise, wie dies im vorigen Abschnitt gezeigt wurde, kann nun eine beliebige $g$-adische Zahl entsprechend jeder Zerlegung von $g$ in mehr als zwei teilerfremde Faktoren als Summe von mehr als zwei Komponenten dargestellt werden. Ich gebe diese Dekomposition gleich für die letzte Zerlegung, welche $g$ zuläßt. Wir können nach \Seite{74} unten ohne Beeinträchtigung der Allgemeinheit annehmen, daß $g$ nur einfache Primteiler besitzt; es sei
\[
\Tag{(1)}
g = p·q \dots r
\]
die Zerlegung von $g$ in seine Primfaktoren. Ist dann $P = q \dots r$ der zu $p$ komplementäre Faktor von~$g$, so ist $g = pP$ eine der im vorigen Paragraphen betrachteten Zerlegungen; also können wir nach der dort gegebenen Methode eine $g$-adische Zahl~$1_{p}$ bilden, welche für den Bereich von $p$ gleich~$1$, für den Bereich von $P = q \dots r$, mithin also \Pg{87} auch für den Bereich jeder der von $p$ verschiedenen Primzahlen $q$,~\dots~$r$ gleich Null ist.

Ist dann $\alpha = \alpha_{0} + \alpha_{1} p + \dots$ eine beliebige $p$-adische Zahl, so können wir, wie schon bewiesen, eine $g$-adische Zahl~$X$ bilden, die für den Bereich von $p$ gleich $\alpha$ ist; dann ist
\[
X_{p} = X·1_{p}
\]
die eindeutig bestimmte $g$-adische Zahl, welche für den Bereich von $p$ gleich~$\alpha$, für den Bereich aller anderen Primzahlen $q$,~\dots~$r$ aber jedesmal gleich Null ist. Ebenso können wir entsprechend der Zerlegung $g = q\ (p \dots r) = qQ$ eine $g$-adische Zahl~$X_{q}$ bilden, welche für den Bereich von $q$ gleich einer beliebig vorgegebenen $q$-adischen Zahl $\beta = \beta_{0} + \beta_{1} q + \dots$ ist, während sie für den Bereich aller übrigen Primzahlen $p$,~\dots~$r$ Null ist, usw. Haben dann die $g$-adischen Zahlen $X_{q}$,~\dots~$X_{r}$ die entsprechende Bedeutung für die Primzahlen $q$,~\dots~$r$, wie $X_{p}$ für~$p$, so ist
\[
\Tag{(2)}
X = X_{p} + X_{q} + \dots + X_{r}
\]
eine $g$-adische Zahl, die für die Bereiche von~$p$, von $q$,~\dots\ von~$r$ bzw.\ die beliebig vorgegebenen Werte $\alpha$,~$\beta$,~\dots~$\gamma$ besitzt, und umgekehrt läßt sich jede $g$-adische Zahl~$A$ als eine derartige Summe
\[
\Tag{(2^{a})}
A = A_{p} + A_{q} + \dots + A_{r}
\]
darstellen, in der \zB\ die erste Komponente durch die Gleichungen
\[
\Tag{(2^{b})}
A_{p} = A\ (p),\quad
A_{p} = 0\ (q),\ \dots\quad
A_{p} = 0\ (r)
\]
bestimmt ist. Auch in diesem allgemeinen Falle ist jene Darstellung einer $g$-adischen Zahl nur auf eine Weise möglich. Wären nämlich
\[
\begin{aligned}
A &= A_{p}  + A_{q}  + \dots + A_{r}   \\
  &= A'_{p} + A'_{q} + \dots + A'_{r}
\end{aligned}
\quad(g)
\]
solche Darstellungen derselben Zahl~$A$ auf zwei verschiedene Weisen, so ergäbe sich durch Subtraktion
\begin{alignat*}{3}
0 &= (A_{p} - A'_{p}) &&+ (A_{q} - A'_{q}) &&+ \dots + (A_{r} - A'_{r}) \\
  &=  B_{p}           &&+  B_{q}           &&+ \dots + B_{r},
\end{alignat*}
\Pg{88} wo die $g$-adischen Zahlen $B_{p} = A_{p} - A'_{p}$,~\dots\ nicht alle Null wären, während \zB\ für $B_{p}$ die Gleichungen
\[
B_{p} = A - A = 0\ (p),\quad
B_{p} = 0\ (q),\ \dots\quad
B_{p} = 0\ (r)
\]
erfüllt sein müßten. Aus ihnen folgt aber, daß $B_{p} = 0\ (g)$, \dh\ daß $A_{p} = A'_{p}$ sein muß, und dasselbe gilt für alle anderen Zahlen $A_{q}$,~\dots~$A_{r}$.

\begin{Theorem}
Ist also $g$ eine beliebige Grundzahl, und sind $p$,~$q$,~\dots~$r$ alle in $g$ enthaltenen voneinander verschiedenen Primfaktoren, so ist jede $g$-adische Zahl~$A$ auf eine einzige Weise in der Form
\[
\Tag{(3)}
A = A_{p} + A_{q} + \dots + A_{r}\ (g)
\]
darstellbar, in welcher die $g$-adischen Zahlen $A_{p}$,~\dots\ durch die Gleichungen:
\[
\Tag{(3^{a})}
A_{p} = A\ (p),\quad
A_{p} = 0\ (q),\ \dots\quad
A_{p} = 0\ (r)
\]
usw.\ eindeutig bestimmt sind. Sind umgekehrt $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ je eine beliebige $p$-adische, $q$-adische,~\dots\ $r$-adische Zahl, so gibt es im Ringe~$R(g)$ eine einzige Zahl~$A$, deren Wert für den Bereich von $p$,~$q$,~\dots~$r$ bzw.\ gleich $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ ist.

Die eindeutig bestimmten Zahlen $A_{p}$,~$A_{q}$,~\dots~$A_{r}$ in der obigen Gleichung sollen kurz als die \so{$p$-Komponente}, \so{$q$-Komponente},~\dots\ \so{$r$-Komponente} von $A$ bezeichnet werden. Die Darstellung~\Eq{(3)} einer Zahl~$A$ als Summe ihrer Komponenten soll ihre \so{\Example{3}additive Normalform} heißen.
\end{Theorem}

Ist dann
\[
\Tag{(4)}
\begin{aligned}
A &= A_{p} + A_{q} + \dots + A_{r} \\
B &= B_{p} + B_{q} + \dots + B_{r}
\end{aligned}
\]
die Darstellung von zwei beliebigen $g$-adischen Zahlen in der Normalform, so ergeben die Gleichungen
\[
\Tag{(4^{a})}
\begin{aligned}
A ± B &= (A_{p} ± B_{p}) + (A_{q} ± B_{q}) + \dots + (A_{r} ± B_{r}) \\
   AB &= A_{p}B_{p} + A_{q}B_{q} + \dots +A_{r}B_{r}
\end{aligned}
\]
die Summe, die Differenz und das Produkt von $A$~und~$B$ in derselben Form; denn $A_{p} ± B_{p}$ \zB\ ist eine $g$-adische Zahl, die für den Bereich \Pg{89} von $p$ gleich dem $p$-adischen Wert von $A ± B$, für den Bereich jedes anderen Primteilers von $g$ aber gleich Null ist. Für die zweite Gleichung hat man noch zu bedenken, daß die Produkte ungleichnamiger Komponenten, \zB~$A_{p}B_{q}$, verschwinden, weil sie für den Bereich eines \emph{jeden} Teilers von $g$ gleich Null sind.

Sind daher
\[
(\alpha_{p}, \alpha_{q}, \dots \alpha_{r}) \quad\text{und}\quad
(\beta_{p}, \beta_{q}, \dots \beta_{r})
\]
zwei Systeme von beliebigen Zahlen der Ringe $R(p)$,~$R(q)$,~\dots~$R(r)$, und $A$~und~$B$ die eindeutig bestimmten $g$-adischen Zahlen, deren Werte für jene Teilbereiche bzw.\ gleich $(\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ und $(\beta_{p}, \beta_{q}, \dots \beta_{r})$ sind, so gehören zu den Wertsystemen
\[
(\alpha_{p} ± \beta_{p}, \alpha_{q} ± \beta_{q}, \dots \alpha_{r} ± \beta_{r}) \quad\text{und}\quad
(\alpha_{p}\beta_{p}, \alpha_{q}\beta_{q}, \dots \alpha_{r}\beta_{r})
\]
die eindeutig bestimmten $g$-adischen Zahlen
\[
A ± B \quad\text{und}\quad AB.
\]

Neben der soeben eingeführten Darstellung aller $g$-adischen Zahlen in der additiven Normalform führe ich jetzt noch eine \so{multiplikative Normalform} für diese Zahlen ein, welche später von großer Bedeutung sein wird. Sie ergibt sich aus der additiven Zerlegung der $g$-adischen Zahlen unmittelbar mit Hilfe des folgenden einfachen Satzes:
\begin{Theorem}
Ist
\[
\Tag{(5)}
B = B_{p} + B_{q} + \dots + B_{r}\ (g)
\]
die Darstellung einer beliebigen $g$-adischen Zahl in der additiven Normalform, so besteht immer die Gleichung:
\[
\Tag{(5^{a})}
1 + B = (1 + B_{p}) (1 + B_{q}) \dots (1 + B_{r})\quad (g).
\]
\end{Theorem}

Die Richtigkeit dieser Gleichung folgt unmittelbar, wenn man ihre rechte Seite ausmultipliziert und beachtet, daß jedes Produkt~$B_{p}B_{q}$,~\dots\ von zwei oder mehreren Komponenten immer gleich Null ist.

Setzt man in dieser Gleichung:
\[
1 + B = A;\quad
1 + B_{p} = \frakA_{p},\ \dots\quad
1 + B_{r} = \frakA_{r},
\]
wodurch sich also ergibt: \Pg{90}
\[
B = A - 1;\quad
\frakA_{p} = 1 + (A - 1)_{p} = A_{p} + 1 - 1_{p},\ \dots,
\]
so erhält man die folgende multiplikative Zerlegung einer beliebigen $g$-adischen Zahl~$A$
\[
\Tag{(6)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r}\ (g),
\]
und die Komponenten $\frakA_{p}$,~\dots~$\frakA_{r}$ sind die durch die folgenden Gleichungen eindeutig bestimmten $g$-adischen Zahlen
\[
\Tag{(6^{a})}
\begin{alignedat}{6}
\frakA_{p} &= A\ &&(p),\quad &\frakA_{p} &= 1  &&(q),\ \dots\quad &\frakA_{p} &= 1  &&(r) \\
\frakA_{q} &= 1  &&(p),      &\frakA_{q} &= A\ &&(q),\ \dots\quad &\frakA_{q} &= 1  &&(r) \\
           & \vdots \\
\frakA_{r} &= 1  &&(p),      &\frakA_{r} &= 1  &&(q),\ \dots\quad &\frakA_{r} &= A\ &&(r).
\end{alignedat}
\]
Die Richtigkeit dieser Gleichungen folgt \zB\ für $\frakA_{p}$ unmittelbar, wenn man die Gleichung:
\[
\frakA_{p} = A_{p} + 1 - 1_{p}\ (g)
\]
der Reihe nach für die Bereiche von $p$,~$q$,~\dots~$r$ betrachtet.

So ergibt sich \zB\ aus den auf \Seite{85}~ff.\ für den Bereich der hexadischen Zahlen hergeleiteten Gleichungen:
\begin{align*}
  1 &= \PadTo{A_{2}}{1_{2}} + \PadTo{A_{3}}{1_{3}}
     = 3\MathOrd{,}\,1\,2\,0\,5\,3\,1\dots
     + 4\MathOrd{,}\,4\,3\,5\,0\,2\,4\dots\ (6)  \\
  A = 2\MathOrd{,}11
   &= A_{2} + A_{3}
    = 0\MathOrd{,}\,0\,3\,4\,0\,1\,0\dots
    + 2\MathOrd{,}\,1\,4\,1\,5\,4\,5\dots\ (6): \\
  \frakA_{2} &= A_{2} + 1 - 1_{2} = 4\MathOrd{,}\,4\,0\,4\,1\,3\,4 \dots \\
  \frakA_{3} &= A_{3} + 1 - 1_{3} = 5\MathOrd{,}\,2\,0\,2\,4\,2\,1 \dots\
  \smash{\raisebox{0.5\baselineskip}{(6),}}
\end{align*}
und man erhält somit die folgende multiplikative Darstellung der hexadischen Zahl~$2\MathOrd{,}11$
\[
2\MathOrd{,}11 = (4\MathOrd{,}\,4\,0\,4\,1\,3\,4\dots)\
                 (5\MathOrd{,}\,2\,0\,2\,4\,2\,1\dots)\quad (6),
\]
deren Richtigkeit durch Ausmultiplizieren unmittelbar bestätigt werden kann.

Sind umgekehrt
\[
\alpha_{p},\ \alpha_{q},\ \dots\ \alpha_{r}
\]
je eine beliebig gegebene $p$-adische, $q$-adische,~\dots\ $r$-adische Zahl, so können wir die eindeutig bestimmte $g$-adische Zahl~$A$, welche für den \Pg{91} Bereich von $p$,~$q$,~\dots~$r$ bzw.\ gleich $\alpha_{p}$,~$\alpha_{q}$,\dots $\alpha_{r}$ ist, nun auch in der multiplikativen Normalform eindeutig darstellen. In der Tat ist
\[
\Tag{(7)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r},
\]
wo \zB\ $\frakA_{p}$ die $g$-adische Zahl ist, welche durch die Gleichungen:
\[
\Tag{(7^{a})}
\frakA_{p} = \alpha_{p}\ (p),\quad
\frakA_{p} = 1\ (q),\ \dots\quad
\frakA_{p} = 1\ (r)
\]
eindeutig bestimmt ist.

Ich will im folgenden die Komponente $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ von $A$ in dieser multiplikativen Normalform~\Eq{(6)} \emph{den zu $p$,~$q$,~\dots~$r$ gehörigen Faktor von~$A$} nennen. Jeder von ihnen ist durch die Gleichungen~\Eq{(6^{a})} eindeutig bestimmt.

Ist
\[
\Tag{(8)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r},\quad
B = \frakB_{p} \frakB_{q} \dots \frakB_{r}\ (g)
\]
die Darstellung von zwei $g$-adischen Zahlen in der multiplikativen Normalform, so ist
\[
\Tag{(8^{a})}
AB = (\frakA_{p} \frakB_{p})
     (\frakA_{q} \frakB_{q}) \dots
     (\frakA_{r} \frakB_{r})\ (g),
\]
und man erkennt sofort, daß die rechts in Klammern stehenden Produkte die zu $p$,~$q$,~\dots~$r$ gehörigen Faktoren von $AB$ sind, daß also~\zB:
\[
(AB)_{p} = \frakA_{p} \frakB_{p}
\]
ist. In der Tat bestehen für dieses erste Produkt \zB\ die Gleichungen:
\[
\frakA_{p} \frakB_{p} = AB\ (p),\quad
\frakA_{p} \frakB_{p} = 1\ (q),\ \dots\quad
\frakA_{p} \frakB_{p} = 1\ (r),
\]
durch welche der zu $p$ gehörige Faktor von~$AB$ eindeutig bestimmt ist.

Aus der Eindeutigkeit der Darstellung einer Zahl in der multiplikativen Normalform folgt analog wie vorher auf \Seite{87} unten bei der additiven Normalform, daß zwei Zahlen
\[
A = \frakA_{p} \frakA_{q} \dots \frakA_{r},\quad
A'= \frakA'_{p}\frakA'_{q}\dots \frakA'_{r}\ (g)
\]
dann und nur dann einander gleich sind, wenn
\[
\frakA_{p} = \frakA'_{p},\quad
\frakA_{q} = \frakA'_{q},\ \dots\quad
\frakA_{r} = \frakA'_{r}\ (g)
\]
ist. \Pg{92}

Speziell zerfällt die Zahl Null multiplikativ folgendermaßen:
\[
\Tag{(9)}
0 = O_{p} O_{q} \dots O_{r}\ (g),
\]
wo \zB\ die $g$-adische Zahl~$O_{p}$ durch die Gleichungen:
\[
\Tag{(9^{a})}
O_{p} = 0\ (p),\quad
O_{p} = 1\ (q),\ \dots\quad
O_{p} = 1\ (r)
\]
eindeutig bestimmt ist. Jede dieser Zahlen $O_{p}$,~$O_{q}$,~\dots~$O_{r}$ nenne ich \so{den zu $p$,~$q$,~\dots~$r$ gehörigen Faktor} oder \so{Divisor der Null}.

Eine Zahl~$A$ soll ein \so{\Example{74}Teiler der Null} heißen, wenn sie wenigstens einen von diesen Faktoren der Null enthält, wenn also~\zB:
\[
A = O_{p} \frakA_{q} \dots \frakA_{r}\ (g)
\]
ist. Dies ist dann und nur dann der Fall, wenn \zB\ bei der obigen Gleichung
\[
A = O_{p} = 0\ (p)
\]
ist. Stets und nur dann ist also $A$ ein Teiler der Null, wenn wenigstens einer der Werte von $A$ für den Bereich von $p$,~$q$,~\dots~$r$ gleich Null ist. Allein in diesem Falle ist also auch bei der additiven Darstellung:
\[
A = A_{p} + A_{q} + \dots + A_{r}
\]
wenigstens eine der Komponenten Null. Jeder einzelne von diesen Faktoren~$O_{p}$,~\dots\ soll \so{ein Primteiler der Null} genannt werden. Diese Bezeichnung wird durch den folgenden offenbar richtigen Satz gerechtfertigt.

\begin{Theorem}
Ein Produkt zweier $g$-adischen Zahlen enthält stets und nur dann einen Primteiler der Null, wenn mindestens einer der Faktoren durch denselben Divisor teilbar ist.
\end{Theorem}

\Sect{5-5}{\S~5.}{Die Einteilung der ganzen $g$-adischen Zahlen in Zahlklassen modulo~$g$.}{§ 5. Die Einteilung der ganzen g-adischen Zahlen in Zahlklassen modulo g.}

Ich benutze die im vorigen Abschnitt gefundene Darstellung der ganzen $g$-adischen Zahlen in der additiven Normalform zunächst dazu, \Pg{93} um auch sie ebenso wie vorher die modulo~$g$ ganzen \emph{rationalen} Zahlen für diesen Modul in Klassen einzuteilen.

Es sei
\[
\Tag{(1)}
g = p^{k} q^{l} \dots r^{m}
\]
die Zerlegung der Grundzahl~$g$, und
\[
\Tag{(2)}
A = A_{p} + A_{q} + \dots + A_{r}
\]
die Darstellung einer beliebigen $g$-adischen Zahl in der additiven Normalform. Ich denke mir jede der Komponenten in ihrer reduzierten Form dargestellt, und es seien
\[
\Tag{(2^{a})}
\begin{aligned}
A_{p} &= a_{p}^{(0)} + a_{p}^{(1)}g + a_{p}^{(2)}g^{2} + \dots \\
A_{q} &= a_{q}^{(0)} + a_{q}^{(1)}g + a_{q}^{(2)}g^{2} + \dots \\
\DotRow{2} \\
A_{r} &= a_{r}^{(0)} + a_{r}^{(1)}g + a_{r}^{(2)}g^{2} + \dots
\end{aligned}\quad (g)
\]
diese Reihen, wo wenigstens eines der Anfangsglieder nicht Null sein soll. Der Einfachheit wegen sind jene Reihen von der nullten Ordnung angenommen. Sollten sie mit $g^{\alpha}$ beginnen, so kann dieselbe Überlegung auf die Zahl~$\dfrac{A}{g^{\alpha}}$ angewendet werden, deren Entwicklungen dann mit $g^{0}$ anfangen.

Dann ist
\begin{align*}
A &= a_{0} + a_{1} g + a_{2} g^{2} + \dots \\
  &= (a^{(0)}_{p} + a^{(0)}_{q} + \dots + a^{(0)}_{r})
   + (a^{(1)}_{p} + \dots + a^{(1)}_{r}) g + \dots,
\end{align*}
\dh\ für den Anfangskoeffizienten von $A$ besteht die Kongruenz:
\[
\Tag{(3)}
a_{0} \equiv a^{(0)}_{p} + a^{(0)}_{q} + \dots + a^{(0)}_{r}\ (\mod.~g).
\]

Ist nun $P = q^{l} \dots r^{m}$ der zu $p^{k}$ komplementäre Divisor von $g = p^{k}P$, so ist
\[
a^{(0)}_{p} = \alpha_{p}·P
\]
durch $P$-teilbar\Sic{19}; denn aus der für die $p$-Komponente von $A$ nach \Eq{(2^{a})} bestehenden Gleichung:
\[
A_{p} = a^{(0)}_{p} + a^{(1)}_{p}g + \dots = 0\ (P)
\]
folgt ja, wenn man sie als Kongruenz modulo~$P$ betrachtet, $a^{(0)}_{p}\equiv 0\ (\mod.~P)$. \Pg{94} Da ferner $a_{p}^{(0)} = \alpha_{p} P$ modulo $g = p^{k} P$ reduziert ist, so muß $\alpha_{p}$ einen der Werte $0$,~$1$,~\dots~$(p^{k} - 1)$ besitzen. Sind entsprechend $Q$,~\dots~$R$ die zu $q^{l}$,~\dots~$r^{m}$ komplementären Teiler von~$g$, so daß also:
\[
\Tag{(4)}
g = p^{k} P = q^{l} Q = \dots = r^{m} R
\]
ist, so zeigt man ebenso, daß die Anfangsglieder $a_{q}^{(0)}$,~\dots~$a_{r}^{(0)}$ bzw.\ durch $Q$,~\dots~$R$ teilbar sind. Die Kongruenz~\Eq{(3)} läßt sich also folgendermaßen schreiben:
\[
\Tag{(5)}
a_{0} \equiv \alpha_{p} P + \alpha_{q} Q + \dots + \alpha_{r} R \ (\mod.~g),
\]
wo $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ ganze Zahlen der Reihen
\[
0,\ 1,\ \dots\ (p^{k} - 1);\ \dots\quad
0,\ 1,\ \dots\ (r^{m} - 1)
\]
sein müssen. Je zwei in dieser Form dargestellte Zahlen sind nur dann modulo~$g$ kongruent, wenn sie identisch sind. Denn wäre die obige Zahl~$a_{0}$ kongruent einer anderen
\[
\bar{a}_{0} \equiv \bar{\alpha}_{p}P + \bar{\alpha}_{q}Q + \dots + \bar{\alpha}_{r}R \ (\mod.~g),
\]
so müßte ihre Differenz:
\[
a_{0} - \bar{a}_{0}
  = (\alpha_{p} - \bar{\alpha}_{p})P + \dots
       + (\alpha_{r} - \bar{\alpha}_{r})R
  \equiv 0\ (\mod.~g),
\]
sein. Betrachtet man aber diese Kongruenz als eine solche für den Modul~$p^{k}$ und beachtet dabei, daß derselbe in $Q$,~\dots~$R$ enthalten, aber zu $P$ teilerfremd ist, so folgt aus ihr:
\[
\alpha_{p} \equiv \bar{\alpha}_{p}\ (\mod.~p^{k}),
\]
und diese Kongruenz ist, da jene beiden Koeffizienten modulo~$p^{k}$ reduziert sind, nur dann erfüllt, wenn $\alpha_{p} = \bar{\alpha}_{p}$ ist. Da man genau ebenso die Identität der übrigen Koeffizienten beweist, so ist die Richtigkeit unseres Satzes dargetan.

Alle $g$-adischen Zahlen $A = a_{\alpha} g^{\alpha} + a_{\alpha+1} g^{\alpha+1} + \dots$, welche in ihrer reduzierten Form mit der \Ordsup{$\alpha$}{-ten}~Potenz von $g$ beginnen, sind also in der Form
\[
A = (\alpha_{p} P + \alpha_{q} Q + \dots + \alpha_{r} R) g^{\alpha} + \dots
\]
darstellbar, wo mindestens einer der Koeffizienten $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ nicht \Pg{95} Null ist. Für jede ganze $g$-adische Zahl $A = a_{0} + a_{1} g + \dots$ besteht demnach eine Kongruenz
\[
\Tag{(5^{a})}
A \equiv \alpha_{p}P + \alpha_{q}Q + \dots + \alpha_{r}R\ (\mod.~g).
\]

Ich will nun die ganzen \emph{$g$-adischen} Zahlen für den Modul~$g$ ebenso in Kongruenzklassen einteilen, wie dies auf \Seite{40}~ff.\ für die modulo~$g$ ganzen \emph{rationalen} Zahlen geschah. Wir rechnen also in eine und dieselbe Klasse alle und nur die ganzen $g$-adischen Zahlen
\[
A = a + a'g + a''g^{2} + \dots,
\]
welche zueinander modulo~$g$ kongruent sind, die mithin in ihrer reduzierten Darstellung dasselbe Anfangsglied $a$ besitzen. Ich bezeichne diese Klasse durch~$C_{a}$, setze aber ebenso wie \aaO\ gleich fest, daß statt des Index~$a$ auch jede zu $a$ kongruente Zahl $\bar{a} = a + gt$ genommen werden darf, so daß also $C_{a} = C_{a±g} = C_{a±2g} = \dots$ ist. Dann zerfallen also alle ganzen Zahlen~$A$ modulo~$g$ in genau $g$ Klassen:
\[
\Tag{(6)}
C_{0},\ C_{1},\ \dots\ C_{g-1}.
\]

Wir betrachten diese Klassen als die Elemente eines Systemes $S = (C_{0}, C_{1}, \dots C_{g-1})$ und definieren für sie wieder die Operationen der Addition, Subtraktion und Multiplikation eindeutig auf die folgende Weise:

Durchlaufen $A$ und $B$ alle Zahlen der beiden Klassen $C_{a}$~und~$C_{b}$, so ist für sie alle:
\[
\Tag{(7)}
A \equiv a,\quad
B \equiv b \ (\mod.~g).
\]
Dann folgt, daß ihre Summen, ihre Differenzen und ihre Produkte alle bzw.\ den drei eindeutig bestimmten Klassen
\[
C_{a+b},\quad
C_{a-b},\quad
C_{ab}
\]
angehören, da aus \Eq{(7)} die Kongruenzen:
\[
A ± B \equiv a ± b,\quad
AB \equiv ab \ (\mod.~g)
\]
folgen. Aus diesem Grunde definieren wir die Summe, die Differenz und das Produkt zweier Klassen $C_{a}$~und~$C_{b}$ durch die Gleichungen:
\[
\Tag{(8)}
C_{a} + C_{b} = C_{a+b},\quad
C_{a} - C_{b} = C_{a-b},\quad
C_{a} C_{b} = C_{ab}.
\]
\Pg{96} Bei dieser Erklärung der elementaren Rechenoperationen für jene Klassen sieht man, daß das System $S = (C_{0}, C_{1}, \dots C_{g-1})$ dieser $g$~Zahlklassen einen Ring bildet, da in ihm die Addition, die Subtraktion und die Multiplikation unbeschränkt und eindeutig ausführbar ist.

Alle Zahlen einer und derselben Klasse~$C_{a}$ sind in der Form:
\[
A = a + gN
\]
enthalten, wo $N$ jede ganze $g$-adische Zahl bedeutet. Unter ihnen sind auch alle ganzen \so{rationalen} Zahlen enthalten, welche modulo~$g$ zu $a$ kongruent sind; beschränkt man sich also auf den Bereich dieser Zahlen, so fällt diese Klasseneinteilung mit der auf \Seite{42} gegebenen vollständig zusammen. Alle \emph{rationalen} Zahlen einer und derselben Klasse~$C_{a}$ besitzen einen größten gemeinsamen Teiler~$d_{a}$. Dieser muß also ein gemeinsamer Teiler der beiden in $C_{a}$ vorkommenden rationalen Zahlen $a$~und~$a + g$ sein, also ist $d_{a}$ sicher ein Teiler von $(a, a + g) = (a, g)$. Da aber jede Zahl $a + gn$ durch $(a, g)$ teilbar ist, so ist $d_{a} = (a, g)$ selbst. Diese Zahl~$d_{a}$ soll \so{der Teiler der Klasse~$C_{a}$} genannt werden.

Ist
\[
a \equiv \alpha_{p} P + \alpha_{q} Q + \dots + \alpha_{r} R \ (\mod.~g)
\]
die Darstellung von $a$ in der Form~\Eq{(5)} modulo~$g$, so ist
\[
d_{a} = (a, g) = p^{k_{0}} q^{l_{0}} \dots r^{m_{0}},
\]
wenn $p^{k_{0}}$,~$q^{l_{0}}$,~\dots~$r^{m_{0}}$ die höchsten Potenzen von $p$,~$q$,~\dots~$r$ sind, welche bzw.\ in $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ enthalten sind; offenbar ist dann nämlich~$a$ \zB\ genau durch $p^{k_{0}}$ teilbar.

Ist speziell $d_{a} = (a, g) = 1$, also jede rationale Zahl von $C_{a}$ zu $g$ teilerfremd, so soll $C_{a}$ \so{eine Einheitsklasse}, jede Zahl~$A$ von $C_{a}$ \so{eine Einheit modulo~$g$} genannt werden. Aus der soeben durchgeführten Betrachtung für einen beliebigen Divisor~$d_{a}$ ergibt sich also für $d = 1$ der Satz:
\begin{Theorem}
Eine Zahl
\[
e \equiv \epsilon_{p}P + \epsilon_{q}Q + \dots + \epsilon_{r}R\ (\mod.~g)
\]
\Pg{97} ist dann und nur dann eine Einheit modulo~$g$ oder also zu $g$ teilerfremd, wenn keine der Zahlen $\epsilon_{p}$,~$\epsilon_{q}$,~\dots~$\epsilon_{r}$ durch die ihr zugeordnete Primzahl $p$,~$q$,~\dots~$r$ teilbar ist, wenn also $\epsilon_{p}$,~\dots~$\epsilon_{r}$ bzw.\ zu $p$,~\dots~$r$ teilerfremd sind.
\end{Theorem}

Nach dem Vorgange von \so{Gauss} (Disq.\ Arithm.\ art.~38) bezeichnen wir die Anzahl der Einheitsklassen modulo~$g$ oder, was dasselbe ist, die Anzahl der modulo~$g$ inkongruenten zu $g$ teilerfremden ganzen Zahlen durch~$\phi(g)$. Nach den soeben abgeleiteten Resultaten ist es leicht, diese Anzahl für ein beliebiges $g$ zu finden.

Ist zunächst speziell $g = p^{k}$ eine beliebige Primzahlpotenz, so ist $P = 1$, und eine modulo $g = p^{k}$ reduzierte ganze Zahl:
\[
a_{0} = a^{(0)} + a^{(1)}p + a^{(2)}p^{2} + \dots + a^{(k-1)}p^{k-1}\quad
(a^{(i)} = 0, 1, \dots p - 1)
\]
ist dann und nur dann eine Einheit modulo~$p^{k}$, wenn sie nicht durch $p$ teilbar, wenn also $a^{(0)}$ nicht Null ist. Da nun alle durch $p$ teilbaren Zahlen dieser Reihe in der Form
\[
a^{(1)}p + a^{(2)}p^{2} + \dots + a^{(k-1)}p^{k-1}\quad
(a^{(i)} = 0, 1, \dots p - 1)
\]
enthalten sind, ihre Anzahl also offenbar gleich $p^{k-1}$ ist, so ergibt sich die Anzahl aller inkongruenten Einheiten modulo~$p^{k}$
\[
\Tag{(9)}
\phi(p^{k}) = p^{k} - p^{k-1} = p^{k} \left(1 - \frac{1}{p}\right).
\]

Ist nun allgemein wie vorher $g = p^{k} q^{l} \dots r^{m}$ eine beliebig zusammengesetzte Zahl, so ist nach dem oben Bewiesenen:
\[
e = \epsilon_{p} P + \epsilon_{q} Q + \dots + \epsilon_{r} R
\]
dann und nur dann eine der $\phi(g)$ modulo~$g$ inkongruenten Einheiten, wenn $\epsilon_{p}$ eine der $\phi(p^{k})$ modulo~$p^{k}$ inkongruenten Einheiten, $\epsilon_{q}$~eine der $\phi(q^{b})\Sic{20}$ modulo~$q^{b}\Sic{21}$ inkongruenten Einheiten ist usw. Somit ergibt sich für die gesuchte Anzahl der Einheitsklassen modulo~$g$ die einfache Gleichung:
\begin{gather*}
\Tag{(9^{a})}
\phi(g) = \phi(p^{k}) \phi(q^{l}) \dots \phi(r^{m}) \\
  = p^{k} q^{l} \dots r^{m}
    \left(1 - \frac{1}{p}\right)
    \left(1 - \frac{1}{q}\right) -\Sic{22}
    \left(1 - \frac{1}{r}\right)
  = g \prod \left(1 - \frac{1}{p}\right),
\end{gather*}
\Pg{98} wo das Produkt auf alle in $g$ enthaltenen verschiedenen Primfaktoren zu erstrecken ist. Aus dieser Gleichung kann sofort der weitere Satz abgelesen werden:
\begin{Theorem}
Ist $g = g_{1} g_{2}$ irgendeine Zerlegung von $g$ in zwei \emph{teilerfremde} Faktoren, so ist stets:
\[
\Tag{(9^{b})}
\phi(g) = \phi(g_{1}) \phi(g_{2}).
\]
\end{Theorem}

Hiernach ist es sehr leicht, für die ersten ganzen Zahlen~$g$ die Anzahlen~$\phi(g)$ zu berechnen. So ist~\zB:
\[
\Tag{(10)}
\begin{aligned}
\phi(1) = 1,\quad \phi(2) &= 1,\quad \phi(3) = 2,\quad \phi(4) = 2,\quad \phi(5) = 4, \\
                  \phi(6) &= \phi(2) \phi(3) = 2, \\
\phi(7) = 6,\quad \phi(8) &= 4,\quad \phi(9) = 6,\quad \phi(10) = 4,\quad \phi(11) = 10, \\
                 \phi(12) &= \phi(3) \phi(4) = 4.
\end{aligned}
\]

Die Anzahl~$\phi(g)$ aller modulo~$g$ inkongruenten Einheiten ist stets gerade, sobald $g > 2$ ist; denn zu jeder Einheit~$e$ gehört eine andere Einheit~$-e$, und es ist allein dann $e \equiv -e\ (\mod.~g)$ wenn~$2e$, also auch $2$ durch $g$ teilbar, wenn also $g$ gleich $1$ oder gleich $2$ ist.

Ganz ebenso einfach kann man jetzt die allgemeinere Frage entscheiden, wie groß die Anzahl der Kongruenzklassen modulo~$g$ ist, welche genau den Divisor~$d$ enthalten, wo
\[
d = p^{k_{0}} p^{l_{0}}\Sic{23} \dots r^{m_{0}}
\]
ein beliebiger Teiler von $g$ ist. Eine Zahl $A = a_{0}\MathOrd{,}a_{1}a_{2} \dots$ besitzt nämlich genau den Teiler~$d$ mit~$g$, wenn in ihrem Anfangsgliede:
\[
a_{0} = \alpha_{p}P + \alpha_{q}Q + \dots + \alpha_{r}R
\]
$\alpha_{p}$~genau durch~$p^{k_{0}}$, $\alpha_{q}$~genau durch $q^{l_{0}}$,~\dots\ teilbar ist. Es muß also~\zB:
\[
\alpha_{p} = p^{k_{0}} (\alpha_{0} + \alpha_{1}p + \dots + \alpha_{k-k_{0}-1} p^{k-k_{0}-1})
\]
sein, wo $\alpha_{0} > 0$ ist, während $\alpha_{1}$,~\dots~$\alpha_{k-k_{0}-1}$ beliebige Zahlen der Reihe $0$,~$1$,~\dots~$p - 1$ sein können. Die Anzahl aller modulo~$p^{k}$ inkongruenten Zahlen dieser Art bestimmt sich also genau wie in~\Eq{(9)} auf der vorigen Seite gleich:
\[
\phi(p^{k-k_{0}}) = p^{k-k_{0}} - p^{k-k_{0}-1}.
\]
\Pg{99} Also ist die Anzahl aller zum Divisor~$d_{0}\Sic{24}$ gehörigen Klassen oder die Anzahl aller modulo~$g$ inkongruenten Zahlen, welche mit $g$ den größten gemeinsamen Teiler~$d$ haben, gleich:
\[
\Tag{(11)}
\phi(p^{k-k_{0}}) \phi(q^{l-l_{0}}) \dots \phi(r^{m-m_{0}}) = \phi(\delta)
\]
wenn
\[
\Tag{(11^{a})}
\delta = p^{k-k_{0}} q^{l-l_{0}} \dots r^{m-m_{0}}
\]
der zu $d = p^{k_{0}} q^{l_{0}} \dots r^{m_{0}}$ komplementäre Teiler von $g = d\delta$ ist.

\begin{Theorem}
Die Anzahl aller Kongruenzklassen, welche einen bestimmten Teiler~$d$ von $g = d\delta$ besitzen, ist also stets gleich~$\phi(\delta)$.
\end{Theorem}

Da nun jede der $g$ Kongruenzklassen $C_{0}$,~$C_{1}$,~\dots~$C_{g-1}$ einen der Teiler~$d$ von $g$ besitzt, so muß die Summe der Anzahlen~$\phi(\delta)$ erstreckt über alle Teiler~$d$ oder, was dasselbe ist, erstreckt über alle Teiler~$\delta$ von $g$ gleich $g$ sein. Es ergibt sich also der Satz:
\begin{Theorem}
Ist $g$ eine beliebige ganze Zahl, so ist
\[
\Tag{(12)}
\sum_{\delta/g} \phi(\delta) = g,
\]
wenn die Summe über alle Teiler von $g$ einschließlich $1$ und $g$ erstreckt wird.
\end{Theorem}

So ist \zB\ nach der Tabelle~\Eq{(10)}:
\begin{align*}
 9 &= \phi(1) + \phi(3) + \phi(9) = 1 + 2 + 6 \\
12 &= \phi(1) + \phi(2) + \phi(3) + \phi(4) + \phi(6) + \phi(12) \\
   &= 1 + 1 + 2 + 2 + 2 + 4.
\end{align*}

\Sect{5-6}{\S~6.}{Die Einheiten und die Einheitsklassen. Der Fermatsche Satz für endliche Gruppen.}{§ 6. Die Einheiten und die Einheitsklassen. Der Fermatsche Satz für endliche Gruppen.}

Ich betrachte jetzt genauer die $g$-adischen Einheiten und die aus ihnen gebildeten Einheitsklassen. Sind
\[
E = e_{0} + e_{1}g + \dots,\quad
E' = e'_{0} + e'_{1}g + \dots
\]
zwei beliebige Einheiten, deren Anfangsglieder $e_{0}$~und~$e'_{0}$ also zu $g$ teilerfremd sind, so ist ihr Produkt
\[
EE' = e_{0}e'_{0} + (e_{0}e'_{1} + e_{1}e'_{0})g + \dots
\]
\Pg{100} offenbar wieder eine Einheit. Sind also $C_{e_{0}}$~und~$C_{e'_{0}}$ die beiden zugehörigen Einheitsklassen, so ist ihr Produkt $C_{e_{0}} C_{e'_{0}} = C_{e_{0}e'_{0}}$ wieder eine solche:
\begin{Theorem}
Das Produkt beliebig vieler Einheitsklassen ist also wieder eine Einheitsklasse. Die $\phi(g)$ Einheitsklassen bilden demnach einen Bereich, in dem die Multiplikation unbeschränkt und eindeutig ausführbar ist.
\end{Theorem}

Ich zeige jetzt weiter, daß auch die Division durch eine Einheit~$E$ im Ringe~$R(g)$ unbeschränkt und eindeutig ausführbar ist, daß nämlich die Gleichung:
\[
\Tag{(1)}
EY = B
\]
stets eine eindeutig bestimmte Lösung besitzt, wenn $E$~eine Einheit, $B$~eine beliebige Zahl bedeutet. Diese Lösung soll dann durch $Y = \dfrac{B}{E}$ bezeichnet und der \so{Quotient von $B$~und~$E$} genannt werden. Dazu beweise ich den folgenden speziellen Satz:
\begin{Theorem}
Ist $E$ eine beliebige Einheit, so gibt es stets eine einzige Zahl~$X$, welche der Gleichung
\[
\Tag{(2)}
EX = 1
\]
genügt; diese Zahl~$X$ soll dann durch $E^{-1}$ oder durch $\dfrac{1}{E}$ bezeichnet und \so{die zu $E$ reziproke Zahl} genannt werden.
\end{Theorem}

Daß zunächst \emph{eine} Lösung $X = x_{0} + x_{1}g + \dots$ dieser Gleichung existiert, erkennt man leicht: Die Gleichung:
\begin{align*}
\Tag{(2^{a})}
EX &= e_{0}x_{0} + (e_{1}x_{0} + e_{0}x_{1})g
   + (e_{2}x_{0} + e_{1}x_{1} + e_{0}x_{1}\Sic{25})g\Sic{26} + \dots \\
   &= 1 + 0·g + 0·g^{2} + \dots
\end{align*}
wird nämlich sicher erfüllt, wenn $x_{0}$,~$x_{1}$,~\dots\ so gewählt werden, daß sie die Gleichungen:
\[
\Tag{(2^{b})}
\begin{alignedat}{2}
&e_{0}x_{0}                           &&= 1 \\
&e_{1}x_{0} + e_{0}x_{1}              &&= 0 \\
&e_{2}x_{0} + e_{1}x_{1} + e_{0}x_{2} &&= 0 \\
\DotRow{4}
\end{alignedat}
\]
\Pg{101} befriedigen. Aus ihnen bestimmen sich diese Zahlen $x_{0}$,~$x_{1}$,~$x_{2}$~\dots\ sukzessive folgendermaßen:
\[
\Tag{(2^{c})}
x_{0} = \frac{1}{e_{0}},\quad
x_{1} = -\frac{e_{1}}{e_{0}^{2}},\quad
x_{2} =  \frac{e_{1}^{2} - e_{0}e_{2}}{e_{0}^{3}},\ \dots,
\]
oder übersichtlicher mit Benutzung der Determinanten:
\[
\Tag{(2^{d})}
x_{0} = \frac{1}{e_{0}},\quad
x_{1} = -\frac{e_{1}}{e_{0}^{2}},\quad
x_{2} = +\frac{\begin{vmatrix}e_{1}&e_{0}\\e_{2}&e_{1}\end{vmatrix}}{e_{0}^{3}},\quad
x_{3} = -\frac{\begin{vmatrix}e_{1}&e_{0}&0\\
                              e_{2}&e_{1}&e_{0}\\
                              e_{3}&e_{2}&e_{1}\end{vmatrix}}{e_{0}^{4}},\ \dots.
\]

Alle Koeffizienten stellen sich also als Brüche dar, deren Zähler ganze ganzzahlige Funktionen der~$e_{i}$, also gewöhnliche ganze Zahlen sind, während die Nenner Potenzen der Zahl~$e_{0}$ sind, welche selbst eine Einheit modulo~$g$ ist. Mithin sind alle $x_{i}$ modulo~$g$ ganze Zahlen, also ist die zugehörige Zahl
\[
\Tag{(3)}
X = \frac{1}{E} = E^{-1}
  = \frac{1}{e_{0}} - \frac{e_{1}}{e_{0}^{2}} g
  + \frac{e_{1}^{2} - e_{0}e_{2}}{e_{0}^{3}} g^{2} + \dots
\]
eine \emph{ganze} $g$-adische Zahl. Sie ist auch eine Einheit, da ihr Anfangsglied $\dfrac{1}{e_{0}}$ ebenso wie $e_{0}$ eine Einheit modulo~$g$ ist.

Außer dieser Zahl besitzt die Gleichung $EX = 1$ keine andere Lösung~$X'$; denn aus der Gleichung:
\[
EX' = 1
\]
folgt ja durch Multiplikation mit der soeben bestimmten Zahl~$X$:
\[
(EX)X' = 1·X' = X.
\]

Endlich erkennt man ebenso, daß sich aus~\Eq{(1)} für $Y$ der eindeutig bestimmte Wert:
\[
\Tag{(4)}
Y = BX = B·E^{-1} = \frac{B}{E}
\]
ergibt. Ist speziell auch $B = E' = e'_{0} + e'_{1} g + \dots$ eine Einheit, so ist auch $\dfrac{E'}{E} = E'·\dfrac{1}{E} = \dfrac{e'_{0}}{e_{0}} + \dots$ eine Einheit, weil ihr Anfangsglied $\dfrac{e'_{0} }{ e_{0}}$ zu $g$ teilerfremd ist. \Pg{102}

\begin{Theorem}
Der Quotient zweier Einheiten ist also stets wieder eine Einheit.
\end{Theorem}

Man erkennt so, daß im Gebiete der $g$-adischen Zahlen auch die Division durch Einheiten unbeschränkt und eindeutig ausführbar ist. Wir werden später sehen, daß man nicht durch jede $g$-adische Zahl~$A$ unbeschränkt dividieren kann. Hier werde nur noch erwähnt, daß man auch durch eine Zahl $A = g^{\alpha} E$ eindeutig dividieren kann, wenn $\alpha$~eine positive oder negative ganze Zahl und $E$~eine Einheit ist, denn die Gleichung:
\[
AX = B
\]
hat dann die offenbar eindeutig bestimmte Lösung $X = B\dfrac{1}{A}$, wo $\dfrac{1}{A} = \dfrac{1}{g^{\alpha}}·\dfrac{1}{E}$, und $\dfrac{1}{E}$ die in~\Eq{(3)} angegebene $g$-adische Einheit ist.

Ich übertrage jetzt die soeben für die Einheiten gefundenen Resultate auf die zugehörigen Einheitsklassen. Sind $C_{e_{0}}$~und~$C_{e'_{0}}$ zwei beliebige Einheitsklassen und
\[
E = e_{0} + e_{1}g + \dots,\quad
E' = e'_{0} + e'_{1}g + \dots
\]
zwei Einheiten derselben, so gehört ihr Produkt und ihr Quotient:
\begin{align*}
EE' &= e_{0}e'_{0} + (e_{0}e'_{1} + e_{1}e'_{0})g + \dots \\
\frac{E'}{E} &= \frac{e'_{0}}{e_{0}}
  + \frac{e'_{1}e_{0} - e'_{0}e_{1}}{e_{0}^{2}}g + \dots
\end{align*}
bzw.\ zu den beiden eindeutig bestimmten Einheitsklassen:
\[
C_{e_{0}e'_{0}} \quad\text{und}\quad C_{\efrac{e'_{0}}{e_{0}}}.
\]
Dann sind also für die $\phi(g)$ Einheitsklassen die Rechenoperationen der Multiplikation und der Division durch die Gleichungen:
\[
C_{e}C_{e'} = C_{ee'} \quad\text{und}\quad
\frac{C_{e'}}{C_{e}} = C_{\efrac{e'}{e}}
\]
definiert, und man erkennt die Richtigkeit des Satzes:
\begin{Theorem}
Die $\phi(g)$ Einheitsklassen~$C_{e}$ bilden bei der oben gegebenen Definition der Multiplikation und der Division eine endliche Gruppe oder einen endlichen Strahl, da in ihrem Gebiete die Multiplikation \Pg{103} und die Division unbeschränkt und eindeutig ausführbar ist.
\end{Theorem}

Diese Gruppe muß wie jede Gruppe ein Einheitselement enthalten; dieses ist offenbar die Klasse~$C_{1}$, welche aus allen Einheiten
\[
1\MathOrd{,}\,e_{1}\,e_{2} \dots = 1 + e_{1}g + e_{2}g\Sic{27} + \dots
\]
besteht, deren Anfangsglied in der reduzierten Form gleich Eins ist. Jede solche Einheit soll \so{eine \Example{39}Haupteinheit modulo~$g$} genannt werden; die Klasse~$C_{1}$ der Haupteinheiten nennen wir kürzer \so{die Hauptklasse} und wollen sie, wenn wir mit den Einheitsklassen rechnen, mitunter auch kurz durch $1$ bezeichnen.

Für \emph{jede} endliche Gruppe besteht nun ein Fundamentalsatz, welcher \so{der kleine \Example{25}Fermatsche Satz} genannt zu werden pflegt, weil ein ganz spezieller Teil desselben zuerst von \Name{Fermat} bewiesen worden ist.

\begin{Theorem}
Ist
\[
G = (1, E_{1}, E_{2}, \dots E_{\nu-1})
\]
eine endliche Gruppe von $\nu$ Elementen (in der also Multiplikation und Division unbeschränkt und eindeutig ausführbar sind), so besteht für jedes ihrer Elemente die Gleichung:
\[
\Tag{(5)}
E^{\nu} = 1,
\]
wenn $1$ das Einheitselement von $G$ bedeutet.
\end{Theorem}

Bildet man nämlich die $\nu$~Produkte:
\[
\Tag{(6)}
E·1,\
EE_{1},\
EE_{2},\ \dots\
EE_{\nu-1},
\]
so sind sie zunächst wieder sämtlich Elemente von~$G$, ferner sind sie wegen der Eindeutigkeit der Division alle voneinander verschieden, da aus $EE_{i} = EE_{k}$ durch Division mit $E$ notwendig $E_{i} = E_{k}$ folgt. Daher sind diese Produkte, abgesehen von ihrer Reihenfolge, mit den $\nu$~Elementen $1$,~$E_{1}$,~\dots~$E_{\nu-1}$ von $G$ identisch. Also sind die beiden Produkte:
\[
(E·1)(EE_{1}) \dots (EE_{\nu-1}) = E^{\nu} (1\,E_{1} \dots E_{\nu-1})
\]
\Pg{104} und $(1·E_{1} \dots E_{\nu-1})$ einander gleich, und aus der so sich ergebenden Gleichung:
\[
E^{\nu} (1·E_{1} \dots E_{\nu-1}) = (1·E_{1} \dots E_{\nu-1})
\]
folgt durch Division mit $(1·E_{1} \dots E_{\nu-1})$ wirklich
\[
E^{\nu} = 1.
\]

Verstehen wir jetzt unter $G = (1, E_{1}, \dots E_{\nu-1})$, speziell die Gruppe der Einheitsklassen, für welche also $\nu = \phi(g)$ ist, so lehrt der soeben bewiesene Fermatsche Satz, daß die \Ordsup{$\phi(g)$}{-te}~Potenz jeder Einheitsklasse gleich der Hauptklasse ist. Überträgt man diese Aussage von den Klassen auf ihre Elemente, so ist ihr Inhalt folgender: Das Produkt von irgendwelchen $\nu$~Zahlen einer und derselben Einheitsklasse~$C_{e}$, insbesondere also auch die \Ordsup{$\nu$}{-te}~Potenz jeder beliebigen Einheit $E = e\MathOrd{,}e_{1} e_{2} \dots$ ist stets eine Haupteinheit $1$,~$e'_{1}$,~$e'_{2}$~\dots\Sic{28}. Betrachtet man diese Beziehung als eine Kongruenz modulo~$g$, so ergibt sich der Satz:
\begin{Theorem}
Ist $g$ eine beliebige ganze Zahl, $\phi(g)$~die Anzahl aller modulo~$g$ inkongruenten Zahlen, welche zu $g$ teilerfremd sind, und ist $e$ irgendeine dieser Zahlen, so besteht immer die Kongruenz:
\[
\Tag{(7)}
e^{\phi(g)} \equiv 1 \ (\mod.~g).
\]
\end{Theorem}

Ist speziell $g = p^{k}$ eine Primzahlpotenz, so ist $\phi(p^{k}) = p^{k} - p^{k-1}$, so daß hier für jede durch $p$ nicht teilbare Zahl stets die Kongruenz:
\[
\Tag{(8)}
e^{p^{k} - p^{k-1}} \equiv 1 \ (\mod.~p^{k})
\]
erfüllt ist. Insbesondere ist also für $k = 1$
\[
\Tag{(8^{a})}
e^{p-1} \equiv 1 \ (\mod.~p);
\]
dies ist der zuerst von Fermat bewiesene Satz.

Für den Modul $9 = 3^{2}$ ist \zB\ $\phi(9) = 6$, und die sechs Zahlen $(1, 2, 4, 5, 7, 8)$ bilden ein vollständiges System aller modulo~$9$ inkongruenten Einheiten; wirklich ist hier, wie man sich durch Ausrechnung (wobei Vielfache von $9$ immer fortgelassen werden können) leicht überzeugt:
\[
1^{6} \equiv 2^{6} \equiv 4^{6} \equiv 5^{6} \equiv 7^{6} \equiv 8^{6} \equiv 1 \ (\mod.~9).
\]

\Pg{105} Ich beweise jetzt einen zweiten Fundamentalsatz für endliche Gruppen $G = (1, E_{1}, \dots E_{\nu-1})$, welcher in der ganzen Zahlentheorie immer wieder zur Anwendung kommt.

Ist $E$ irgend ein Element einer endlichen Gruppe~$G$ von $\nu$~Elementen, so bilden, wie bereits \aSeite{12} erwähnt wurde, alle Potenzen
\[
(\dots E^{r} \dots) = (\dots E^{-2}, E^{-1}, 1, E, E^{2}, \dots)
\]
von $E$, bei denen allgemein $E^{-r}$ das zu $E^{r}$ reziproke Element bedeutet, für sich eine Untergruppe von~$G$, welche \aaO\ die zu $E$ gehörige Untergruppe von $G$ genannt wurde. Da somit auch diese Gruppe endlich ist, so müssen in der unendlichen Reihe dieser Potenzen von $E$ gewisse einander gleich sein. Es seien in dieser Gruppe~$E^{r}$ und $E^{r+d}$ die beiden ersten Elemente mit nicht negativen Exponenten, welche einander gleich sind; dann muß $r = o\Sic{29}$ sein, da anderenfalls aus der Gleichung $E^{r} = E^{r+d}$ sofort $1 = E^{d}$ folgen würde. Ist $E^{d}$ die kleinste positive Potenz von~$E$, welche gleich Eins ist, so sagen wir $E$ \so{gehört zum Exponenten~$d$}; alsdann sind die Elemente
\[
1,\ E,\ E^{2},\ \dots\ E^{d-1}
\]
alle voneinander verschieden. Ist dagegen $k' = k + rd$ irgendeine positive Zahl, welche größer oder gleich $d$ ist, so folgt aus der Gleichung:
\[
E^{k'} = E^{k+rd} = E^{k}(E^{d})^{r} = E^{k},
\]
daß $E^{k'}$ derjenigen Potenz~$E^{k}$ in jener Reihe gleich ist, deren Exponent kongruent~$k'$ modulo~$d$ ist. Endlich folgt aus der Gleichung $E^{k}E^{d-k} = 1$, welche für jedes $k \leqq d$ besteht, daß allgemein
\[
E^{-k} = E^{d-k}
\]
ist, daß also die Reihe $(E^{-d}, E^{-(d-1)}, \dots E^{-1})$ der $d$ ersten negativen Potenzen mit der Reihe $(1, E, E^{2}, \dots E^{d-1})$ übereinstimmt. Aus diesen beiden Betrachtungen zusammengenommen folgt also, daß die ganze zu $E$ gehörige Untergruppe $(\dots E^{r} \dots)$ aller positiven und negativen Potenzen von $E$ aus der sich immer wiederholenden Periode
\[
(\dots 1, E, E^{2}, \dots E^{d-1}, 1, E, E^{2}, \dots E^{d-1}, \dots)
\]
der $d$ voneinander verschiedenen Potenzen von $E$ besteht. Zwei Potenzen $E^{k}$~und~$E^{k'}$ mit positiven oder negativen Exponenten sind \Pg{106} einander stets und nur dann gleich, wenn ihre Exponenten modulo~$d$ kongruent sind. Speziell sind allein die Potenzen von $E$ gleich Eins, deren Exponent ein Multiplum von $d$ ist. Da nun nach dem Fermatschen Satze $E^{\nu} = 1$ ist, so ist auch $\nu$ ein Vielfaches von~$d$. Somit ergibt sich der folgende wichtige Satz:
\begin{Theorem}
Jedes Element einer endlichen Gruppe \Ordsup{$\nu$}{-ter}~Ordnung gehört zu einem Exponenten~$d$, welcher ein Teiler von $\nu$ ist.
\end{Theorem}
So gehören \zB\ für den Modul~$9$ von den $\phi(9) = 6$ inkongruenten Einheiten $(1, 2, 4, 5, 7, 8)$\; $1$~zum Exponenten~$1$, $8 \equiv -1$, zu $2$,~$7$ und~$4$ zum Exponenten~$3$, und $2$~und~$5$ zu~$6$. Ebenso gehören von den $\phi(20) = 8$ Einheiten $(±1, ±3, ±7, ±9)$ drei, nämlich $±9$~und~$-1$ zum Exponenten~$2$, und $4$, nämlich $±3$,~$±7$, zum Exponenten~$4$.

Durch die Darstellung der $g$-adischen Zahlen in der additiven und der multiplikativen Normalform wird die Ausführung der elementaren Rechenoperationen im Ringe~$R(g)$ der allgemeinen $g$-adischen Zahlen vollständig und eindeutig reduziert auf die Ausführung derselben Operationen in den Ringen $R(p)$,~$R(q)$,~\dots~$R(r)$, deren Grundzahlen alle diejenigen verschiedenen Primzahlen $p$,~$q$,~\dots~$r$ sind, welche in $g$ enthalten sind.

Daher wollen wir uns in den nächsten Kapiteln zunächst mit der genauen Untersuchung der $p$-adischen Zahlen beschäftigen, deren Grundzahl~$p$ eine beliebige Primzahl ist, und nachher die hier gefundenen Resultate auf die $g$-adischen Zahlen ausdehnen.

\setcounter{footnote}{0}\PaperStart{8}{Sechstes Kapitel. Der Körper K(p) der p-adischen Zahlen, deren Grundzahl eine beliebige Primzahl ist.}
\PartTitle{\Pg{107}Sechstes Kapitel.}{Der Körper~$K(p)$ der $p$-adischen Zahlen, deren Grundzahl eine beliebige Primzahl~ist.}
\Sect{6-1}{\S~1.}{Die elementaren Rechenoperationen im Körper~$K(p)$ der $p$-adischen Zahlen.}{§ 1. Die elementaren Rechenoperationen im Körper K(p) der p-adischen Zahlen.}

Es sei jetzt $p$ eine beliebige Primzahl; wir betrachten den Bereich aller $p$-adischen Zahlen
\[
A = a_{\alpha}p^{\alpha} + a_{\alpha+1}p^{\alpha+1} + \dots \ (p),
\]
deren Koeffizienten modulo~$p$ ganze rationale oder auch ganze $p$-adische Zahlen sein können. Wir setzen, falls $A \neq 0$ ist, diese Darstellung bereits so umgeformt voraus, daß der Anfangskoeffizient~$a_{\alpha}$ durch $p$ nicht teilbar ist. Jeder solchen Zahl~$A$ ordnen wir dann eine \so{\Example{58}Ordnungszahl} zu, nämlich den Exponenten~$\alpha$ ihres Anfangsgliedes. Der einen Zahl
\[
0 = 0 + 0·p + 0·p^{2} + \dots
\]
müssen wir konsequenterweise die Ordnungszahl $\alpha = +\infty$ zuordnen. Dann besitzt jede Zahl~$A$ eine eindeutig bestimmte positive, verschwindende oder negative Ordnungszahl~$\alpha$, und umgekehrt gehören zu jeder gewöhnlichen ganzen Zahl~$\alpha$, die auch gleich $+\infty$ sein kann, $p$-adische Zahlen, welche gerade diese Ordnungszahl haben. Dagegen enthält $R(p)$ keine Zahl, welche die Ordnungszahl~$-\infty$ hat, da jede Zahl~$A$ höchstens mit einer \emph{endlichen} Anzahl negativer Potenzen von $p$ beginnt. \Pg{108}

Wir nennen $A$~eine \so{ganze} oder eine \so{gebrochene $p$-adische Zahl}, je nachdem ihre Ordnungszahl~$\alpha$ nicht negativ oder negativ ist. Ist $A$ speziell die $p$-adische Entwicklung einer rationalen Zahl, so ist sie nach dieser Definition ganz oder gebrochen, je nachdem die zugehörige rationale Zahl modulo~$p$ ganz oder gebrochen ist.

Nach der auf \Seite{96} unten gegebenen Definition ist eine ganze $p$-adische Zahl $E = e_{0} + e_{1}p + \dots$ eine Einheit, wenn $(e_{0}, p) = 1$, wenn also $e_{0}$ nicht durch $p$ teilbar ist; es gilt also der Satz:
\begin{Theorem}
Eine Zahl
\[
E = e_{0} + e_{1} p + e_{2} p^{2} + \dots
\]
ist stets und nur dann eine Einheit, wenn ihre Ordnungszahl Null ist.
\end{Theorem}

Jede ganze oder gebrochene Zahl außer Null läßt sich auf eine einzige Weise in der Form
\[
A = p^{\alpha}(a_{\alpha} + a_{\alpha+1}p + \dots) = p^{\alpha} E
\]
darstellen, wo $E$~eine Einheit und $\alpha$~die Ordnungszahl von $A$ ist. Diese höchste in $A$ enthaltene Potenz~$p^{\alpha}$ von $p$ soll der \so{\Example{2}absolute Betrag von~$A$} genannt und durch
\[
|A| = p^{\alpha}
\]
bezeichnet werden.

Im vorigen Kapitel ist bereits bewiesen worden, daß der Bereich $R(g)$ aller $g$-adischen Zahlen einen Zahlenring bildet, da in ihm die ersten sechs Grundgesetze des ersten Kapitels gelten, also speziell die Addition, Subtraktion und Multiplikation unbeschränkt und eindeutig ausführbar sind. Ich zeige jetzt, daß, falls die Grundzahl eine Primzahl~$p$ ist, allerdings auch nur unter dieser Voraussetzung, auch das siebente Grundgesetz von der unbeschränkten und eindeutigen Division erfüllt ist, daß also der Bereich $R(p)$ aller $p$-adischen Zahlen einen Körper~$K(p)$ darstellt, in dem alle vier elementaren Rechenoperationen unbeschränkt und eindeutig ausführbar sind. Ich beweise also folgenden Satz:
\begin{Theorem}
Ist $A$ eine von Null verschiedene, $B$~eine ganz beliebige $p$-adische Zahl, so gibt es stets eine einzige $p$-adische Zahl~$X$, für welche \Pg{109}
\[
\Tag{(1)}
AX = B \ (p)
\]
ist. Diese Zahl~$X$ wird durch $\dfrac{B}{A}$ bezeichnet und \so{der Quotient von $B$ und~$A$} genannt.
\end{Theorem}

Die Richtigkeit dieses wichtigen Satzes folgt einfach aus der Tatsache, daß im Bereiche $R(p)$ jede Zahl~$A$ in der Form~$p^{\alpha}E$ darstellbar ist, wo $E$~eine $p$-adische Einheit bedeutet. Nach dem auf \Seite{102} oben bewiesenen Satze besitzt nämlich dann die Gleichung~\Eq{(1)} die eindeutig bestimmte Lösung:
\[
\Tag{(1^{a})}
X = \frac{B}{A} = p^{-\alpha}·B·E^{-1},
\]
wo $E^{-1}$ die zu $E$ reziproke Einheit bedeutet.

Damit ist also die Gültigkeit des siebenten Grundgesetzes vollständig bewiesen. Da somit der Ring~$R(p)$ der $p$-adischen Zahlen ein Körper ist, so wollen wir ihn von nun an stets durch $K(p)$ bezeichnen.

Die Division einer $p$-adischen Einheit $B = b_{0}\MathOrd{,}\,b_{1}\,b_{2} \dots$ durch eine andere $A = a_{0}\MathOrd{,}\,a_{1}\,a_{2}\dots$, deren unbeschränkte und eindeutige Ausführbarkeit wir soeben nachgewiesen haben, läßt sich praktisch genau so ausführen, wie die eines Dezimalbruches durch einen andern; nur muß auch hier genau wie bei der Ausführung der Multiplikation die Operation bei den Anfangsgliedern $b_{0}$~und~$a_{0}$ begonnen und dann sukzessive von links nach rechts fortgeführt werden. Um die Division einer reduzierten Einheit $b_{0}\MathOrd{,}\,b_{1}\,b_{2} \dots$ durch eine andere $a_{0}\MathOrd{,}\,a_{1}\,a_{2} \dots$ durchzuführen, dividiere man also zunächst $b_{0}$ durch~$a_{0}$, \dh\ man bestimme, am leichtesten durch Probieren, die reduzierte Zahl~$x_{0}$, für welche $a_{0} x_{0} \equiv b_{0}\ (\mod.~p)$ ist, bilde dann die Differenz $B - Ax_{0}$, oder ausgeführt
\[
\begin{array}{c@{\,}r@{\,}r@{\,}r@{\,}l}
 &     b_{0}, &      b_{1} &      b_{2} & \dots \\
-&x_{0}a_{0}, & x_{0}a_{1} & x_{0}a_{2} & \dots \\
\cline{2-5}\Strut
 &        0,  &     b_{1}' &     b_{2}' & \dots\rlap{,}
\end{array}
\]
und behandle diese Differenz dann genau in derselben Weise weiter. So ist \zB\ für die Grundzahl $p = 5$: \Pg{110}
\[
\begin{array}{l@{\,}*{6}{l}}
\multicolumn{7}{l}{
  \rlap{$3\MathOrd{,}12 : 4\MathOrd{,}21
    = 2\MathOrd{,}\,\overline{4220}\,\overline{4220} \dots\ (5)$,}} \\
3\MathOrd{,} &0&3 \\
\cline{1-7}\Strut
             &1&4&4&4& \rlap{\,\dots} \\
             &1&1&1&1& \\
\cline{2-7}\Strut
             & &3&3&3&4&4 \rlap{\,\dots} \\
             & &3&0&3 \\
\cline{3-7}\Strut
             & & &3&0&4&4 \rlap{\,\dots} \\
             & & &3&0&3& \\
\cline{4-7}\Strut
             & & & &0&1&444 \rlap{\,\dots} \\
             & & & & &1&111 \\
\cline{6-7}\Strut
             & & & & & &33344 \rlap{\,\dots} \\
             & & & & & &\Z\Z\vdots
\end{array}
\]
und man sieht, wie beiläufig bemerkt werden mag, daß dieser Quotient periodisch ist.

Sind
\[
E = e_{0}\MathOrd{,}e_{1}\,e_{2}\dots \quad\text{und}\quad
E' = e'_{0}\MathOrd{,}e'_{1}\,e'_{2} \dots
\]
zwei beliebige Einheiten, so sind, wie auf \Seite{100} und 102 allgemein bewiesen wurde, ihr Produkt und ihr Quotient
\begin{gather*}
EE' = e_{0}e'_{0} + p (e_{0}e'_{1} + e_{1}e'_{0}) + \dots \\
\frac{E}{E'} = \frac{e_{0}}{e'_{0}} + p\frac{e_{1}e'_{0} - e_{0}e'_{1}}{{e'_{0}}^{2}} + \dots
\end{gather*}
gleichfalls Einheiten. Hieraus folgt sofort der allgemeine Satz:
\begin{Theorem}
Die Ordnungszahl eines Produktes ist gleich der Summe der Ordnungszahlen seiner Faktoren; die Ordnungszahl eines Quotienten ist die Differenz der Ordnungszahlen von Zähler und Nenner.
\end{Theorem}

Denn aus den Gleichungen $A = p^{\alpha} E_{1}$, $B = p^{\beta} E_{2}$ folgt ja:
\[
AB = p^{\alpha+\beta} E_{1}E_{2},\quad
\frac{A}{B} = p^{\alpha-\beta} \frac{E_{1}}{E_{2}},
\]
und $E_{1} E_{2}$ sowohl als $\dfrac{E_{1}}{E_{2}}$ sind wieder Einheiten. \Pg{111}

Als eine einfache Anwendung dieser Betrachtungen löse ich die für die Folge wichtige Aufgabe, die Ordnungszahl~$\mu_{m}$ des Produktes:
\[
m! = 1·2\dots m
\]
der $m$ ersten Zahlen für den Bereich von $p$ zu bestimmen, wenn $m$ beliebig gegeben ist.

Hierzu führt wohl am einfachsten der folgende leicht zu beweisende Satz:
\begin{Theorem}
Die Ordnungszahl~$\nu$ einer beliebigen ganzen rationalen Zahl~$n$ ist gleich
\[
\Tag{(2)}
\nu = \frac{s_{n-1} - s_{n} + 1}{p - 1},
\]
wenn allgemein $s_{r}$ die $p$-adische Ziffersumme der ganzen Zahl~$r$ bei ihrer Darstellung in der reduzierten Form bedeutet.
\end{Theorem}

Ist nämlich
\[
n = 0\MathOrd{,}0\,0\dots 0\,a_{\nu}\,a_{\nu+1} \dots a_{r}\ (p)
\]
die Darstellung dieser Zahl~$n$ in der reduzierten Form, so ist
\[
n - 1 = p{-}1\MathOrd{,}\ p{-}1 \dots p{-}1\ a_{\nu}{-}1\ a_{\nu+1} \dots a_{r} \ (p),
\]
und aus den beiden Ziffernsummen:
\begin{alignat*}{2}
&s_{n}   &&= a_{\nu} + a_{\nu+1} + \dots + a_{r} \\
&s_{n-1} &&= \nu(p - 1) + (a_{\nu} - 1) +  a_{\nu+1} + \dots + a_{r}
\end{alignat*}
folgt in der Tat durch Subtraktion die obige Gleichung für die Ordnungszahl~$\nu$, welche auch für $n = 1$ gilt, da ja die Ziffernsumme~$s_{0}$ von Null gleich Null ist.

Aus dieser Formel folgt sofort für die Ordnungszahl~$\mu_{m}$ des Produktes $1·2·3\dots m = m!$ die Gleichung:
\[
\Tag{(3)}
\mu_{m} = \frac{1}{p - 1} \sum_{n=1}^{m} (s_{n-1} - s_{n} + 1) = \frac{m - s_{m}}{p - 1}
\]
\dh\ es gilt der Satz:
\begin{Theorem}
Ist $m = a_{0}\MathOrd{,}a_{1} \dots a_{r}$ die Darstellung einer beliebigen gewöhnlichen ganzen Zahl in der reduzierten Form, so ist das Produkt~$m!$ \Pg{112} genau durch $p^{\efrac{m-s_{m}}{p-1}}$ teilbar, wenn $s_{m} = a_{0} + a_{1} + \dots +a_{r}$ die $p$-adische Ziffernsumme von~$m$ bedeutet.
\end{Theorem}

\Sect{6-2}{\S~2.}{Die Anordnung der $p$-adischen Zahlen nach ihrer Größe.}{§ 2. Die Anordnung der p-adischen Zahlen nach ihrer Größe.}

Der im Anfang des vorigen Paragraphen eingeführte Begriff der Ordnungszahl der $p$-adischen Zahlen gibt uns die Möglichkeit, diese Zahlen nach ihrer Größe für den Bereich von $p$ so einzuteilen, daß viele Sätze über die Größenordnung der gewöhnlichen rationalen oder irrationalen Zahlen auch für die $p$-adischen Zahlen gültig bleiben; während sie aber dort \zT~schwierig zu beweisen sind, ist ihre Richtigkeit für unsere $p$-adischen Zahlen meistens fast evident.

\begin{Theorem}
Von zwei Zahlen $\gamma$~und~$\delta$ soll $\gamma$ für den Bereich von $p$ \so{kleiner} als $\delta$ heißen ($\gamma < \delta\ (p)$), wenn die Ordnungszahl von $\gamma$ größer als die von $\delta$ ist, wenn also \zB\ für den Fall, daß $\gamma$ und $\delta$ ganz sind, für ihre $p$-adischen Darstellungen
\[
\gamma = 0\MathOrd{,}0\dots 0\,c_{r}\,c_{r+1}\dots, \quad
\delta = 0\MathOrd{,}0\dots 0\,d_{s}\,d_{s+1}\dots
\]
$r$ größer als $s$ ist, mithin $\gamma$ mehr Nullen hinter dem Komma hat als~$\delta$. Die beiden Zahlen sollen für den Bereich von $p$ \so{äquivalent} oder \so{von gleicher Größe} heißen ($\gamma \sim \delta\ (p)$), wenn $r$ gleich $s$ ist, wenn sie also die gleiche Ordnungszahl haben.
\end{Theorem}

So ist \zB\
\[
36 < 12\ (3),\quad
6 \sim 15\ (3),
\]
weil $36 = 0\MathOrd{,}0\,1\,1\ (3)$ die Ordnungszahl~$2$ hat, während $12 = 0\MathOrd{,}1\,1\ (3)$ von der ersten Ordnung ist; $6$~und~$15$ sind aber beide von der ersten Ordnung, also wirklich äquivalent.

Ist $\gamma \lesssim \delta$, so besteht eine Gleichung
\[
\gamma = \delta g,
\]
wo $g$ eine \emph{ganze} $p$-adische Zahl bedeutet, \dh\ allein unter dieser Voraussetzung ist $\gamma$ durch $\delta$ teilbar. Eine Zahl~$\gamma$ ist also durch jede äquivalente und durch jede größere Zahl teilbar, aber durch keine kleinere Zahl. \Pg{113}

Bekanntlich werden die gewöhnlichen komplexen Zahlen $a + bi$ vom gleichen absoluten Betrag $r = \sqrt{a^{2} + b^{2}}$ geometrisch als Punkte eines und desselben um den Anfangspunkt als Mittelpunkt mit dem Radius~$r$ beschriebenen Kreises in der komplexen Zahlenebene repräsentiert. Ähnlich wollen wir, wenn es einmal im Interesse der Anschaulichkeit erwünscht sein sollte, alle äquivalenten $p$-adischen Zahlen $A$,~$A'$,~$A''$,~\dots, deren absoluter Betrag $|A| = p^{\alpha} = |A'| = |A''| = \dots$ derselbe ist, in irgendeiner Anordnung durch Punkte eines um den Anfangspunkt als Mittelpunkt mit dem Radius $\dfrac{1}{p^{\alpha}} = \dfrac{1}{|A|}$ beschriebenen Kreises repräsentieren, ohne daß jedoch hier auch umgekehrt jedem Punkt dieses Kreises eine $p$-adische Zahl zu entsprechen braucht, wie dies bei den komplexen Zahlen der Fall ist. Dann entsprechen also allen $p$-adischen Zahlen der Ordnungszahlen \dots~$-2$, $-1$, $0$, $1$, $2$,~\dots\ Punkte der konzentrischen Kreise mit den Radien \dots~$p^{2}$, $p$, $1$, $\dfrac{1}{p}$, $\dfrac{1}{p^{2}}$,~\dots; dem Anfangspunkt selbst entspricht die Zahl Null, deren Ordnung ja gleich $+\infty$ ist, und von zwei Zahlen $\gamma$~und~$\delta$ ist $\gamma$ die kleinere, wenn der ihr zugeordnete Punkt näher am Nullpunkt liegt als der zu $\delta$ gehörige. Man könnte auch allen Zahlen mit derselben Ordnungszahl~$\alpha$ den einen Punkt~$P_{\alpha}$ zuordnen, welcher auf einer Achse die Abszisse $p^{-\alpha}$ besitzt.

In der Theorie der algebraischen Zahlen muß der Bereich der rationalen $p$-adischen Zahlen in der Weise erweitert werden, daß zu ihnen auch solche Zahlen
\[
\alpha = a_{r} p^{\efrac{r}{n}} + a_{r+1} p^{\efrac{r+1}{n}} + \dots
\]
hinzutreten, welche nach gebrochenen Potenzen von $p$ mit modulo~$p$ ganzen Koeffizienten fortschreiten; eine solche Zahl~$\alpha$ besitzt, falls ihr Anfangskoeffizient wieder als Einheit modulo~$p$ vorausgesetzt wird, die gebrochene Ordnungszahl $d = \dfrac{r}{n}$. Auch in diesem allgemeinen Falle können wir den Zahlen~$\alpha$ einer bestimmten gebrochenen Ordnungszahl~$d$ Peripheriepunkte des um den Nullpunkt mit dem Radius~$p^{-d}$ beschriebenen Kreises zuordnen. Die im folgenden ausgesprochenen Sätze über die Größenverhältnisse der rationalen Zahlen gelten dann, \Pg{114} wie hier nur erwähnt werde, genau ebenso für diese algebraischen Zahlen mit gebrochenen Ordnungszahlen.

Sind $\gamma_{1}$,~$\gamma_{2}$,~\dots~$\gamma_{\nu}$ sämtlich nicht größer als~$\delta$, sind also alle diese Zahlen durch $\delta$ teilbar, so gilt offenbar dasselbe von ihrer Summe:
\[
\gamma_{1} + \gamma_{2} + \dots + \gamma_{\nu}.
\]
Ist also speziell $\gamma \lesssim \delta$, so ist auch für jede natürliche Zahl~$\nu$: $\nu\gamma \lesssim \delta$, was auch an sich klar ist, da ja jede ganze Zahl $\nu \lesssim 1\ (p)$ ist.

Wir haben hier also eine Größenanordnung der $p$-adischen Zahlen, welche insofern ganz wesentlich von der der gewöhnlichen Zahlen abweicht, als das sog.\ \emph{Axiom des Messens} oder das \emph{Archimedische Axiom} für sie nicht gilt, nach welchem ein genügend hohes Multiplum~$\nu\gamma$ einer jeden, wenn auch noch so kleinen Zahl~$\gamma$ größer ist als jede beliebig große vorgegebene Zahl. Um so merkwürdiger ist es, daß bei dieser vollständig anderen Größenanordnung der $p$-adischen Zahlen, wie wir zeigen werden, die Fundamentalsätze der Algebra, der Reihentheorie, der Differentialrechnung und der Funktionentheorie gültig bleiben, aber allerdings völlig andere Eigenschaften der untersuchten Zahlen und Funktionen enthüllen.

\Sect{6-3}{\S~3.}{Grenzwerte von Reihen $p$-adischer Zahlen.}{§ 3. Grenzwerte von Reihen p-adischer Zahlen.}

Es sei
\[
\Tag{(1)}
s_{0},\ s_{1},\ s_{2},\ \dots
\]
eine unendliche Reihe von gesetzmäßig gebildeten $p$-adischen Zahlen, welche, so weit man will, berechnet werden können. Gibt es dann eine $p$-adische Zahl~$s$ von der Beschaffenheit, daß, wie klein auch $\delta$ gewählt werde, für ein genügend großes~$n$
\[
\Tag{(2)}
s - s_{\nu} < \delta\ (p)
\]
wird, sobald $\nu > n$ ist, so sagt man, die Reihe~\Eq{(1)} \so{besitzt den \Example{32}Grenzwert~$s$}, oder sie \so{konvergiert gegen~$s$}, und man drückt diese Beziehung durch die Gleichung
\[
\Tag{(3)}
\lim_{\nu=\infty} s_{\nu} = s\ (p)
\]
aus. \Pg{115}

So konvergiert \zB\ die Reihe der $p$-adischen Zahlen:
\begin{align*}
&s_{1} = 1\MathOrd{,}1\,1\,1\,1 \dots,\quad
 s_{2} = 1\MathOrd{,}2\,2\,2\,2 \dots,\quad
 s_{3} = 1\MathOrd{,}2\,3\,3\,3 \dots,\\
&s_{4} = 1\MathOrd{,}2\,3\,4\,4 \dots,\ \dots
\end{align*}
offenbar gegen die $p$-adische Zahl
\[
s = 1\MathOrd{,}2\,3\,4\,5\,6 \dots,
\]
weil
\[
s - s_{\nu} = 0\MathOrd{,}0\,0 \dots 1\,2\,3 \dots
  = p^{\nu} + 2p^{\nu+1} + \dots < p^{n}
\]
ist, sobald $\nu > n$ gewählt ist.

Ist ferner \zB\
\[
A = a_{0} + a_{1} p + a_{2} p^{2} + \dots\ (p)
\]
eine beliebige $p$-adische Zahl, so konvergiert die Reihe ihrer Näherungswerte
\[
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1} p,\quad
A^{(2)} = a_{0} + a_{1} p + a_{2} p^{2},\ \dots
\]
eben gegen die Grenze~$A$, weil für ein beliebig kleines $\delta = p^{n}$ alle Differenzen
\[
A - A^{(\nu)} = a_{\nu+1} p^{\nu+1} + a_{\nu+2} p^{\nu+2} + \dots
  < \delta = p^{n}
\]
sind, sobald $\nu \geqq n$ angenommen wird.

Besitzt eine Reihe~\Eq{(1)} den Grenzwert~$s$, so folgt für ein genügend großes $n$ und ein beliebiges positives~$k$ aus den beiden Gleichungen:
\[
s - s_{\nu+k} < \delta,\quad
s - s_{\nu} < \delta\ (p),
\]
daß stets:
\[
\Tag{(4)}
s_{\nu+k} - s_{\nu} < \delta\ (p)
\]
sein muß, sobald nur $\nu$ größer als $n$ ist.

Speziell ergibt sich für $k = 1$, daß die Reihe~\Eq{(1)} nur dann einen Grenzwert haben kann, wenn für ein beliebig kleines $\delta$ von einem genügend hoch gewählten $n$ ab
\[
\Tag{(5)}
s_{\nu+1} - s_{\nu} < \delta\ (p)\quad (\nu > n)
\]
ist. Ist diese notwendige Bedingung erfüllt, so folgt weiter, daß dann auch der allgemeinen Bedingung~\Eq{(4)} genügt wird, da ja dann für ein beliebiges~$k$ \Pg{116}
\[
s_{\nu+k} - s_{\nu}
  = (s_{\nu+1} - s_{\nu})
  + (s_{\nu+2} - s_{\nu+1}) + \dots
  + (s_{\nu+k} - s_{\nu+k-1}) < \delta
\]
ist.

Endlich ergibt sich jetzt leicht, daß die notwendige Bedingung~\Eq{(5)} dafür, daß die Reihe~\Eq{(1)} einen Grenzwert hat, auch hinreichend ist. Ist sie nämlich erfüllt, so stellt die Reihe
\[
s = s_{0} + (s_{1} - s_{0}) + (s_{2} - s_{1}) + \dots + (s_{\nu} - s_{\nu-1}) + \dots\ (p)
\]
eine $p$-adische Zahl dar, welche mit jeder vorgegebenen Genauigkeit berechnet werden kann, weil ihre Glieder $(s_{\nu+1} - s_{\nu})$ für ein genügend großes $\nu$ durch jede noch so hohe Potenz von $p$ teilbar sind; und da diese Reihe für jedes $\nu$ auch offenbar in der Form
\[
s = s_{\nu} + (s_{\nu+1} - s_{\nu}) + (s_{\nu+2} - s_{\nu+1}) + \dots\ (p)
\]
geschrieben werden kann, so folgt in der Tat, daß für diese Zahl~$s$
\[
s - s_{\nu} = (s_{\nu+1} - s_{\nu}) + (s_{\nu+2} - s_{\nu+1}) + \dots < \delta\ (p)
\]
ist, sobald $\nu$ größer als ein genügend großes $n$ gewählt wird.

\Sect{6-4}{\S~4.}{Die unendlichen Reihen mit $p$-adischen Gliedern und das Kriterium für ihre Konvergenz.}{§ 4. Die unendlichen Reihen mit p-adischen Gliedern und das Kriterium für ihre Konvergenz.}

Die soeben durchgeführten Betrachtungen wende ich jetzt an auf die Untersuchung der unendlichen Reihen von $p$-adischen Zahlen und auf die Ableitung des einen Kriteriums, welches hier die Frage nach ihrer Konvergenz vollständig und in wunderbar einfacher Weise löst.

Ich führe jetzt auch unendliche Reihen
\[
\Tag{(1)}
A_{0} + A_{1} + A_{2} + \dots
\]
in die Betrachtung ein, deren Glieder beliebige $p$-adische Zahlen sind, und bezeichne die aus ihnen gebildeten endlichen Partialsummen:
\[
\Tag{(2)}
\begin{aligned}
s_{0} &= A_{0} \\
s_{1} &= A_{0} + A_{1} \\
\PadTo{s_{\nu}}{\vdots} & \\
s_{\nu} &= A_{0} + A_{1} + \dots + A_{\nu} \\
\DotRow{2}
\end{aligned}
\]
\Pg{117} als \so{den nullten}, \so{ersten},~\dots\ \Ordsup{$\nu$}{-ten},~\dots\ \so{Näherungswert jener Reihe}. Vorausgesetzt nun, daß die Reihe
\[
s_{0},\ s_{1},\ s_{2},\ \dots
\]
dieser Näherungswerte gegen einen bestimmten Grenzwert konvergiert so soll dieser \so{die Summe der Reihe} genannt, und diese als \so{eine konvergente $p$-adische Reihe} bezeichnet werden. Die Summe~$s$ einer konvergenten Reihe wird dann mit jeder vorgegebenen Genauigkeit durch einen ihrer Näherungswerte~$s_{\nu}$ von genügend hoher Ordnung dargestellt.

Nach dem im vorigen Paragraphen gefundenen Resultate konvergiert nun die Reihe der Näherungswerte~$s_{\nu}$ stets und nur dann gegen einen bestimmten Grenzwert, wenn ihre Differenzen $s_{\nu+1} - s_{\nu}$ mit wachsendem Index unendlich klein werden, oder also gegen die Grenze Null konvergieren; und da aus \Eq{(2)} offenbar allgemein
\[
s_{\nu+1} - s_{\nu} = A_{\nu+1}
\]
folgt, so ergibt sich das folgende ebenso einfache wie umfassende Konvergenzgesetz für alle $p$-adischen Reihen:
\begin{Theorem}
Eine $p$-adische Reihe $A_{0} + A_{1} + A_{2} + \dots$ ist stets und nur dann konvergent, wenn ihre Glieder mit wachsendem Index gegen Null konvergieren. Die Gleichung
\[
\Tag{(3)}
\lim_{\nu=\infty} A_{\nu} = 0
\]
enthält also die notwendige und hinreichende Bedingung für die Konvergenz einer beliebigen $p$-adischen Reihe.
\end{Theorem}

Summiert man die Glieder einer konvergenten $p$-adischen Reihe in einer beliebigen anderen Reihenfolge, bei welcher natürlich jedes Glied derselben wirklich einmal zur Summation gelangen muß, so erhält man stets dieselbe Summe~$s$. Sind nämlich für ein beliebig klein gewähltes $\delta$ alle Glieder $A_{n+1}$,~$A_{n+2}$,~\dots\ kleiner als~$\delta$, so wird ja bei jeder Summationsordnung die Reihe mit der Genauigkeit~$\delta$ durch die endliche Summe:
\[
s_{n} = A_{0} + A_{1} + \dots + A_{n}
\]
dargestellt, da ja die Summe: \Pg{118}
\[
A_{\nu_{1}} + A_{\nu_{2}} + \dots + A_{\nu_{k}}
\]
beliebiger und beliebig vieler Elemente, deren Indizes größer sind als~$n$, für den Bereich von $p$ stets kleiner als $\delta$ ist. Auch hierdurch unterscheiden sich die $p$-adischen Reihen ganz wesentlich von den unendlichen Reihen natürlicher Zahlen, denn unter diesen gibt es sowohl \so{unbedingt konvergente} Reihen, welche unabhängig von der Summationsordnung stets dieselbe Summe haben, als auch \so{\Example{9}bedingt konvergente}, welche bei geeigneter Ordnung der Summation gegen jeden Grenzwert konvergieren können. Es gilt also hier der Satz:
\begin{Theorem}
Jede konvergente $p$-adische Reihe ist unbedingt konvergent.
\end{Theorem}

Speziell konvergiert eine sogen.\ \so{Doppelreihe}
\[
\sum_{i=0}^{\infty} \sum_{k=0}^{\infty} A_{ik}
  = A_{00} + A_{10} + A_{01} + A_{20} + A_{11} + A_{02} + \dots
\]
stets und nur dann, wenn ihre Glieder für den Bereich von $p$ beliebig klein werden, sobald auch nur einer der Indizes entsprechend wächst; alsdann ist die Reihenfolge der Summationen gleichgültig, auch die Doppelreihe konvergiert also unbedingt, falls sie überhaupt konvergiert.

\Sect{6-5}{\S~5.}{Die Potenzreihen im Bereich der $p$-adischen Zahlen.}{§ 5. Die Potenzreihen im Bereich der p-adischen Zahlen.}

Ich wende diese Betrachtungen auf die Untersuchung der \emph{Potenzreihen} mit $p$-adischen Koeffizienten an und bemerke gleich, daß die sich hier ergebenden Konvergenzkriterien mit denjenigen genau übereinstimmen, welche die Betrachtung der Potenzreihen mit natürlichen Zahlkoeffizienten liefert.

\begin{Theorem}
Es sei:
\[
\frakP(x) = a_{0} + a_{1} x + a_{2} x^{2} + \dots
\]
eine Potenzreihe mit beliebigen ganzen oder gebrochenen $p$-adischen Koeffizienten~$a_{k}$. Ist dann $\xi$~eine $p$-adische Zahl, für welche jedes Glied $a_{k} \xi^{k}$ jener Reihe unterhalb einer endlichen Grenze~$g$ bleibt, so konvergiert die Reihe unbedingt für alle $x < \xi\ (p)$.
\end{Theorem}

\Pg{119} Ist nämlich für jedes~$k$
\[
\Tag{(1)}
a_{k} \xi^{k} < g\ (p),
\]
und ist $x < \xi$, also $\dfrac{x}{\xi} \sim p^{\rho}$ von positiver Ordnung, also $< 1\ (p)$, so wird
\[
a_{k} x^{k} = a_{k} \xi^{k} \left(\frac{x}{\xi}\right)^{k}
  < g\left(\frac{x}{\xi}\right)^{k}
  \sim gp^{k\rho}
\]
mit wachsendem Index~$k$ von beliebig hoher positiver Ordnung, \dh\ es ist in der Tat:
\[
\lim a_{k} x^{k} = 0\ (p).
\]

Ich nenne auch hier, wie auf \Seite{117}, die ganzen Funktionen \Ordsup{$0$}{-ten}, \Ordsup{$1$}{-ten}, \Ordsup{$2$}{-ten},~\dots\ Grades von~$x$:
\[
\frakP_{0}(x) = a_{0},\quad
\frakP_{1}(x) = a_{0} + a_{1} x,\quad
\frakP_{2}(x) = a_{0} + a_{1} x + a_{2} x^{2},\ \dots
\]
\so{den nullten}, \so{ersten}, \so{zweiten},~\dots\ \so{Näherungswert der Potenzreihe~$\frakP(x)$}. Hat dann wieder $\xi$ die oben in \Eq{(1)} angegebene Bedeutung, so sei $x$~eine bestimmte $p$-adische Zahl, welche für den Bereich von $p$ kleiner als $\xi$ ist, so daß also:
\[
\frac{x}{\xi} \sim p^{\rho} < 1\ (p)
\]
wird, wo $\rho$ positiv ist. Wird dann für eine bestimmte Genauigkeit~$\delta$ $n$~so groß gewählt, daß für alle $\nu > n$
\[
g p^{\nu\rho} < \delta\ (p)
\]
ist, so ist für alle hinter $a_{n} x^{n}$ auftretenden Summanden:
\[
a_{\nu} x^{\nu} = (a_{\nu} \xi^{\nu})·\left(\frac{x}{\xi}\right)^{\nu}
  < g p^{\nu\rho} < \delta\ (p),
\]
und dasselbe gilt für die Summen von beliebig vielen von diesen Gliedern. Also wird der Wert $\frakP(x)$ der Potenzreihe für dieses $x$ durch ihren \Ordsup{$n$}{-ten}~Näherungswert
\[
\frakP_{n}(x) = a_{0} + a_{1} x + \dots + a_{n} x^{n}
\]
mit der Genauigkeit~$\delta$ dargestellt, und das gleiche gilt für alle Zahlen $x_{0} \lesssim x$, da für sie: \Pg{120}
\[
a_{\nu} x_{0}^{\nu} = a_{\nu} x^{\nu} \left(\frac{x_{0}}{x}\right)^{\nu}
  \lesssim a_{\nu} x^{\nu}
\]
ist.

Eine Reihe $\frakP(x)$ heißt innerhalb eines gewissen Bereiches von $x$ \so{gleichmäßig konvergent}, wenn sie für alle Werte, welche $x$ innerhalb dieses Bereiches annehmen kann, durch einen und denselben Näherungswert $\frakP_{n}(x)$ dieser Reihe mit der \emph{gleichen} Genauigkeit~$\delta$ dargestellt wird. Wir können also das soeben erlangte Resultat in dem folgenden Satz aussprechen:
\begin{Theorem}
Konvergiert eine Potenzreihe für einen bestimmten Wert $x$ der Veränderlichen, so konvergiert sie unbedingt und gleichmäßig für alle $x_{0} \lesssim x\ (p)$; konvergiert dagegen die Reihe für einen Wert von $x$ nicht, so konvergiert sie auch nicht für alle $x' \gtrsim x\ (p)$; denn sie müßte ja nach dem soeben bewiesenen Satze für $x$ konvergieren, wenn sie für $x'$ konvergent wäre.
\end{Theorem}

Die entsprechenden Sätze gelten auch für Potenzreihen mit mehreren Variablen und werden ganz ebenso bewiesen. Hieraus folgt speziell, daß eine Potenzreihe
\[
\frakP(x, y) = \sum a_{ik} x^{i}y^{k},
\]
in welcher für ein Wertsystem $(\xi, \eta)$ alle Glieder $a_{ik}\xi^{i}\eta^{k}$ kleiner sind als eine endliche Grenze~$g$, für alle $x < \xi$, $y < \eta\ (p)$ unbedingt und gleichmäßig konvergiert; ihre Glieder können somit in beliebiger Anordnung summiert werden. Speziell ist also:
\begin{alignat*}{4}
\frakP(x, y)
  &= \frakP_{0}(x) &&+ \frakP_{1}(x)y &&+ \frakP_{2}(x)y^{2} &&+ \dots \\
  &= \bar{\frakP}_{0}(y) &&+ \bar{\frakP}_{1}(y)x &&+ \bar{\frakP}_{2}(y)x^{2} &&+ \dots
\end{alignat*}
wo allgemein:
\[
\frakP_{k}(x) = \sum_{i=0}^{\infty} a_{ik}x^{i}, \quad
\bar{\frakP}_{i}(y) = \sum_{k=0}^{\infty} a_{ik}y^{k}
\]
ist.

Spricht man die bisher gefundenen Resultate unter Benutzung der auf \Seite{113} gegebenen geometrischen Repräsentation der $p$-adischen Zahlen aus, so erhält man den Satz:
\begin{Theorem}
Konvergiert die Reihe~$\frakP(x)$ in einem Punkte~$x$, so konvergiert sie im Inneren und auf der Peripherie des Kreises mit dem \Pg{121} Mittelpunkte~$0$, welcher durch $x$ geht. Konvergiert sie in einem Punkte~$\bar{x}$ nicht, so gilt das gleiche von allen Punkten außerhalb und auf der Peripherie eines durch diesen Punkt gehenden Kreises mit dem Mittelpunkte~$0$.
\end{Theorem}

Hieraus folgt, daß für jede Potenzreihe~$\frakP(x)$, welche überhaupt für von Null verschiedene Werte von $x$ konvergiert, ein solcher Kreis~$K$ um den Nullpunkt existiert, daß sie für alle innerhalb von $K$ liegenden Punkte konvergiert, für alle außerhalb von $K$ befindlichen Punkte divergiert, während sie für keinen einzigen auf der Kreisperipherie liegenden Punkt konvergieren kann. Dieser eindeutig bestimmte Kreis möge der \so{\Example{48}Konvergenzkreis von~$\frakP(x)$} genannt werden. Ist $r = p^{\rho}$ der absolute Betrag der Zahlen, welche den Peripheriepunkten von $K$ entsprechen, so konvergiert $\frakP(x)$ für alle und nur die Zahlen $x < p^{\rho}\ (p)$. Die Zahl $r = p^{\rho}$ heißt \so{der Radius des Konvergenzkreises von~$\frakP(x)$}.

Man kann um den Nullpunkt einer Potenzreihe mit von Null verschiedenem Konvergenzradius stets einen endlichen Bereich so abgrenzen, daß sich in ihm eventuell mit Ausnahme der Stelle $x = 0$ keine weitere Nullstelle der Reihe befindet. Ist nämlich etwa $a_{m} x^{m}$ der erste Term mit einem von Null verschiedenen Koeffizienten, und schreibt man die Reihe in der Form:
\[
\frakP(x) = a_{m} x^{m} + a_{m+1} x^{m+1} + \dots = a_{m} x^{m} (1 + \phi(x)),
\]
wo die Potenzreihe:
\[
\phi(x) = \frac{a_{m+1}}{a_{m}}x + \frac{a_{m+2}}{a_{m}}x^{2} + \dots
\]
innerhalb desselben Bereiches gleichmäßig konvergiert, wie die ursprüngliche Reihe, so kann man $x = \xi$ so klein wählen, daß alle Glieder von~$\phi(x)$, also auch $\phi(x)$ selbst, kleiner als Eins, \dh\ durch $p$ teilbar sind. Liegen nämlich für ein bestimmtes $x_{0}$ alle Glieder $\dfrac{a_{i}}{a_{m}}\Sic{30}·x_{0}^{i}$ unterhalb einer endlichen Grenze~$g$, und setzt man $|\xi| = |x_{0}|p^{\rho}$, so ist für jedes Glied der Reihe~$\phi(\xi)$
\[
\left|\frac{a_{i}}{a_{m}}\Sic{31}\xi^{i}\right|
  = \left|\frac{a_{i}}{a_{m}}\Sic{32}x_{0}^{i}\right| · \left|\frac{\xi}{x_{0}}\right|^{i}
  < gp^{i\rho}\ (p);
\]
\Pg{122} wählt man also $\rho$ positiv und so groß, daß $gp^{\rho} < 1\ (p)$ wird, so gilt dasselbe a~fortiori für jedes der Glieder von~$\phi(\xi)$, mithin auch von $\phi(\xi)$ selbst; es wird also auch für alle $x \lesssim \xi$
\[
\frakP(x) = a_{m} x^{m} (1 + \phi(x)) \sim a_{m}x^{m} > 0\ (p),
\]
und damit ist unsere Behauptung bewiesen.

Hieraus folgt der weitere Satz:
\begin{Theorem}
Eine Potenzreihe mit endlichem (\dh\ von Null verschiedenem) \Example{47}Konvergenzbereich ist innerhalb dieses Bereiches dann und nur dann stets Null, wenn alle ihre Koeffizienten Null sind.
\end{Theorem}

Wäre nämlich bei der vorher betrachteten Reihe wieder $a_{m}$ der erste von Null verschiedene Koeffizient, so könnte man ja $x < \xi$ stets so klein wählen, daß gegen unsere Voraussetzung:
\[
\frakP(x) \sim a_{m} x^{m} > 0
\]
wäre. Hieraus folgt ohne weiteres:
\begin{Theorem}[\noindent]
Zwei Potenzreihen mit endlichem Konvergenzbereiche sind einander dann und nur dann innerhalb dieses Bereiches gleich, wenn sie identisch sind;
\end{Theorem}
denn nur dann kann ja ihre Differenz innerhalb des gemeinsamen Konvergenzbereiches Null sein.

\Sect{6-6}{\S~6.}{Der Körper der Potenzreihen mit endlichem Konvergenzbereiche.}{§ 6. Der Körper der Potenzreihen mit endlichem Konvergenzbereiche.}

Sind
\[
\Tag{(1)}
A(x) = \sum a_{i} x^{i},\quad
B(x) = \sum b_{k} x^{k}
\]
zwei Potenzreihen mit endlichem Konvergenzbereiche, so konvergieren die aus ihnen gebildeten Potenzreihen
\[
\Tag{(2)}
\begin{aligned}
S(x) &= \sum (a_{i} + b_{i})x^{i} \\
D(x) &= \sum (a_{i} - b_{i})x^{i} \\
P(x) &= \sum\sum a_{i} b_{k} x^{i+k}
\end{aligned}
\]
in dem ihnen gemeinsamen Konvergenzbereiche ebenfalls unbedingt \Pg{123} und gleichmäßig und sie stellen für jedes in diesem Bereiche liegende $x$ die Werte $A(x) + B(x)$, $A(x) - B(x)$, $A(x)B(x)$ dar; endlich sind jene Reihen durch diese drei Forderungen eindeutig bestimmt. In der Tat, liegt $x$ im Konvergenzbereiche von $A(x)$~und~$B(x)$, so ist
\[
\lim_{i=\infty} (a_{i} x^{i}) = 0,\quad
\lim_{k=\infty} (b_{k} x^{k}) = 0,
\]
und ferner ist für jedes Glied beider Reihen
\[
a_{i} x^{i} < g,\quad
b_{k} x^{k} < g,
\]
wo $g$ eine endliche Zahl bedeutet; also ist auch für jede der drei obigen Reihen
\begin{gather*}
\lim (a_{i} ± b_{i})x^{i} = 0 \\
\lim (a_{i} b_{k} x^{i+k})
  = \PadTo{\lim}{\lim\limits_{\Strut[8pt]i\text{ od.\ }k=\infty}}
     (a_{i} x^{i})(b_{k} x^{k}) = 0,
\end{gather*}
da im letzten Falle einer der beiden Faktoren sicher unterhalb $g$ bleibt, während der andere für einen genügend großen Index beliebig klein ist. Alle drei Reihen konvergieren also für dasselbe $x$ unbedingt und gleichmäßig und können in beliebiger Ordnung summiert werden.

Sind ferner $A_{n}(x)$ und $B_{n}(x)$ die \Ord{$n$}{-ten} Näherungswerte von $A(x)$ und $B(x)$, ferner $S_{n}(x)$, $D_{n}(x)$, $P_{n}(x)$ die entsprechenden Näherungswerte der drei \Example{1}abgeleiteten Reihen~\Eq{(2)}, und beachtet man, daß für ein genügend großes $n$ jedes Glied $a_{\nu} x^{\nu}$ bezw.\ $b_{\nu} x^{\nu}$, wo $\nu > n$, durch jede noch so kleine Zahl~$\delta$ teilbar ist, so ergibt sich, daß für jedes noch so kleine~$\delta$ und ein genügend großes~$n$
\[
\left.
\begin{aligned}
S_{n} &\equiv A_{n} + B_{n} \\
D_{n} &\equiv A_{n} - B_{n} \\
P_{n} &\equiv A_{n} B_{n}
\end{aligned}
\right\}\ (\mod.~\delta)
\]
ist, \dh\ die Reihen $S(x)$,~$D(x)$ und~$P(x)$ stellen in der Tat die Werte $A(x) ± B(x)$ und $A(x)B(x)$ mit jeder vorgegebenen Genauigkeit~$\delta$ dar. Durch diese Forderung sind jene Reihen aber auch eindeutig bestimmt, denn \zB\ eine zweite Reihe~$\bar{S}(x)$, welche ebenso wie $S(x)$ für alle Werte von $x$ im gemeinsamen Konvergenzbereiche von $A(x)$ und $B(x)$ gleich $A(x) + B(x)$ wäre, müßte ja notwendig mit $S(x)$ identisch sein. \Pg{124}

Wir wollen die so gewonnenen Reihen also \so{die Summe}, \so{die Differenz} und \so{das Produkt von $A(x)$ und $B(x)$} nennen und durch $A(x) ± B(x)$ bzw.\ $A(x) B(x)$ bezeichnen.

Ähnlich kann man zeigen, daß im Bereiche der konvergenten Potenzreihen zu jeder von Null verschiedenen Reihe~$A(x)$ eine eindeutig bestimmte reziproke Reihe~$\bar{A}(x)$ existiert, welche ebenfalls einen endlichen Konvergenzbereich besitzt und dort gleich $\dfrac{1}{A(x)}$ ist.

Es sei:
\[
A(x) = a_{m} x^{m} (1 + \alpha_{1} x + \alpha_{2} x^{2} + \dots);
\]
wir setzen $\bar{A}(x)$ in der Form
\[
\bar{A}(x) = \frac{1}{a_{m} x^{m}}(1 + \bar{\alpha}_{1} x + \bar{\alpha}_{2} x^{2} + \dots)
\]
an. Dann sind die unbekannten Koeffizienten~$\bar{\alpha}_{i}$ so zu bestimmen, daß:
\[
(1 + \alpha_{1} x + \alpha_{2} x^{2} + \dots)
(1 + \bar{\alpha}_{1} x + \bar{\alpha}_{2} x^{2} + \dots)
  = 1 + 0x + 0x^{2} + \dots
\]
wird, und das ergibt für die unbekannten Koeffizienten $\bar{\alpha}_{1}$,~$\bar{\alpha}_{2}$,~\dots\ die Gleichungen:
\[
\Tag{(3)}
\begin{gathered}
\bar{\alpha}_{1} + \alpha_{1} = 0 \\
\bar{\alpha}_{2} + \bar{\alpha}_{1} \alpha_{1} + \alpha_{2} = 0 \\
\vdots \\
\bar{\alpha}_{i} + \bar{\alpha}_{i-1} \alpha_{1} + \bar{\alpha}_{i-2} \alpha_{2} + \dots + \alpha_{i} = 0 \\
\DotRow{1},
\end{gathered}
\]
aus denen sich, wie bereits auf \Seite{101} allgemein nachgewiesen wurde, dieselben eindeutig bestimmen.

Ich zeige jetzt, daß die so bestimmte Reihe
\[
1 + \bar{\alpha}_{1} x + \bar{\alpha}_{2} x^{2} + \dots
\]
in einem endlichen Bereiche konvergiert und dort dem reziproken Werte der Reihe
\[
1 + \alpha_{1} x + \alpha_{2} x^{2} + \dots
\]
gleich ist. Da diese letztere \ndV\ einen endlichen Konvergenzbereich besitzt, für welchen $\lim (a_{i} x^{i}\Sic{33}) = 0$ ist, so kann man erstens in diesem Bereiche \Pg{125} auch für $x$ einen kleineren Bereich so abgrenzen, daß für alle Werte von $x$ in demselben und für jedes~$i$\; $\alpha_{i} x^{i}$~mindestens durch $p^{i}$ teilbar ist.

In der Tat, ist für ein endliches $x_{0}$ allgemein:
\[
\alpha_{i} x_{0}^{i} < g\ (p),
\]
wo $g$~eine endliche Zahl bedeutet, und wählt man dann $\xi < x_{0}$, so daß
\[
\frac{\xi}{x_{0}} \sim p^{\nu}\ (p)
\]
ist, wo $\nu$~eine gleich zu bestimmende positive Zahl bedeutet, so ist ja:
\[
\alpha_{i} \xi^{i} = (\alpha_{i} x_{0}^{i}) \left(\frac{\xi}{x_{0}}\right)^{i}
  < gp^{\nu i},
\]
und wie auch $g$ gegeben sei, immer kann man $\nu$ so groß wählen, daß für jedes $i = 1$, $2$,~\dots\ stets $gp^{\nu i} \lesssim p^{i}\ (p)$ ist; dann ist wirklich für alle $x \lesssim \xi$
\[
\alpha_{i} x^{i} < p^{i}
\]
\wzbw.

Ich behaupte nun zweitens, daß für alle diese Werte von $x$ auch jedes Glied $\bar{\alpha}^{i} x^{i}\Sic{34}$ mindestens durch $p^{i}$ teilbar ist, und da dann sicher $\lim(\bar{\alpha}_{i} x^{i}) = 0$ ist, so ist damit bewiesen, daß die zweite Reihe mindestens in diesem Bereiche $x \lesssim \xi\ (p)$ konvergent ist.

Um diesen Beweis zu führen, nehme ich an, es sei bereits gezeigt, daß für alle Indizes $k = 1$, $2$,~\dots~$i - 1$\; $\bar{\alpha}_{k} x^{k}$~mindestens durch $p^{k}$ teilbar ist. Multipliziert man dann die \Ordsup{$i$}{-te}~Gleichung~\Eq{(3)} mit~$x^{i}$, schreibt sie in der Form:
\[
(\bar{\alpha}_{i} x^{i})·1
  + (\bar{\alpha}_{i-1} x^{i-1})(\alpha_{1} x)
  + (\bar{\alpha}_{i-2} x^{i-2})(\alpha_{2} x^{2}) + \dots
  + (\alpha_{i} x^{i}) = 0
\]
und beachtet, daß in ihr alle Produkte mit Ausnahme des ersten \ndV\ durch $p^{i}$ teilbar sind, so folgt, daß für $\bar{\alpha}_{i} x^{i}$ das gleiche gelten muß. Da nun nach der ersten Gleichung in~\Eq{(3)} $\bar{\alpha}_{1} x = -\alpha_{1} x$ mindestens $p^{1}$ enthält, so ist die Behauptung vollständig bewiesen.

Da somit die beiden Reihen $\sum \alpha_{i} x^{i}$ und $\sum \bar{\alpha}_{i} x^{i}$ einen endlichen Konvergenzbereich haben, und da ihr Produkt in diesem gleich Eins ist, so ist nach dem oben für das Produkt bewiesenen Satze in diesem \Pg{126} Bereiche die zweite Reihe dem reziproken Wert der ersten gleich und sie ist durch diese Eigenschaft eindeutig bestimmt.

Hieraus folgt, daß der Bereich aller konvergenten Potenzreihen einen Körper bildet, da in ihm die vier elementaren Rechenoperationen so definiert sind, daß sie unbeschränkt und eindeutig ausführbar sind; denn ist $A(x)$ nicht identisch Null, so besitzt ja jede Gleichung
\[
A·X = B
\]
die eindeutig bestimmte Lösung
\[
X = B·A^{-1} = \frac{B}{A}.
\]

Ich knüpfe hier die für das folgende wichtige Bemerkung an, daß im Körper der konvergenten Potenzreihen auch die sogen. \so{Differentiation} unbeschränkt und eindeutig ausführbar ist.

Ist nämlich
\[
A(x) = a_{0} + a_{1} x + a_{2} x^{2} + \dots
\]
eine beliebige Reihe, so bezeichnet man als \so{abgeleitete Reihe} oder als \so{Ableitung} $A'(x)$ von $A(x)$ die Potenzreihe:
\[
A'(x) = a_{1} + 2a_{2} x + 3a_{3} x^{2} + \dots.
\]
Ist nun für ein bestimmtes~$x$\; $A(x)$~konvergent, also
\[
\lim_{i=\infty} (a_{i} x^{i}) = 0,
\]
so gilt für das gleiche $x$ dasselbe von~$A'(x)$, denn es ist ja:
\[
\lim_{i=\infty} (ia_{i} x^{i-1}) = \frac{1}{x} \lim_{i=\infty} i(a_{i} x^{i}) = 0,
\]
da jede ganze Zahl $i \lesssim 1$ ist. Dasselbe gilt natürlich auch von der Ableitung von~$A'(x)$
\[
A''(x) = 1·2a_{2} + 2·3a_{2}\Sic{35} x + \dots,
\]
welche \so{die zweite Ableitung von~$A(x)$} heißt, und überhaupt von allen Ableitungen $A'''(x)$, $A''''(x)$,~\dots\ beliebig hoher Ordnung von~$A(x)$.

\Sect{6-7}{\Pg{127}\S~7.}{Die unendlichen Produkte.}{§ 7. Die unendlichen Produkte.}

In ganz gleicher Weise wie die unendlichen Summen können, wie hier nur kurz erwähnt werden mag, auch die unendlichen Produkte
\[
\Tag{(1)}
P = B_{0} B_{1} B_{2} \dots
\]
$p$-adischer Zahlen arithmetisch untersucht werden, vorausgesetzt, daß ein solches Produkt konvergiert, \dh\ sich mit wachsender Anzahl der Faktoren einer eindeutig bestimmten $p$-adischen Zahl annähert, so daß diese durch das Produkt von einer Anzahl unter diesen Faktoren, deren Indizes unter einer genügend groß gewählten Grenze liegen, mit jeder vorgegebenen Genauigkeit dargestellt wird. Wir schließen hierbei den trivialen Fall aus, daß einer (oder mehrere) unter diesen Faktoren gleich Null ist.

Ein solches Produkt konvergiert stets und nur dann gegen einen bestimmten Grenzwert, wenn man nach Annahme einer beliebig hohen Potenz~$p^{k}$ von $p$ als Modul eine Grenze~$n$ so angeben kann, daß das Produkt
\[
B_{\nu_{1}} B_{\nu_{2}} \dots B_{\nu_{r}}
\]
beliebig vieler Faktoren von~$P$, deren Indizes~$\nu_{i}$ größer als $n$ sind, modulo~$p^{k}$ kongruent Eins ist, wenn sich also das Produkt beliebig vieler genügend weit entfernter Glieder beliebig wenig von Eins unterscheidet; dann konvergiert nämlich $P$ gegen die eindeutig bestimmte $p$-adische Zahl~$P$, deren \Ord{$k$}{-ter} Näherungswert
\[
P^{(k)} = B_{1} B_{2} \dots B_{n}\Sic{36}
\]
ist, \dh\ gegen die Zahl
\[
\Tag{(2)}
P = P^{(0)} + (P^{(1)} - P^{(0)}) + (P^{(2)} - P^{(1)}) + \dots\ (p).
\]

Hierzu ist zunächst notwendig, daß jeder einzelne Faktor~$B_{\nu}$, dessen Index größer als $n$ ist, für sich modulo~$p^{k}$ kongruent Eins ist. Setzt man also allgemein:
\[
B_{\nu} = 1 + A_{\nu}
\]
so muß für ein genügend großes~$\nu$\; $A_{\nu}$~durch jede noch so hohe Potenz von $p$ teilbar, oder also \Pg{128}
\[
\lim A_{\nu} = 0\ (p)
\]
sein. Diese notwendige Bedingung ist aber auch hinreichend; denn ist sie erfüllt, so ist ja offenbar auch jedes Produkt
\begin{align*}
B_{\nu_{1}} B_{\nu_{2}} \dots B_{\nu_{r}}
  &= (1 + A_{\nu_{1}}) (1 + A_{\nu_{2}}) \dots (1 + A_{\nu_{r}}) \\
  &= 1 + A_{\nu_{1}} + \dots + A_{\nu_{r}}
  + A_{\nu_{1}} A_{\nu_{2}} + \dots
\end{align*}
von beliebig vielen solchen Faktoren ebenfalls modulo~$p^{k}$ kongruent Eins, weil jedes der Produkte $A_{\nu_{1}} A_{\nu_{2}} \dots$ durch $p^{k}$ teilbar ist. Wir erhalten also folgendes einfache Resultat:
\begin{Theorem}
Ein unendliches Produkt
\[
P = B_{1} B_{2} B_{3} \dots = (1 +A_{1}) (1 + A_{2}) (1 + A_{3}) \dots
\]
stellt stets und nur dann eine eindeutig bestimmte $p$-adische Zahl mit jeder vorgegebenen Genauigkeit dar, wenn
\[
\lim_{\nu=0\Sic{37}} A_{\nu} = 0\ (p)
\]
ist.
\end{Theorem}

\setcounter{footnote}{0}\PaperStart{9}{Siebentes Kapitel. Die Elemente der Analysis und Algebra im Gebiete der p-adischen Zahlen.}
\PartTitle{\Pg{129}Siebentes Kapitel.}{Die Elemente der Analysis und Algebra im Gebiete der $p$-adischen Zahlen.}
\Sect{7-1}{\S~1.}{Die veränderlichen Größen. Die Funktionen, Stetigkeit und Differenzierbarkeit. Die $p$-adischen Potenzreihen sind in ihrem Konvergenzbereiche stetige und differenzierbare Funktionen ihres Argumentes.}{§ 1. Die veränderlichen Größen. Die Funktionen, Stetigkeit und Differenzierbarkeit. Die p-adischen Potenzreihen sind in ihrem Konvergenzbereiche stetige und differenzierbare Funktionen ihres Argumentes.}

Ich wende mich nun zu der Frage, in welcher Weise der Wert einer Potenzreihe~$A(x)$ von ihrem Argumentwerte abhängt und übertrage dazu den aus der elementaren Analysis bekannten Begriff der stetigen und differenzierbaren Funktion auf die hier betrachteten Bereiche der $p$-adischen Zahlen.

Eine Größe~$x$ heißt innerhalb eines gewissen Bereiches~$B$\; $p$-adischer Zahlen \so{unbeschränkt veränderlich oder variabel}, wenn sie jeden Zahlwert in demselben annehmen kann. Ist $x_{0}$ eine Zahl jenes Bereiches, so konstituieren alle diejenigen Zahlen~$x$ desselben, für welche die Differenz $x - x_{0}$ unterhalb einer genügend klein gewählten Grenze~$\delta$ liegt, einen Teilbereich von~$B$, welcher \so{die \Example{78}Umgebung von~$x_{0}$} genannt wird. Eine variable Größe~$x$ kann in einem Bereiche \so{unendlich kleine Werte} annehmen, wenn der Bereich Zahlen enthält, welche kleiner als jede noch so kleine von Null verschiedene Größe~$\delta$ sind.

Eine Größe~$y$ heißt eine \so{Funktion der unabhängigen Veränderlichen~$x$ innerhalb eines gewissen Bereiches~$B$}, wenn ein Verfahren existiert, mit dessen Hilfe man $y$ mit jeder vorgegebenen Genauigkeit berechnen kann, sobald $x$ in jenem Bereiche beliebig gegeben wird. So ist \zB\ \Pg{130}
\[
y = \frakf(x) = a_{k} x^{k} + a_{k-1} x^{k-1} + \dots + a_{0}\ (p)
\]
eine ganze rationale Funktion von~$x$, wenn die Koeffizienten~$a_{i}$ beliebige $p$-adische Zahlen sind. Allgemein ist auch
\[
y = A(x) = a_{0} + a_{1} x + a_{2} x^{2} + \dots\ (p),
\]
falls $A(x)$ eine beliebige konvergente Potenzreihe ist, in dem Konvergenzbereiche derselben eine Funktion von~$x$.

Eine Funktion $y = \frakf(x)$ heißt an einer Stelle $x = \xi$ ihres Bereiches \so{stetig}, wenn der Grenzwert der Differenz:
\[
\frakf(\xi + h) - \frakf(\xi)
\]
unendlich klein wird, falls $h$ irgendwie gegen Null konvergiert. Eine solche Funktion heißt an der Stelle $\xi$ \so{differenzierbar}, wenn
\[
\lim_{h=0} \frac{\frakf(\xi + h) - \frakf(\xi)}{h} = \frakf'(\xi)
\]
gegen einen von den Werten und der Art des Abnehmens von $h$ unabhängigen, also allein von $\xi$ abhängigen Grenzwert konvergiert, der die \so{Ableitung} oder \so{der Differentialquotient von $\frakf(x)$ nach $x$ an der Stelle~$\xi$} genannt wird.

\begin{Theorem}
Eine Potenzreihe $A(x) = \sum a_{i} x^{i}$ ist für alle Werte von $x$ innerhalb ihres Konvergenzbereiches stetig und differenzierbar, und ihre Ableitung ist für jede Stelle gleich der abgeleiteten Reihe $A'(x) = \sum i a_{i} x^{i-1}$.
\end{Theorem}

Es sei nämlich $r$ der Konvergenzradius jener Reihe und $\xi < r$ irgendeine Zahl innerhalb des Konvergenzbereiches. Ist dann $h < r$ ein anderer Argumentwert desselben Bereiches, so gehört auch $\xi + h < r$ diesem Bereiche an, und der zugehörige Funktionswert von $A(x)$ ist gleich:
\begin{align*}
A(\xi + h)
  &= a_{0} + a_{1} (\xi + h) + a_{2} (\xi + h)^{2} + \dots \\
  &= a_{0} + a_{1} \xi + a_{1} h + a_{2} \xi^{2} + 2 a_{2} \xi h + a_{2} h^{2} + \dots.
\end{align*}
Für die gewählten Werte $\xi$~und~$h$ konvergiert aber auch die zweite Darstellung dieser Reihe unbedingt und gleichmäßig; wählt man nämlich, was stets möglich ist, $\rho$~innerhalb des Konvergenzbereiches von $A(x)$ so aus, daß \Pg{131}
\[
\xi \lesssim \rho < r,\quad h \lesssim \rho < r\ (p),
\]
wird, so ist ja für ihr allgemeines Glied $a_{i}\dbinom{i}{k} \xi^{k} h^{i-k}$
\[
a_{i}\binom{i}{k} \xi^{k} h^{i-k}
  \lesssim a_{i} \rho^{k} \rho^{i-k}
  = a_{i} \rho^{i}\ (p),
\]
weil jeder Binomialkoeffizient $\dbinom{i}{k}$ eine ganze Zahl, also höchstens äquivalent Eins ist. Also nähert sich jedes Glied dieser Reihe dem Grenzwerte Null, wenn $k$ oder $i - k$ unendlich groß wird.

Ordnet man also diese Reihe, was ja nun erlaubt ist, nach Potenzen von $h$ und berücksichtigt, daß dann die Koeffizienten der einzelnen Potenzen von $h$ offenbar bis auf Faktoren $\dfrac{1}{2!}$,~$\dfrac{1}{3!}$,~\dots\ die sukzessiven abgeleiteten Reihen von $A(\xi)$ werden, so folgt, daß auch für den Bereich einer beliebigen Primzahl~$p$ und für alle Inkremente~$h$ des Konvergenzbereiches von $A(x)$ die sog.\ \so{\Example{73}Taylorsche Entwicklung} gilt:
\[
A(\xi + h) = A(\xi) + A'(\xi)h + \frac{A''(\xi)}{2!} h^{2} + \dots.
\]
Wählt man jetzt, was ja bei jeder konvergenten Potenzreihe stets möglich ist, $h$~unendlich klein, so folgt aus der letzten Gleichung, daß in der Tat
\[
\lim_{h=0} \frac{A(\xi + h) - A(\xi)}{h} = A'(\xi),
\]
\dh\ daß $A(x)$ an jeder Stelle $\xi$ ihres Konvergenzbereiches stetig und differenzierbar und daß ihr Differentialquotient dort gleich $A'(\xi)$ ist.

\Sect{7-2}{\S~2.}{Die Exponentialfunktion im Bereiche der $p$-adischen Zahlen.}{§ 2. Die Exponentialfunktion im Bereiche der p-adischen Zahlen.}

Ich untersuche jetzt, ob es eine Funktion
\[
\Tag{(1)}
E(x) = e_{0} + e_{1} x + e_{2} x^{2} + \dots\ (p)
\]
von $x$ gibt, welche in einer endlichen Umgebung der Stelle $x = 0$ als konvergente Potenzreihe darstellbar ist, welche in ihrem Bereiche der Funktionalgeichung\Sic{38}: \Pg{132}
\[
\Tag{(2)}
E(x + y) = E(x)E(y)
\]
genügt.

Wir schließen die beiden trivialen konstanten Lösungen $E(x) = 0$ und $E(x) = 1$ dieser Aufgabe aus. Dann folgt aus der Gleichung~\Eq{(2)} für $y = 0$
\[
E(x) = E(x + 0) = E(x)·E(0) = e_{0}·E(x);
\]
es muß also $e_{0} = 1$ sein.

Ferner ergibt sich aus \Eq{(2)} für die Ableitung der Reihe
\[
E(x) = 1 + e_{1} x + e_{2} x^{2} + \dots
\]
die Gleichung:
\begin{align*}
\Tag{(3)}
&E'(x) = \lim_{h=0} \frac{E(x + h) - E(x)}{h}
       = \lim \frac{E(x)·E(h) - E(x)}{h} \\
&= E(x) \lim \frac{E(h) - 1}{h}
 = E(x)·\lim_{h=0} (e_{1} + h e_{2} + h^{2} e_{3} + \dots) \\
&= e_{1}·E(x).
\end{align*}
Es muß also $e_{1} \neq 0$ sein, da andernfalls aus der Gleichung
\[
E'(x) = e_{1} + 2e_{2} x + 3e_{3} x^{2} + \dots = 0
\]
$e_{1} = e_{2} = \dots = 0$, also $E(x) = 1$ sich ergeben würde.

Ist endlich $E(x) = 1 + e_{1} x + \dots$ eine Potenzreihe, welche der Forderung~\Eq{(2)} genügt und für alle $x < \rho$ konvergiert, und bedeutet $c$ eine beliebige Konstante, so ist auch
\[
\bar{E}(x) = E(cx) = 1 + ce_{1} x + c^{2} e_{2} x^{2} + \dots
\]
eine Lösung unserer Aufgabe, denn es ist ja
\[
\bar{E}(x) \bar{E}(y) = E(cx)E(cy) = E(c(x + y)) = \bar{E}(x + y),
\]
und die neue Reihe konvergiert für alle $cx < \rho$ oder $x < \dfrac{\rho}{c}$, besitzt also ebenfalls einen endlichen Konvergenzbereich.

Besitzt also die Gleichung~\Eq{(2)} überhaupt eine Lösung:
\[
\Tag{(4)}
E(x) = 1 + e_{1} x + \dots,
\]
so hat sie auch eine Lösung: \Pg{133}
\[
\Tag{(4^{a})}
\bar{E}(x) = E\left(\frac{x}{e_{1}}\right)
  = 1 + x + \frac{e_{2}}{e_{1}^{2}} x^{2} + \dots,
\]
in welcher $e_{1} = 1$ ist, und umgekehrt ergibt sich aus jeder Lösung~\Eq{(4^{a})} eine einzige Lösung~\Eq{(4)}, in welcher $e_{1}$ einen beliebig gegebenen von Null verschiedenen Wert hat. Wir können und wollen daher von vornherein die Lösung in der Form
\[
E(x) = 1 + x + e_{2} x^{2} + e_{3} x^{3} + \dots
\]
voraussetzen.

Da für sie nach~\Eq{(3)} $E'(x) = E(x)$ sein muß, so folgt weiter für alle Ableitungen:
\[
E(x) = E'(x) = E''(x) = \dots,
\]
und durch diese Bedingungen ist die gesuchte Reihe eindeutig bestimmt. In der Tat erhält man aus ihnen für $x = 0$
\[
E(0) = E'(0) = E''(0) = \dots = 1,
\]
und aus dem Taylorschen Satze ergibt sich also für $E(x)$ die folgende Reihe:
\[
\Tag{(5)}
\begin{aligned}
E(x) &= E(0 + x) = E(0) + E'(0)x + \frac{E''(0)}{2!} x^{2} + \dots \\
     &= 1 + \frac{x}{1} + \frac{x^{2}}{2!} + \frac{x^{3}}{3!} + \dots.
\end{aligned}
\]
Die so bestimmte Reihe~\Eq{(5)} genügt, falls sie in einem endlichen Bereiche konvergiert, in diesem wirklich der Funktionalgleichung~\Eq{(2)}. Einmal ist nämlich, wie man sich durch gliedweise Differentiation überzeugt, $E(x) = E'(x) = E''(x) = \dots$. Sind ferner $x$~und~$y$ zwei Zahlen, welche im Konvergenzbereiche unserer Reihe liegen, so ist nach dem Taylorschen Satze wirklich:
\[
\Tag{(5^{a})}
\begin{aligned}
E(x + y)
  &= E(x) + E'(x)·\frac{y}{1} + E''(x) \frac{y^{2}}{2!} + \dots \\
  &= E(x) \left(1 + \frac{y}{1!} + \frac{y^{2}}{2!} + \dots\right) = E(x)E(y).
\end{aligned}
\]

Nach der oben gemachten Bemerkung gehen alle und nur die Lösungen der Gleichung~\Eq{(2)} aus der soeben gefundenen durch die \Pg{134} Verwandlung von $x$ in $cx$ hervor, wo $c$~eine beliebige Konstante ist. Die allgemeinste Potenzreihe, welche der Funktionalgleichung~\Eq{(2)} genügt, ist also diese:
\[
\Tag{(5^{b})}
\bar{E}(x) = E(cx)
  = 1 + \frac{cx}{1} + \frac{c^{2} x^{2}}{2!} + \frac{c^{3} x^{3}}{3!} + \dots
\]
und sie ist für jedes $c$ eindeutig durch die weitere Bedingung bestimmt, daß $\bar{E}'(x) = c\bar{E}(x)$, oder durch die einfachere, daß
\[
\Tag{(5^{c})}
\bar{E}'(0) = c
\]
sein soll. Im folgenden wollen wir immer die Reihe $E(x)$ betrachten, welche durch \Eq{(5)} gegeben ist.

Es ist also jetzt nur noch zu untersuchen, welches der Konvergenzbereich der Reihe~\Eq{(5)} ist, für welche Werte von $x$ also
\[
\lim_{m=\infty} \frac{x^{m}}{m!} = 0
\]
wird. Da $m!$ für jedes $m$ von nicht negativer Ordnung ist, so sieht man zunächst, daß die Reihe~$E(x)$ sicher divergiert, wenn $x$ von nullter oder negativer Ordnung ist. Hat dagegen $x = px_{0}$ die Ordnung~$1$ oder eine höhere, so besitzt das allgemeine Glied
\[
\frac{x^{m}}{m!} = \frac{p^{m}}{m!} x_{0}^{m}
\]
nach \Seite{111} unten mindestens die Ordnungszahl:
\[
\Tag{(6)}
m - \frac{m - s_{m}}{p - 1} = \frac{m(p - 2) + s_{m}}{p - 1},
\]
und diese Zahl wächst mit $m$ ins Unendliche, falls $p > 2$ ist, also irgendeine ungerade Primzahl bedeutet; denn sie ist dann größer als $\dfrac{m}{p - 1}$. Ist dagegen $p = 2$, so ist die Ordnungszahl von $\dfrac{p^{m}}{m!}$ gleich~$s_{m}$, also gleich der Ziffersumme der dyadischen Darstellung von~$m$, und diese Zahl wird sicher nicht mit $m$ unendlich, da ja \zB\ alle Potenzen $2$,~$2^{2}$,~\dots\ von $2$ sogar die kleinste mögliche Ziffersumme Eins haben. Ist dagegen in diesem Falle $x = 2^{2} x_{0}$, wo $x_{0}$ ganz ist, so ist die Ordnungszahl \Pg{135} von $\dfrac{x^{m}}{m!} = \dfrac{2^{2m}}{m!} x_{0}^{m}$ gleich oder größer als:
\[
\Tag{(6^{a})}
2m - \mu_{m} = 2m - (m - s_{m}) = m + s_{m},
\]
\dh\ die Potenzreihe~$E(x)$ konvergiert für alle diese Werte.

Wir erhalten also in jedem Falle das folgende einfache und interessante Resultat:
\begin{Theorem}
Die Reihe:
\[
E(x) = 1 + \frac{x}{1} + \frac{x^{2}}{2!} + \frac{x^{3}}{3!} + \dots\ (p)
\]
stellt für ein ungerades $p$ stets und nur dann eine $p$-adische Zahl dar, wenn $x$~ein Vielfaches von $p$ ist. Ist dagegen $p = 2$, so muß $x$ ein Multiplum von $4$ sein.
\end{Theorem}

Aus der Fundamentaleigenschaft~\Eq{(2)} der Potenzreihe~$E(x)$ ergeben sich, falls $x$~und~$y$ beide dem Konvergenzbereiche derselben angehörende Zahlen sind, die Gleichungen:
\begin{gather*}
E(x)E(y) = E(x + y) \\
E(x)E(-x) = E(0) = 1, \quad\text{also}\quad
E(-x) = \frac{1}{E(x)},
\end{gather*}
also:
\[
\Tag{(7)}
\frac{E(y)}{E(x)} = E(y)E(-x) = E(y - x),
\]
und für ein beliebiges ganzzahliges~$m$
\[
\Tag{(7^{a})}
E(x)^{m} = E(mx).
\]

Durch die Gleichung $y = E(x)$ wird die Variable~$y$ innerhalb des Konvergenzbereiches von $E(x)$ als eindeutige Funktion von $x$ definiert, da zu jeder Zahl~$x$ eine einzige Zahl~$y$ gehört. Aber es gilt auch der umgekehrte Satz, daß zu einem gegebenen~$y$, wenn überhaupt, nur eine einzige Zahl~$x$ im Konvergenzbereiche unserer Reihe existiert, welche die Gleichung $E(x) = y$ befriedigt. Gäbe es nämlich für ein bestimmtes $y$ zwei verschiedene Werte $x$~und~$x'$, für welche
\[
E(x) = y, \quad E(x') = y
\]
wäre, so müßte ja nach~\Eq{(7)} \Pg{136}
\[
E(x' - x) = \frac{y}{y} = 1
\]
sein, es müßte also eine von Null verschiedene Zahl $\xi = x' - x$ im Konvergenzbereiche von $E(x)$ existieren, für welche
\[
\Tag{(8)}
E(\xi) = 1 + \xi + \frac{\xi^{2}}{2!} + \dots = 1
\]
wäre. Dies ist aber unmöglich. In der Tat folgte ja aus dieser Gleichung durch Subtraktion von $1$ auf beiden Seiten und Division mit~$\xi$:
\[
\Tag{(8^{a})}
1 + \frac{\xi}{2!} + \frac{\xi^{2}}{3!} + \dots + \frac{\xi^{m-1}}{m!} + \dots = 0\ (p).
\]
Diese Gleichung kann aber nicht bestehen, sobald $\xi$ im Konvergenzbereiche der Reihe irgendwie als eine von Null verschiedene Zahl angenommen wird. Ist nämlich $\xi = p^{k} \xi_{0}$ von der \Ordsup{$k$}{-ten}~Ordnung, wo $k$ für ein ungerades $p$ mindestens gleich~$1$, für $p = 2$ aber mindestens gleich $2$ sein muß, so ist ja $\dfrac{\xi^{m-1}}{m!}$ von der Ordnung:
\[
\Tag{(9)}
(m - 1)k - \frac{m - s_{m}}{p - 1}.
\]
Da nun diese Zahl in den beiden unterschiedenen Fällen in einer der Formen geschrieben werden kann:
\[
\Tag{(9^{a})}
(m - 1)(k - 1) + \frac{(m - 1)(p - 3) + (m - 2) + s_{m}}{p - 1}
\]
bzw.:
\[
\Tag{(9^{b})}
(m - 1)(k - 2) + (m - 2) + s_{m},
\]
so erkennt man, daß diese Ordnungszahl für jedes $m = 2$,~$3$,~\dots\ mindestens gleich Eins ist, da im ersten Falle $m - 2$,~$k - 1$,~$p - 3$, im zweiten $m - 2$,~$k - 2$ nicht negativ sind, in beiden Fällen aber $s_{m}$ sicher positiv ist. Hiernach sind also alle Glieder der Reihe~\Eq{(8^{a})} mit Ausnahme der ersten, also\Sic{39} auch die Summe derselben kleiner als Eins; die Gleichung~\Eq{(8^{a})} ist also unmöglich.

Legt man in der Potenzreihe~$E(x)$ der Variablen~$x$ irgendeinen $p$-adischen Wert bei, welcher dem Konvergenzbereiche derselben angehört, \dh\ durch $p$ bzw.\ für $p = 2$ durch $4$ teilbar ist, so wird \Pg{137}
\[
y = E(x) = 1 + x\left(1 + \frac{x}{2!} + \frac{x^{2}}{3!} + \dots\right) = 1 + z
\]
eine Haupteinheit für die ungerade Primzahl~$p$ bzw.\ für $p = 2$ eine Haupteinheit Modulo~$4$. Da nämlich die rechts in der Klammer stehende Reihe nach dem soeben geführten Beweise äquivalent Eins ist, so ist in dieser Gleichung stets $z \sim x\ (p)$. Wir können also den folgenden Satz aussprechen:
\begin{Theorem}
Durch die Funktion~$E(x)$ werden innerhalb ihres Konvergenzbereiches lauter Haupteinheiten modulo~$p$ dargestellt, wenn $p$ ungerade, und lauter Haupteinheiten modulo~$4$, wenn $p = 2$ ist; in beiden Fällen besteht die Gleichung:
\[
\Tag{(10)}
y = E(x) = 1 + z,
\]
und zwischen den zusammengehörigen $p$-adischen Zahlen $z$~und~$x$ besteht immer die Kongruenz:
\[
\Tag{(11)}
\frac{z}{x} \equiv 1\ (\mod.~p),
\]
beide besitzen also stets dieselbe Ordnungszahl und denselben Anfangskoeffizienten.
\end{Theorem}

Ersetzt man in der Reihe~$E(x)$ die Variable~$x$ durch eine in einem Bereiche $\xi < \xi_{0}$ konvergente Potenzreihe~$\phi(\xi)$, deren einzelne Glieder in diesem Bereiche sämtlich mindestens durch $p$ (bzw.\ für $p = 2$ mindestens durch~$2^{2}$) teilbar sind, so wird:
\[
E(\phi(\xi)) = 1 + \frac{\phi(\xi)}{1!} + \frac{\phi(\xi)^{2}}{2!} + \dots
\]
in demselben Bereiche eine unbedingt konvergente Potenzreihe von~$\xi$, welche also nach Potenzen von $\xi$ geordnet werden kann.

Setzt man nämlich zunächst $p$ als ungerade Primzahl voraus, so kann man $\phi(\xi)$ für alle $\xi < \xi_{0}$ in der Form schreiben:
\[
\phi(\xi) = p \bar{\phi}(\xi)
\]
wo jetzt
\[
\bar{\phi}(\xi) = \bar{a}_{0} + \bar{a}_{1} \xi + \bar{a}_{2} \xi^{2} + \dots
\]
eine Potenzreihe mit lauter modulo~$p$ ganzzahligen Gliedern $\bar{a}_{i} \xi^{i}$ ist. \Pg{138}

In der Doppelreihe:
\[
E(\phi(\xi)) = 1 + \frac{p}{1!}\, \bar{\phi}(\xi) + \frac{p^{2}}{2!}\, \bar{\phi}(\xi)^{2} + \dots
\]
sind nun erstens für ein genügend großes $n$ in allen auf $\dfrac{p^{n}}{n!}\bar{\phi}(\xi)^{n}$ folgenden Potenzreihen alle Glieder durch eine beliebig hohe Potenz~$p^{s}$ von $p$ teilbar, weil $\lim\limits_{\nu=\infty} \dfrac{p^{\nu}}{\nu!} = 0$ ist, während alle Glieder von $\bar{\phi}(\xi)^{\nu}$ modulo~$p$ ganz sind. Zweitens sind aber in der nach Weglassung aller dieser Reihen übrig bleibenden abbrechenden Doppelreihe:
\[
1 + \frac{p}{1!}\, \bar{\phi}(\xi)
  + \frac{p^{2}}{2!}\, \bar{\phi}(\xi)^{2} + \dots
  + \frac{p^{n}}{n!}\, \bar{\phi}(\xi)^{n}
\]
für ein genügend großes $\nu$ alle auf das Glied $\bar{a}_{\nu} \xi^{\nu}$ von $\bar{\phi}(\xi)$ folgenden Glieder wegen der Konvergenz von $\bar{\phi}(\xi)$ ebenfalls durch $p^{s}$ teilbar, \dh\ es ist
\[
\bar{\phi}(\xi)
  \equiv \bar{a}_{0} + \bar{a}_{1} \xi + \dots + \bar{a}_{\nu} \xi^{\nu}\ (\mod.~p^{s}),
\]
und hieraus erhält man die weiteren Kongruenzen:
\[
\bar{\phi}(\xi)^{i}
  \equiv (\bar{\alpha\Sic{40}}_{0}
        + \bar{\alpha\Sic{41}}_{1} \xi + \dots
        + \bar{\alpha\Sic{42}}_{\nu} \xi^{\nu})^{i}
  \ (\mod.~p^{s}) \quad (i = 1, 2, \dots n).
\]

Hieraus folgt, daß die Reihe~$E(\phi(\xi))$ für alle Werte $\xi < \xi_{0}$ in der Tat unbedingt konvergent ist, daß also ihre Glieder in beliebiger Reihenfolge summiert werden können. Genau ebenso wird derselbe Satz für den Fall $p = 2$ bewiesen unter der Voraussetzung, daß hier alle Glieder der Potenzreihe~$\phi(\xi)$ für alle $\xi < \xi_{0}$ mindestens durch $2^{2}$ teilbar sind.

Hieraus folgt endlich, daß unter der soeben gemachten Voraussetzung die Potenzreihe $\eta = E(\phi(\xi))$ für den ganzen Bereich $\xi < \xi_{0}$ eine differenzierbare Funktion von~$\xi$, und daß
\[
\frac{d\eta}{d\xi} = \frac{dE}{d\xi} = E(\phi(\xi)) \phi'(\xi)
\]
ist. Ist nämlich in den beiden Gleichungen
\[
\eta = E(x),\quad x = \phi(\xi)
\]
$d\xi$ ein unendlich kleines Inkrement von~$\xi$, und sind $dx$~und~$d\eta$ diejenigen Inkremente von~$x$ und von~$\eta$, die diesem $d\xi$ entsprechen, so ist ja: \Pg{139}
\[
\Tag{(12)}
\frac{d\eta}{d\xi}
  = \frac{d\eta}{dx}·\frac{dx}{d\xi}
  = \frac{dE}{dx}·\frac{dx}{d\xi}
  = E(\phi(\xi)) \phi'(\xi),
\]
und damit ist die obige Behauptung bewiesen.

Im Anschluß an die gebräuchliche Bezeichnung der elementaren Funktionentheorie will ich allein für die Werte von~$x$, welche im Konvergenzbereiche von $E(x)$ liegen, diese Reihe durch $e^{x}$ bezeichnen und die allein für alle $x < 1\ (p)$ bzw.\ für $p = 2$ für alle $x < 2\ (2)$ definierte Funktion:
\[
y = e^{x} = 1 + \frac{x}{1!} + \frac{x^{2}}{2!} + \dots\ (p)
\]
die \so{Exponentialfunktion für den Bereich von~$p$} nennen.

\Sect{7-3}{\S~3.}{Der Logarithmus im Bereiche der $p$-adischen Zahlen.}{§ 3. Der Logarithmus im Bereiche der p-adischen Zahlen.}

Auf der Grundlage der bisher gewonnenen Resultate wollen wir nun die durch die Gleichung
\[
\Tag{(1)}
y = e^{x}
\]
definierte Funktion genauer untersuchen und den Nachweis führen, daß ebenso, wie $y$ in einem bestimmten Bereiche von $x$ als konvergente Potenzreihe darstellbar ist, auch $x$ als Potenzreihe von $y$ eindeutig dargestellt werden kann. Ist nämlich $x \lesssim p$ für ein ungerades~$p$, bzw.\ $x \lesssim 2^{2}$ für $p = 2$, so ist
\[
y = 1 + \frac{x}{1!} + \frac{x^{2}}{2!} + \dots = 1 + z
\]
wo $z \sim x\ (p)$ ist. Zwischen den beiden Variablen $x$~und~$z$ besteht also die Gleichung:
\[
\Tag{(2)}
z = \frac{x}{1!} + \frac{x^{2}}{2!} + \dots
\]

Wir fragen jetzt: Gibt es eine Potenzreihe von~$z$, welche wir durch \Pg{140}
\[
\Tag{(3)}
\frakL(z) = b_{0} + b_{1} z + \dots
\]
bezeichnen wollen, für welche $x = \frakL(z)$, für die also
\[
\Tag{(4)}
e^{\frakL(z)} = y = 1 + z
\]
ist?

Ich setze voraus, daß die gesuchte Reihe~\Eq{(3)} in einem endlichen Bereiche konvergiert, und daß in demselben ihre sämtlichen Glieder $b_{i} z^{i}$ mindestens durch $p$ bzw.\ durch $2^{2}$ teilbar sind. Nach dem auf \Seite{137}~ff.\ bewiesenen Satze ist dann
\[
\Tag{(4^{a})}
e^{\frakL(z)} = 1 + \frac{\frakL(z)}{1!} + \frac{\frakL(z)^{2}}{2!} + \dots
\]
in demselben Bereiche unbedingt konvergent und kann in eine Potenzreihe, welche nach Potenzen von $z$ fortschreitet, umgeordnet werden. Es frägt sich, wie die Koeffizienten~$b_{i}$ von~$\frakL(z)$ zu bestimmen sind, damit die unendliche Reihe~\Eq{(4^{a})} gleich $1 + z$ wird.

In der Reihe~\Eq{(3)} muß zunächst $b_{0} = 0$ sein, da nach dem soeben auf \Seite{136} bewiesenen Satze für $z = 0$, also $y = 1$, $x = \frakL(0) = 0$ sein muß.

Angenommen nun, es gäbe eine solche Potenzreihe~\Eq{(3)} mit endlichem Konvergenzbereiche. Differenzieren wir dann die Gleichung~\Eq{(4)} nach $z$ unter Benutzung der Gleichung~\Eq{(12)} auf \Seite{139} und beachten dabei, daß $\dfrac{d e^{x}}{dx} = e^{x} = 1 + z$ ist, so folgt:
\[
\Tag{(4^{b})}
e^{\frakL(z)} \frakL'(z) = (1 + z) \frakL'(z) = 1.
\]
Die Reihe~$\frakL'(z)$ muß also die Gleichung:
\begin{align*}
(1 + z) \frakL'(z)
  &= (1 + z)(b_{1} + 2b_{2} z + 3b_{3} z^{2} + \dots) \\
  &= b_{1} + (b_{1} + 2b_{2}) z + (2b_{2} + 3b_{3}) z^{2} + \dots = 1
\end{align*}
erfüllen, und aus ihr ergeben sich durch Koeffizientenvergleichung für die $b_{i}$ die Werte:
\[
b_{1} = 1,\quad
b_{2} = -\tfrac{1}{2},\quad
b_{3} = +\tfrac{1}{3},\quad
b_{4} = -\tfrac{1}{4},\ \dots.
\]
Gibt es also überhaupt eine Potenzreihe, welche die Gleichung~\Eq{(4)} erfüllt, so ist es die folgende: \Pg{141}
\[
\Tag{(5)}
\frakL(z) = z - \frac{z^{2}}{2} + \frac{z^{3}}{3} - \frac{z^{4}}{4} + \dots.
\]
Zunächst erkennt man, daß diese Reihe wirklich einen endlichen Konvergenzbereich besitzt, daß sie nämlich für alle $z \lesssim p$ konvergiert, dagegen für $z \gtrsim 1$ divergiert. Ist nämlich $z$ von der nullten oder von negativer Ordnung, so gilt dasselbe von~$z^{m}$, also a~fortiori von~$\dfrac{z^{m}}{m}$. Ist dagegen $z = pz_{0}$ von der ersten oder höherer Ordnung, so ist sicher
\[
\lim_{m=\infty} \frac{z^{m}}{m} = \lim_{m=\infty} \frac{p^{m}}{m}·z_{0}^{m} = 0.
\]

In der Tat ist die Ordnungszahl von $\dfrac{p^{m}}{m}$ nach \Eq{(2)} auf \Seite{111} gleich:
\[
\Tag{(6)}
\begin{gathered}
m - \frac{s_{m-1} - s_{m} + 1}{p - 1}
  = \frac{m(p - 1) - 1 - s_{m-1}}{p - 1} + \frac{s_{m}}{p - 1} \\
  \geqq \frac{(m - 1) - s_{m-1}}{p - 1} + \frac{s_{m}}{p - 1}
  = \mu_{m-1} + \frac{s_{m}}{p - 1},
\end{gathered}
\]
\dh\ größer als die Ordnungszahl~$\mu_{m-1}$ von~$(m - 1)!$, welche ja mit wachsendem $m$ unendlich groß wird. Aus derselben Ungleichung folgt weiter, daß für $z = pz_{0}$ jedes einzelne Glied mindestens die Ordnungszahl~$1$ besitzt, da die Ordnungszahl~\Eq{(6)} größer ist als die Zahl $\mu_{m-1} + \dfrac{s_{m}}{p - 1}$, in welcher $s_{m}$ sicher positiv ist. Ist speziell $p = 2$ und $z = 2^{2} z_{0}$, so besitzt $\dfrac{z^{m}}{m} = \dfrac{2^{2m}}{m} z_{0}^{m}$ mindestens die Ordnungszahl
\[
\Tag{(7)}
\begin{aligned}
2m - s_{m-1} + s_{m} - 1
  &= (m - 1) - s_{m-1} + m + s_{m} \\
  &= \mu_{m-1} + m + s_{m} ,
\end{aligned}
\]
und diese ist stets mindestens gleich~$2$, da $m$ und $s_{m}$ beide $\geqq 1$ sind.

Ersetzt man also in~$e^{x}$\; $x$~durch
\[
\frakL(z) = \frac{z}{1} - \frac{z^{2}}{2} + \frac{z^{3}}{3} - \dots
\]
und nimmt für ein ungerades~$p$\; $z < 1\ (p)$, für $p = 2$ aber $z < 2^{1}\ (2)$ an, so konvergiert die Potenzreihe~$\frakL(z)$ unbedingt, und jedes von ihren Gliedern ist mindestens durch $p$ bzw.\ mindestens durch $2^{2}$ \Pg{142} teilbar. Nach dem auf \Seite{137}~f.\ bewiesenen Satze konvergiert also die Reihe:
\[
\Tag{(8)}
e^{\frakL(z)} = 1 + \frac{\frakL(z)}{1!} + \frac{\frakL(z)^{2}}{2!} + \dots = \chi(z)
\]
unbedingt und kann daher nach Potenzen von $z$ geordnet werden. Man sieht nun leicht, daß in der so geordneten Reihe
\[
\chi(z) = 1 + z + c_{2} z^{2} + \dots,
\]
in welcher, wie man sich aus der Entwicklung direkt überzeugt, $c_{0} = c_{1} = 1$ ist, alle weiteren Koeffizienten Null sein müssen. Differenziert man nämlich die obige Gleichung~\Eq{(8)} nach~$z$, so erhält man nach \Eq{(12)} auf \Seite{139}
\[
e^{\frakL(z)}·\frakL'(z) = \chi'(z)
\]
oder, da $e^{\frakL(z)} = \chi(z)$ und nach~\Eq{(4^{b})} $\frakL'(z) = \dfrac{1}{1 + z}$ ist, so geht diese Gleichung über in:
\[
\chi(z) = \chi'(z) (1 + z),
\]
\dh\
\[
1 + z + c_{2} z^{2} + \dots = (1 + 2c_{2} z + 3c_{3} z^{2} + \dots) (1 + z),
\]
und hieraus folgt durch Ausführung der Multiplikation und Koeffizientenvergleichung:
\[
2c_{2} + 1 = 1,\quad
3c_{3} + 2c_{2} = c_{2},\ \dots,
\]
\dh\
\[
c_{2} = c_{3} = c_{4} = \dots = 0;
\]
unsere Behauptung ist somit in ihrem vollen Umfange bewiesen.

Die soeben durchgeführten Betrachtungen zeigen, daß, falls $p$ ungerade ist, für jedes $\zeta < 1$
\begin{align*}
e^{\zeta}
   = 1 + \frac{\zeta}{1!} + \frac{\zeta^{2}}{2!} + \dots
  &= 1 + \epsilon_{1} p + \epsilon_{2} p^{2} + \dots \\
  &= 1\MathOrd{,}\epsilon_{1}\,\epsilon_{2}\dots = \epsilon = 1 + \eta
\end{align*}
ist, wo $\epsilon = 1 + \eta$ eine Haupteinheit modulo~$p$, \dh\ eine solche Einheit ist, welche kongruent~$1$ modulo~$p$ ist, und daß umgekehrt, wenn $\epsilon = 1 + \eta$ eine beliebige Haupteinheit modulo~$p$ ist, zu ihr eine wegen \Seite{135} unten eindeutig bestimmte durch $p$ teilbare Zahl \Pg{143}
\[
\zeta = \frac{\eta}{1} - \frac{\eta^{2}}{2} + \frac{\eta^{3}}{3} - \dots
\]
gehört, für welche $e^{\zeta} = \epsilon$ ist. Dasselbe ist für die gerade Primzahl~$2$ der Fall; nur muß dann $\zeta$ mindestens durch $4$ teilbar sein, und die Gleichung $e^{\zeta} = \epsilon$ liefert dann auch
\[
\epsilon = 1\MathOrd{,}0\,\epsilon_{2} \dots = 1 + \eta
\]
als eine Haupteinheit modulo~$4$, für welche also $\eta$ ebenfalls mindestens durch $4$ teilbar ist.

Wir wollen in Übereinstimmung mit der entsprechenden Bezeichnung der elementaren Analysis die durch die Gleichung
\[
e^{\zeta} = \epsilon
\]
bestimmte $p$-adische Zahl~$\zeta$ \so{den Logarithmus von $\epsilon$ für den Bereich von~$p$} nennen und sie durch $\ilg \epsilon$ bezeichnen. Umgekehrt soll, wenn eine Bezeichnung erwünscht sein sollte, \so{$\epsilon$~der Numerus von~$\zeta$} heißen. Dann läßt sich das Resultat der soeben durchgeführten Betrachtung in dem folgenden Fundamentalsatze aussprechen, in dem $p$ eine ungerade Primzahl bezeichnet:
\begin{Theorem}
Jede Haupteinheit modulo~$p$ bzw.\ modulo~$4$ besitzt stets einen einzigen durch $p$ bzw.\ $4$ teilbaren Logarithmus, und umgekehrt gehört zu jeder durch $p$ bzw.\ $4$ teilbaren Zahl eine eindeutig bestimmte Haupteinheit modulo~$p$ bzw.\ modulo~$4$, deren Logarithmus sie ist.

Sind
\[
e^{\zeta} = \epsilon \quad\text{und}\quad
e^{\zeta'} = \epsilon'
\]
zwei beliebige Haupteinheiten für $p$ bzw.\ $4$, so folgen aus den Gleichungen:
\[
e^{\zeta+\zeta\Sic{43}} = \epsilon\epsilon',\quad
e^{\zeta-\zeta'} = \frac{\epsilon}{\epsilon'},\quad
e^{\zeta m}  = \epsilon^{m}
\]
die Beziehungen:
\[
\ilg (\epsilon\epsilon') = \ilg \epsilon + \ilg \epsilon',\quad
\ilg \frac{\epsilon}{\epsilon'} = \ilg \epsilon - \ilg \epsilon',\quad
\ilg (\epsilon^{m}) = m\ilg \epsilon.
\]
\end{Theorem}

Um zu zeigen, wie einfach sich für den Bereich einer nicht zu großen Primzahl die Logarithmen der Haupteinheiten berechnen lassen, will \Pg{144} ich die Bestimmung von einigen Logarithmen für den Bereich von $3$ auf $7$ Stellen genau durchführen. Hierzu gebe ich zunächst die triadischen Werte der in der Reihe
\[
\ilg (1 + x)
  = \frac{x}{1} - \frac{x^{2}}{2} + \frac{x^{3}}{3} - \frac{x^{4}}{4} + \dots\ (3)
\]
auftretenden Koeffizienten auf sieben Stellen, soweit sie für den vorliegenden Zweck gebraucht werden:
\[
\begin{aligned}
            1 &= \phantom{0\,}1\MathOrd{,}0\,0\,0\,0\,0\,0\,0 \dots \\
-\tfrac{1}{2} &= \phantom{0\,}1\MathOrd{,}1\,1\,1\,1\,1\,1\,1 \dots \\
+\tfrac{1}{3} &= 1\,0\MathOrd{,}0\,0\,0\,0\,0\,0\,0 \dots \\
-\tfrac{1}{4} &= \phantom{0\,}2\MathOrd{,}0\,2\,0\,2\,0\,2\,0 \dots \\
+\tfrac{1}{5} &= \phantom{0\,}2\MathOrd{,}0\,1\,2\,1\,0\,1\,2 \dots \\
-\tfrac{1}{6} &= 1\,1\MathOrd{,}1\,1\,1\,1\,1\,1\,1 \dots \\
+\tfrac{1}{7} &= \phantom{0\,}1\MathOrd{,}1\,0\,2\,1\,2\,0\,1 \dots
\end{aligned}
\qquad(3)
\]
Die Berechnung dieser Koeffizienten gestaltet sich sehr einfach mit Hilfe der Formeln:
\begin{align*}
-\tfrac{1}{2}
  &= \frac{1}{1 - 3}
   = 1 + 3 + 3^{2} + \dots
   = 1\MathOrd{,}1\,1\,1\dots \dbrk
-\tfrac{1}{4}
  &= -\frac{1}{1 + 3}
   = -(1 - 3 + 3^{2} - \dots)
   = -(1\MathOrd{,}{-}1\ 1\ {-}1\ 1\dots) \dbrk
+\tfrac{1}{5}
  &= -\frac{1}{1 - 2·3}
   = -(1 + 2·3 + 2^{2}·3^{2} + \dots)
   = -(1\MathOrd{,}2\,4\,8\,16\dots) \dbrk
+\tfrac{1}{7}
  &= \frac{1}{1 + 2·3}
   = 1 - 2·3 + 2^{2}·3^{2} - \dots
\end{align*}
So ergeben sich ohne Schwierigkeit für die Logarithmen der Haupteinheiten modulo~$3$ die folgenden Werte:\PageLabel{145}
\begin{alignat*}{2}
&\ilg(-20) &&= 0\MathOrd{,}2\,0\,1\,1\,0\,0\,2 \dots \dbrk
&\ilg(-17) &&= 0\MathOrd{,}0\,1\,2\,0\,0\,0\,2 \dots \dbrk
&\ilg(-14) &&= 0\MathOrd{,}1\,0\,0\,0\,2\,2\,1 \dots\Sic{44} \dbrk
&\ilg(-11) &&= 0\MathOrd{,}2\,1\,2\,2\,2\,1\,1 \dots\Sic{45} \dbrk
&\ilg(-8)  &&= 0\MathOrd{,}0\,2\,2\,0\,0\,1\,1 \dots \dbrk
&\ilg(-5)  &&= 0\MathOrd{,}1\,1\,2\,0\,1\,0\,1 \dots \dbrk
&\ilg(-2)  &&= 0\MathOrd{,}2\,2\,0\,0\,1\,1\,0 \dots \dbrk
&\ilg(1)   &&= 0\MathOrd{,}0\,0\,0\,0\,0\,0\,0 \dots \dbrk
&\ilg(4)   &&= 0\MathOrd{,}1\,2\,1\,0\,2\,2\,0 \dots \dbrk
\Pg{145}
&\ilg(7)  &&=0\MathOrd{,}2\,0\,2\,2\,0\,2\,1 \dots\Sic{46} \dbrk
&\ilg(10) &&=0\MathOrd{,}0\,1\,0\,1\,2\,1\,1 \dots \dbrk
&\ilg(13) &&=0\MathOrd{,}1\,0\,2\,0\,1\,1\,0 \dots\Sic{47} \dbrk
&\ilg(16) &&=0\MathOrd{,}2\,1\,0\,1\,1\,2\,1 \dots \dbrk
&\ilg(19) &&=0\MathOrd{,}0\,2\,0\,1\,1\,2\,0 \dots \dbrk
&\ilg(22) &&=0\MathOrd{,}1\,1\,2\,1\,0\,0\,2 \dots\Sic{48} \dbrk
&\ilg(25) &&=0\MathOrd{,}2\,2\,1\,1\,2\,0\,2 \dots \dbrk
&\ilg(28) &&=0\MathOrd{,}0\,0\,1\,0\,0\,1\,2 \dots\Sic{49}.
\end{alignat*}

Hierzu bemerke ich noch, daß natürlich nur die Logarithmen derjenigen Haupteinheiten wirklich berechnet zu werden brauchen, welche positive oder negative Primzahlen sind; denn die Logarithmen aller zusammengesetzten Zahlen ergeben sich ja aus diesen durch Addition.

\Sect{7-4}{\S~4.}{Die algebraischen Gleichungen in einem Körper, speziell im Körper der $p$-adischen Zahlen.}{§ 4. Die algebraischen Gleichungen in einem Körper, speziell im Körper der p-adischen Zahlen.}

Ich wende mich jetzt zu der Frage, wann eine Gleichung im Körper der $p$-adischen Zahlen eine Wurzel hat. Da die hier zu beweisenden Sätze für jeden beliebigen Zahlkörper gelten, und da wir diese später auch für andere Körper brauchen werden, so leite ich sie gleich für beliebige Körper ab.

Es sei also $K$ ein beliebiger Zahlkörper und
\[
\Tag{(1)}
F(x) = A_{0}x^{n} + A_{1}x^{n-1} + \dots + A_{n-1}x + A_{n} = 0
\]
eine Gleichung, deren Koeffizienten~$A_{i}$ Elemente aus $K$ sind. Es ist keineswegs notwendig, daß eine solche Gleichung immer eine Zahl~$\xi$ aus $K$ als Wurzel besitzt, daß also immer in $K$~eine Zahl~$\xi$ existiert, für welche $F(\xi) = 0$ ist; es kann vielmehr sehr wohl sein, daß $K$ nicht ausgedehnt genug ist, um Wurzeln jener Gleichungen zu enthalten. So besitzt \zB\ die Gleichung:
\[
x^{2} - 2 = 0\ (5)
\]
im Gebiete der pentadischen Zahlen keine Wurzel, weil das Anfangsglied einer solchen Wurzel
\[
\xi = a_{0} + a_{1} 5 + a_{2} 5^{2} + \dots\ (5)
\]
\Pg{146} ja sicher der Kongruenz:
\[
a_{0}^{2} - 2 \equiv 0\ (\mod.~5)
\]
genügen müßte, was für keine der Zahlen $a_{0} = 0$,~$1$, $2$,~$3$,~$4$ der Fall ist; ebensowenig ist \zB\ die Gleichung
\[
x^{2} - 3 = 0\ (7)
\]
im Körper der heptadischen Zahlen lösbar. Dagegen hat die Gleichung
\[
x^{3} - 2 = 0\ (5)
\]
die eine Wurzel $\xi = \sqrt[3]{2} = 3\MathOrd{,}0\,2\,2\,3\dots\ (5)$, aber keine weitere, wie eine einfache Betrachtung lehrt; die Gleichung
\[
x^{2} + 1 = 0\ (5)
\]
hat die beiden pentadischen Wurzeln:
\[
\begin{alignedat}{2}
x_{1} &=  &\sqrt{-1} &= 2\MathOrd{,}1\,2\,1\,3\,4 \dots \\
x_{2} &= -&\sqrt{-1} &= 3\MathOrd{,}3\,2\,3\,1\,0 \dots,
\end{alignedat}
\quad (5)
\]
wie man durch Einsetzen dieser Werte leicht bestätigt.

Besitzt eine Gleichung $F(x) = 0$ in einem Körper~$K$ eine oder mehrere Wurzeln, so bestehen für diese genau die nämlichen Sätze wie in der elementaren Algebra und sie werden auch wörtlich ebenso bewiesen. Darum sollen auch nur die wichtigsten von ihnen kurz hervorgehoben werden.

Eine ganze rationale Funktion~$F(x)$ von~$x$ mit Koeffizienten aus~$K$ läßt sich stets nach Potenzen eines beliebigen Linearfaktors $x - \xi$ nach dem Taylorschen Satze entwickeln, wenn $\xi$~eine Zahl des Körpers ist, und zwar ergibt sich dann die Entwicklung:
\[
\MarginTag{(2)}
\begin{aligned}
&F(x) = F(\xi + (x - \xi)) \\
&\quad= A_{0} (\xi + (x - \xi))^{n} + \dots + A_{n-1} (\xi + (x - \xi)) + A_{n} \\
&\quad= F(\xi) + (x - \xi) F'(\xi) + (x - \xi)^{2} \frac{F''(\xi)}{1·2} + \dots
    + (x - \xi)^{n} \frac{F^{n}(\xi)\Sic{50}}{n!},
\end{aligned}
\]
wo, wie man durch Ausrechnen leicht bestätigt,
\begin{align*}
\Tag{(2^{a})}
F'(\xi) &= nA_{0} \xi^{n-1} + (n - 1)A_{1} \xi^{n-2} + \dots + A_{n-1}, \\
\Pg{147}
\Tag{(2^{b})}
F''(\xi) &= \begin{aligned}[t]
  n(n - 1)A_{0} \xi^{n-2} &+ (n - 1)(n - 2)A_{1} \xi^{n-3} \\
  &\qquad\qquad+ \dots + 2A_{n-2},
\end{aligned} \\[-\baselineskip]
\dots& \\
\dots&
\end{align*}
die Werte sind, welche die sogen.\ erste, zweite,~\dots\ Ableitung von~$F$ für $x = \xi$ annimmt.

Da speziell jede ganze Funktion~$F(x)$ mit $p$-adischen Koeffizienten als eine abbrechende Potenzreihe angesehen werden kann, welche also für jeden Wert des Argumentes konvergiert, so folgt hier die Entwickelbarkeit nach Potenzen von $x - \xi$ auch direkt aus dem \aSeite{131} bewiesenen Taylorschen Satze für Potenzreihen.

Ist nun speziell $\xi$ eine Wurzel von $F(x) = 0$ im Körper~$K$, so wird in~\Eq{(2)} das Anfangsglied~$F(\xi)$ Null und man erhält:
\[
\Tag{(3)}
F(x) = (x - \xi)
  \biggl(F'(\xi) + \frac{F''(\xi)}{1·2}(x - \xi) + \dots\biggr)
     = (x - \xi)·F_{1}(x),
\]
\dh\ $F(x)$ ist durch den Linearfaktor $x - \xi$ teilbar. Ist umgekehrt die letzte Gleichung erfüllt, so ergibt sich aus ihr, wenn man $x = \xi$ setzt, $F(\xi) = 0$, \dh\ $\xi$~ist eine Wurzel der Gleichung $F(x) = 0$.

\begin{Theorem}
Die Gleichung $F(x) = 0$ besitzt also stets und nur dann die Wurzel $x = \xi$, wenn ihre linke Seite durch den zugehörigen Linearfaktor $x - \xi$ teilbar ist.
\end{Theorem}

So ergibt sich \zB\ für die vorher als Beispiel angeführten Gleichungen:
\begin{align*}
x^{2} + 1
  &= (x-2\MathOrd{,}1\,2\,1\,3\,4\dots)
     (x-3\MathOrd{,}3\,2\,3\,1\,0\dots)\ (5), \\
x^{3} - 2
  &= (x-3\MathOrd{,}0\,2\,2\,3\dots)
     (x^{2}+3\MathOrd{,}0\,2\,2\,3\dots x+4\MathOrd{,}1\,2\,4\,4\dots)\ (5).
\end{align*}

Die Zahl~$\xi$ heißt eine \so{$h$-fache Wurzel} unserer Gleichung, wenn deren linke Seite durch die \Ord{$h$}{-te}~Potenz von~$x - \xi$, aber durch keine höhere teilbar ist, wenn also eine identische Gleichung
\[
\Tag{(4)}
F(x) = (x - \xi)^{h} F_{1}(x)
\]
besteht, in welcher die (offenbar den Grad~$n - h$ besitzende) ganze Funktion $F_{1}(x)$ durch $x - \xi$ nicht mehr teilbar ist. Aus der Gleichung~\Eq{(4)} folgt sofort, daß $\xi$ dann und nur dann eine $h$-fache Wurzel der Gleichung $F(x) = 0$ ist, wenn \Pg{148}
\[
F(\xi) = F'(\xi) = \dots = F^{(h-1)}(\xi) = 0, \quad\text{aber}\quad
F^{(h)}(\xi) \neq 0
\]
ist; denn allein in diesem Falle gilt ja
\[
F(x) = (x - \xi)^{h} \left(\frac{F^{(h)}(\xi)}{h!}
  + (x - \xi) \frac{F^{(h+1)}(\xi)}{(h + 1)!} + \dots\right)
  = (x - \xi)^{h}·F_{1}(x),
\]
wo $F_{1}(\xi) = \dfrac{F^{(h)}(\xi)}{h!} \neq 0$ ist. Wir wollen im folgenden stets eine $h$-fache Wurzel als äquivalent zu $h$ verschiedenen einfachen Wurzeln betrachten.

Nach diesen Erörterungen ist es jetzt leicht, die Richtigkeit des folgenden Satzes einzusehen:
\begin{Theorem}
Besitzt die Gleichung $F(x) = 0$, deren Koeffizienten dem Körper~$K$ angehören, die $k$~gleichen oder verschiedenen Wurzeln $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{k}$ aus~$K$, so ist ihre linke Seite durch das Produkt der $k$~zugehörigen Linearfaktoren $(x - \xi_{1})(x - \xi_{2})\dots(x - \xi_{k})$ teilbar. Insbesondere kann daher eine Gleichung \Ord{$n$}{-ten}~Grades, die mindestens einen von Null verschiedenen Koeffizienten besitzt, nie mehr als $n$ Wurzeln haben.
\end{Theorem}

Wir wollen diesen Satz durch vollständige Induktion beweisen; in der Tat ist er ja nach den letzten Betrachtungen im Fall einer einfachen Wurzel~$\xi_{1}$ für $k = 1$ richtig und, falls $\xi_{1}$ allgemeiner eine $h$-fache Wurzel ist, sogar für $k = h$. Wir setzen nun voraus, der Satz sei bereits für einen Wert $k = m$ bewiesen, wobei offenbar die Annahme erlaubt ist, daß unter den gleichen oder verschiedenen Wurzeln der Reihe $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{m}$ jede bereits so oft vorkommt, als der zugehörige Linearfaktor in $F(x)$ enthalten ist; dann sei also schon gezeigt, daß
\[
F(x) = (x - \xi_{1})(x - \xi_{2}) \dots (x - \xi_{m}) F_{m+1}(x)
\]
ist. Ist nun $\xi_{m+1}$~eine weitere Wurzel der Gleichung, so folgt, da $\xi_{m+1}$ nach Voraussetzung von jeder der Wurzeln $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{m}$ verschieden ist, speziell für $x = \xi_{m+1}$:
\[
F(\xi_{m+1}) = 0
  = (\xi_{m+1} - \xi_{1})
    (\xi_{m+1} - \xi_{2}) \dots
    (\xi_{m+1} - \xi_{m}) F_{m+1}(\xi_{m+1}),
\]
und hieraus $F_{m+1}(\xi_{m+1}) = 0$, weil ja in einem Körper ein Produkt nur dann verschwindet, wenn mindestens ein Faktor Null ist; $\xi_{m+1}$~ist also eine Wurzel der Gleichung $F_{m+1}(x) = 0$, \dh\ es gilt: \Pg{149}
\[
F_{m+1}(x) = (x - \xi_{m+1}) F_{m+2}(x).
\]
Da somit unsere Annahme die Identität
\[
F(x) = (x - \xi_{1})(x - \xi_{2}) \dots (x - \xi_{m})(x - \xi_{m+1}) F_{m+2}(x)
\]
zur Folge hat, so ist die erste Behauptung unseres Satzes wirklich für jedes $k$ richtig. Ist aber unsere Gleichung vom \Ord{$n$}{-ten} Grad und besitzt sie gerade $n$~gleiche oder verschiedene Wurzeln $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$, so ergibt das soeben gewonnene Resultat für $k = n$ die Identität
\[
F(x) = (x - \xi_{1})(x - \xi_{2}) \dots (x - \xi_{n}) F_{n+1}(x),
\]
wo ersichtlich $F_{n+1}(x)$ einer Konstanten und zwar dem Koeffizienten~$A_{0}$ von $x^{n}$ gleich sein muß, wie man durch Vergleichung des Koeffizienten von $x^{n}$ auf beiden Seiten erkennt. Da also eine $(n + 1)$-te, von $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$ verschiedene Zahl~$\xi_{n+1}$ nur dann gleichfalls Wurzel der Gleichung sein kann, wenn $A_{0} = F_{n+1}(x) = 0$ ist, so sieht man sukzessive auch die Richtigkeit des zweiten Teiles unseres Satzes ein. Insbesondere läßt sich hieraus noch die Folgerung ziehen:
\begin{Theorem}
Besitzt die Gleichung \Ord{$n$}{-ten}~Grades $F(x) = 0$ gerade $n$ voneinander verschiedene Wurzeln, so hat auch jeder Teiler $\phi(x)$ von $F(x) = \phi(x)\psi(x)$ genau so viele Wurzeln, als sein Grad angibt.
\end{Theorem}

Sind nämlich $\mu$~und~$\nu$ die Grade der Faktoren $\phi(x)$~und~$\psi(x)$, so ist $\mu + \nu = n$. Hat nun die Gleichung $F(x) = 0$ die $n$~Wurzeln $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$, so ist für jede derselben $F(\xi_{i}) = \phi(\xi_{i})\psi(\xi_{i}) = 0$, $\xi_{i}$~ist also eine Wurzel von $\phi(x) = 0$ oder $\psi(x) = 0$. Hätte nun die erste dieser beiden Gleichungen weniger als $\mu$~Wurzeln~$\xi_{i}$, so müßte die andere $\psi(x) = 0$ die übrigen als Wurzeln haben, deren Anzahl dann größer als der Grad~$\nu$ von $\psi(x)$ wäre, und dies widerspricht dem soeben bewiesenen Satze. Derselbe Satz gilt auch in dem Falle, daß die Gleichung $F(x) = 0$ mehrfache Wurzeln hat, und er wird wörtlich ebenso bewiesen.

Als eine einfache, aber für das Folgende sehr wichtige Anwendung betrachte ich die Gleichung
\[
x^{m} - 1 = 0
\]
\Pg{150} für ein beliebiges $m$ und nehme an, daß sie in dem zugrunde gelegten Körper $m$~Wurzeln
\[
w_{0},\ w_{1},\ \dots\ w_{m-1}
\]
besitzt, von denen offenbar eine, etwa~$w_{0}$, gleich $1$ sein muß. Alle diese Wurzeln sind voneinander verschieden, da sonst die durch Ableitung gewonnene Gleichung $mx^{m-1} = 0$ die nämliche Wurzel haben müßte, während diese nur die $(m - 1)$-fache Wurzel $x = 0$ besitzt. Diese $m$ verschiedenen \Example{20}Einheitswurzeln~$w_{i}$ bilden offenbar eine Gruppe vom \Ordsup{$m$}{-ten}~Grade; denn das Produkt~$ww'$ von zwei beliebigen Einheitswurzeln ist, da $(ww')^{m} = w^{m} w'^{m} = 1$ ist, wieder eine solche. Das Einheitselement dieser Gruppe ist natürlich $w_{0} = 1$. Nach dem \aSeite{106} bewiesenen allgemeinen Satze gehört also jede Einheitswurzel~$w$ zu einem Exponenten~$d$, wenn $d$ der kleinste positive Exponent ist, für den $w^{d} = 1$ ist, und dieser Exponent~$d$ ist ein Teiler des Grades~$m$ der Gruppe; dann sind in der Reihe
\[
1,\ w,\ w^{2},\ \dots\ w^{d-1},\ \dots
\]
aller Potenzen von $w$ nur die ersten $d$ voneinander verschieden, während die höheren Potenzen sich immer in derselben Reihenfolge wiederholen. Es besteht also der allgemeine Satz:
\begin{Theorem}
Jede Wurzel der Gleichung $x^{m} = 1$ gehört zu einem Exponenten~$d$, der ein Teiler von~$m$ (also eventuell auch gleich $m$ selbst) ist.
\end{Theorem}

Wir lösen jetzt die wichtige Frage, welche gewissermaßen die Umkehrung des vorigen Satzes bildet: Es sei $d$ irgendein beliebiger Teiler von~$m$; wieviele unter den $m$~Wurzeln der Gleichung $x^{m} = 1$ gehören gerade zum Exponenten~$d$? Zur Lösung dieser Frage führen folgende Bemerkungen: Gehört die Zahl~$w$ zum Exponenten~$d$, so genügt sie der Gleichung $x^{d} = 1$. Ist ferner $dd' = m$, so folgt aus der Identität:
\[
x^{m} - 1 = (x^{d} - 1)(1 + x^{d} + x^{2d} + \dots + x^{(d'-1)d}),
\]
daß $x^{d} - 1$ ein Teiler von $x^{m} - 1$ ist. Da die Gleichung $x^{m} - 1 = 0$ nach Voraussetzung so viele Wurzeln besitzt, als ihr Grad angibt, so gilt nach dem Satze auf voriger Seite dasselbe von $x^{d} - 1 = 0$. Gibt es nun wenigstens eine zum Exponenten~$d$ gehörige Wurzel~$w$, so \Pg{151} genügen die $d$ voneinander verschiedenen Potenzen $1$,~$w$, $w^{2}$,~\dots~$w^{d-1}$ ebenfalls der letzten Gleichung, da ja auch $(w^{k})^{d} = (w^{d})^{k} = 1$ ist. Also ist dann identisch
\[
x^{d} - 1 = (x - 1)(x - w) \dots (x - w^{d-1}),
\]
während diese Gleichung andere Wurzeln nicht besitzen kann. Um nun zu finden, wieviele unter diesen Wurzeln~$w^{k}$ zum Exponenten~$d$ gehören, bezeichnen wir den größten gemeinsamen Teiler $(k, d)$ von $k$~und~$d$ mit~$\delta$, so daß sich ergibt:
\[
k = k_{0}\delta,\quad d = d_{0}\delta,\quad (k_{0}, d_{0}) = 1.
\]
Soll dann
\[
(w^{k})^{\bar{d}} = w^{k_{0}\delta\bar{d}} = 1
\]
sein, so muß der Exponent $k_{0}\delta\bar{d}$ durch $d = d_{0}\delta$, also $k_{0}\bar{d}$ durch $d_{0}$ oder, da $(k_{0}, d_{0}) = 1$ ist, $\bar{d}$ durch $d_{0}$ teilbar sein. Der kleinste mögliche positive Wert von~$\bar{d}$, für welchen die obige Gleichung besteht, ist also $d_{0} = \dfrac{d}{(k, d)}$. Die Wurzel~$w^{k}$ gehört also stets und nur dann zum Exponenten~$d$ selbst, wenn $(k, d) = 1$, \dh\ $k$ zu $d$ teilerfremd ist. Gibt es also überhaupt eine zum Exponenten~$d$ gehörige Wurzel~$w$, so gibt es genau $\phi(d)$ solche Wurzeln, wenn wieder $\phi(d)$ die Anzahl der inkongruenten Einheiten modulo~$d$, also die Anzahl derjenigen Zahlen aus der Reihe $1$,~$2$,~\dots~$d - 1$ bedeutet, welche mit $d$ keine Primzahl gemeinsam haben; denn die zu $d$ gehörigen Wurzeln sind alle und nur die Potenzen~$w^{k}$ von~$w$, deren Exponent kleiner als $d$ und zu $d$ teilerfremd ist.

Zu jedem Teiler $d$ von $m$ als Exponent gehört also entweder gar keine Wurzel~$w$ oder genau $\phi(d)$ Wurzeln. Ist also $\psi(d)$ die Anzahl der zu $d$ als Exponent gehörigen Wurzeln~$w$, so ist entweder $\psi(d) = \phi(d)$ oder $\psi(d) = 0$. Die letzte Möglichkeit nun kann nie eintreten. Denn da jede der $m$~Wurzeln zu einem einzigen unter den Teilern von $m$ als Exponenten gehören muß, so besteht für die sämtlichen Zahlen $\psi(d)$ die Beziehung:
\[
\sum_{d/m} \psi(d) = m,
\]
wo die Summation über alle Teiler $d$ von $m$ zu erstrecken ist. Da aber \Pg{152} nach \Seite{99}~\Eq{(12)} genau dieselbe Gleichung für die sämtlichen Zahlen $\phi(d)$ besteht, so muß
\[
\sum (\phi(d) - \psi(d)) = 0
\]
sein; und weil ferner jede einzelne dieser Differenzen nur $0$ oder positiv sein kann, so ist diese Gleichung nur dann erfüllt, wenn für jeden Teiler~$d$
\[
\psi(d) = \phi(d)
\]
ist. Es besteht also der Satz:
\begin{Theorem}
Zu jedem Teiler $d$ von $m$ gehören genau $\phi(d)$\; \Ord{$m$}{-te}~Einheitswurzeln. Speziell gibt es also stets $\phi(m)$\; \Ord{$m$}{-te}~Einheitswurzeln, welche zum Exponenten~$m$ selbst gehören; diese werden \so{primitive} \Ord{$m$}{-te}~\so{Einheitswurzeln} genannt.
\end{Theorem}

Da die Anzahl $\phi(d)$ aller zu $d$ teilerfremden Zahlen der Reihe $1$,~$2$,~\dots~$d$ sicher positiv ist, weil doch mindestens die Zahl~$1$ zu ihnen gehört, so existiert für jeden Teiler~$d$ von $m$ mindestens eine gerade zu diesem Exponenten gehörige Wurzel unserer Gleichung. Speziell gibt es also unter den $m$~Wurzeln mindestens eine zu $m$ selber gehörige oder primitive Wurzel.

Ist $w$ eine beliebige dieser primitiven Einheitswurzeln, so sind nach der früheren Bemerkung die $m$~Zahlen
\[
1,\ w,\ w^{2},\ \dots\ w^{m-1}
\]
$m$ voneinander verschiedene \Ord{$m$}{-te}~Einheitswurzeln,
\begin{Theorem}[\noindent]
alle \Ord{$m$}{-ten} Einheitswurzeln sind also als Potenzen einer primitiven Einheitswurzel darstellbar.
\end{Theorem}

Setzt man endlich in der identischen Gleichung
\[
x^{m} - 1 = (x - w_{0})(x - w_{1}) \dots (x - w_{m-1})
\]
$x = 0$, so ergibt sich die Gleichung:
\[
w_{0} w_{1} \dots w_{m-1} = (-1)^{m-1}.
\]

Ist $m$ gerade, so besitzt die Gleichung $x^{m} - 1 = 0$ auch die Wurzel~$-1$. Ist $w$~eine \Example{59}primitive Wurzel dieser Gleichung, so ist stets $\bar{w} = w^{\efrac{m}{2}} = -1$; da nämlich $\bar{w}^{2} = w^{m} = 1$ ist, so kann nur $\bar{w} = w^{\efrac{m}{2}} = +1$ oder $-1$ sein, und der erste Fall kann nicht eintreten, da $w$ primitive Wurzel ist.

\setcounter{footnote}{0}\PaperStart{10}{Achtes Kapitel. Die Elemente der Zahlentheorie im Körper der p-adischen Zahlen.}
\PartTitle{\Pg{153}Achtes Kapitel.}{Die Elemente der Zahlentheorie im Körper der $p$-adischen Zahlen.}
\Sect{8-1}{\S~1.}{Die Einheitswurzeln im Körper der $p$-adischen Zahlen.}{§ 1. Die Einheitswurzeln im Körper der p-adischen Zahlen.}

Nach diesen analytischen und algebraischen Vorbereitungen wende ich mich zu einer Untersuchung der wichtigsten Fragen der elementaren Zahlentheorie. Alle diese Fragen, welche sich, wie bereits früher (\aSeite{17}) erwähnt wurde, auf die Multiplikation oder Division der Zahlen beziehen, vereinfachen sich nun in wunderbarer Weise, wenn wir jeder $p$-adischen Zahl eindeutig einen Logarithmus zuordnen können, ebenso wie uns dies im vorigen Kapitel für die Haupteinheiten modulo~$p$ bzw.\ modulo~$4$ bereits gelungen ist. In der Tat geht ja dann jede Frage über das Produkt oder den Quotienten von gegebenen Zahlen in die entsprechende Frage in bezug auf die Summe bzw.\ die Differenz ihrer Logarithmen über, und diese ist natürlich sehr viel einfacher zu lösen als die vorige.

Es wird die Aufgabe dieses Kapitels sein, für alle $p$-adischen Zahlen ihre Logarithmen zu bestimmen und mit Hilfe dieser Logarithmenrechnung die wichtigsten Fragen der elementaren Arithmetik zu lösen. Hier werden notwendig die $p$-adischen Einheitswurzeln gebraucht werden; darum will ich zuerst die Frage lösen, welche Einheitswurzeln im Körper~$K(p)$ der $p$-adischen Zahlen existieren, \dh\ für welche Exponenten~$m$ die Gleichung
\[
x^{m} - 1 = 0\ (p)
\]
in $K(p)$ Wurzeln hat. Ich beweise da zuerst den wichtigen Satz: \Pg{154}
\begin{Theorem}
Ist $p$ irgendeine ungerade Primzahl, so besitzt die Gleichung
\[
\Tag{(1)}
x^{p-1} - 1 = 0\ (p)
\]
im Körper~$K(p)$ genau $(p - 1)$ voneinander verschiedene Wurzeln, \dh\ so viele Wurzeln, als ihr Grad angibt.
\end{Theorem}

Ich beweise diesen Satz dadurch, daß ich ein Verfahren angebe, für jede der $p - 1$~Zahlen $i = 1$, $2$,~\dots~$p - 1$ eine ganze $p$-adische Zahl
\[
w_{i} = i + i_{1} p + i_{2} p^{2} + \dots
\]
mit dem Anfangsgliede~$i$ zu bilden, für welche $w_{i}^{p-1} = 1$ ist. Diese $p - 1$~Zahlen $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ sind dann schon modulo~$p$ inkongruent, also sicher für den Bereich von $p$ voneinander verschieden; unser Satz ist dann also vollständig bewiesen.

Es sei also $i$ irgendeine der $p - 1$~Zahlen $1$,~$2$,~\dots~$p - 1$; dann genügt sie nach dem \Name{Fermat}schen Satze für die Potenzen $p$,~$p^{2}$,~$p^{3}$,~\dots\ $p^{k+1}$,~\dots\ als Moduln der Reihe nach den Kongruenzen:
\begin{align*}
i^{\phi(p)} = i^{p-1} &\equiv 1 \quad(\mod.~p) \\
i^{\phi(p^{2})} = i^{p(p-1)} &\equiv 1 \quad(\mod.~p^{2}) \\
i^{\phi(p^{3})} = i^{p^{2}(p-1)} &\equiv 1 \quad(\mod.~p^{3}) \\
\PadTo[l]{i^{(p)} = i^{p^{2}(p-1)}}{\vdots} & \\
\Tag{(2)}
i^{\phi(p^{k+1})} = i^{p^{k}(p-1)} &\equiv 1 \quad(\mod.~p^{k+1}) \\
\PadTo[l]{i^{(p)} = i^{p^{2}(p-1)}}{\vdots} &
\end{align*}

Schreibt man diese Kongruenzen allgemein in der Form
\[
\Tag{(2^{a})}
\frac{i^{p^{k+1}}}{i^{p^{k}}} \equiv 1 \quad\text{oder}\quad
i^{p^{k+1}} \equiv i^{p^{k}} \quad(\mod.~p^{k+1}),
\]
so erkennt man, daß sich die Potenzen
\[
\Tag{(3)}
i,\ i^{p},\ i^{p^{2}},\ i^{p^{3}},\ \dots
\]
für den Bereich von $p$ einer Grenze $w_{i}$ nähern, welche eine wohlbestimmte $p$-adische Zahl ist und mit jeder vorgegebenen Genauigkeit berechnet werden kann. Bildet man nämlich die Reihe
\[
\Tag{(4)}
w_{i} = i + (i^{p} - i) + (i^{p^{2}} - i^{p}) + \dots \quad(p)
\]
\Pg{155} und beachtet dabei, daß nach \Eq{(2^{a})} allgemein $i^{p^{k+1}} - i^{p^{k}} = i_{k+1} p^{k+1}$ gesetzt werden kann, so ergibt sich für $w_{i}$ die $p$-adische Darstellung:
\[
\Tag{(5)}
w_{i} = i + i_{1} p + i_{2} p^{2} + \dots\ (p);
\]
andererseits sind die Näherungswerte von $w_{i}$ folgende:
\[
\Tag{(5^{a})}
w_{i}^{(0)} = i,\quad
w_{i}^{(1)} = i + (i^{p} - i) = i^{p},\ \dots\quad
w_{i}^{(k)} = i^{p^{k}},\ \dots.
\]

Hieraus folgt, daß die so bestimmte Zahl~$w_{i}$ der Gleichung
\[
w_{i}^{p-1} = 1\ (p)
\]
genügt, weil nach \Eq{(2)} für jede noch so hohe Potenz von $p$ als Modul für die Näherungswerte von $w_{i}$ die Kongruenz besteht:
\[
(w_{i}^{(k)})^{p-1} = i^{p^{k}(p-1)} \equiv 1\ (\mod.~p^{k+1}).
\]

Jede der $p - 1$ verschiedenen $p$-adischen Zahlen $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ ist also in der Tat eine Wurzel der Gleichung
\[
x^{p-1} - 1 = 0\ (p)
\]
und nach dem Satze \aSeite{148} kann diese auch nicht mehr Wurzeln als die angegebenen besitzen; im Körper~$K(p)$ gibt es somit genau~$p - 1$ $(p - 1)$-te Einheitswurzeln $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$, wobei der Index~$i$ jedesmal das Anfangsglied der $p$-adischen Darstellung~\Eq{(4)} von $w_{i}$ bedeutet.

Anstatt die $(p - 1)$ Einheitswurzeln~$w_{i}$ durch die unendlichen Reihen~\Eq{(4)} darzustellen, kann man sie auch durch die unendlichen Produkte
\[
\Tag{(6)}
\begin{aligned}
\frac{i}{1}·\frac{i^{p}}{i}·\frac{i^{p^{2}}}{i^{p}} \dots
  &= i^{1}·i^{\phi(p)}·i^{\phi(p^{2})}·i^{\phi(p^{3})} \dots \\
  &= i^{1+\phi(p)+\phi(p^{2})+\dots}\ (p)
\end{aligned}
\]
definieren. Da nämlich für jeden Faktor derselben nach dem Fermatschen Satze:
\[
i^{\phi(p^{k+1})} = i^{p^{k+1}-p^{k}} = 1 + i_{k+1} p^{k+1}
\]
ist, so konvergieren jene Produkte unbedingt, und ihre Näherungswerte sind der Reihe nach:
\[
\frac{i}{1} = i,\quad
\frac{i}{1}·\frac{i^{p}}{i} = i^{p},\quad
\frac{i}{1}·\frac{i^{p}}{i}·\frac{i^{p^{2}}}{i^{p}} = i^{p^{2}},\ \dots,
\]
\Pg{156} stimmen also mit den in \Eq{(5^{a})} angegebenen Näherungswerten der Einheitswurzeln $w_{i}$ überein.

Von den $(p - 1)$-ten Einheitswurzeln $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ sind die erste und die letzte stets rationale Zahlen; in der Tat ist ja
\[
w_{1} = 1 + (1^{p} - 1) + \dots = 1,
\]
und da auch $(-1)^{p-1} = 1$ ist, so muß die zu $-1$ modulo~$p$ kongruente Einheitswurzel $w_{p-1} = -1$ sein. Dagegen sind die anderen $p - 3$ Wurzeln offenbar keine rationalen Zahlen.

So besitzt \zB\ die Gleichung:
\[
x^{6} - 1 = 0\ (7)
\]
die sechs Wurzeln:
\[
\Tag{(7)}
\begin{aligned}
w_{1} &= 1\MathOrd{,}00\,00 \dots; &w_{2} &= 2\MathOrd{,}46\,30\dots; &w_{3} &= 3\MathOrd{,}46\,30 \dots ;\\
w_{4} &= 4\MathOrd{,}20\,36 \dots; &w_{5} &= 5\MathOrd{,}20\,36\dots; &w_{6} &= 6\MathOrd{,}66\,66 \dots = -1.
\end{aligned}
\]

Aus den soeben durchgeführten Betrachtungen hat sich ergeben, daß die Gleichung $x^{m} - 1 = 0\ (p)$ für $m = p - 1$ im Körper der $p$-adischen Zahlen so viele Wurzeln hat, als ihr Grad angibt. Hieraus folgt also, daß alle \aSeite{149}~ff.\ über die \Ord{$m$}{-ten} Einheitswurzeln bewiesenen Sätze für diese $(p - 1)$-ten Einheitswurzeln gültig sind. Hiernach können wir also die folgenden Sätze über diese Zahlen $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ aussprechen:
\begin{Theorem}
Jede $(p - 1)$-te Einheitswurzel~$w$ gehört zu einem Teiler $d$ von $p - 1$ als Exponenten, \dh\ $d$~ist die kleinste positive Zahl, für welche $w^{d} = 1\ (p)$ ist; umgekehrt existieren zu jedem Teiler $d$ von $p - 1$ genau $\phi(d)$ unter jenen Einheitswurzeln, die gerade zum Exponenten~$d$ gehören. Ist speziell $w$ eine der $\phi(p - 1)$ primitiven $(p - 1)$-ten Einheitswurzeln, so sind alle $p - 1$~Wurzeln in der Reihe
\[
1,\ w,\ w^{2},\ \dots\ w^{p-2}
\]
enthalten.
\end{Theorem}

Will man also für ein bestimmtes $p$ alle $(p - 1)$-ten Einheitswurzeln bis auf eine bestimmte Anzahl von Stellen berechnen, so genügt es, dies für eine der \emph{primitiven} Wurzeln~$w$ zu tun; alle anderen findet man \Pg{157} einfach durch Potenzieren von~$w$ und erhält überdies eine einfache Probe für die Richtigkeit der Rechnung dadurch, daß sich zuletzt $w^{p-1} = 1\MathOrd{,}000 \dots$ ergeben muß.

So ist \zB\ für die Grundzahl $p = 13$\; $w = w_{6} = 6\MathOrd{,}1\,9\,10\,3 \dots$  eine primitive Wurzel, woraus durch Potenzieren folgt: $w^{2} = 10\MathOrd{,}1\,6\,3\,5 \dots$ usw. Zur leichteren Berechnung dieser primitiven Wurzel bemerke ich noch, daß \zB\ für $p = 13$ aus der Zerlegung
\[
x^{12} - 1 = (x^{6} - 1) (x^{2} + 1) (x^{4} - x^{2} + 1)
\]
leicht folgt, daß die $\phi(12) = 4$ primitiven zwölften Einheitswurzeln der Gleichung
\[
x^{4} - x^{2} + 1 = 0\ (13)
\]
genügen. Also ist eine dieser Wurzeln
\[
x = \sqrt{\frac{1 + \sqrt{-3}}{2}}\ (13)
\]
und sie kann hiernach leicht berechnet werden. Die Rechnung werde hier beispielshalber ausführlich wiedergegeben; man sieht leicht, daß das benutzte Verfahren der Quadratwurzelausziehung genau analog dem für gewöhnliche Zahlen üblichen ist, und daß auch hier das abgekürzte Verfahren zur Wurzelberechnung angewendet werden kann.
\begin{gather*}
\begin{array}{rcl*{5}{@{\,}r}@{\,}ll}
\sqrt{-3} ={}
  &\multicolumn{1}{l}{
    \rlap{$\sqrt{10\MathOrd{,}12\,12\,12 \dots}
                = 6\MathOrd{,} 3\,12\:6\,10 \dots\ (13)$}} \\
  &\phantom{\surd}
     &10& 2 \\
\cline{3-8}\Strut
  &  &  &10&12&12\rlap{\,$\dots$} &&&: 12 \\
  &  &  &10&11 \\
\cline{4-8}\Strut
  &  &  &  & 1&12&12&12 &\dots &: 12\:6 \\
  &  &  &  & 1& 5& 7&11 & \\
\cline{5-8}\Strut
  &  &  &  &  & 7& 5& 1 &\dots &: 12\:6\,11 \\
  &  &  &  &  & 7& 2& 4 &\dots \\
\cline{6-8}\Strut
  &  &  &  &  &  & 3&10 &\dots &: 12\dots
\end{array} \dbrk
\frac{1 + \sqrt{-3}}{2}
  = \frac{7\MathOrd{,}3\,12\,6\,10\dots}{2}
  = 10\MathOrd{,}1\,6\,3\,5\dots
\end{gather*}
also ergibt sich: \Pg{158}
\[
\begin{array}{rcl*{4}{@{\,}r}*{2}{@{\,}l}}
w_{6} ={}
  &\multicolumn{1}{l}{
    \rlap{$\sqrt{10\MathOrd{,}\,\Z1\,\Z6\,\Z3\,\Z5\dots}
                = 6\MathOrd{,}\,  1\,9\,10\,3\dots$}} \\
  &\phantom{\surd}
     &10\MathOrd{,}
        & 2 \\
\cline{3-8}\Strut
  &  &  &12&\Z5&\Z3& 5& \dots &: 12 \\
  &  &  &12& 1 \\
\cline{4-8}\Strut
  &  &  &  & 4& 3& 5& \dots &: 12\MathOrd{,} 2 \\
  &  &  &  & 4& 0& 5 \\
\cline{5-8}\Strut
  &  &  &  &  & 3& 0& \dots &: 12\MathOrd{,} 2 \dots \\
  &  &  &  &  & 3& 3& \dots \\
\cline{6-8}\Strut
  &  &  &  &  &  &10& \dots &: 12 \dots \\
  &  &  &  &  &  &10 \\
\cline{7-8}\Strut
  &  &  &  &  &  & 0& \dots
\end{array}
\]

Durch Potenzieren von $w = w_{6}$ finden wir sämtliche Wurzeln der Gleichung $x^{12} - 1 = 0\ (13)$ folgendermaßen: {\small
\begin{alignat*}{6}
w^{0} &= w_{1} &&= 1\MathOrd{,}0\,0\,0\,0· &
w^{4} &= w_{9} &&= 9\MathOrd{,}1\,6\,3\,5· &
w^{8} &= w_{3} &&= 3\MathOrd{,}11\,6\,9\,7· \\
w   &=w_{6}  &&= 6\MathOrd{,}1\,9\,10\,3· &
w^{5} &= w_{2} &&= 2\MathOrd{,}6\,2\,2\,4·  &
w^{9} &= w_{5} &&= 5\MathOrd{,}5\,1\,0\,5· \\
w^{2} &= w_{10}&&=10\MathOrd{,}1\,6\,3\,5· &
w^{6} &= w_{12}&&=12\MathOrd{,}12\,12\,12\,12·\ &
w^{10} &= w_{4} &&= 4\MathOrd{,}11\,6\,9\,7· \\
w^{3} &= w_{8} &&= 8\MathOrd{,}7\,11\,12\,7·\ &
w^{7} &= w_{7} &&= 7\MathOrd{,}11\,3\,2\,9· &
w^{11} &= w_{11} &&= 11\MathOrd{,}6\,10\,10\,8·
\end{alignat*}
} und durch nochmalige Multiplikation mit $w$ erhalten wir als Probe auf $4$ Stellen genau:
\[
w^{12} = 1\MathOrd{,}0\,0\,0\,0\dots.
\]

Es werde endlich bemerkt, daß für den Bereich der geraden Primzahl~$2$ die beiden dyadischen Einheitswurzeln $+1$~und~$-1$ vorhanden sind, welche die beiden Wurzeln der quadratischen Gleichung:
\[
x^{2} - 1 = 0\ (2)
\]
sind. Von ihnen ist $w = -1$ die primitive Wurzel, da beide Wurzeln durch sie als $w^{0} = 1$, $w^{1} = -1$ darstellbar sind. Im Falle $p = 2$ sind die beiden Einheitswurzeln $+1$~und~$-1$ modulo~$2$ kongruent und erst modulo~$2^{2}$ inkongruent, während für ein ungerades $p$ alle Einheitswurzeln bereits modulo~$p$ inkongruent sind. Erst später werde ich beweisen, daß für ein beliebiges $p$ der Körper~$K(p)$ der $p$-adischen Zahlen außer den hier angegebenen überhaupt keine anderen Einheitswurzeln enthält.

\Sect{8-2}{\Pg{159}\S~2.}{Die Einheitswurzeln sind die Invarianten der Kongruenzklassen modulo~$p$.}{§ 2. Die Einheitswurzeln sind die Invarianten der Kongruenzklassen modulo p.}

Die im vorigen Paragraphen gefundenen Resultate können wesentlich verallgemeinert werden, und dabei ergibt sich dann eine wichtige Beziehung der soeben betrachteten Einheitswurzeln zu den früher untersuchten Kongruenzklassen modulo~$p$.

Es sei
\[
A = a + a'p + a''p^{2} + \dots
\]
eine ganz beliebige ganze $p$-adische Zahl, deren Anfangsglied~$a$ eine der $p$~Zahlen $0$,~$1$,~\dots~$p - 1$ sein kann. Bildet man dann aus ihr genau wie in~\Eq{(4)} des vorigen Paragraphen die Reihe:
\[
\Tag{(1)}
A + (A^{p} - A) + (A^{p^{2}} - A^{p}) + \dots
\]
oder wie in \Eq{(6)} das unendliche Produkt:
\[
\Tag{(1^{a})}
\frac{A}{1}·\frac{A^{p}}{A}·\frac{A^{p^{2}}}{A^{p}}\dots,
\]
so beweist man wörtlich ebenso wie \aaO, daß sie beide unbedingt, und zwar gegen denselben Grenzwert~$w_{A}$ konvergieren. In der Tat haben beide Zahlgrößen dieselben Näherungswerte, nämlich die Zahlen
\[
A,\ A^{p},\ A^{p^{2}},\ \dots,
\]
und diese konvergieren, falls $A$ durch $p$ teilbar ist, offenbar gegen den Grenzwert Null. Ist dagegen $A$ eine Einheit modulo~$p$, so folgt aus dem dann gültigen Fermatschen Satz für eine beliebig hohe Potenz~$p^{k+1}$ von~$p$, daß wieder die Kongruenz
\[
(A^{p^{k}})^{p-1} \equiv 1\ (\mod.~p^{k+1})
\]
besteht. In diesem Falle ist also der Grenzwert~$w_{A}$ wieder eine der $p - 1$ Wurzeln der Gleichung $x^{p-1} - 1 = 0$ und zwar offenbar gleich derjenigen Einheitswurzel~$w_{a}$, deren Index gleich dem Anfangsgliede von $A = a$, $a'$,~$a''$~\dots\ ist.

Durch diese Reihen- oder Produktbildung gelangt man also ausgehend von einer beliebigen ganzen $p$-adischen Zahl~$A$ stets zu einem der $p$~Grenzwerte \Pg{160}
\[
\Tag{(2)}
w_{0} = 0,\quad
w_{1},\quad
w_{2},\ \dots\
w_{p-1},
\]
und zwar führen alle und nur die modulo~$p$ kongruenten Zahlen $A$, $A'$, $A''$,~\dots, welche also zu derselben Kongruenzklasse~$C_{a}$ modulo~$p$ gehören, zu demselben Grenzwerte~$w_{a}$. Man kann daher diese $p$~Zahlen \Eq{(2)} als \so{die Invarianten der $p$~Kongruenzklassen}
\[
C_{0},\quad
C_{1},\quad
C_{2},\ \dots\
C_{p-1}
\]
modulo~$p$ bezeichnen.

Diese $p$~Invarianten sind die $p$~Wurzeln der rationalen Gleichung:
\[
\Tag{(3)}
x^{p} - x = x(x^{p-1} - 1) = (x - w_{0})(x - w_{1}) \dots (x - w_{p-1}) = 0.
\]
Die Untersuchung dieser Gleichung führt auf eine größere Anzahl von Folgerungen für die Kongruenzklassen modulo~$p$.

Betrachtet man nämlich irgendeine zwischen den Invarianten $(w_{0}, w_{1}, \dots w_{p-1})$ bestehende ganze rationale Gleichung mit ganzzahligen Koeffizienten
\[
\Tag{(4)}
F(w_{0}, w_{1}, \dots w_{p-1}) = 0\ (p)
\]
als Kongruenz modulo~$p$, so ergibt sich die folgende Kongruenz zwischen den Zahlen $(0, 1, 2, \dots p - 1)$:
\[
\Tag{(4^{a})}
F(0, 1, \dots p - 1) \equiv 0\ (\mod.~p).
\]
Jeder solchen Gleichung zwischen den Zahlen~$w_{i}$ entspricht also eine Kongruenz zwischen ihren Anfangsgliedern. Übertragen wir so die \aSeite{156}~ff.\ bewiesenen Sätze über die Einheitswurzeln $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ auf ihre Anfangsglieder $1$,~$2$,~\dots~$p - 1$, so ergeben sich die folgenden Sätze:
\begin{Theorem}
Alle Einheiten modulo~$p$ genügen der Kongruenz:
\[
x^{p-1} - 1 \equiv 0\ (\mod.~p),
\]
\dh\ es besteht für ein variables $x$ die Zerlegung
\[
\Tag{(4^{b})}
x^{p-1} - 1 \equiv (x - 1)(x - 2) \dots (x - (p-1))\ (\mod.~p).
\]
Für $x = 0$ ergibt sich aus ihr die Kongruenz:
\[
\Tag{(4^{c})}
(p - 1)! = 1·2 \dots (p - 1) \equiv -1\ (\mod.~p),
\]
\Pg{161} der sog.\ \Name{Wilson}sche Satz für Primzahlen. Jede durch $p$ nicht teilbare Zahl~$a$ gehört modulo~$p$ zu einem Teiler~$d$ von~$p - 1$, \dh\ $d$ ist die kleinste positive Zahl, für welche
\[
\Tag{(5)}
a^{d} \equiv 1\ (\mod.~p)
\]
ist. Umgekehrt existieren zu jedem Teiler~$d$ von $p - 1$ genau $\phi(d)$ modulo~$p$ inkongruente Zahlen, welche gerade zum Exponenten~$d$ gehören; sie sind kongruent denjenigen $\phi(d)$ Einheitswurzeln, welche zum Exponenten~$d$ gehören. Speziell gibt es also genau $\phi(p - 1)$ inkongruente Zahlen~$g$, welche zum höchsten Exponenten $p - 1$ selbst gehören. Diese werden \so{primitive Wurzeln modulo~$p$} genannt. Sie sind kongruent den Anfangsgliedern der $\phi(p - 1)$ primitiven $(p - 1)$-ten Einheitswurzeln~$w_{g}$. Ist $g$ eine primitive Wurzel modulo~$p$, so sind alle $p - 1$~Potenzen
\[
\Tag{(6)}
1,\quad g,\quad g^{2},\ \dots\ g^{p-2}
\]
modulo~$p$ inkongruent; sie sind also den $p - 1$ inkongruenten Einheiten $1$,~$2$,~\dots~$p - 1$, abgesehen von der Reihenfolge, modulo~$p$ kongruent.
\end{Theorem}

Auf diese Fragen werde ich sehr bald (\aSeite{170}~ff.)\ genauer einzugehen haben, wenn die entsprechenden Resultate für eine Primzahlpotenz $p^{k}$ als Modul abzuleiten sind.

\Sect{8-3}{\S~3.}{Die Logarithmen der $p$-adischen Zahlen.}{§ 3. Die Logarithmen der p-adischen Zahlen.}

Da für jedes ungerade $p$ die $p$~Zahlen $w_{0}$,~$w_{1}$,~\dots~$w_{p-1}$ ebenso wie die ihnen kongruenten Zahlen $0$,~$1$,~\dots~$p - 1$ ein vollständiges Restsystem modulo~$p$ bilden, so können auch sie als Koeffizienten bei der Darstellung der $p$-adischen Zahlen benutzt werden, und dies soll immer dann geschehen, wenn eine theoretisch möglichst einfache Darstellung gebraucht wird.

\begin{Theorem}
Jede von Null verschiedene $p$-adische Zahl kann also stets und nur auf eine Weise in der Form
\[
A = w^{(\alpha)} p^{\alpha} + w^{(\alpha+1)} p^{\alpha+1} + \dots
\]
dargestellt werden, wo $w^{(\alpha)}$,~$w^{(\alpha+1)}$,~\dots\ Wurzeln der Gleichung \Pg{162} $x^{p} - x = 0$, \dh\ $(p - 1)$-te Einheitswurzeln oder Null bedeuten und $w^{(\alpha)} \neq 0$ ist.
\end{Theorem}

Diese Form von $A$ führt uns nun sofort zu der gesuchten logarithmischen Darstellung einer beliebigen $p$-adischen Zahl, falls $p$~eine beliebige \emph{ungerade} Primzahl ist. Schreibt man nämlich $A$ in der Form:
\[
A = w^{(\alpha)} p^{\alpha} (1 + w_{1} p + w_{2} p^{2} + \dots),
\]
wo auch $w_{1} = \dfrac{w^{(\alpha+1)}}{w^{(\alpha)}}$,~\dots\ Einheitswurzeln oder Null sind, so ist der eingeklammerte Teil eine Haupteinheit, welcher nach dem auf \Seite{143} bewiesenen Satze in der Form~$e^{\gamma}$ dargestellt werden kann, wo $\gamma$~eine durch $p$ teilbare $p$-adische Zahl bedeutet. Ferner ist $w^{(\alpha)}$ eine $(p - 1)$-te Einheitswurzel, also gleich einer Potenz~$w^{\beta}$ einer ein für alle Male fest gewählten primitiven Wurzel~$w$. Es ergibt sich somit der folgende Fundamentalsatz:
\begin{Theorem}
Jede von Null verschiedene $p$-adische Zahl läßt sich, falls $p$~eine beliebige ungerade Primzahl und $w$~eine beliebig, aber fest gewählte primitive $(p - 1)$-te Einheitswurzel ist, in der Form:
\[
A = p^{\alpha} w^{\beta} e^{\gamma}
\]
darstellen, wo $\alpha$~und~$\beta$ gewöhnliche ganze Zahlen bedeuten, und $\gamma$~eine mindestens durch $p$ teilbare $p$-adische Zahl ist.
\end{Theorem}

Die Exponenten $\alpha$~und~$\gamma$ sind eindeutig bestimmt, während $\beta$ wegen $w^{p-1} = 1$ nur bis auf ein beliebiges Vielfaches von $p - 1$ bestimmt ist. Beschränkt man $\beta$ also auf die Zahlen $0$,~$1$,~\dots~$p - 2$, so ist das ganze \Example{23}Exponentensystem $(\alpha, \beta, \gamma)$ durch $A$ eindeutig festgelegt.

Auch für die eine \emph{gerade} Primzahl~$2$ existiert genau dieselbe Darstellung; nur hat da die Zahl~$w$ eine etwas andere Bedeutung. Für den Bereich von $2$ ist nämlich jede Einheit in der reduzierten Form
\[
\epsilon
  = 1\MathOrd{,}\epsilon_{1}\,\epsilon_{2}\,\epsilon_{3} \dots
  = 1 + \epsilon_{1}·2 + \epsilon_{2}·2^{2} + \dots\ (2),
\]
in der die Koeffizienten $\epsilon_{i}$ nur $0$ oder $1$ sein können, eine Haupteinheit modulo~$2$. Von den beiden Einheiten
\[
\begin{array}{r@{\,}c@{\,}l*{3}{@{\ }c}@{\,}l}
 \epsilon &=& 1, &\epsilon_{1}    &\epsilon_{2}    &\epsilon_{3}    &\dots \\
-\epsilon &=& 1, &1{-}\epsilon_{1}&1{-}\epsilon_{2}&1{-}\epsilon_{3}&\dots
\end{array}
\]
\Pg{163} ist dann eine einzige auch eine Haupteinheit modulo~$4$, nämlich $\epsilon$ selbst oder~$-\epsilon$, je nachdem $\epsilon_{1} = 0$ oder $1$ ist. Jede von Null verschiedene dyadische Zahl kann also auf eine einzige Weise in der Form geschrieben werden
\[
A = 2^{\alpha} (-1)^{\beta} (1 + e_{2}·2^{2} + e_{3}·2^{3} + \dots),
\]
wo $2^{\alpha}$ die größte in ihr enthaltene Potenz von~$2$, $\beta = 0$ oder $1$ ist, und die in der Klammer stehende Reihe eine eindeutig bestimmte Haupteinheit modulo~$4$ bedeutet. Diese letztere kann nun nach \Seite{143} wieder gleich $e^{\gamma}$ gesetzt werden, wo $\gamma$ ein Multiplum von $4$ ist. Setzt man also in diesem Falle $(-1) = w$, so hat man auch hier die Darstellung
\[
A = 2^{\alpha} w^{\beta} e^{\gamma},
\]
wo jetzt der zweite Exponent nur modulo~$2$ bestimmt ist, während die ganze Zahl~$\alpha$ und die dyadische Zahl $\gamma = 4\gamma_{0}$ eindeutig durch $A$ gegeben sind.
\begin{Theorem}
Ist also $p$~eine beliebige Primzahl, so besteht für jede von Null verschiedene $p$-adische Zahl~$A$ die Exponentialdarstellung
\[
\Tag{(1)}
A = p^{\alpha} w^{\beta} e^{\gamma},
\]
in der $w$ eine primitive $(p - 1)$-te Einheitswurzel für ein ungerades $p$ ist, während $w$ die primitive zweite Einheitswurzel, nämlich~$-1$, für $p = 2$ bedeutet. In jedem Falle ist $\alpha$ die Ordnungszahl von~$A$, $\gamma$~der Logarithmus der zu $A$ gehörigen Haupteinheit.
\end{Theorem}

Bei dieser Darstellung ist der erste Faktor
\[
|A| = p^{\alpha}
\]
der \aSeite{108} definierte absolute Betrag der Zahl~$A$; der zweite Faktor~$w^{\beta}$ soll \so{die zu $A$ gehörige Einheitswurzel} heißen; endlich soll der Exponentialfaktor~$e^{\gamma}$ als \so{die zu $A$ gehörige Haupteinheit} bezeichnet werden. Wir wählen im folgenden die primitive Einheitswurzel~$w$ unter den $\phi(p - 1)$ vorhandenen ein für alle Mal willkürlich, aber fest aus. Von den drei Exponenten $\alpha$,~$\beta$,~$\gamma$, durch die $A$ dann eindeutig bestimmt ist, ist der erste die Ordnungszahl von~$A$, der zweite soll \so{der Index}, der dritte \so{der zu $A$ gehörige \Pg{164} Logarithmus der Haupteinheit} oder \so{der Hauptlogarithmus von~$A$} genannt werden.\PageLabel{164}

Wir wollen nun im folgenden das zu einer beliebigen Zahl $A = p^{\alpha} w^{\beta} e^{\gamma}$ gehörige Exponentensystem $(\alpha, \beta, \gamma)$ den \so{Logarithmus von~$A$} (für den Bereich von~$p$) nennen und durch $\lg_{p} A$ oder, wo kein Mißverständnis zu befürchten ist, ohne den Index~$p$ durch
\[
\Tag{(2)}
\lg A = (\alpha, \beta, \gamma)
\]
bezeichnen.

Dann gehört zu jeder $p$-adischen Zahl~$A$ ein Logarithmus $(\alpha, \beta, \gamma)$, und da ja $w^{k(p-1)} = 1$ ist, da somit allgemeiner
\[
A = p^{\alpha} w^{\beta} e^{\gamma} = p^{\alpha} w^{\beta+k(p-1)} e^{\gamma}
\]
ist, so gehören zu jeder Zahl~$A$ unendlich viele Logarithmen
\[
\Tag{(2^{a})}
\lg A = (\alpha, \beta + k(p-1), \gamma),
\]
welche aus einem unter ihnen durch Vermehrung des zweiten Exponenten um ein beliebiges Multiplum von $(p - 1)$ hervorgehen. Speziell besitzt die Zahl $1 = p^{0} w^{0} e^{0}$ den Logarithmus $(0, 0, 0)$ und allgemeiner die Logarithmen $(0, k(p - 1), 0)$, und da die Gleichung
\[
p^{\alpha} w^{\beta} e^{\gamma}
  = p^{\alpha} w^{\beta} (1 + \frac{\gamma}{1} + \dots) = 1
\]
dann und nur dann erfüllt ist, wenn $\alpha = 0$, $\beta = k(p - 1)$, $\gamma = 0$ st\Sic{51}, so folgt, daß dann und nur dann $A = 1$ ist, wenn $\lg A = (0, k(p - 1), 0)$ ist. Es ist also stets $\lg(1) = (0, 0, 0) = (0, k(p - 1), 0)$. Hieraus ergibt sich sofort der allgemeine Satz:
\begin{Theorem}
Zwei $p$-adische Zahlen sind dann und nur dann gleich, wenn sich ihre Logarithmen nur im zweiten Exponenten um ein Vielfaches von $p - 1$ unterscheiden.
\end{Theorem}

In der Tat folgt ja aus der Gleichung
\[
A = p^{\alpha} w^{\beta} e^{\gamma} = A' = p^{\alpha'} w^{\beta'} e^{\gamma'},
\]
daß
\[
\frac{A}{A'} = p^{\alpha-\alpha'} w^{\beta-\beta'} e^{\gamma-\gamma'} = 1,
\]
\Pg{165} also $\alpha = \alpha'$, $\gamma = \gamma'$, $\beta = \beta' + k(p - 1)$ sein muß.

Ferner hat $0$ den Logarithmus
\[
\Tag{(3)}
\lg (0) = (+\infty, \beta ,\gamma),
\]
wo $\beta$ und $\gamma$ beliebig gewählt werden können.

Umgekehrt gehört zu jedem Logarithmus $(\alpha, \beta, \gamma)$, dessen erster Exponent~$\alpha$ nur nicht negativ unendlich ist, eine eindeutig bestimmte $p$-adische Zahl $A = p^{\alpha} w^{\beta} e^{\gamma}$, deren Logarithmus gleich $(\alpha, \beta, \gamma)$ ist und welche \so{der Numerus von~$(\alpha, \beta, \gamma)$} genannt werden soll. Zu $(-\infty, \beta, \gamma)$ gehört keine $p$-adische Zahl, da eine solche ja niemals eine negativ unendliche Ordnungszahl besitzt.

Wir wollen auch für die Logarithmen die Gleichheit und eine Verknüpfungsoperation definieren, welche wir \so{Addition} nennen wollen, und von der sofort zu sehen ist, daß für sie die Grundeigenschaften der Addition gelten, sowie daß im Bereiche der Logarithmen die Addition unbeschränkt und eindeutig ausführbar ist.

\begin{Theorem}
Zwei Logarithmen
\[
a = (\alpha, \beta, \gamma) \qquad a' = (\alpha', \beta', \gamma')
\]
heißen dann und nur dann \so{gleich} $(a = a')$, wenn ihre ersten und dritten Exponenten beziehlich gleich sind und ihre zweiten Exponenten sich um ein Multiplum von~$p - 1$ unterscheiden, \dh\ modulo~$(p - 1)$ kongruent sind; ferner auch, wenn $\alpha = \alpha' = \infty$ ist.

Sind
\[
a = (\alpha, \beta, \gamma) \quad\text{und}\quad a' = (\alpha', \beta', \gamma')
\]
zwei beliebige Logarithmen, so wollen wir unter der \so{Summe}~$a + a'$ derselben den Logarithmus:
\[
a + a' = (\alpha + \alpha', \beta + \beta', \gamma + \gamma')
\]
verstehen.
\end{Theorem}

Offenbar ist die so definierte Addition der Logarithmen eine assoziative und kommutative Operation und für sie besteht, wenn man $\lg (0) = (+\infty, \beta, \gamma)$ als Subtrahendus ausschließt, das Gesetz der unbeschränkten und eindeutigen Subtraktion: Sind nämlich $a = (\alpha, \beta, \gamma)$ \Pg{166} und $a' = (\alpha', \beta', \gamma')$ zwei beliebige Logarithmen, so gibt es, falls $a$ nicht $\lg (0)$ ist, einen einzigen Logarithmus $x = (\xi, \eta, \zeta)$, für welchen
\[
a + x = a'
\]
wird, nämlich den Logarithmus
\[
x = (\alpha' - \alpha, \beta' - \beta, \gamma' - \gamma).
\]
Dieser soll also die \so{Differenz} der Logarithmen $a'$~und~$a$ genannt und durch $a' - a$ bezeichnet werden.

Ist dagegen $a = \lg (0)$, $a' \neq \lg (0)$, so besitzt die Gleichung
\[
(+\infty, \beta, \gamma) + (\xi, \eta, \zeta) = (\alpha', \beta', \gamma')
\]
im Bereiche der Logarithmen keine Lösung, da ja $\xi = \alpha' - \infty = -\infty$ sein müßte.

Die Logarithmen aller $p$-adischen Zahlen bilden somit bei Ausschluß von $\log(0)$ einen Modul, in dem die beiden soeben definierten zu einander inversen Operationen der Addition und Subtraktion unbeschränkt und eindeutig ausführbar sind.

Es gibt also ein einziges Nullelement
\[
0 = (0, 0, 0) = (0, k(p - 1), 0) = \lg (1),
\]
welches als das Einheitselement für die Addition angesehen werden kann, da allein für dieses $a + 0 = a$ ist.

Sind $A = p^{\alpha} w^{\beta} e^{\gamma}$ und $A' = p^{\alpha'} w^{\beta'} e^{\gamma'}$ zwei beliebige $p$-adische Zahlen, zu denen also die Logarithmen:
\[
a = \lg A = (\alpha, \beta, \gamma) \quad\text{und}\quad
a' = \lg A' = (\alpha', \beta', \gamma')
\]
gehören, so sind zunächst nach dem \aSeite{164} bewiesenen Satze $A$~und~$A'$ dann und nur dann gleich, wenn ihre Logarithmen $a$~und~$a'$ gleich sind; ferner gehören zu dem Produkte und dem Quotienten
\[
A·A' = p^{\alpha+\alpha'} w^{\beta+\beta'} e^{\gamma+\gamma'} \quad\text{und}\quad
\frac{A}{A'} = p^{\alpha-\alpha'} w^{\beta-\beta'} e^{\gamma-\gamma'}
\]
von zwei beliebig gegebenen Zahlen $A$~und~$A'$ die Logarithmen $a + a'$ und $a - a'$, \dh\ es bestehen genau wie in der elementaren Analysis die Gleichungen: \Pg{167}
\[
\Tag{(4)}
\lg (AA') = \lg A + \lg A', \quad
\lg \left(\frac{A}{A'}\right) = \lg A - \lg A'.
\]
Wendet man die erste Gleichung auf ein Produkt von $m$ gleichen Faktoren an, so folgt:
\[
\Tag{(4^{a})}
\lg (A^{m}) = m\lg A = (m\alpha, m\beta, m\gamma).
\]

Aus der allgemein gültigen logarithmischen Darstellung der $p$-adischen Zahlen ziehe ich noch die wichtige Folgerung, auf welche ich bereits \aSeite{158} unten hingewiesen hatte:
\begin{Theorem}
Die einzigen Einheitswurzeln, welche im Körper~$K(p)$ der $p$-adischen Zahlen vorhanden sind, sind die $p - 1$\; $(p - 1)$-ten Einheitswurzeln $(1, w, w^{2}, \dots w^{p-2})$ bzw.\ für $p = 2$ die Zahlen~$±1$.
\end{Theorem}

Soll nämlich $A = p^{\alpha} w^{\beta} e^{\gamma}$ einer Gleichung $x^{m} = 1$ genügen, so muß
\[
A^{m} = p^{m\alpha} w^{m\beta} e^{m\gamma} = 1,
\]
also $m\alpha = m\gamma = 0$ sein; \dh\ nur die Zahlen $A = w^{\beta}$ sind Einheitswurzeln.

Ist
\[
\Tag{(5)}
A = p^{\alpha} w^{\beta} e^{\gamma}
\]
eine beliebige Zahl, so will ich die größte im Hauptlogarithmus~$\gamma$ enthaltene Potenz~$p^{\kappa}$ von $p$ den \so{\Example{75}Teiler des Hauptlogarithmus} nennen. Dieser Teiler ist also für ein ungerades $p$ mindestens gleich~$p^{1}$, für $p = 2$ mindestens gleich~$2^{2}$. Ferner soll für ein ungerades $p$ der größte gemeinsame Teiler
\[
\Tag{(6)}
\delta = (\beta, p - 1)
\]
des Index mit~$p - 1$ \so{der Teiler dieses Index} oder \so{der Indexteiler von~$A$} genannt werden; für $p = 2$ wird der entsprechende Teiler
\[
\Tag{(6^{a})}
\delta = (\beta, 2),
\]
\dh\ gleich $1$~oder~$2$\Sic{52}, je nachdem $\beta$ gerade oder ungerade ist. Im ersten Falle ist der Indexteiler stets und nur dann gleich~$1$, wenn $(\beta, p - 1) = 1$,  wenn also $w^{\beta}$~eine primitive Einheitswurzel ist; er hat seinen größten Wert $\delta = p - 1$ bzw.\ $\delta = 2$, wenn $\beta$~ein Multiplum von $p - 1$ bzw.\ von~$2$, wenn also $w^{\beta} = 1$ ist. Der Indexteiler~$\delta$ ist von \Pg{168} der Wahl der primitiven Wurzel~$w$ ganz unabhängig; denn ist $w'$ eine der $\phi(p - 1)$ primitiven Wurzeln, so ist ja $w = w'^{r}$, wo $(r, p - 1) = 1$ ist, und es wird $w^{\beta} = w'^{r\beta}$; somit ist für die primitive Wurzel~$w'$
\[
\delta' = (r\beta, p - 1) = (\beta, p - 1) = \delta.
\]
Setzen wir jetzt in~\Eq{(5)}
\[
\beta = \delta\beta_{0} , \quad
\gamma = p^{\kappa} \gamma_{0},
\]
so ergibt sich für jede Zahl~$A$ die Darstellung
\[
\Tag{(7)}
A = p^{\alpha} w^{\delta\beta_{0}} e^{p^{\kappa}\gamma_{0}},
\]
welche bei eingehenderen Untersuchungen häufig gebraucht werden wird.

\Sect{8-4}{\S~4.}{Untersuchung der $p$-adischen Zahlen für eine Primzahlpotenz~$p^{k}$ als Modul.}{§ 4. Untersuchung der p-adischen Zahlen für eine Primzahlpotenz pk als Modul.}

Ich wende mich nun zu einer eingehenderen Untersuchung der $p$-adischen Zahlen $A = p^{\alpha} w^{\beta} e^{\gamma}$ für eine beliebige Potenz~$p^{k}$ von $p$ als Modul. Hierbei kann ich von vornherein die Ordnungszahl $\alpha = 0$, \dh\ die zu betrachtenden Zahlen $E = w^{\beta} e^{\gamma}$ als Einheiten voraussetzen, da es ja auf dasselbe herauskommt, ob man $A = p^{\alpha} E$ modulo~$p^{k}$ oder ob man $E$ modulo~$p^{k-\alpha}$ untersucht.

Zuerst erledige ich die beiden trivialen Fälle, daß der Modul~$p^{k}$ gleich~$2^{1}$ oder gleich~$2^{2}$ ist. Da nun für den Bereich von~$2$ jede Einheit
\[
E = (-1)^{\beta} e^{\gamma} \equiv (-1)^{\beta} \equiv ±1\ (\mod.~4)
\]
ist, weil ja hier der Hauptlogarithmus von $\gamma$\Sic{53} mindestens durch $4$ teilbar ist, und da modulo~$2$ außerdem noch die beiden Einheitswurzeln $+1$ und~$-1$ kongruent werden, so ergeben sich hier die beiden auch an sich selbstverständlichen Sätze:
\begin{Theorem}
Modulo $2$ betrachtet sind alle dyadischen Einheiten kongruent~$+1$, für den Modul~$4$ existieren allein die beiden inkongruenten Einheiten $+1$~und~$-1$.
\end{Theorem}

\Pg{169} Im folgenden kann und soll daher jetzt, falls $p = 2$ ist, immer $k \geqq 3$ vorausgesetzt werden. Dann besteht der folgende allgemeine Satz:
\begin{Theorem}
Eine $p$-adische Einheit $E = w^{\beta} e^{\gamma}$ ist dann und nur dann kongruent~$1$ modulo~$p^{k}$, wenn:
\[
w^{\beta} = 1, \quad \gamma \equiv 0\ (\mod.~p^{k})
\]
ist, wenn also ihr Index~$\beta$ durch $p - 1$ bzw.\ durch $2$ und ihr Hauptlogarithmus~$\gamma$ durch $p^{k}$ teilbar ist.
\end{Theorem}

Betrachtet man nämlich die Kongruenz:
\[
\Tag{(1)}
E = w^{\beta} e^{\gamma} \equiv 1\ (\mod.~p^{k}) \quad\text{bzw.}\quad
E = (-1)^{\beta} e^{\gamma} \equiv 1\ (\mod.~2^{k})
\]
zunächst modulo~$p$ bzw.\ für $p = 2$ modulo~$2^{2}$ und beachtet, daß für diesen Modul $e^{\gamma} \equiv 1$ wird, so ergibt sich:
\[
w^{\beta} \equiv 1\ (\mod.~p) \quad\text{bzw.}\quad
(-1)^{\beta} \equiv 1\ (\mod.~4),
\]
und da die Potenzen $(1, w, \dots w^{p-2})$ modulo~$p$ bzw.\ $(-1, +1)$ modulo~$4$ inkongruent sind, so muß $w^{\beta} = 1$ bzw.\ $(-1)^{\beta} = 1$ sein. Die dann aus~\Eq{(1)} folgende Kongruenz:
\[
e^{\gamma} \equiv 1\ (\mod.~p^{k})
\]
ist aber nach \Eq{(11)} \aSeite{137} allein dann erfüllt, wenn $\gamma$ durch $p^{k}$ teilbar ist.

Zwei Einheiten
\[
E \equiv\Sic{54} w^{\beta} e^{\gamma}, \quad
E' = w^{\beta'} e^{\gamma'}
\]
sind also allein dann modulo~$p^{k}$ kongruent, wenn ihr Quotient
\[
\frac{E}{E'} = w^{\beta-\beta'} e^{\gamma-\gamma'} \equiv 1\ (\mod.~p^{k}),
\]
wenn also:
\begin{align*}
\beta  &\equiv \beta'\ (\text{$\mod.~p - 1$, bzw.\ $\mod.~2$}), \\
\gamma &\equiv \gamma'\ (\mod.~p^{k})
\end{align*}
ist. Also bilden für ein ungerades $p$ die $(p - 1) p^{k-1} = \phi(p^{k})$ Einheiten: \Pg{170}
\[
\Tag{(2)}
w^{\beta} e^{p(c_{0}+c_{1}p+\dots+c_{k-2}p^{k-2})}
\quad
\begin{Conditions}
\left(
\begin{aligned}
 \beta &= 1, 2, \dots p-1 \\
 c_{i}   &= 0, 1, \dots p-1
\end{aligned}
\right)
\end{Conditions},
\]
für $p = 2$ die $2·2^{k-2} = 2^{k-1} = \phi(2^{k})$ Zahlen
\[
\Tag{(2^{a})}
(-1)^{\beta}·e^{4(c_{0}+c_{1}·2+\dots+c_{k-3}·2^{k-3})}
\quad
\begin{Conditions}
\left(
\begin{aligned}
 \beta &= 1, 2 \\
 c_{i}   &= 0, 1
\end{aligned}
\right)
\end{Conditions}
\]
ein vollständiges System modulo $p^{k}$ inkongruenter Einheiten.

Die $\phi(p^{k})$ modulo~$p^{k}$ inkongruenten Einheiten oder, was dasselbe ist, die zugehörigen Einheitsklassen für den Modul~$p^{k}$ bilden, wie \aSeite{102} unten bereits ausgeführt wurde, eine endliche Gruppe, und allein hieraus ergab sich nach dem Fermatschen Satze, daß für jede Einheit~$E$ die Kongruenz:
\[
\Tag{(3)}
E^{\phi(p^{k})} \equiv 1\ (\mod.~p^{k})
\]
besteht. Es ergibt sich aber weiter aus der \aSeite{105} durchgeführten Untersuchung der endlichen Gruppen, daß jede Einheit~$E$ zu einem Teiler $d$ von $\phi(p^{k})$ als Exponenten gehört, wenn nämlich $d$ die kleinste positive Zahl ist, für welche
\[
E^{d} \equiv 1\ (\mod.~p^{k})
\]
ist. Dann sind die $d$ ersten Potenzen $(1, E, E^{2}, \dots E^{d-1})$ sämtlich modulo~$p^{k}$ inkongruent.

Ich will jetzt den Exponenten~$d$ bestimmen, zu dem eine gegebene Einheit
\[
E = w^{\beta} e^{\gamma} = w^{\delta\beta_{0}} e^{p^{\kappa} \gamma_{0}}
\]
gehört, für welche der Indexteiler gleich~$\delta$ und der Teiler des Hauptlogarithmus gleich~$p^{\kappa}$ ist. Soll dann
\[
\Tag{(4)}
E^{d} = w^{\delta d\beta_{0}} e^{p^{\kappa} d\gamma_{0}} \equiv 1\ (\mod.~p^{k})
\]
sein, so muß nach dem auf der vorigen Seite bewiesenen Satze~$\delta d\beta_{0}$ durch $p - 1$ bzw.\ durch $2$ und $p^{\kappa} d\gamma_{0}$ durch $p^{k}$ teilbar sein, \dh\ es muß:
\[
\Tag{(4^{a})}
\begin{aligned}
\delta d &\equiv 0\ (\text{$\mod.~p-1$, bzw.\ $\mod.~2$}) \\
p^{\kappa} d &\equiv 0\ (\mod.~p^{k})
\end{aligned}
\]
sein. Ist also $\delta'$ der zu $\delta$ komplementäre Divisor von $p - 1$ bzw.\ von $2$~und~$p^{\kappa'}$ der zu $p^{\kappa}$ komplementäre Divisor von~$p^{k}$, so daß \Pg{171}
\[
\Tag{(5)}
\begin{aligned}
\delta\delta' &= p - 1 \text{ bzw.} = 2 \\
p^{\kappa}·p^{\kappa'} &= p^{k}
\end{aligned}
\]
ist, so folgen aus~\Eq{(4^{a})} durch Division mit~$\delta$ bzw.\ mit~$p^{\kappa}$ für $d$ die beiden Kongruenzen:
\[
\Tag{(4^{b})}
d \equiv 0\ (\mod.~\delta'), \quad
d \equiv 0\ (\mod.~p^{\kappa'}),
\]
\dh\ die Kongruenz~\Eq{(4)} ist allein dann erfüllt, wenn $d$ durch das kleinste gemeinsame Vielfache $[\delta', p^{\kappa'}]$ der beiden zu $\delta$ und $p^{\kappa}$ komplementären Teiler teilbar ist. Es ergibt sich also der allgemeine Satz:
\begin{Theorem}
Eine Einheit~$E$, deren Index den Teiler $\delta$ und deren Hauptlogarithmus den Teiler $p^{\kappa}$ hat, gehört modulo~$p^{k}$ zu dem Exponenten:
\[
\Tag{(6)}
d = [\delta', p^{\kappa'}],
\]
wenn $\delta'$ und $p^{\kappa'}$ die in bezug auf $p - 1$ (bzw.~$2$) und $p^{k}$ komplementären Teiler zu $\delta$ und $p^{\kappa}$ sind.
\end{Theorem}

Ist nun $p$ eine ungerade Primzahl, so sind $\delta'$ und $p^{\kappa'}$ teilerfremd, \dh\ es ist dann stets $d = \delta' p^{\kappa'}$. Ist dagegen $p = 2$, so ist $\delta' = 1$ oder~$2$; also ist stets $\delta'$ ein Teiler von~$2^{\kappa'}$, mithin $d = 2^{\kappa'}$, außer in dem trivialen Falle, wo $\delta' = 2$, $2^{\kappa'} = 1$, wo also $\delta = 1$, $2^{\kappa} = 2^{k}$ ist. Hier ist $E = (-1)e^{2^{k}} \equiv -1\ (\mod.~2^{k})$, und dann gehört $(-1)$ auch wirklich nicht zum Exponenten $2^{\kappa'} = 1$, sondern zum Exponenten $\delta' = 2$. Schließen wir also diesen trivialen Fall aus, so ergibt sich der Satz:
\begin{Theorem}
Eine Einheit, deren Index den Teiler $\delta$ und deren Hauptlogarithmus den Teiler $p^{\kappa}$ hat, gehört modulo~$p^{k}$ zum Exponenten
\[
\Tag{(6^{a})}
d = \delta' p^{\kappa'} = \tfrac{p-1}{\delta} p^{k-\kappa} \quad\text{oder}\quad
2^{\kappa'} = 2^{k-\kappa},
\]
je nachdem $p$ ungerade oder die gerade Primzahl~$2$ ist.
\end{Theorem}

Da für eine ungerade Primzahl der Teiler $p^{\kappa}$ des Hauptlogarithmus mindestens gleich~$p^{1}$, für $p = 2$ aber $2^{\kappa}$ mindestens gleich $4$ sein muß, während im ersten Falle $\delta$ stets ein Teiler von $p - 1$ ist, so ergibt sich jetzt wieder, daß für ein ungerades $p$ jeder Exponent~$d$ ein Teiler von $\phi(p^{k}) = (p - 1) p^{k-1}$, für $p = 2$ aber schon ein Teiler von $\phi(2^{k-1}) = 2^{k-2}$ sein muß. \Pg{172}

\begin{Theorem}
Jede Einheit gehört also modulo~$p^{k}$ zu einem Exponenten, welcher ein Teiler von $\phi(p^{k})$ oder für $p = 2$ schon von $\phi(2^{k-1})$ ist.
\end{Theorem}

Es sei jetzt umgekehrt
\[
\Tag{(7)}
d = \delta' p^{\kappa'} \quad\text{bzw.}\quad d = 2^{\kappa'}
\]
ein beliebiger Teiler von $\phi(p^{k})$ bzw.\ von~$\phi(2^{k-1})$; wir fragen, wie viele und welche Einheiten
\[
E = w^{\delta\beta_{0}} e^{p^{\kappa} \gamma_{0}} \quad\text{bzw.}\quad
E = (-1)^{\beta} e^{2^{\kappa} \gamma_{0}}
\]
gerade zu diesem Exponenten~$d$ gehören. Nach dem soeben bewiesenen Satze gehört nun für ein ungerades $p$ die obige Einheit zum Exponenten~$d$, wenn ihr Indexteiler~$\delta$ und der Teiler $p^{\kappa}$ ihres Hauptlogarithmus komplementär bzw.\ zu $\delta'$ und zu $p^{\kappa'}$ sind; für $p = 2$ ist $\beta$ beliebig, während $2^{\kappa}$ ebenfalls zur $2^{\kappa'}$\Sic{55} komplementär sein muß. Sind also $\delta$ und $p^{\kappa}$ so gewählt, so gehören alle und nur die Einheiten~$E$ zum Exponenten~$d$, bei welchen für jedes ungerade~$p$
\[
\Tag{(8)}
\begin{alignedat}{5}
&(\delta\beta_{0}, p - 1)      &&= (\delta\beta_{0}, \delta\delta')               &&=   &\delta,    \quad &\text{also}\quad  &(\beta_{0}, \delta')      &= 1, \\
&(p^{\kappa}\gamma_{0}, p^{k}) &&= (p^{\kappa}\gamma_{0}, p^{\kappa} p^{\kappa'}) &&={} &p^{\kappa},\quad &\Ditto{also} &(\gamma_{0}, p^{\kappa'}) &= 1
\end{alignedat}
\]
ist, dagegen für $p = 2$\; $\beta = 1$ oder $2$ sein kann, während
\[
\Tag{(8^{a})}
(\gamma_{0}, 2^{\kappa'}) = 1
\]
sein muß. Da nun die Anzahl aller zu $\delta'$ teilerfremden inkongruenten Zahlen~$\beta_{0}$ gleich~$\phi(\delta')$, die aller modulo~$p^{\kappa'}$ inkongruenten zu $p^{\kappa'}$ teilerfremden Zahlen~$\gamma_{0}$ gleich~$\phi(p^{\kappa'})$ ist, so ist für ein ungerades $p$ die Anzahl der zum Exponenten~$d$ gehörigen Einheiten gleich $\phi(\delta') \phi(p^{\kappa'}) = \phi(d)$, für $p = 2$ ist jene Anzahl gleich~$2\phi(2^{\kappa'})$, weil hier für jedes $e^{2^{\kappa} \gamma_{0}}$ die zugehörige Einheitswurzel $(-1)^{\beta}$ gleich~$±1$ sein kann. In dem vorher ausgeschlossenen trivialen Falle $p = 2$, $d = 2^{0} = 1$ gehört zum Exponenten~$1$ modulo~$2^{k}$ offenbar nur die eine Einheit $E = +1$; die Anzahl der zu diesen Exponenten gehörigen\Sic{56} Einheiten ist also allein in diesem Falle $d = 2^{0}$ gleich $\phi(2^{0}) = 1$ und nicht gleich $2\phi(2^{0}) = 2$. Sieht man also auch hier von diesem trivialen Ausnahmefalle ab, so ergibt sich das folgende allgemeine Resultat: \Pg{173}
\begin{Theorem}
Die Anzahl aller Modulo~$p^{k}$ inkongruenten Einheiten, welche zu einem beliebigen Teiler $d$ von $\phi(p^{k})$ bzw.\ von $\phi(2^{k-1})$ als Exponenten gehören, ist stets gleich $\phi(d)$ bzw.\ gleich~$2\phi(d)$.
\end{Theorem}

\Sect{8-5}{\S~5.}{Die primitiven Wurzeln modulo~$p^{k}$. Die Theorie der Indices für eine Primzahlpotenz als Modul.}{§ 5. Die primitiven Wurzeln modulo pk. Die Theorie der Indices für eine Primzahlpotenz als Modul.}

Von besonderer Bedeutung sind auch für eine Primzahlpotenz~$p^{k}$ diejenigen Einheiten, welche für diesen Modul zu dem höchsten überhaupt möglichen Exponenten gehören, nämlich zu $c = \phi(p^{k})$ bzw.\ zu $c = \phi(2^{k-1})$. Diese Einheiten mögen auch hier \so{primitive Wurzeln modulo~$p^{k}$} genannt werden. Für, sie\Sic{57} muß in~\Eq{(7)} auf vor.\ Seite
\[
\delta = 1,\ p^{\kappa} = p \quad\text{bzw.}\quad 2^{\kappa} = 2^{2}
\]
sein. Alle primitiven Wurzeln sind also in der Form
\[
\Tag{(1)}
r = w^{\beta_{0}} e^{p\gamma_{0}} \quad\text{bzw.}\quad ±e^{4\gamma_{0}}
\]
enthalten, wo $(\gamma_{0}, p) = 1$ und $(\beta_{0}, p - 1) = 1$ ist, also $\bar{w} = w^{\beta_{0}}$ eine beliebige \emph{primitive} Einheitswurzel bedeutet. Die Anzahl aller modulo~$p^{k}$ inkongruenten primitiven Wurzeln endlich ist
\[
\Tag{(2)}
\phi(c) = \phi(\phi(p^{k})) \quad\text{bzw.}\quad
\phi(c) = \phi(\phi(2^{k-1})) = 2^{k-3}.
\]

Wir können die notwendige und hinreichende Bedingung dafür, daß eine Einheit
\[
g = g_{0}\MathOrd{,}g_{1}\,g_{2}\dots
\]
für eine beliebige Primzahlpotenz~$p^{k}$ eine primitive Wurzel ist, in wesentlich einfacherer Weise aussprechen: Ist nämlich $p$ zunächst ungerade, so muß ja
\[
\Tag{(3)}
g = \bar{w}·e^{p\gamma_{0}}
\]
sein. Betrachtet man diese Gleichung zunächst modulo~$p$ und beachtet, daß $e^{p\gamma_{0}} \equiv 1\ (\mod.~p)$ ist, so ergibt sich die notwendige Bedingung:
\[
\Tag{(4)}
g_{0} \equiv \bar{w}\ (\mod.~p),
\]
\dh\ $g$~muß modulo~$p$ einer der $\phi(p - 1)$ primitiven Einheitswurzeln kongruent sein. Ist $k = 1$, so ist diese Bedingung auch hinreichend, \Pg{174} und wir erhalten das bereits \aSeite{161} gefundene Resultat, daß die $\phi(p - 1)$ modulo~$p$ inkongruenten primitiven Wurzeln die Anfangsglieder der primitiven Einheitswurzeln sind. Ist dagegen $k > 1$, und betrachtet man die Gleichung~\Eq{(3)} jetzt modulo~$p^{2}$, so ergibt sich, da ja
\[
e^{p\gamma_{0}} \equiv 1 + p\gamma_{0}\ (\mod.~p^{2})
\]
ist, außer \Eq{(4)} noch die zweite Kongruenz:
\[
\Tag{(4^{a})}
g \equiv \bar{w}(1 + p\gamma_{0})\ (\mod.~p^{2}),
\]
wo nur $\gamma_{0}$ durch $p$ nicht teilbar sein darf. Sind umgekehrt diese beiden Bedingungen erfüllt, so ist nach \Seite{172}~\Eq{(8)} $g$~eine primitive Wurzel modulo~$p^{k}$.

Die zweite Bedingung ist nun offenbar stets und nur dann erfüllt, wenn
\[
g \not\equiv \bar{w}\ (\mod.~p^{2})
\]
ist. Wir erhalten also jetzt das einfache Resultat:
\begin{Theorem}
Eine Zahl~$g$ ist stets und nur dann eine primitive Wurzel für eine beliebige Potenz~$p^{k}$ einer ungeraden Primzahl ($k > 1$), wenn sie den beiden Bedingungen
\[
g \equiv \bar{w}\ (\mod.~p),\quad
g \not\equiv \bar{w}\ (\mod.~p^{2})
\]
genügt, wo $\bar{w}$ irgendeine der $\phi(p - 1)$ primitiven $p$-adischen Einheitswurzeln bedeutet.

Offenbar können wir diese Bedingung auch so aussprechen:

Eine Zahl $g = g_{0}\MathOrd{,}g_{1}\dots$ ist stets und nur dann eine primitive Wurzel für eine Primzahlpotenz~$p^{k}$, wenn sie mit der reduzierten Darstellung einer primitiven Einheitswurzel $\bar{w} = \bar{w}_{0}\MathOrd{,}\bar{w}_{1} \dots$ in der ersten Stelle übereinstimmt, in der zweiten Stelle aber von ihr abweicht.
\end{Theorem}

Man findet also sicher eine primitive Kongruenzwurzel modulo~$p^{k}$, wenn man in einer beliebigen primitiven Einheitswurzel die zweite Stelle beliebig verändert; die weiteren Stellen können beliebig gewählt oder einfach fortgelassen werden.

So folgt \zB\ daraus, daß für die sechsten Einheitswurzeln im Körper~$K(7)$ nach \Seite{156} \Pg{175}
\[
w = 3\MathOrd{,}46\dots,\quad
w^{5} = 5\MathOrd{,}20\dots
\]
die beiden primitiven Wurzeln sind, daß die beiden Zahlen
\[
g = 3\MathOrd{,}00\dots,\quad
g' = 5\MathOrd{,}00\dots
\]
primitive Wurzeln für jede beliebige Potenz von $7$ als Modul sind.

Ebenso folgt aus der Tabelle \aSeite{158}, daß für jede Potenz von $13$ als Modul \zB\ $2$,~$6$,~$11$ und~$7$ primitive Wurzeln sein müssen, da sie mit den vier primitiven Einheitswurzeln $w = 6\MathOrd{,}19\dots$, $w^{5}$,~$w^{7}$,~$w^{11}$ in der ersten Stelle übereinstimmen, in der zweiten aber von ihnen abweichen.

Endlich können wir dieselbe Bedingung auch in einer Form aussprechen, welche die vorgängige Berechnung der primitiven Einheitswurzeln bis zur zweiten Stelle nicht voraussetzt. Ist nämlich $a$~eine durch $p$ nicht teilbare ganze Zahl, etwa eine der Zahlen $1$,~$2$,~\dots~$p - 1$, und $w_{a}$~die zugehörige Einheitswurzel, so ist:
\[
w_{a} = a + (a^{p} - a) + (a^{p^{2}} - a^{p}) + \dots
\]
und diese ist immer dann eine primitive Einheitswurzel, wenn $a$ modulo~$p$ zum Exponenten $p - 1$ gehört, wenn also $a$~eine primitive Kongruenzwurzel modulo~$p$ ist. Da ferner alle auf das zweite Glied folgenden Differenzen $(a^{p^{2}} - a^{p})$,~\dots\ nach \Eq{(2^{a})} auf \Seite{154} durch $p^{2}$ teilbar sind, so folgt aus der obigen Gleichung die Kongruenz:
\[
w_{a} \equiv a + (a^{p} - a)\ (\mod.~p^{2}).
\]
Dann und nur dann ist also $a$ auch modulo~$p^{2}$ zu $w_{a}$ kongruent, wenn $a^{p} - a$ oder also wenn $a^{p-1} - 1$ nicht bloß durch~$p$, sondern auch durch $p^{2}$ teilbar ist. Ist das nicht der Fall, so ist hiernach $a$~eine primitive Wurzel für jede Potenz~$p^{k}$ von~$p$ als Modul.

\begin{Theorem}
Eine ganze Zahl~$a$ ist also dann und nur dann eine primitive Wurzel modulo~$p^{k}$, wenn sie eine primitive Wurzel modulo~$p$ ist und wenn außerdem $(a^{p-1} - 1)$ nicht durch $p^{2}$ teilbar ist.
\end{Theorem}

So sind \zB\ die beiden Zahlen $g = 3$, $g' = 5$ modulo~$7^{k}$ primitive Wurzeln, weil sie modulo~$7$ zum Exponenten~$6$ gehören, und weil außerdem: \Pg{176}
\[
3^{6} - 1 \equiv 5^{6} - 1 \equiv -7\ (\mod.~49)
\]
ist, also beide Differenzen nicht durch $7^{2}$ teilbar sind.

Im Falle $p = 2$ gehört nach \Eq{(1)} auf \Seite{173} für $k > 2$ jede Einheit
\[
\Tag{(5)}
g = ±e^{4\gamma_{0}} = ±(1 + 4\gamma_{0} + \dots)
\]
modulo~$2^{k}$ zum höchsten möglichen Exponenten~$2^{k-2}$, für welche $\gamma_{0}$ nicht durch $2$ teilbar ist. Betrachten wir diese Gleichung als Kongruenz modulo~$8$ und beachten, daß alle auf das zweite Glied von $e^{4\gamma_{0}}$ folgenden Summanden durch $8$ teilbar sind, während $4\gamma_{0}$ kongruent~$4$ oder kongruent Null ist, je nachdem $\gamma_{0}$ eine Einheit ist oder nicht, so ergibt sich der einfache Satz:
\begin{Theorem}
Eine ungerade Zahl~$g$ gehört stets und nur dann modulo~$2^{k}$ zum höchsten Exponenten~$2^{k-2}$, ist also für diesen Modul eine primitive Wurzel, wenn
\[
\Tag{(5^{a})}
g \equiv ± 5\ (\mod.~8)
\]
ist. Speziell sind also $g = 5$ und $g = 3$ primitive Wurzeln für jede Potenz~$2^{k}$, deren Exponent größer als $2$ ist.
\end{Theorem}

Ist $p$ ungerade, und $g$~eine primitive Wurzel modulo~$p^{k}$, gehört also $g$ für diesen Modul zum Exponenten $c = \phi(p^{k})$, so sind die $\phi(p^{k})$ Potenzen
\[
1,\ g,\ g^{2},\ \dots\ g^{c-1}
\]
lauter modulo~$p^{k}$ inkongruente Einheiten, und da die Anzahl aller für diesen Modul inkongruenten Einheiten ebenfalls gleich~$c$ ist, so ergibt sich der Satz:
\begin{Theorem}
Jede Einheit modulo~$p^{k}$, wo $p$~eine ungerade Primzahl bedeutet, läßt sich auf eine einzige Weise in der Form
\[
\Tag{(6)}
E \equiv g^{\epsilon}\ (\mod.~p^{k})\quad
\begin{Conditions}
(\epsilon = 0, 1, \dots c - 1)
\end{Conditions}
\]
darstellen; wir nennen bei ein für allemal festgehaltener primitiver Wurzel~$g$\; $\epsilon$~\so{den Index von~$E$ modulo~$p^{k}$} und schreiben diese Beziehung
\[
\Tag{(6^{a})}
(\epsilon) = \Ind E.
\]
\end{Theorem}

\Pg{177} Ist $p = 2$, und wird $k \geqq 2$ angenommen, so gehört nach \Eq{(5)} auf voriger Seite modulo~$2^{k}$ jede Einheit
\[
g = +e^{4\gamma_{0}},
\]
speziell also $g = +5$ zum Exponenten $c = 2^{k-2}$; dann stellen die $2c = 2^{k-1} = \phi(2^{k})$ Potenzen:
\[
\Tag{(7)}
\begin{alignedat}{4}
  1,  &&  g,  &&  g^{2},\ \dots\ && g^{c-1}& \\
 -1,\ && -g,\ && -g^{2},\ \dots\ &&-g^{c-1}&
\end{alignedat}
\]
lauter modulo~$g^{k}\Sic{58}$ inkongruente Einheiten dar. Denn die in einer von jenen beiden Reihen stehenden Zahlen sind ja modulo~$2^{k}$ inkongruent, und zwei in verschiedenen Reihen stehende Zahlen sind schon modulo $2^{2} = 4$ inkongruent, da ja $g$ und somit auch alle Potenzen von~$g$ kongruent~$1$ modulo~$4$ sind, während alle Zahlen~$-g^{h}$ der zweiten Reihe modulo~$4$ kongruent~$-1$ sind. Hier gilt also speziell für $g = 5$ der Satz:
\begin{Theorem}
Jede dyadische Einheit läßt sich modulo~$2^{k}$ auf eine einzige Weise in der Form:
\[
\Tag{(8)}
E \equiv (-1)^{\delta} 5^{\epsilon}\ (\mod.~2^{k})\quad
\begin{Conditions}
\left(
\begin{aligned}
  \delta &= 0, 1 \\
\epsilon &= 0, 1, \dots c - 1
\end{aligned}
\right)
\end{Conditions}
\]
darstellen. Wir nennen hier das Ziffernsystem~$(\delta, \epsilon)$ \so{den Index von~$E$ modulo~$2^{k}$} und schreiben diese Beziehung
\[
\Tag{(8^{a})}
(\delta, \epsilon) = \Ind E.
\]
\end{Theorem}

Der Index~$(\epsilon)$ einer Einheit~$E$ modulo~$p^{k}$ beziehungsweise das Indexsystem~$(\delta, \epsilon)$ modulo~$2^{k}$ hat ganz dieselben Grundeigenschaften, wie der Logarithmus einer beliebigen $p$-adischen Zahl für den Bereich von~$p$. Um dies deutlicher hervortreten zu lassen, will ich auch hier die Gleichheit zweier Indizes sowie die Addition derselben ganz ähnlich wie dort definieren und dann zeigen, daß die Indizes der Einheiten genau denselben Gesetzen gehorchen, wie die Logarithmen der Zahlen.

\begin{Theorem}
Zwei Indizes $(\epsilon)$~und~$(\epsilon')$ für eine ungerade Primzahlpotenz~$p^{k}$ sollen \so{gleich} heißen ($(\epsilon) = (\epsilon')$), wenn ihre Zahlenwerte sich nur um ein Vielfaches von $c = \phi(p^{k})$ unterscheiden, wenn also \Pg{178}
\[
\Tag{(9)}
\epsilon \equiv \epsilon' \ (\mod.~(p - 1) p^{k-1})
\]
ist. Zwei Indexsysteme $(\delta, \epsilon)$, $(\delta', \epsilon')$ für eine Potenz~$2^{k}$ heißen gleich, wenn $\delta$~und~$\delta'$ modulo $2$,~$\epsilon$ und~$\epsilon'$ modulo $c = \phi(2^{k-1}) = 2^{k-2}$ kongruent sind. Die Gleichung $(\delta, \epsilon) = (\delta', \epsilon')$ ist also nur ein anderer Ausdruck für das Bestehen der Kongruenzen:
\[
\Tag{(9^{a})}
\delta \equiv \delta'\ (\mod.~2),\quad
\epsilon \equiv \epsilon'\ (\mod.~2^{k-2}).
\]
Ferner definiere ich die Summe bzw.\ die Differenz zweier Indizes durch die Gleichungen
\[
\Tag{(9^{b})}
(\epsilon) ± (\epsilon') = (\epsilon ± \epsilon'),\quad
(\delta, \epsilon) ± (\delta', \epsilon')
  = (\delta ± \delta', \epsilon ± \epsilon').
\]
\end{Theorem}

Dann bestehen auch hier die folgenden Sätze, durch die das Rechnen mit den Indizes vollständig und höchst einfach geregelt wird:
\begin{Theorem}
Zwei Einheiten modulo~$p$
\[
b \equiv g^{\beta} \quad\text{und}\quad
b' \equiv g^{\beta'}\ (\mod.~p^{k})
\]
sind, falls $p$ ungerade ist, stets und nur dann modulo~$p^{k}$ kongruent, wenn ihre Indizes $(\beta)$~und~$(\beta')$ gleich, \dh\ wenn ihre Indexexponenten $\beta$~und~$\beta'$ modulo $c = \phi(p^{k})$ kongruent sind; und das entsprechende gilt für die Indizes von zwei modulo~$2^{k}$ kongruenten dyadischen Einheiten.
\end{Theorem}

Sind
\[
b \equiv g^{\beta}\quad b' \equiv g^{\beta'}\ (\mod.~p^{k})
\]
zwei beliebige Einheiten, also $(\beta)$~und~$(\beta')$ ihre Indizes, so folgt aus den Kongruenzen:
\[
bb' \equiv g^{\beta+\beta'}\quad
\frac{b}{b'} \equiv g^{\beta-\beta'}\ (\mod.~p^{k})
\]
der Satz, welcher mit dem entsprechenden für die Logarithmen genau übereinstimmt:
\begin{Theorem}
Der Index eines Produktes ist gleich der Summe der Indizes seiner Faktoren; der Index eines Quotienten ist gleich der Differenz der Indizes von Zähler und Nenner.

In der Tat folgt ja aus den beiden obigen Kongruenzen: \Pg{179}
\begin{align*}
\Ind (bb') &= (\beta + \beta') = \Ind b + \Ind b',  \\
\Ind \left(\frac{b}{b'}\right) &= (\beta - \beta') = \Ind b - \Ind b'.
\end{align*}
\end{Theorem}
Aus den entsprechenden Kongruenzen:
\[
\begin{alignedat}{2}
b &\equiv (-1)^{\delta} 5^{\epsilon} &
b' &\equiv (-1)^{\delta'} 5^{\epsilon'}  \\
bb' &\equiv (-1)^{\delta+\delta'} 5^{\epsilon+\epsilon'}\quad &
\frac{b}{b'} &\equiv (-1)^{\delta-\delta'} 5^{\epsilon-\epsilon'}
\end{alignedat}
\ (\mod.~2^{k})
\]
folgt, daß derselbe Satz auch für $p = 2$ richtig ist.

Bei der Untersuchung von Kongruenzen für eine bestimmte Primzahlpotenz~$p^{k}$ als Modul ist es vorteilhaft, ganz wie bei den Logarithmen auch hier \emph{Tafeln}, sogen.\ Indextafeln zu benutzen und zwar immer ein Paar von Tafeln, von denen die eine nach den Zahlen (Numeri)~$b$, die andere nach den Indizes~$\beta$ geordnet ist; für den Zahlentheoretiker sind solche Tabellen geradezu unentbehrlich. \Name{C.~G.~J. Jacobi} hat so einfache Methoden zur Berechnung solcher Tabellen angegeben, daß er zur Herstellung eines umfangreichen derartigen Tafelwerkes, des "`Canon arithmeticus"', der alle Primzahlen und alle Primzahlpotenzen unter $1000$ berücksichtigt, einen Artillerieunteroffizier anleiten konnte. Als Beispiel diene folgende Tabelle, in der $p = 13$, $g = 2$ angenommen ist:
\begin{gather*}
\begin{array}{|@{\quad}r*{11}{@{\quad}r}@{\quad}|}
\hline\Strut
    b = 1 &\Z2 &\Z3 &\Z4 &\Z5 &\Z6 &\Z7 &\Z8 &\Z9 & 10 & 11 & 12 \\
\beta = 0 &  1 &  4 &  2 &  9 &  5 & 11 &  3 &  8 & 10 &  7 &  6 \\
\hline
\end{array} \\
\begin{array}{|@{\quad}r*{11}{@{\quad}r}@{\quad}|}
\hline\Strut
\beta = 0 &\Z1 &\Z2 &\Z3 &\Z4 &\Z5 &  6 &  7 &\Z8 &\Z9 & 10 & 11 \\
    b = 1 &  2 &  4 &  8 &  3 &  6 & 12 & 11 &  9 &  5 & 10 &  7 \\
\hline
\end{array}
\end{gather*}

Aus der ersten Tabelle findet man zu jeder Einheit~$b$ den zugehörigen Index~$\beta$, aus der zweiten zu jedem Index~$\beta$ die zugeordnete Zahl~$b$. Die erste liefert also die Lösung jeder Kongruenz $g^{x} \equiv b$ (modulo~$13$), die zweite die Lösungen aller Kongruenzen $y \equiv g^{\beta}\ (\mod.~13)$.

\ZB\ ist also für $p = 13$ und $g = 2$: $\Ind 9 = 8$, $\Ind 10 = 10$, daher $\Ind (9·10) \equiv 8 + 10 \equiv 6\ (\mod.~12)$, $\Ind \left(\dfrac{9}{10}\right) \equiv 8 - 10 \equiv -2 \equiv +10\ (\mod. 12)$, also folgt aus der zweiten Tabelle: \Pg{180}
\[
9·10 \equiv 12\ (\mod.~13),\quad \frac{9}{10} \equiv 10\ (\mod.~13).
\]

Ferner findet man \zB\ für die Primzahlpotenz $27 = 3^{3}$, für welche $c = \phi(3^{3}) = 2·3^{2} = 18$ ist, und wo als primitive Wurzel~$2$ genommen werden kann, die beiden folgenden Tabellen (vgl.\ \aaO\ \aSeite{222}), deren Einrichtung leicht verständlich ist {\small
\[
\begin{array}{|@{\,}c@{\,}||*{9}{@{\,}c@{\,}|}@{\,}c@{\,}|}
\multicolumn{11}{c}{\text{Numeri}} \\
\hline\Strut
\text{I.}
   &  0 &  1 &  2 &  3 &  4 &  5 &  6 &  7 &  8 &  9 \\
\hline\Strut
   &  1 &  2 &  4 &  8 & 16 &  5 & 10 & 20 & 13 & 26 \\
1. & 25 & 23 & 19 & 11 & 22 & 17 &  7 & 14 &    &    \\
\hline
\multicolumn{11}{c}{} \\
\end{array}\quad
\begin{array}{|@{\,}c@{\,}||*{9}{@{\,}c@{\,}|}@{\,}c@{\,}|}
\multicolumn{11}{c}{\text{Indizes}} \\
\hline\Strut
\text{N.}
  &\PadTo{10}{0}
      & 1 & 2 & 3 & 4 & 5 &\PadTo{10}{6}
                              &  7 &\PadTo{10}{8}
                                       & 9  \\
\hline\Strut
  &   & 0 & 1 & · & 2 & 5 & · & 16 & 3 & ·  \\
1 & 6 &13 & · & 8 &17 & · & 4 & 15 & · & 12 \\
2 & 7 & · &14 &11 &·  &10 & 9 &    &   &    \\
\hline
\end{array}
\]
}

Die erste Tabelle gibt zu allen Indizes der Reihe $0$,~$1$,~$2$,~\dots~$17$ die Numeri, die zweite zu allen Einheiten aus der Reihe $1$,~$2$,~\dots~$26$ die Indizes. In der zweiten Tabelle fehlen bei den Vielfachen von~$3$ natürlich die Indizes, da sie ja modulo~$27$ keine Einheiten sind.

Für den Modul~$27$ ergibt sich \zB\ aus der zweiten Tabelle
\[
\Ind 13 = 8,\quad \Ind 10 = 6,
\]
also mit Hilfe der ersten Tabelle:
\begin{gather*}
\Ind (10· 13) \equiv 14 = \Ind 22,\quad
\Ind \left(\frac{13}{10}\right) \equiv 2 = \Ind 4,\ (\mod.~18) \\
\Ind \left(\frac{13}{10}\right)^{16} \equiv 16·2 \equiv 14 = \Ind 22\ (\mod.~18).
\end{gather*}

Also erhält man die Kongruenzen modulo~$27$:
\[
10·13 \equiv 22,\quad
\frac{13}{10} \equiv 4,\quad
\left(\frac{13}{10}\right)^{16} \equiv 22\ (\mod.~27),
\]
von denen wenigstens die beiden ersten leicht direkt nachgeprüft werden können.

Um ein Indexsystem modulo~$p^{k}$ aufzusuchen, muß man eine feste primitive Wurzel~$g$ wählen; nimmt man für den nämlichen Modul~$p^{k}$ eine andere primitive Wurzel~$g'$ und bestimmt das zu dieser gehörige Indexsystem, so erscheinen letzterem gegenüber alle Indizes des ersten \Pg{181} Systems mit einer und derselben Zahl, nämlich dem Index von $g'$ in bezug auf das erste System, multipliziert, ganz ebenso wie beim Übergang von einem Logarithmensystem zu einem andern. In der Tat, ist $g' \equiv g^{\alpha}\ (\mod.~p^{k})$, so ist ja für denselben Modul $g'^{\beta'} \equiv g^{\alpha\beta'}$.

Während sich bei dieser Transformation aber im allgemeinen die Indizes der einzelnen Zahlen ändern, bleiben für einen beliebigen ungeraden Modul~$p^{k}$ zwei Indizes stets für jede primitive Wurzel unverändert. Es ist nämlich für eine beliebige primitive Wurzel $g = we^{p\gamma_{0}}$
\[
g^{0} \equiv 1,\quad
g^{\efrac{c}{2}} = g^{\efrac{p-1}{2}\, p^{k-1}}
  = \left(w^{\efrac{p-1}{2}}\right)^{p^{k-1}} e^{p^{k} \gamma_{0}·\efrac{p-1}{2}}
  \equiv -1\ (\mod.~p^{k}),
\]
da nach \Seite{152} unten $w^{\efrac{p-1}{2}} = -1$ und $p^{k-1}$ ungerade ist; also ist stets
\[
\Tag{(10)}
\Ind (1) = 0,\quad
\Ind (-1) = \frac{c}{2}.
\]

\Sect{8-6}{\S~6.}{Anwendungen: Der Wilsonsche Satz für eine beliebige Primzahlpotenz. Lineare Kongruenzen im $p$-adischen Zahlkörper.}{§ 6. Anwendungen: Der Wilsonsche Satz für eine beliebige Primzahlpotenz. Lineare Kongruenzen im p-adischen Zahlkörper.}

Ich benutze die Exponentialdarstellung der Einheiten modulo~$p^{k}$ um den verallgemeinerten Wilsonschen Satz zu beweisen:
\begin{Theorem}
Das Produkt aller modulo~$p^{k}$ inkongruenten Einheiten ist für diesen Modul kongruent~$-1$, wenn $p$ ungerade, kongruent~$+1$, wenn $p = 2$ ist. Eine Ausnahme macht nur der Modul~$2^{2}$, denn für ihn ist ja das Produkt~$1·3$ kongruent~$-1$.
\end{Theorem}

Stellt man nämlich alle jene Einheiten modulo~$p^{k}$ als Potenzen einer primitiven Wurzel~$g$ dar, so ergibt sich für ein ungerades $p$ unter Benutzung von~\Eq{(10)}
\[
\Tag{(1)}
\prod E \equiv g^{1+2+\dots+(c-1)}
  = \left(g^{\efrac{c}{2}}\right)^{c-1}
  \equiv (-1)^{c-1} \equiv -1\ (\mod.~p^{k})
\]
da $(c - 1)$ ungerade ist.

Im Falle $p = 2$ ergibt die Darstellung \Eq{(7)} auf \Seite{177} aller Einheiten modulo~$2^{k}$, da $c = 2^{k-2}$ für $k > 2$ gerade ist, die Kongruenz: \Pg{182}
\[
\Tag{(1^{a})}
\prod E \equiv (-1)^{c}(g^{1+2+\dots+(c-1)})^{2}
  = +(g^{c})^{c-1} \equiv +1\ (\mod.~2^{k}),
\]
und damit ist der Wilsonsche Satz allgemein bewiesen.

Auch ohne Benutzung der primitiven Wurzeln folgt die Richtigkeit des Wilsonschen Satzes sofort aus der Exponentialdarstellung der Einheiten~$E$ modulo~$p^{k}$. In der Tat ist ja für ein ungerades $p$ jede Einheit
\[
E_{rs} \equiv w_{r} e^{ps}\ (\mod.~p^{k})\qquad
\begin{Conditions}
\left(
\begin{aligned}
r &= 1, 2, \dots p - 1\\
s &= 0, 1, \dots (p^{k-1} - 1)
\end{aligned}
\right)
\end{Conditions},
\]
wo $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ die $(p - 1)$-ten Einheitswurzeln mit den Anfangsgliedern $1$,~$2$,~\dots~$p - 1$ sind. Dann ist zunächst das für ein bestimmtes $r$ auf alle $p^{k-1}$ Werte von~$s$ erstreckte Produkt:
\[
\Tag{(2)}
\begin{aligned}
\prod_{(s)}E_{rs}
   = \prod_{s=0}^{p^{k-1}-1} w_{r} e^{ps}
  &= w_{r}^{p^{k-1}} · e^{p(1+2+\dots+(p^{k-1}-1))} \\
  &= w_{r} e^{p^{k}\efrac{p^{k-1}-1}{2}} \equiv w_{r}\ (\mod.~p^{k})
\end{aligned}
\]
da ja $w_{r}^{p} = w_{r}$, also auch $w_{r}^{p^{k}} = w_{r}$, und der Exponent von~$e$ durch $p^{k}$ teilbar ist. Multipliziert man in dieser Gleichung noch über alle Werte von $r$ und beachtet, daß $w_{1} w_{2} \dots w_{p-1} = -1$ ist, so ergibt sich in der Tat:
\[
\prod_{r} \prod_{s} E_{rs} \equiv -1\ (\mod.~p^{k}).
\]

Ganz ebenso wird der Wilsonsche Satz für eine Potenz~$2^{k}$ von~$2$ als Modul bewiesen, falls $k > 2$ ist. Denken wir uns hier alle Einheiten in der Form \Eq{(2^{a})} \aSeite{170} dargestellt:
\[
±E_{s} \equiv ±e^{2^{2}·s}\ (\mod.~2^{k})\qquad
\begin{Conditions}
(s = 0, 1, \dots (2^{k-2} - 1))
\end{Conditions}
\]
und multiplizieren zuerst die $2^{k-2}$ Einheiten mit demselben Vorzeichen $+1$~oder~$-1$, so erhält man
\[
\Tag{(2^{a})}
\begin{aligned}
\prod_{s} (±1) E_{s}
  &\equiv (±1)^{2^{k-2}}·e^{2^{2}(1+2+\dots+(2^{k-2}-1))} \\
  &=+ e^{2^{2}·2^{k-3}(2^{k-2}-1)}
   \equiv +e^{2^{k-1}}\ (\mod.~2^{k}),
\end{aligned}
\]
da der Exponent von~$e$ kongruent~$2^{k-1}$ modulo~$2^{k}$ ist. Also wird das Produkt jener beiden Teilprodukte kongruent $e^{2·2^{k-1}} \equiv +1\ (\mod.~2^{k})$. \Pg{183}

Aus den beiden in \Eq{(2)}~und~\Eq{(2^{a})} abgeleiteten Kongruenzen:
\begin{alignat*}{2}
&\prod_{(s)} E_{rs} \equiv w_{r}\ &&(\mod.~p^{k}) \\
&\prod_{(s)} ±E_{s} \equiv 1\ &&(\mod.~2^{k-1})
\end{alignat*}
ergeben sich noch die beiden folgenden interessanten Sätze:
\begin{Theorem}
Das Produkt aller modulo~$p^{k}$ inkongruenten Einheiten, welche für diesen Modul kongruent~$r$, welche also von der Form $np + r$ sind, ist für denselben Modul der zugehörigen Einheitswurzel~$w_{r}$ kongruent.

Das Produkt aller derjenigen modulo~$2^{k}$ inkongruenten Einheiten, welche von der Form $4n + 1$ bzw.\ $4n + 3$ sind, ist modulo~$2^{k-1}$ kongruent~$1$.
\end{Theorem}

Als letzte Anwendung der bisher durchgeführten Betrachtungen löse ich die allgemeine lineare Kongruenz
\[
\Tag{(3)}
AX \equiv A'\ (\mod.~M)
\]
auf, in welcher $A$,~$A'$ und der Modul~$M$ beliebige ganze oder gebrochene $p$-adische Zahlen sein können, und bestimme die Anzahl ihrer modulo~$M$ inkongruenten Lösungen. Hierzu gebe ich zuerst die allgemeinste Definition der Kongruenz zweier $p$-adischen Zahlen für einen beliebigen $p$-adischen Modul~$M$, welche vollständig mit der früher für eine beliebige Potenz~$p^{k}$ von $p$ als Modul gegebenen übereinstimmt und sofort auf diese zurückgeführt werden kann:
\begin{Theorem}
Zwei Zahlen $B$~und~$B'$ heißen \so{kongruent für den Modul~$M$}, wenn ihre Differenz durch $M$ teilbar ist.
\end{Theorem}

Hiernach ist also genau wie \aSeite{40} unten die Kongruenz:
\[
\Tag{(4)}
B \equiv B'\ (\mod.~M)
\]
nur ein anderer Ausdruck für das Bestehen einer Gleichung:
\[
\Tag{(4^{a})}
B' = B + MG,
\]
in der $G$~eine beliebige \emph{ganze} $g\Sic{59}$-adische Zahl bedeutet. Ist $M = p^{m}E$, wo $E$~eine Einheit bedeutet, so geht die Gleichung~\Eq{(4^{a})} in
\[
\Tag{(4^{b})}
B' = B + p^{m}EG = B + p^{m}\bar{G}
\]
\Pg{184} über und sie ist dann und nur dann erfüllt, wenn $\bar{G} = EG$ ebenfalls eine ganze $p$-adische Zahl, wenn also
\[
\Tag{(4^{c})}
B' \equiv B\ (\mod.~p^{m}) \quad\text{oder}\quad (\mod.~|M|)
\]
ist, wo $|M|$ den absoluten Betrag von $M$ bedeutet; somit ergibt sich der Satz:
\begin{Theorem}
Die Kongruenz~\Eq{(4)} für den $p$-adischen Modul~$M$ ist stets und nur dann erfüllt, wenn sie für seinen absoluten Betrag besteht.
\end{Theorem}

Da endlich die Gleichung~\Eq{(4^{a})} bestehen bleibt, wenn man sie mit einer beliebigen von Null verschiedenen Zahl~$C$ multipliziert oder sie durch $C$ dividiert, so folgt der Satz:
\begin{Theorem}
Eine Kongruenz:
\[
\Tag{(4)}
B \equiv B'\ (\mod.~M)
\]
bleibt richtig, wenn man sie mit einer $p$-adischen Zahl $C \neq 0$ multipliziert oder dividiert, vorausgesetzt, daß ihr Modul in derselben Weise umgeformt wird; erfüllen also $B$~und~$B'$ die Kongruenz~\Eq{(4)}, so ist für jede von Null verschiedene Zahl~$C$:
\[
\Tag{(4^{d})}
CB \equiv CB'\ (\mod.~CM), \quad
\frac{B}{C} \equiv \frac{B'}{C}\ \left(\mod.~\frac{M}{C}\right).
\]
\end{Theorem}

Aus der obigen Kongruenz~\Eq{(1)}\Sic{60} ergibt sich nun durch Anwendung von \Eq{(4^{d})}~und~\Eq{(4^{c})}
\[
\Tag{(5)}
X \equiv \frac{A'}{A} = x_{0}\ \left(\mod.~\left|\frac{M}{A}\right|\right),
\]
wo $x_{0}$ also modulo $\left|\dfrac{M}{A}\right|$ eindeutig bestimmt ist. Daher genügt $X$ dann und nur dann der Kongruenz~\Eq{(1)}\Sic{61}, wenn
\[
\Tag{(6)}
X = x_{0} + \left|\frac{M}{A}\right|G
\]
ist, wo $G$~eine beliebige ganze Zahl bedeutet.

Wieviele unter diesen Zahlen~\Eq{(6)} sind nun modulo~$M$ inkongruent? Sollen zwei Lösungen \Pg{185}
\[
x_{0} + \left|\frac{M}{A}\right|G \quad\text{und}\quad
x_{0} + \left|\frac{M}{A}\right|G'
\]
modulo~$M$ kongruent sein, so gilt für ihre Differenz:
\[
\left|\frac{M}{A}\right|(G' - G) \equiv 0\ (\mod.~|M|)
\]
oder nach Division mit $\left|\dfrac{M}{A}\right|$:
\[
G' \equiv G\ (\mod.~|A|).
\]
Also sind alle und nur die modulo~$M$ inkongruenten Lösungen der vorgelegten Kongruenz~\Eq{(1)}\Sic{62} in der Form:
\[
\frac{A'}{A} + \left|\frac{M}{A}\right|G
\]
enthalten, in der $G$ ein vollständiges System aller modulo $|A| = p^{a}$ inkongruenten ganzen Zahlen durchläuft.

Ist die Ordnungszahl~$a$ von $A$ positiv, so ist die Anzahl aller modulo~$p^{a}$ inkongruenten ganzen Zahlen
\[
G = g_{0} + g_{1}p + \dots + g_{a-1} p^{a-1}
\]
gleich $p^{a} = |A|$; ist dagegen $a = -\bar{a} \leqq 0$, so sind alle ganzen Zahlen~$G$ modulo~$p^{-\bar{a}}$ kongruent; in diesem Falle hat also unsere Kongruenz nur die eine Lösung $x = \dfrac{A'}{A}$.

\begin{Theorem}
Die Anzahl aller modulo~$M$ inkongruenten Lösungen der Kongruenz
\[
AX \equiv A'\ (\mod.~M)
\]
ist also gleich $|A|$ oder gleich~$1$, je nachdem $A$ ganz oder gebrochen ist; jene Anzahl ist also stets gleich dem kleinsten gemeinsamen Vielfachen~$[1, |A|]$ von $1$~und~$|A|$.
\end{Theorem}

Ich untersuche jetzt, ob die Kongruenz
\[
\Tag{(1)}
AX \equiv A'\ (\mod.~M)
\]
\so{ganzzahlige} Lösungen besitzt, und, falls dies der Fall sein sollte, wie groß ihre Anzahl ist. Dabei kann ich voraussetzen, daß $A$,~$A'$ und \Pg{186} $M$ von nicht negativer Ordnung sind; denn durch Multiplikation der Kongruenz~\Eq{(1)} mit einer geeigneten Potenz von $p$ kann die allgemeinste Kongruenz leicht auf diesen Fall reduziert werden.

Ferner können und wollen wir $|A| > |M|$ voraussetzen; denn für $|A|\lesssim |M|$ wird ja die Kongruenz $0·X \equiv A'\ (\mod.~M)$ nur in dem trivialen Falle durch ganzzahlige $X$ befriedigt, daß $A' \equiv 0$, daß also auch $|A'| \lesssim |M|$ ist, und dann durch alle $p^{m} = |M|$ modulo~$M$ inkongruenten ganzen Zahlen. Ist dagegen $|A| > |M|$, so ist in der allgemeinen Lösung:
\[
X = \frac{A'}{A} + \left|\frac{M}{A}\right|G
\]
der zweite Summand ganz; also besitzt unsere Kongruenz stets und nur dann eine ganzzahlige Lösung, wenn auch $\dfrac{A'}{A}$ ganz, wenn also $A'$ durch $A$ teilbar ist, und nach dem allgemeinen Resultate hat sie dann genau $p^{a} = |A|$ modulo~$M$ inkongruente ganzzahlige Lösungen. Bezeichnen wir wieder durch $(A, M) = (p^{a}, p^{m})$ den größten gemeinsamen Teiler von $A$~und~$M$, \dh\ die niedrigere von den beiden Potenzen $p^{a}$~und~$p^{m}$, so hat die Kongruenz~\Eq{(1)} in jedem der beiden unterschiedenen Fälle stets und nur dann eine Lösung, wenn $A'$ durch $(A, M)$ teilbar ist; und sie besitzt dann genau $(A, M)$ modulo~$M$ inkongruente Lösungen.

Wir wollen jede Lösung der Kongruenz $AX \equiv A'\ (\mod.~M)$ als \so{einen Wert des Quotienten $\dfrac{A'}{A}$ modulo~$M$} bezeichnen und $A'$~und~$A$ den \so{Zähler} und den \so{Nenner} desselben nennen. Dann können wir das Gesamtergebnis der letzten Untersuchung folgendermaßen aussprechen:
\begin{Theorem}
Der Quotient $\dfrac{A'}{A}$ besitzt modulo~$M$ stets und nur dann einen ganzzahligen Wert, wenn sein Zähler~$A'$ durch $(A, M)$ teilbar ist, und zwar hat er dann genau $(A, M)$ modulo~$M$ inkongruente Werte, welche sich um Multipla von~$|M/A|$ unterscheiden.
\end{Theorem}

So hat \zB\ für den Bereich von $3$ die Kongruenz
\[
18X \equiv 63\ (\mod.~81)
\]
\Pg{187} mindestens eine ganzzahlige Lösung, weil $63$ durch $(18, 81) = 9$ teilbar ist. Alle modulo~$81$ inkongruenten Wurzeln dieser Kongruenz sind in der Form:
\[
X = \frac{63}{18} + \left|\frac{81}{18}\right|n = \frac{7}{2} + 9n
\]
enthalten, wo $\dfrac{7}{2}$ modulo $\left|\dfrac{81}{18}\right| = 9$ bestimmt ist, also gleich~$8$ gesetzt werden kann und wo $n$~ein vollständiges Restsystem modulo $|18| = 9$, also etwa die Zahlenreihe $0$,~$±1$, $±2$, $±3$,~$±4$ durchläuft. Die sämtlichen $9$ Lösungen $X = 8 + 9n$ sind hiernach:
\[
-28,\ -19,\ -10,\ -1,\ +8,\ +17,\ +26,\ +35,\ +44.
\]

Ebenso besitzt für den Bereich von $2$ die Kongruenz:
\[
12X \equiv 40\ (\mod.~32)
\]
die Lösungen:
\[
X = \frac{40}{12} + \left|\frac{32}{12}\right|·n = \frac{10}{3} + 8n,
\]
wo $\dfrac{10}{3}$ modulo~$8$ kongruent~$6$ ist, und $n$~ein vollständiges Restsystem modulo $|12| = 4$ durchläuft. Die vier modulo~$32$ inkongruenten Lösungen jener Kongruenz sind also $6$,~$14$,~$22$,~$30$.

Schließt man den trivialen Fall, daß $A$ durch $M$ teilbar ist, aus, so spricht sich das auf vor.~S. abgeleitete Schlußresultat einfacher so aus:
\begin{Theorem}
Die Kongruenz
\[
AX \equiv A'\ (\mod.~M)
\]
besitzt stets und nur dann ganzzahlige Lösungen, wenn $A'$ durch $|A|$ teilbar ist, und zwar hat sie dann genau $|A|$ modulo~$M$ inkongruente Wurzeln, welche sich um Multipla von $|M/A|$ unterscheiden.
\end{Theorem}

\setcounter{footnote}{0}\PaperStart{11}{Neuntes Kapitel. Die Elemente der Zahlentheorie im Ringe der g-adischen Zahlen.}
\PartTitle{\Pg{188}Neuntes Kapitel.}{Die Elemente der Zahlentheorie im Ringe der $g$-adischen Zahlen.}
\Sect{9-1}{\S~1.}{Die elementaren Rechenoperationen im Ringe der $g$-adischen Zahlen.}{§ 1. Die elementaren Rechenoperationen im Ringe der g-adischen Zahlen.}

Im fünften Kapitel (\Seite{86}~ff.)\ war gezeigt worden, wie sich die Untersuchung aller $g$-adischen Zahlen für eine beliebige zusammengesetzte Grundzahl~$g$ vollständig auf die Betrachtung derjenigen Körper $K(p)$,~$K(q)$,~\dots~$K(r)$ reduzieren läßt, deren Grundzahlen $p$,~$q$,~\dots~$r$ die sämtlichen in $g$ enthaltenen verschiedenen Primzahlen sind. Ich will jetzt zeigen, wie einfach sich die genauere Untersuchung der Zahlen des $g$-adischen Zahlringes~$R(g)$ auf Grund der im vorigen Kapitel für die $p$-adischen Zahlkörper gewonnenen Resultate gestaltet.

Im fünften Kapitel hatte sich als Hauptresultat ergeben, daß alle $g$-adischen Zahlen auf eine einzige Weise entweder in der sogen.\ additiven oder in der multiplikativon Normalform darstellbar sind\Sic{63}. Die letztere Art werden wir im folgenden wesentlich benutzen; daher sollen die vorher gefundenen Sätze hier noch einmal ausgesprochen werden:
\begin{Theorem}
Ist $g$ eine beliebige ganze Zahl, und sind $p$,~$q$,~\dots~$r$ alle ihre verschiedenen Primfaktoren, so ist jede $g$-adische Zahl auf eine einzige Weise in der sogen.\ multiplikativen Normalform darstellbar:
\[
A = \frakA_{p} \frakA_{q} \dots \frakA_{r}\ (g).
\]
\Pg{189} Hier sind die $g$-adischen Zahlen $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$, die sogen.\ \so{Komponenten von~$A$}, eindeutig durch die Bedingungen bestimmt, daß \zB\ für die erste:
\[
\frakA_{p} = A\ (p),\quad
\frakA_{p} = 1\ (q),\ \dots\quad
\frakA_{p} = 1\ (r)
\]
ist, während für die übrigen entsprechende Bestimmungsgleichungen bestehen. Sind umgekehrt:
\[
\alpha_{p},\quad \alpha_{q},\ \dots\quad \alpha_{r}
\]
beliebig vorgegebene $p$-adische, $q$-adische,~\dots\ $r$-adische Zahlen, so gibt es eine einzige $g$-adische Zahl~$A$, welche für die Bereiche von $p$,~$q$,~\dots~$r$ bzw.\ gleich $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ ist.
\end{Theorem}

Aus diesem Satze folgte sofort der weitere:
\begin{Theorem}
Sind
\[
A = \frakA_{p} \frakA_{q} \dots \frakA_{r};\quad
B = \frakB_{p} \frakB_{q} \dots \frakB_{r}
\]
zwei beliebige $g$-adische Zahlen in der Normalform, so ist:
\[
AB = (\frakA_{p}\frakB_{p})(\frakA_{q}\frakB_{q}) \dots (\frakA_{r}\frakB_{r})
\]
die Darstellung ihres Produktes in der Normalform.
\end{Theorem}

Aus den Untersuchungen des vierten Kapitels hatte sich \aSeite{67} unten ergeben, daß im Bereiche der $g$-adischen Zahlen die Grundgesetze \Iref{I}--\Iref{VI} des ersten Kapitels unbeschränkt gelten. Während aber in dem Ringe~$R(g)$ die Subtraktion unbeschränkt und eindeutig ausführbar ist, gilt dasselbe nicht für die Division; es ist jetzt aber leicht, die Divisionsregeln in diesem Ringe ebenfalls vollständig und einfach anzugeben.

Sind nämlich $A$~und~$B$ zwei beliebige $g$-adische Zahlen, so wollen wir auch hier jede $g$-adische Zahl~$X$, welche der Gleichung:
\[
\Tag{(1)}
AX = B\ (g)
\]
genügt, durch
\[
\Tag{(1^{a})}
X = \frac{B}{A}\ (g)
\]
bezeichnen und sie \so{einen Quotienten von $B$~und~$A$} oder \Pg{190} \so{einen Bruch} nennen, dessen Zähler~$B$, dessen Nenner $A$ ist. Ist wieder
\[
A = \frakA_{p}\frakA_{q} \dots \frakA_{r}, \quad
B = \frakB_{p}\frakB_{q} \dots \frakB_{r}
\]
die Darstellung von $A$~und~$B$ in der Normalform, und ist $X = X_{p}X_{q} \dots X_{r}$ dieselbe Darstellung für die unbekannte Zahl~$X$, so sind ihre Komponenten durch die Forderungen bestimmt, daß \zB\ $X_{p}$ den Gleichungen:
\[
\Tag{(2)}
\frakA_{p}X_{p} = \frakB_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
genügen muß, deren erste sich aus der Betrachtung der Gleichung~\Eq{(1)} für den Bereich von $p$ ergibt, während die letzten erfüllt sein müssen, damit $X_{p}$~eine $p$-Komponente sei. Für die anderen Komponenten bestehen die entsprechenden Gleichungen:
\[
\Tag{(2^{a})}
\begin{gathered}
\frakA_{q}X_{q} = \frakB_{q}\ (q),\quad X_{q} = 1\ (p),\ \dots\quad X_{q} = 1\ (r) \\
\DotRow{1}.
\end{gathered}
\]
Sind umgekehrt für ein System $(X_{p}, X_{q}, \dots X_{r})$ von $g$-adischen Zahlen die Gleichungen \Eq{(2)}~und~\Eq{(2^{a})} sämtlich erfüllt, so besteht für die aus ihnen multiplikativ zusammengesetzte Zahl~$X$ die Gleichung~\Eq{(1)}. Sind endlich $(X_{p}, X_{q}, \dots X_{r})$ und $(X'_{p}, X'_{q}, \dots X'_{r})$ zwei verschiedene Lösungen von \Eq{(2)}~und~\Eq{(2^{a})}, so sind die ihnen entsprechenden Lösungen $X$~und~$X'$ ebenfalls verschieden, da eine $g$-adische Zahl~$X$ durch ihre Komponenten $(X_{p}, X_{q}, \dots X_{r})$ eindeutig bestimmt ist.

Wir brauchen daher nur zu untersuchen, wie viele und welche Lösungen die Gleichungssysteme \Eq{(2)}~und~\Eq{(2^{a})} für die verschiedenen Komponenten $X_{p}$,~$X_{q}$,~\dots~$X_{r}$ haben, und dabei können wir uns auf die eine Komponente~$X_{p}$ und die sie bestimmenden Gleichungen~\Eq{(2)} beschränken.

Wir wollen nun ähnlich wie vorher jede Lösung $X_{p}$ der Gleichungen~\Eq{(2)} durch
\[
\Tag{(3)}
X_{p} = \frac{\frakB_{p}}{\frakA_{p}}
\]
bezeichnen, und sie einen \so{Bruch} oder \so{einen Quotienten der beiden $p$-Komponenten $\frakB_{p}$~und~$\frakA_{p}$} nennen; $\frakB_{p}$~heiße wieder \so{der Zähler}, $\frakA_{p}$~\so{der Nenner} dieses Bruches. Dann ist also jeder Wert jenes Bruches durch die Bedingungen \Pg{191}
\[
\Tag{(3^{a})}
\frakA_{p}\left(\frac{\frakB_{p}}{\frakA_{p}}\right) = \frakB_{p}\ (p),\quad
\frac{\frakB_{p}}{\frakA_{p}} = 1\ (q),\ \dots\quad
\frac{\frakB_{p}}{\frakA_{p}} = 1\ (r)
\]
bestimmt. Entsprechend sollen die Lösungen $X_{q}$,~\dots~$X_{r}$ der Gleichungen~\Eq{(2^{a})} bzw.\ durch $\dfrac{\frakB_{q}}{\frakA_{q}}$,~\dots~$\dfrac{\frakB_{r}}{\frakA_{r}}$ bezeichnet werden. Dann besteht also der Satz:
\begin{Theorem}
Sind
\[
A = \frakA_{p}·\frakA_{q} \dots \frakA_{r},\quad
\frakB\Sic{64} = \frakB_{p}·\frakB_{q} \dots \frakB_{r}
\]
zwei beliebige $g$-adische Zahlen in der Normalform, so ist
\[
\Tag{(4)}
\frac{B}{A}
  = \frac{\frakB_{p}}{\frakA_{p}}·\frac{\frakB_{q}}{\frakA_{q}} \dots \frac{\frakB_{r}}{\frakA_{r}}\ (g)
\]
die Darstellung eines jeden Wertes ihres Quotienten in der Normalform, falls solche Werte überhaupt existieren.
\end{Theorem}

Wir haben jetzt also zu untersuchen, ob für beliebig gegebene $g$-adische Zahlen $A$~und~$B$ bzw.\ für beliebige $p$-Komponenten $\frakA_{p}$ und~$\frakB_{p}$ die Gleichungen:
\[
\Tag{(5)}
\frakA_{p}X_{p} = \frakB_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
Lösungen $X_{p} = \dfrac{\frakB_{p}}{\frakA_{p}}$ haben, und, falls dies der Fall ist, welches diese sind. Diese Gleichungen besitzen nun stets und nur dann Lösungen~$X_{p}$, wenn die erste von ihnen allein solche hat, und jeder Lösung~$\xi_{p}$ dieser einen Gleichung:
\[
\Tag{(5^{a})}
\frakA_{p}\xi_{p} = \frakB_{p}\ (p)
\]
entspricht eine eindeutig bestimmte Lösung~$X_{p}$ der Gleichungen~\Eq{(5)}. Ist nämlich~$\xi_{p}$, eine $p$-adische Zahl, welche eine Lösung von~\Eq{(5^{a})} ist, so gibt es ja nach \Seite{87}~\Eq{(2)} eine einzige $g$-adische Zahl~$X_{p}$, für welche die Gleichungen
\[
X_{p} = \xi_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
sämtlich erfüllt sind, welche also eine Lösung von~\Eq{(5)} ist.

Da nun der Bereich $K(p)$ der $p$-adischen Zahlen einen Körper bildet, so besitzt die Gleichung~\Eq{(5^{a})} stets eine eindeutig bestimmte Lösung, \Pg{192} wenn $\frakA_{p} \neq 0\ (p)$, wenn also der Wert von $A$ für den Bereich von $p$ von Null verschieden ist, oder, was dasselbe ist, wenn $A$ nicht den zu $p$ gehörigen Primteiler~$O_{p}$ der Null enthält.

In diesem Falle ist also:
\[
X_{p} = \frac{\frakB_{p}}{\frakA_{p}}\ (g)
\]
eindeutig bestimmt. Gilt das entsprechende für alle Komponenten $\frakA_{q}$,~\dots~$\frakA_{r}$, sind also die Werte von $A$ für den Bereich aller in $g$ enthaltenen Primzahlen von Null verschieden, enthält mithin $A$ keinen einzigen Primteiler der Null, so sind hiernach alle Komponenten $\dfrac{\frakB_{p}}{\frakA_{p}}$,~\dots~$\dfrac{\frakB_{r}}{\frakA_{r}}$ von~$\dfrac{B}{A}$, also auch $\dfrac{B}{A}$ selbst, eindeutig bestimmt.

\begin{Theorem}
Der Quotient $\dfrac{B}{A}$ zweier $g$-adischen Zahlen ist also eine eindeutig bestimmte $g$-adische Zahl, wenn der Nenner $A$ keinen Primteiler der Null enthält. In diesem Falle ist hiernach die Division stets unbeschränkt und eindeutig ausführbar.
\end{Theorem}

Es möge jetzt
\[
A = O_{p}\frakA_{q} \dots \frakA_{r}
\]
einen, etwa den zu $p$ gehörigen Primteiler der Null enthalten, während die übrigen Komponenten beliebig sein können. Dann geht die Gleichung~\Eq{(5^{a})} zur Bestimmung der $p$-Komponente von $X$ über in
\[
0·\xi_{p} = \frakB_{p}\ (p),
\]
und diese besitzt dann und nur dann überhaupt eine Lösung, wenn auch $\frakB_{p} = 0\ (p)$ ist, wenn also
\[
B = O_{p}\frakB_{q} \dots \frakB_{r}
\]
ebenfalls den zu $p$ gehörigen Primfaktor der Null enthält. Ist das aber der Fall, so wird die Gleichung
\[
0·\xi_{p} = 0\ (p)
\]
durch jede $p$-adische Zahl erfüllt. Daher werden die zugehörigen Gleichungen: \Pg{193}
\[
X_{p} = \xi_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
zur Bestimmung der $p$-Komponente von $X$ durch jede $g$-adische Zahl befriedigt, deren $p$-Komponente ganz beliebig ist, während sie für den Bereich von $q$,~\dots~$r$ gleich~$1$ wird. In diesem Falle hat also diese $p$-Komponente:
\[
\Tag{(6)}
X_{p} = \frac{\frakB_{p}}{\frakA_{p}} = \frac{O_{p}}{O_{p}}
\]
unendlich viele Werte, sie erscheint hier in der unbestimmten Form $\dfrac{O_{p}}{O_{p}}$ einer $p$-Komponente, welche für den Bereich von $p$ jeden Wert annehmen kann. Ist dagegen $\frakA_{p} = O_{p}$, $\frakB_{p} \neq O_{p}$, so besitzt die Gleichung~\Eq{(5^{a})} innerhalb $R(g)$ keine Lösung, und das Gleiche gilt in diesem Falle von der ganzen Gleichung $AX = B\ (g)$, da dann $X$ eben keine $p$-Komponente besitzen kann. Auch hier wollen wir die Zahlgröße
\[
X_{p} = \frac{\frakB_{p}}{O_{p}}
\]
einführen, aber dabei bemerken, daß sie nicht im Ringe~$R(g)$ der $g$-adischen Zahlen vorkommt. Entsprechendes gilt natürlich für die übrigen Komponenten. Wir können also das Schlußresultat unserer Untersuchung folgendermaßen aussprechen:
\begin{Theorem}
Der Quotient:
\[
\frac{B}{A} = \frac{\frakB_{p}}{\frakA_{p}}·\frac{\frakB_{q}}{\frakA_{q}} \dots \frac{\frakB_{r}}{\frakA_{r}}
\]
zweier $g$-adischen Zahlen ist stets und nur dann \emph{eindeutig} bestimmt, wenn der Nenner keinen Primteiler der Null enthält. Besitzt dagegen der Nenner~$A$ gewisse von den Primteilern der Null, so existiert der Quotient~$B/A$ stets und nur dann, wenn der Zähler mindestens dieselben Primteiler enthält, und dann kann für die zugehörigen in unbestimmter Form erscheinenden Komponenten
\[
\frac{O_{p}}{O_{p}} \quad\text{bzw.}\quad \frac{O_{q}}{O_{q}},\ \dots
\]
jede beliebige $p$-~bzw.\ $q$-Komponente gesetzt werden. Ist dagegen auch nur ein Komponentennenner ein Primteiler der Null, ohne \Pg{194} daß für den zugehörigen Komponentenzähler dasselbe gilt, so existiert dieser Bruch $\dfrac{B}{A}$ im Bereiche der $g$-adischen Zahlen nicht.
\end{Theorem}

So ergibt sich \zB\ die vollständige Lösung der Gleichung
\[
\Tag{(7)}
AX = 0\ (g)
\]
in der Form:
\[
X = \frac{0}{A} = \frac{O_{p}}{\frakA_{p}}·\frac{O_{q}}{\frakA_{q}} \dots \frac{O_{r}}{\frakA_{r}}
\]
und liefert stets mindestens eine $g$-adische Zahl~$X$, wie auch $A$ beschaffen sein mag. Enthält $A$ keinen Primteiler der Null, so ist $X = 0$ die einzige Lösung der obigen Gleichung, \dh\ in diesem Falle ist $AX$ nur dann Null, wenn $X = 0$ ist. Ist dagegen \zB\ $\frakA_{p} = O_{p}$, so gibt es unendlich viele verschiedene Lösungen unserer Gleichung~\Eq{(7)}, die alle in der Form:
\[
X = \frac{O_{p}}{O_{p}}·\frac{O_{q}}{\frakA_{q}} \dots \frac{O_{r}}{\frakA_{r}}
\]
enthalten sind.

Ferner liefert die Gleichung:
\[
\Tag{(7^{a})}
AX = 1
\]
für $X$ die Lösung
\[
X = \frac{1}{A}
  = \frac{1_{p}}{\frakA_{p}}·\frac{1_{q}}{\frakA_{q}} \dots \frac{1_{r}}{\frakA_{r}}
\]
und diese existiert stets und nur dann im Ringe~$R(g)$ und ist dann eindeutig bestimmt, wenn $A$ keinen Primteiler der Null enthält.

Ich bemerke endlich noch, daß \zB\ die $g$-adischen Zahlen, welche rationalen Zahlen~$\dfrac{m}{n}$ gleich sind, niemals einen Primteiler der Null enthalten können; denn eine solche Zahl müßte ja, wenn sie \zB\ den Divisor~$O_{p}$ besäße, durch jede noch so hohe Potenz von $p$ teilbar sein, was nur für die Zahl Null der Fall ist. Der Bereich aller derjenigen $g$-adischen Zahlen, welche den rationalen Zahlen gleich sind, bildet also einen Körper, \Pg{195} da ja in ihm neben den drei anderen elementaren Rechenoperationen auch die Division unbeschränkt und eindeutig ausführbar ist.

Endlich mögen die entsprechenden Resultate für die Darstellung der $g$-adischen Zahlen in der additiven Normalform wenigstens kurz erwähnt werden: Sind
\[
A = A_{p} + A_{q} + \dots + A_{r},\quad
B = B_{p} + B_{q} + \dots + B_{r}
\]
zwei beliebige in der additiven Normalform dargestellte $g$-adische Zahlen, so sind die Summe, die Differenz, das Produkt und der Quotient derselben durch die Gleichungen bestimmt:
\[
\Tag{(8)}
\begin{gathered}
A + B = (A_{p} + B_{p}) + (A_{q} + B_{q}) + \dots + (A_{r} + B_{r}) \\
A - B = (A_{p} - B_{p}) + (A_{q} - B_{q}) + \dots + (A_{r} - B_{r}) \\
AB = A_{p}B_{p} + A_{q}B_{q} + \dots + A_{r}B_{r} \\
\frac{B}{A} = \frac{B_{p}}{A_{p}} + \frac{B_{q}}{A_{q}} + \dots + \frac{B_{r}}{A_{r}}.
\end{gathered}
\]
In diesen vier Gleichungen sind \zB\ die $p$-Komponenten diejenigen $g$-adischen Zahlen, welche für den Bereich von $p$ bzw.\ gleich
\[
A + B,\quad A - B,\quad AB,\quad \frac{B}{A},
\]
dagegen für den Bereich aller übrigen Primzahlen gleich Null sind. Auch hier sind diese Komponenten für $A + B$, $A - B$, $AB$ immer eindeutig bestimmt. Für den Quotienten~$\dfrac{B}{A}$ dagegen sind diese Komponenten stets und nur dann eindeutig bestimmt, wenn keine einzige der Nennerkomponenten $A_{p}$,~$A_{q}$,~\dots~$A_{r}$ Null ist, wenn also der Nenner keinen einzigen Primteiler der Null besitzt. Ist dagegen \zB\ $A_{p} = 0$, so existiert der Bruch $\dfrac{B}{A}$ stets und nur dann in~$R(g)$, wenn auch $B_{p} = 0$ ist, und in diesem Falle stellt das Symbol $\dfrac{0_{p}}{0_{p}} = \dfrac{0}{0}$ jede $g$-adische Zahl dar, deren $p$-adischer Wert ganz beliebig sein kann, während sie für den Bereich von $q$,~\dots~$r$ gleich Null ist. Die Beweise dieser Sätze sind genau ebenso zu führen wie dies für die multiplikative Darstellung der Zahlen geschehen ist.

\Sect{9-2}{\Pg{196}\S~2.}{Der absolute Betrag, die Einheitswurzel und die Haupteinheit einer $g$-adischen Zahl.}{§ 2. Der absolute Betrag, die Einheitswurzel und die Haupteinheit einer g-adischen Zahl.}

Ich benutze nun die Darstellung der $g$-adischen Zahlen in der multiplikativen Normalform, um zunächst die Begriffe des absoluten Betrages einer Zahl, ihrer Einheitswurzel und ihrer Haupteinheit von den $p$-adischen auf die allgemeinsten $g$-adischen Zahlen zu übertragen.

Ist
\[
\Tag{(1)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r}\ (g)
\]
die Darstellung einer beliebigen $g$-adischen Zahl in der Normalform, so ist jede ihrer Komponenten, \zB\ $\frakA_{p}$ eindeutig durch ihren Wert für den Bereich von $p$ bestimmt, oder also durch die $p$-adische Zahl~$a_{p}$, welcher $\frakA_{p}$ oder auch $A$ selbst für den Bereich von $p$ gleich ist. Jede solche $p$-adische Zahl~$a_{p}$ konnten wir nun für den Bereich von $p$ eindeutig in der folgenden Form darstellen:
\[
\Tag{(2)}
a_{p} = p^{\alpha_{p}} w_{p} E_{p}\ (p).
\]
Hier bedeutet $p^{\alpha_{p}} = |a_{p}|$ den absoluten Betrag der Zahl~$a_{p}$, also $\alpha_{p}$ die Ordnungszahl derselben, $w_{p}$~die ihr zugehörige $(p - 1)$-te Einheitswurzel oder für $p = 2$ eine der Einheiten~$±1$, und $E_{p}$~die zugeordnete Haupteinheit modulo~$p$ bzw.\ modulo~$4$.

Um nun die der $p$-adischen Zahl~$a_{p}$ entsprechende $g$-adische $p$-Komponente $\frakA_{p}$ in derselben Weise darzustellen bezeichne ich jetzt durch
\[
\bar{p},\quad \bar{w}_{p} \quad\text{und}\quad \bar{E}_{p}
\]
diejenigen eindeutig bestimmten $g$-adischen Zahlen, welche für den Bereich von $p$ bzw.\ gleich
\[
p,\quad w_{p} \quad\text{und}\quad E_{p}
\]
sind, während sie für die Bereiche von $q$,~\dots~$r$ alle den Wert Eins haben. Dann ist offenbar die Komponente~$\frakA_{p}$ folgendermaßen dargestellt:
\[
\Tag{(2^{a})}
\frakA_{p} = \bar{p}^{\alpha_{p}} \bar{w}_{p} \bar{E}_{p}\ (g).
\]
Macht man die entsprechenden Festsetzungen für die anderen Bereiche von $q$,~\dots~$r$ und stellt dann die Werte $a_{q}$,~\dots~$a_{r}$ von $A$ für diese \Pg{197} Bereiche analog dar, wie das in~\Eq{(2)} für $a_{p}$ geschehen ist, so erhält man für $\frakA_{q}$,~\dots~$\frakA_{r}$ die Gleichungen:
\[
\Tag{(3)}
\begin{aligned}
\frakA_{q} &= \bar{q}^{\alpha_{q}} \bar{w}_{q} \bar{E}_{q} \\
\PadTo{\frakA_{q}}{\vdots} \\
\frakA_{r} &= \bar{r}^{\alpha_{r}} \bar{w}_{r} \bar{E}_{r}
\end{aligned}
\quad (g),
\]
und durch Multiplikation aller dieser Gleichungen ergibt sich endlich die folgende einfache Darstellung einer beliebigen $g$-adischen Zahl~$A$:
\[
\Tag{(4)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r} = GwE,
\]
wo:
\[
\Tag{(4^{a})}
G = \bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}},\quad
w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r},\quad
E = \bar{E}_{p} \bar{E}_{q} \dots \bar{E}_{r}
\]
gesetzt ist.

Die $g$-adische Zahl~$G$ ist eindeutig dadurch bestimmt, daß sie für den Bereich einer jeden Primzahl $p$,~$q$,~\dots~$r$ gleich dem absoluten Betrage von $A$ für den Bereich derselben ist; und ebenso sind $w$ und $E$ die $g$-adischen Zahlen, welche für die Bereiche von $p$,~$q$,~\dots~$r$ gleich der zu $A$ gehörigen zugeordneten Einheitswurzel bzw.\ der entsprechenden Haupteinheit sind. Aus diesem Grunde soll im folgenden
\[
\Tag{(5)}
G = |A| = \bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}}
\]
\so{der absolute Betrag der $g$-adischen Zahl} heißen, und $w$ und $E$ nenne ich \so{ihre Einheitswurzel} und \so{ihre Haupteinheit}.

Die beiden letzten Bezeichnungen werden dadurch gerechtfertigt, daß $w$ in der Tat eine gewisse $g$-adische Einheitswurzel und $E$~eine Haupteinheit für einen gewissen leicht angebbaren Modul~$g_{0}$ ist. Es gehört nämlich in der Gleichung $w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r}$ jeder der Faktoren rechts, \zB~$\bar{w}_{p}$, für den Bereich von $g$ zu einem Exponenten~$d_{p}$, welcher ein Teiler von $p - 1$ oder von $2$ ist, je nachdem $p$ ungerade oder gleich~$2$ ist; denn es ist ja dann und nur dann
\[
\bar{w}_{p}^{d_{p}} = 1\ (g),
\]
wenn dieselbe Gleichung für den Bereich von $p$ erfüllt ist, da sie für die Bereiche von $q$,~\dots~$r$ für jedes $d_{p}$ besteht. Es ist also $d_{p}$ einfach der \Pg{198} Exponent, zu dem die $p$-adische Einheitswurzel~$w_{p}$ gehört. Sind nun $d_{p}$,~$d_{q}$,~\dots~$d_{r}$ die Exponenten, zu denen $\bar{w}_{p}$,~$\bar{w}_{q}$,~\dots~$\bar{w}_{r}$ gehören, und ist
\[
d = [d_{p}, d_{q}, \dots d_{r}]
\]
ihr kleinstes gemeinsames Multiplum, so genügt $w$ für den Bereich von $g$ der Gleichung
\[
w^{d} = (\bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r})^{d}
  = \bar{w}_{p}^{d} \bar{w}_{q}^{d} \dots \bar{w}_{r}^{d} = 1\ (g),
\]
weil dieselbe Gleichung für jeden der Faktoren $\bar{w}_{p}^{d}$,~\dots~$\bar{w}_{r}^{d}$ für sich erfüllt ist; also ist $w$ wirklich eine $g$-adische Einheitswurzel; ferner \emph{gehört} aber $w$ auch zu diesem Exponenten~$d$, denn eine Potenz:
\[
w^{\bar{d}} = \bar{w}_{p}^{\bar{d}} \bar{w}_{q}^{\bar{d}} \dots \bar{w}_{r}^{\bar{d}}\ (g)
\]
kann nur dann gleich Eins sein, wenn jede der rechts stehenden Potenzen für sich gleich Eins, wenn also $\bar{d}$ durch das kleinste gemeinsame Vielfache $d$ von $d_{p}$,~\dots~$d_{r}$ teilbar ist.

Die Haupteinheit $E = \bar{E}_{p} \bar{E}_{q} \dots \bar{E}_{r}$ ist dadurch bestimmt, daß sie, falls $p$,~$q$,~\dots~$r$ ungerade sind, für jede von diesen Primzahlen, also auch für ihr Produkt als Modul, kongruent Eins sein muß; ist dagegen eine von diesen, etwa~$p$, gleich~$2$, so muß $E$ für die Moduln $4$,~$q$,~\dots~$r$, also auch für das Produkt $4q \dots r$ kongruent Eins sein. Setzen wir also in den beiden unterschiedenen Fällen
\[
\Tag{(6)}
g_{0} = pq \dots r \quad\text{bzw.}\quad g_{0} = 4q \dots r,
\]
und bezeichnen wir in der Folge diese Zahl als \so{die zu $g$ gehörige reduzierte Grundzahl}, so können wir den Satz aussprechen:
\begin{Theorem}
Eine Zahl $E = \bar{E}_{p} \bar{E}_{q} \dots \bar{E}_{r}$ ist stets und nur dann die Haupteinheit einer $g$-adischen Zahl, wenn sie von der Form $1 + g_{0}n$, wenn sie also im gewöhnlichen Sinn eine Haupteinheit für die zu $g$ gehörige reduzierte Grundzahl $g_{0} = pq \dots r$ bzw.\ $4q \dots r$ ist.
\end{Theorem}

Beachtet man endlich noch, daß die so gefundene Darstellung einer Zahl~$A$ für den Bereich von $g$ eindeutig ist, weil diese durch die Komponenten $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ eindeutig bestimmt wird, so ergibt sich der Satz:
\begin{Theorem}
Jede $g$-adische Zahl~$A$ läßt sich auf eine einzige Weise in der Form \Pg{199}
\[
A = |A|·w·E
\]
darstellen, wo $|A|$ der absolute Betrag von~$A$, $w$~eine $g$-adische Einheitswurzel und $E$~eine Haupteinheit modulo~$g_{0}$ bedeutet.
\end{Theorem}

Sind
\[
\Tag{(7)}
A = GwE \qquad A' = G'w'E'
\]
zwei beliebige $g$-adische Zahlen, so ergeben sich für ihr Produkt und ihren Quotienten die Gleichungen
\[
\Tag{(7^{a})}
\begin{aligned}
         AA' &= (GG') · (ww') · (EE') \\
\frac{A}{A'} &= \left(\frac{G}{G'}\right) · \left(\frac{w}{w'}\right) · \left(\frac{E}{E'}\right),
\end{aligned}
\]
und da das Produkt und der Quotient von zwei absoluten Beträgen oder zwei Einheitswurzeln oder zwei Haupteinheiten, falls dieselben existieren, wieder ein absoluter Betrag oder eine Einheitswurzel oder eine Haupteinheit ist, wie aus den entsprechenden Resultaten für die Körper $K(p)$,~\dots~$K(r)$ sofort folgt, so haben wir in~\Eq{(7^{a})} die Darstellung eines Produktes bzw.\ eines Quotienten von zwei Zahlen in der Normalform gewonnen. Nur der Quotient
\[
\frac{|A|}{|A'|} = \frac{G}{G'}
  = \bar{p}^{\alpha_{p}-\alpha'_{p}}
    \bar{q}^{\alpha_{q}-\alpha'_{q}} \dots
    \bar{r}^{\alpha_{r}-\alpha'_{r}}
\]
existiert nicht immer im Ringe~$R(g)$, nämlich nach \Seite{193} unten stets und nur dann nicht, wenn der Nenner $A'$ einen Primteiler der Null enthält, welcher im Zähler nicht vorkommt. In diesem Falle ist \zB\ $\alpha'_{p} = +\infty$, während $\alpha_{p}$ endlich ist; dann allein enthält $\dfrac{G}{G'}$ mindestens den Faktor~$\bar{p}$ in der Potenz~$-\infty$.

\Sect{9-3}{\S~3.}{Die Ordnungszahlen der $g$-adischen Zahlen.}{§ 3. Die Ordnungszahlen der g-adischen Zahlen.}

Ebenso wie dies früher bei den $p$-adischen Zahlen geschah, will ich nun jeder $g$-adischen Zahl
\[
A= |A|·w·E
\]
eine \so{Ordnungszahl für den Bereich von~$g$} zuordnen. Ist nämlich \Pg{200}
\[
|A| = \bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}}
\]
ihr absoluter Betrag, so will ich unter ihrer Ordnungszahl das System:
\[
\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})
\]
der in $|A|$ auftretenden Exponenten oder das System der Ordnungszahlen verstehen, welche $A$ für die Bereiche von $p$,~$q$,~\dots~$r$ besitzt.

Die einzelnen Exponenten $\alpha_{p}$,~\dots~$\alpha_{r}$ mögen \so{die Elemente von~$\alpha$} heißen. Im allgemeinen sind diese Elemente endliche ganze Zahlen; nur dann ist etwa $\alpha_{p} = +\infty$, wenn $A$ den zugehörigen Primteiler~$O_{p}$ der Null enthält. Dagegen kann kein Element von $A\Sic{65}$ gleich $-\infty$ sein; führt die Rechnung auf eine Ordnungszahl mit negativ unendlichem Elemente, so ist damit ausgesprochen, daß die zugehörige Zahl innerhalb $R(g)$ nicht existiert.

Jede Zahl $A = \frakA_{p} \frakA_{q} \dots \frakA_{r}$ besitzt eine eindeutig bestimmte Ordnungszahl $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$, deren Elemente eben die Ordnungszahlen der einzelnen Komponenten $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ für den Bereich von $p$,~$q$,~\dots~$r$ sind; und umgekehrt gehören zu jeder Ordnungszahl~$\alpha$ $g$-adische Zahlen, welche gerade diese Ordnungszahl besitzen. Ist speziell $A = \dfrac{m}{n}$ eine rationale Zahl, so ist ihre Ordnungszahl einfach das Exponentensystem der in $A$ enthaltenen Potenzen von $p$,~$q$,~\dots~$r$; von Null verschiedene rationale Zahlen besitzen also stets Ordnungszahlen mit lauter endlichen Elementen.

In den Ordnungszahlen der $g$-adischen Zahlen treten uns hier \emph{\Example{82}Zahlensysteme} entgegen, mit denen wir wie mit Zahlen zu rechnen haben werden. Um dies ebenso einfach wie das Rechnen mit Zahlen ausführen zu können, will ich für beliebige Zahlsysteme gleich an dieser Stelle die vier elementaren Rechenoperationen definieren. Seien also $B_{1}$,~$B_{2}$,~\dots~$B_{t}$ beliebige Zahlbereiche, in deren jedem die elementaren Rechenoperationen wie im ersten Kapitel definiert sind. Ich betrachte dann Systeme
\[
\Tag{(1)}
b = (b_{1}, b_{2}, \dots b_{t}), \quad
b' = (b'_{1}, b'_{2}, \dots b'_{t}),\ \dots,
\]
deren Elemente bzw.\ den Bereichen $B_{1}$,~$B_{2}$,~\dots~$B_{t}$ angehören. Dann definiere ich, genau wie dies im ersten Kapitel \aSeite{14}~ff.\ geschah, für \Pg{201} diese neuen Elemente $(b, b', \dots)$ die vier elementaren Rechenoperationen durch die Gleichungen:
\[
\Tag{(2)}
\begin{alignedat}{3}
b + b' &={} &
  (b_{1} + b'_{1}, &&   b_{2} + b'_{2}, &\dots b_{t} + b'_{t}) \\
b - b' &={} &
  (b_{1} - b'_{1}, &&\, b_{2} - b'_{2}, &\dots b_{t} - b'_{t}) \\
bb' &={} &
  (b_{1} b'_{1}, &&     b_{2} b'_{2}, &\dots b_{t} b'_{t})   \\
\frac{b}{b'} &={} &
  \biggl(\frac{b_{1}}{b'_{1}},
                &&\frac{b_{2}}{b'_{2}}, &\dots \frac{b_{t}}{b'_{t}}\biggr).
\end{alignedat}
\]
Speziell ist dann $1 = (1, 1, \dots 1)$ das Einheitselement, $0 = (0, 0, \dots 0)$ das Nullelement für diese Zahlensysteme. Allgemein muß unter $1 + 1 + \dots + 1 = m$ das System $(m, m, \dots m)$ verstanden werden. Ist endlich $b$ ein beliebiges und $m = (m, m, \dots)$ ein System mit lauter gleichen Elementen, so ist
\[
\Tag{(2^{a})}
mb = (mb_{1}, mb_{2}, \dots mb_{t}),\quad
\frac{b}{m} = \left(\frac{b_{1}}{m}, \frac{b_{2}}{m}, \dots \frac{b_{t}}{m}\right).
\]

Wenden wir diese Definition der Summe und Differenz von zwei Zahlensystemen speziell auf die Ordnungszahlen $\alpha = (\alpha_{p}, \dots \alpha_{r})$, $\alpha' = (\alpha'_{p}, \dots \alpha'_{r})$ von zwei Zahlen $A$~und~$A'$ an, so ergibt sich aus den beiden Gleichungen für den absoluten Betrag eines Produktes bzw.\ eines Quotienten
\[
\Tag{(3)}
\begin{aligned}
|AA'| &= |A||A'|,\quad \left|\frac{A}{A'}\right| = \frac{|A|}{|A'|}: \\
|AA'| &= \bar{p}^{\alpha_{p}+\alpha'_{p}} \bar{q}^{\alpha_{q}+\alpha'_{q}} \dots \bar{r}^{\alpha_{r}+\alpha'_{r}} \\
\left|\frac{A}{A'}\right|
      &= \bar{p}^{\alpha_{p}-\alpha'_{p}} \bar{q}^{\alpha_{q}-\alpha'_{q}} \dots \bar{r}^{\alpha_{r}-\alpha'_{r}},
\end{aligned}
\]
\dh\ es besteht der Satz:
\begin{Theorem}
Die Ordnungszahl des Produktes zweier Zahlen ist gleich der Summe der Ordnungszahlen der Faktoren, die Ordnungszahl eines Quotienten ist gleich der Differenz der Ordnungszahlen von Zähler und Nenner.
\end{Theorem}

Denn sind $\alpha = (\alpha_{p}, \dots \alpha_{r})$, $\alpha' = (\alpha'_{p}, \dots \alpha'_{r})$ die Ordnungszahlen von $A$~und~$A'$, so sind diejenigen von $AA'$~und~$\dfrac{A}{A'}$ bzw.\ gleich
\[
(\alpha_{p} ± \alpha'_{p},
 \alpha_{q} ± \alpha'_{q}, \dots
 \alpha_{r} ± \alpha'_{r}) = \alpha ± \alpha'.
\]

\Pg{202} Die Ordnungszahl $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ soll \so{negativ} heißen, wenn auch nur einer ihrer Bestandteile eine negative ganze Zahl ist. Wir sagen $\alpha$ ist \so{Null}, wenn alle Bestandteile Null sind. Dagegen soll eine Ordnungszahl \so{$\alpha$~nicht negativ} heißen, wenn alle ihre Bestandteile positiv oder Null sind. Dann folgt aus den \aSeite{96} f.\ bewiesenen Sätzen, daß eine $g$-adische Zahl dann und nur dann eine Einheit ist, wenn sie die Ordnungszahl $0 = (0, 0, \dots 0)$ hat; denn allein dann sind ja alle ihre Komponenten $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ für den Bereich von $p$,~$q$,~\dots~$r$ bzw.\ Einheiten. Alle und nur die ganzen $g$-adischen Zahlen sind von nicht negativer Ordnung, während alle gebrochenen Zahlen eine negative Ordnungszahl haben. Eine Zahl enthält stets und nur dann einen Primteiler der Null, wenn ihre Ordnungszahl einen unendlich großen Bestandteil hat.

Von zwei Ordnungszahlen $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ und $\alpha' = (\alpha'_{p}, \alpha'_{q}, \dots \alpha'_{r})$ soll \so{$\alpha$~gleich oder größer als~$\alpha'$} heißen, wenn jedes der Elemente von $\alpha$ gleich oder größer ist als das entsprechende Element von $\alpha'$ wenn also $\alpha - \alpha'$ nicht negativ ist. Sind alle entsprechenden Elemente von $\alpha$~und~$\alpha'$ gleich, so ist $\alpha = \alpha'$. Es ist klar, daß hier zwei Ordnungszahlen im allgemeinen nicht in der Beziehung stehen müssen, daß die eine gleich oder größer ist als die andere, denn gewisse Elemente von $\alpha$ können ja größer und gewisse andere kleiner sein als die entsprechenden von~$\alpha'$.

\Sect{9-4}{\S~4.}{Die Anordnung der $g$-adischen Zahlen nach ihrer Größe. Die unendlichen Reihen, speziell die Potenzreihen. Die Exponentialfunktion und der Logarithmus. Der Hauptlogarithmus der $g$-adischen Zahlen.}{§ 4. Die Anordnung der g-adischen Zahlen nach ihrer Größe. Die unendlichen Reihen, speziell die Potenzreihen. Die Exponentialfunktion und der Logarithmus. Der Hauptlogarithmus der g-adischen Zahlen.}

Ich will nun auch die $g$-adischen Zahlen ebenso wie früher die $p$-adischen nach ihrer Größe anordnen.

Sind $A$ und $A'$ zwei beliebige $g$-adische Zahlen, $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ und $\alpha' = (\alpha'_{p}, \alpha'_{q}, \dots \alpha'_{r})$ ihre Ordnungszahlen, so wollen wir \so{$A$~kleiner als $A'$ bzw. äquivalent~$A'$} nennen ($A \lesssim A'$), wenn die Ordnungszahl von $A$ größer als die von $A'$ bzw.\ dieser gleich ist, wenn also nach der \aSeite{112} gegebenen Definition jede der Komponenten $\frakA_{p}$,~\dots~$\frakA\Sic{66}$ \Pg{203} von $A$ in den zugehörigen Körpern $K(p)$,~\dots~$K(r)$ kleiner als die entsprechende Komponente von $A'$ bzw.\ dieser äquivalent ist. Selbstverständlich gibt es nach dieser Definition Zahlen $A$~und~$A'$, auf welche diese Größenbeziehung nicht angewendet werden kann, da von den entsprechenden Elementen ihrer Ordnungszahlen \zB\ $\alpha_{p} > \alpha'_{p}$, $\alpha_{q} < \alpha'_{q}$,~\dots\ sein kann.

Ist $A \lesssim A'$, so besteht eine Gleichung
\[
A = DA',
\]
wo $D$ die nicht negative Ordnungszahl $\alpha - \alpha' = (\alpha_{p} - \alpha'_{p}, \dots \alpha_{r} - \alpha'_{r})$ hat, also eine \emph{ganze} Zahl ist. Auch hier ist also jede $g$-adische Zahl~$A$ durch jede ihr äquivalente oder größere Zahl teilbar und nur durch solche Zahlen. Ganz besonders muß hervorgehoben werden, daß auch im Ringe der $g$-adischen Zahlen wieder der Satz gilt, daß die Summe beliebig vieler Zahlen $A_{1}$,~$A_{2}$,~\dots~$A_{\nu}$, welche alle nicht größer als $D$ sind, ebenfalls nicht größer als diese Zahl ist. Allein auf diesem Satze beruht die Möglichkeit, alle für die Konvergenz $p$-adischer Reihen bewiesenen Sätze unmittelbar auf die $g$-adischen Reihen auszudehnen.

Auch bei den $g$-adischen Zahlen wollen wir wieder unendliche Reihen
\[
A^{(0)} + A^{(1)} + A^{(2)} + \dots
\]
in den Kreis der Betrachtung ziehen, vorausgesetzt, daß sie für den Bereich von $g$ konvergieren, \dh\ eindeutig bestimmte Zahlen darstellen. Wir stellen auch hier genau die gleiche Definition der Konvergenz auf, wie für die Reihen im Körper~$K(p)$:
\begin{Theorem}
Eine $g$-adische Reihe konvergiert dann und nur dann, wenn für ein beliebig klein gegebenes aber von Null verschiedenes $\delta$ eine natürliche Zahl~$n$ so groß gewählt werden kann, daß die Summe von beliebigen und beliebig vielen Gliedern:
\[
A^{(\nu_{1})} + A^{(\nu_{2})} + \dots + A^{(\nu_{m})},
\]
deren Indizes sämtlich oberhalb $n$ liegen, kleiner als $\delta$ ist.
\end{Theorem}

Durch wörtlich dieselben Betrachtungen wie in dem früheren einfachen Falle gelangen wir auch hier zu der einen notwendigen und hinreichenden Konvergenzbedingung: \Pg{204}
\begin{Theorem}
Eine $g$-adische Reihe $A^{(0)} + A^{(1)} + \dots$ ist stets und nur dann konvergent, wenn die Bedingung
\[
\lim_{n=\infty} A^{(n)} = 0\ (g)
\]
erfüllt ist.
\end{Theorem}

Schreibt man alle Reihenglieder in der additiven Normalform:
\[
A^{(n)} = A_{p}^{(n)} + A_{q}^{(n)} + \dots + A_{r}^{(n)}
\]
und beachtet, daß $A^{(n)}$ dann und nur dann bei genügend großem $n$ für den Bereich von $g$ beliebig klein wird, wenn dasselbe für ihre einzelnen Komponenten im Bereiche der zugehörigen Primzahl gilt, so können wir das allgemeine Konvergenzkriterium auch so aussprechen:
\begin{Theorem}
Eine Reihe
\[
\sum A^{(n)} = \sum A_{p}^{(n)} + \sum A_{q}^{(n)} + \dots + \sum A_{r}^{(n)}
\]
konvergiert stets und nur dann, wenn die aus den Komponenten ihrer Glieder gebildeten Reihen für den Bereich der zugehörigen Primzahl konvergieren.
\end{Theorem}

Alle Sätze über die Konvergenz der Reihen, speziell diejenigen für die Potenzreihen im Körper der $p$-adischen Zahlen, beruhten allein auf der Einteilung dieser Zahlen nach der Größe und auf dem Satze, daß die Summe beliebig vieler Zahlen, welche alle nicht größer als eine Zahl~$\delta$ sind, ebenfalls nicht größer als $\delta$ ist. Da nun dieser Satz auch für die Größenanordnung der $g$-adischen Zahlen gilt, so folgt, daß wir alle Betrachtungen des sechsten Kapitels Wort für Wort auf die $g$-adischen Reihen, insbesondere die $g$-adischen Potenzreihen, übertragen können. So erhalten wir also auch für diese Reihen den folgenden Satz:
\begin{Theorem}
Ist
\[
y = a_{0} + a_{1} x + a_{2} x^{2} + \dots
\]
eine Potenzreihe mit $g$-adischen Koeffizienten und ist $\xi$ ein $g$-adischer Wert von~$x$, für welchen jedes Glied $a_{i} \xi^{i}$ derselben unterhalb einer endlichen Größe liegt, so konvergiert diese Reihe für jedes $x < \xi$ unbedingt und gleichmäßig und ist in diesem ganzen Bereich eine stetige und differenzierbare Funktion von~$x$.
\end{Theorem}

\Pg{205} Ich wende dieses Ergebnis auch hier auf die Untersuchung der Exponentialreihe
\[
e^{\zeta} = 1 + \frac{\zeta}{1} + \frac{\zeta^{2}}{1·2} + \dots
\]
an unter der Voraussetzung, daß $\zeta$~eine $g$-adische Zahl ist. Die Konvergenzbedingung
\[
\lim_{n=\infty} \frac{\zeta^{n}}{n!} = 0\ (g)
\]
ist dann und nur dann für den Bereich von $g$ erfüllt, wenn sie für den Bereich von $p$,~$q$,~\dots~$r$ besteht, wenn also $\zeta$ bzw.\ durch $p$,~$q$,~\dots~$r$, oder falls $p = 2$ sein sollte, wenn $\zeta$ durch $4$,~$q$,~\dots~$r$ teilbar ist; es muß also $\zeta$~ein Multiplum von $(pq \dots r)$ bzw.\ von $(4q \dots r)$ sein, damit die Reihe für $e^{\zeta}$ konvergent ist. Nach der \aSeite{198}~\Eq{(6)} eingeführten Bezeichnung können wir dieses Resultat so aussprechen:
\begin{Theorem}
Die Exponentialreihe $e^{\zeta}$ konvergiert stets und nur dann unbedingt und gleichmäßig im Bereiche der $g$-adischen Zahlen, wenn $\zeta$~ein Multiplum der reduzierten Grundzahl~$g_{0}$ ist.
\end{Theorem}

Ist dies der Fall, so stellt die Reihe
\[
e^{\zeta} = 1 + \eta = 1 + g_{0} G\ (g)
\]
eine Haupteinheit modulo~$g_{0}$ dar; und umgekehrt gehört zu jeder solchen Haupteinheit $1 + \eta$ ein eindeutig bestimmtes Multiplum $\zeta$ von~$g_{0}$, für welches $e^{\zeta} = 1 + \eta$ ist, nämlich die Zahl, welche durch die Reihe
\[
\zeta = \lg(1 + \eta)
  = \frac{\eta}{1} - \frac{\eta^{2}}{2} + \frac{\eta^{3}}{3} - \dots
\]
dargestellt ist. Dieselbe konvergiert unter genau derselben Voraussetzung über $\eta$ wie die Exponentialreihe.

Dieses Resultat ermöglicht es, jede Haupteinheit~$e^{\zeta}$ modulo~$g_{0}$ in der multiplikativen Normalform zu schreiben: Stellen wir nämlich $\zeta$ in der additiven Normalform
\[
\zeta = \zeta_{p} + \zeta_{q} + \dots + \zeta_{r}
\]
dar, so ist \zB\ $\zeta_{p}$ für den Bereich von $p$ durch $p$ teilbar, für den Bereich aller übrigen Primzahlen aber gleich Null. Also ist in \Pg{206}
\[
e^{\zeta} = e^{\zeta_{p}+\zeta_{q}+\dots+\zeta_{r}}
  = e^{\zeta_{p}} e^{\zeta_{q}} \dots e^{\zeta_{r}}
\]
\zB\ $e^{\zeta_{p}} = 1 + \eta_{p}$ für den Bereich von $p$ gleich dem $p$-adischen Werte von~$e^{\zeta}$, also eine Haupteinheit modulo~$p$, für den Bereich von $q$,~\dots~$r$ aber gleich Eins. Entsprechendes gilt für die übrigen Potenzen $e^{\zeta_{q}}$,~\dots~$e^{\zeta_{r}}$.

Ich will daher für eine beliebige Haupteinheit $E = e^{\zeta} = e^{\zeta_{p}} e^{\zeta_{q}} \dots e^{\zeta_{r}}$ die $g$-adische Zahl~$\zeta$ \so{ihren Logarithmus}, und die $g$-adischen Zahlen $\zeta_{p}$,~$\zeta_{q}$,~\dots~$\zeta_{r}$ die Komponenten dieses Logarithmus nennen; diese Beziehung zwischen $E$ und $\zeta$ bzw.\ dem System $(\zeta_{p}, \zeta_{q}, \dots \zeta_{r})$ will ich wieder durch die Gleichung:
\[
\lg E = \zeta = (\zeta_{p}, \zeta_{q}, \dots \zeta_{r})\quad (g)
\]
bezeichnen. Jede der Komponenten des $\lg E$, \zB~$\zeta_{p}$, ist dann die eindeutig bestimmte $g$-adische Zahl, für welche:
\[
\zeta_{p} = \lg E\ (p),\quad
\zeta_{p} = 0\ (q),\ \dots\quad
\zeta_{p} = 0\ (r)
\]
ist, und $\zeta_{p}$ und $E_{p}$ sind durch die Gleichungen
\[
E_{p} = e^{\zeta_{p}}\quad
\zeta_{p} = \lg E_{p}\ (g)
\]
miteinander verbunden.

Ist
\[
E = e^{\gamma} = 1 + \eta
\]
eine beliebige Haupteinheit modulo~$g_{0}$, so besteht zwischen $\gamma$~und~$\eta$ die Gleichung:
\[
\gamma = \eta - \frac{\eta^{2}}{2} + \frac{\eta^{3}}{3} - \dots
   = \eta \left(1 - \frac{\eta}{2} + \frac{\eta^{2}}{3} - \dots\right),
\]
und da die in der Klammer auf der rechten Seite stehende Reihe selbst eine Haupteinheit für $g_{0}$ ist, weil ja dasselbe für jeden Teiler $4$,~$p$, $q$,~\dots~$r$ von~$g_{0}$ gilt, so ergibt sich auch hier ebenso wie in~\Eq{(11)} \aSeite{137} die Äquivalenz
\[
\gamma \sim \eta\ (g),
\]
\dh\ $\gamma$ ist dann und nur dann durch eine beliebige Potenz \Pg{207} $G = p^{K} q^{L} \dots r^{M}$ teilbar, wenn dasselbe für $\gamma\Sic{67}$ gilt. Es besteht also der Satz:
\begin{Theorem}
Eine Einheit $E = 1 + \eta$ ist stets und nur dann eine Haupteinheit für eine beliebige keine anderen Primteiler als $g$ enthaltende Zahl $G = p^{K} \dots r^{L}$, wenn ihr Logarithmus durch $G$ teilbar ist.
\end{Theorem}

Aus der Definitionsgleichung für den Logarithmus
\[
e^{\lg E} = E
\]
und aus der Fundamentaleigenschaft der Exponentialfunktion ergeben sich die Gleichungen:
\begin{align*}
                    \lg (EE') &= \lg E + \lg E' \\
\lg \left(\frac{E}{E'}\right) &= \lg E - \lg E'.
\end{align*}

Ich wende dieses Resultat an auf die Darstellung
\[
A = GwE\ (g)
\]
einer beliebigen $g$-adischen Zahl, wo
\[
E = 1 + \eta = 1 + g_{0}\bar{\eta}
\]
eine Haupteinheit modulo~$g_{0}$ bedeutet. Wir können nämlich jetzt
\[
E = e^{\gamma}
\]
setzen und erhalten so den wichtigen Satz:
\begin{Theorem}
Jede $g$-adische Zahl~$A$ läßt sich auf eine einzige Weise in der Form:
\[
A = Gwe^{\gamma}\ (g)
\]
schreiben, wo $G$ der absolute Betrag, $w$~die Einheitswurzel und $e^{\gamma}$~die Haupteinheit von $A$ ist. Wir wollen wie \aSeite{164} oben bei den $p$-adischen Zahlen auch jetzt $\gamma$ \so{den Logarithmus der Haupteinheit oder den Hauptlogarithmus} von $A$ nennen.
\end{Theorem}

\Sect{9-5}{\Pg{208}\S~5.}{Die Elemente der Algebra im Ringe der $g$-adischen Zahlen. Die $g$-adischen Einheitswurzeln.}{§ 5. Die Elemente der Algebra im Ringe der g-adischen Zahlen. Die g-adischen Einheitswurzeln.}

Ich betrachte endlich noch die algebraischen Gleichungen im Gebiete der $g$-adischen Zahlen, um die für einen Körper~$K(p)$ \aSeite{145}~ff.\ gefundenen Resultate auf diese allgemeineren Bereiche zu übertragen.

Ist
\[
\Tag{(1)}
F(x) = A^{(0)} x^{m} + A^{(1)} x^{m-1} + \dots + A^{(m)} = 0\ (g)
\]
eine beliebige Gleichung \Ord{$m$}{-ten} Grades, so heißt eine $g$-adische Zahl~$x$ \so{eine Wurzel dieser Gleichung}, wenn $F(x) = 0\ (g)$ ist.

Ist nun $x$ eine solche Wurzel, und denken wir uns diese in der additiven bezw.\ in der multiplikativen Normalform dargestellt, so daß
\[
\Tag{(2)}
x = x_{p} + x_{q} + \dots + x_{r} = \frakx_{p} \frakx_{q} \dots \frakx_{r}\ (g)
\]
ist, so ergibt sich, wenn man die Gleichung $F(x) = 0$ der Reihe nach für den Bereich von $p$,~$q$,~\dots~$r$ betrachtet,
\[
\Tag{(3)}
\begin{aligned}
0 &= F(x) = F(x_{p}) = F(\frakx_{p})\ (p) \\
\DotRow{2} \\
0 &= F(x) = F(x_{r}) = F(\frakx_{r})\ (r),
\end{aligned}
\]
\dh\ jene Komponenten sind Wurzeln derselben Gleichung für den Bereich von $p$,~$q$,~\dots~$r$. Sind umgekehrt
\[
\Tag{(4)}
\xi_{p},\ \xi_{q},\ \dots\ \xi_{r}
\]
je eine $p$-adische, $q$-adische,~\dots\ $r$-adische Wurzel unserer Gleichung, und ist
\[
x = x_{p} + x_{q} + \dots + x_{r} = \frakx_{p} \frakx_{q} \dots \frakx_{r}
\]
diejenige eindeutig bestimmte $g$-adische Zahl in der additiven oder in der multiplikativen Normalform, deren Werte für den Bereich von $p$,~$q$,~\dots~$r$ bzw.\ gleich $\xi_{p}$,~$\xi_{q}$,~\dots~$\xi_{r}$ sind, so ist
\[
F(x) = 0\ (g),
\]
weil ja dieselbe Gleichung für den Bereich von $p$,~$q$,~\dots~$r$ erfüllt ist. Es ergibt sich also der folgende wichtige Satz, durch den die Auflösung \Pg{209} einer beliebigen Gleichung im Bereiche der $g$-adischen Zahlen auf die vollständige Auflösung derselben Gleichung im Bereiche der Körper $K(p)$,~\dots~$K(r)$ reduziert wird:
\begin{Theorem}
Eine Gleichung
\[
F(x) = 0\ (g)
\]
besitzt stets und nur dann mindestens eine $g$-adische Wurzel, wenn dieselbe Gleichung in jedem der Körper $K(p)$,~$K(q)$,~\dots~$K(r)$ mindestens eine Wurzel hat. Sind ferner $m_{p}$,~$m_{q}$,~\dots~$m_{r}$ die Anzahlen der verschiedenen Wurzeln dieser Gleichung in jenen Körpern, so hat dieselbe Gleichung genau $m_{p}·m_{q} \dots m_{r}$ verschiedene $g$-adische Wurzeln.
\end{Theorem}

Ich wende dieses Resultat an auf die Lösung der Frage, wie viele und welche $g$-adische Zahlen Einheitswurzeln sind. Die Lösungen der Gleichung:
\[
\Tag{(5)}
x^{m} = 1\ (g)
\]
für den Bereich von $g$ setzen sich nun in der vorher angegebenen Weise aus den Wurzeln derselben Gleichung für den Bereich von $p$,~$q$,~\dots~$r$, \dh\ aus den Wurzeln der Gleichungen:
\[
\Tag{(5^{a})}
x^{m} = 1\ (p),\quad
x^{m} = 1\ (q),\ \dots\quad
x^{m} = 1\ (r)
\]
zusammen; und die Zahl der verschiedenen Wurzeln der Gleichung~\Eq{(5)} ist gleich dem Produkte der entsprechenden Anzahlen für die Gleichungen~\Eq{(5^{a})}. Eine Zahl~$w$ ist also stets und nur dann eine $g$-adische Einheitswurzel, wenn ihre Werte für den Bereich von $p$,~$q$,~\dots~$r$ Einheitswurzeln für diese Bereiche sind. Ist also
\[
\Tag{(6)}
w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r}\ (g)
\]
die multiplikative Zerlegung von~$w$, so muß $\bar{w}_{p}$ für den Bereich von $p$ einer der $p - 1$ bzw.\ $2$ (für $p = 2$) $p$-adischen Einheitswurzeln gleich sein~usw. Also ist die Zahl aller verschiedenen $g$-adischen Einheitswurzeln gleich
\[
(p - 1)(q - 1) \dots (r - 1) \quad\text{oder}\quad 2(q - 1) \dots (r - 1),
\]
je nachdem $g$ ungerade ist oder auch den Primfaktor~$2$ enthält. Jene Anzahl ist also in beiden Fällen gleich~$\phi(g_{0})$, wenn wie \aSeite{198}~\Eq{(6)} \Pg{210} $g_{0} = pq \dots r$ bzw.\ gleich $4q \dots r$ die zu $g$ gehörige reduzierte Grundzahl bedeutet. Es gibt also wirklich nur diese $\phi(g_{0})$\; $g$-adischen Einheitswurzeln $w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r}$, denen wir schon \aSeite{198} begegnet waren, und von denen jede zum Exponenten
\[
d = [d_{p}, d_{q}, \dots d_{r}]
\]
gehört, wenn $d_{p}$,~$d_{q}$,~\dots~$d_{r}$ die Exponenten sind, zu denen $w$ für die Bereiche $K(p)$,~$K(q)$,~\dots~$K(r)$ gehört. Da $d_{p}$ ein Teiler von $p - 1$ bzw.\ von~$2$ ist, je nachdem $p$ ungerade oder $p = 2$ ist, und da das entsprechende für $d_{q}$,~\dots~$d_{r}$ gilt, so genügen alle $g$-adischen Einheitswurzeln der Gleichung:
\[
\Tag{(7)}
x^{\mu} = 1\ (g),
\]
wo in den beiden vorher unterschiedenen Fällen:
\[
\Tag{(7^{a})}
\mu = [p - 1, q - 1, \dots r - 1] \quad\text{bzw.}\quad [2, q - 1, \dots r - 1]
\]
ist; und zu diesem höchsten Exponenten selbst gehören \ua\ alle diejenigen Einheitswurzeln, deren Werte für die Bereiche von $p$,~$q$,~\dots~$r$ \emph{primitive} Einheitswurzeln sind.

Jede der $\phi(g_{0})$ voneinander verschiedenen $g$-adischen Einheitswurzeln kann also als $g_{0}$-adische Zahl:
\[
\Tag{(8)}
w^{(r)} = r + r_{1} g_{0} + r_{2} g_{0}^{2} + \dots
  = r\MathOrd{,}r_{1}\,r_{2}\,\dots\ (g_{0})
\]
geschrieben werden und sie ist dann einer der $\phi(g_{0})$ Einheiten~$r$ modulo~$g_{0}$ kongruent und durch dieses ihr Anfangsglied $r$ eindeutig bestimmt. Dies folgt unmittelbar daraus, daß das Entsprechende nach \Seite{154}~\Eq{(4)} für ihre Komponenten $\bar{w}_{p}$,~$\bar{w}_{q}$,~\dots~$\bar{w}_{r}$ und die Moduln $p$,~$q$,~\dots~$r$ gilt. Hieraus ergibt sich, daß eine $g$-adische Einheitswurzel~$w$ dann und nur dann kongruent~$r$ modulo~$g_{0}$ sein kann, wenn sie gleich $w^{(r)}$ ist.

Um die $g$-adischen Einheitswurzeln ebenso einfach darzustellen, wie dies \aSeite{156} unten im Körper der $p$-adischen Zahlen geschah, bezeichne ich jetzt durch $w_{p}$~eine $g$-adische Einheitswurzel, deren Wert für den Bereich von $p$ eine \emph{ein für alle Male fest gewählte primitive} $p$-adische Einheitswurzel ist, während sie für den Bereich von $q$,~\dots~$r$ den Wert Eins hat. Haben $w_{q}$,~\dots~$w_{r}$ die entsprechende \Pg{211} Bedeutung für die Körper $K(q)$,~\dots~$K(r)$, so sind alle und nur die $g$-adischen Einheitswurzeln in der Form:
\[
\Tag{(9)}
w = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}
\]
eindeutig dargestellt, wenn, \zB\ $\beta_{p}$ ein vollständiges Restsystem modulo~$p - 1$ bzw.\ modulo~$2$ durchläuft und entsprechendes für die andern Exponenten gilt.

Ich will auch hier das Exponentensystem:
\[
\Tag{(10)}
(\beta) = (\beta_{p}, \beta_{q}, \dots \beta_{r}),
\]
durch welches die Einheitswurzel~$w$ eindeutig bestimmt wird, den \so{Index von~$w$} nennen und diese Beziehung durch die Gleichung:
\[
\Tag{(11)}
(\beta) = \Ind w
\]
ausdrücken. Zwei in dieser Form dargestellte Einheitswurzeln
\[
\Tag{(12)}
w  = w_{p}^{\beta_{p}} \dots w_{r}^{\beta_{r}} \quad\text{und}\quad
w' = w_{p}^{\beta'_{p}}\dots w_{r}^{\beta'_{r}}
\]
sind dann und nur dann gleich, wenn sich die entsprechenden Exponenten nur um ganzzahlige Multipla bzw.\ von
\[
p - 1,\ q - 1,\ \dots\ r - 1 \quad\text{bzw.}\quad 2,\ q - 1,\ \dots\ r - 1
\]
unterscheiden.

Für das Rechnen mit diesen Indizes will ich wieder die \aSeite{201} oben angegebenen Vorschriften einführen, wonach
\[
\Tag{(13)}
\begin{aligned}
      (\beta) ± (\beta') &= (\beta_{p} ± \beta'_{p}, \dots \beta_{r} ± \beta_{r}\Sic{68}) \\
         (\beta)(\beta') &= (\beta_{p}\beta'_{p}, \dots \beta_{r}\beta'_{r}) \\
\frac{(\beta)}{(\beta')} &= \left(\frac{\beta_{p}}{\beta'_{p}}, \dots \frac{\beta_{r}}{\beta'_{r}}\right)
\end{aligned}
\]
sein soll. Ich nenne zwei Indizes $(\beta)$~und~$(\beta')$ \so{gleich}, wenn die zugehörigen Einheitswurzeln~\Eq{(12)} gleich sind, wenn also:
\[
\Tag{(14)}
\begin{aligned}
(\beta') &= (\beta_{p} + k_{p}(p - 1), \dots \beta_{r} + k_{r}(r - 1)) \\
         &= (\beta) + (k) (P),
\end{aligned}
\]
ist, wo $(k) = (k_{p}, k_{q}, \dots k_{r})$ ein beliebiges ganzzahliges System bedeutet, und \Pg{212}
\[
\Tag{(15)}
P = (p - 1, q - 1, \dots r - 1), \quad\text{bzw.}\quad (2, q - 1, \dots r - 1)
\]
ist, je nachdem die Grundzahl~$g$ ungerade oder gerade ist. Dieser Index~$P$ soll \so{die Periode der Indizes~$(\beta)$} genannt werden. Dann besagt die soeben bewiesene Gleichung,
\begin{Theorem}[\noindent]
daß zwei Einheitswurzeln $w$~und~$w'$ dann und nur dann gleich sind, wenn ihre Indizes gleich sind, wenn sie sich also um ein ganzzahliges Vielfaches~$(k)$ der Periode~$(P)$ unterscheiden, oder kürzer gesprochen, wenn ihre Indizes modulo~$(P)$ kongruent sind.
\end{Theorem}

Bei dieser Definition der Kongruenz zweier Indizes besagt die Kongruenz:
\[
(\beta') \equiv (\beta)\ (\mod.~(P))
\]
das Bestehen der gewöhnlichen Kongruenzen
\[
\beta'_{p} \equiv \beta_{p}\ (\mod.~(p - 1)),\ \dots\quad
\beta'_{r} \equiv \beta_{r}\ (\mod.~(r - 1)),
\]
wobei, wie stets im Folgenden, im Falle $p = 2$\; $p - 1$~durch $2$ ersetzt werden muß. Sind
\[
w  = w_{p}^{\beta_{p}} \dots w_{r}^{\beta_{r}},\quad
w' = w_{p}^{\beta'_{p}}\dots w_{r}^{\beta'_{r}}
\]
zwei beliebige Einheitswurzeln, so kann der Inhalt der beiden Gleichungen
\[
ww' = w_{p}^{\beta_{p}+\beta'_{p}} \dots w_{r}^{\beta_{r}+\beta'_{r}},\quad
\frac{w}{w'} = w_{p}^{\beta_{p}-\beta'_{p}} \dots w_{r}^{\beta_{r}-\beta'_{r}}
\]
durch die Indexgleichungen:
\[
\Tag{(16)}
\begin{aligned}
\Ind (ww') &= \Ind w + \Ind w' \\
\Ind \left(\frac{w}{w'}\right) &= \Ind w - \Ind w'
\end{aligned}
\]
ausgesprochen werden.

Zieht man aus jedem Elemente $\beta_{p}$,~\dots~$\beta_{r}$ eines Indexsystems $(\beta) = (\beta_{p}, \dots \beta_{r})$ den größten gemeinsamen Teiler mit dem entsprechenden Elemente $p - 1$,~\dots~$r - 1$ der Periode~$(P)$ heraus, so daß also
\[
\Tag{(17)}
\beta_{p} = \delta_{p}·\beta_{p}^{(0)},\ \dots\quad
\beta_{r} = \delta_{r}·\beta_{r}^{(0)}
\]
ist, so läßt sich jeder Index in der Form darstellen \Pg{213}
\[
\Tag{(17^{a})}
(\beta) = (\delta)(\beta^{(0)}),
\]
wo das System $(\delta) = (\delta_{p}, \dots \delta_{r})$ ein Teiler der Periode~$(P)$ ist. Ich will das System~$(\delta)$ den \so{Teiler des Indexsystems~$(\beta)$} nennen und das komplementäre Indexsystem~$(\delta')$, für welches:
\[
\Tag{(18)}
(\delta)(\delta') = (\delta_{p} \delta'_{p}, \dots \delta_{r} \delta'_{r}) = (P)
\]
ist, als \so{den komplementären Teiler jenes Indexsystemes} bezeichnen. Dann ist in~\Eq{(17^{a})} offenbar das System~$(\beta^{(0)})$ zu dem komplementären System~$(\delta')$ von $(\delta)$ in der Weise teilerfremd, daß seine entsprechenden Elemente $\beta_{p}^{(0)}$,~\dots~$\beta_{r}^{(0)}$ bzw.\ zu $\delta'_{p}$,~\dots~$\delta'_{r}$ relativ prim sind.

Hiernach kann der Exponent~$d$, zu dem eine beliebige $g$-adische Einheitwurzel\Sic{69}~$w$ gehört, sehr einfach durch den komplementären Teiler ihres Indexsystemes ausgedrückt werden. In der Tat ist ja $d$ der kleinste positive Exponent, für welchen $w^{d} = 1$, für welchen also
\[
d \Ind w \equiv 0\ (\mod.~(P))
\]
ist. Schreibt man nun $\Ind w$~und~$(P)$ in der Form $(\delta)(\beta^{(0)})$ und $(\delta)(\delta')$, so geht die obige Bedingung über in
\[
d(\delta)(\beta^{(0)}) \equiv 0\ (\mod.~(\delta)(\delta')),
\]
oder für die einzelnen Elemente in die Kongruenz:
\[
d\delta_{p}\beta_{p}^{(0)} \equiv 0\ (\mod.~\delta_{p}\delta'_{p}),\ \dots,
\]
\dh\ in die einfacheren
\[
d \equiv 0\ (\mod.~\delta'_{p}),\quad
d \equiv 0\ (\mod.~\delta'_{q}),\ \dots,
\]
oder das Indexsystem $(d) = (d, d, \dots d)$ ist das kleinste System mit gleichen Elementen, für welches:
\[
(d) \equiv 0\ (\mod.~(\delta')),
\]
welches also durch das zu $(\delta)$ komplementäre System~$(\delta')$ teilbar ist. Es ist also der Exponent
\[
\Tag{(19)}
d = [(\delta')] = [\delta'_{p}, \delta'_{q}, \dots \delta'_{r}]
\]
\Pg{214} das kleinste gemeinsame Multiplum der Elemente des zu $(\delta)$ komplementären Divisors~$(\delta')$.

Ich löse im Anschluß an diese Darstellung der $\phi(g_{0})$\; $g$-adischen Einheitswurzeln noch die Frage nach dem Werte des Produktes aller dieser Zahlen. Aus dem letzten \aSeite{152} bewiesenen Satze folgt für $m = p - 1$, daß das Produkt $w_{1}w_{2} \dots w_{p-1}$ aller $p$-adischen Einheitswurzeln immer gleich $-1$ ist, und dasselbe gilt auch für das Produkt $(+1)(-1)$ der beiden dyadischen Einheitswurzeln. Ich beweise jetzt den allgemeinen Satz:
\begin{Theorem}
Das Produkt aller $\phi(g_{0})$\; $g$-adischen Einheitswurzeln ist gleich~$-1$ oder gleich~$+1$, je nachdem $g$~eine Primzahlpotenz ist oder mindestens zwei verschiedene Primfaktoren enthält.
\end{Theorem}

Ist nämlich:
\[
w = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}
\]
die Darstellung aller $\phi(g_{0})$\; $g$-adischen Einheitswurzeln, so kommt unter ihnen jeder Faktor, etwa~$w_{p}^{\beta_{p}}$, genau so oft vor, als es verschiedene Exponentenkombinationen $(\beta_{q}, \dots \beta_{r})$ gibt, \dh\ genau $\phi\left(\dfrac{g_{0}}{p}\right)$- bzw.\ $\phi\left(\dfrac{g_{0}}{4}\right)$-mal, je nachdem $p$ ungerade oder gerade ist. Setzen wir also in den beiden unterschiedenen Fällen $g_{0} = pP$ bzw.\ $4P$ und entsprechend für die anderen Primfaktoren:
\[
g_{0} = qQ = \dots = rR,
\]
so ergibt sich für das Produkt aller $g$-adischen Einheitswurzeln offenbar die Gleichung:
\begin{align*}
\prod w &= (\prod_{(\beta_{p})} w_{p}^{\beta_{p}})^{\phi(P)}
           (\prod_{(\beta_{q})} w_{q}^{\beta_{q}})^{\phi(Q)} \dots
           (\prod_{(\beta_{r})} w_{r}^{\beta_{r}})^{\phi(R)}\ (g)\\
        &= (-1)_{p}^{\phi(P)}
           (-1)_{q}^{\phi(Q)} \dots
           (-1)_{r}^{\phi(R)}\ (g),
\end{align*}
wo \zB\ $(-1)_{p}$ für den Bereich von $p$ gleich~$-1$, für die Bereiche von $q$,~\dots~$r$ aber gleich $+1$ ist; in der Tat ist ja \zB\ das Produkt aller $p - 1$ Einheiten $w_{p}^{\beta_{p}}$ nach dem früheren speziellen Satze für den Bereich von $p$ gleich~$-1$. Da nun endlich jeder der Exponenten $\phi(P)$,~\dots~$\phi(R)$ \Pg{215} nach \Seite{98} Mitte eine gerade Zahl ist, sobald nur $P$,~\dots~$R$ größer als Eins ist (der einzige Fall $P = 2$, wofür $\phi(P)$ sonst noch ungerade ist, tritt ja hier nie auf), so ist jenes Produkt in der Tat stets gleich~$+1$, sobald $g_{0}$ mehr als eine Primzahl enthält, da dasselbe für den Bereich von allen in $g$ enthaltenen Primzahlen $p$,~$q$,~\dots~$r$ gilt.

\Sect{9-6}{\S~6.}{Die Logarithmen der $g$-adischen Zahlen.}{§ 6. Die Logarithmen der g-adischen Zahlen.}

Mit Hilfe der nun vollständig durchgeführten Exponentendarstellung des absoluten Betrages, der Einheitswurzel und der Haupteinheit einer beliebigen $g$-adischen Zahl
\[
A = GwE = (\bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}})
          (w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}})
          (e^{\gamma_{p}} e^{\gamma_{q}} \dots e^{\gamma_{r}})
\]
können wir nun den Logarithmus einer solchen Zahl genau so einfach definieren, wie dies vorher für die $p$-adischen Zahlen möglich war. Ich will nämlich jetzt von den drei Zahlensystemen:
\[
(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r}),\quad
( \beta) = ( \beta_{p},  \beta_{q}, \dots  \beta_{r}),\quad
(\gamma) = (\gamma_{p}, \gamma_{q}, \dots \gamma_{r})
\]
das erste, wie bereits auf \Seite{200} oben erwähnt wurde, \so{die Ordnungszahl}, das zweite System \so{den Index} und das dritte \so{den Hauptlogarithmus} der $g$-adischen Zahl~$A$ nennen und ich will jetzt als \so{Logarithmus von~$A$} das aus diesen drei Systemen gebildete neue System:
\[
\tag*{(1)}
\lg A = ((\alpha), (\beta), (\gamma))
  = ((\alpha_{p}, \dots \alpha_{r}),
      (\beta_{p}, \dots  \beta_{r}),
     (\gamma_{p}, \dots \gamma_{r}))\ (g)
\]
bezeichnen. Auch hier will ich als \so{die Summe} und \so{die Differenz zweier Logarithmen} die Systeme:
\[
\Tag{(2)}
((\alpha), (\beta), (\gamma)) ± ((\alpha'), (\beta'), (\gamma'))
  = ((\alpha ± \alpha'), (\beta ± \beta'), (\gamma ± \gamma'))
\]
bezeichnen.

Eine Zahl~$A$ enthält stets und nur dann einen Teiler der Null, etwa~$O_{p}$, wenn das entsprechende Element~$\alpha_{p}$ ihrer Ordnungszahl gleich~$+\infty$ ist, während die zugehörigen Elemente $\beta_{p}$~und~$\gamma_{p}$ des Index und des Hauptlogarithmus beliebig sein können; denn dann sind ja in der $p$-Komponente $\frakA_{p} = \bar{p}^{\infty} w_{p} E_{p}$\; $w_{p}$~und~$E_{p}$ ganz beliebig. Abgesehen von diesem Falle gehört zu jeder Zahl~$A$ ein \emph{eindeutig} bestimmter Logarithmus \Pg{216} $((\alpha), (\beta), (\gamma))$, und umgekehrt entspricht jedem Logarithmus eine eindeutig bestimmte $g$-adische Zahl, \so{sein Numerus}.

Sind $A$ und $A'$ zwei beliebige $g$-adische Zahlen, und ist
\[
((\alpha), (\beta), (\gamma)) = \lg A,\quad
((\alpha'), (\beta'), (\gamma')) = \lg A',
\]
so bestehen für die Logarithmen ihres Produktes und ihres Quotienten, falls dieser existiert, die Gleichungen: {\small
\begin{align*}
\lg(AA')
  &= ((\alpha + \alpha'), (\beta + \beta'), (\gamma + \gamma'))
   = ((\alpha), (\beta), (\gamma)) + ((\alpha'), (\beta'), (\gamma')) \\
\lg \frac{A}{A'}
  &= ((\alpha - \alpha'), (\beta - \beta'), (\gamma - \gamma'))
   = ((\alpha), (\beta), (\gamma)) - ((\alpha'), (\beta'), (\gamma')),
\end{align*}
} \dh\ es gelten auch hier die Fundamentalformeln für das Rechnen mit Logarithmen:
\[
\Tag{(3)}
\begin{aligned}
       \lg (AA') &= \lg A + \lg A' \\
\lg \frac{A}{A'} &= \lg A - \lg A'.
\end{aligned}
\]
Die Richtigkeit dieser Gleichungen folgt sofort aus den Formeln~\Eq{(7^{a})}
\[
AA' = (GG')(ww')(EE'),\quad
\frac{A}{A'} = \frac{G}{G'}·\frac{w}{w'}·\frac{E}{E'},
\]
welche \aSeite{199} hergeleitet wurden.

Allein in dem Falle ist die Division durch $A'$ nicht möglich, wenn $A'$ gewisse Teiler der Null enthält, die nicht auch im Zähler~$A$ vorkommen. Allein dann besitzt die Ordnungszahl $(\alpha - \alpha')$ im Logarithmus von $\dfrac{A}{A'}$ gewisse Elemente, die $-\infty$ sind, denen also keine $g$-adische Zahl entspricht. Haben dagegen $A$~und~$A'$ beide etwa den Nullteiler~$O_{p}$, so ist das entsprechende Element $\alpha_{p} - \alpha'_{p}$ der Ordnungszahl $(\alpha - \alpha')$ gleich $\infty - \infty$, kann also jeden ganzzahligen Wert besitzen, und das Gleiche gilt von den Elementen $\beta_{p} - \beta'_{p}$ und $\gamma_{p} - \gamma'_{p}$, da in ihnen sowohl der Minuendus wie der Subtrahendus beliebig angenommen werden dürfen. Es geht also auch aus dem $\lg \dfrac{A}{A'}$ hervor, daß in diesem Falle der $p$-adische Wert von $\dfrac{A}{A'}$ eine ganz beliebige $p$-adische Zahl sein kann.

Im folgenden werde ich häufig das System $(\gamma) = (\gamma_{p}, \gamma_{q}, \dots \gamma_{r})$ durch die eine zugehörige Zahl \Pg{217}
\[
\gamma = \gamma_{p} + \gamma_{q} + \dots + \gamma_{r}
\]
ersetzen, so daß dann
\[
\Tag{(1^{a})}
\lg A = ((\alpha), (\beta), \gamma)
\]
wird.

Es sei ferner wieder $(\delta) = (\delta_{p}, \delta_{q}, \dots \delta_{r})$ der Teiler des Index~$(\beta)$, so daß
\[
(\beta) = (\delta)(\beta^{(0)})
\]
ist, wo $(\delta)$~einen Teiler der Periode $P = (p - 1, \dots r - 1)$ bzw.\ $= (2, \dots r - 1)$ bedeutet und $(\beta^{(0)})$ zu dem komplementären Periodenteiler~$(\delta')$ relativ prim ist. Ebenso sei
\[
\bar{g} = \bar{p}^{\bar{k}} \bar{q}^{\bar{l}} \dots \bar{r}^{\bar{m}} = |\gamma|
\]
der absolute Betrag des Hauptlogarithmus~$\gamma$, so daß:
\[
\gamma = \bar{g}·\gamma_{0}
\]
ist, wo $\gamma_{0}$~eine $g$-adische Einheit bedeutet und wo sicher $\bar{g} \lesssim g_{0}$ ist. Dann können wir also den Logarithmus einer $g$-adischen Zahl genau so wie denjenigen einer $p$-adischen Zahl in der Form:
\[
\lg A = ((\alpha), (\delta)(\beta^{(0)}), \bar{g}\gamma_{0})
\]
darstellen; und auch hier will ich das System~$(\delta)$ den \so{Indexteiler} und die Zahl~$\bar{g}$ den \so{Teiler des Hauptlogarithmus von~$A$} nennen.

\Sect{9-7}{\S~7.}{Untersuchung der Zahlen für einen beliebigen zusammengesetzten Modul~$g$.}{§ 7. Untersuchung der Zahlen für einen beliebigen zusammengesetzten Modul g.}

Ich wende die Ergebnisse des vorigen Abschnittes an auf die genauere Untersuchung der Zahlen~$A$ für eine beliebige zusammengesetzte Zahl
\[
g = p^{k} q^{l} \dots r^{m}
\]
als Modul. Auch hier kann ich wie \aSeite{168} Mitte von vornherein die zu \Pg{218} untersuchende Zahl als Einheit, ihre Ordnungszahl $(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ also gleich Null voraussetzen.

Jede $g$-adische Einheit ist nun eindeutig in der Form
\[
E = we^{\gamma} = w_{d} e^{\bar{g}\gamma_{0}}
\]
darstellbar, wo
\[
w = w_{d} = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}
\]
eine Einheitswurzel bedeutet, welche zum Exponenten~$d$ gehören möge, so daß also $w_{d}^{d}$ die kleinste Potenz von $w_{d}$ mit positivem Exponenten ist, welche gleich~$1$ wird; ferner möge
\[
\bar{g} = p^{\bar{k}} q^{\bar{l}} \dots r^{\bar{m}}
\]
den Teiler des Hauptlogarithmus von $E$ bedeuten, welcher stets ein Vielfaches von $g_{0}$ sein muß.

Ich untersuche jetzt alle diese Einheiten modulo~$g$ und nehme der Einfachheit wegen auch $g$ als ein Vielfaches der reduzierten Grundzahl~$g_{0}$ an, \dh\ ich setze voraus, daß, falls der Modul~$g$ gerade sein sollte, dieser mindestens durch $4$ teilbar ist. Die entsprechenden Resultate für einen Modul $g = 2q^{l} \dots r^{m}$ können leicht gesondert ausgesprochen werden.
\begin{Theorem}
Eine Einheit $E = we^{\gamma}$ ist stets und nur dann kongruent~$1$ modulo~$g$, \dh\ eine Haupteinheit modulo~$g$, wenn ihre Einheitswurzel~$w$ gleich Eins und ihr Hauptlogarithmus~$\gamma$ durch $g$ teilbar ist.
\end{Theorem}

Betrachtet man nämlich die Kongruenz:
\[
E = we^{\gamma} \equiv 1\ (\mod.~g)
\]
zuerst modulo~$g_{0}$ und beachtet, daß für diesen Modul $e^{\gamma} \equiv 1$ ist, so folgt als notwendige Bedingung $w \equiv 1\ (\mod.~g_{0})$ und sie ist nach \Seite{210} unten nur dann erfüllt, wenn $w = 1$ ist. Die dann übrigbleibende Kongruenz
\[
e^{\gamma} \equiv 1\ (\mod.~g)
\]
ist aber nach \Seite{207} oben allein dann erfüllt, wenn $\gamma$ durch $g$ teilbar ist; und damit ist unsere Behauptung bewiesen. \Pg{219}

Zwei Einheiten
\[
E = we^{\gamma} \quad
E' = w'e^{\gamma'}
\]
sind also dann und nur dann modulo~$g$ kongruent, wenn
\[
w = w' \quad\text{und}\quad \gamma \equiv \gamma'\ (\mod.~g)
\]
ist, wenn also ihre Einheitswurzeln gleich und ihre Hauptlogarithmen modulo~$g$ kongruent sind; denn allein dann ist ja ihr Quotient
\[
\frac{E}{E'} = \frac{w}{w'}\, e^{\gamma-\gamma'}
\]
modulo~$g$ kongruent~$1$. Also sind in der Form:
\[
E = w^{(r)} e^{g_{0}s}
\]
alle modulo~$g$ inkongruenten Einheiten enthalten, wenn $w$ alle $\phi(g_{0})$ Einheitswurzeln und $s$ alle $\dfrac{g}{g_{0}}$ Zahlen $0$,~$1$,~\dots~$\left(\dfrac{g}{g_{0}} - 1\right)$ durchläuft. Die Anzahl aller dieser inkongruenten Einheiten ist also gleich $\dfrac{g}{g_{0}} \phi(g_{0})$, \dh\ gleich~$\phi(g)$, wie eine leichte Rechnung zeigt.

Jede der $\phi(g)$ modulo~$g$ inkongruenten Einheiten:
\[
E = w_{d} e^{\bar{g} \gamma_{0}}
\]
gehört nun für diesen Modul zu einem Exponenten~$\delta$, und zwar ist dieser die kleinste positive Zahl, für welche:
\[
E^{\delta} = w_{d}^{\delta} e^{\bar{g} \delta \gamma_{0}} \equiv 1\ (\mod.~g)
\]
ist. Hiernach ist $\delta$ die kleinste positive Zahl, welche erstens selbst durch $d$ und für welche zweitens $\bar{g}\delta$ durch $g$ teilbar ist, \dh\ es ist
\[
\Tag{(1)}
\delta = \left[d, \frac{g}{\,\bar{g}\,}\right].
\]
Den größten Exponenten~$\bar{\delta}$, zu dem eine Einheit $E = we^{\gamma}$ überhaupt modulo~$g$ gehören kann, erhält man, wenn man für $w$~eine primitive Wurzel~$w_{\mu}$ wählt, welche zu dem höchsten Exponenten
\[
\mu = [p - 1, q - 1, \dots r - 1] \quad\text{bzw.}\quad [2, q - 1, \dots r - 1]
\]
\Pg{220} gehört, und wenn man zugleich den Teiler~$\bar{g}$ des Hauptlogarithmus möglichst klein, also gleich $g_{0}$ wählt, so daß also
\[
\Tag{(1^{a})}
\bar{\delta} = \left[\mu, \frac{g}{g_{0}}\right]
\]
wird. Alle anderen Exponenten $\delta = \left[d, \dfrac{g}{\,\bar{g}\,}\right]$ sind nämlich Teiler von~$\bar{\delta}$, weil nach \Seite{210}~\Eq{(7)} $d$~ein Teiler von $\mu$ und $\dfrac{g}{\,\bar{g}\,}$~ein Teiler von $\dfrac{g}{g_{0}}$ ist. Es ergibt sich also der Satz:
\begin{Theorem}
Jede Einheit gehört modulo~$g$ zu einem Exponenten~$\delta$, welche ihrerseits sämtlich Teiler des größten unter ihnen $\bar{\delta}$ sind. Jede Einheit genügt also modulo~$g$ der Kongruenz:
\[
\Tag{(2)}
x^{\bar{\delta}} \equiv 1\ (\mod.~g),
\]
wo $\bar{\delta} = \left[\mu, \dfrac{g}{g_{0}}\right]$ ist, und dies ist die Kongruenz niedrigsten Grades, der alle $\phi(g)$ Einheiten modulo~$g$ genügen.
\end{Theorem}

Am einfachsten können die modulo $g = p^{k} q^{l} \dots r^{m}$ inkongruenten Einheiten ohne jede Voraussetzung über $g$ mit Hilfe der primitiven Wurzeln modulo $p^{k}$,~$q^{l}$,~\dots~$r^{m}$ additiv oder multiplikativ dargestellt werden, welche wir \aSeite{173} in die Rechnung eingeführt haben. Jede Einheit~$E$ konnte eindeutig als Summe bzw.\ als Produkt ihrer Komponenten für den Bereich von $p$,~$q$,~\dots~$r$ in einer der Formen dargestellt werden:
\[
\Tag{(3)}
E = E_{p} + E_{q} + \dots + E_{r}\ (g) \quad
E = \frakE_{p} \frakE_{q} \dots \frakE_{r}\ (g),
\]
wo \zB\ $E_{p}$~und~$\frakE_{p}$ die eindeutig bestimmten $g$-adischen Zahlen waren, welche für den Bereich von $p$ gleich~$E$, für die Bereiche von $q$,~\dots~$r$ aber gleich Null bzw.\ gleich Eins sind. Betrachtet man nun diese Gleichungen als Kongruenzen modulo~$g$, so ergeben sich die Kongruenzen:
\[
E \equiv E_{p}^{(0)} + E_{q}^{(0)} + \dots + E_{r}^{(0)}\ (\mod.~g),\quad
E \equiv \frakE_{p}^{(0)} \frakE_{q}^{(0)} \dots \frakE_{r}^{(0)}\ (\mod.~g),
\]
wo \zB\ die ganzen rationalen Zahlen $E_{p}^{(0)}$ bzw.\ $\frakE_{p}^{(0)}$ die Anfangsglieder von $E_{p}$ und $\frakE_{p}$ sind, welche modulo~$p^{k}$ kongruent~$E$, dagegen modulo $q^{l}$,~\dots~$r^{m}$ kongruent Null bzw.\ kongruent Eins sind. Es sei nun $c_{p}$ bzw.\ $\frakc_{p}$ je eine rationale Zahl, welche für die als ungerade vorausgesetzte \Pg{221} Primzahlpotenz~$p^{k}$ als Modul eine primitive Wurzel, dagegen modulo $q^{l}$,~\dots~$r^{m}$ kongruent~$0$ bzw.\ kongruent Eins ist, und es mögen $c_{q}$ bzw.\ $\frakc_{q}$,~\dots~$c_{r}$ bzw.\ $\frakc_{r}$ die entsprechende Bedeutung für die ungeraden Primzahlpotenzen $q^{l}$,~\dots~$r^{m}$ haben. Ist dann $g = p^{k} \dots r^{m}$ ungerade, so ergeben sich für alle $\phi(g)$ modulo~$g$ inkongruenten Einheiten die beiden folgenden additiven und multiplikativen Darstellungen:
\[
\Tag{(4)}
\begin{aligned}
E \equiv c_{p}^{b_{p}} + c_{q}^{b_{q}} + \dots + c_{r}^{b_{r}}
  \equiv \frakc_{p}^{b_{p}} \frakc_{q}^{b_{q}} \dots \frakc_{r}^{b_{r}}\ (\mod.~g)& \\
\begin{Conditions}
(b_{p} = 0, 1, \dots \phi(p^{k}) - 1;\ \dots)
\end{Conditions}.&
\end{aligned}
\]

Sollte dagegen $g = 2^{k} q^{l} \dots r^{m}$ gerade sein, so konnten wir ja alle $\phi(2^{k}) = 2^{k-1}$ modulo~$2^{k}$ inkongruenten dyadischen Einheiten eindeutig in der Form darstellen
\[
(-1)^{\alpha} 5^{\beta}\quad
\begin{Conditions}
\left(
\begin{aligned}
\alpha &= 0, 1 \\
\beta  &= 0, 1, \dots \phi(2^{k-1}) - 1
\end{aligned}
\right)\end{Conditions}.
\]
Bezeichnen wir also hier durch $(\bar{-1})$~und~$\bar{5}$ bzw.\ durch $(\ubar{-1})$~und~$\ubar{5}$ zwei rationale Zahlen, welche modulo~$2^{k}$ kongruent $-1$~und~5, aber modulo $q^{l}$,~\dots~$r^{m}$ bzw.\ kongruent $0$~oder~$1$ sind, so ergibt sich hier die Darstellung:
\[
E \equiv (\bar{-1})^{\alpha} \bar{5}^{\beta} + c_{q}^{b_{q}} + \dots + c_{r}^{b_{r}}
  \equiv (\ubar{-1})^{\alpha} \ubar{5}^{\beta} \frakc_{q}^{b_{q}} \dots \frakc_{r}^{b_{r}}\ (\mod.~g).
\]
Hierbei ist zu bemerken, daß, falls $p^{k} =2 ^{1}$ ist, $\alpha = \beta = 0$, für $p^{k} = 2^{2}$ $\alpha = 0$,~$1$, aber $\beta = 0$ zu setzen ist.

Im folgenden wollen wir immer von der Darstellung~\Eq{(4)} der Einheiten modulo~$g$ ausgehen, aber dabei bemerken, daß falls $p$ gerade sein sollte, die Potenz~$c_{p}^{b_{p}}$ durch das Potenzprodukt $(\bar{-1})^{\alpha} \bar{5}^{\beta}$, also der Exponent~$b_{p}$ durch das Exponentensystem $(\alpha, \beta)$ zu ersetzen ist. Ich nenne nun das Exponentensystem $(b_{p}, b_{q}, \dots b_{r})$, durch das dann jede der $\phi(g)$ modulo~$g$ inkongruenten Einheiten~$E$ eindeutig bestimmt wird, \so{den Index von~$E$ modulo~$g$} und setze:
\[
\Ind E = (b_{p}, b_{q}, \dots b_{r})\ (\mod.~g),
\]
wo die einzelnen Exponenten $b_{p}$,~\dots~$b_{r}$ bzw.\ nur modulo $\phi(p^{k})$,~\dots~$\phi(r^{m})$ gerechnet werden oder wo wieder wie \aSeite{211} unten zwei Indizes $(b_{p}, \dots b_{r})$ und $(b'_{p}, \dots b'_{r})$ als gleich betrachtet werden, wenn ihre entsprechenden Elemente $b_{p}$~und~$b'_{p}$ modulo $\phi(p_{r}^{k})\Sic{70}$,~\dots\ $b_{r}$~und~$b'_{r}$ modulo $\phi(r^{m})$ kongruent sind. \Pg{222}

Speziell ist dann
\[
\Ind 1 = (0, 0, \dots 0),
\]
und es bestehen wieder die Gleichungen:
\begin{align*}
\Ind (EE') &= \Ind E + \Ind E' \\
\Ind \left(\frac{E}{E'}\right) &= \Ind E - \Ind E',
\end{align*}
wenn wieder die Summe und die Differenz zweier Indizes wie \aSeite{211}~\Eq{(13)} definiert werden.

Gehört $E$ modulo~$g$ zum Exponenten~$\delta$, so ist $\delta$ die kleinste positive Zahl, für welche $E^{\delta} \equiv 1\ (\mod.~g)$, wofür also
\[
\Ind (E^{\delta}) = (\delta b_{p}, \delta b_{q}, \dots \delta b_{r}) = (0, 0, \dots 0),
\]
\dh\ für ungerades~$g$:
\[
\delta b_{p} \equiv 0\ (\mod.~\phi(p^{k})),\ \dots\quad
\delta b_{r} \equiv 0\ (\mod.~\phi(r^{m})),
\]
für gerades $g$ aber:
\[
\delta\alpha \equiv 0\ (\mod.~2),\quad
\delta\beta  \equiv 0\ (\mod.~2^{k-2}),\ \dots\quad
\delta b_{r} \equiv \Sic{71}\ (\mod.~\phi(r^{m}))
\]
ist. Den größten Wert $\bar{\delta}$ von $\delta$ erhält man, wenn man alle Exponenten $b_{p}$,~\dots~$b_{r}$ teilerfremd bzw.\ zu $\phi(p^{k})$,~\dots~$\phi(r^{m})$ annimmt, wenn man also \zB\ speziell alle gleich~$1$ voraussetzt. Also gehören in den vier unterschiedenen Fällen:
\[
g = p^{k} q^{l} \dots r^{m},\quad
2^{k} q^{l} \dots r^{m},\quad
2^{2} q^{l} \dots r^{m},\quad
2q^{l} \dots r^{m}
\]
\zB\ die Einheiten:
\[
\Tag{(5)}
\bar{E} = \frakc_{p} \frakc_{q} \dots \frakc_{r},\quad
(\ubar{-1}) \ubar{5} \frakc_{q} \dots \frakc_{r},\quad
(\ubar{-1}) \frakc_{q} \dots \frakc_{r},\quad
\frakc_{q} \dots \frakc_{r}
\]
modulo~$g$ zum höchsten Exponenten~$\bar{\delta}$, wo $\bar{\delta}$~offenbar das kleinste gemeinsame Vielfache der Exponenten ist, zu denen die Komponenten von~$\bar{E}$ in~\Eq{(5)} gehören. In den vier unterschiedenen Fällen ist also
\[
\Tag{(6)}
\begin{alignedat}{2}
\bar{\delta} &=  &[\phi(p^{k}), \phi(q^{l}), \dots \phi(r^{m})]& \\
             &={}&[2, 2^{k-2}, \phi(q^{l}), \dots \phi(r^{m})]& \\
             &=  &[2, \phi(q^{l}), \dots \phi(r^{m})]&          \\
             &=  &[\phi(q^{l}), \dots \phi(r^{m})]&.
\end{alignedat}
\]
\Pg{223} Hieraus folgt zunächst, daß dieser höchste Exponent~$\bar{\delta}$ ein Teiler von $\phi(g)$ ist; denn in allen vier soeben unterschiedenen Fällen ist ja das Produkt der in der eckigen Klammer stehenden Zahlen genau gleich $\phi(g)$ und dieses ist ja stets durch das kleinste gemeinsame Vielfache derselben teilbar.

Nur in dem Falle ist nun das kleinste gemeinsame Vielfache~$\bar{\delta}$ der in den eckigen Klammern stehenden Zahlen \emph{gleich} ihrem Produkte~$\phi(g)$, wenn alle jene Zahlen teilerfremd sind. Allein in diesem Falle sind also die $\phi(g)$ Potenzen
\[
1,\ \bar{E},\ \bar{E}^{2},\ \dots\ \bar{E}^{\phi(g)-1}
\]
modulo~$g$ inkongruent; für diese Moduln~$g$ allein sind also alle Einheiten modulo~$g$ als Potenzen einer einzigen primitiven Einheit darstellbar. Dies ist, wie schon früher bewiesen worden war, sicher der Fall, falls $g = 2$, $4$,~$p^{k}$ ist, wenn $p$ irgendeine ungerade Primzahl bedeutet. Enthält nun im ersten der vier in~\Eq{(6)} unterschiedenen Fälle $g$ auch nur zwei ungerade Primfaktoren $p$~und~$q$, so sind $\phi(p^{k}) = (p - 1) p^{k-1}$ und $\phi(q^{l}) = (q - 1) q^{l-1}$ sicher nicht teilerfremd, da sie beide durch $2$ teilbar sind. Im zweiten Falle haben, da $k \geqq 3$ ist, die beiden ersten Elemente $2$~und~$2^{k-2}$ den gemeinsamen Teiler~$2$; dasselbe gilt im dritten Falle für $2$~und~$\phi(q^{l})$; nur dann, wenn $g = 2^{2}$ ist, ist also hier die Bedingung für die Existenz einer solchen primitiven Wurzel erfüllt. Ebenso ist im vierten Falle $g = 2q^{l} \dots r^{m}$ diese Bedingung dann und nur dann erfüllt, wenn $g$ außer $2$ keinen oder nur einen ungeraden Primfaktor enthält. So ergibt sich jetzt also der allgemeine Satz:
\begin{Theorem}
Alle modulo $g$ inkongruenten Einheiten lassen sich dann und nur dann für diesen Modul als Potenzen einer primitiven Einheit darstellen, wenn
\[
g = 2,\ 4,\ p^{k} \quad\text{oder}\quad 2p^{k}
\]
ist, wo $p$~eine ungerade Primzahl bedeutet.
\end{Theorem}

\Sect{9-8}{\S~8.}{Der Wilsonsche Satz für einen beliebigen Modul~$g$. --- Die Auflösung der allgemeinen linearen Kongruenz modulo~$g$.}{§ 8. Der Wilsonsche Satz für einen beliebigen Modul g. — Die Auflösung der allgemeinen linearen Kongruenz modulo g.}

Als erste Anwendung beweise ich jetzt den Wilsonschen Satz für eine beliebige zusammengesetzte Zahl \Pg{224}
\[
g = p^{k} q^{l} \dots r^{m} \quad\text{bezw.}\quad
g = 2^{k} q^{l} \dots r^{m},
\]
und zwar kann ich voraussetzen, daß $g$ mindestens zwei verschiedene Primfaktoren $p$,~$q$ bzw.\ $2$,~$q$ enthält, da der Fall einer einzigen Primzahlpotenz bereits vorher vollständig behandelt worden ist. Dann kann der Wilsonsche Satz folgendermaßen ausgepsochen\Sic{72} werden:
\begin{Theorem}
Das Produkt aller $\phi(g)$ modulo~$g$ inkongruenten Einheiten ist modulo~$g$ stets kongruent~$+1$; nur dann ist es kongruent~$-1$, wenn $g = 2q^{l}$ das Doppelte einer ungeraden Primzahlpotenz ist.
\end{Theorem}

Denkt man sich jede der modulo~$g$ inkongruenten Einheiten in der multiplikativen Normalform dargestellt:
\[
E = \frakE_{p} \frakE_{q} \dots \frakE_{r},
\]
so durchläuft \zB\ der Wert von $\frakE_{p}$ modulo~$p^{k}$ ein vollständiges System inkongruenter Einheiten usw.; bildet man ferner das über alle $\phi(g)$ inkongruenten Einheiten~$E$ erstreckte Produkt, so kommt jede Komponente~$\frakE_{p}$ so oft vor, als es modulo $P = q^{l} \dots r^{m}$ inkongruente Produkte $E_{q}\Sic{73}$,~\dots~$E_{r}\Sic{74}$ gibt, \dh\ jedes $E_{p}\Sic{75}$ kommt genau $\phi(P)$ mal in jenem Produkte vor. Hieraus ergibt sich für das Produkt aller Einheiten~$E$ die folgende Darstellung:
\[
\prod E = (\prod \frakE_{p})^{\phi(P)}·(\prod \frakE_{q})^{\phi(Q)} \dots (\prod \frakE_{r})^{\phi(R)},
\]
wenn wieder $P$,~$Q$,~\dots~$R$ die zu $p^{k}$,~$q^{l}$,~\dots~$r^{m}$ komplementären Faktoren von $g$ sind. Nach dem \aSeite{181}~ff.\ bewiesenen Satze ist aber jedes der rechts stehenden Partialprodukte $\prod\frakE_{p}$,~\dots\ modulo $p^{k}$,~\dots\ kongruent~$-1$, und jeder der Exponenten, \zB~$\phi(P)$, ist nach \Seite{98} Mitte gerade, außer wenn $P = 2$, wenn also $g = 2q^{l}$ ist; und da hier $\prod \frakE_{q} \equiv -1$ ist, so ergibt sich in der Tat die Richtigkeit des oben aufgestellten Satzes. Zusammenfassend können wir also den allgemeinen Wilsonschen Satz in der folgenden Form aussprechen:
\begin{Theorem}
Das Produkt aller $\phi(g)$ modulo~$g$ inkongruenten Einheiten ist modulo~$g$ stets kongruent~$±1$, und zwar ist es allein in den Fällen kongruent~$-1$, wenn
\[
g = 4,\ p^{k},\ 2p^{k}
\]
ist, in allen anderen Fällen aber kongruent~$+1$.
\end{Theorem}

\Pg{225} Nur kurz möchte ich die Ausdehnung des \aSeite{181} für eine Primzahlpotenz~$p^{k}$ geführten direkten Beweises des Wilsonschen Satzes auf den Fall eines beliebigen zusammengesetzten Moduls angeben, um einen interessanten Satz zu beweisen, der die Verallgemeinerung desjenigen \aSeite{183} ist. Denken wir uns wieder die $\phi(g)$ modulo~$g$ inkongruenten Einheiten in der Form gegeben:
\[
E_{rs} = w_{r} e^{g_{0}s},
\]
wo $w_{r}$ diejenige eindeutig bestimmte Einheitswurzel sein soll, welche kongruent~$r$ modulo~$g_{0}$ ist, so sind für ein festes $r$ die Einheiten~$E_{rs}$ für $s = 0$, $1$,~\dots~$\left(\dfrac{g}{g_{0}} - 1\right)$ alle und nur diejenigen modulo~$g$ inkongruenten Einheiten, welche modulo~$g_{0}$ kongruent~$r$, welche also in der arithmetischen Reihe $r + g_{0}h$ enthalten sind. Das Produkt dieser $\dfrac{g}{g_{0}}$ Einheiten wird also:
\[
\Tag{(1)}
\prod_{s=0}^{\efrac{g}{g_{0}}-1}E_{rs}
  = w_{r}^{\efrac{g}{g_{0}}} e^{g_{0}\left(1+2+\dots+\left(\efrac{g}{g_{0}}-1\right)\right)}
  = w_{r}^{\efrac{g}{g_{0}}} e^{g·\efrac{1}{2}\left(\efrac{g}{g_{0}}-1\right)}.
\]
Ist nun $\dfrac{g}{g_{0}}$ ungerade, also $g$ höchstens durch $4$ teilbar, so ist $\dfrac{1}{2} \left(\dfrac{g}{g_{0}} - 1\right)$ ganz, also der Exponentialfaktor kongruent~$1$ modulo~$g$. Ist dagegen $\dfrac{g}{g_{0}}$ gerade, also $g$ mindestens durch $8$ teilbar, so ist der Exponent von $e$ nur durch $\dfrac{g}{2}$ teilbar, also der Eponentialfaktor\Sic{76} nur kongruent~$1$ modulo~$\dfrac{g}{2}$. Also ergibt sich der Satz:
\begin{Theorem}
Das Produkt aller modulo~$g$ inkongruenten Einheiten, welche in einer arithmetischen Reihe der Form $r + g_{0}h$ enthalten sind, ist stets kongruent der $\left(\dfrac{g}{g_{0}}\right)$-ten Potenz der zugehörigen Einheitswurzel~$w_{r}$ für den Modul~$g$ oder den Modul~$\dfrac{g}{2}$, je nachdem $g$ höchstens durch $4$ oder mindestens durch $8$ teilbar ist.
\end{Theorem}

Multipliziert man noch \Eq{(1)} über alle $\phi(g_{0})$ Werte von~$r$, so erhält man wieder den Wilsonschen Satz. \Pg{226}

Als Abschluß dieser Untersuchungen werde jetzt die Auflösung der allgemeinen linearen ganzzahligen Kongruenz für eine beliebige zusammengesetzte Zahl $g = p^{k} q^{l} \dots r^{m}$ als Modul auf den schon \aSeite{183} behandelten Fall reduziert, daß dieser Modul eine Primzahlpotenz ist. Hier gilt, wie jetzt bewiesen werden soll, der folgende einfache Satz:
\begin{Theorem}
Die ganzzahlige Kongruenz:
\[
\Tag{(2)}
AX \equiv A'\ (\mod.~g)
\]
besitzt stets und nur dann eine ganzzahlige Lösung, wenn $A'$ durch den größten gemeinsamen Teiler:
\[
\Tag{(3)}
d = (A, g) = p^{k_{0}} q^{l_{0}} \dots r^{m_{0}}
\]
von $A$~und~$g$ ebenfalls teilbar ist, und in diesem Falle ist die Anzahl aller modulo~$g$ inkongruenten ganzzahligen Lösungen dieser Kongruenz genau gleich~$d$.
\end{Theorem}

Schreibt man nämlich die Zahlen $A$,~$A'$ und~$X$ modulo~$g$ in ihrer multiplikativen Normalform, so geht die vorgelegte Kongruenz in die folgende über:
\[
(\frakA_{p} X_{p}) (\frakA_{q} X_{q}) \dots (\frakA_{r} X_{r})
  \equiv \frakA'_{p} \frakA'_{q} \dots \frakA'_{r}\ (\mod.~g),
\]
welche dann und nur dann erfüllt ist, wenn die Kongruenzen
\[
\Tag{(4)}
\frakA_{p} X_{p} \equiv \frakA'_{p}\ (\mod.~p^{k}),\ \dots\quad
\frakA_{r} X_{r} \equiv \frakA'_{r}\ (\mod.~r^{m})
\]
jede für sich bestehen, und aus jedem Lösungssystem derselben ergibt sich dann je eine eindeutig bestimmte Lösung der vorgelegten Kongruenz. Nun bewies ich aber \aaO, daß \zB\ die erste der Kongruenzen~\Eq{(4)} dann und nur dann eine ganzzahlige Lösung hat, wenn $\frakA'_{p}$ durch den größten gemeinsamen Teiler von $(\frakA_{p}, p^{k}) = d_{p}$ teilbar ist, und daß dann die Anzahl aller inkongruenten Lösungen gleich $d_{p}$ ist, und das entsprechende gilt für die anderen Kongruenzen in~\Eq{(4)}. Ferner ist offenbar
\[
(\frakA_{p}, p^{k}) = (A, p^{k}) = p^{k_{0}},
\]
wo $p^{k_{0}}$ die in $d = (A, g) = (A, p^{k} q^{l} \dots r^{m})$ enthaltene Potenz von $p$ bedeutet usw. Also besitzt die Kongruenz~\Eq{(2)} überhaupt nur dann eine \Pg{227} ganzzahlige Lösung, wenn $\frakA'_{p}$~durch~$p^{k_{0}}$, $\frakA'_{q}$~durch $q^{l_{0}}$,~\dots\ $\frakA'_{r}$~durch~$r^{m_{0}}$, wenn also $A'$~durch~$d$ teilbar ist. Ist dies der Fall, so ist die Anzahl aller modulo $p^{k}$,~$q^{l}$,~\dots~$r^{m}$ inkongruenten Systeme von Lösungen $X_{p}$,~\dots~$X_{r}$ in~\Eq{(4)} gleich $p^{k_{0}} q^{l_{0}} \dots r^{m_{0}} = d$, und somit besitzt in der Tat die Kongruenz~\Eq{(2)} genau $d$~inkongruente Lösungen, unsere Behauptung ist also vollständig bewiesen.

\setcounter{footnote}{0}\PaperStart{12}{Zehntes Kapitel. Die Auflösung der reinen Gleichungen und der reinen Kongruenzen. Die quadratischen Gleichungen und Kongruenzen.}
\PartTitle{\Pg{228}Zehntes Kapitel.}{Die Auflösung der reinen Gleichungen und der reinen Kongruenzen. Die quadratischen Gleichungen und Kongruenzen.}
\Sect{10-1}{\S~1.}{Die Auflösung der reinen Gleichungen im Ringe der $g$-adischen Zahlen.}{§ 1. Die Auflösung der reinen Gleichungen im Ringe der g-adischen Zahlen.}

Ich wende mich nun zur Untersuchung der Frage, wann eine beliebige reine Gleichung
\[
\Tag{(1)}
x^{\mu} = A\ (g)
\]
im Bereiche der $g$-adischen Zahlen Wurzeln besitzt, und, falls dies der Fall sein sollte, wie groß die Anzahl dieser Wurzeln ist. Wir setzen dabei zunächst voraus, daß $A$ keinen Nullteiler enthält.

Die zweite Frage kann nun zunächst sehr leicht vollständig gelöst werden: Hat nämlich die Gleichung~\Eq{(1)} überhaupt \emph{eine} Lösung~$x_{0}$, so daß also:
\[
\Tag{(1^{a})}
x_{0}^{\mu} = A\ (g)
\]
ist, und ist $x$ irgendeine andere Lösung derselben Gleichung, so enthalten beide ebenfalls keinen Teiler der Null, und für ihren Quotienten $\left(\dfrac{x}{x_{0}}\right) = w$ erhalten wir aus \Eq{(1)}~und~\Eq{(1^{a})} die Gleichung:
\[
\Tag{(1^{b})}
\left(\frac{x}{x_{0}}\right)^{\mu} = w^{\mu} = 1\ (g).
\]
Jede Lösung unserer Gleichung hängt also mit irgendeiner unter ihnen durch eine Gleichung
\[
\Tag{(1^{c})}
x = x_{0} w\ (g)
\]
\Pg{229} zusammen, in der $w$ eine \Ord{$\mu$}{-te} Einheitswurzel ist, und umgekehrt ist jede solche Zahl~\Eq{(1^{c})} auch wirklich eine Lösung von~\Eq{(1)}.

Wir haben also nur die Anzahl aller \Ord{$\mu$}{-ten} Einheitswurzeln
\[
\Tag{(2)}
w = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}\ (g)
\]
im Ringe~$R(g)$ zu bestimmen. Eine solche Zahl genügt nun stets und nur dann der Gleichung $w^{\mu} = 1$, wenn
\[
\mu \Ind w = \mu(\beta_{p}, \beta_{q}, \dots \beta_{r}) = 0,
\]
wenn also
\[
\Tag{(2^{a})}
(\mu)(\beta) \equiv 0\ (\mod.~(P))
\]
ist, wo $(\mu) = (\mu, \mu, \dots \mu)$ das zu $\mu$ gehörige Indexsystem und $(P) = (p - 1, \dots r - 1)$ bzw.\ $(2, \dots r - 1)$ die Periode für die Indexsysteme ist. Ist nun
\[
\Tag{(3)}
(\mu) = (\delta)(\mu^{(0)}),
\]
ist also $(\delta)$ der Indexteiler von~$(\mu)$, so daß
\[
(\delta) = ((\mu), (P)) = ((\mu, p - 1), (\mu, q - 1), \dots (\mu, r - 1))
\]
ist, und bedeutet $(\delta')$ den komplementären Teiler zu~$(\delta)$, für den also $(P) = (\delta) (\delta')$ ist, dann folgt aus~\Eq{(2^{a})}
\[
(\delta)(\mu^{(0)})(\beta) \equiv 0\ (\mod.~(\delta)(\delta')),
\]
also, da $(\mu^{(0)})$ zu $(\delta')$ teilerfremd ist:
\[
(\beta) \equiv 0\ (\mod.~(\delta')),
\]
\dh\ es muß
\[
\Tag{(4)}
(\beta) = (\delta')(\beta^{(0)})
\]
sein, wo das System $(\beta^{(0)}) = (\beta_{p}^{(0)}, \beta_{q}^{(0)}, \dots \beta_{r}^{(0)})$ ganz beliebig angenommen werden kann. Ist umgekehrt das Indexsystem~$(\beta)$ durch $(\delta')$ teilbar, so ist in der Tat:
\[
(\mu)(\beta) = (\delta)(\delta')(\mu^{(0)})(\beta^{(0)})
\]
durch $(P) = (\delta)(\delta')$ teilbar, also die Zahl~$w$ in~\Eq{(2)} eine \Ord{$\mu$}{-te} Einheitswurzel. Man erhält also alle verschiedenen, \dh\ modulo $(P) = (\delta)(\delta')$ inkongruenten \Ord{$\mu$}{-ten} Einheitswurzeln, wenn man in dem Indexsystem \Pg{230}
\[
(\delta')(\beta^{(0)})
  = (\delta'_{p} \beta^{(0)}_{p}, \dots \delta'_{r} \beta^{(0)}_{r})
\]
die Elemente von $(\beta^{(0)})$ ein vollständiges Restsystem modulo~$(\delta)$ durchlaufen läßt; denn dann durchlaufen die Elemente von $(\delta')(\beta^{(0)})$ alle modulo $(P) = (\delta') (\delta)$ inkongruenten durch $(\delta')$ teilbaren Indizes. Also ist die Anzahl aller verschiedenen \Ord{$\mu$}{-ten} Einheitswurzeln gleich
\[
\Tag{(5)}
n((\delta)) = \delta_{p}·\delta_{q} \dots \delta_{r} = \prod (\mu, p - 1),
\]
wenn hier wie stets im Folgenden~$n((\delta))$ das Produkt aller Elemente eines Systems~$(\delta)$ bedeuten.\Sic{77} Wir erhalten also den folgenden Satz:
\begin{Theorem}
Die Anzahl aller $g$-adischen Wurzeln der Gleichung
\[
x^{\mu} = A\ (g)
\]
ist entweder gleich Null oder gleich
\[
\Tag{(5)}
n((\mu), (P)) = \prod_{p/g} (\mu, p - 1).
\]
wo das Produkt über alle verschiedenen Primteiler von $g$ zu erstrecken ist. Alle Wurzeln dieser Gleichung gehen aus einer von ihnen durch Multiplikation mit einer \Ord{$\mu$}{-ten} Einheitswurzel hervor.
\end{Theorem}
Es ist hierbei zu bemerken, daß, falls $g$ den Primfaktor~$2$ enthält, im ersten Faktor des obigen Produktes~\Eq{(5)} $p - 1$ durch $2$ zu ersetzen ist.

Ich untersuche nun, wann die Gleichung~\Eq{(1)} überhaupt eine $g$-adische Wurzel~$x$ besitzt. Ist $(\xi)$ die Ordnungszahl, $(\eta)$~der Index, $\zeta$~der Hauptlogarithmus von~$x$, ist also
\[
\lg x = ((\xi), (\eta), \zeta),
\]
so folgt aus jener Gleichung, daß
\[
\mu \lg x = (\mu·(\xi), \mu·(\eta), \mu·\zeta) = \lg A
\]
sein muß. Ist also:
\[
\lg A = ((\alpha), (\beta), \gamma)
\]
der Logarithmus von~$A$, so besitzt die Gleichung~\Eq{(1)} stets und nur dann eine Lösung, wenn man Systeme $(\xi)$,~$(\eta)$ und einen Hauptlogarithmus~$\zeta$ so bestimmen kann, daß die drei Gleichungen \Pg{231}
\[
\Tag{(6)}
\mu·(\xi) = (\alpha),\quad
\mu·(\eta) = (\beta),\quad
\mu·\zeta = \gamma
\]
erfüllt sind.

Aus der ersten Gleichung bestimmt sich das System~$(\xi)$ von $x$ eindeutig durch die Gleichung:
\[
\Tag{(7)}
(\xi) = \left(\frac{\alpha}{\mu}\right)
\]
und sie liefert dann und nur dann ein eindeutig bestimmtes ganzzahliges System, wenn $\left(\dfrac{\alpha}{\mu}\right)$ ganz,
\begin{Theorem}[\noindent]
wenn also in $(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ alle Exponenten durch $\mu$ teilbar sind.
\end{Theorem}

Um zunächst die dritte Gleichung~\Eq{(6)} aufzulösen, seien:
\[
\mu = g_{\mu}·\epsilon_{\mu},\quad
\gamma = g_{\gamma}·\epsilon_{\gamma},
\]
wo
\[
g_{\mu}    = |\mu|    = \bar{p}^{k_{\mu}}    \bar{q}^{l_{\mu}}    \dots \bar{r}^{m_{\mu}},\quad
g_{\gamma} = |\gamma| = \bar{p}^{k_{\gamma}} \bar{q}^{l_{\gamma}} \dots \bar{r}^{m_{\gamma}},
\]
die absoluten Beträge von $\mu$~und~$\gamma$, also $\epsilon_{\mu}$~und~$\epsilon_{\gamma}$\; $g$-adische Einheiten sind. Dann liefert die Auflösung
\[
\Tag{(7^{a})}
\zeta = \frac{\gamma}{\mu}
  = \frac{g_{\gamma}}{g_{\mu}}·\frac{\epsilon_{\gamma}}{\epsilon_{\mu}}
  = \frac{g_{\gamma}}{g_{\mu}} \epsilon
\]
dieser dritten Gleichung nur dann einen Hauptlogarithmus, wenn der absolute Betrag $\dfrac{g_{\gamma}}{g_{\mu}}$ von $\zeta$ mindestens durch~$g_{0}$,
\begin{Theorem}[\noindent]
wenn also $\gamma$ mindestens durch $|\mu g_{0}|$ teilbar ist,
\end{Theorem}
wo $g_{0} = pq \dots r$ bzw.\ $4q \dots r$ wieder die reduzierte Grundzahl bedeutet. Ist das der Fall, so ist auch der Hauptlogarithmus $\zeta = \dfrac{\gamma}{\mu}$ eindeutig bestimmt.

Endlich besitzt die zweite Gleichung~\Eq{(6)} stets und nur dann mindestens eine Lösung~$(\eta)$, wenn diese die Systemgleichung
\[
(\mu)(\eta) = (\beta)
\]
\Pg{232} erfüllt, oder wegen der \aSeite{211} gegebenen Definition der Gleichheit zweier Indexsysteme, wenn dieselbe der Kongruenz:
\[
\Tag{(8)}
(\mu)(\eta) \equiv (\beta)\ (\mod.~(P))
\]
genügt, wo wieder $(P) = (p - 1, \dots r - 1)$ bzw.\ $(2, \dots r - 1)$ die Indexperiode bedeutet. Diese Kongruenz für jene Systeme vertritt dann einfach die entsprechenden gewöhnlichen Kongruenzen:
\[
\mu \eta_{p} \equiv \beta_{p}\ (\mod.~(p - 1)),\ \dots\quad
\mu \eta_{r} \equiv \beta_{r}\ (\mod.~(r - 1)),
\]
von denen sie nur eine Zusammenfassung ist.

Es sei nun wieder $(\delta)$ der Teiler des zum Exponenten~$\mu$ gehörigen Indexsystemes~$(\mu)$, so daß also:
\[
\Tag{(9)}
(\delta) = ((\mu), (P)) = ((\mu, p - 1), (\mu, q - 1), \dots (\mu, r - 1))
\]
ist, und $(\delta')$ der zu $(\delta)$ komplementäre Divisor der Periode; dann ist
\[
\Tag{(10)}
(\mu) = (\delta)(\mu^{(0)})\quad (P) = (\delta)(\delta'),
\]
und das System~$(\mu^{(0)})$ ist zu $(\delta')$ teilerfremd. Schreibt man dann die Kongruenz~\Eq{(8)} in der Form:
\[
(\delta) (\mu^{(0)}) (\eta) \equiv (\beta)\ (\mod.~(\delta)(\delta')),
\]
so erkennt man, daß diese nur dann erfüllt sein kann, wenn:
\[
(\beta) = (\delta) (\beta^{(0)})
\]
ebenfalls durch $(\delta)$ teilbar ist. Ist dies der Fall, so geht unsere Kongruenz in die einfachere:
\[
\Tag{(11)}
(\mu^{(0)}) (\eta) \equiv (\beta^{(0)})\ (\mod.~(\delta'))
\]
über, und diese besitzt, da $(\mu^{(0)})$ modulo~$(\delta')$ ein Einheitssystem ist, die modulo~$(\delta')$ eindeutig bestimmte Lösung:
\[
\Tag{(11^{a})}
(\eta_{0}) \equiv \left(\frac{\beta^{(0)}}{\mu^{(0)}}\right)\ (\mod.~(\delta')).
\]
Dieses ganzzahlige System genügt der Kongruenz~\Eq{(11)} und ist mithin \emph{eine} Lösung der Kongruenz~\Eq{(11)}\Sic{78}. Ist $(\eta)$ irgendeine andere Lösung derselben, so ergibt sich aus den beiden Kongruenzen:
\[
(\mu) (\eta) \equiv (\beta)\quad (\mu) (\eta_{0}) \equiv (\beta)\ (\mod.~(P))
\]
\Pg{233} für die Differenz
\[
(\bar{\beta}) = (\eta - \eta_{0})
\]
jener beiden Systeme die Kongruenz
\[
\Tag{(12)}
(\mu) (\bar{\beta}) \equiv 0\ (\mod.~(P)).
\]
Dies ist aber genau diejenige Kongruenz~\Eq{(2^{a})}, deren vollständige Auflösung uns die Indexsysteme~$(\bar{\beta})$ aller \Ord{$\mu$}{-ten} Einheitswurzeln $w$ lieferte. Besitzt also die Gleichung~\Eq{(1)} überhaupt eine Wurzel~$x_{0}$, für welche
\[
\Tag{(13)}
\lg x_{0} = ((\xi), (\eta_{0}), \zeta)
\]
ist, so wird der Logarithmus jeder anderen Lösung~$x$ durch die Gleichung:
\begin{align*}
\Tag{(13^{a})}
\lg x
  &= ((\xi), (\eta_{0} + \bar{\beta}), \zeta)
   = ((\xi), (\eta_{0}), \zeta) + ((0), (\bar{\beta}), 0) \\
  &= \lg x_{0} + \lg w = \lg (wx_{0})
\end{align*}
gegeben, in welcher $w$ wiederum eine der $n((\delta))$ verschiedenen \Ord{$\mu$}{-ten} Einheitswurzeln ist; aus dieser Gleichung folgt endlich durch Übergang zum Numerus, genau wie in~\Eq{(1^{c})},
\[
\Tag{(14)}
x = x_{0}w.
\]
Fassen wir alle Ergebnisse zusammen, so ergibt sich der folgende Satz, durch den die Frage nach den Wurzeln von beliebigen reinen Gleichungen vollständig gelöst wird:
\begin{Theorem}
Die Gleichung
\[
x^{\mu} = A\ (g)
\]
besitzt im Ringe der $g$-adischen Zahlen stets und nur dann eine Wurzel, wenn
\begin{Enum}
\Item{1)} die Ordnungszahl~$(\alpha)$ von $A$ durch~$\mu$,

\Item{2)} ihr Index~$(\beta)$ durch den Indexteiler~$(\delta)$ des Index~$(\mu)$,

\Item{3)} ihr Hauptlogarithmus~$\gamma$ durch das Produkt $g_{0} |\mu|$ teilbar ist.
\end{Enum}
Sind diese drei Bedingungen erfüllt, so besitzt diese Gleichung genau $n((\delta))$ Wurzeln, welche sich nur um \Ord{$\mu$}{-te} Einheitswurzeln unterscheiden.
\end{Theorem}

\Pg{234} Der zweiten auf den Index von $A$ bezüglichen Bedingung kann eine andere einfache Form auf Grund des folgenden Satzes gegeben werden:
\begin{Theorem}
Der Index~$(\beta)$ ist stets und nur dann durch den Indexteiler~$(\delta)$ des Index~$(\mu)$ teilbar, wenn für dessen komplementären Teiler~$(\delta')$ die Indexgleichung:
\[
\Tag{(15)}
(\delta') (\beta) = 0
\]
erfüllt ist.
\end{Theorem}
In der Tat folgt ja aus der Kongruenz:
\[
\Tag{(16)}
(\beta) \equiv 0\ (\mod.~(\delta))
\]
durch Multiplikation mit dem System~$(\delta')$
\[
\Tag{(16^{a})}
(\delta') (\beta) \equiv 0\ (\mod.~(P)),
\]
da $(\delta) (\delta') = (P)$ ist, und daraus also die Gleichung~\Eq{(15)}; und umgekehrt ergibt sich aus dem Bestehen der zweiten Kongruenz~\Eq{(16^{a})} die Richtigkeit der ersten~\Eq{(16)}.

\Sect{10-2}{\S~2.}{Die Auflösung der reinen Gleichungen im Körper der $p$-adischen Zahlen.}{§ 2. Die Auflösung der reinen Gleichungen im Körper der p-adischen Zahlen.}

Ich spezialisiere das soeben gewonnene allgemeinste Resultat zunächst für den Fall, daß die Grundzahl eine \emph{ungerade} Primzahl ist. Dann kann dasselbe in dem folgenden Satze ausgesprochen werden:
\begin{Theorem}
Die Gleichung
\[
x^{\mu} = A = p^{\alpha} w^{\beta} e^{\gamma}\ (p)
\]
besitzt im Körper der $p$-adischen Zahlen dann und nur dann mindestens eine Wurzel, wenn
\begin{Enum}
\Item{1)} die Ordnungszahl~$\alpha$ ein Vielfaches von $\mu$ ist,

\Item{2)} der Index~$\beta$ durch den größten gemeinsamen Teiler~$\delta$ von $\mu$ und $p - 1$ teilbar, oder, was dasselbe ist, wenn $\beta·\dfrac{p - 1}{\delta}$ durch $p - 1$ teilbar ist. \Pg{235}

\Item{3)} der Hauptlogarithmus~$\gamma$ mindestens durch $p^{m+1}$ teilbar ist, wenn $p^{m}$ die in $\mu$ enthaltene Potenz von $p$ bedeutet.
\end{Enum}

Sind diese drei Bedingungen erfüllt, und ist
\[
x_{0} = p^{\efrac{\alpha}{\mu}}·w^{\efrac{\beta}{\mu}}·e^{\efrac{\gamma}{\mu}}\ (p)
\]
eine Wurzel der obigen Gleichung, so hat dieselbe genau $\delta$ verschiedene $p$-adische Wurzeln, und zwar sind diese gleich
\[
x_{0},\quad
w_{\delta} x_{0},\quad
w_{\delta}^{2} x_{0},\ \dots\quad
w_{\delta}^{\delta-1} x_{0} ,
\]
wenn $w_{\delta}$ eine primitive \Ord{$\delta$}{-te} Einheitswurzel bedeutet.
\end{Theorem}

Für den Bereich der dyadischen Zahlen ergibt sich das folgende Resultat:
\begin{Theorem}
Die Gleichung:
\[
x^{\mu} = 2^{\alpha} (-1)^{\beta} e^{\gamma}\ (2)
\]
besitzt im Körper der dyadischen Zahlen stets und nur dann wenigstens eine Lösung, wenn
\begin{Enum}
\Item{1)} die Ordnungszahl~$\alpha$ durch $\mu$ teilbar ist,

\Item{2)} der Index~$\beta$ durch $\delta = (\mu, 2)$ teilbar, \dh\ wenn für ein gerades $\mu$\; $\beta = 0$ ist,

\Item{3)} $\gamma$ mindestens durch $2^{m+2}$ teilbar ist, falls wieder $m$ die Ordnungszahl von $\mu$ bedeutet.
\end{Enum}
Sind diese Bedingungen erfüllt, so hat die obige Gleichung eine Wurzel~$x_{0}$ oder zwei Wurzeln~$±x_{0}$, jenachdem $\mu$ ungerade oder gerade ist.
\end{Theorem}
Ist speziell $A = 0$, so besitzt in den beiden hier betrachteten Fällen die Gleichung $x^{\mu} = 0\ (p)$ nur die eine, aber $\mu$-fache Wurzel $x = 0\ (p)$.

Natürlich kann man auch umgekehrt die allgemeine Lösung der Gleichung
\[
\Tag{(1)}
x^{\mu} = A\ (g)
\]
im Ringe~$R(g)$ aus den soeben abgeleiteten Sätzen für die zugehörigen Körper $K(p)$,~\dots~$K(r)$ ableiten. Denn die Anwendung der \aSeite{209} bewiesenen allgemeinen Theoreme auf die vorliegende Gleichung~\Eq{(1)} ergibt sofort den Satz: \Pg{236}
\begin{Theorem}
Die Gleichung~\Eq{(1)} besitzt für den Bereich der zusammengesetzten Zahl~$g$ stets und nur dann überhaupt eine Wurzel, wenn dieselbe Gleichung in jedem der Körper $K(p)$,~$K(q)$,~\dots~$K(r)$ mindestens eine Wurzel hat, wenn also die Gleichungen:
\[
\Tag{(2)}
x^{\mu} = A\ (p),\quad
x^{\mu} = A\ (q),\ \dots\quad
x^{\mu} = A\ (r)
\]
sämtlich lösbar sind. Ist dies der Fall, und sind, wie aus dem oben bewiesenen Satze hervorgeht,
\[
\Tag{(3)}
\delta_{p} = (\mu, p - 1),\quad
\delta_{q} = (\mu, q - 1),\ \dots\quad
\delta_{r} = (\mu, r - 1)
\]
die Anzahlen der verschiedenen Wurzeln jener Gleichungen~\Eq{(2)}, so besitzt die Gleichung~\Eq{(1)} genau $\delta_{p}·\delta_{q} \dots \delta_{r}$ verschiedene Wurzeln.
\end{Theorem}

Enthält $A$ einen oder mehrere Teiler der Null, ist also \zB\ $A = 0\ (p)$, so hat die erste der Gleichungen~\Eq{(2)} nur die eine $p$-adische Lösung $x = 0\ (p)$. In diesem Falle ist also das zugehörige $\delta_{p}$ gleich~$1$ anzunehmen, und die Anzahl aller verschiedenen $g$-adischen Wurzeln der Gleichung~\Eq{(1)} ist gleich $\delta_{q} \dots \delta_{r}$.

\Sect{10-3}{\S~3.}{Die reinen Kongruenzen für einen beliebigen Modul~$g$.}{§ 3. Die reinen Kongruenzen für einen beliebigen Modul g.}

Ich benutze die im §~1 durchgeführte Untersuchung zur Lösung der folgenden wichtigen Aufgabe:
\begin{Theorem}
Wieviele und welche Lösungen besitzt die Kongruenz:
\[
\Tag{(1)}
x^{\mu} \equiv A\ (\mod.~g)
\]
für eine beliebige ganze Zahl
\[
\Tag{(1^{a})}
g = p^{k} q^{l} \dots r^{m}
\]
als Modul?
\end{Theorem}

Um diese Aufgabe völlig allgemein und doch einfach lösen zu können, beweise ich zuerst den folgenden Fundamentalsatz über allgemeine Kongruenzen, welcher bei allen ähnlichen Fragen angewendet wird:
\begin{Theorem}
Es sei:
\[
\Tag{(2)}
F(x) \equiv 0\ (\mod.~g)
\]
\Pg{237} eine beliebige ganzzahlige Kongruenz, und
\[
g = g_{1}g_{2}\quad
(g_{1}, g_{2}) = 1
\]
irgendeine Zerlegung ihres Moduls in zwei teilerfremde Faktoren. Sind dann:
\[
\Tag{(2^{a})}
F(x) \equiv 0\ (\mod.~g_{1}) \quad\text{und}\quad
F(x) \equiv 0\ (\mod.~g_{2})
\]
dieselbe Kongruenz für je einen dieser Faktoren als Modul, so ist die Anzahl der modulo~$g$ inkongruenten Wurzeln von \Eq{(2)} gleich dem Produkte der modulo\Sic{79}~$g_{1}$ bzw.\ modulo~$g_{2}$ inkongruenten Lösungen der beiden Kongruenzen~\Eq{(2^{a})}.
\end{Theorem}
Ist nämlich $x$ irgendeine Lösung von~\Eq{(2)}, so befriedigt dasselbe $x$ offenbar jede der beiden Kongruenzen~\Eq{(2^{a})}, da $g_{1}$~und~$g_{2}$ Teiler von $g$ sind, und sind $x$~und~$x'$ zwei modulo~$g$ inkongruente Wurzeln von~\Eq{(2)}, so können sie auch nicht sowohl für~$g_{1}$ als auch für~$g_{2}$ als Moduln kongruent sein. Sind umgekehrt $x_{1}$~und~$x_{2}$ je eine Wurzel der beiden Kongruenzen~\Eq{(2^{a})}, so gibt es nach \Seite{94} eine modulo~$g$ eindeutig bestimmte Zahl~$x$, für welche:
\[
x \equiv x_{1}\ (\mod.~g_{1}),\quad
x \equiv x_{2}\ (\mod.~g_{2})
\]
wird, und da für sie:
\[
F(x) \equiv F(x_{1}) \equiv 0\ (\mod.~g_{1}),\quad
F(x) \equiv F(x_{2}) \equiv 0\ (\mod.~g_{2})
\]
ist, so gilt, wegen $(g_{1}, g_{2}) = 1$, dieselbe Kongruenz auch modulo $g_{1} g_{2} = g$, \dh\ diese Zahl ist in der Tat eine Wurzel von~\Eq{(2)}, \wzbw.

Es sei nun in der zu untersuchenden Kongruenz~\Eq{(1)}
\[
(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})
\]
die Ordnungszahl von $A$ im Ringe~$R(g)$, während wegen~\Eq{(1^{a})}
\[
(\kappa) = (k, l, \dots m)
\]
diejenige des Moduls~$g$ ist. Dann wird nach der \aSeite{202} unten gegebenen Größenanordnung im allgemeinen weder $A \lesssim g\ (g)$ noch $A > g\ (g)$ sein, da ja für je zwei entsprechende Ordnungszahlen \zB\ $\alpha_{p} \geqq k$ und $\alpha_{q} < l$ sein kann. Dagegen kann man, wenn keiner jener beiden Fälle vorliegt, offenbar $g$ stets und nur auf eine Weise so in ein Produkt~$g_{1} g_{2}$ von zwei teilerfremden Faktoren zerlegen, daß im Ringe~$R(g_{1})$\; $A \lesssim g_{1}$, \Pg{238} dagegen im Ringe~$R(g_{2})$\; $A > g_{2}$ ist. Bezeichnet man dann durch $\psi(A, g)$ die Anzahl der modulo~$g$ inkongruenten Wurzeln der Kongruenz~\Eq{(1)}, während $\psi(A, g_{1})$ und $\psi(A, g_{2})$ dieselbe Bedeutung für die entsprechenden Kongruenzen besitzen, deren Moduln bzw.\ $g_{1}$~und~$g_{2}$ sind, so ist nach dem soeben bewiesenen Satze:
\[
\psi(A, g) = \psi(A, g_{1})·\psi(A, g_{2}).
\]
Damit ist also die vollständige Auflösung der allgemeinen Kongruenz~\Eq{(1)} reduziert auf die beiden Fälle, daß das eine Mal $A \lesssim g\ (g)$, daß also $A$ durch $g$ teilbar ist, während das andere Mal $A > g\ (g)$, und zwar \emph{jede} Ordnungszahl $\alpha_{p}$,~$\alpha_{q}$,~\dots\ im gewöhnlichen Sinne kleiner ist als die entsprechende $k$,~$l$,~\dots\ von~$g$. Ich brauche daher nur die beiden Fälle zu untersuchen, daß in der ursprünglichen Kongruenz~$A$ entweder durch $g$ teilbar ist, oder daß $A > g\ (g)$ ist.

Im ersten Falle nun genügt eine Zahl~$x$ dann und nur dann der Kongruenz:
\[
\Tag{(4)}
x^{\mu} \equiv A \equiv 0\ (\mod.~g),
\]
wenn $x^{\mu} \lesssim g\ (g)$, wenn also
\[
x \lesssim g^{\efrac{1}{\mu}}
  = {p^{\efrac{k}{}}\Sic{80}} q^{\efrac{l}{\mu}} \dots r^{\efrac{m}{\mu}}\ (g)
\]
ist. Ich bezeichne nun durch
\[
\Tag{(5)}
\Bigl\{g^{\efrac{1}{\mu}}\Bigr\}
  = p^{\left\{\efrac{k}{\mu}\right\}}
    q^{\left\{\efrac{l}{\mu}\right\}} \dots
    r^{\left\{\efrac{m}{\mu}\right\}}\ (g)
\]
die im gewöhnlichen Sinne kleinste positive ganze Zahl, für welche
\[
\Tag{(5^{a})}
g^{\efrac{1}{\mu}} \gtrsim \Bigl\{g^{\efrac{1}{\mu}}\Bigr\}\ (g)
\]
ist; das ist dasjenige Produkt~\Eq{(5)}, dessen Exponenten $\left\{\dfrac{k}{\mu}\right\}$,~\dots\ $\left\{\dfrac{m}{\mu}\right\}$ die kleinsten ganzen Zahlen sind, welche im gewöhnlichen Sinne größer oder gleich den Brüchen $\dfrac{k}{\mu}$,~\dots\ $\dfrac{m}{\mu}$ sind. Dann ist also eine Zahl~$x$ eine Wurzel von~\Eq{(4)}, wenn $x \lesssim \Bigl\{g^{\efrac{1}{\mu}}\Bigr\}$, wenn also:
\[
x = \Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi
\]
\Pg{239} ist, wo $\xi$~eine beliebige ganze Zahl bedeutet; und zwei solche Lösungen
\[
\Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi \quad\text{und}\quad
\Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi'
\]
sind dann und nur dann modulo~$g$ kongruent, wenn
\[
\xi \equiv \xi'\
\quad \mod.~\biggl(\frac{g}{\bigl\{g^{\efrac{1}{\mu}}\bigr\}}\biggr)
\]
ist. Man erhält also alle und nur die modulo~$g$ inkongruenten Lösungen von~\Eq{(4)} in der Form:
\[
x = \Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi,
\]
wo $\xi$ ein vollständiges Restsystem modulo $\dfrac{g}{\bigl\{g^{\efrac{1}{\mu}}\bigr\}}$ durchläuft; und da die Anzahl der Glieder eines Restsystemes für einen beliebigen absolut ganzzahligen Modul~$M$ gleich $M$ ist, so erhalten wir das erste Resultat:
\begin{Theorem}[\noindent]
Die Anzahl aller modulo~$g$ inkongruenten Wurzeln der Kongruenz:
\[
x^{\mu} \equiv 0\ (\mod.~g)
\]
ist stets
\[
\Tag{(6)}
\psi(0, g) = \frac{g}{\bigl\{g^{\efrac{1}{\mu}}\bigr\}}
  = p^{k-\left\{\efrac{k}{\mu}\right\}}
    q^{l-\left\{\efrac{l}{\mu}\right\}} \dots
    r^{m-\left\{\efrac{m}{\mu}\right\}},
\]
und sie sind alle in der Form:
\[
\Tag{(7)}
x = \Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi,
\]
enthalten, wo $\xi$~ein vollständiges Restsystem für den obigen Divisor $\psi(0, g)$ durchläuft.
\end{Theorem}

Ich betrachte jetzt zweitens die Kongruenz:
\[
\Tag{(8)}
x^{\mu} \equiv A\ (\mod.~g),
\]
wo jetzt $|A|$ jeden der Primfaktoren $p$,~$q$,~\dots~$r$ weniger oft enthält als~$g$, so daß $\dfrac{g}{|A|}$ mindestens durch $(pq \dots r)$, \dh\ durch $g_{0}$ oder \Pg{240} $\dfrac{g_{0}}{2}$ teilbar ist, je nachdem $g$ ungerade oder gerade ist. Der Einfachheit wegen will ich vorläufig voraussetzen, daß $\dfrac{g}{|A|}$ in beiden Fällen durch $g_{0}$ teilbar ist. Soll dann $x$ die obige Kongruenz erfüllen, so muß, wenn wieder $\lg x = ((\xi), (\eta), \zeta)$ ist,
\[
|x|^{\mu} = |A|,
\]
also
\[
\Tag{(9)}
(\mu\xi) = (\alpha)\qquad
(\xi) = \left(\frac{\alpha}{\mu}\right),
\]
\dh\ es muß wieder die Ordnungszahl~$(\alpha)$ von $A$ durch $\mu$ teilbar sein. Setzt man dann also in~\Eq{(8)}
\[
x = |A^{\efrac{1}{\mu}}| \bar{x},
\]
dividiert jene Kongruenz durch $|A|$ und beachtet, daß dann $\dfrac{A}{|A|} = E = we^{\gamma}$ die zu $A$ gehörige Einheit ist, so ergibt sich für die unbekannte Einheit $\bar{x} = \bar{w} e^{\bar{\gamma}}$ die Kongruenz:
\[
\bar{x}^{\mu} \equiv E\ (\mod.~\bar{g}),
\]
wo $\bar{g} = \dfrac{g}{|A|}$ \ndV\ eine mindestens durch $g_{0}$ teilbare Zahl bedeutet. Betrachtet man nun diese Kongruenz:
\[
\bar{w}^{\mu} e^{\mu\bar{\gamma}} \equiv we^{\gamma}\ (\mod.~\bar{g})
\]
zunächst nur modulo~$g_{0}$ und beachtet, daß für diesen Modul $e^{\gamma}$ und $e^{\mu\bar{\gamma}}$ beide kongruent~$1$ sind, so ergibt sich zunächst genau wie \aSeite{218}
\[
\bar{w}^{\mu} \equiv w\ (\mod.~g_{0}),
\]
und diese Kongruenz ist, da alle Einheitswurzeln modulo~$g_{0}$ inkongruent sind, nur möglich, wenn
\[
\bar{w}^{\mu} = w\ (g)
\]
ist; \dh\ jede zu einer Kongruenzwurzel~$x$ gehörige Einheitswurzel wird durch dieselbe Gleichung definiert, wie diejenigen, welche vorher zu den Gleichungswurzeln gehörten. Nur dann besitzt also auch die Kongruenz~\Eq{(8)} \Pg{241} eine Wurzel, wenn der Index~$(\beta)$ von $w$ durch den Indexteiler $(\delta) = ((\mu), (P))$ des Index~$(\mu)$ teilbar ist, und dann hat die zu einer Lösung gehörige Einheitswurzel genau $n((\delta)) = \prod(\mu, p - 1)$ verschiedene Werte.

Betrachtet man nun die nach dem Wegheben mit $\bar{w}^{\mu} = w$ übrigbleibende Kongruenz
\[
\Tag{(10)}
e^{\mu\bar{\gamma}} \equiv e^{\gamma}\ (\mod.~\bar{g}),
\]
so ist sie nach \Seite{206} flgde.\ stets und nur dann erfüllt, wenn die Exponenten auf beiden Seiten modulo~$\bar{g}$ kongruent sind, wenn also:
\[
\Tag{(10^{a})}
\mu \bar{\gamma} \equiv \gamma\ (\mod.~\bar{g})
\]
ist, und wenn außerdem $\gamma$~und~$\bar{\gamma}$ beide durch $g_{0}$ teilbar sind. Setzt man also:
\[
\gamma = g_{0} \gamma_{0}\qquad
\bar{\gamma} = g_{0} \bar{\gamma}_{0}
\]
so ist $\bar{\gamma}_{0}$ als ganze Zahl so zu bestimmen, daß:
\[
\Tag{(10^{b})}
\mu \bar{\gamma}_{0} \equiv \gamma_{0}\ \left(\mod.~\frac{\bar{g}}{g_{0}}\right),
\]
ist. Nach \Seite{226} besitzt diese Kongruenz stets und nur dann eine Lösung, wenn $\gamma_{0}$ durch
\[
\delta = \left(\mu, \frac{\bar{g}}{g_{0}}\right),
\]
wenn also $\gamma$ durch:
\[
g_{0} \delta = (\mu g_{0}, \bar{g}) = \left(\mu g_{0}, \frac{g}{|A|}\right)
\]
teilbar ist. Ist diese letzte Bedingung erfüllt, so folgt aus \Eq{(10^{b})} durch Division mit~$\mu$, wobei der Modul nur durch $\delta$ dividiert zu werden braucht,
\[
\bar{\gamma}_{0} \equiv \frac{\gamma_{0}}{\mu}\ \left(\mod.~\frac{\bar{g}}{g_{0}\delta}\right),
\]
oder nach Multiplikation mit~$g_{0}$
\[
\bar{\gamma} \equiv \frac{\gamma}{\mu}\ \left(\mod.~\frac{\bar{g}}{\delta}\right).
\]
\Pg{242} Alle und nur die Lösungen $\bar{\gamma}$,~$\bar{\gamma}'$,~\dots\ von~\Eq{(10^{a})} sind also in der Reihe:
\[
\frac{\gamma}{\mu} + t\frac{\bar{g}}{\delta},\quad
\frac{\gamma}{\mu} + t'\frac{\bar{g}}{\delta},\ \dots
\]
enthalten, wo $t$,~$t'$,~\dots\ beliebige ganze Zahlen bedeuten, und zwei solche Lösungen $\bar{\gamma}$,~$\bar{\gamma}'$ sind allein dann modulo~$g$ kongruent, wenn
\[
(t' - t) \frac{\bar{g}}{\delta} \equiv 0\ (\mod.~g),
\]
wenn also
\[
t' \equiv t\ \left(\mod.~\frac{g\delta}{\bar{g}}\right)
\]
ist. Also ist die Anzahl aller modulo~$g$ inkongruenten Hauptlogarithmen~$\bar{\gamma}$ der Wurzeln~$x$ gleich:
\[
\frac{g\delta}{\bar{g}}
  = \frac{g \left(\mu, \dfrac{g}{g_{0} |A|}\right)·|A|}{g}
  = \left(\mu |A|, \frac{g}{g_{0}}\right).
\]
Fassen wir also das Ergebnis dieser Untersuchung zusammen, so ergibt sich der Satz:
\begin{Theorem}
Die Kongruenz
\[
x^{\mu} \equiv A\ (\mod.~g),
\]
in welcher $g$ durch $g_{0} |A|$ teilbar ist, besitzt stets und nur dann Wurzeln, wenn
\begin{Enum}
\Item{1)} die Ordnungszahl~$(\alpha)$ von $A$ durch~$\mu$,

\Item{2)} der Index~$(\beta)$ von $A$ durch den Indexteiler $(\delta) = ((\mu), (P))$ des Index~$(\mu)$,

\Item{3)} der Hauptlogarithmus~$\gamma$ von $A$ durch $\left(\mu g_{0}, \dfrac{g}{|A|}\right)$ teilbar ist.
\end{Enum}
Sind diese drei Bedingungen erfüllt, so besitzt die obige Kongruenz genau
\[
\left(\mu |A|, \frac{g}{g_{0}}\right) n ((\delta))
  = \left(\mu |A|, \frac{g}{g_{0}}\right) \prod (\mu, p - 1)
\]
modulo~$g$ inkongruente Lösungen.
\end{Theorem}
\Pg{243} Diese Bedingungen stimmen genau mit den für die Auflösbarkeit der binomischen Gleichung gefundenen überein; nur tritt in der dritten an die Stelle des Divisors $g_{0} |\mu|$ sein größter gemeinsamer Teiler mit~$\dfrac{g}{|A|}$, und die Anzahl der Kongruenzlösungen ist das $\left(\mu |A|, \dfrac{g}{g_{0}}\right)$-fache der entsprechenden Anzahl für die zugehörige Gleichung.

Ist speziell der Modul~$g$ im Verhältnis zu $|A|$ von so hoher Ordnung, daß $g$ durch $|g_{0} \mu A|$ teilbar ist, so sind die drei Bedingungen für die Auflösbarkeit unserer Kongruenz mit denjenigen für die Auflösbarkeit der entsprechenden Gleichung identisch, weil ja dann $\left(\mu g_{0}, \dfrac{g}{|A|}\right) = \mu g_{0}$ ist; und da der in dem Ausdruck für die Anzahl der Kongurenzwurzeln\Sic{81} auftretende Teiler $\left(|\mu A|, \dfrac{g}{g_{0}}\right)$ gleich $|\mu A|$ wird, so ergibt sich hier der einfache Satz:
\begin{Theorem}[\noindent]
Die Kongruenz
\[
\Tag{(11)}
x^{\mu} \equiv A\ (\mod.~g)
\]
besitzt, falls $g$ durch $|g_{0} \mu A|$ teilbar ist, dann und nur dann eine Lösung, wenn die entsprechende Gleichung
\[
\Tag{(11^{a})}
x^{\mu} = A\ (g)
\]
eine solche hat, und die Anzahl der modulo~$g$ inkongruenten Kongruenzwurzeln ist dann genau das $|\mu A|$-fache von der Anzahl der Gleichungswurzeln.
\end{Theorem}

Solange $g$ also noch nicht durch $|\mu g_{0} A|$ teilbar ist, braucht die \emph{Gleichung}~\Eq{(11^{a})} nicht auflösbar zu sein, obwohl die \emph{Kongruenz}~\Eq{(11)} eine Lösung hat, \dh\ es kann sehr wohl $A$ modulo~$g$ einer \Ordsup{$\mu$}{-ten} Potenz kongruent sein, ohne daß diese Zahl für den Bereich von $g$ eine \Ordsup{$\mu$}{te\Sic{82}}~Potenz ist. Ist dagegen $g$~ein Vielfaches von~$|\mu g_{0} A|$, so ist $A$ dann und nur dann für den Bereich von $g$ eine \Ordsup{$\mu$}{-te} Potenz, wenn dasselbe modulo~$g$ der Fall ist, und während bei den zuerst erwähnten irregulären Moduln~$g$ die Anzahl der Kongruenzwurzeln modulo~$g$ mit wachsendem $g$ ebenfalls zunimmt, bleibt sie von der Grenze $|\mu g_{0} A|$ ab unverändert gleich dem $|\mu A|$-fachen der Anzahl der Gleichungswurzeln.

Ist speziell $A = E$ eine Einheit, und enthält $\mu$ ebenfalls keinen der Primteiler von~$g$, so ergibt sich das einfachere Resultat: \Pg{244}
\begin{Theorem}[\noindent]
Die Gleichung
\[
\Tag{(12)}
x^{\mu} = E\ (g),
\]
deren Grad zu $g$ teilerfremd ist, besitzt stets und nur dann eine Lösung, wenn die entsprechende Kongruenz
\[
\Tag{(12^{a})}
x^{\mu} \equiv E\ (\mod.~g_{0})
\]
für die reduzierte Grundzahl als Modul auflösbar ist, wenn also für die einfacheren Kongruenzen:
\[
\Tag{(12^{b})}
x^{\mu} \equiv E\ (\mod.~p) \quad
x^{\mu} \equiv E\ (\mod.~q),\ \dots\quad
x^{\mu} \equiv E\ (\mod.~r)
\]
sämtlich das Gleiche gilt; (hier ist für ein gerades $g$ der Modul~$p$ durch $4$ zu ersetzen). Unter dieser Voraussetzung hat die Gleichung~\Eq{(12)} und die Kongruenz~\Eq{(12^{a})} gleich viele, nämlich genau $\prod(\mu, p - 1)$ verschiedene Lösungen.
\end{Theorem}

Ich nehme ferner speziell an, daß nur der Wurzelexponent~$\mu$ zum Modul~$g$ teilerfremd ist. Dann fällt die dritte Bedingung für die Lösbarkeit der Kongruenz~\Eq{(1)} fort, da jetzt nach der Voraussetzung \aSeite{240} oben
\[
\left(\mu g_{0}, \frac{g}{|A|}\right) = \left(g_{0}, \frac{g}{|A|}\right) = g_{0}
\]
und $\gamma$ stets durch $g_{0}$ teilbar ist; das Gleiche gilt in diesem Falle nach \Seite{233} unten für die entsprechende Gleichung. Ferner wird in diesem Falle die Anzahl der Lösungen wegen derselben Voraussetzung gleich $|A| n((\delta))$. Es ergibt sich also der einfache Satz:
\begin{Theorem}[\noindent]
Die Kongruenz
\[
x^{\mu} \equiv A\ (\mod.~g)
\]
besitzt, falls ihr Grad zum Modul teilerfremd ist, stets und nur dann eine Lösung, wenn die Ordnungszahl von $A$ durch $\mu$ und ihr Index durch $(\delta) = ((\mu), (P))$ teilbar ist. Die Anzahl der modulo~$g$ inkongruenten Lösungen ist in diesem Falle gleich $|A|·n((\delta))$.
\end{Theorem}

Ich spezialisiere endlich das allgemeine Resultat auch hier für den Fall, daß der Modul~$g$ unserer Kongruenz eine beliebige Potenz~$p^{k}$ einer Primzahl~$p$ ist, bemerke aber dabei, daß hier mitunter der Fall einer \Pg{245} ungeraden Primzahl~$p$ von dem der geraden Primzahl~$2$ geschieden werden muß.

Zuerst behandle ich besonders den einfachsten Fall, daß $p = 2$ und daß die Ordnungszahl~$\alpha$ von $A$ gleich $k - 1$ ist, \dh\ die Kongruenz:
\[
\Tag{(13)}
x^{\mu} \equiv 2^{k-1} u\ (\mod.~2^{k}),
\]
wo $u = (-1)^{\beta} e^{\gamma}$ eine beliebige ungerade Zahl bedeutet; nur dieser Fall folgt nämlich nicht aus unserem allgemeinen Satze, da hier $\dfrac{g}{|A|} = 2$, also nicht durch $g_{0} = 2^{2}$ teilbar ist. Hier bietet aber die direkte Auflösung der Kongruenz nicht die geringste Schwierigkeit dar.

Zunächst muß ja auch hier $k - 1$ durch $\mu$ teilbar sein, und dies ist die einzige Bedingung dafür, daß die obige Kongruenz eine Lösung hat. Ist sie nämlich erfüllt, und setzt man:
\[
x = 2^{\efrac{k-1}{\mu}}·\bar{u},
\]
so muß $\bar{u}$ ungerade sein und der Kongruenz:
\[
\bar{u}^{\mu} \equiv u\ (\mod.~2)
\]
genügen, welche für jede beliebige ungerade Zahl~$\bar{u}$ erfüllt ist. Dann besitzt die Kongruenz~\Eq{(13)} alle Lösungen:
\[
2^{\efrac{k-1}{\mu}}\bar{u},\quad
2^{\efrac{k-1}{\mu}}\bar{u}',\ \dots
\]
wo $\bar{u}$,~$\bar{u}'$,~\dots\ beliebige ungerade Zahlen bedeuten. Zwei solche Lösungen sind allein dann modulo~$2^{k}$ kongruent, wenn für die zugehörigen Zahlen $\bar{u}$~und~$\bar{u}'$ die Kongruenz:
\[
\bar{u} \equiv \bar{u}'\ \left(\mod.~2^{k-\efrac{k-1}{\mu}}\right)
\]
besteht, und da die Anzahl aller modulo~$2^{k-\efrac{k-1}{\mu}}$ inkongruenten ungeraden Zahlen oder Einheiten gleich
\[
\phi\left(2^{k-\efrac{k-1}{\mu}}\right)
  = 2^{k-1-\efrac{k-1}{\mu}}
  = 2^{\alpha-\efrac{\alpha}{\mu}}
\]
\Pg{246} ist, weil hier die Ordnungszahl $\alpha = k - 1$ ist, so ergibt sich das folgende einfache Resultat:
\begin{Theorem}
Im Falle $\alpha = k - 1$ besitzt die Kongruenz:
\[
\Tag{(14)}
x^{\mu} \equiv A\ (\mod.~2^{k})
\]
stets und nur dann überhaupt eine Lösung, wenn die Ordnungszahl~$\alpha$ von $A$ durch $\mu$ teilbar ist, und zwar hat sie dann genau
\[
\Tag{(14^{a})}
\psi(A, 2^{k}) = 2^{\alpha-\efrac{\alpha}{\mu}}
\]
modulo~$2^{k}$ inkongruente Wurzeln.
\end{Theorem}

Man erkennt, daß in diesem einzigen Ausnahmefalle $\alpha = k - 1$ die Anzahl $2^{\alpha-\efrac{\alpha}{\mu}} = 2^{\alpha-\left\{\efrac{\alpha}{\mu}\right\}}$ mit derjenigen $2^{k-\left\{\efrac{k}{\mu}\right\}}$ übereinstimmt, welche für den nächst höheren Fall $\alpha = k$ aus der Spezialisierung von \Eq{(6)}~\aSeite{239} für $g = 2^{k}$ folgt.

In allen anderen Fällen ergibt sich aus den beiden Sätzen \aSeite{239} und 242 unmittelbar das folgende Resultat:
\begin{Theorem}
Die Kongruenz:
\[
\Tag{(15)}
x^{\mu} \equiv A = p^{\alpha} w^{\beta} e^{\gamma}\ (\mod.~p^{k})
\]
besitzt, falls $\alpha \geqq k$, also $A \equiv 0\ (\mod.~p^{k})$ ist, stets genau:
\[
\Tag{(15^{a})}
\psi(A, p^{k}) = p^{k-\left\{\efrac{k}{\mu}\right\}}
\]
modulo~$p^{k}$ inkongruente Wurzeln.

Ist dagegen $\alpha < k$, also $A$ nicht durch $p^{k}$ teilbar, so besitzt sie stets und nur dann Lösungen, wenn:
\begin{Enum}
\Item{1)} $\alpha$ durch $\mu$,

\Item{2)} $\beta$ durch $(\mu, p - 1)$ bzw.\ durch $(\mu, 2)$,

\Item{3)} $\gamma$ durch $p (|\mu|, p^{k-\alpha-1})$ bzw.\ durch $4(|\mu|, 2^{k-\alpha-2})$ teilbar ist.
\end{Enum}

Sind diese drei Bedingungen sämtlich erfüllt, so hat diese Kongruenz:
\begin{align*}
\Tag{(15^{b})}
\psi(A, p^{k})
  &=(p^{\alpha}  |\mu|, p^{k-1}) (\mu, p - 1) \\
  &= p^{\alpha} (|\mu|, p^{k-\alpha-1}) (\mu, p - 1)
\end{align*}
\Pg{247} beziehungsweise:
\begin{align*}
\Tag{(15^{c})}
\psi(A, 2^{k})
  &= (2^{\alpha} |\mu|, 2^{k-2}) (\mu, 2) \\
  &= 2^{\alpha} (|\mu|, 2^{k-\alpha-2}) (\mu, 2)
\end{align*}
inkongruente Lösungen, je nachdem der Modul eine ungerade Primzahlpotenz oder eine Potenz von $2$ ist.
\end{Theorem}

Aus diesen speziellen Resultaten folgt jetzt auch unmittelbar eine andere einfache Lösung der allgemeinen Kongruenz, und zwar ohne jede beschränkende Voraussetzung. Aus dem allgemeinen Theorem auf \Seite{236} unten erhält man nämlich offenbar den Satz:
\begin{Theorem}
Die Kongruenz
\[
x^{\mu} \equiv A\ (\mod.~g)
\]
für einen beliebigen zusammengesetzten Modul $g = p^{k} q^{l} \dots r^{m}$ besitzt stets und nur dann überhaupt eine Lösung, wenn das Gleiche für jede der Kongruenzen:
\[
x^{\mu} \equiv A\ (\mod.~p^{k}),\ \dots\quad
x^{\mu} \equiv A\ (\mod.~r^{m})
\]
gilt, und für die Anzahl $\psi(A, g)$ ihrer inkongruenten Lösungen besteht die Gleichung:
\[
\psi(A, g) = \psi(A, p^{k}) \dots \psi(A, r^{m}).
\]
\end{Theorem}

\Sect{10-4}{\S~4.}{Die Auflösung der reinen quadratischen Gleichungen.}{§ 4. Die Auflösung der reinen quadratischen Gleichungen.}

Ich wende die in diesem Kapitel durchgeführten allgemeinen Untersuchungen an auf die Auflösung der reinen quadratischen Gleichung:
\[
\Tag{(1)}
x^{2} = A\ (g),
\]
eine Gleichung, auf die sich, wie am Schluß dieses Paragraphen gezeigt werden wird, die Auflösung jeder beliebigen quadratischen Gleichung vollständig reduzieren läßt. Zur Behandlung unserer Gleichung brauchen wir nur in dem allgemeinen auf \Seite{233} ausgesprochenen Satze $\mu = 2$ zu setzen. Zunächst nehme ich an, daß $A$ keinen Teiler der Null enthält. Dann ergibt sich aus jenem Satze, daß die obige Gleichung nur dann eine Wurzel im Ringe~$R(g)$ besitzt, wenn ihre Ordnungszahl $(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ durch $2$ teilbar ist. Wir \Pg{248} wollen in der Folge ein ganzzahliges System \so{gerade} nennen, wenn alle seine Elemente gerade Zahlen sind. Dann läßt sich unsere erste Bedingung dahin formulieren, daß die Ordnungszahl $(\alpha) = (2\alpha^{(0)})$ von $A$ ein gerades System sein muß.

Zweitens wird im Falle $\mu = 2$ der Indexteiler~$(\delta)$ des zugehörigen Systemes $(\mu) = (2)$
\[
(\delta) = ((2), (P)) = ((2, 2), (2, q - 1), \dots (2, r - 1)) = (2),
\]
weil jedes System $(P) = (p - 1, \dots r - 1)$ bezw.\ $(2, q - 1, \dots r - 1)$ offenbar gerade, also durch das System~$(2)$ teilbar ist. Also ist die zweite Bedingung, daß der Index~$(\beta)$ von $A$ durch den Indexteiler~$(\delta)$ des Systems~$(2)$ teilbar ist, dann und nur dann erfüllt, wenn auch dieser Index $(\beta) = (2\beta^{(0)})$ ein gerades System ist.

Endlich ist der absolute Betrag~$|\mu|$ für den Bereich von $g$ im Falle $\mu = 2$ offenbar gleich~$1$, wenn $g$ ungerade, aber gleich~$2$, sobald $g$ eine gerade Zahl ist. Also besagt die dritte Bedingung in unserem Falle, daß der Hauptlogarithmus~$\gamma$ von $A$ durch $g_{0}$ oder durch $2g_{0}$ teilbar sein muß, je nachdem $g$ ungerade oder gerade ist. Für ein ungerades $g$ ist also diese Bedingung von selbst erfüllt, für ein gerades $g$ dann und nur dann, wenn der Hauptlogarithmus nicht bloß durch~$4$, sondern mindestens durch $8$ teilbar, oder, was dasselbe ist, wenn die zu $A$ gehörige Haupteinheit von der Form $8n + 1$ ist.

Sind diese Bedingungen erfüllt, so besitzt die Gleichung~\Eq{(1)} eine Lösung, die $g$-adische Zahl~$A$ ist also eine $g$-adische \Example{62}Quadratzahl. Eine dieser Lösungen ist dann offenbar die folgende eindeutig bestimmte $g$-adische Zahl:
\[
x_{0} = \sqrt{A}
  = \bar{p}^{\efrac{\alpha_{p}}{2}} ·
    \bar{q}^{\efrac{\alpha_{q}}{2}} \dots
    \bar{r}^{\efrac{\alpha_{r}}{2}} ·
    \bar{w}_{p}^{\efrac{\beta_{p}}{2}} ·
    \bar{w}_{q}^{\efrac{\beta_{q}}{2}} \dots
    w_{r}^{\efrac{\beta_{r}}{2}}\Sic{83} · e_{\vphantom{r}}^{\efrac{\gamma}{2}},
\]
deren Exponenten $\dfrac{\alpha_{p}}{2}$~\dots\ $\dfrac{\beta_{p}}{2}$,~\dots\ absolut ganz sind, während $\dfrac{\gamma}{2}$ wieder durch $g_{0}$ teilbar, also ein Hauptlogarithmus ist. Nach dem Satze \aSeite{233} unten ist dann die Anzahl aller verschiedenen Wurzeln dieser Gleichung gleich
\[
n((\delta)) = n(2, 2, \dots 2) = 2^{\rho},
\]
wenn $\rho$ die Anzahl aller verschiedenen Primfaktoren $(p, q, \dots r)$ bzw.\ $(2, q, \dots r)$ von $g$ bedeutet, und sie unterscheiden sich von $x_{0}$ um je \Pg{249} eine der $2^{\rho}$ zweiten Einheitswurzeln, \dh\ um je eine Wurzel~$\epsilon$ der reinen Gleichung
\[
\Tag{(2)}
\epsilon^{2} = 1\ (g).
\]
Alle und nur diese $2^{\rho}$ zweiten Einheitswurzeln sind in der Formel:
\[
\Tag{(2^{a})}
\epsilon = (-1)_{p}^{\epsilon_{p}}
           (-1)_{q}^{\epsilon_{q}} \dots
           (-1)_{r}^{\epsilon_{r}}
\]
enthalten, wo \zB\ $(-1)_{p}$ für den Bereich von $p$ gleich~$-1$, für diejenigen von $q$,~\dots~$r$ gleich~$+1$ ist, usw., und wo jeder der $\rho$~Exponenten $\epsilon_{p}$,~\dots\ gleich Null oder Eins sein kann. Wir erhalten also das folgende allgemeine Resultat:
\begin{Theorem}
Die Gleichung
\[
x^{2} = A\ (g)
\]
besitzt im Ringe der $g$-adischen Zahlen stets und nur dann Wurzeln, wenn die Ordnungszahl~$(\alpha)$ und der Index~$(\beta)$ von $A$ gerade Systeme sind und wenn, falls $g$ gerade ist, der Hauptlogarithmus~$\gamma$ von $A$ durch $8$ teilbar ist. Sind diese Bedingungen erfüllt, so besitzt diese Gleichung~$2^{\rho}$ verschiedene Wurzeln, wenn $g$\; $\rho$ verschiedene Primfaktoren hat, und diese unterscheiden sich nur um je eine der $2^{\rho}$ zweiten Einheitswurzeln.
\end{Theorem}

Ich spezialisiere dieses Resultat jetzt für den Fall, daß der Bereich $R(g)$ ein $p$-adischer Zahlkörper ist, dessen Grundzahl eine beliebige ungerade Primzahl oder $2$ sein kann, schließe jetzt aber den Fall nicht aus, daß die zu untersuchende Zahl~$A$ gleich Null ist. Dann ergibt sich der Satz:
\begin{Theorem}
Die Gleichung
\[
\Tag{(3)}
x^{2} = A = p^{\alpha} w^{\beta} e^{\gamma}\ (p)
\]
besitzt, falls $A \neq 0$ ist, stets und nur dann eine Lösung, \dh\ $A$ ist stets und nur dann eine $p$-adische Quadratzahl, wenn $\alpha$ und $\beta$ gerade Zahlen sind, und wenn außerdem, falls $p = 2$ ist, $\gamma$~durch $8$ teilbar ist. Sind diese Bedingungen erfüllt, so hat diese Gleichung die beiden verschiedenen Werte
\[
±\sqrt{A}, \quad\text{wo}\quad
\sqrt{A} = p^{\efrac{\alpha}{2}} w^{\efrac{\beta}{2}} e^{\efrac{\gamma}{2}}
\]
\Pg{250} ist. Ist $A = 0$, so hat die obige Gleichung nur die eine, allerdings doppelt zu zählende Wurzel $x = 0$.
\end{Theorem}

Wir wollen in wesentlicher Verallgemeinerung einer von \Name{Legendre} gegebenen Bezeichnung unter dem Symbole $\left(\dfrac{A}{p}\right)$ die Zahlen $+1$,~$-1$ oder~$0$ verstehen, je nachdem $A$ entweder eine von Null verschiedene $p$-adische Quadratzahl oder keine Quadratzahl oder endlich $A = 0$ ist. Dann ist also
\[
\Tag{(4)}
\setlength{\TmpLen}{0.6\textwidth}
\begin{alignedat}{2}
\left(\frac{A}{p}\right) &= +1,\quad
&&\parbox[t]{\TmpLen}{wenn $A \neq 0$, wenn $\alpha$ und $\beta$ gerade und wenn (für $p = 2$) $\gamma$~durch~$8$ teilbar ist,} \\
\left(\frac{A}{p}\right) &= -1,
&&\parbox[t]{\TmpLen}{wenn $A \neq 0$ und mindestens eine der vorigen Bedingungen nicht erfüllt ist,}\\
\left(\frac{A}{p}\right) &= 0,
&&\text{wenn $A = 0$ ist,}
\end{alignedat}
\]
und der obige Satz kann dann kürzer folgendermaßen ausgesprochen werden:
\begin{Theorem}
Die Anzahl der $p$-adischen Wurzeln der quadratischen Gleichung
\[
x^{2} = A\ (p)
\]
ist stets gleich
\[
1 + \left(\frac{A}{p}\right);
\]
\end{Theorem}
denn sie ist in den drei unterschiedenen Fällen gleich $2$,~$0$ oder~$1$.

Wendet man dieses Resultat an auf die Lösung der allgemeinen Gleichung~\Eq{(1)} in einem beliebigen Zahlenringe~$R(g)$, so ergibt der Satz \aSeite{209} in diesem Falle das folgende einfache Resultat:
\begin{Theorem}
Die Anzahl der verschiedenen $g$-adischen Wurzeln, welche die Gleichung
\[
\Tag{(5)}
x^{2} = A\ (g)
\]
besitzt, ist stets gleich
\[
\Tag{(5^{a})}
\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right)
\]
wo die Multiplikation auf alle verschiedenen Primteiler von $g$ zu erstrecken ist.
\end{Theorem}
\Pg{251} Hieraus ergibt sich endlich noch der Satz:
\begin{Theorem}
Besitzt die obige Gleichung überhaupt eine Lösung, so hat sie genau $2^{\rho-\sigma}$ verschiedene Wurzeln, wenn $\rho$ die Anzahl der verschiedenen Primfaktoren von~$g$, $\sigma$~die Anzahl der Nullteiler von $A$ bedeutet.
\end{Theorem}
In der Tat sind ja unter dieser Voraussetzung von den $\rho$ Faktoren in dem Produkte~\Eq{(5^{a})} genau $\sigma$ gleich~$1$, die übrigen $\rho - \sigma$ gleich~$2$.

Zieht man in der Gleichung~\Eq{(5)} aus der Zahl~$A$ die größte in ihr enthaltene Quadratzahl heraus, so läßt sie sich stets eindeutig in der Form schreiben:
\[
A = A_{0} A_{1}^{2}\ (g)
\]
wo $A_{0}$, der sog.\ \so{reduzierte Bestandteil von~$A$}, die folgende Form hat:
\[
A_{0} = \bar{p}^{\alpha_{p}^{(0)}} \dots \bar{r}^{\alpha_{r}^{(0)}}
  · w_{p}^{\beta_{p}^{(0)}} \dots w_{r}^{\beta_{r}^{(0)}}
  · e^{4\gamma_{\vphantom{r}}^{(0)}}.
\]

Hier sind die Systeme $(\alpha^{(0)})$~und~$(\beta^{(0)})$ offenbar die kleinsten nicht negativen Reste, welche die Ordnungszahl~$(\alpha)$ und der Index~$(\beta)$ von $A$ modulo~$(2)$ besitzen, ihre Bestandteile $(\alpha_{p}^{(0)}, \dots) (\beta_{p}^{(0)}, \dots)$ sind also alle gleich $0$~oder~$1$; der Hauptlogarithmus~$4\gamma^{(0)}$ dagegen ist stets gleich Null, wenn $g$ ungerade ist, und gleich $0$~oder~$4$, wenn $g$ gerade ist, es ist nämlich $4\gamma^{(0)}$ der kleinste nicht negative Rest des Hauptlogarithmus~$4\gamma$ von $A$ modulo~$8$; $\gamma^{(0)}$~selbst ist also ebenfalls gleich Null oder~$1$. Enthält $A$ einen Teiler des Null\Sic{84}, ist also etwa $\alpha_{p} = +\infty$, so muß dieser mit $A_{1}$ verbunden werden; alsdann sind also $\alpha_{p}^{(0)}$,~$\beta_{p}^{(0)}$ und, falls $p = 2$ ist, auch $\gamma^{(0)}$ gleich Null.

Die Gleichung
\[
x^{2} = A = A_{0} A_{1}^{2}\ (g)
\]
besitzt nach dem soeben bewiesenen Satze stets und nur dann eine Lösung, \dh\ $A$ ist allein dann eine $g$-adische Quadratzahl, wenn ihr reduzierter Bestandteil $A_{0} = 1$, wenn also:
\[
\lg A_{0} = ((\alpha^{(0)}), (\beta^{(0)}), 4\gamma^{(0)}) = 0
\]
ist.

Rechnen wir alle $g$-adischen Zahlen~$A$ in eine und dieselbe Klasse, \Pg{252} welche sich nur um eine Quadratzahl unterscheiden, so gehören zwei solche Zahlen $A$~und~$A'$ stets und nur dann in dieselbe Klasse, wenn ihre reduzierten Zahlen $A_{0}$~und~$A_{0}'$ gleich sind. Die Anzahl dieser Klassen ist daher gleich der Anzahl aller verschiedenen reduzierten Zahlen. Ist $\partial\Sic{85}$ wieder die Anzahl der verschiedenen Primfaktoren von~$g$, so gibt es genau $2^{2\rho}$ oder $2^{2\rho+1}$ verschiedene Indexsysteme $((\alpha^{(0)}), (\beta^{(0)}), 4\gamma^{(0)})$, jenachdem $g$ ungerade oder gerade ist, weil jeder der $2\rho$~Indizes $\alpha_{p}^{(0)}$,~\dots\ $\beta_{p}^{(0)}$,~\dots\ und für ein gerades $g$ auch $\gamma^{(0)}$ gleich Null oder Eins sein kann.

Auf die jetzt vollständig durchgeführte Auflösung der reinen Gleichung~\Eq{(1)} läßt sich, wie bereits oben erwähnt wurde, die Lösung der allgemeinen quadratischen Gleichung
\[
\Tag{(6)}
ax^{2} + bx + c = 0\ (g)
\]
reduzieren. Dabei können und wollen wir voraussetzen, daß der Koeffizient~$a$ der höchsten Potenz von $x$ keinen Nullteiler enthält. Besäße nämlich $a$ etwa den Nullteiler~$O_{p}$, so würde sich ja \Eq{(6)} für den Bereich von $p$ auf die lineare Gleichung:
\[
bx + c = 0\ (p)
\]
reduzieren, \dh\ es würde $x = -\dfrac{c}{b}\ (p)$ sein, und die quadratische Gleichung wäre nur noch für den Bereich der übrigen Primfaktoren von $g$ aufzulösen. Hat aber $a$ keinen Nullteiler, so ergibt die Auflösung von \Eq{(6)} in der gewöhnlichen Weise für $x$ die Gleichung:
\[
\Tag{(6^{a})}
x = \frac{-b + \sqrt{A}}{2a},
\]
wo $A = b^{2} - 4ac$ die \Example{15}Diskriminante unserer Gleichung ist, und jedem der verschiedenen Werte von $\sqrt{A}$ entspricht eine Wurzel unserer Gleichung.

\begin{Theorem}
Die Anzahl aller verschiedenen $g$-adischen Wurzeln der Gleichung~\Eq{(6)} ist also stets gleich
\[
\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right),
\]
wenn $A = b^{2} - 4ac$ die Gleichungsdiskriminante bedeutet.
\end{Theorem}

\Pg{253} Genau ebenso läßt sich die vollständige Auflösung der allgemeinen kubischen und biquadratischen Gleichung in einem beliebigen Zahlenringe~$R(g)$ durchführen.

\Sect{10-5}{\S~5.}{Die Auflösung der reinen quadratischen Kongruenzen.}{§ 5. Die Auflösung der reinen quadratischen Kongruenzen.}

Ich wende jetzt die Ergebnisse des §~3 an, um die allgemeine reine quadratische Kongruenz:
\[
\Tag{(1)}
x^{2} \equiv A\ (\mod.~g)
\]
für einen beliebigen Modul und ein beliebiges ganzzahliges $A$ vollständig aufzulösen.

Setzen wir in dem ersten der beiden \aSeite{238} unterschiedenen Fälle $(A \equiv 0\ (\mod.~g))$\; $\mu = 2$, so ergibt sich für die Anzahl $\psi(0, g)$ der modulo~$g$ inkongruenten Wurzeln die Gleichung:
\[
\psi(0, g)
  = \frac{g}{\bigl\{g^{\efrac{1}{2}}\bigr\}}
  = \prod p^{k-\left\{\efrac{k}{2}\right\}}
  = \prod p^{\left[\efrac{k}{2}\right]}
  = [\sqrt{g}],
\]
wo $\left[\dfrac{k}{2}\right]$ wieder die größte in dem Bruche $\dfrac{k}{2}$ enthaltene und entsprechend $[\sqrt{g}]$ die größte in $\sqrt{g}$ enthaltene ganze Zahl bedeutet.

\begin{Theorem}
Die Anzahl aller modulo~$g$ inkongruenten Wurzeln der Kongruenz:
\[
\Tag{(2)}
x^{2} \equiv 0\ (\mod.~g)
\]
ist also stets gleich:
\[
\Tag{(2^{a})}
\psi(0, g) = [\sqrt{g}]
\]
\end{Theorem}

So hat \zB\ die Kongruenz
\[
x^{2} \equiv 0\ (\mod.~360)
\]
genau $[\sqrt{360}] = [2^{\efrac{3}{2}}·3·5^{\efrac{1}{2}}] = 6$ Wurzeln, nämlich die sechs modulo~$360$ inkongruenten Multipla von
\[
2^{\bigl\{\efrac{3}{2}\bigr\}}
  · 3^{\bigl\{1\bigr\}}
  · 5^{\bigl\{\efrac{1}{2}\bigr\}} = 60.
\]

\Pg{254} Der zweite der \aaO\ unterschiedenen Fälle wird nun im wesentlichen durch den Satz vollständig erledigt, welcher aus dem \Seite{243} bewiesenen Theorem für $\mu = 2$ hervorgeht:
\begin{Theorem}
Die Kongruenz
\[
x^{2} \equiv A\ (\mod.~g),
\]
in welcher $\dfrac{g}{g_{0}}$ durch $|A|$ teilbar ist, besitzt, falls $\dfrac{g}{g_{0}}$ auch durch $|2A|$ teilbar ist, stets und nur dann eine Lösung, wenn die entsprechende Gleichung eine solche hat, und zwar ist die Anzahl der inkongruenten Lösungen derselben das $|2A|$-fache der \aSeite{249} bestimmten Anzahl der Gleichungswurzeln.
\end{Theorem}

Hierdurch wird die Frage der Auflösbarkeit der reinen quadratischen Kongruenz für einen ungeraden Modul~$g_{u}$ vollkommen und für einen geraden Modul $g = 2^{k} g_{u}$ in allen Fällen außer den beiden entschieden, wo $A$ durch $2^{k-2}$ und $2^{k-1}$ genau teilbar ist, wo also $\left|\dfrac{g}{A}\right|_{2}$ gleich $2$ oder $2^{2}$ ist; denn für einen ungeraden Modul ist ja $|2A| = |A|$, für einen geraden $|2A| = 2|A|$, und abgesehen von jenen beiden Fällen ist $\dfrac{g}{g_{0}}$ durch $|2A|$ teilbar, wenn diese Zahl durch $|A|$ teilbar ist. So ergibt sich der folgende allgemeine Satz:
\begin{Theorem}
Die Kongruenz
\[
x^{2} \equiv A\ (\mod.~g),
\]
in welcher $g$ durch $|A|$ teilbar ist, besitzt stets genau
\[
\Tag{(3)}
\psi(A, g) = |2A|·\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right)
\]
modulo~$g$ inkongruente Wurzeln. Eine Ausnahme bilden nur die beiden Fälle, wo $\left|\dfrac{g}{A}\right|_{2}$ gleich $2$ oder $4$ ist.
\end{Theorem}

Jene Anzahl ist also $|2A|·2^{\rho}$ oder~$0$, je nachdem alle $\rho$ Symbole $\left(\dfrac{A}{p}\right) = 1$ oder auch nur eines gleich~$-1$ ist. Die hier ausgeschlossenen Fälle endlich ergeben sich höchst einfach aus dem \aSeite{238} oben bewiesenen Satze, daß für $g = 2^{k} g_{u}$ \Pg{255}
\[
\Tag{(4)}
\begin{aligned}
\psi(A, g)
  &= \psi(A, 2^{k}) \psi(A, g_{u}) \\
  &= \psi(A, 2^{k}) |2A|_{g_{u}} \prod_{p/g_{u}} \left(1 + \left(\frac{A}{p}\right)\!\right)
\end{aligned}
\]
ist. Es ist also für jene beiden Fälle nur noch $\psi(A, 2^{k})$ zu berechnen.

Ist nun $A = 2^{\alpha} (-1)^{\beta} e^{4\gamma_{0}}$ und zuerst $\alpha = k - 2$, so muß nach \Seite{246} $\alpha$~und~$\beta$ gerade sein, während der Hauptlogarithmus~$4\gamma_{0}$ durch $(4|2|, 2^{2}) = 2^{2}$ teilbar sein muß, was also hier keine neue Bedingung ergibt. Alsdann erhalten wir nach \Eq{(15^{c})}~\aSeite{247}
\[
\psi(A, 2^{k}) = 2^{k-2} (2, 1) (2, 2) = 2^{k-1} = 2·2^{\alpha},
\]
und aus~\Eq{(4)} folgt endlich:
\[
\Tag{(5)}
\psi(A, g) = |2A| \prod_{p/g_{u}} \left(1 + \left(\frac{A}{p}\right)\!\right),
\]
wo aber hier das Produkt nur über die ungeraden Primfaktoren von $g$ zu erstrecken ist.

Ist endlich $\alpha = k - 1$, so folgt aus \Seite{246} oben, daß hier nur die Ordnungszahl~$\alpha$ gerade zu sein braucht, während Index und Hauptlogarithmus beliebig sein können; alsdann ist $\psi(A, 2^{k}) = 2^{\efrac{k-1}{2}} = 2^{\efrac{\alpha}{2}}$, also
\[
\Tag{(5^{a})}
\psi(A, g) = 2^{\efrac{\alpha}{2}}·|2A|_{g_{u}}
  \prod_{p/g_{u}} \left(1 + \left(\frac{A}{p}\right)\!\right).
\]
So erhalten wir das folgende höchst einfache Resultat:
\begin{Theorem}
Die Kongruenz
\[
x^{2} \equiv A\ (\mod.~g)
\]
besitzt, falls $|A|$ durch $g$ teilbar ist, genau~$[\sqrt{g}]$, falls $\dfrac{g}{g_{0}}$ durch $|2A|$ teilbar ist, genau:
\[
\Tag{(6)}
|2A|·\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right)
\]
modulo~$g$ inkongruente Lösungen. In den beiden allein ausgeschlossenen Fällen $A = 2^{k-2} A_{u}$ bzw.\ $A = 2^{k-1} A_{u}$ gelten die Gleichungen \Eq{(5)}~und~\Eq{(5^{a})}.
\end{Theorem}

\Pg{256} Der für die Anwendungen wichtigste Fall ist der, daß
\[
A = E = we^{\gamma}\ (g)
\]
eine Einheit für den Bereich von $g$ ist; dann ergibt sich aus dem letzten Satze jetzt das folgende Theorem:
\begin{Theorem}
Die Kongruenz
\[
\Tag{(7)}
x^{2} \equiv E\ (\mod.~g)
\]
besitzt, falls $\dfrac{g}{g_{0}}$ durch $|2|$ teilbar ist, genau:
\[
\Tag{(7^{a})}
|2|·\prod_{p/g} \left(1 + \left(\frac{E}{p}\right)\!\right)
\]
modulo~$g$ inkongruente Lösungen.
\end{Theorem}
Nur dann ist $\dfrac{g}{g_{0}}$ nicht durch $|2|$ teilbar, wenn $g$ gerade und die in $g$ enthaltene Potenz von~$2$ gleich $2^{1}$~oder~$2^{2}$, wenn also $g = 2g_{u}$ bzw.\ $g = 4g_{u}$ ist. In diesen beiden Fällen folgt aus \Eq{(5)}~und~\Eq{(5^{a})}
\[
\Tag{(7^{b})}
\begin{aligned}
\psi(E, 4g_{u}) &=  2\prod_{p/g_{u}} \left(1 + \left(\frac{E}{p}\right)\!\right) \\
\psi(E, 2g_{u}) &= \Z\prod_{p/g_{u}} \left(1 + \left(\frac{E}{p}\right)\!\right).
\end{aligned}
\]

Fassen wir diese Ergebnisse übersichtlich zusammen, so ergibt sich der folgende Satz:
\begin{Theorem}
Eine Kongruenz
\[
x^{2} \equiv E\ (\mod.~g_{u})
\]
besitzt stets und nur dann eine Wurzel, wenn für jede der $\rho$ in dem ungeraden Modul enthaltenen Primzahlen~$p$
\[
\left(\frac{E}{p}\right) = +1
\]
ist, und dann ist die Anzahl ihrer inkongruenten Wurzeln gleich~$2^{\rho}$.

Dasselbe ist der Fall, wenn der Modul $g = 2g_{u}$ das Doppelte einer ungeraden Zahl ist. Ist aber $g = 4g_{u}$ das Vierfache einer ungeraden Zahl, so ist außer den vorigen $\rho$ Bedingungen noch erforderlich, daß $E$ von der Form $4n + 1$ ist, und dann ist die Anzahl \Pg{257} der Wurzeln gleich $2^{\rho+1}$, wenn $\rho$ wie vorher die Anzahl der verschiedenen \so{ungeraden} Primfaktoren von $q\Sic{86}$ bedeutet. Ist endlich $g$ durch $8$ teilbar, so muß $E$ außerdem von der Form $8n + 1$ sein, und dann hat dieselbe Kongruenz genau $2^{\rho+2}$ modulo~$g$ inkongruente Wurzeln.
\end{Theorem}

Sind $x_{0}$ und $x$ zwei beliebige Lösungen der Kongruenz~\Eq{(7)}, so ist $\dfrac{x}{x_{0}}= \epsilon$ eine Wurzel der Kongruenz
\[
\Tag{(8)}
\epsilon^{2} \equiv 1\ (\mod.~g),
\]
also eine zweite Einheitswurzel modulo~$g$, und umgekehrt liefert jedes Produkt $x = x_{0}\epsilon$ eine der Wurzeln von~\Eq{(7)}. Alle Wurzeln dieser Kongruenz gehen also aus einer von ihnen durch Multiplikation mit je einer zweiten Einheitswurzel modulo~$g$ hervor. Für einen beliebigen Modul besitzt die Kongruenz~\Eq{(8)} stets Lösungen, \zB\ $\delta = +1\Sic{87}$; nach dem soeben bewiesenen Satze ist also die Anzahl $\psi(1, g)$ aller zweiten Einheitswurzeln~$\epsilon$ modulo~$g$ in den vorher unterschiedenen Fällen gleich $2^{\rho}$,~$2^{\rho}$, $2^{\rho+1}$,~$2^{\rho+2}$. Diese Anzahl ist stets ein Multiplum von~$4$, außer in dem Falle, daß $g$~eine ungerade Primzahlpotenz oder das Doppelte einer solchen oder gleich $4$ ist, denn allein dann ist $\psi(1, g) = 2^{\rho}$ und $\rho = 1$, bzw.\ $\psi(1, 4) = 2$.

Zu jeder dieser zweiten Einheitswurzeln~$\epsilon$ gehört eine andere~$-\epsilon$, und ihr Produkt ist $-\epsilon^{2} = -1$. Hieraus ergibt sich sofort der Satz:
\begin{Theorem}
Das Produkt $\prod \epsilon$ aller zweiten Einheitswurzeln modulo~$g$ ist für diesen Modul kongruent $(-1)^{\efrac{1}{2}\psi(1, g)}$; es ist also dann und nur dann kongruent~$-1$, wenn $g$ gleich $4$ oder $p^{k}$ oder $2p^{k}$ ist, in allen anderen Fällen aber kongruent~$+1$.
\end{Theorem}

Aus diesem Theorem ergibt sich sofort ein neuer und sehr einfacher Beweis des Wilsonschen Satzes. Betrachtet man nämlich alle $\phi(g)$ modulo~$g$ inkongruenten Einheiten~$E$ und trennt die $\psi(1, g)$ unter ihnen vorkommenden zweiten Einheitswurzeln~$\epsilon$ von den übrigen~$\bar{E}$, so ist
\[
\prod E \equiv \prod \bar{E}·\prod \epsilon
  \equiv (-1)^{\psi(1, g)}\Sic{88} \prod \bar{E}\ (\mod.~g).
\]

Das rechtsstehende Produkt $\prod \bar{E}$ aller inkongruenten Einheiten, welche keine zweiten Einheitswurzeln sind, ist aber kongruent~$+1$, da \Pg{258} zu jedem solchen $\bar{E}$ eine \emph{andere} Einheit~$\bar{E}'$ gehört, für welche $\bar{E} \bar{E}' \equiv 1\ (\mod.~g)$ ist. Wäre nämlich für eine solche Einheit $\bar{E} \equiv \bar{E}'$, so müßte ja $\bar{E}^{2} \equiv 1$, also $\bar{E}$~eine zweite Einheitswurzel sein. Also ist in der Tat $\prod \bar{E} = \prod (\bar{E}\bar{E}') \equiv +1$, \dh\ es ist
\[
\prod E \equiv (-1)^{\psi(1, g)}\Sic{89}\ (\mod.~g)
\]
und damit ist der Wilsonsche Satz aufs neue bewiesen.

\setcounter{footnote}{0}\PaperStart{13}{Elftes Kapitel. Das Reziprozitätsgesetz für die quadratischen Reste.}
\PartTitle{\Pg{259}Elftes Kapitel.}{Das Reziprozitätsgesetz für die quadratischen Reste.}
\Sect{11-1}{\S~1.}{Die quadratischen Reste für einen Primzahlmodul. Das Eulersche Kriterium und das Gausssche Lemma.}{§ 1. Die quadratischen Reste für einen Primzahlmodul. Das Eulersche Kriterium und das Gausssche Lemma.}

Durch die Untersuchungen des zehnten Kapitels ist die Frage, ob eine Zahl~$A$ eine $g$-adische Quadratzahl ist oder nicht, theoretisch vollständig gelöst. Praktisch ist aber diese Lösung noch nicht recht brauchbar, weil sie die Exponentialdarstellung von $A$ voraussetzt, welche in jedem speziellen Falle nicht ohne einige Rechnung gegeben werden kann. Allerdings kann ja die Frage, ob die Ordnungszahl $(\alpha) = (\alpha_{p}, \dots \alpha_{r})$ von $A$ gerade ist oder nicht, stets unabhängig von dieser Darstellung entschieden werden. Deshalb können und wollen wir im folgenden $A$ stets als $g$-adische Einheit, also $(\alpha) = (0)$ voraussetzen. Setzen wir nun in dem Theorem \aSeite{243} $A = E$, $\mu = 2$, also $|g_{0} \mu A| = |2g_{0}|$, so erhalten wir den folgenden einfachen Satz:
\begin{Theorem}
Eine Einheit~$E$ ist stets und nur dann eine $g$-adische Quadratzahl, wenn die zugehörige Kongruenz:
\[
\Tag{(1)}
x^{2} \equiv E\ (\mod.~|2g_{0}|)
\]
eine Lösung besitzt.
\end{Theorem}

Nehmen wir also der Allgemeinheit wegen
\[
g = 2^{h} p^{k} \dots r^{l}
\]
gleich als gerade an, so ist die Zahl~$E$ dann und nur dann eine $g$-adische Quadratzahl, wenn für sie die folgenden einfachen Kongruenzen: \Pg{260}
\[
\Tag{(1^{a})}
x^{2} \equiv E\ (\mod.~8),\quad
x^{2} \equiv E\ (\mod.~p),\ \dots\quad
x^{2} \equiv E\ (\mod.~r)
\]
sämtlich eine Lösung besitzen. Nur diese sind also im folgenden weiter zu untersuchen.

Die erste von diesen Kongruenzen ist nach \Seite{257} oben stets und nur dann erfüllt, wenn $E$ von der Form $8n + 1$ ist. Ist ferner $p$ eine beliebige ungerade Primzahl, und setzt man \aSeite{242} unten $A = E$, $\mu = 2$, so erkennt man, daß die Kongruenz:
\[
x^{2} \equiv E = w^{\beta} e^{\gamma} \equiv w^{\beta}\ (\mod.~p)
\]
stets und nur dann eine Wurzel hat, wenn $\beta = \Ind E$ gerade ist. Ist
\[
w = g + g_{1}p + \dots\ (p)
\]
die $p$-adische Entwicklung der primitiven Einheitswurzel~$w$, so ist ihr Anfangsglied $g$~eine primitive Kongruenzwurzel modulo~$p$ und es ist stets:
\[
E \equiv w^{\beta} \equiv g^{\beta}\ (\mod.~p).
\]
Man kann also das Ergebnis dieser Untersuchung in dem folgenden Satze aussprechen:
\begin{Theorem}
Eine Einheit~$E$ ist für den Bereich von $2$ stets und nur dann eine Quadratzahl, wenn sie von der Form $8n + 1$ ist; für den Bereich einer ungeraden Primzahl~$p$ ist sie eine Quadratzahl, wenn ihr Index \emph{für den Bereich von~$p$}, oder, was dasselbe ist, wenn ihr Index \emph{modulo~$p$} gerade ist.
\end{Theorem}

Besitzt die Kongruenz
\[
x^{2} \equiv E\ (\mod.~8) \quad\text{bzw.}\quad
x^{2} \equiv E\ (\mod.~p)
\]
eine Wurzel, so wollen wir $E$ \so{einen \Example{61}quadratischen Rest modulo~$2$} bzw.\ \so{modulo~$p$} nennen; dagegen soll $E$ \so{ein Nichtrest für $2$ bzw}.\ $p$~heißen, wenn jene Kongruenzen keine Wurzel haben. Hiernach ist $E$ ein quadratischer Rest oder Nichtrest, je nachdem $\left(\dfrac{E}{2}\right)$ bzw.\ $\left(\dfrac{E}{p}\right)$ gleich $+1$~oder~$-1$, je nachdem also $E$ für den Bereich von $2$ bzw.\ von $p$ eine Quadratzahl ist oder nicht.

Im Falle $p = 2$ besitzt die Gleichung: \Pg{261}
\[
\Tag{(2)}
x^{2} = E = (-1)^{\beta} e^{4\gamma}\ (2)
\]
nach \Seite{249} unten stets und nur dann eine Lösung, wenn \emph{sowohl $\beta$ als auch~$\gamma$} gerade sind, oder, was auf dasselbe herauskommt, wenn $E$ von der Form $8n + 1$ ist. Da also hier sowohl der Index als auch der Hauptlogarithmus von $E$ je eine Bedingung erfüllen müssen, so wollen wir das Symbol $\left(\dfrac{E}{2}\right)$ gleich dem System:
\[
\Tag{(3)}
\left(\frac{E}{2}\right) = ((-1)^{\beta}, (-1)^{\gamma})
\]
setzen, welches die vier Werte $(+1, +1)$, $(-1, -1)$, $(+1, -1)$, $(-1, +1)$ haben kann; dann ist $E$ stets und nur dann eine Quadratzahl, also $\left(\dfrac{E}{2}\right) = +1$, wenn das ihm gleiche System auf der rechten Seite gleich $(+1, +1)$ ist.

Betrachtet man die Gleichung $E = (-1)^{\beta}·e^{4\gamma}$ zuerst modulo~$4$, und hierauf die aus ihr folgende $E^{2} = e^{8\gamma}$ für den Modul~$16$, so ergeben sich, da $e^{4\gamma} \equiv 1\ (\mod.~4)$, $e^{8\gamma} \equiv 1 + 8\gamma\ (\mod.~16)$ ist, die Kongruenzen:
\begin{gather*}
E \equiv (-1)^{\beta} \equiv (1 - 2)^{\beta} \equiv 1 - 2\beta\ (\mod.~4) \\
\Tag{(4)}
\frac{E - 1}{2} \equiv \beta,\quad
\frac{E^{2} - 1}{8} \equiv \gamma\ (\mod.~2).
\end{gather*}
Dadurch erhält man also aus~\Eq{(3)} auch die folgende Darstellung des \Example{50}Legendreschen Zeichens in diesem Falle:
\[
\Tag{(5)}
\left(\frac{E}{2}\right) = \left((-1)^{\efrac{E-1}{2}}, (-1)^{\efrac{E^{2}-1}{8}}\right).
\]

Zwei Einheiten
\[
\Tag{(6)}
E = (-1)^{\beta} e^{4\gamma} \quad\text{und}\quad
E'= (-1)^{\beta'} e^{4\gamma'}
\]
sind stets und nur dann modulo~$8$ kongruent, wenn $\beta \equiv \beta'$ und $\gamma \equiv \gamma'\ (\mod.~2)$ sind. Sind also $E$~und~$E'$ modulo~$8$ kongruent, so ist
\[
\Tag{(6^{a})}
\left(\frac{E}{2}\right) = \left(\frac{E'}{2}\right).
\]
\Pg{262} Ist also $E = 8n + \epsilon$, wo $\epsilon = 1$, $3$,~$5$,~$7$ sein kann, so ergibt sich:
\[
\Tag{(7)}
\left(\frac{E}{2}\right)
  = \left((-1)^{\efrac{\epsilon-1}{2}}, (-1)^{\efrac{\epsilon^{2}-1}{8}}\right),
\]
und da in den vier unterschiedenen Fällen das rechts stehende Symbol bzw.\ gleich $(++)$, $(--)$, $(+-)$, $(-+)$ ist, so ergibt sich der Satz:
\begin{Theorem}
Das Symbol $\left(\dfrac{E}{2}\right)$ ist $(++)$, $(--)$, $(+-)$, $(-+)$, je nachdem $E = 8n+ 1$, $3$,~$5$,~$7$ ist.
\end{Theorem}

Da ferner für das Produkt der beiden Einheiten~\Eq{(6)}
\[
EE' = (-1)^{\beta+\beta'} e^{4(\gamma+\gamma')}
\]
ist, so besteht die folgende allgemeine Gleichung:
\[
\Tag{(8)}
\left(\frac{EE'}{2}\right) = \left(\frac{E}{2}\right) \left(\frac{E'}{2}\right);
\]
denn der gemeinsame Wert beider Seiten ist ja: $((-1)^{\beta+\beta'}, (-1)^{\gamma+\gamma'})$, wenn das Produkt zweier Systeme wie \aSeite{201} oben definiert wird.

Ist zweitens $p$ eine ungerade Primzahl und $E = w^{\beta} e^{\gamma}$ eine beliebige Einheit modulo~$p$, so ist nach dem Satze \aSeite{260}:
\[
\left(\frac{E}{p}\right) = (-1)^{\beta},
\]
oder, da $-1 = w^{\efrac{p-1}{2}}$ und $E \equiv w^{\beta}\ (\mod.~p)$ ist,
\[
\Tag{(9)}
\left(\frac{E}{p}\right) = w^{\beta·\efrac{p-1}{2}} \equiv E^{\efrac{p-1}{2}}\ (\mod.~p);
\]
es besteht also der folgende Satz, das sog.\ \so{\Example{22}Eulersche Kriterium:}
\begin{Theorem}
Eine Einheit~$E$ ist quadratischer Rest oder Nichtrest für eine ungerade Primzahl~$p$, je nachdem $E^{\efrac{p-1}{2}}$ modulo~$p$ kongruent $+1$ oder~$-1$ ist. Das Symbol $\left(\dfrac{E}{p}\right)$ ist also gleich dem absolut kleinsten Reste von $E^{\efrac{p-1}{2}}$ modulo~$p$.
\end{Theorem}

Hieraus ergeben sich sofort die beiden Folgerungen: \Pg{263}
\begin{Theorem}
Sind $E$~und~$E'$ modulo~$p$ kongruent, so ist
\[
\Tag{(10)}
\left(\frac{E}{p}\right) = \left(\frac{E'}{p}\right).
\]

Sind $E$~und~$E'$ beliebige Einheiten, so ist stets
\[
\Tag{(11)}
\left(\frac{EE'}{p}\right) = \left(\frac{E}{p}\right) \left(\frac{E'}{p}\right);
\]
\end{Theorem}
denn im ersten Falle ist ja $E^{\efrac{p-1}{2}} \equiv {E'}^{\efrac{p-1}{2}}\ (\mod.~p)$, im zweiten ist der gemeinsame Wert beider Symbole kongruent~$(EE')^{\efrac{p-1}{2}}$. Speziell ergibt sich für $E' = E$ die selbstverständliche Folgerung, daß für jede Einheit~$E$
\[
\Tag{(11^{a})}
\left(\frac{E^{2}}{p}\right) = +1
\]
ist.

Es brauchen hiernach nur die modulo~$p$ inkongruenten Einheiten $1$,~$2$,~\dots~$p - 1$ oder die ihnen modulo~$p$ abgesehen von der Reihenfolge kongruenten $(p - 1)$-ten Einheitswurzeln
\[
1,\ w,\ w^{2},\ \dots\ w^{p-2}
\]
auf ihren quadratischen Charakter untersucht zu werden. Unter den letzteren sind nun offenbar genau die Hälfte, nämlich die geraden Potenzen
\[
\Tag{(12)}
1,\ w^{2},\ w^{4},\ \dots\ w^{p-3}
\]
Reste, während die $\dfrac{p - 1}{2}$ ungeraden Potenzen
\[
\Tag{(12^{a})}
w,\ w^{3},\ \dots\ w^{p-2}
\]
Nichtreste sind. Es ist leicht, die beiden Gleichungen des $\left(\dfrac{p - 1}{2}\right)$-ten Grades aufzustellen, denen die Reste bzw.\ die Nichtreste genügen. Ist nämlich
\[
\bar{w} = w^{2\alpha+\epsilon},
\]
wo $\epsilon = 0$ oder $1$ ist, je nachdem $w\Sic{90}$ ein Rest oder Nichtrest ist, so ist ja
\[
\bar{w}^{\efrac{p-1}{2}} = (-1)^{\epsilon},
\]
\Pg{264} \dh\ gleich $+1$~oder~$-1$, je nachdem $\epsilon$ Null oder Eins ist. Setzen wir also ein für alle Male
\[
\pi = \frac{p - 1}{2}
\]
so ergibt sich der folgende einfache Satz:
\begin{Theorem}
Unter den $p - 1 = 2\pi$ verschiedenen Einheitswurzeln gibt es genau $\pi$ quadratische Reste und ebensoviele Nichtreste, und sie sind die sämtlichen Wurzeln der beiden Gleichungen \Ord{$\pi$}{-ten} Grades:
\[
\Tag{(13)}
x^{\pi} - 1 = 0 \quad\text{und}\quad
x^{\pi} + 1 = 0,
\]
deren linke Seiten die beiden Faktoren sind, in welche die Funktion
\[
x^{p-1} - 1 = (x^{\pi} - 1) (x^{\pi} + 1)
\]
zerfällt.
\end{Theorem}

Aus den beiden Zerlegungsgleichungen
\[
\Tag{(13^{a})}
x^{\pi} - 1 = \prod (x - w^{2\alpha}),\quad
x^{\pi} + 1 = \prod (x - w^{2\alpha+1})
\]
ergibt sich für $x = 0$:
\[
\Tag{(14)}
\prod w^{2\alpha} = (-1)^{\pi-1},\quad
\prod w^{2\alpha+1} = (-1)^{\pi} ,
\]
und für jedes $p > 3$ liefert die Vergleichung der Koeffizienten von~$x^{\pi-1}$ in~\Eq{(13^{a})} die Gleichungen:
\[
\Tag{(14^{a})}
\sum w^{2\alpha} = 0,\quad
\sum w^{2\alpha+1} = 0.
\]

Es sei
\[
\Tag{(15)}
w^{(1)^{2}},\ w^{(2)^{2}},\ \dots\ w^{(\pi)^{2}}
\]
das vollständige System aller $\pi$ verschiedenen quadratischen Reste unter den $p - 1$ Einheitswurzeln; dann sind die $2\pi = p - 1$ Einheitswurzeln
\[
\Tag{(15^{a})}
±w^{(1)},\ ±w^{(2)},\ \dots\ ±w^{(\pi)}
\]
alle voneinander verschieden; denn nur dann könnte ja $±w^{(i)} = ±w^{(k)}$ sein, wenn $w^{(i)^{2}} = w^{(k)^{2}}$, wenn also $k = i$ wäre, und die beiden Zahlen $+w^{(i)}$~und~$-w^{(i)}$ sind ja stets voneinander verschieden. Also bilden die \Pg{265} $p - 1$ Zahlen~\Eq{(15^{a})} ein vollständiges System aller verschiedenen $(p - 1)$-ten Einheitswurzeln. Da man jede der beiden Quadratwurzeln aus $w^{(i)^{2}}$ durch $+w^{(i)}$ bezeichnen kann, so erhält man $2^{\pi}$ verschiedene solche Systeme $(w^{(1)}, w^{(2)}, \dots w^{(\pi)})$, die ich \so{\Example{38}Halbsysteme} nennen will. Jedes der $2^{\pi}$~Halbsysteme geht aus einem unter ihnen durch Veränderung seiner Vorzeichen hervor. Speziell ist $(1, w, w^{2}, \dots w^{\pi-1})$ ein solches Halbsystem, da ja die Quadrate $(1, w^{2}, w^{4}, \dots w^{p-3})$ alle verschieden sind; aber auch die Einheitswurzeln $(w_{1}, w_{2}, \dots w_{\pi})$, welche modulo~$p$ den $\dfrac{p - 1}{2}$ ersten Zahlen $(1, 2, \dots \pi)$ kongruent sind, bilden ein Halbsystem, weil für zwei solche Einheitswurzeln niemals $w_{i} = -w_{k}$ oder $w_{i} + w_{k} = 0$ sein kann, da ja sonst für ihre Anfangsglieder $i + k$ durch $p$ teilbar sein müßte, während doch beide positiv und kleiner als $\dfrac{p}{2}$ sind.

Mit Hilfe dieser Halbsysteme kann man einen neuen Ausdruck für den quadratischen Charakter~$\left(\dfrac{\bar{w}}{p}\right)$ einer beliebigen Einheitswurzel herleiten, welcher für die weiteren Betrachtungen von fundamentaler Bedeutung ist. Ist nämlich $(w^{(1)}, w^{(2)}, \dots w^{(\pi)})$ ein beliebiges Halbsystem und $\bar{w}$ irgendeine Einheitswurzel, so ist auch $(w w^{(1)}\Sic{91}, \bar{w} w^{(2)}, \dots \bar{w} w^{(\pi)})$ ein Halbsystem, da ja aus jeder Gleichung $w w^{(i)}\Sic{92} = ±\bar{w} w^{(k)}$ sich $w^{(i)} = ±w^{(k)}$ ergeben würde; und da sich dieses Halbsystem von dem vorigen nur durch die Vorzeichen und die Reihenfolge unterscheiden kann, so bestehen die folgenden Gleichungen:
\[
\Tag{(16)}
\begin{aligned}
\bar{w} w^{(1)}   &= \epsilon_{1}   w^{(1')} \\
\bar{w} w^{(2)}   &= \epsilon_{2}   w^{(2')} \\
\DotRow{2} \\
\bar{w} w^{(\pi)} &= \epsilon_{\pi} w^{(\pi')},
\end{aligned}
\]
wo die $\epsilon_i = ±1$ und die Indizes $(1', 2', \dots \pi')$ die Zahlen $(1, 2, \dots \pi)$ in anderer Reihenfolge bedeuten. Multipliziert man diese Gleichungen miteinander und hebt mit dem Faktor $(w^{(1)} \dots w^{(\pi)})$, so ergibt sich die Gleichung:
\[
\bar{w}^{\pi}
  = \left(\frac{\bar{w}}{p}\right)
  = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi}.
\]

\Pg{266} Ist also $\mu$ die Anzahl der Vorzeichen~$-1$ auf der rechten Seite, so folgt:
\[
\left(\frac{\bar{w}}{p}\right) = (-1)^{\mu}.
\]
So ergibt sich der folgende Satz, welcher \so{das Gausssche Lemma} genannt werden soll, weil dasselbe zuerst von Gauss in seinem wichtigsten Spezialfall bewiesen worden ist:
\begin{Theorem}
Ist $(w^{(i)})$ ein ganz beliebiges Halbsystem und $\bar{w}$ irgendeine Einheitswurzel, so ist stets
\[
\Tag{(17)}
\left(\frac{\bar{w}}{p}\right) = (-1)^{\mu},
\]
wenn $\mu$ die Anzahl der Zeichenwechsel ist, um welche sich das Halbsystem~$(\bar{w} w^{(i)})$ von dem Halbsysteme~$(w^{(i)})$ unterscheidet.
\end{Theorem}

Da jede durch $p$ nicht teilbare Zahl~$c$ ihrer Einheitswurzel~$w_{c}$ modulo~$p$ kongruent ist, so gelten alle soeben für die Einheitswurzeln bewiesenen Sätze auch für alle Einheiten modulo~$p$. Diese brauchen daher hier nur ausgesprochen zu werden:
\begin{Theorem}
Eine Zahl $c \equiv g^{\beta}\ (\mod.~p)$ ist stets und nur dann quadratischer Rest modulo~$p$, wenn ihr Index~$\beta$ modulo~$p$ gerade ist; daher ist $c$ Rest oder Nichtrest, je nachdem
\[
\Tag{(18)}
c^{\efrac{p-1}{2}} \equiv +1 \quad\text{oder}\quad -1\ (\mod.~p)
\]
ist. (Eulersches Kriterium.) Unter den modulo~$p$ inkongruenten Zahlen $1$,~$2$,~\dots~$p - 1$ gibt es also stets gleich viele Reste und Nichtreste, welche im folgenden immer durch:
\[
a_{1},\ a_{2},\ \dots\ a_{\pi} \quad\text{bzw.}\quad
b_{1},\ b_{2},\ \dots\ b_{\pi}
\]
bezeichnet werden sollen. Dieselben sind die sämtlichen inkongruenten Wurzeln, welche die Kongruenzen:
\[
\Tag{(19)}
\begin{alignedat}{4}
x^{\pi} - 1 &\equiv (x - a_{1})&&(x - a_{2})&& \dots (x - a_{\pi}) &&\equiv 0 \\
x^{\pi} + 1 &\equiv (x - b_{1})&&(x - b_{2})&& \dots (x - b_{\pi}) &&\equiv 0
\end{alignedat}
\quad (\mod.~p)
\]
besitzen. \Pg{267}

Sowohl die Summe aller Reste als auch die Summe aller Nichtreste ist durch $p$ teilbar, sobald $p > 3$ ist, für ihre Produkte bestehen die Kongruenzen:
\[
a_{1} a_{2} \dots a_{\pi} \equiv (-1)^{\efrac{p+1}{2}},\quad
b_{1} b_{2} \dots b_{\pi} \equiv (-1)^{\efrac{p-1}{2}} \ (\mod.~p).
\]
\end{Theorem}

So sind \zB\ für den Modul $p = 7$, wie eine leichte Rechnung zeigt,
\[
(1, 2, 4) \quad\text{alle Reste,} \qquad
(3, 5, 6) \quad\text{alle Nichtreste.}
\]
Ebenso sind modulo~$11$,
\[
(1, 3, 4, 5, 9) \quad\text{die Reste,} \qquad
(2, 6, 7, 8, 10) \quad\text{die Nichtreste;}
\]
für den Modul~$13$ ergibt sich
\[
(a_{i}) = (1, 3, 4, 9, 10, 12), \qquad
(b_{i}) = (2, 5, 6, 7, 8, 11),
\]
und für die Primzahl~$17$
\[
(a_{i}) = (1, 2, 4, 8, 9, 13, 15, 16), \quad
(b_{i}) = (3, 5, 6, 7, 10, 11, 12, 14).
\]
Für den Modul~$11$ genügen \zB\ die Reste und die Nichtreste den beiden Kongruenzen:
\[
\begin{aligned}
x^{5} - 1 &\equiv (x-1)(x-3)(x-4)(x-5)(x-9) \\
x^{5} + 1 &\equiv (x-2)(x-6)(x-7)(x-8)(x-10)
\end{aligned}
\quad (\mod.~11).
\]
In den angeführten Beispielen überzeugt man sich sofort, daß die Summe der Reste bzw.\ der Nichtreste jedesmal durch die betreffende Primzahl teilbar ist, und für die entsprechenden Produkte erhält man \zB\ für die Moduln $7$,~$11$ und~$13$ die Kongruenzen: {\small
\begin{alignat*}{3}
\prod a_{i} &= 1·2·4         \equiv +1      &\prod b_{i} &= 3·5·6        \equiv -1  &&(\mod.~7),  \\
\prod a_{i} &= 1·3·4·5·9     \equiv +1      &\prod b_{i} &= 2·6·7·8·10   \equiv -1  &&(\mod.~11), \\
\prod a_{i} &= 1·3·4·9·10·12 \equiv -1\quad &\prod b_{i} &= 2·5·6·7·8·11 \equiv +1\ &&(\mod.~13).
\end{alignat*}
}

Man kann aus der Reihe $(1, 2, \dots p - 1)$ auf $2^{\pi}$ verschiedene Arten ein Halbsystem $(c^{(1)}, c^{(2)}, \dots c^{(\pi)})$ so auswählen, daß die $p - 1$ Zahlen $(±c^{(i)})$ ein vollständiges System inkongruenter Einheiten bilden. So sind \zB\ die $\pi$ Zahlen $(1, g, g^{2}, \dots g^{\pi-1})$, aber auch die $\pi$ ersten Zahlen $(1, 2, \dots \pi)$ ein solches Halbsystem, und \Pg{268} speziell für dieses letztere hat Gauss sein Lemma aufgestellt und bewiesen. Ist nämlich $c$ irgendeine Einheit modulo~$p$, und reduziert man die $\pi$ Produkte $(1·c, 2·c, \dots \pi·c)$ modulo~$p$ auf ihre absolut kleinsten Reste $(\epsilon_{1}·1', \epsilon_{2}·2', \dots \epsilon_{\pi} \pi')$ modulo~$p$, so folgt aus dem \aSeite{265} allgemein bewiesenen Gaussschen Lemma, daß:
\[
\Tag{(20)}
\left(\frac{c}{p}\right) = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi} = (-1)^{\mu}
\]
ist, wenn $\mu$ die Anzahl derjenigen Produkte~$ic$ angibt, deren absolut kleinster Rest~$\epsilon_{i} i'$ negativ, für welche also $\epsilon_{i} = -1$ ist.

Wählt man statt der \emph{absolut} kleinsten Reste der Produkte~$ic$ jedesmal ihre kleinsten \emph{positiven} Reste, so entsprechen allen und nur den Produkten, deren absolut kleinste Reste vorher negativ waren, jetzt positive Reste, welche größer als~$\pi$, \dh\ größer als $\dfrac{p - 1}{2}$ sind. Wir können also das Gausssche Lemma auch folgendermaßen aussprechen:
\begin{Theorem}
Reduziert man die $\pi$ Produkte $(c, 2c, \dots \pi c)$ auf ihre kleinsten positiven Reste modulo~$p$, so ist $\left(\dfrac{c}{p}\right)$ gleich~$+1$ oder gleich~$-1$, je nachdem die Anzahl der über $\dfrac{p - 1}{2}$ liegenden Reste gerade oder ungerade ist.
\end{Theorem}

Es sei \zB\ $p = 17$, also $\pi = 8$ und $c = 5$; bildet man dann die kleinsten positiven Reste der acht ersten Multipla von~$5$, indem man sukzessive $5$ addiert und nach Bedarf $17$ abzieht, so erhält man die Reihe:
\[
5,\ 10,\ 15,\ 3,\ 8,\ 13,\ 1,\ 6;
\]
und da in ihr drei Zahlen größer als $8$ sind, so ergibt sich $\left(\dfrac{5}{17}\right) = -1$.

Ist $p = 13$, $\pi = 6$, $c = 10$, so folgt aus der entsprechend gebildeten Reihe:
\[
10,\ 7,\ 4,\ 1,\ 11,\ 8,
\]
da sie vier oberhalb $6$ liegende Zahlen enthält, daß $\left(\dfrac{10}{13}\right) = +1$ ist, und in der Tat ergibt sich sofort \Pg{269}
\[
6^{2} \equiv 10\ (\mod.~13).
\]

Man erkennt so, wie einfach sich für ein nicht zu großes $p$ die Bestimmung des quadratischen Charakters mittels des Gaussschen Lemmas gestaltet.

\Sect{11-2}{\S~2.}{Die beiden Ergänzungssätze und das quadratische Reziprozitätsgesetz.}{§ 2. Die beiden Ergänzungssätze und das quadratische Reziprozitätsgesetz.}

Es sei jetzt $E$ eine beliebige absolut ganze rationale Zahl, welche durch $p$ nicht teilbar ist. Dann reduziert sich die Bestimmung des Legendreschen Symboles $\left(\dfrac{E}{p}\right)$ vollständig auf die drei speziellen Fälle, daß $E = -1$,~$2$, oder~$q$ ist, wo $q$~irgendeine ungerade Primzahl bedeutet, \dh\ auf die drei einfachsten Symbole:
\[
\Tag{(1)}
\left(\frac{-1}{p}\right),\quad
\left(\frac{2}{p}\right),\quad
\left(\frac{q}{p}\right).
\]
Setzt man nämlich
\[
E = PQ^{2},
\]
wo $Q^{2}$ die größte in $E$ enthaltene rationale Quadratzahl ist, also
\[
P = ±qr \dots s
\]
lauter einfache Primfaktoren enthält, unter denen auch $2$ vorkommen kann, so besteht wegen \Eq{(11)}~und~\Eq{(11^{a})} \aSeite{263} die Gleichung:
\[
\left(\frac{E}{p}\right)
  = \left(\frac{P}{p}\right)
  = \left(\frac{±1}{p}\right) \left(\frac{q}{p}\right) \dots \left(\frac{r}{p}\right)\Sic{93},
\]
es sind also in der Tat nur jene drei einfachen Symbole~\Eq{(1)} genauer zu untersuchen.

Der Wert der beiden ersten Symbole $\left(\dfrac{-1}{p}\right)$ und $\left(\dfrac{2}{p}\right)$ kann für eine beliebige Primzahl~$p$ leicht bestimmt werden: Da nämlich zunächst
\[
-1 = w^{\efrac{p-1}{2}}
\]
ist, also den Index~$\dfrac{p - 1}{2}$ hat, so ist $-1$ eine $p$-adische Quadratzahl \Pg{270} oder nicht, je nachdem $\dfrac{p - 1}{2}$ gerade oder ungerade, je nachdem also $p$ von der Form $4n + 1$ oder $4n + 3$ ist. Es ergibt sich also der folgende sog.\ \so{erste Ergänzungssatz}:
\begin{Theorem}
Die Zahl~$-1$ ist quadratischer Rest aller Primzahlen $5$,~$13$, $17$, $29$, $37$,~\dots\ von der Form $4n + 1$, quadratischer Nichtrest aller Primzahlen $3$,~$7$, $11$, $19$, $23$,~\dots\ von der Form~$4n + 3$.
\end{Theorem}

Auch aus dem Gaussschen Lemma folgt dieser Ergänzungssatz unmittelbar: Ist nämlich $(w^{(1)}, w^{(2)}, \dots w^{(\pi)})$ ein beliebiges Halbsystem, und $\bar{w} = -1$, so enthält das Halbsystem
\[
(\bar{w} w^{(i)}) = (-w^{(1)}, -w^{(2)}, \dots -w^{(\pi)})
\]
gegen das vorige genau $\pi$ Zeichenwechsel, \dh\ es ist
\[
\Tag{(2)}
\left(\frac{-1}{p}\right) = (-1)^{\pi} = (-1)^{\efrac{p-1}{2}}.
\]

Auch den zweiten Ergänzungssatz, \dh\ den Wert des Symboles $\left(\dfrac{2}{p}\right)$ liefert das Gausssche Lemma ohne weiteres. Setzt man nämlich in dem Satze \aSeite{268} $c = 2$, so sind alle $\pi$ Produkte $(2, 4, \dots 2\pi)$ kleiner als~$p$, also ihre eigenen kleinsten positiven Reste modulo~$p$. Von ihnen sind die $\left[\dfrac{\pi}{2}\right]$ ersten $2$,~$4$,~\dots\ $2\left[\dfrac{\pi}{2}\right]$ offenbar nicht größer als~$\pi$, während die $\pi - \left[\dfrac{\pi}{2}\right]$ folgenden sämtlich über $\pi$ liegen. Bezeichnet man also wieder wie \aSeite{238}~\Eq{(5)} durch $\left\{\dfrac{\pi}{2}\right\}$ die kleinste ganze Zahl, welche $\geqq \dfrac{\pi}{2}$ ist, und beachtet, daß dann offenbar stets
\[
\left[\frac{\pi}{2}\right] + \left\{\frac{\pi}{2}\right\} = \pi \quad\text{also}\quad
\left\{\frac{\pi}{2}\right\} = \pi - \left[\frac{\pi}{2}\right]
\]
ist, so ergibt sich für das zu untersuchende Legendresche Zeichen die folgende allgemeine Bestimmung:
\[
\left(\frac{2}{p}\right)
  = (-1)^{\bigl\{\efrac{\pi}{2}\bigr\}}
  = (-1)^{\bigl\{\efrac{p-1}{4}\bigr\}}.
\]
\Pg{271} Setzt man $p = 8n + \epsilon$, wo $\epsilon= 1 $,~$3$, $5$,~$7$ sein kann, so ist
\[
\left\{\frac{p - 1}{4}\right\}
  = 2n + \left\{\frac{\epsilon - 1}{4}\right\}
  \equiv \left\{\frac{\epsilon - 1}{4}\right\}\ (\mod.~2),
\]
und da in den vier unterschiedenen Fällen $\dfrac{\epsilon - 1}{4}$ gleich $0$,~$\dfrac{1}{2}$, $1$,~$\dfrac{3}{2}$, also $\left\{\dfrac{\epsilon - 1}{4}\right\} = 0$, $1$, $1$,~$2$ wird, so kann jener zweite Ergänzungssatz folgendermaßen ausgesprochen werden:
\begin{Theorem}
Die gerade Primzahl~$2$ ist quadratischer Rest aller Primzahlen von der Form $8n ± 1$ und quadratischer Nichtrest aller Primzahlen von der Form~$8n ± 5$.
\end{Theorem}

Benützt man endlich noch die Tatsache, daß offenbar stets:
\[
\left\{\frac{p - 1}{4}\right\}
  \equiv \frac{p^{2} - 1}{8}
  = \frac{(p - 1)(p + 1)}{8}\ (\mod.~2)
\]
ist, da diese Kongruenz in den vier hier allein zu unterscheidenden Fällen $p \equiv ±1$ bzw.\ $p \equiv ±5\ (\mod.~8)$ richtig ist, so kann derselbe Ergänzungssatz auch in der Form:
\[
\Tag{(3)}
\left(\frac{2}{p}\right) = (-1)^{\efrac{p^{2}-1}{8}}
\]
ausgesprochen werden.

Schreibt man die Primzahl~$p$ für den Bereich von $2$ in der Form:
\[
p = (-1)^{\beta} e^{4\gamma}\ (2),
\]
wo nach \Eq{(4)} \aSeite{261}:
\[
\frac{p - 1}{2} \equiv \beta,\quad
\frac{p^{2} - 1}{8} \equiv \gamma\ (\mod.~2)
\]
ist, so ergibt sich aus der Darstellung des Symboles~$\left(\dfrac{p}{2}\right)$ in \Eq{(5)}~\aSeite{261} jetzt die folgende Gleichung:
\[
\Tag{(4)}
\biggl(\frac{p}{2}\biggr)
   = \biggl(\!\biggl(\frac{-1}{p}\biggr), \biggl(\frac{2}{p}\biggr)\!\biggr).
\]

Es gilt also der allgemeine Satz: \Pg{272}
\begin{Theorem}
Eine Primzahl~$p$ ist stets und nur dann quadratischer Rest, zu~$2$, wenn sowohl $-1$ als $2$ quadratische Reste zu $p$ sind.
\end{Theorem}

Ich wende mich nun zur Untersuchung der dritten Frage, nach dem Werte des Symboles $\left(\dfrac{q}{p}\right)$, wenn $q$~und~$p$ zwei beliebige ungerade Primzahlen sind. Die vollständige Antwort darauf wird durch einen der wichtigsten Sätze der Zahlentheorie gegeben, welcher wegen seiner Symmetrie in bezug auf die beiden in ihm auftretenden Primzahlen $p$~und~$q$ den Namen des \so{Reziprozitätsgesetzes} erhalten hat. Er läßt sich folgendermaßen aussprechen:
\begin{Theorem}
Sind $p$ und $q$ zwei positive ungerade Primzahlen, von denen wenigstens eine die Form $4n + 1$ hat, so ist stets
\[
\Tag{(5)}
\left(\frac{p}{q}\right) = \left(\frac{q}{p}\right),
\]
\dh\ $p$ ist Rest (Nichtrest) von~$q$, wenn $q$~Rest (Nichtrest) von~$p$ ist. Haben aber beide Primzahlen die Form~$4n + 3$, so ist
\[
\Tag{(5^{a})}
\left(\frac{p}{q}\right) = -\left(\frac{q}{p}\right),
\]
\dh\ $p$ ist Rest (Nichtrest) von~$q$, wenn $q$~Nichtrest (Rest) von~$p$ ist.
\end{Theorem}

Offenbar kann dieser Satz in der für beide Fälle gültigen symmetrischen Form:
\[
\Tag{(5^{b})}
\left(\frac{p}{q}\right) \left(\frac{q}{p}\right)
  = (-1)^{\efrac{p-1}{2}·\efrac{q-1}{2}}
\]
ausgesprochen werden, denn der Exponent $\dfrac{p - 1}{2}·\dfrac{q - 1}{2}$ von~$(-1)$ ist dann und nur dann ungerade, wenn $p$~und~$q$ beide die Form~$4n + 3$ haben; nur in diesem Falle ist also das Produkt links gleich~$-1$, anderenfalls aber stets~$+1$.

Nach diesem Satze ist \zB:
\[
\left(\frac{3}  {7}\right) = -\left(\frac {7} {3}\right),\quad
\left(\frac{13} {7}\right) =  \left(\frac {7}{13}\right),\quad
\left(\frac{17}{29}\right) =  \left(\frac{29}{17}\right),
\]
\Pg{273} weil im ersten Falle beide Primzahlen die Form $4n + 3$ haben, während in den beiden anderen eine bzw.\ beide von der Form $4n + 1$ sind.

\Sect{11-3}{\S~3.}{Erster Beweis des quadratischen Reziprozitätsgesetzes.}{§ 3. Erster Beweis des quadratischen Reziprozitätsgesetzes.}

Der Beweis des Reziprozitätsgesetzes ist zuerst von Gauss vollständig und streng geführt worden. Im Laufe seines Lebens gelang es ihm, acht verschiedene Beweise für dieses "`theorema fundamentale"' zu geben, und dieser merkwürdige Satz hat seit Gauss so stark die Geister gefesselt, daß die Zahl der Beweise jetzt auf über fünfzig gestiegen ist; indessen lassen sich fast alle in die fünf durch jene Gaussschen Beweise charakterisierten Klassen einordnen. Ich will hier nur zwei im wesentlichen von Kronecker herrührende Beweise dieses Gesetzes geben, welche beide auf dem Gaussschen Lemma beruhen und in naher Beziehung zum dritten Gaussschen Beweise stehen.

Jede rationale Zahl~$\alpha$, welche nicht selbst ganz ist, liegt stets zwischen zwei aufeinanderfolgenden ganzen Zahlen, nämlich zwischen der nächst kleineren $[\alpha]$ und der nächst größeren~$\{\alpha\}$, und zwar liegt sie, wenn sie nicht ein ganzzahliges Multiplum von~$\dfrac{1}{2}$ ist, entweder der ersten oder der zweiten von ihnen näher. Hiernach können wir alle reellen Zahlen~$\alpha$, welche nicht ganzzahlige Vielfache von~$\dfrac{1}{2}$ sind, in zwei Klassen $K^{(+)}$~und~$K^{(-)}$ teilen, je nachdem $\alpha$ näher an $[\alpha]$ oder näher an $\{\alpha\}$ liegt, je nachdem also der absolute Wert von
\[
\alpha - [\alpha] \quad\text{oder von}\quad
\alpha - \{\alpha\}
\]
kleiner als $\dfrac{1}{2}$ ist. Wir könnten endlich alle ganzzahligen Multipla von~$\dfrac{1}{2}$ in eine dritte Klasse~$K^{(0)}$ rechnen; jedoch werden diese Zahlen in der folgenden Untersuchung niemals vorkommen. Wir wollen das Symbol
\[
\Tag{(1)}
((\alpha)) \quad\text{gleich}\quad +1 \quad\text{oder gleich}\quad -1
\]
setzen, je nachdem $\alpha$ der Klasse $K^{(+)}$~oder~$K^{(-)}$ angehört. Dann \Pg{274} besteht für den Wert dieses Symbols immer die Gleichung:
\[
\Tag{(2)}
((\alpha)) = (-1)^{[2\alpha]}.
\]
Gehört nämlich $\alpha$ der ersten bzw.\ der zweiten Klasse an, so ist ja
\[
\alpha = [\alpha] + \frac{\delta}{2} \quad\text{bzw.}\quad
\alpha = \{\alpha\} - \frac{\delta}{2},
\]
wo beide Male $0 < \delta < 1$ ist, und hieraus folgt:
\[
2\alpha = 2[\alpha] + \delta \quad\text{bzw.}\quad
2\alpha = 2\{\alpha\} - \delta,
\]
\dh\ man erhält in den beiden unterschiedenen Fällen für die nächst kleinere ganze Zahl an~$2\alpha$
\[
[2\alpha] = 2[\alpha] \quad\text{bzw.}\quad
[2\alpha] = 2\{\alpha\} - 1;
\]
dieselbe ist also gerade oder ungerade, je nachdem $\alpha$ zur ersten oder zur zweiten Klasse gehört, und hieraus folgt die Richtigkeit der Gleichung~\Eq{(2)}.

Es sei nun $\alpha$ ein positiver Bruch; bezeichnen wir dann für eine beliebige von Null verschiedene Zahl~$a$ durch
\[
\Tag{(3)}
\sgn(a) \quad\text{die Einheit}\quad +1 \quad\text{oder}\quad -1,
\]
je nachdem $a$ positiv oder negativ ist, so können wir den Wert unseres Symboles~$((\alpha))$ auch folgendermaßen ausdrücken:
\[
\Tag{(4)}
\begin{aligned}
((\alpha)) &= \sgn (1 - 2\alpha) (2 - 2\alpha) \dots \\
           &= \sgn \prod_{g} (g - 2\alpha),
\end{aligned}
\]
wo das Produkt soweit zu erstrecken ist, als die Faktoren $g - 2\alpha$ noch negativ werden, \dh\ offenbar auf die Werte $g = 1$, $2$,~\dots~$[2\alpha]$. Da dann nämlich rechts genau $[2\alpha]$ negative Faktoren stehen, so ist das Vorzeichen dieser Produkte gleich~$(-1)^{[2\alpha]}$, also wirklich gleich~$((\alpha))$. Es werde aber bemerkt, daß in~\Eq{(4)} die Multiplikation auch über $g = [2\alpha]$ hinaus beliebig weit erstreckt werden kann, da ja alle späteren Faktoren positiv sind. Dividiert man endlich jeden der rechtsstehenden Faktoren durch die \emph{positive} Zahl~$2$, so wird das Vorzeichen ja \Pg{275} nicht geändert, und wir können die Gleichung~\Eq{(4)} folgendermaßen schreiben:
\[
\Tag{(4^{a})}
((\alpha)) = \sgn \prod_{g=1}^{g \geqq [2\alpha]} \left(\frac{g}{2} - \alpha\right).
\]
Setzen wir für alle Zahlen $\alpha = g\dfrac{1}{2}$ der dritten Klasse~$K^{(0)}$\; $((\alpha)) = 0$, und ist entsprechend $\sgn(0) = 0$, so gilt die Gleichung~\Eq{(4^{a})} offenbar auch für die Zahlen von~$K^{(0)}$, da für sie die linke Seite und ein Faktor der rechten gleich Null wird. Jedoch wird dieser Fall, wie oben erwähnt wurde, im Folgenden nicht gebraucht.

Mit Hilfe dieses Satzes wird nun das Reziprozitätsgesetz leicht folgendermaßen bewiesen: Es seien $p$~und~$q$ zwei beliebige ungerade Primzahlen, und
\[
\Tag{(5)}
\pi =\frac{p - 1}{2}, \quad
\kappa = \frac{q - 1}{2};
\]
ist dann $(1, 2, \dots \pi)$ ein zu $p$ gehöriges Halbsystem, und reduziert man die $\pi$ Produkte $(q, 2q, \dots \pi q)$ modulo~$p$ auf ihre absolut kleinsten Reste, so erhält man das neue Halbsystem $(\epsilon_{1} 1', \epsilon_{2} 2', \dots \epsilon_{\pi} \pi')$, und dann ist nach dem Gaussschen Lemma \Seite{268}
\[
\Tag{(6)}
\left(\frac{q}{p}\right)
  = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi}
  = \prod_{1}^{\pi} \epsilon_{h}.
\]

Dieser erste Beweis besteht nun in einer Umformung des rechts stehenden Vorzeichenproduktes in ein anderes, aus dessen Form unmittelbar hervorgeht, daß es sich bei Vertauschung von $p$ mit $q$ nur mit $(-1)^{\pi\kappa}$ multipliziert, so daß also in der Tat $\left(\dfrac{p}{q}\right) = (-1)^{\pi\kappa} \left(\dfrac{q}{p}\right)$ folgt.

Schreibt man nämlich irgendeine der $\pi$~Kongruenzen
\[
\Tag{(7)}
qh \equiv \epsilon_{h} h'\ (\mod.~p),
\]
in welcher $h$~und~$h'$ beide der Reihe $1$,~$2$,~\dots~$\pi$ angehören, als Gleichung in der Form:
\[
\Tag{(7^{a})}
qh = \epsilon_{h} h' + pk,
\]
so folgt aus ihr \Pg{276}
\[
\Tag{(7^{b})}
\frac{qh}{p} = \epsilon_{h}·\frac{h'}{p} + k;
\]
da nun $\dfrac{h'}{p}$ positiv und kleiner als $\dfrac{1}{2}$ ist, so gehört der Bruch $\dfrac{qh}{p}$ zur Klasse $K^{(+)}$~oder~$K^{(-)}$, je nachdem $\epsilon_{h}$ gleich~$+1$ oder~$-1$ ist, \dh\ es ist für jede der $\pi$ Einheiten~$\epsilon_{h}$
\[
\Tag{(8)}
\epsilon_{h} = \left(\!\left(\frac{qh}{p}\right)\!\right).
\]

Ersetzt man nun in~\Eq{(4^{a})} $\alpha$ durch $\dfrac{qh}{p}$ und dividiert dann, was ja erlaubt ist, jeden der Faktoren durch das positive~$q$, so ergibt sich für $\epsilon_{h}$ die folgende Darstellung:
\[
\Tag{(9)}
\epsilon_{h}
  = \sgn \prod_{g=1}^{g \geqq \left[\frac{2qh}{p}\right]} \left(\frac{g}{2} - \frac{qh}{p}\right)
  = \sgn \prod_{g=1}^{2\kappa} \left(\frac{g}{2q} - \frac{h}{p}\right),
\]
weil ja für jedes~$h$\; $2q\dfrac{h}{p} < 2q·\dfrac{1}{2}$, also $\left[\dfrac{2qh}{p}\right] \leqq q - 1 = 2\kappa$ ist. Läßt man in diesem Produkte~$g$ zuerst alle geraden und dann alle ungeraden Zahlen
\[
g = 2k = 2,\ 4,\ \dots\ 2\kappa \quad\text{bzw.}\quad
g = q - 2k = q - 2,\ q - 4,\ \dots\ 1
\]
durchlaufen, so zerlegt sich dasselbe folgendermaßen in zwei andere Produkte
\[
\Tag{(9^{a})}
\epsilon_{h} = \sgn \prod_{k=1}^{\kappa} \left(\frac{k}{q} - \frac{h}{p}\right)
  · \prod_{k=1}^{\kappa} \left(\frac{1}{2} - \frac{k}{q} - \frac{h}{p}\right),
\]
und aus~\Eq{(6)} ergibt sich für $\left(\dfrac{q}{p}\right)$ die Darstellung:
\[
\tag*{(10)}
\left(\frac{q}{p}\right)
  = \!\prod_{1}^{\pi}\! \epsilon_{h}
  = \sgn \prod_{h=1}^{\pi} \prod_{k=1}^{\kappa}
      \left(\frac{k}{q} - \frac{h}{p}\right)
  · \prod_{1}^{\pi} \prod_{1}^{\kappa}
      \left(\frac{1}{2} - \frac{k}{q} - \frac{h}{p}\right),
\]
in welcher jedes dieser zwei Produkte aus $\pi\kappa$~Faktoren besteht. Vertauscht man aber in dieser Gleichung $q$~und~$p$ miteinander, so bleibt das zweite Produkt offenbar ungeändert, während jedes der $\pi\kappa$~ersten Faktoren in $\left(\dfrac{h}{p} - \dfrac{k}{q}\right)$ übergeht, sich also mit $-1$ multipliziert. Hieraus \Pg{277} ergibt sich, daß in der Tat
\[
\left(\frac{p}{q}\right) = (-1)^{\pi\kappa} \left(\frac{q}{p}\right)
\]
ist; also ist das Reziprozitätsgesetz vollständig bewiesen.

\Sect{11-4}{\S~4.}{Zweiter Beweis für das Reziprozitätsgesetz.}{§ 4. Zweiter Beweis für das Reziprozitätsgesetz.}

In \Eq{(10)} des vorigen Paragraphen ist das Legendresche Symbol $\left(\dfrac{q}{p}\right)$ durch zwei Produkte dargestellt, von denen das zweite symmetrisch in bezug auf $p$~und~$q$ ist, also beim Übergange zu dem inversen Symbole $\left(\dfrac{p}{q}\right)$ ungeändert bleibt. Man kann sich nun leicht überzeugen, daß dieses Symbol schon allein durch das Vorzeichen jenes ersten Produktes dargestellt wird, so daß in~\Eq{(10)} das zweite Produkt einfach fortgelassen werden kann, da es immer positiv ist. Hierzu führt der folgende neue Beweis für das Reziprozitätsgesetz:

Auch hier gehe ich aus von der Kongruenz \Eq{(7)} \aSeite{275}:
\[
\Tag{(1)}
qh \equiv \epsilon_{h} h'\ (\mod.~p) \quad
\begin{Conditions}
(h, h' = 1, 2, \dots \pi)
\end{Conditions},
\]
wo wieder $\epsilon_{h} h'$ den absolut kleinsten Rest von~$qh$ modulo~$p$ bedeutet. Je nachdem hier $\epsilon_{h}$ gleich~$1$ oder gleich~$-1$ ist, läßt sich diese Kongruenz als Gleichung in der Form:
\[
\Tag{(2)}
qh = q_{h}p + h' \quad\text{bzw.}\quad
qh = q_{h}p + p - h'
\]
schreiben, wo in beiden Fällen
\[
\Tag{(3)}
q_{h} =\left[\frac{qh}{p}\right]
\]
die größte in $\dfrac{qh}{p}$ enthaltene ganze Zahl bedeutet, wie aus~\Eq{(2)} durch Division mit~$p$ unmittelbar folgt.

Es sei nun $p$~eine beliebige ungerade Primzahl, während $q = 2$ oder ungerade sein kann. Betrachten wir dann die Gleichungen~\Eq{(2)} als Kongruenzen modulo~$2$, so gehen sie über in:
\[
\Tag{(4)}
qh \equiv q_{h} + h' \quad\text{bzw.}\quad
qh \equiv q_{h} + h' + 1\ (\mod.~2)
\]
\Pg{278} und sie können also gemeinsam in der Form:
\[
\Tag{(4^{a})}
qh \equiv q_{h} + h' + \delta_{h}\ (\mod.~2)
\]
geschrieben werden, wo $\delta_{h} = 0$ oder~$1$ ist, je nachdem $\epsilon_{h}$ gleich~$+1$ oder~$-1$ ist. Hiernach ist $\sum_{1}^{\pi} \delta_{h} = \mu$, wenn wieder $\mu$ die Anzahl der negativen absolut kleinsten Reste modulo~$p$ in dem Systeme $(q, 2q, \dots \pi q)$ bedeutet. Den Kongruenzwert von~$\mu$ modulo~$2$, auf den es ja allein ankommt, kann man nun in den beiden unterschiedenen Fällen leicht bestimmen.

Nehmen wir nämlich zuerst $q = 2$ an, so sind in~\Eq{(4^{a})} alle $q_{h} = \left[\dfrac{2h}{p}\right] = 0$, weil stets $2h < p$ ist, und aus den so sich ergebenden $\pi$ Kongruenzen:
\[
0 \equiv h' + \delta_{h}\ (\mod.~2)\qquad
\begin{Conditions}
(h' = 1, 2, \dots \pi)
\end{Conditions}
\]
folgt durch Addition derselben:
\begin{gather*}
\mu + \sum h' = \mu + \frac{\pi(\pi + 1)}{2} \equiv 0\ (\mod.~2) \\
\mu \equiv \frac{p^{2} - 1}{8}\ (\mod.~2);
\end{gather*}
es ist also in diesem Falle:
\[
\Tag{(5)}
\left(\frac{2}{p}\right) = (-1)^{\mu} = (-1)^{\efrac{p^{2}-1}{8}},
\]
womit der zweite Ergänzungssatz nochmals bewiesen ist.

Ist dagegen auch $q$ ungerade, so geht die Kongruenz~\Eq{(4^{a})} über in:
\[
\Tag{(6)}
h \equiv q_{h} + h' + \delta_{h}\ (\mod.~2)\qquad
\begin{Conditions}
(h, h' = 1, 2, \dots \pi)
\end{Conditions},
\]
und durch Summation folgt, da $\sum h = \sum h'$ ist:
\[
\Tag{(6^{a})}
\mu = \sum \delta_{h} \equiv \sum q_{h} = \sum_{1}^{\pi} \left[\frac{qh}{p}\right].
\]
Die Auswertung der rechts stehenden Summe bereitete Gauss noch wesentliche Schwierigkeiten. Wir können jetzt aber sofort zeigen, daß für das durch \Eq{(6^{a})} bestimmte $\mu$ die Gleichung: \Pg{279}
\[
\Tag{(7)}
(-1)^{\mu} = \sgn \prod_{1}^{\kappa} \prod_{1}^{\pi} \left(\frac{k}{q} - \frac{h}{p}\right)
\]
besteht, so daß sich nach dem Gaussschen Lemma:
\[
\Tag{(8)}
\left(\frac{q}{p}\right)
  = \sgn \prod_{1}^{\kappa} \prod_{1}^{\pi} \left(\frac{k}{q} - \frac{h}{p}\right)
\]
ergibt. Multipliziert man nämlich jeden Faktor des in~\Eq{(7)} rechts stehenden Doppelproduktes mit dem positiven~$q$, so geht es über in:
\[
\sgn \prod_{h} \prod_{k} \left(k - \frac{hq}{p}\right),
\]
und hier erkennt man, daß für ein festes $h$ alle und nur die $\left[\dfrac{hq}{p}\right]$ Faktoren negativ sind, für welche $k = 1$, $2$,~\dots~$\left[\dfrac{hq}{p}\right]$ ist. Also hat in der Tat das Produkt in~\Eq{(7)} genau $\mu$ negative Faktoren, \dh\ die Richtigkeit der Gleichung~\Eq{(8)} ist erwiesen. Vertauscht man endlich in dieser Gleichung~\Eq{(8)} $q$~mit~$p$, so ergibt sich
\[
\Tag{(8^{a})}
\left(\frac{p}{q}\right)
  = \sgn \prod_{1}^{\kappa} \prod_{1}^{\pi} \left(\frac{h}{p} - \frac{k}{q}\right)
  = (-1)^{\efrac{p-1}{2}·\efrac{q-1}{2}} \left(\frac{q}{p}\right),
\]
und damit ist das Reziprozitätsgesetz zum zweiten Male bewiesen.

Durch die drei Grundgesetze \Eq{(10)},~\Eq{(11)} und~\Eq{(11^{a})} \aSeite{263} für das Legendresche Zeichen, sowie durch die beiden Ergänzungssätze und das Reziprozitätsgesetz wird die Entscheidung der Frage, ob eine Zahl~$A$ quadratischer Rest, für eine beliebige Primzahl~$p$, oder, was dasselbe ist, ob sie eine $p$-adische Quadratzahl ist oder nicht, auch für große Primzahlen~$p$ zu einer sehr leichten Aufgabe. So zeigt man \zB\ leicht, daß von den beiden Kongruenzen:
\[
x^{2} \equiv 501\ (\mod.~827),\quad
x^{2} \equiv 693\ (\mod.~839)
\]
die erste zwei, die zweite aber keine Lösung besitzt. In der Tat ergeben die obengenannten Sätze leicht:\PageLabel{280}
\begin{align*}
\left(\frac{501}{827}\right)
  &= \left(\frac{3}{827}\right)\! \left(\frac{167}{827}\right)
   = \left(-\left(\frac{827}{3}\right)\!\right)\!
     \left(-\left(\frac{827}{167}\right)\!\right)
   = \left(\frac{-1}{3}\right)\! \left(\frac{-8}{167}\right) \\
  &= (-1)\left(\frac{-1}{167}\right)\! \left(\frac{2}{167}\right)^{3}
   = (-1)(-1)(+1) = +1 \displaybreak[1]\\
\Pg{280}
\left(\frac{693}{839}\right)
  &= \left(\frac{3}{839}\right)^{2}\!
     \left(\frac{7}{839}\right)\!
     \left(\frac{11}{839}\right)
   = \left(\frac{7}{839}\right)\! \left(\frac{11}{839}\right)
   =+\left(\frac{839}{7}\right)\! \left(\frac{839}{11}\right) \\
  &= \left(\frac{-1}{7}\right)\! \left(\frac{3}{11}\right)
   = (-1)(-1) \left(\frac{11}{3}\right)
   = \left(\frac{-1}{3}\right) = -1,
\end{align*}
und unter Benutzung des Canon arithmeticus überzeugt man sich wirklich, daß die erste Kongruenz die beiden Wurzeln~$±486$ hat.

Mit Hilfe des Reziprozitätsgesetzes können wir für den quadratischen Charakter der kleineren Primzahlen~$±q$, \zB\ $-2$,~$3$, $-3$, $5$,~$-5$, in bezug auf eine beliebige ungerade Primzahl~$p$ ähnlich einfache Gesetze aussprechen, wie dies in den beiden Ergänzungssätzen für $-1$~und~$2$ geschehen ist. So ist~\zB:
\[
\left(\frac{-2}{p}\right)
  = \left(\frac{-1}{p}\right) \left(\frac{2}{p}\right)
  = (-1)^{\efrac{p-1}{2}+\efrac{p^{2}-1}{8}}
  = (-1)^{\efrac{(p-1)(p+5)}{8}},
\]
es gilt also der Satz:
\begin{Theorem}
\Item{(I)} Die Zahl~$-2$ ist Rest aller Primzahlen $8n + 1$,~$3$, Nichtrest aller Primzahlen $8n + 5$,~$7$.
\[
\left(\frac{-3}{p}\right)
  = (-1)^{\efrac{p-1}{2}} \left(\frac{3}{p}\right)
  = +\left(\frac{p}{3}\right).
\]
\end{Theorem}
Alle ungeraden Primzahlen außer $3$ sind nun von der Form $6n ± 1$, und da $\left(\dfrac{6n ± 1}{3}\right) = ±1$ ist, so ergibt sich der Satz:
\begin{Theorem}
\Item{(II)} Die Zahl~$-3$ ist Rest aller Primzahlen~$6n + 1$, Nichtrest aller Primzahlen~$6n - 1$.
\[
\left(\frac{3}{p}\right)
  = \left(\frac{-1}{p}\right) \left(\frac{-3}{p}\right)
  = (-1)^{\efrac{p-1}{2}} \left(\frac{p}{3}\right).
\]
\end{Theorem}
Alle ungeraden Primzahlen außer $3$ sind entweder von der Form $12n ± 1$ oder $12n ± 5$. Nach der obigen Gleichung ist für die Primzahlen der ersten Art
\[
\left(\frac{3}{p}\right) = (+1)(+1) \quad\text{bzw.}\quad
(-1)(-1)
\]
also stets~$+1$; für die Primzahlen $12n ± 5$ dagegen ist dasselbe Symbol gleich $(-1) (+1)$ bzw.\ $(+1) (-1)$, also stets~$-1$. \Pg{281}
\begin{Theorem}
\Item{(III)} Die Zahl~$3$ ist also Rest aller Primzahlen~$12n ± 1$, Nichtrest aller Primzahlen~$12n ± 5$.
\end{Theorem}

Ebenso folgt aus der Gleichung:
\[
\biggl(\frac{5}{p}\biggr) = \biggl(\frac{p}{5}\biggr),
\]
wenn man $p = 10n ± 1$ bzw.\ $10n ± 3$ annimmt:
\begin{Theorem}
\Item{(IV)} Die Zahl~$5$ ist Rest aller Primzahlen~$10n ± 1$, Nichtrest aller Primzahlen~$10n ± 3$.
\end{Theorem}
Und ganz analog ergibt sich leicht aus
\[
\biggl(\frac{-5}{p}\biggr) = (-1)^{\efrac{p-1}{2}} \biggl(\frac{5}{p}\biggr):
\]
\begin{Theorem}
\Item{(V)} Die Zahl~$-5$ ist Rest aller Primzahlen von der Form $20n + 1$, $3$,~$7$,~$9$, dagegen Nichtrest aller Primzahlen $20n - 1$, $-3$,~$-7$,~$-9$.
\end{Theorem}

\Sect{11-5}{\S~5.}{Das Jacobi-Legendresche Symbol $\left(\dfrac{Q}{P}\right)$.}{§ 5. Das Jacobi-Legendresche Symbol (Q/P).}

Aus den im vorigen Abschnitte ausgeführten Zahlenbeispielen geht hervor, daß die Berechnung des Legendreschen Symboles mit den bisher gegebenen Hilfsmitteln dadurch erschwert wird, daß alle im Verlaufe des Verfahrens auftretenden Zahlen in ihre Primfaktoren zerlegt werden müssen, was bei etwas größeren Zahlen unbequem ist. Um dies zu vermeiden, hat Jacobi das Legendresche Zeichen in höchst glücklicher Weise so verallgemeinert, daß die Bestimmung des quadratischen Charakters einer Zahl ohne jede Faktorenzerlegung ausgeführt werden kann.

Es seien nämlich $Q$~und~$P$ zwei teilerfremde ganze Zahlen, von denen die zweite $P = p p' p'' \dots$ nur positiv und ungerade, \dh\ aus lauter gleichen oder verschiedenen ungeraden Primfaktoren $p$,~$p'$,~\dots\ bestehend vorausgesetzt wird; dann definiert Jacobi das Symbol $\left(\dfrac{Q}{P}\right)$ durch die Gleichung: \Pg{282}
\[
\Tag{(1)}
\left(\frac{Q}{P}\right) = \left(\frac{Q}{p}\right) \left(\frac{Q}{p'}\right) \dots
  = \prod_{(p)} \left(\frac{Q}{p}\right),
\]
in welcher die $\left(\dfrac{Q}{p}\right)$, $\left(\dfrac{Q}{p'}\right)$,~\dots\ die gewöhnlichen Legendreschen Zeichen bedeuten. Ist also $P = p$ selbst eine Primzahl, so fällt das Jacobische mit dem Legendreschen Zeichen zusammen. Das allgemeine Jacobische Symbol hat ebenfalls immer den Wert~$±1$; dasselbe hat aber zunächst für die quadratischen Kongruenzen keine Bedeutung, denn die Gleichung $\left(\dfrac{Q}{P}\right) = \left(\dfrac{Q}{p}\right) \left(\dfrac{Q}{p'}\right) \dots = +1$ würde nur dann aussagen, daß die Kongruenz $x^{2} \equiv Q\ (\mod.~P)$ Wurzeln besitzt, wenn alle Faktoren $\left(\dfrac{Q}{p}\right) = +1$ wären, während doch $\left(\dfrac{Q}{P}\right)$ stets und nur dann gleich~$+1$ ist, wenn die Anzahl der Faktoren $\left(\dfrac{Q}{p}\right) = -1$ gerade ist.

Dies Jacobi-Legendresche Symbol besitzt genau dieselben Eigenschaften wie das Legendresche Zeichen, und alle für dieses geltenden Sätze können aus den vorher für das speziellere Symbol bewiesenen leicht hergeleitet werden: Allein aus der Definitionsgleichung~\Eq{(1)} folgt, daß stets
\[
\Tag{(I)}
\left(\frac{Q}{PP'}\right) = \left(\frac{Q}{P}\right) \left(\frac{Q}{P'}\right)
\]
ist. Fast ebenso einfach ergibt sich die Richtigkeit der entsprechenden Gleichung für die Zerlegung des "`Zählers"':
\[
\Tag{(II)}
\left(\frac{QQ'}{P}\right) = \left(\frac{Q}{P}\right) \left(\frac{Q'}{P}\right);
\]
denn nach der Grundregel \Eq{(11)} \aSeite{263} für das Legendresche Zeichen ist ja:
\[
\left(\frac{QQ'}{P}\right)
  = \prod_{(p)} \left(\frac{QQ'}{p^{(i)}}\right)
  = \prod \left(\frac{Q }{p^{(i)}}\right)
    \prod \left(\frac{Q'}{p^{(i)}}\right)
  = \left(\frac{Q}{P}\right) \left(\frac{Q'}{P}\right).
\]

Zerlegt man in $\left(\dfrac{Q}{P}\right)$ sowohl $Q$ als auch $P$ in seine Primfaktoren, so ergibt die Anwendung von \Eq{(I)}~und~\Eq{(II)} die Gleichung:
\[
\Tag{(2)}
\left(\frac{Q}{P}\right) = \prod_{(q_{i})} \prod_{(p_{k})} \left(\frac{q_{i}}{p_{k}}\right),
\]
\Pg{283} wo sich die Multiplikation auf alle gleichen oder verschiedenen Primfaktoren sowohl von~$Q$ als von~$P$ erstreckt.

Drittens besteht genau wie für das Legendresche Zeichen der Satz:
\[
\Tag{(III)}
\text{Ist}\quad Q \equiv Q'\ (\mod.~P), \quad\text{so ist}\quad \left(\frac{Q}{P}\right) = \left(\frac{Q'}{P}\right).
\]
Denn aus dem Bestehen dieser Kongruenz folgt, daß auch für jeden Primfaktor~$p^{(i)}$ von~$P$\; $Q \equiv Q'\ (\mod.~p^{(i)})$, also $\left(\dfrac{Q}{p^{(i)}}\right) = \left(\dfrac{Q'}{p^{(i)}}\right)$ ist, und hieraus ergibt sich, daß in der Tat
\[
\left(\frac{Q}{P}\right)
  = \prod \left(\frac{Q}{p^{(i)}}\right)
  = \prod \left(\frac{Q'}{p^{(i)}}\right)
  = \left(\frac{Q'}{P}\right)
\]
ist.

Ferner gelten für das allgemeine Symbol die beiden Ergänzungssätze und das Reziprozitätsgesetz. Zunächst besteht auch hier die Gleichung:
\[
\Tag{(IV)}
\left(\frac{-1}{P}\right) = (-1)^{\efrac{P-1}{2}},
\]
\dh\ jenes Symbol ist $+1$~oder~$-1$, je nachdem $P$ von der Form $4n + 1$ oder $4n + 3$ ist. In der Tat ist ja nach~\Eq{(1)}
\[
\left(\frac{-1}{P}\right)
  = \prod \left(\frac{-1}{p}\right) = (-1)^{\oldsum\efrac{p-1}{2}},
\]
und da
\[
P = pp' \dots
  = (1 + (p - 1)) (1 + (p' - 1)) \dots
  \equiv 1 + \sum (p - 1)\ (\mod.~4)
\]
ist, weil alle weiteren Produkte $(p - 1) (p' - 1) \dots$ mindestens durch $4$ teilbar sind, so ergibt sich die Kongruenz:
\[
\Tag{(3)}
\frac{P - 1}{2} \equiv \sum_{(p)} \frac{p - 1}{2}\ (\mod.~2)
\]
und damit die Richtigkeit der Gleichung~\Eq{(IV)}. Ebenso einfach beweist man den zweiten Ergänzungssatz:
\[
\Tag{(V)}
\left(\frac{2}{P}\right) = (-1)^{\efrac{P^{2}-1}{8}},
\]
\Pg{284} nach dem $\left(\dfrac{2}{P}\right)$ gleich $+1$~oder~$-1$ ist, je nachdem $P$ gleich $8n ± 1$ oder $8n ± 3$ ist. Auch hier folgt nämlich aus~\Eq{(1)}
\[
\left(\frac{2}{P}\right)
  = \prod \left(\frac{2}{p}\right) = (-1)^{\oldsum \efrac{p^{2}-1}{8}},
\]
und da hier
\begin{align*}
P^{2} &= p^{2} p'^{2} \dots = (1 + (p^{2} - 1)) (1 + (p'^{2} - 1)) \dots \\
      &\equiv 1 + \sum (p^{2} - 1)\ (\mod.~16)
\end{align*}
ist, weil alle weiteren Produkte $(p^{2} - 1) (p'^{2} - 1) \dots$ sogar mindestens durch $8^{2} = 64$ teilbar sind, so ist hier
\[
\Tag{(4)}
\frac{P^{2} - 1}{8} \equiv \sum \frac{p^{2} - 1}{8}\ (\mod.~2),
\]
und damit ist der zweite Ergänzungssatz bewiesen.

Noch einfacher folgen beide Ergänzungssätze zugleich daraus, daß nach \Eq{(8)} auf \Seite{262}
\[
\left(\frac{PP'}{2}\right) = \left(\frac{P}{2}\right) \left(\frac{P'}{2}\right)
\]
ist; denn hieraus folgt:
\begin{align*}
\left(\frac{P}{2}\right)
  &= \prod \left(\frac{p}{2}\right)
   = \prod \left(\!\left(\frac{-1}{p}\right)\!,
                   \left(\frac{2}{p}\right)\!\right) \\
  &= \left(\prod \left(\frac{-1}{p}\right)\!,
           \prod \left(\frac{2}{p}\right)\!\right)
   = \left(\!\left(\frac{-1}{P}\right)\!, \left(\frac{2}{P}\right)\!\right);
\end{align*}
und da andererseits nach \Eq{(5)} auf \Seite{261}
\[
\left(\frac{P}{2}\right) = \left((-1)^{\efrac{P-1}{2}} (-1)^{\efrac{P^{2}-1}{2}}\Sic{94}\right)
\]
st\Sic{95}, so ergeben sich durch Vergleichung dieser beiden Darstellungen von $\left(\dfrac{P}{2}\right)$ in der Tat die beiden Ergängssätze\Sic{96} zugleich.

Sind endlich $P$~und~$Q$ beide positiv und ungerade, so besteht auch für das Jacobische Zeichen das Reziprozitätsgesetz: \Pg{285}
\[
\Tag{(VI)}
\left(\frac{P}{Q}\right) \left(\frac{Q}{P}\right)
  = (-1)^{\efrac{P-1}{2}·\efrac{Q-1}{2}}.
\]
Wendet man nämlich auf die beiden links stehenden Symbole die vollständige Zerlegung~\Eq{(2)} an, so ergibt sich bei Anwendung des Reziprozitätsgesetzes für das Legendresche Zeichen die Gleichung:
\[
\left(\frac{P}{Q}\right) \left(\frac{Q}{P}\right)
  = \prod_{p_{i}} \prod_{q_{k}}
      \left(\!\left(\frac{p_{i}}{q_{k}}\right)
            \left(\frac{q_{k}}{p_{i}}\right)\!\right)
  = (-1)^{\oldsum\oldsum \efrac{p_{i}-1}{2}·\efrac{q_{k}-1}{2}}.
\]
Nun ist aber {\small
\[
\sum_{p_{i}} \sum_{q_{k}} \frac{p_{i}-1}{2}·\frac{q_{k}-1}{2}
  = \left(\sum \frac{p_{i} - 1}{2}\right)\left(\sum \frac{q_{k} - 1}{2}\right)
  \equiv \frac{P - 1}{2}·\frac{Q - 1}{2}\ (\mod.~2),
\]
} da nach~\Eq{(3)} $\sum \dfrac{p_{i} - 1}{2} \equiv \dfrac{P - 1}{2}$, $\sum \dfrac{q_{k} - 1}{2} \equiv \dfrac{Q - 1}{2}\ (\mod.~2)$ ist; also gilt für das Jacobische Zeichen das Reziprozitätsgesetz.

\begin{Examples}
Beispiele:
\begin{align*}
\left(\frac{425}{907}\right)
  &= \left(\frac{907}{425}\right)
  = \left(\frac{57}{425}\right)
  = \left(\frac{425}{57}\right)
  = \left(\frac{26}{57}\right)  \\
  &= \left(\frac{2}{57}\right) \left(\frac{13}{57}\right)
  = +\left(\frac{13}{57}\right)
  = \left(\frac{57}{13}\right)
  = \left(\frac{5}{13}\right)
  = \left(\frac{3}{5}\right) = -1, \\
\left(\frac{427}{997}\right)
  &= -\left(\frac{997}{427}\right)
  = -\left(\frac{143}{427}\right)
  = +\left(\frac{427}{143}\right)
  = \left(\frac{2}{143}\right)\Sic{97} = +1.
\end{align*}
\end{Examples}

Die zu Anfang dieses Paragraphen aufgestellte Definition des Jacobischen Zeichens ergibt dasselbe als eine nicht ganz naturgemäß erscheinende Verallgemeinerung des Legendreschen Symboles. Eine andere und begrifflich höchst einfache Definition desselben Zeichens haben Kronecker und Schering gefunden, nach welcher dasselbe genau wie das Legendresche durch das Gausssche Lemma definiert wird.

\begin{Theorem}
Sind nämlich $Q$~und~$P$ zwei beliebige positive teilerfremde ungerade Zahlen, und reduziert man wieder die $\pi = \dfrac{P - 1}{2}$ Produkte
\[
Q,\ 2Q,\ 3Q,\ \dots\ \pi Q
\]
modulo~$P$ auf ihre absolut kleinsten Reste: \Pg{286}
\[
\epsilon_{1} 1',\
\epsilon_{2} 2',\
\epsilon_{3} 3',\ \dots\
\epsilon_{\pi} \pi',
\]
wo die $\epsilon_{i}$ wieder gleich~$±1$ sind und $1'$,~$2'$,~\dots~$\pi'$ offenbar die Zahlen $1$,~$2$,~\dots~$\pi$ in veränderter Reihenfolge bedeuten, so besteht auch für das Jacobische Symbol die Gleichung
\[
\Tag{(5)}
\left(\frac{Q}{P}\right) = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi} = (-1)^{\mu},
\]
wenn wieder $\mu$ die Anzahl der negativen absolut kleinsten Reste ist.
\end{Theorem}

Um die Richtigkeit dieses Satzes zu beweisen, bezeichnen wir jenes Vorzeichenprodukt~\Eq{(5)} vorläufig durch $\left\{\dfrac{Q}{P}\right\}$ und weisen nach, daß dasselbe stets gleich $\left(\dfrac{Q}{P}\right)$ ist. Ist zunächst $P = p$ eine Primzahl, so ist, da das Gausssche Lemma in diesem Falle gilt, sicher
\[
\Tag{(6)}
\left\{\frac{Q}{p}\right\} = \left(\frac{Q}{p}\right).
\]
Um die Identität von $\left\{\dfrac{Q}{P}\right\}$ und $\left(\dfrac{Q}{P}\right)$ und die Richtigkeit des Reziprozitätsgesetzes allgemein nachzuweisen, genügt es, für das neue Symbol die Richtigkeit der drei folgenden Gleichungen zu zeigen:
\begin{align*}
\Tag{(I)}
\left\{\frac{Q'}{P}\right\} \left\{\frac{Q''}{P}\right\}
  &= \left\{\frac{Q'Q''}{P}\right\} \\
\Tag{(II)}
\left\{\frac{Q}{P'}\right\} \left\{\frac{Q}{P''}\right\}
  &= \left\{\frac{Q}{P'P''}\right\} \\
\Tag{(III)}
\left\{\frac{Q}{P}\right\}
  &= (-1)^{\efrac{P-1}{2}·\efrac{Q-1}{2}} \left\{\frac{P}{Q}\right\}.
\end{align*}

In der Tat folgt ja durch die Anwendung von~\Eq{(II)} für das allgemeine Symbol die Gleichung:
\[
\left\{\frac{Q}{P}\right\}
  = \prod \left\{\frac{Q}{p_{k}}\right\}
  = \prod \left(\frac{Q}{p_{k}}\right)
  = \left(\frac{Q}{P}\right).
\]

Ist hiernach die Identität jener beiden Symbole nachgewiesen, so braucht man das Reziprozitätsgesetz~\Eq{(III)} nicht mehr als richtig zu erweisen, \Pg{287} wenn der entsprechende Beweis für das Jacobische Zeichen bereits geführt ist.

Beweist man aber jene drei Gleichungen direkt für $\left\{\dfrac{Q}{P}\right\}$, so erhält man damit einen neuen Beweis für das Jacobische Symbol~$\left(\dfrac{Q}{P}\right)$, und dies soll noch kurz angegeben werden. Dabei kann man sich auf den Beweis von \Eq{(I)}~und~\Eq{(III)} beschränken, da hieraus der Satz~\Eq{(II)} unmittelbar folgt. In der Tat bestehen ja dann offenbar die Gleichungen:
\begin{align*}
\left\{\frac{Q}{P'}\right\} \left\{\dfrac{Q}{P''}\right\}
  &= (-1)^{\efrac{Q-1}{2} \left(\efrac{P'-1}{2} + \efrac{P''-1}{2}\right)}
      \left\{\frac{P'}{Q}\right\} \left\{\dfrac{P''}{Q}\right\} \\
  &= (-1)^{\efrac{Q-1}{2}·\efrac{P'P''-1}{2}} \left\{\dfrac{P'P''}{Q}\right\} \\
  &= (-1)^{\efrac{Q-1}{2}·\efrac{P'P''-1}{2}} (-1)^{\efrac{Q-1}{2}·\efrac{P'P''-1}{2}}
       \left\{\frac{Q}{P'P''}\right\} \\
  &= \left\{\frac{Q}{P'P''}\right\}
\end{align*}
und damit ist Satz~\Eq{(II)} mit Hilfe von \Eq{(I)}~und~\Eq{(III)} bewiesen.

Zum Beweise von~\Eq{(III)} läßt sich nun jede der $\pi$~Kongruenzen
\[
Qh \equiv \epsilon_{h} h'\ (\mod.~P)
\]
genau ebenso, wie dies in \Eq{(7^{a})}~und~\Eq{(7^{b})} \aSeite{275} für den Fall einer Primzahl~$P$ geschah, in den beiden Formen schreiben:
\[
Qh = \epsilon_{h} h' + sP,\quad
\frac{Qh}{P} = \epsilon_{h}·\frac{h'}{P} + s,
\]
\dh\ es ist wieder wie \aaO\
\[
\epsilon_{h} = \left(\!\left(\frac{Qh}{P}\right)\!\right)
\]
oder
\[
\Tag{(7)}
Qh \equiv \left(\!\left(\frac{Qh}{P}\right)\!\right) h'\ (\mod.~P),
\]
weil ja wieder $\epsilon_{h} = ±1$ ist, je nachdem der Bruch $\dfrac{Qh}{P}$ zur ersten Klasse~$K^{(+)}$ oder zur zweiten~$K^{(-)}$ gehört. Es ist also auch für das Scheringsche Zeichen: \Pg{288}
\[
\Tag{(8)}
\left\{\frac{Q}{P}\right\}
  = \prod_{h=1}^{h=\pi} \left(\!\left(\frac{Qh}{P}\right)\!\right).
\]
Durch genau dieselben Umformungen, wie sie \aSeite{276} auf dasselbe Produkt angewendet wurden, in welchem $P$~eine Primzahl war, ergibt sich, daß auch in diesem allgemeineren Falle:
\[
\Tag{(9)}
\left\{\frac{Q}{P}\right\}
  = \sgn \prod \prod \left(\frac{k}{Q} - \frac{h}{P}\right)
       · \prod \prod \left(\frac{1}{2} - \frac{k}{Q} - \frac{h}{P}\right)
\]
sein muß; denn bei allen jenen Umformungen wurde ja davon, daß $P$ eine Primzahl sein sollte, niemals Gebrauch gemacht. Aus dieser Darstellung des Scheringschen Zeichens folgt aber genau wie \aaO\ auch für dieses das Bestehen des Reziprozitätsgesetzes~\Eq{(III)}.

Es ist also nur noch nötig, die Gültigkeit des Gesetzes~\Eq{(I)}
\[
\left\{\frac{Q'}{P}\right\} \left\{\frac{Q''}{P}\right\}
  = \left\{\frac{Q'Q''}{P}\right\}
\]
zu beweisen. Ersetzt man in dieser Gleichung jedes der drei Symbole durch das ihm gleiche Vorzeichenprodukt~\Eq{(8)}, so ist zu zeigen, daß stets:
\[
\Tag{(10)}
\prod_{h'=1}^{\pi} \left(\!\left(\frac{h'Q'}{P}\right)\!\right)
  · \prod_{h''=1}^{\pi} \left(\!\left(\frac{h''Q''}{P}\right)\!\right)
  = \prod_{h  =1}^{\pi} \left(\!\left(\frac{h(Q'Q'')}{P}\right)\!\right)
\]
ist. Ich führe diesen Beweis dadurch, daß ich zeige, wie jeder der rechts stehenden $\pi$~Faktoren gleich dem Produkte von je einem eindeutig bestimmten Faktor des ersten und zweiten Produktes links ist. In der Tat, ist $h'$ irgendeine der Zahlen $1$,~$2$,~\dots~$\pi$, so ist:
\[
h'(Q'Q'')
  = (h'Q')Q'' \equiv h''Q'' \left(\!\left(\frac{h'Q'}{P}\right)\!\right)\ (\mod.~P),
\]
wo $h''$ durch $h'$ eindeutig in derselben Zahlenreihe bestimmt ist, und da genau ebenso
\[
h''Q'' \equiv h \left(\!\left(\frac{h''Q''}{P}\right)\!\right)\ (\mod.~P)
\]
ist, so ergibt sich aus der obigen Kongruenz:
\[
h'Q'Q'' \equiv h · \left(\!\left(\frac{h'Q'}{P}\right)\!\right)
                   \left(\!\left(\frac{h''Q''}{P}\right)\!\right)\ (\mod.~P).
\]
\Pg{289} Andererseits besteht aber für dasselbe Produkt~$h'Q'Q''$ die Kongruenz:
\[
h'(Q'Q'') \equiv \bar{h}·\left(\!\left(\frac{h'Q'Q''}{P}\right)\!\right)\ (\mod.~P);
\]
die beiden rechten Seiten müssen also modulo~$P$ kongruent sein; und, da $h$~und~$\bar{h}$ beide positiv und kleiner als $\dfrac{P}{2}$ sind, während die beiden anderen Faktoren nur $±1$ sein können, so muß $h = \bar{h}$ und außerdem
\[
\left(\!\left(\frac{h'Q'   }{P}\right)\!\right)
\left(\!\left(\frac{h'' Q''}{P}\right)\!\right) =
\left(\!\left(\frac{h'Q'Q''}{P}\right)\!\right)
\]
sein. Da endlich $h''$ zugleich mit $h'$ die Reihe $1$,~$2$,~\dots~$\pi$ durchläuft, so folgt aus diesen $\pi$~Gleichungen wirklich das Bestehen von~\Eq{(10)}, \dh\ die Richtigkeit von~\Eq{(I)}.

\Sect{11-6}{\S~6.}{Der Algorithmus zur Bestimmung von~$\sqrt{E}\ (p)$.}{§ 6. Der Algorithmus zur Bestimmung von √E (p).}

Ist $\left(\dfrac{E}{p}\right) = +1\ (p)$, also $E$~eine Quadratzahl innerhalb~$K(p)$, so wird die wirkliche Bestimmung von $\sqrt{E}$ im wesentlichen genau so ausgeführt, wie die Quadratwurzelausziehung aus einem gewöhnlichen Dezimalbruche in der elementaren Algebra. Man bestimmt nämlich bei der zu untersuchenden $p$-adischen Einheit
\[
E = e_{0}\MathOrd{,}e_{1}\,e_{2}\,e_{3}\,e_{4} \dots\ (p)
\]
zuerst, am einfachsten durch Probieren, falls $p$ nicht zu groß ist, sonst mit Hilfe der Indextafeln auf eine der beiden möglichen Weisen die erste Ziffer~$x_{0}$ von
\[
\sqrt{E} = x_{0}\MathOrd{,}x_{1}\,x_{2}\,x_{3}\,x_{4} \dots\ (p)
\]
so, daß $x_{0}^{2} \equiv e_{0}\ (\mod.~p)$ ist; dann subtrahiere man $x_{0}^{2}$ von~$E$. Bei der so sich ergebenden Differenz:
\[
\begin{array}{r*{4}{>{\,}l}}
   & e_{0}\MathOrd{,}&e_{1}&e_{2}& \dots \\
-{}& x_{0}^{2} \\
\cline{2-5}
\multicolumn{1}{r|}{2x_{0}}&0\MathOrd{,}&e'_{1}&e'_{2}& \dots\Strut
\end{array}
\]
dividiere man, um die zweite Ziffer~$x_{1}$ zu erhalten, mit~$2x_{0}$ in~$e'_{1}$, suche \Pg{290} also die modulo~$p$ eindeutig bestimmte Zahl~$x_{1}$, für welche $2x_{0} x_{1} \equiv e'_{1}\ (\mod.~p)$ ist und subtrahiere dann $2x_{0} x_{1}p + x_{1}^{2} p^{2}$ von $0\MathOrd{,}e'_{1}\,e'_{2} \dots$, subtrahiere also $2x_{0} x_{1}$ von~$e'_{1}$, aber~$x_{1}^{2}$ von~$e'_{2}$. Die sich so ergebende Differenz:
\[
\begin{array}{*{4}{r}*{4}{@{\,}l}}
 &0, &e'_{1} &      &e'_{2} &e'_{3} &e'_{4}& \dots \\
-&   &2x_{0} &\,x_{1}  &x_{1}^{2} \\
\hline\Strut
 &   &       &      &e''_{2} &e''_{3} &e''_{4}& \dots
\end{array}
\]
behandle man jetzt in genau derselben Weise weiter und setze diese Operationen so weit fort, als es der Zweck der Aufgabe nötig macht. Die Methode stimmt also wirklich im wesentlichen mit derjenigen für die gewöhnliche Quadratwurzelausziehung überein. Ist der eine der beiden Werte von~$\sqrt{E}$ gefunden, so ergibt sich der andere $-\sqrt{E}$ ohne weitere Rechnung.

Wie einfach diese Regel ist, mag das folgende Beispiel lehren: Nach dem ersten Ergänzungssatz enthält ein Körper~$K(p)$ dann und\Sic{98} und nur dann die beiden Wurzeln $±i = ±\sqrt{-1}$ der Gleichung
\[
x^{2} = -1\ (p),
\]
wenn $\left(\dfrac{-1}{p}\right) = +1$, wenn also $p$ von der Form $4n + 1$ ist. Wir wollen den einen der beiden Werte von~$i$ für den Bereich von~$5$ berechnen und zur Bestimmung der letzten Stellen von der natürlich auch hier anwendbaren sog.\ \emph{abgekürzten Division} Gebrauch machen, die aber, wie man leicht erkennt, hier viel einfacher anzuwenden ist als bei Dezimalbrüchen. So ergibt sich das folgende an sich verständliche Schema:
\[
\begin{array}{rc*{11}{>{\,}l}l}
i = \sqrt{-1} =&
  \multicolumn{13}{l}{
    \sqrt{4\MathOrd{,}4\,4\,4\,4\dots}
               = 2\MathOrd{,}1\,2\,1\,3\,4\,2\,3\,0\,3\dots\ (5)} \\
&\phantom{\sqrt{}}&
  4 \\
\cline{4-11}\Strut
&&\multicolumn{1}{r<{\,}|}{4}
   &4&4&4&4&\rlap{\dots} \\
&& &4&1& \\
\cline{5-11}\Strut
&& \multicolumn{2}{r<{\,}|}{42}
     &3&4&4&4&4&\rlap{\dots} \\
&& & &3&0&0&1 \\
\cline{6-12}\Strut
&&\multicolumn{3}{r<{\,}|}{424}
       &4&4&3&4&4&4&\rlap{\dots} \\
\Pg{291}
&&\multicolumn{4}{r}{4}
  &2&4&1&&\null \\
\cline{7-13}
&\multicolumn{5}{r<{\,}|}{4242}
  &2&4&2&4&4&4&\dots\Strut \\
&&&&&
  &2&3&3&3&0&2 \\
\cline{8-13}
&\multicolumn{6}{r<{\,}|}{42421}
    &1&4&0&4&2&\dots\Strut \\
&&&&&
  & &1&1&3&1&1&\dots \\
\cline{9-13}
&\multicolumn{7}{r<{\,}|}{4242}
      &3&2&2&1&\dots \\
&&&&&
  & & &3&0&4&0&\dots \\
\cline{10-13}
&\multicolumn{8}{r<{\,}|}{424}
        &2&3&0&\dots\Strut \\
&&&&&
  & & & &2&3&3&\dots \\
\cline{11-13}
&\multicolumn{9}{r<{\,}|}{4}
          &0&2&\dots\Strut \\
&&&&&
  & & & & &0&2&\dots \\
\cline{12-13}\Strut
&&&&&
  & & & & & &0&\dots
\end{array}
\]

Durch einfaches Quadrieren überzeugt man sich, daß der hier gefundene Wert von~$i$ wirklich bis zur neunten Stelle nach dem Komma genau ist. Endlich ist
\[
-i = 3\MathOrd{,}3\,2\,3\,1\,0\,2\,1\,4\,1 \dots\ (5).
\]

\setcounter{footnote}{0}\PaperStart{14}{Zwölftes Kapitel. Die quadratischen Formen.}
\PartTitle{\Pg{292}Zwölftes Kapitel.}{Die quadratischen Formen.}
\Sect{12-1}{\S~1.}{Der Körper~$K(p_{\infty})$ aller reellen Zahlen.}{§ 1. Der Körper K(p∞) aller reellen Zahlen.}

Um die arithmetischen oder Teilbarkeitseigenschaften aller rationalen Zahlen zu untersuchen, stellten wir sie als $p$-adische Zahlen dar, \dh\ wir betrachteten sie als Elemente derjenigen Zahlkörper~$K(p)$, welche den einzelnen Primzahlen $2$,~$3$,~$5$,~\dots\ entsprechen. Wollen wir dagegen ihre Größenbeziehungen zueinander ergründen, so müssen wir sie in dem Bereiche aller reellen (positiven und negativen, rationalen und irrationalen) Zahlen betrachten. Auch dieser Bereich bildet einen Körper, wenn wir die Addition und die Multiplikation im gewöhnlichen Sinne definieren, weil dann die elementaren Rechenoperationen unbeschränkt und eindeutig anwendbar sind und immer wieder auf reelle Zahlen führen.

Jede reelle Zahl~$A$ läßt sich stets nach fallenden Potenzen einer beliebigen Grundzahl $g \geqq 2$, \zB\ $g = 10$, entwickeln; so ist \zB\ für die Ludolphsche Zahl~$\pi$ und für die Basis~$e$ der natürlichen Logarithmen:
\begin{align*}
\pi &= 3, 1415\dots = 3 + \frac{1}{10} + \frac{4}{10^{2}} + \frac{1}{10^{3}} + \frac{5}{10^{4}} + \dots \\
  e &= 2, 7182\dots = 2 + \frac{7}{10} + \frac{1}{10^{2}} + \frac{8}{10^{3}} + \frac{2}{10^{4}} + \dots
\end{align*}
ganz ebenso, wie die Entwicklung einer analytischen Funktion von~$z$ in der Umgebung der unendlich fernen Stelle $(z = \infty)$ nach fallenden Potenzen von~$z$ oder eines beliebigen Linearfaktors $z - \alpha$ fortschreitet.

Wegen dieser Analogie will ich den Körper aller reellen Größen durch $K(p_{\infty})$ bezeichnen, und die Darstellung dieser reellen Größen \Pg{293} durch die zugehörigen positiven oder negativen Dezimalbrüche \so{ihre Darstellung für den Bereich von~$p_{\infty}$} nennen.

Jede reelle von Null verschiedene Zahl~$A$ läßt sich dann auf eine einzige Weise in der Form
\[
\Tag{(1)}
A = (-1)^{\beta} e^{\gamma}\quad (p_{\infty})
\]
darstellen, in welcher $\beta = 0$ oder~$1$ ist, je nachdem $A$ positiv oder negativ ist, und wo $\gamma$ ebenfalls eine eindeutig bestimmte reelle Zahl bedeutet. Auch hier soll $\beta$~\so{der Index}, $\gamma$~\so{der Hauptlogarithmus von~$A$} heißen, und das System
\[
\Tag{(2)}
\lg A = (\beta, \gamma)\quad (p_{\infty})
\]
\so{der Logarithmus von~$A$ für den Bereich von~$p_{\infty}$} genannt werden.

Eine Zahl~$A$ heißt \Ord{$\mu$}{-ter}~\so{Potenzrest für den Bereich von~$p_{\infty}$}, wenn die Gleichung:
\[
\Tag{(3)}
x^{\mu} = A = (-1)^{\beta} e^{\gamma}\quad (p_{\infty})
\]
wenigstens eine reelle Wurzel hat. Ist $\mu$ ungerade, so besitzt jene Gleichung stets eine einzige reelle Lösung; ist dagegen $\mu$ gerade, so hat sie dann und nur dann und zwar zwei reelle Lösungen, wenn $\beta$ gerade, wenn also $A$ positiv ist.

Wir nennen speziell $A$ einen \so{quadratischen Rest für den Bereich von~$p_{\infty}$}, wenn die Gleichung
\[
\Tag{(4)}
x^{2} = A\quad (p_{\infty})
\]
reelle Wurzeln besitzt, wenn also $\sqrt{A}$ reell ist; ich will auch hier das Symbol $\left(\dfrac{A}{p_{\infty}}\right)$ gleich $+1$,~$-1$ oder~$0$ setzen, jenachdem $A \neq 0$ ist und jene Gleichung innerhalb $K(p_{\infty})$ lösbar bzw.\ nicht lösbar ist, oder $A = 0$ ist. Dann besteht also auch für diesen Bereich, falls $A \neq 0$ ist, die Gleichung:
\[
\Tag{(5)}
\left(\frac{A}{p_{\infty}}\right) = (-1)^{\beta},
\]
\begin{Theorem}[\noindent]
\dh\ eine reelle Zahl~$A$ ist für den Bereich von~$p_{\infty}$ quadratischer Rest oder quadratischer Nichtrest, je nachdem ihr Index gerade \Pg{294} oder ungerade ist; und auch hier ist die Anzahl aller Wurzeln von~\Eq{(4)} stets gleich
\[
1 + \left(\frac{A}{p_{\infty}}\right).
\]
\end{Theorem}

\Sect{12-2}{\S~2.}{Die quadratischen Formen und ihre Teiler.}{§ 2. Die quadratischen Formen und ihre Teiler.}

Ich wende nun die im vorigen Kapitel gegebene Theorie der quadratischen Reste an auf eine kurze Untersuchung der quadratischen Formen für den Bereich einer Primzahl~$p$ bzw.\ von~$p_{\infty}$.

Unter einer \so{quadratischen Form} versteht man jede ganze homogene Funktion zweiten Grades von mehreren Variablen,
\[
\Tag{(1)}
f(x_{1}, x_{2}, \dots x_{n})
  = a_{11} x_{1}^{2} + 2 a_{12} x_{1} x_{2} + a_{22} x_{2}^{2} + \dots
  + a_{nn} x_{n}^{2},
\]
deren Koeffizienten gewöhnliche rationale Zahlen sind. Nach der Anzahl~$n$ dieser Variablen unterscheidet man \so{binäre}, \so{ternäre},~\dots\ quadratische Formen, je nachdem $n = 2$,~$3$,~\dots\ ist. Wir werden im folgenden fast nur binäre oder ternäre Formen zu betrachten haben.

Eine Primzahl~$p$ heißt \so{ein Teiler der Form~$f(x_{i})$}, wenn man den Variablen~$x_{i}$ solche nicht sämtlich verschwindende $p$-adische Zahlwerte $x_{i} = \xi_{i}$ beilegen kann, daß
\[
f(\xi_{1}, \xi_{2}, \dots \xi_{n}) = 0\ (p)
\]
ist. Ebenso heiße $p_{\infty}$~\so{ein Teiler der Form~$f(x_{i})$}, wenn die Gleichung $f(\xi_{1}, \dots \xi_{n}) = 0\ (p_{\infty})$ durch $n$ nicht sämtlich verschwindende reelle Zahlen $\xi_{1}$,~\dots~$\xi_{n}$ befriedigt werden kann. Wir wollen das Symbol:
\[
\left(\frac{f(x_{i})}{p}\right) \quad\text{bzw.}\quad
\left(\frac{f(x_{i})}{p_{\infty}}\right)\quad
\text{gleich~$+1$ oder gleich~$-1$}
\]
setzen, je nachdem $p$ bzw.\ $p_{\infty}$ ein Teiler der quadratischen Form $f(x_{1}, \dots x_{n})$ ist oder nicht. Die Frage, unter welchen Bedingungen eine gegebene Primzahl~$p$ ein Teiler einer gegebenen Form ist, bildet den Hauptgegenstand für die folgenden Untersuchungen.

Wir betrachten die zu untersuchende Form~$f(x_{i})$ jetzt für einen der Körper~$K(p)$ bzw.~$K(p_{\infty})$. \Pg{295}

Transformiert man die Variablen~$x_{i}$ in andere $y_{k}$ durch die Substitutionen:
\[
\Tag{(2)}
\begin{alignedat}{3}
x_{1} &= \alpha_{11} y_{1} &&+ \alpha_{12} y_{2} &&+ \dots + \alpha_{1n} y_{n} \\
x_{2} &= \alpha_{21} y_{1} &&+ \alpha_{22} y_{2} &&+ \dots + \alpha_{2n} y_{n} \\
\PadTo{x_{n}}{\vdots} \\
x_{n} &= \alpha_{n1} y_{1} &&+ \alpha_{n2} y_{2} &&+ \dots + \alpha_{nn} y_{n},
\end{alignedat}
\]
in denen die $\alpha_{ik}$ dem betrachteten Körper angehören, so geht $f(x_{1}, \dots x_{n})$ in eine neue Form
\[
\Tag{(3)}
g(y_{1}, y_{2}, \dots y_{n})
  = b_{11} y_{1}^{2} + 2 b_{12} y_{1} y_{2} + \dots + b_{nn} y_{n}^{2}
\]
über, welche \so{die aus $f(x_{i})$ durch die Substitution~$(\alpha_{ik})$ transformierte quadratische Form} genannt wird. Kann man die Gleichungen~\Eq{(2)} nach $y_{1}$,~\dots~$y_{n}$ auflösen, so stellen sich auch die $y_{i}$ durch die $x_{k}$ in der Form dar:
\[
\Tag{(2^{a})}
\begin{alignedat}{3}
y_{1} &= \alpha'_{11} x_{1} &&+ \alpha'_{12} x_{2} &&+ \dots + \alpha'_{1n} x_{n} \\
y_{2} &= \alpha'_{21} x_{1} &&+ \alpha'_{22} x_{2} &&+ \dots + \alpha'_{2n} x_{n} \\
\PadTo{y_{n}}{\vdots} \\
y_{n} &= \alpha'_{n1} x_{1} &&+ \alpha'_{n2} x_{2} &&+ \dots + \alpha'_{nn} x_{n}.
\end{alignedat}
\]
Alsdann geht nicht nur $f(x_{i})$ in $g(y_{i})$ durch die Substitution~$(\alpha_{ik})$, sondern auch umgekehrt $g(y_{i})$ in $f(x_{i})$ durch die sog.\ \so{inverse Substitution~$(\alpha'_{ik})$} über. Zwei solche Formen sollen \so{äquivalent} genannt werden.

Jedem Wertsysteme $(\xi_{1}, \dots \xi_{n})$ entspricht durch die Gleichungen \Eq{(2)}~und~\Eq{(2^{a})} ein einziges System $(\eta_{1}, \dots \eta_{n})$ und umgekehrt; speziell entspricht dem "`Nullsystem"' $(0, 0, \dots 0)$ der~$x_{i}$ das Nullsystem $(0, 0, \dots 0)$ der~$y_{i}$ und umgekehrt.

Sind $f(x_{i})$ und $g(y_{i})$ äquivalente Formen, so ist $p$ dann und nur dann ein Teiler der ersten, wenn $p$ auch ein Teiler der zweiten ist und umgekehrt; denn ist $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ eine von Null verschiedene Lösung der Gleichung $f(\xi_{i}) = 0$, so ist für die transformierte Form und das zugeordnete, von Null verschiedene System $(\eta_{1}, \eta_{2}, \dots \eta_{n})$\; $g(\eta_{i}) = 0$ und umgekehrt.

Für die Untersuchung, ob eine Form~$f(x_{i})$ einen Teiler~$p$ besitzt, kann man also statt dieser eine beliebige äquivalente Form zugrunde legen. \Pg{296} Ebenso kann man natürlich die Form mit einer beliebigen, von Null verschiedenen Zahl~$a$ multiplizieren oder dividieren, da ja $af(\xi_{i})$ dann und nur dann Null ist, wenn $f(\xi_{i})$ verschwindet.

Unter den umkehrbaren Transformationen, durch welche $f(x_{i})$ in eine äquivalente Form~$g(y_{i})$ übergeht, hebe ich die nachstehenden einfachsten hervor, welche im folgenden allein angewendet werden:
\[
\Tag{(I)}
x_{i} = \alpha_{i} y_{i},\quad
y_{i} = \frac{1}{\alpha_{i}} x_{i},\qquad
\begin{Conditions}
(i = 1, 2, \dots n)
\end{Conditions}
\]
wo $\alpha_{1}$,~$\alpha_{2}$,~\dots~$\alpha_{n}$ beliebige von Null verschiedene Zahlen sind;
\[
\Tag{(II)}
x_{1} = y_{1'},\quad
x_{2} = y_{2'},\ \dots\quad
x_{n} = y_{n'},
\]
wo die Zahlen $1'$,~$2'$,~\dots~$n'$ irgendeine Permutation der Zahlen $1$,~$2$,~\dots~$n$ bedeuten. Durch diese Transformation wird nur die Reihenfolge der Variablen geändert.
\[
\Tag{(III)}
\begin{alignedat}{5}
x_{1} &= y_{1} + ty_{2} &&           && y_{1} &&= x_{1} - tx_{2} \\
x_{i} &=               &&\ y_{i}\quad && y_{i} &&=               &&\ x_{i}.
\end{alignedat}
\qquad
\begin{Conditions}
(i = 2, 3, \dots n)
\end{Conditions}
\]
Hierdurch geht $f(x_{i})$ über in:
\begin{gather*}
\Tag{(4)}
\begin{gathered}
g(y_{1}, \dots y_{n})
  = a_{11} (y_{1} + ty_{2})^{2} + 2a_{12} (y_{1} + ty_{2}) y_{2} + a_{22} y_{2}^{2} + \dots \\
  = a_{11} y_{1}^{2} + 2(a_{12} + ta_{11}) y_{1}y_{2} + (t^{2} a_{11} + 2ta_{12} + a_{22}) y_{2}^{2} + \dots.
\end{gathered} \\
\Tag{(IV)}
\begin{alignedat}{4}
x_{1} &= y_{1} + \alpha y_{2} && && y_{1} &&= \frac{x_{1} + x_{2}}{2} \\
x_{2} &= y_{1} - \alpha y_{2} && && y_{2} &&= \frac{x_{1} - x_{2}}{2\alpha} \\
x_{i} &= &&\ y_{i}\quad && y_{i} &&= &&\ x_{i}.
\end{alignedat}
\qquad
\begin{Conditions}
(i = 3,\dots n)
\end{Conditions}.
\end{gather*}

Mit Hilfe dieser umkehrbaren Elementartransformationen ist es nun stets möglich, die gegebene Form~$f(x_{i})$ durch eine Substitution mit gewöhnlichen rationalen Zahlkoeffizienten in eine äquivalente Form
\[
\Tag{(5)}
g(y_{i}) = \alpha_{1} y_{1}^{2} + \alpha_{2} y_{2}^{2} + \dots + \alpha_{n} y_{n}^{2}
\]
mit rationalen Koeffizienten zu transformieren, welche nur die Quadrate der Unbestimmten enthält. Zunächst kann man nämlich $a_{11}$ von Null verschieden voraussetzen. Denn wäre $a_{11} = 0$, aber etwa der Koeffizient~$a_{ii}$ von~$x_{i}^{2}$ nicht Null, so führt die Substitution \Pg{297}
\[
x_{1} = y_{i},\quad
x_{i} = y_{1},\quad
x_{k} = y_{k}\qquad
\begin{Conditions}
(k = 2, \dots n;\ k \neq i)
\end{Conditions}
\]
unsere Form in eine äquivalente:
\[
g(y_{1}, \dots y_{n}) = a_{ii} y_{1}^{2} + \dots
\]
über, deren erstes Element nicht Null ist. Sind aber alle Elemente $a_{11} = a_{22} = \dots = a_{nn} = 0$, und ist etwa $a_{12} \neq 0$, so liefert die Substitution:
\[
x_{1} = y_{1} + y_{2},\quad
x_{2} = y_{1} - y_{2},\quad
x_{i} = y_{i}\qquad
\begin{Conditions}
(i = 3, 4, \dots n)
\end{Conditions}
\]
eine äquivalente Form
\[
g(y_{1}, \dots y_{n}) = 2a_{12} x_{1} x_{2} + \dots = 2a_{12} y_{1}^{2} - \dots,
\]
welche die verlangte Eigenschaft hat. Wir können somit von vornherein $a_{11}$ von Null verschieden voraussetzen. Dann können wir aber zunächst alle Elemente $a_{12}$,~$a_{13}$,~\dots~$a_{1n}$ zu Null machen. Ist nämlich $a_{12}$ etwa von Null verschieden, so liefert die Substitution~\Eq{(III)} für $t = -\dfrac{a_{12}}{a_{11}}$ nach \Eq{(4)} eine äquivalente Form
\[
g(y_{1}, y_{2}, \dots y_{n}) = a_{11} y_{1}^{2} + 0·y_{1} y_{2} + \dots,
\]
und durch entsprechende Substitutionen~\Eq{(III)}
\begin{align*}
y_{1} &= y'_{1} + \tau y'_{3} \\
\DotRow{2}
\end{align*}
können der Reihe nach die anderen Koeffizienten $a_{13}$,~\dots~$a_{1n}$ zu Null gemacht werden.

In der so umgeänderten Form:
\[
h(z_{1}, \dots z_{n})
  = a'_{11} z_{1}^{2} + \sum_{2}^{n} \sum_{2}^{n} a'_{ik} z_{i} z_{k}
\]
kann nun die nach Abspaltung des ersten Gliedes übrig bleibende quadratische Form von $z_{2}$,~$z_{3}$,~\dots~$z_{n}$ in genau derselben Weise so transformiert werden, daß auch hier nur das Quadrat der zweiten Variablen übrig bleibt, vorausgesetzt, daß auch nur eine der Zahlen $a'_{ik} \neq 0$ ist. In derselben Weise kann man fortfahren, bis die transformierte Form überhaupt nur die Quadrate der $n$ Variablen enthält. Wir können und wollen daher die Form~$f(x_{i})$ gleich in dieser Gestalt: \Pg{298}
\[
\Tag{(5)}
f(x_{i}) = \alpha_{1} x_{1}^{2} + \alpha_{2} x_{2}^{2} + \dots + \alpha_{n} x_{n}^{2}
\]
gegeben voraussetzen, in welcher die Koeffizienten~$\alpha_{i}$ gewöhnliche rationale Zahlen sind.

Wir betrachten die Form~\Eq{(5)} jetzt für einen der Körper~$K(p)$ bzw.\ $K(p_{\infty})$ und untersuchen, wann der betreffende Divisor~$p$ oder~$p_{\infty}$ ein Teiler jener Form ist. Dabei setzen wir der Einfachheit wegen ein für allemal voraus, daß keine der Zahlen~$\alpha_{i}$ gleich Null ist. Zunächst können wir von vornherein $\alpha_{1} = 1$ annehmen, da man ja sonst $f$ durch die von Null verschiedene Konstante~$\alpha_{1}$ dividieren kann. Es sei nun:
\[
\alpha_{i} = \epsilon_{i} a_{i}^{2}\ (p),\qquad
\begin{Conditions}
(i = 2, 3, \dots n)
\end{Conditions}
\]
wo $a_{i}^{2}$ die größte in $\alpha_{i}$ enthaltene Quadratzahl des betreffenden Körpers~$K(p)$ bedeutet, so führt die Transformation:
\[
a_{i} x_{i} = y_{i}
\]
die Form~$f(x_{i})$ über in die äquivalente
\[
\Tag{(5^{a})}
\begin{aligned}
g(y_{i}) &= \sum \alpha_{i} x_{i}^{2} = \sum \epsilon_{i} (a_{i} x_{i})^{2} \\
         &= y_{1}^{2} + \epsilon_{2} y_{2}^{2} + \dots + \epsilon_{n} y_{n}^{2},
\end{aligned}
\]
und wir können daher von vornherein alle Koeffizienten~$\alpha_{i}$ als befreit von ihren quadratischen Faktoren voraussetzen.

Je nachdem nun der betrachtete Bereich $K(p)$,~$K(2)$ oder~$K(p_{\infty})$ ist, kann jede von Null verschiedene Zahl~$\alpha$ in einer der drei Formen:
\[
\Tag{(6)}
\begin{alignedat}{2}
\alpha &= p^{2a+\delta} w^{2b+\epsilon} e^{2c} = p^{\delta} w^{\epsilon} (p^{a} w^{b} e^{c})^{2} &&(p) \\
\alpha &= 2^{2a+\delta} (-1)^{\epsilon} e^{4\zeta+8c} = 2^{\delta} (-1)^{\epsilon} e^{4\zeta} (2^{a} e^{4c})^{2}\quad && (2) \\
\alpha &= (-1)^{\epsilon} (e^{c})^{2} && (p_{\infty})
\end{alignedat}
\]
dargestellt werden, wo $\delta$,~$\epsilon$,~$\zeta$ Null oder Eins sein können und wo für den Bereich von~$2$\; $e^{4\zeta}$~auch durch $5^{\zeta}$ ersetzt werden kann, da sich beide Zahlen um eine dyadische Quadratzahl unterscheiden. Es ergibt sich also der Satz:
\begin{Theorem}
Jede quadratische Form mit rationalen Koeffizienten ist für den Bereich $K(p)$,~$K(2)$,~$K(p_{\infty})$ einer sog.\ \so{reduzierten Form}:
\[
f(x_{i}) = x_{1}^{2} + \epsilon_{2} x_{2}^{2} + \epsilon_{3} x_{3}^{2} + \dots + \epsilon_{n} x_{n}^{2}
\]
\Pg{299} äquivalent, wo die reduzierten Koeffizienten~$\epsilon$ in den drei unterschiedenen Fällen bzw.\
\[
\Tag{(7)}
p^{\delta} w^{\epsilon},\quad
2^{\delta} (-1)^{\epsilon} 5^{\zeta},\quad
(-1)^{\epsilon}
\]
sein können, wenn $\delta$,~$\epsilon$,~$\zeta$ Null oder Eins sind. Nur diese reduzierten Formen sind also auf ihre Teiler $p$,~$2$,~$p_{\infty}$ zu untersuchen.
\end{Theorem}

Zunächst erkennt man, daß eine Form~$f(x_{i})$ dann und nur dann den Teiler~$p_{\infty}$ besitzt, wenn mindestens einer der Koeffizienten $\epsilon_{i} = -1$ ist. Ist nämlich \zB\ $\epsilon_{2} = -1$, so besitzt ja die Gleichung
\[
x_{1}^{2} - x_{2}^{2} + \epsilon_{3} x_{3}^{2} + \dots + \epsilon_{n} x_{n}^{2} = 0\ (p_{\infty})
\]
die von Null verschiedene Lösung $(1, 1, 0, \dots 0)$. Sind dagegen alle $\epsilon_{i} = +1$, so hat die Summe:
\[
x_{1}^{2} + x_{2}^{2} + \dots + x_{n}^{2} = 0
\]
im Bereiche der reellen Zahlen offenbar nur die Lösung $(0, 0, \dots 0)$. Die beiden anderen Fälle, wo der Teiler $p$ oder $2$ ist, sollen in den beiden nächsten Abschnitten für die binären und ternären Formen genau untersucht werden. Hier werde nur noch eine für das Folgende wichtige allgemeine Bemerkung angefügt.

Soll die Gleichung:
\[
f(x_{i}) = x_{1} ^{2} + \epsilon_{2} x_{2}^{2} + \dots + \epsilon_{n} x_{n}^{2} = 0\ (p)
\]
m\Sic{99} Körper~$K(p)$ eine Lösung $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ haben, so kann man sie stets als ganz und mindestens eine der Größen $\xi_{i}$ als Einheit voraussetzen, denn anderenfalls kann man ja die ganze Gleichung $f(\xi_{i}) = 0$ durch das Quadrat des größten gemeinsamen Teilers $d$ von $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$ dividieren, wodurch man eine neue Lösung $\dfrac{\xi_{1}}{d}$,~$\dfrac{\xi_{2}}{d}$,~\dots~$\dfrac{\xi_{n}}{d}$ erhält, die der obigen Forderung entspricht.

Ich wende die bisher gefundenen Resultate noch an auf die Untersuchung der Frage, welche Primfaktoren die durch eine \emph{ganzzahlige} quadratische Form darstellbaren ganzen rationalen Zahlen
\[
m = a_{11} \xi_{1}^{2} + 2a_{12} \xi_{1} \xi_{2} + \dots + a_{nn} \xi_{n}^{2}
  = f(\xi_{i})
\]
enthalten können und welche nicht. Ich brauche hier nur die sog.\ \Pg{300} \so{eigentlichen}, \dh\ diejenigen ganzzahligen Darstellungen von~$m$ zu betrachten, bei denen $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ keinen gemeinsamen Teiler haben. Haben diese Zahlen nämlich den größten gemeinsamen Teiler~$d$, ist also allgemein $\xi_{i} = d\xi_{i}^{(0)}$ so muß ja $m = d^{2}·m_{0}$ durch $d^{2}$ teilbar sein, und hier ergibt sich dann die \Example{16}eigentliche Darstellung:
\[
m_{0} = a_{11} \xi_{1}^{(0)2} + 2a_{12} \xi_{1}^{(0)} \xi_{2}^{(0)} + \dots + a_{nn} \xi_{n}^{(0)2}
\]
von $m_{0}$ durch dieselbe Form.

Eine Primzahl~$p$ heiße in einer quadratischen Form $f(x_{1}, x_{2}, \dots x_{n})$ \so{enthalten}, wenn diese für ein durch $p$ nicht teilbares Wertsystem $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ einen durch $p$ teilbaren Wert $m$ besitzt.

Nennen wir auch hier zwei Formen $f(x_{i})$~und~$g(y_{i})$ \so{modulo~$p$ äquivalent}, wenn jede in die andere durch eine modulo~$p$ ganze Substitution und durch Multiplikation mit einer durch $p$ nicht teilbaren ganzen Zahl übergeht, so erkennt man genau, wie \aSeite{295} unten, daß äquivalente Formen dieselben Primzahlen enthalten.

\Sect{12-3}{\S~3.}{Die binären quadratischen Formen und ihre Teiler.}{§ 3. Die binären quadratischen Formen und ihre Teiler.}

Auf Grund der vereinfachenden Voraussetzungen über die zu untersuchende Form, welche wir im vorigen Abschnitte gefunden haben, können wir nun leicht entscheiden, ob eine binäre oder eine ternäre quadratische Form einen bestimmten Teiler $p$,~$2$ oder~$p_{\infty}$ enthält. Ist $f$ zunächst eine binäre Form, so können wir sie stets folgendermaßen gegeben voraussetzen:
\[
\Tag{(1)}
f(x, y) = x^{2} + \epsilon y^{2},
\]
wo $\epsilon$ für ein ungerades $p$ nur die $4$~Werte:
\[
\Tag{(2)}
1,\quad w,\quad p,\quad pw,
\]
für $p = 2$ aber einen der $8$~Werte:
\[
\Tag{(2^{a})}
±1,\quad ±5,\quad ±2,\quad ±2·5
\]
haben kann, während für $p = p_{\infty}$\; $\epsilon = ±1$ ist. Die Gleichung:
\[
x^{2} + \epsilon y^{2} = 0\ (p)
\]
ist nun stets und nur dann erfüllt, wenn \Pg{301}
\[
\Tag{(3)}
\left(\frac{x}{y}\right)^{2} = -\epsilon\ (p)
\]
\dh\ $\left(\dfrac{-\epsilon}{p}\right) = +1$, wenn also $-\epsilon$ eine $p$-adische Quadratzahl ist. Daraus folgt sofort, daß $p$ sicher kein Teiler der Form~$f(x, y)$ sein kann, wenn~$\epsilon$, also auch~$-\epsilon$, durch $p$ teilbar, \dh\ keine Einheit ist. Ist aber $\epsilon$~eine Einheit, so muß für ein ungerades~$p$:
\[
\left(\frac{-\epsilon}{p}\right)
  = \left(\frac{-1}{p}\right) \left(\frac{\epsilon}{p}\right)
  = (-1)^{\efrac{p-1}{2}} \left(\frac{\epsilon}{p}\right)
  = +1,
\]
also $\left(\dfrac{\epsilon}{p}\right) = (-1)^{\efrac{p-1}{2}}$ sein. Da nun für $\epsilon$ gleich~$1$ bzw.\ $w\left(\dfrac{\epsilon}{p}\right)$\Sic{100} gleich~$+1$ bzw.\ $-1$ ist, so besitzt von den beiden Formen $x^{2} + y^{2}$ und $x^{2} + wy^{2}$ die erste oder die zweite den Teiler~$p$, je nachdem $p = 4n + 1$ oder $4n + 3$ ist, die andere aber nicht.

Für $p = 2$ ist nach dem Satze \aSeite{260} von den acht Werten~\Eq{(2^{a})} von~$-\epsilon$ allein $-\epsilon = +1$ quadratischer Rest zu~$2$; nur die Form $x^{2} - y^{2}$ besitzt also den Teiler~$2$. Endlich hat allein die Form $x^{2} - y^{2}$ den Teiler~$p_{\infty}$.

Wir erhalten also den folgenden Satz:
\begin{Theorem}
Von den für den Bereich $p$,~$2$,~$p_{\infty}$ reduzierten vier, acht, zwei binären quadratischen Formen besitzt jedesmal eine einzige den zugehörigen Teiler, nämlich für ein ungerades $p$ die Form $x^{2} + y^{2}$ oder $x^{2} + wy^{2}$, je nachdem $p = 4n + 1$ oder $4n + 3$ ist, für $p = 2$ und für $p = p_{\infty}$ jedesmal die Form~$x^{2} - y^{2}$.
\end{Theorem}

Jede binäre quadratische Form\footnote {Bei den binären Formen ist es zweckmäßig, den mittleren Koeffizienten durch $2b\Sic{101}$ zu bezeichnen.}
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
kann, falls nicht beide äußeren Koeffizienten $a$~und~$c$ Null sind, wenn also \zB\ $a \neq 0$ ist, folgendermaßen geschrieben werden:
\[
\Tag{(4)}
4af(x, y) = (2ax + by)^{2} - (b^{2} - 4ac)y^{2} = \xi^{2} - D\eta^{2},
\]
wo
\[
\Tag{(4^{a})}
D = b^{2} - 4ac
\]
\Pg{302} \so{die Diskriminante der Form~$f$} genannt wird. Sie geht also durch die umkehrbare Substitution:
\[
\Tag{(5)}
\begin{alignedat}{4}
 \xi &= 2ax + b&&y,\qquad & x &= \frac{1}{2a} \xi - \frac{b}{2a}&& \eta \\
\eta &=        &&y,       & y &=                                && \eta
\end{alignedat}
\]
und durch Multiplikation mit der von Null verschiedenen Zahl~$4a$ in die Form $\xi^{2} - D\eta^{2}$ über. Führt man diese in die reduzierte Form $\bar{\xi}^{2} + \epsilon \bar{\eta}^{2}$ über und beachtet, daß sich dann $+\epsilon$ von~$-D$ nur um eine Quadratzahl für den betreffenden Bereich unterscheidet, daß also $\left(\dfrac{-\epsilon}{p}\right) = \left(\dfrac{D}{p}\right)$ ist, so folgt, daß die ursprüngliche Form dann und nur dann den Divisor $p$,~$2$ oder~$p_{\infty}$ enthält, wenn das zugehörige Symbol $\left(\dfrac{D}{p}\right) = +1$ ist. In dem vorher ausgeschlossenen Falle $a = c = 0$ gilt genau dasselbe, denn dann enthält die Form $f(x, y) = bxy$ jede Primzahl~$p$ als Teiler, da sie für $x = 0$, $y \neq 0$ verschwindet; und da in diesem Falle auch
\[
\left(\frac{D}{p}\right) = \left(\frac{b^{2}}{p}\right) = +1
\]
ist, so bildet dieser Fall keine Ausnahme für unser allgemeines Resultat. Es gilt also der Satz:
\begin{Theorem}
Für die quadratische Form $f(x, y) = ax^{2} + bxy + cy^{2}$ besteht stets die Gleichung:
\[
\Tag{(6)}
\left(\frac{f(x, y)}{p}\right) = \left(\frac{D}{p}\right),
\]
wenn $D = b^{2} - 4ac$ ihre Diskriminante ist.
\end{Theorem}

Es sei nun
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
eine binäre quadratische Form, und $p$~eine ungerade Primzahl, welche weder in ihrer Diskriminante $D = b^{2} - 4ac$ noch zugleich in beiden äußeren Koeffizienten $a$~und~$c$ enthalten ist. Dann folgt aus den Gleichungen~\Eq{(5)}, daß auch modulo~$p$\; $f(x, y)$~äquivalent der reduzierten Form $\xi^{2} - D\eta^{2}$ ist; und da die Kongruenz \Pg{303}
\[
\xi^{2} - D\eta^{2} \equiv 0\ (\mod.~p)
\]
dann und nur dann eine Lösung außer der selbstverständlichen $\xi \equiv \eta \equiv 0$ besitzt, wenn $\left(\dfrac{\xi}{\eta}\right)^{2} \equiv D\ (\mod.~p)$, wenn also $\left(\dfrac{D}{p}\right) = +1$ ist, und da genau dasselbe gilt, wenn $a \equiv c \equiv 0\ (\mod.~p)$ also $D \equiv bxy\Sic{102}\ (\mod.~p)$ ist, wie ganz ebenso wie a.~vor.~S. bewiesen wird, so ergibt sich der Satz:
\begin{Theorem}
Alle durch eine binäre quadratische Form eigentlich darstellbaren Zahlen:
\[
m = ax^{2} + bxy + cy^{2}
\]
enthalten außer ev.\ den Teilern der Diskriminante $D = b^{2} - 4ac$ nur solche ungerade Primzahlen~$p$, für welche $\left(\dfrac{D}{p}\right) = +1$, aber keine einzige, für welche $\left(\dfrac{D}{p}\right) = -1$ ist.
\end{Theorem}
Eine ganze Zahl~$m$ kann daher nur dann durch eine quadratische Form $f(x, y)$ eigentlich darstellbar sein, wenn sie keine einzige ungerade Primzahl enthält, zu der $D$ Nichtrest ist.

\begin{Examples}
Beispiele: Ist speziell $b = 0$, so sind in der Form $ax^{2} + cy^{2}$ nur solche ungerade Primzahlen~$p$ enthalten, für welche $\left(\dfrac{-4ac}{p}\right) = \left(\dfrac{-ac}{p}\right) = +1$ ist. So sind \zB\ durch die Form $x^{2} + y^{2}$ nur solche Zahlen eigentlich darstellbar, für deren ungerade Primfaktoren $\left(\dfrac{-1}{p}\right) = +1$ ist, welche also nur Primfaktoren von der Form $4n + 1$ enthalten. In der Form $x^{2} + 2y^{2}$ sind außer $2$ nur Primzahlen~$p$ enthalten, für welche $\left(\dfrac{-2}{p}\right) = +1$ ist, welche also nach \Seite{280}~\Eq{(I)} von der Form $8n + 1$ oder $8n + 3$ sind. Die Form $x^{2} - 2y^{2}$ enthält außer $2$ nur Primteiler, für welche $\left(\dfrac{2}{p}\right) = +1$ ist, welche also von der Form $8n ± 1$ sind. Die Form $x^{2} + 3y^{2}$ stellt nur Zahlen~$m$ eigentlich dar, für deren ungerade Primfaktoren außer~$3$\; $\left(\dfrac{-3}{p}\right) = +1$ ist, welche also alle von der Form $6n + 1$ sind,~usw.
\end{Examples}

Diese Sätze geben uns die Möglichkeit, in manchen Fällen den bereits auf \Seite{32} erwähnten Satz wunderbar einfach zu beweisen, daß in jeder arithmetischen Reihe $ax + b$, wenn $(a, b) = 1$ ist, unendlich \Pg{304} viele Primzahlen enthalten sind; in diesen Fällen kann nämlich der Beweis dieses allgemeinen Satzes genau ebenso geführt werden, wie in dem auf \Seite{30} angegebenen Euklidischen Beweise dafür, daß die Anzahl \emph{aller} Primzahlen unendlich groß ist. Zunächst gebe ich zwei Fälle dieses Satzes, welche die Theorie der quadratischen Formen noch nicht voraussetzen:

\begin{Examples}
\Item{1.} Es gibt unendlich viele Primzahlen von der Form~$4n - 1$.

Angenommen nämlich, die Anzahl dieser Primzahlen $3$,~$7$, $11$, $19$,~\dots~$p$ sei endlich, und $p$ sei die letzte unter ihnen, so ist die aus ihnen gebildete Zahl
\[
m = 4(3·7·11· \dots p) - 1
\]
ungerade und von der Form~$4n - 1$; sie muß also mindestens einen Primfaktor von derselben Form haben, und da sie durch $3$,~$7$,~\dots~$p$ geteilt stets den Rest~$-1$ läßt, so gibt es außer diesen sicher noch weitere Primzahlen dieser Form; unsere Behauptung ist also bewiesen.

\Item{2.} Es gibt unendlich viele Primzahlen der Form~$6n - 1$.

Alle Primzahlen außer $3$ haben entweder die Form~$6n + 1$ oder $6n - 1$. Wäre nun die Anzahl der letzteren endlich und $p$~die letzte unter ihnen, so wäre wieder die aus ihnen gebildete Zahl
\[
m = 6(5·11·17·23 \dots p) - 1
\]
von derselben Form; sie müßte also mindestens einen Primfaktor~$6n - 1$ haben, und daraus schließen wir genau wie vorher, daß es zum mindesten eine Primzahl $q = 6n - 1$ geben muß, welche größer als $p$ ist.

\Item{3.} Es gibt unendlich viele Primzahlen $p = 4n + 1$.

Wäre nämlich die Anzahl $5$,~$13$, $17$, $29$,~\dots~$p$ dieser Primzahlen endlich, und $p$~die letzte, so hätte die Zahl
\[
m = (2·5·13 \dots p)^{2} + 1^{2},
\]
da sie von der Form $x^{2} + y^{2}$ ist, nur Teiler von der Form~$4n + 1$, und da sie durch die vorher angegebenen nicht teilbar ist, so muß es außer diesen sicher noch andere geben.

\Item{4.} Es gibt unendlich viele Primzahlen der Form~$8n + 5$. \Pg{305}

Der Beweis wird genau ebenso wie in~\Eq{(3)} geführt: Angenommen, die Anzahl dieser Primzahlen $5$,~$13$,~\dots~$p$ wäre endlich, und $p$ ihre letzte; die aus ihnen gebildete Zahl
\[
m = (2·5·13 \dots p)^{2} + 1 = x^{2} + y^{2}
\]
hat nur Teiler von der Form~$4n + 1$; alle ihre Primfaktoren haben also die Form $8n + 1$ oder~$8n + 5$. Da sie selbst aber offenbar die Form $8n + 5$ hat, so muß wenigstens einer ihrer Primfaktoren dieselbe Form besitzen und von den vorher aufgeführten verschieden sein.
\end{Examples}

Ganz ebenso folgt aus der Betrachtung der Zahl
\[
m = (7·13·19 \dots p)^{2} + 3·1^{2},
\]
welche nach \Seite{303} unten außer $2$ nur Primteiler von der Form $6n + 1$ hat, daß die Anzahl aller dieser Primzahlen unendlich groß sein muß. Ist $m = (11·19·43\Sic{103} \dots p)^{2} + 2·1^{2}$, wo in der Klammer alle Primzahlen der Form $8n + 3$ bis zu einer gewissen $p$ hin stehen, so hat $m$ nach \Seite{303} nur Primteiler der Formen $8n + 1$ und $8n + 3$; da sie aber selbst von der letzteren Form ist, so muß auch mindestens einer ihrer Primfaktoren dieselbe Form haben. Also ist die Anzahl aller Primzahlen von der Form $8n + 3$ unendlich groß.

Dasselbe folgt für die Primzahlen $8n - 1$ aus der Betrachtung der Zahl $m = (7·23 \dots p)^{2} - 2·1^{2}$, welche selbst von der Form $8n - 1$ ist und nach \Seite{303} lauter Primteiler der Form $8n ± 1$ besitzt. Ebenso zeigt man, daß in der arithmetischen Reihe $12n - 1$ unendlich viele Primzahlen vorkommen, weil die Zahl $m = (11·23·47·59 \dots p)^{2} - 3·1^{2}$ nach \Seite{281}~III außer $2$ nur Primfaktoren $12n ± 1$ besitzt, und zwar mindestens einen der zweiten Form haben muß, weil sie offenbar kongruent~$-2$ modulo~$24$, also von der Form $2(12n - 1)$ ist.

Es gibt unendlich viele Primzahlen $10n - 1$, weil
\[
m = (19·29·59 \dots p)^{2} - 5·1^{2},
\]
wie man nach \Seite{281}~IV leicht erkennt, außer $2$ nur Primfaktoren $10n ± 1$ hat; und da $m$ selbst von der Form $20n + 1 - 5 = 4(5n - 1)$ ist, so muß $m$ mindestens einen Primfaktor $q = 10n - 1$ besitzen.

Wie bereits \aSeite{30} erwähnt wurde, ist es bis jetzt nicht gelungen, den soeben in speziellen Fällen behandelten Dirichletschen Satz über die \Pg{306} arithmetische Reihe auf rein arithmetischem Wege ohne analytische Hilfsmittel zu beweisen. Jedoch läßt sich ein solcher Beweis auch für die speziellen Reihen $ax + 1$ und $ax - 1$ erbringen, wie Genocchi Annali di matematica, Ser.~2, Bd.~2, S.~256 zuerst vollständig bewiesen hat. Neuerdings hat Herr I.~Schur (Sitzungsber.\ d.\ Berl.\ math.\ Ges.\ 1912, S.~40) für unendlich viele weitere arithmetische Reihen den gleichen Beweis elementar geführt, \zB\ für die Reihen:
\[
2^{n} x + (2^{n-1} ± 1),\quad
8ax + (2a + 1),\quad
8ax + (4a + 1),\quad
8ax + (6a + 1),
\]
wo $a$~eine beliebige quadratfreie ungerade Zahl bedeuten kann. Allgemein beweist er den folgenden Satz:
\begin{Theorem}
Ist $b^{2} \equiv 1\ (\mod.~a)$, und kennt man mindestens eine Primzahl der Reihe $ax + b$, die größer als $\dfrac{\phi(a)}{2}$ ist, so kann man elementar schließen, daß in der Reihe $ax + b$ unendlich viele Primzahlen enthalten sind.
\end{Theorem}

Wir wollen eine binäre Form $f(x, y) = ax^{2} + bxy + cy^{2}$ für den Bereich einer Primzahl~$p$ \so{definit} nennen, wenn sie nur Quadratzahlen oder nur Nichtquadratzahlen darstellt; sie soll \so{indefinit} heißen, wenn sie sowohl Quadrate wie Nichtquadrate darstellt. Auch diese Eigenschaft bleibt offenbar bei einer beliebigen Transformation und bei der Multiplikation mit irgendeiner Einheit modulo~$p$ ungeändert. Wir betrachten aber nur den Fall einer \emph{ungeraden} Primzahl~$p$, welche kein Teiler der Diskriminante~$D$ ist. Dann besteht der Satz:
\begin{Theorem}
Eine ganzzahlige Form $f(x, y)$ enthält eine beliebige, nicht in $D$ aufgehende Primzahl~$p$ entweder als Teiler, oder sie ist für den Bereich von~$p$ indefinit.
\end{Theorem}

Ich brauche also nur zu zeigen, daß, falls $\left(\dfrac{D}{p}\right) = -1$ ist, $f(x, y)$ sowohl Quadrate als Nichtquadrate darstellt, und zwar kann dieser Beweis für die zu $f(x, y)$ äquivalente Form $\xi^{2} - D\eta^{2}$ geführt werden. Nehmen wir etwa an, diese Form stellte \zB\ lauter Nichtreste dar, so erhielte man auch lauter Nichtreste, wenn man $\xi = 1$, $2$,~\dots~$\dfrac{p - 1}{2}$ und $\eta$ jedesmal gleich~$1$ wählt. Da dann $\xi^{2}$ alle inkongruenten Reste \Pg{307} $a_{1}$,~\dots~$a_{\efrac{p-1}{2}}$ durchläuft, und da alle $\dfrac{p - 1}{2}$ Zahlen $(a_{i} - D)$ offenbar modulo~$p$ inkongruent sind, so ergeben sich hiernach die $\dfrac{p - 1}{2}$ Kongruenzen:
\[
a_{i} - D \equiv b_{i}\ (\mod.~p),\qquad
\begin{Conditions}
(i = 1, 2, \dots \frac{p - 1}{2})
\end{Conditions}
\]
wo die $a_{i}$ alle Reste, die $b_{i}$ alle Nichtreste sind. Addiert man aber alle diese Kongruenzen und beachtet, daß nach \Seite{267} oben $\sum a_{i} \equiv \sum b_{i} \equiv 0\ (\mod.~p)$ ist, so würde sich $-D·\dfrac{p - 1}{2} \equiv 0\ (\mod.~p)$ ergeben, was mit unserer Voraussetzung über~$D$ im Widerspruch steht. Da die Annahme, die Form stellte lauter Reste dar, genau ebenso als unrichtig erwiesen wird, so ist unser Satz vollständig bewiesen. Auch für $p = 3$, wo dieser Beweis nicht gilt, stellt die Form $\xi^{2} + \eta^{2}$ sowohl $1$ als $2$ dar, ist also indefinit.

\Sect{12-4}{\S~4.}{Die ternären quadratischen Formen und ihre Teiler.}{§ 4. Die ternären quadratischen Formen und ihre Teiler.}

Ich wende mich jetzt zur Untersuchung der ternären quadratischen Formen und ihrer Teiler. Nach \Seite{298}~\Eq{(5)} kann ich sie von vornherein in der Form:
\[
f(x, y, z) = ax^{2} + by^{2} + cz^{2}
\]
gegeben voraussetzen, wo $a$,~$b$,~$c$ beliebige von Null verschiedene rationale Zahlen sind. Ich will das \aSeite{294} allgemein definierte Symbol jetzt auch in der folgenden Form schreiben:
\[
\Tag{(1)}
\left(\frac{f}{p}\right) = \left(\frac{a, b, c}{p}\right):
\]
dasselbe ist also~$±1$, je nachdem die Gleichung $ax^{2} + by^{2} + cz^{2} = 0\ (p)$ eine von Null verschiedene Lösung hat oder nicht.

Wir wollen und können dasselbe Symbol auch gleich~$±1$ annehmen, je nachdem die Gleichung $f = 0$ eine Lösung $(\xi, \eta, \zeta)$ hat, in welcher \emph{alle drei} Zahlen von Null verschieden sind oder nicht. Zwei von ihnen können offenbar nicht Null sein, ohne daß auch die dritte verschwindet. Besitzt aber jene Gleichung eine Lösung $(0, \eta, \zeta)$, in welcher eine Unbekannte, \Pg{308} \zB\ $x = 0$ ist, so kann man aus ihr stets eine solche herleiten, in welcher alle drei Unbekannten von Null verschieden sind.

In der Tat, ist $(\eta, \zeta)$ eine von Null verschiedene Lösung der Gleichung
\[
b\eta^{2} + c\zeta^{2} = 0,
\]
so müssen offenbar beide Größen $\eta$~und~$\zeta$ von Null verschieden sein. Sollen nun $x$,~$y$,~$z$ so gewählt werden, daß
\[
ax^{2} + by^{2} + cz^{2} = 0\ (p)
\]
ist, so folgt durch Subtraktion der vorigen Gleichung:
\[
ax^{2} + b(y^{2} - \eta^{2}) + c(z^{2} - \zeta^{2}) = 0.
\]

Wir setzen nun $z = \zeta$ und suchen dann $x$~und~$y$ so zu bestimmen, daß
\[
ax^{2} + b(y^{2} - \eta^{2}) = 0,
\]
daß also:
\[
ax^{2} = b(\eta - y) (\eta + y)
\]
wird. Zu dem Zwecke zerlegen wir $b$ irgendwie in das Produkt $b = b_{1} b_{2}$ von zwei ganzen oder gebrochenen Faktoren und wählen $x$~und~$y$ so, daß
\[
ax = b_{1} (\eta - y),\quad
 x = b_{2} (\eta + y)
\]
ist. Aus diesen beiden Gleichungen folgt durch Division:
\[
a = \frac{b_{1}}{b_{2}}·\frac{\eta - y}{\eta + y}, \quad\text{also}\quad
\frac{\eta - y}{\eta + y} = \gamma,
\]
wo
\[
\gamma = \frac{ab_{2}}{b_{1}} = \frac{ab}{b_{1}^{2}}
\]
gesetzt ist. Wir wählen nun den bis jetzt ganz beliebigen Teiler $b_{1}$ von $b$ nur so, daß $\gamma \neq ±1$ ist. Dann wird $y = \eta \dfrac{1 - \gamma}{1 + \gamma}$ weder Null noch unendlich, und aus der obigen Gleichung ergeben sich also die Werte
\[
x = 2b_{2} \eta·\frac{1}{1 + \gamma},\quad
y = \eta \frac{1 - \gamma}{1 + \gamma},\quad
z = \zeta,
\]
welche alle von Null verschieden sind. \Pg{309}

Um nun ebenso wie für die binären Formen zu entscheiden, welche ternären Formeln\Sic{104} eine gegebene Primzahl~$p$ enthalten, schreiben wir auch sie in der reduzierten Form:
\[
\Tag{(1^{a})}
f = x^{2} + \epsilon_{1} y^{2} + \epsilon_{2} z^{2},
\]
wo $\epsilon_{1}$ und $\epsilon_{2}$ reduzierte Zahlen sind. Hier unterscheiden wir nun die beiden Fälle, daß entweder $\epsilon_{1}$~und~$\epsilon_{2}$ Einheiten sind, oder daß wenigstens eine von ihnen durch $p$ teilbar ist. Dann beweise ich zuerst den folgenden Satz:
\begin{Theorem}
Sind $\epsilon_{1}$ und $\epsilon_{2}$ beide Einheiten, so besitzt die Form~$f$, falls $p$ ungerade ist, stets den Teiler~$p$, \dh\ in diesem Falle ist stets $\left(\dfrac{1, \epsilon_{1}, \epsilon_{2}}{p}\right) = +1$.
\end{Theorem}

Löst man nämlich die Gleichung $f = 0$ nach $x^{2}$ auf, so folgt aus ihr:
\[
x^{2} = (-\epsilon_{1}) y^{2} + (-\epsilon_{2}) z^{2},
\]
wo auch $(-\epsilon_{1}, -\epsilon_{2})$ Einheiten sind. Nach dem \aSeite{306} bewiesenen Satze besitzt nun die rechts stehende binäre Form entweder den Teiler~$p$, oder sie ist indefinit, \dh\ sie stellt sowohl Quadrate als auch Nichtquadrate dar. In jedem Falle kann man also zwei von Null verschiedene Zahlen $\eta$~und~$\zeta$ so finden, daß:
\[
(-\epsilon_{1}) \eta^{2} + (-\epsilon_{2}) \zeta^{2} = \xi^{2}
\]
wird, wo $\xi$~eine $p$-adische Zahl ist, welche auch Null sein kann. Hiernach ist aber
\[
x = \xi,\quad y = \eta,\quad z = \zeta
\]
eine Lösung unserer Gleichung; die obige Behauptung ist also bewiesen.

Da die Koeffizienten $a$,~$b$,~$c$ sich von den reduzierten $1$,~$\epsilon_{1}$,~$\epsilon_{2}$ nur um Quadratzahlen und einen allen gemeinsamen Faktor unterscheiden, so kann man den soeben bewiesenen Satz auch in der folgenden allgemeineren Form aussprechen:
\begin{Theorem}
Ist $p$~eine ungerade Primzahl, so ist
\[
\Tag{(2)}
\left(\frac{a, b, c}{p}\right) = +1,
\]
\Pg{310} wenn die Koeffizienten alle von gerader oder alle von ungerader Ordnung sind.
\end{Theorem}

Fast ebenso einfach kann dieselbe Frage für den Fall $p = 2$ entschieden werden. Sind auch hier $\epsilon_{1}$~und~$\epsilon_{2}$ Einheiten, so haben sie die Form $(-1)^{\gamma_{i}} 5^{\delta_{i}}$, wo die $\gamma_{i}$~und~$\delta_{i}$ gleich Null oder Eins sein können. Sind beide Indizes $\gamma_{1} = \gamma_{2} = 0$, so ist $\epsilon_{1} \equiv \epsilon_{2} \equiv 1\ (\mod.~4)$, und für diesen Modul genügt also $f$ in~\Eq{(1^{a})} der Kongruenz:
\[
f(x, y, z) = x^{2} + \epsilon_{1} y^{2} + \epsilon_{2} z^{2}
  \equiv x^{2} + y^{2} + z^{2} \equiv 0\ (\mod.~4).
\]
Da aber ein Quadrat $x^{2}$ kongruent Null oder Eins modulo~$4$ wird, je nachdem $x$ gerade oder ungerade ist, so kann nur dann $f(x, y, z)$ durch $4$ teilbar sein, wenn $x$,~$y$ und~$z$ alle gerade sind, weil andernfalls $x^{2} + y^{2} + z^{2}$ kongruent $1$,~$2$, oder~$3$ sein würde. Weil jedoch eine dieser Zahlen nach \Seite{299} immer als Einheit modulo~$2$, also als ungerade vorausgesetzt werden kann, so ist bewiesen, daß die Form~$f$ nicht den Teiler $2$ hat, wenn die Indizes von $\epsilon_{1}$~und~$\epsilon_{2}$ beide Null sind. Hieraus folgt wie vorher, daß die allgemeine Form
\[
f = ax^{2} + by^{2} + cz^{2}
\]
den Teiler $2$ nicht enthält, wenn $a$,~$b$,~$c$ alle gerade oder alle ungerade Ordnungszahlen und außerdem alle den gleichen Index haben.

Haben dagegen $\epsilon_{1}$~und~$\epsilon_{2}$ nicht beide den Index Null, haben also $a$,~$b$,~$c$ nicht alle denselben Index, aber alle gerade oder alle ungerade Ordnungszahlen, so ist $2$ stets ein Teiler der Form~$f$. In der Tat kann man dann immer voraussetzen, daß die Koeffizienten $\epsilon_{1}$~und~$\epsilon_{2}$ weder \emph{beide} die Einheitswurzel~$(-1)$ noch auch \emph{beide} den Faktor~$5$ enthalten; denn wäre dies der Fall, so könnte man $f$ mit~$-1$ bzw.\ mit~$5$ multiplizieren, und man erhielte so eine äquivalente Form, welche unserer letzten Forderung genügte. Dann können aber die reduzierten Formen eventuell durch Vertauschung der Variablen und durch Multiplikation mit~$-1$ auf eine der drei Formen:
\begin{align*}
&x^{2} + y^{2} - 5z^{2} \\
&x^{2} - y^{2} + 5z^{2} \\
&x^{2} - y^{2} + z^{2}
\end{align*}
gebracht werden, welche alle den Teiler $2$ enthalten, da die erste durch \Pg{311} das Wertsystem $(1, 2, 1)$, die beiden letzten durch $(1, 1, 0)$ zu Null gemacht werden. Geht man wieder von der reduzierten zur ursprünglichen Form über, so kann man dieses Resultat in dem folgenden Satz aussprechen:
\begin{Theorem}
Sind die Koeffizienten $a$,~$b$,~$c$ alle von gerader oder alle von ungerader Ordnung, so ist stets und nur dann:
\[
\Tag{(3)}
\left(\frac{a, b, c}{2}\right) = -1,
\]
wenn diese drei Zahlen gleiche Indizes besitzen, wenn also ihre ungeraden Bestandteile $a_{0}$,~$b_{0}$,~$c_{0}$ modulo~$4$ kongruent sind.
\end{Theorem}

Sind zweitens für eine beliebige Primzahl~$p$ nicht alle Koeffizienten $a$,~$b$,~$c$ von gerader bzw.\ von ungerader Ordnung, so kann man stets voraussetzen, daß einer von ihnen, etwa~$c$, von ungerader, die beiden anderen, $a$~und~$b$, von gerader Ordnung sind, da ja im entgegengesetzten Falle die Form~$pf$ dieser Forderung genügen würde. Daher kann man in diesem Falle die zugehörige reduzierte Form~$f$ in der Gestalt
\[
f(x, y, z) = x^{2} + \epsilon_{1} y^{2} + p \epsilon_{2} z^{2}
\]
voraussetzen, wo $\epsilon_{1}$~und~$\epsilon_{2}$ wieder Einheiten sind. Besitzt dann die Gleichung $f = 0\ (p)$ überhaupt eine von Null verschiedene Lösung, so hat sie, wie \Seite{299} bewiesen wurde, auch eine solche $\xi$,~$\eta$,~$\zeta$, bei welcher diese Zahlen ganz sind und wenigstens eine von ihnen eine Einheit ist. Hier sehen wir, daß dann $\xi$~und~$\eta$ beide Einheiten sein müssen, denn enthielte etwa $\xi$ die Primzahl~$p$, so würde aus der Gleichung:
\[
\xi^{2} + \epsilon_{1} \eta^{2} + p \epsilon_{2} \zeta^{2} = 0\ (p)
\]
folgen, daß auch $\eta$ durch $p$ teilbar wäre, und dann müßte dasselbe für $\zeta$ gelten, da die beiden ersten Summanden durch $p^{2}$ teilbar wären. Nimmt man nun zunächst $p$ als irgendeine ungerade Primzahl an und betrachtet unter dieser Voraussetzung die obige Gleichung als Kongruenz modulo~$p$, so ergibt sich:
\begin{align*}
\xi^{2} + \epsilon_{1} \eta^{2}   &\equiv 0\ (\mod.~p) \\
\left(\frac{\xi}{\eta}\right)^{2} &\equiv -\epsilon_{1}\ (\mod.~p),
\end{align*}
\dh\ es muß dann notwendig $\left(\dfrac{-\epsilon_{1}}{p}\right) = +1$ sein. Ist aber diese Bedingung \Pg{312} erfüllt, so ist nach dem \aSeite{301} bewiesenen Satze $p$ ein Teiler der Form $x^{2} + \epsilon_{1} y^{2}$, also auch der Form $x^{2} + \epsilon_{1} y^{2} + p \epsilon_{2} z^{2}$; denn besitzt die erste die Lösung $(\xi, \eta)$, so hat ja die letzte die Lösung $(\xi, \eta, 0)$.

\begin{Theorem}
Die reduzierte quadratische Form $x^{2} + \epsilon_{1} y^{2} + p \epsilon_{2} z^{2}$ besitzt also stets und nur dann den Teiler~$p$, wenn $\left(\dfrac{-\epsilon_{1}}{p}\right) = +1$ ist.
\end{Theorem}
Hieraus folgt genau wie vorher der allgemeine Satz:
\begin{Theorem}
Sind die Koeffizienten der Form $ax^{2} + by^{2} + cx^{2}\Sic{105}$ nicht alle von gerader oder nicht alle von ungerader Ordnung in bezug auf die ungerade Primzahl~$p$, so besitzt diese dann und nur dann den Teiler~$p$, wenn
\[
\Tag{(4)}
\left(\frac{-ab}{p}\right) = +1
\]
ist, falls $a$~und~$b$ die beiden Elemente sind, welche modulo~$2$ kongruente Ordnungszahlen haben.
\end{Theorem}

Haben etwa $a$~und~$c$ modulo~$2$ inkongruente Ordnungszahlen, so ist ja sicher $-ac$ Nichtquadratzahl, weil dieses Produkt von ungerader Ordnung ist. Man kann daher dasselbe Resultat in der folgenden symmetrischen Form aussprechen:
\begin{Theorem}
Sind $a$,~$b$,~$c$ nicht alle von gerader bzw.\ nicht alle von ungerader Ordnung, so ist die ungerade Primzahl~$p$ dann und nur dann ein Teiler von~$f$, wenn wenigstens eines der drei Symbole:
\[
\Tag{(4^{a})}
\left(\frac{-ab}{p}\right),\quad
\left(\frac{-bc}{p}\right),\quad
\left(\frac{-ca}{p}\right)
\]
gleich $+1$ ist.
\end{Theorem}

Ich untersuche endlich, unter welchen Bedingungen die entsprechende für den Bereich von~$2$ reduzierte Form den Teiler $2$ hat, wann also die Gleichung
\[
f = x^{2} + \epsilon_{1} y^{2} + 2\epsilon_{2} z^{2} =0\ (2)
\]
eine Lösung besitzt. Dann muß sie auch hier eine Lösung $(\xi, \eta, \zeta)$ haben, in welcher $\xi$~und~$\eta$ beide ungerade sind. Da dann aber
\[
-(\epsilon_{1} \eta^{2} + 2\epsilon_{2} \zeta^{2}) = \xi^{2}
\]
\Pg{313} sein muß, so besitzt $f$ dann und nur dann den Teiler~$2$, wenn eine Einheit~$\eta$ und eine gerade oder ungerade Zahl~$\zeta$ so gewählt werden können, daß $-(\epsilon_{1} \eta^{2} + 2\epsilon_{2} \zeta^{2})$ von der Form $8n + 1$ ist. Dann ist jedoch
\[
\eta^{2} \equiv 1,\quad
2\zeta^{2} \equiv 2 \text{ oder } 0\ (\mod.~8),
\]
je nachdem $\zeta$ ungerade oder gerade ist; also ist unsere Bedingung dann und nur dann erfüllt, wenn entweder $1 + \epsilon_{1}$ oder $1 + \epsilon_{1} + 2\epsilon_{2}$ durch $8$ teilbar ist. Diese beiden Bedingungen können wir auch in die eine zusammenziehen, daß
\[
\frac{(1 + \epsilon_{1}) (1 + \epsilon_{1} + 2\epsilon_{2})}{8}
\]
eine gerade Zahl sein muß. In der Tat ist jener Quotient stets eine ganze Zahl, da sich die beiden geraden Faktoren des Zählers um das Doppelte~$2\epsilon_{2}$ einer \emph{ungeraden} Zahl unterscheiden. Daher muß einer dieser beiden Faktoren durch eine höhere als die erste Potenz von~$2$ teilbar sein; der andere ist dann genau durch $2$ teilbar. Ist also jener eine Faktor genau durch $4$ teilbar, so enthält der ganze Zähler genau~$8$, der Bruch ist also ungerade, ist dagegen jener Faktor mindestens durch $8$ teilbar, so ist der Bruch gerade; unsere Behauptung ist also bewiesen.

Hiernach können wir das Ergebnis unserer Untersuchung in der Gleichung:
\[
\Tag{(5)}
\left(\frac{1, \epsilon_{1}, 2\epsilon_{2}}{2}\right)
  = (-1)^{\efrac{(1+\epsilon_{1}) (1+\epsilon_{1}+2\epsilon_{2})}{8}}
\]
aussprechen oder auch in dem Satze:
\begin{Theorem}
Die Form $x^{2} + \epsilon_{1} y^{2} + 2\epsilon_{2} z^{2}$ enthält dann und nur dann den Teiler~$2$, wenn $\epsilon_{1}$ oder $\epsilon_{1} + 2\epsilon_{2}$ von der Form $8n - 1$ ist.
\end{Theorem}

Betrachten wir auch hier den allgemeinsten Fall, daß in der Form
\[
f = ax^{2} + by^{2} + cz^{2}\ (2)
\]
die Ordnungszahlen von $a$,~$b$,~$c$ nicht alle modulo~$2$ kongruent sind, so können wir event.\ durch Multiplikation mit~$2$ und Vertauschung der Variablen erreichen, daß $a$~und~$b$ von gerader, $c$~von ungerader Ordnung in bezug auf~$2$ ist. Sind dann $a_{0}$,~$b_{0}$,~$c_{0}$ die zu $a$,~$b$,~$c$ gehörigen Einheiten, so ist $f$~äquivalent $a_{0} x^{2} + b_{0} y^{2} + 2c_{0} z^{2}$, also auch äquivalent \Pg{314}
\[
x^{2} + \frac{b_{0}}{a_{0}} y^{2} + 2\frac{c_{0}}{a_{0}} z^{2};
\]
ersetzt man also in~\Eq{(5)} $\epsilon_{1}$~und~$\epsilon_{2}$ durch $\dfrac{b_{0}}{a_{0}}$~und~$\dfrac{c_{0}}{a_{0}}$ und multipliziert im Exponenten von~$-1$ mit der ungeraden Zahl~$a_{0}^{2}$, so ergibt sich die allgemeine Gleichung:
\[
\Tag{(5^{a})}
\left(\frac{a, b, c}{2}\right)
  = (-1)^{\efrac{(a_{0}+b_{0}) (a_{0}+b_{0}+2c_{0})}{8}},
\]
\dh\ es gilt hier der Satz:
\begin{Theorem}
Sind in der ternären Form $f = ax^{2} + by^{2} + cz^{2}\ (2)$ die Ordnungszahlen der drei Koeffizienten nicht alle kongruent modulo~$2$, und sind $a_{0}$,~$b_{0}$,~$c_{0}$ die zu $a$,~$b$,~$c$ gehörigen Einheiten, so besitzt $f$ stets und nur dann den Teiler~$2$, wenn entweder $a_{0} + b_{0}$ oder $a_{0} + b_{0} + 2c_{0}$ durch $8$ teilbar ist, falls $a$~und~$b$ die beiden Koeffizienten bedeuten, deren Ordnungszahlen modulo~$2$ kongruent sind.
\end{Theorem}

\Sect{12-5}{\S~5.}{Die Darstellung der $p$-adischen Zahlen durch die binären Hauptformen. Das Hilbertsche Symbol. Der allgemeine Dekompositionssatz.}{§ 5. Die Darstellung der p-adischen Zahlen durch die binären Hauptformen. Das Hilbertsche Symbol. Der allgemeine Dekompositionssatz.}

Ich benutze die für die ternären Formen hergeleiteten Sätze jetzt, um die Frage nach der Darstellbarkeit einer gegebenen $p$-adischen Zahl~$e$ durch die \sg\ binäre \so{Hauptform} einer gegebenen Determinante~$d$
\[
x^{2} - dy^{2}
\]
vollständig zu lösen. Ersetzt man in der Gleichung:
\[
\Tag{(1)}
e = x^{2} - dy^{2}\ (p)
\]
$x$~und~$y$ durch $\dfrac{x}{z}$~und~$\dfrac{y}{z}$, so erkennt man ohne weiteres, daß diese Gleichung dann und nur dann eine Lösung hat, wenn dasselbe für die homogene Gleichung:
\[
\Tag{(1^{a})}
f(x, y, z) = -x^{2} + dy^{2} + ez^{2} = 0\ (p)
\]
\Pg{315} gilt, wenn also die ternäre quadratische Form~$f(x, y, z)$ den Teiler~$p$ besitzt oder $\left(\dfrac{-1,d,e}{p}\right) = +1$ ist.

Indem wir eine von Hilbert herrührende Bezeichnung erweitern, wollen wir das Symbol
\[
\Tag{(2)}
\left(\frac{d, e}{p}\right) \quad\text{gleich}\quad \text{$+1$~oder~$-1$}
\]
setzen, je nachdem $e$ durch die Hauptform $x^{2} - dy^{2}$ für den Bereich von~$p$ darstellbar ist, oder nicht, und zwar soll diese Bezeichnung gelten, sowohl wenn $p$~eine Primzahl, als auch wenn $p = p_{\infty}$ ist. Dann ergibt sich aus der soeben durchgeführten Betrachtung für dieses Symbol die Gleichung:
\[
\Tag{(2^{a})}
\left(\frac{d, e}{p}\right) = \left(\frac{-1, d, e}{p}\right),
\]
und da wir dieses letztere in jedem Falle zu finden gelernt haben, so ist das Hilbertsche Symbol damit auch vollständig bestimmt.

Ist zunächst $p = p_{\infty}$, so ist nach \Seite{299}:
\[
\Tag{(3)}
\left(\frac{d, e}{p_{\infty}}\right)
  = \left(\frac{-1, d, e}{p_{\infty}}\right)
  = +1 \text{ oder } -1,
\]
je nachdem wenigstens eine der beiden Zahlen $d$~und~$e$ positiv ist, oder beide negativ sind. Im ersten Falle ist, wie man auch direkt sieht, die Gleichung $e = x^{2} - dy^{2}$ in reellen Zahlen lösbar, im letzten nicht. Also besteht hier die einfache Gleichung:
\[
\Tag{(3^{a})}
\left(\frac{d, e}{p_{\infty}}\right)
  = (-1)^{\efrac{\sgn d-1}{2}·\efrac{\sgn e-1}{2}};
\]
denn der rechts stehende Exponent ist ja stets und nur dann gleich~$1$, wenn $d$~und~$e$ beide negativ sind, sonst aber immer gleich Null.

Hieraus folgt sofort, daß für den Bereich von~$p_{\infty}$ stets die Dekompositionsgleichung gilt:
\[
\Tag{(4)}
\left(\frac{d, ee_{1}}{p_{\infty}}\right)
  = \left(\frac{d, e}{p_{\infty}}\right) \left(\frac{d, e_{1}}{p_{\infty}}\right);
\]
denn nach \Eq{(3^{a})} entspricht sie der Gleichung: \Pg{316}
\[
(-1)^{\efrac{\sgn d-1}{2}·\efrac{\sgn (ee_{1})-1}{2}}
  = (-1)^{\left(\efrac{\sgn e-1}{2}+\efrac{\sgn e_{1}-1}{2}\right) \efrac{\sgn d-1}{2}},
\]
welche ja nach \Seite{283}~\Eq{(3)} richtig ist.

Ist ferner $p$ eine \emph{ungerade} Primzahl, so ergeben sich durch Anwendung der Resultate des vorigen Paragraphen sofort die folgenden Sätze:
\begin{Theorem}
Sind $d$ und $e$ beide durch eine gerade Potenz der ungeraden Primzahl~$p$ teilbar, so ist stets:
\[
\Tag{(5)}
\left(\frac{d, e}{p}\right) = \left(\frac{d_{0}, e_{0}}{p}\right) = +1,
\]
wenn $d_{0}$ und $e_{0}$ hier wie stets im folgenden die zu $d$~und~$e$ gehörigen Einheiten bedeuten, \dh\ in diesem Falle ist $e$ immer durch die Hauptform $x^{2} - dy^{2}$ darstellbar.
\end{Theorem}
In der Tat ist ja unter diesen Voraussetzungen das Symbol $\left(\dfrac{-1, d, e}{p}\right)$ nach dem Satze \Eq{(2)}~\aSeite{309} gleich~$+1$.

Es seien jetzt zweitens $d$~und~$e$ nicht beide von gerader Ordnung. Dann kann eine dieser Zahlen oder auch beide von ungerader Ordnung sein. Wegen der stets bestehenden Gleichung:
\[
\Tag{(6)}
\left(\frac{e, d}{p}\right) = \left(\frac{d, e}{p}\right)
\]
ist es gleichgültig, welche von beiden Zahlen von ungerader, welche von gerader Ordnung angenommen wird; wir wollen im folgenden immer voraussetzen, daß, falls nur eine der beiden Zahlen von ungerader Ordnung ist, dieses $e$ sein soll.

Ist nun erstens nur $e$ von ungerader Ordnung, so ist nach dem \aSeite{312}~\Eq{(4)} bewiesenen Satze:
\[
\Tag{(7)}
\left(\frac{d, e}{p}\right)
  = \left(\frac{-1, d, e}{p}\right)
  = \left(\frac{-1, d_{0}, pe_{0}}{p}\right)
  = \left(\frac{d_{0}}{p}\right).
\]

Sind dagegen $d$~und~$e$ beide von ungerader Ordnung, so folgt nach demselben Satze:
\[
\Tag{(8)}
\left(\frac{d, e}{p}\right)
  = \left(\frac{-1, d, e}{p}\right)
  = \left(\frac{-1, pd_{0}, pe_{0}}{p}\right)
  = \left(\frac{-d_{0} e_{0}}{p}\right).
\]

\Pg{317} Wir können das bisher gefundene Ergebnis in dem folgenden Satze zusammenfassen:
\begin{Theorem}
Ist $p$ eine ungerade Primzahl, so ist das Symbol $\left(\dfrac{d, e}{p}\right)$ gleich~$1$, $\left(\dfrac{d_{0}}{p}\right)$, $\left(\dfrac{-d_{0} e_{0}}{p}\right)$, je nachdem von den beiden Zahlen $d$ und~$e$ keine, eine, nämlich~$e$, oder jede von ungerader Ordnung in bezug auf~$p$ sind\Sic{106}.
\end{Theorem}

Ist endlich $p = 2$, und sind zuerst $d$~und~$e$ beide durch eine gerade Potenz von~$2$ teilbar, so ist nach dem Satze \Eq{(3)}~\aSeite{311}
\[
\left(\frac{d, e}{2}\right)
  = \left(\frac{-1, d, e}{2}\right)
  = \left(\frac{-1, d_{0}, e_{0}}{2}\right)
\]
dann und nur dann gleich~$-1$, wenn $-1$,~$d_{0}$,~$e_{0}$ modulo~$4$ kongruent, wenn also $d_{0}$~und~$e_{0}$ beide von der Form $4n - 1$ sind. Hieraus ergibt sich der Satz:
\begin{Theorem}
Sind $d$ und $e$ modulo~$2$ beide von gerader Ordnung, so ist stets
\[
\Tag{(9)}
\left(\frac{d, e}{2}\right)
  = \left(\frac{d_{0}, e_{0}}{2}\right)
  = (-1)^{\efrac{d_{0}-1}{2}·\efrac{e_{0}-1}{2}},
\]
denn der rechts stehende Exponent ist ja dann und nur dann ungerade, wenn $d_{0}$~und~$e_{0}$ beide von der Form $4n + 3$ sind.
\end{Theorem}

Ist zweitens $e$ von ungerader, $d$~aber von gerader Ordnung, so ist nach \Eq{(5^{a})}~\aSeite{314}:
\[
\Tag{(10)}
\begin{aligned}
\left(\frac{d, e}{2}\right)
  &= \left(\frac{d_{0}, 2e_{0}}{2}\right)
   = \left(\frac{-1, d_{0}, 2e_{0}}{2}\right) \\
  &= (-1)^{\efrac{(d_{0}-1)(d_{0}+2e_{0}-1)}{8}}
   = (-1)^{\efrac{d_{0}^{2}-1}{8}+\efrac{(d_{0}-1)(e_{0}-1)}{4}} \\
  &= \left(\frac{d_{0}, e_{0}}{2}\right) \left(\frac{2}{d_{0}}\right).
\end{aligned}
\]
Sind endlich $d_{0}\Sic{107}$ und $e_{0}\Sic{108}$ beide von ungerader Ordnung, so folgt nach demselben Satze und nach \Eq{(4)}~\aSeite{284}:
\[
\Tag{(11)}
\begin{aligned}
\left(\frac{d, e}{2}\right)
  &= \left(\frac{2d_{0}, 2e_{0}}{2}\right)
   = \left(\frac{-1, 2d_{0}, 2e_{0}}{2}\right) \\
  &= (-1)^{\efrac{(d_{0}+e_{0})(d_{0}+e_{0}-2)}{8}}
   = (-1)^{\efrac{d_{0}^{2}-1}{8}+\efrac{e_{0}^{2}-1}{8}+\efrac{(d_{0}-1)(e_{0}-1)}{4}} \\
  &= \left(\frac{d_{0}, e_{0}}{2}\right)\! \left(\frac{2}{d_{0} e_{0}}\right).
\end{aligned}
\]

\Pg{318} Wir können das Ergebnis dieser letzten Betrachtung in dem folgenden einfachen Satze aussprechen:
\begin{Theorem}
Das Symbol $\left(\dfrac{d, e}{2}\right)$ ist gleich
\[
\Tag{(11^{a})}
\left(\frac{d_{0}, e_{0}}{2}\right),\quad
\left(\frac{d_{0}, e_{0}}{2}\right) \left(\frac{2}{d_{0}}\right),\quad
\left(\frac{d_{0}, e_{0}}{2}\right) \left(\frac{2}{d_{0} e_{0}}\right)
\]
je nachdem von den beiden Zahlen $d$~und~$e$ keine, eine, nämlich $e$ oder jede von ungerader Ordnung in bezug auf~$2$ ist; und hier ist
\[
\Tag{(11^{b})}
\left(\frac{d_{0}, e_{0}}{2}\right) = (-1)^{\efrac{d_{0}-1}{2}·\efrac{e_{0}-1}{2}}.
\]
\end{Theorem}

Mit Hilfe dieser Sätze beweise ich nun sehr leicht den folgenden Hauptsatz über die Zerlegung des Hilbertschen Symboles:
\begin{Theorem}
Wie auch die Zahlen $d$,~$e$,~$e'$ beschaffen sein mögen, immer besteht für jeden Bereich~$K(p)$ die Gleichung:
\[
\Tag{(12)}
\left(\frac{d, ee'}{p}\right)
  = \left(\frac{d, e}{p}\right) \left(\frac{d, e'}{p}\right),
\]
neben welcher, wegen der Symmetrie jenes Symboles, dann natürlich auch die andere gilt:
\[
\Tag{(12^{a})}
\left(\frac{dd', e}{p}\right)
  = \left(\frac{d, e}{p}\right) \left(\frac{d', e}{p}\right).
\]
\end{Theorem}

Diese Sätze sind nur ein anderer Ausdruck des folgenden schönen und einfachen Theorems:
\begin{Theorem}
Sind $e$,~$e'$,~$e''$ drei beliebige Zahlen, für welche
\[
ee'e'' = 1\ (p)
\]
ist, so besteht immer die Gleichung:
\[
\Tag{(13)}
\left(\frac{d, e}{p}\right) \left(\frac{d, e'}{p}\right) \left(\frac{d, e''}{p}\right) = 1.
\]
\end{Theorem}

In der Tat folgt ja aus dieser Gleichung durch Multiplikation mit $\left(\dfrac{d, e''}{p}\right)$: \Pg{319}
\[
\left(\frac{d, e}{p}\right) \left(\frac{d, e'}{p}\right)
  = \left(\frac{d, e''}{p}\right)
  = \raisebox{1ex}{\Bigg(}
      \frac{d, \dfrac{1}{ee'}}{p}
    \raisebox{1ex}{\Bigg)}
  = \raisebox{1ex}{\Bigg(}
      \frac{d, \dfrac{(ee')^{2}}{ee'}}{p}
    \raisebox{1ex}{\Bigg)}
  = \left(\frac{d, ee'}{p}\right).
\]
Umgekehrt folgt durch zweimalige Anwendung von~\Eq{(12)}
\[
\left(\frac{d, e}{p}\right)
\left(\frac{d, e'}{p}\right)
\left(\frac{d, e''}{p}\right)
  = \left(\frac{d, ee'e''}{p}\right)
  = \left(\frac{d, 1}{p}\right) = +1;
\]
denn das letzte Symbol ist~$+1$, da die Gleichung $-x^{2} + dy^{2} + z^{2} = 0$ immer die Lösung $(1, 0, 1)$ hat.

Nur die Richtigkeit von~\Eq{(13)} brauchen wir also zu beweisen. Dabei müssen wir die Fälle unterscheiden, daß $d$~und $e$,~$e'$,~$e''$ von gerader oder von ungerader Ordnung in bezug auf $p$ sind. Ich bemerke nun zunächst, daß von den drei Faktoren $e$,~$e'$,~$e''$ entweder keiner oder zwei von ungerader Ordnung sind, da ihr Produkt gleich~$1$ ist.

Es sei nun $p$ zuerst eine \emph{ungerade} Primzahl; ist dann $d$ von gerader Ordnung, und nehmen wir zunächst $e$,~$e'$,~$e''$ alle ebenfalls von gerader Ordnung an, so ist unsere Gleichung richtig, denn nach \Eq{(5)} geht sie dann über in
\[
\Tag{(14)}
(+1)(+1)(+1) = +1;
\]
ist dagegen unter der gleichen Voraussetzung über~$d$\; $e$~von gerader, aber $e'$~und~$e''$ beide von ungerader Ordnung, so wird in unserer Gleichung das zweite und dritte Symbol nach \Eq{(7)}~\aSeite{316} gleich~$\left(\dfrac{d_{0}}{p}\right)$, dieselbe wird hier also:
\[
\Tag{(14^{a})}
(+1) \left(\frac{d_{0}}{p}\right) \left(\frac{d_{0}}{p}\right)
  = \left(\frac{d_{0}^{2}}{p}\right) = +1.
\]

Ist ferner $d$ von ungerader, $e$,~$e'$,~$e''$ aber von gerader Ordnung, so geht \Eq{(13)} nach demselben Satze über in
\[
\Tag{(14^{b})}
\left(\frac{e_{0}}{p}\right)
\left(\frac{e'_{0}}{p}\right)
\left(\frac{e''_{0}}{p}\right)
  = \left(\frac{e_{0}e'_{0}e''_{0}}{p}\right)
  = \left(\frac{1}{p}\right) = 1;
\]
und wenn endlich $d$ wieder von ungerader Ordnung ist, während $e$ von gerader, $e'$~und~$e''$ von ungerader Ordnung vorausgesetzt werden, so ergibt die Anwendung von \Eq{(8)}~\aSeite{316} auf die zu untersuchende Gleichung:
\[
\Tag{(14^{c})}
\left(\frac{e_{0}}{p}\right)
\left(\frac{-e'_{0}d_{0}}{p}\right)
\left(\frac{-e''_{0}d_{0}}{p}\right)
  = \left(\frac{e_{0}e'_{0}e''_{0}·d_{0}^{2}}{p}\right) = +1,
\]
\Pg{320} und damit ist unsere Behauptung für eine beliebige ungerade Primzahl~$p$ vollständig bewiesen.

Zweitens sei $p = 2$. Dann enthält nach \Eq{(11^{a})}~und~\Eq{(11^{b})} die linke Seite von~\Eq{(13)} als ersten Bestandteil das Produkt:
\begin{align*}
\left(\frac{d_{0}, e_{0}}{2}\right)
\left(\frac{d_{0}, e'_{0}}{2}\right)
\left(\frac{d_{0}, e''_{0}}{2}\right)
  &= (-1)^{\efrac{d_{0}-1}{2}
            \left(\efrac{e_{0}-1}{2}+\efrac{e'_{0}-1}{2}+\efrac{e''_{0}-1}{2}\right)} \\
  &= (-1)^{\efrac{d_{0}-1}{2}\, \efrac{e_{0} e'_{0} e''_{0}-1}{2}} = +1,
\end{align*}
da ja auch das Produkt der zu $e$,~$e'$,~$e''$ gehörigen Einheiten gleich~$1$ ist. Wir haben also nur zu zeigen, daß das Produkt der in~\Eq{(13)} noch hinzutretenden Zusatzfaktoren:
\[
\Tag{(15)}
1,\quad \left(\frac{2}{d_{0}}\right),\quad \left(\frac{2}{d_{0} e_{0}}\right)
\]
für sich ebenfalls gleich~$+1$ ist. Dieser letzte Beweis stimmt aber wörtlich mit dem vorher für ein ungerades $p$ geführten überein, denn hier waren die Werte der in~\Eq{(13)} überhaupt auftretenden Symbole in denselben Fällen:
\[
\Tag{(15^{a})}
1,\quad \left(\frac{d_{0}}{p}\right),\quad \left(\frac{-d_{0} e_{0}}{p}\right),
\]
und da für die Multiplikation der in~\Eq{(15^{a})} stehenden Symbole genau dieselben Sätze bestehen wie für die in~\Eq{(15)} aufgeführten, so ergibt sich auch hier die Richtigkeit unserer Gleichung in den vier unterschiedenen Fällen. Wir erhalten nämlich als das Produkt der Zusatzfaktoren, genau wie in \Eq{(14)},~\Eq{(14^{a})},~\Eq{(14^{b})} und~\Eq{(14^{c})}, für:
\begin{Theorem}
\Item{1.} $d$ von gerader und $e$,~$e'$,~$e''$ von gerader Ordnung:
\[
\Tag{(16)}
(+1)(+1)(+1) = +1.
\]

\Item{2.} $d$ von gerader, $e$ von gerader, $e'$,~$e''$ von ungerader Ordnung:
\[
\Tag{(16^{a})}
(+1) \left(\frac{2}{d_{0}}\right) \left(\frac{2}{d_{0}}\right) = +1.
\]

\Item{3.} $d$ von ungerader, $e$,~$e'$,~$e''$ von gerader Ordnung:
\[
\Tag{(16^{b})}
\left(\frac{2}{e_{0}}\right) \left(\frac{2}{e'_{0}}\right) \left(\frac{2}{e''_{0}}\right) = +1.
\]

\Pg{321} \Item{4.} $d$ von ungerader, $e$ von gerader, $e'$~und~$e''$ aber von ungerader Ordnung:
\[
\left(\frac{2}{e_{0}}\right)
\left(\frac{2}{e'_{0} d_{0}}\right)
\left(\frac{2}{e''_{0} d_{0}}\right) = +1.
\]
\end{Theorem}

Da wir die Richtigkeit von~\Eq{(12)} für den Bereich von~$p_{\infty}$ schon \aSeite{315} in~\Eq{(4)} bewiesen hatten, so ist die Gültigkeit der Dekompositionsgleichung~\Eq{(13)} für die Bereiche von $p$,~$2$,~$p_{\infty}$ vollständig dargetan.

\Sect{12-6}{\S~6.}{Ein Fundamentalsatz für die Theorie der ternären quadratischen Formen.}{§ 6. Ein Fundamentalsatz für die Theorie der ternären quadratischen Formen.}

Wir sind jetzt imstande, einen Fundamentalsatz in der Theorie der ternären quadratischen Formen zu beweisen, welcher das Reziprozitätsgesetz nebst seinen Ergänzungssätzen als speziellen Fall enthält, und der für die Theorie der quadratischen Zahlkörper eine der wichtigsten Grundlagen bildet. Außerdem zeigt er den engen Zusammenhang zwischen den Bereichen $K(2)$,~$K(p)$,~$K(p_{\infty})$, welche hier zum ersten Male in die Arithmetik eingeführt worden sind. Dieser Satz läßt sich folgendermaßen aussprechen:
\begin{Theorem}
Jede ternäre quadratische Form:
\[
f(x_{1}, x_{2}, x_{3})
  = a_{11} x_{1}^{2} + 2a_{12} x_{1} x_{2} + \dots + a_{33} x_{3}^{2}
\]
mit rationalen Zahlkoeffizienten besitzt stets eine endliche, und zwar eine gerade Anzahl von Nichtteilern. Oder, was dasselbe ist: das auf alle Stellen $p$,~$2$,~$p_{\infty}$ erstreckte Produkt
\[
\prod_{(p)} \left(\frac{f(x_{1}, x_{2}, x_{3})}{p}\right)
\]
ist stets gleich~$+1$.
\end{Theorem}

Beim Beweise dieses Satzes können wir die Form~$f$ durch eine umkehrbare Transformation und durch Multiplikation mit einer von Null verschiedenen rationalen Zahl auf die Form
\[
f = -x^{2} + dy^{2} + ez^{2}
\]
\Pg{322} transformiert annehmen, deren Koeffizienten $d$~und~$e$ ganze rationale Zahlen sind. Dann ist also nur zu zeigen, daß das Produkt:
\[
\prod_{(p)} \left(\frac{d, e}{p}\right) = +1
\]
ist. Dabei bemerke ich zunächst, daß in diesem Produkte sicher alle diejenigen Faktoren gleich~$+1$ sind, also fortgelassen werden können, in welchen $p$ ungerade und weder in~$d$ noch in~$e$ enthalten ist. Es kommen also jedesmal nur endlich viele Faktoren überhaupt in Betracht, nämlich die ungeraden Primfaktoren von $d$~oder~$e$ und außerdem eventuell $2$~und~$p_{\infty}$.

Der Beweis dieses Satzes beruht allein auf dem vorher behandelten Zerlegungssatze für das Symbol $\left(\dfrac{d, e}{p}\right)$. Ist nämlich $d = d_{1} d_{2}$ irgendeine Zerlegung von~$d$ in zwei ganzzahlige Faktoren, von denen einer auch $-1$ sein kann, so ist ja:
\[
\prod_{(p)} \left(\frac{d_{1} d_{2}, e}{p}\right)
  = \prod_{(p)} \left(\frac{d_{1}, e}{p}\right)
  · \prod_{(p)} \left(\frac{d_{2}, e}{p}\right).
\]
Unser Satz ist also für $d = d_{1} d_{2}$ bewiesen, wenn seine Richtigkeit für $d = d_{1}$ und $d = d_{2}$ feststeht. Da man nun sowohl $d$ als auch $e$ so lange zerlegen kann, bis alle Faktoren entweder Primzahlen oder~$-1$ geworden sind, so erkennt man, daß der Satz für jedes System~$(d, e)$ bewiesen sein wird, wenn gezeigt ist, daß die folgenden sieben einfachsten Produkte:
\begin{gather*}
\prod_{(p)} \left(\frac{-1, -1}{p}\right),\quad
\prod_{(p)} \left(\frac{-1,  2}{p}\right),\quad
\prod_{(p)} \left(\frac{-1,  q}{p}\right),\\
\prod_{(p)} \left(\frac{ 2,  2}{p}\right),\quad
\prod_{(p)} \left(\frac{ 2,  q}{p}\right),\\
\prod_{(p)} \left(\frac{ q,  q}{p}\right),\quad
\prod_{(p)} \left(\frac{ q,  r}{p}\right)
\end{gather*}
sämtlich gleich $+1$ sind, in denen $q$~und~$r$ beliebige ungerade Primzahlen bedeuten. Jene sieben Spezialfälle können aber mit Hilfe der Ergänzungssätze und des Reziprozitätsgesetzes ohne weiteres bewiesen werden, wenn man beachtet, daß in jenen Produkten außer den zum "`Nenner"' $2$~und~$p_{\infty}$ gehörigen Symbolen immer nur diejenigen beachtet zu werden brauchen, für welche $p$ in $d$~oder~$e$ enthalten ist. Nur beim ersten Produkte ist~$p_{\infty}$ \Pg{323} zu berücksichtigen, denn hier ist wegen \Eq{(3^{a})} \aSeite{315} $\left(\dfrac{-1, -1}{p_{\infty}}\right) = -1$; für alle anderen ist der bezügliche Faktor~$+1$, da hier stets mindestens eine der beiden Zahlen $d$~und~$e$ positiv ist. Ferner werde noch einmal daran erinnert, daß für zwei ungerade Zahlen $a$~und~$b$ das Symbol $\left(\dfrac{a, b}{2}\right)$ gleich~$+1$ ist, wenn wenigstens eine dieser Zahlen die Form $4n + 1$ hat, im entgegengesetzten Falle aber gleich~$-1$ ist. So ergeben sich mit Hilfe der Formeln \aSeite{317} leicht die Gleichungen: {\small
\begin{alignat*}{2}
\tag*{(1)} &
\prod \biggl(\frac{-1, -1}{p}\biggr)
  &&= \biggl(\frac{-1, -1}{p_{\infty}}\biggr)
      \biggl(\frac{-1, -1}{2}\biggr) = (-1)(-1) = +1 \\
\tag*{(2)} &
\prod \biggl(\frac{-1, 2}{ p}\biggr)
  &&= \biggl(\frac{-1, 2}{ 2}\biggr)
    = \biggl(\frac{-1,+1}{ 2}\biggr) \biggl(\frac{2}{-1}\biggr)
    = (+1)(+1) = +1 \\
\tag*{(3)} &
\prod \biggl(\frac{-1, q}{p}\biggr)
  &&= \biggl(\frac{-1, q}{2}\biggr)
      \biggl(\frac{-1, q}{q}\biggr)
    = (-1)^{\efrac{q-1}{2}} \biggl(\frac{-1}{q}\biggr) = +1 \\
\tag*{(4)} &
\prod \biggl(\frac{2, 2}{p}\biggr)
  &&= \biggl(\frac{2, 2}{2}\biggr)
    = \biggl(\frac{1, 1}{2}\biggr) \biggl(\frac{2}{1}\biggr) = +1 \\
\tag*{(5)} &
\prod \biggl(\frac{2, q}{p}\biggr)
  &&= \biggl(\frac{2, q}{2}\biggr)
      \biggl(\frac{2, q}{q}\biggr)
    = \biggl(\frac{1, q}{2}\biggr)
      \biggl(\frac{2}{q}\biggr)
      \biggl(\frac{2}{q}\biggr) = +1 \\
\tag*{(6)} &
\prod \biggl(\frac{q, q}{p}\biggr)
  &&= \biggl(\frac{q, q}{2}\biggr)
      \biggl(\frac{q, q}{q}\biggr)
    = (-1)^{\bigl(\efrac{q-1}{2}\bigr)^{2}} \biggl(\frac{-1}{q}\biggr) = +1 \\
\tag*{(7)} &
\prod \biggl(\frac{q, r}{p}\biggr)
  &&= \biggl(\frac{q, r}{2}\biggr)
      \biggl(\frac{q, r}{q}\biggr)
      \biggl(\frac{q, r}{r}\biggr)
    = (-1)^{\efrac{q-1}{2}·\efrac{r-1}{2}} \biggl(\frac{r}{q}\biggr) \biggl(\frac{q}{r}\biggr)
    = +1.
\end{alignat*}
}

Damit ist dieser Fundamentalsatz vollständig bewiesen. Man erkennt, daß er außer dem \Example{14}Dekompositionssatze für das Symbol $\left(\dfrac{d, e}{p}\right)$ vollständig die Ergänzungssätze und das Reziprozitätsgesetz voraussetzt.

Dagegen ergibt sich aus diesem Satze ein neuer Beweis der beiden Ergänzungssätze und des Reziprozitätsgesetzes für das Jacobi-Legendresche \Pg{324} Symbol. Wir wollen dasselbe noch in der Weise verallgemeinern, daß wir auch den "`Nenner"' ebenso wie den "`Zähler"' als positiv oder negativ voraussetzen; und zwar soll dann immer
\[
\Tag{(8)}
\left(\frac{Q}{-P }\right) =
\left(\frac{Q}{ P }\right) =
\left(\frac{Q}{|P|}\right)
\]
sein, so daß allgemein, wenn $P = ±pp' \dots$ ist,
\[
\left(\frac{Q}{P}\right) = \prod_{p} \left(\frac{Q}{p}\right)
\]
wird.

Sind nun
\[
P = ±pp' \dots,\quad
Q = ±qq' \dots
\]
zwei beliebige ungerade teilerfremde Zahlen, so ergibt die Anwendung unseres Fundamentalsatzes auf die drei quadratischen Formen:
\begin{alignat*}{2}
&-x^{2} - \PadTo[r]{Qy^{2}}{ y^{2}} &&+ Pz^{2} \\
&-x^{2} + \PadTo[r]{Qy^{2}}{2y^{2}} &&+ Pz^{2} \\
&-x^{2} +                   Qy^{2}  &&+ Pz^{2}
\end{alignat*}
die drei Gleichungen:
\begin{align*}
1 &= \prod_{(p)} \left(\frac{-1,P}{p}\right)
   = \left(\frac{-1, P}{p_{\infty}}\right) \left(\frac{-1, P}{2}\right)
   \prod_{p/P} \left(\frac{-1, P}{p}\right) \\
  &= (-1)^{\efrac{\sgn P-1}{2}+\efrac{P-1}{2}}
   · \prod_{p/P} \left(\frac{-1}{p}\right)
   = (-1)^{\efrac{|P|-1}{2}} \left(\frac{-1}{P}\right), \dbrk
1 &= \prod_{(p)} \left(\frac{2, P}{p}\right)
   = \left(\frac{2, P}{2}\right) \prod_{p/P} \left(\frac{2, P}{p}\right)
   = (-1)^{\efrac{P^{2}-1}{8}} \left(\frac{2}{P}\right), \dbrk
1 &= \prod_{(p)} \left(\frac{Q, P}{p}\right)
   = \left(\frac{Q, P}{p_{\infty}}\right) \left(\frac{Q, P}{2}\right)
     \prod_{p/P} \left(\frac{Q, P}{p}\right)
     \prod_{q/Q} \left(\frac{Q, P}{q}\right) \\
  &= (-1)^{\efrac{\sgn P-1}{2}·\efrac{\sgn Q-1}{2}+\efrac{P-1}{2}·\efrac{Q-1}{2}}
     \left(\frac{Q}{P}\right) \left(\frac{P}{Q}\right),
\end{align*}
\dh\ es bestehen für dieses verallgemeinerte Jacobi-Legendresche Zeichen die Gleichungen \Pg{325}
\[
\Tag{(9)}
\begin{alignedat}{2}
&\left(\frac{-1}{P}\right) &&= (-1)^{\efrac{|P|-1}{2}}  \\
&\left(\frac{ 2}{P}\right) &&= (-1)^{\efrac{P^{2} -1}{8}} \\
&\left(\frac{ Q}{P}\right)
  &&= (-1)^{\efrac{\sgn P-1}{2}·\efrac{\sgn Q-1}{2}+\efrac{P-1}{2}·\efrac{Q-1}{2}}
 \left(\frac{ P}{Q}\right).
\end{alignedat}
\]

Für dieses allgemeine Symbol gilt also das gewöhnliche Reziprozitätsgesetz, wenn wenigstens eine der beiden Zahlen $P$~und~$Q$ positiv ist. Sind aber beide negativ, so ist das sonst geltende Vorzeichen noch mit~$-1$ zu multiplizieren. So ist \zB\
\[
\left(\frac{-13}{-7}\right) = -\left(\frac{-7}{-13}\right),\quad
\left(\frac{ 13}{-7}\right) = +\left(\frac{-7}{ 13}\right),
\]
weil $(-7)$ von der Form $4n + 1$ ist.

\Sect{12-7}{\S~7.}{Über die Darstellung der rationalen Zahlen durch binäre Formen.}{§ 7. Über die Darstellung der rationalen Zahlen durch binäre Formen.}

Ich wende den im vorigen Paragraphen bewiesenen Fundamentalsatz an auf die Untersuchung der Frage nach der Darstellbarkeit einer rationalen Zahl~$m$ durch eine beliebige binäre Form
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
von nicht verschwindender Diskriminante $D = b^{2} - 4ac$ für einen beliebigen Bereich~$K(p)$.

Nun besitzt die Gleichung
\[
\Tag{(1)}
m = f(x, y) = ax^{2} + bxy + cy^{2}\ (p)
\]
stets und nur dann eine Lösung, wenn die zugehörige Gleichung:
\[
\Tag{(1^{a})}
f(x, y, z) = ax^{2} + bxy + cy^{2} - mz^{2} = 0\ (p)
\]
eine solche hat, wenn also die ternäre Form $f(x, y, z)$ den Teiler~$p$ enthält; denn jeder Lösung $(\xi, \eta)$ von~\Eq{(1)} entspricht ja eine solche $(\xi, \eta, 1)$ von~\Eq{(1^{a})}, und umgekehrt liefert jedes Wertsystem $(\xi, \eta, \zeta)$, \Pg{326} welches \Eq{(1^{a})} befriedigt, und in dem nach dem Satze \aSeite{308} $\zeta \neq 0$ angenommen werden kann, eine Lösung $x = \dfrac{\xi}{\zeta}$, $y = \dfrac{\eta}{\zeta}$ von~\Eq{(1)}.

Wenden wir nun unser Fundamentaltheorem \aSeite{321} auf die ternäre Form~\Eq{(1^{a})} an, so ergibt sich der folgende einfache Satz:
\begin{Theorem}
Die Anzahl der Körper~$K(p)$, innerhalb deren eine gegebene rationale Zahl~$m$ nicht durch eine gegebene binäre Form von nichtverschwindender Diskriminante dargestellt werden kann, ist endlich und stets eine gerade Zahl.
\end{Theorem}

Die Bedingung
\[
\Tag{(2)}
\left(\frac{f(x, y, z)}{p}\right) = +1
\]
für die Darstellbarkeit von $m$ durch $f(x, y)$ läßt sich nun leicht durch das Hilbertsche Symbol ausdrücken. Dabei können wir von vornherein voraussetzen, daß wenigstens einer der beiden äußeren Koeffizienten $a$~und~$c$ von $f(x, y)$ nicht Null ist; denn anderenfalls könnte ja $f(x, y) = bxy$ durch die Substitution \Eq{(IV)} \aSeite{296}: $x = \xi + \eta$, $y = \xi - \eta$ in die äquivalente Form $b\xi^{2} - b\eta^{2}$ transformiert werden. Ist aber etwa $a \neq 0$, so ist
\begin{align*}
-4a f(x, y, z)
  &= -(2ax + by)^{2} + (b^{2} - 4ac)y^{2} + 4amz^{2} \\
  &= -\xi^{2} + D\eta^{2} + 4am\zeta^{2},
\end{align*}
wenn:
\[
2ax + by = \xi,\quad y = \eta,\quad z = \zeta
\]
gesetzt wird. Also liefert \Eq{(2)} als notwendige und hinreichende Bedingung für die Darstellbarkeit von~$m$ durch $f(x, y)$ für den Bereich von~$p$:
\[
\Tag{(2^{a})}
\left(\frac{D, 4am}{p}\right) = \left(\frac{D, am}{p}\right) = +1
\]
oder:
\[
\Tag{(2^{b})}
\left(\frac{D, m}{p}\right) = \left(\frac{D, a}{p}\right).
\]

Alle durch eine bestimmte Form $f(x, y)$ für einen gegebenen Bereich $K(p)$ darstellbaren rationalen ganzen oder gebrochenen Zahlen~$m$ bilden \Pg{327} einen in sich abgeschlossenen Bereich $(m, m', \dots)$. Für alle und nur diese Zahlen hat also nach \Eq{(2^{b})} das Symbol $\left(\dfrac{D, m}{p}\right)$ einen und denselben Wert, welcher $±1$ sein kann. Ich bezeichne ihn durch $C_{p}$ und nenne ihn \so{den Charakter der Form~$f(x, y)$ in bezug auf~$p$}. Jede Form~$f$ besitzt für $p_{\infty}$,~$2$ und für jede ungerade Primzahl~$p$ je einen eindeutig bestimmten Charakter, welcher in jedem Falle leicht dadurch bestimmt werden kann, daß man für eine geeignet gewählte durch $f$ darstellbare Zahl~$\bar{m}$ das Symbol $\left(\dfrac{D, \bar{m}}{p}\right)$ berechnet. Insbesondere kann \zB\ $\bar{m}$ gleich einer der drei folgenden Zahlen:
\[
\Tag{(3)}
a = f(1, 0),\quad a + b + c = f(1, 1),\quad c = f(0, 1)
\]
gewählt werden.

Nur für eine endliche und zwar für eine gerade Anzahl von Bereichen~$K(p)$ sind die Charaktere einer beliebig gegebenen Form~$f(x, y)$ gleich~$-1$. Ist nämlich $m$ irgendeine durch $f(x, y)$ darstellbare rationale Zahl, so ist ja für jeden Bereich $\left(\dfrac{D, m}{p}\right) = C_{p}$, und aus dem Fundamentalsatz für das Hilbertsche Symbol ergibt sich also die Gleichung:
\[
\Tag{(4)}
\prod_{p} \left(\frac{D, m}{p}\right) = \prod C_{p} = +1,
\]
womit unsere Behauptung bewiesen ist.

Da der Wert des Symboles $\left(\dfrac{D, m}{p}\right)$ ungeändert bleibt, wenn $D$ bzw.\ $m$ mit einer $p$-adischen Quadratzahl multipliziert oder dividiert wird, so können in demselben $D$~und~$m$ durch die zugehörigen reduzierten Werte \Eq{(7)} \aSeite{299} ersetzt werden. Setzt man nämlich, je nachdem der betrachtete Bereich $K(p_{\infty})$,~$K(p)$ oder~$K(2)$ ist:
\[
\Tag{(5)}
\begin{alignedat}{3}
D &= (-1)^{\beta} D_{0}^{2},                            &m &= (-1)^{\beta'} m_{0}^{2}                         &&(p_{\infty}) \\
D &= p^{\alpha} w^{\beta} D_{0}^{2},                    &m &= p^{\alpha'} w^{\beta'} m_{0}^{2}                &&(p) \\
D &= 2^{\alpha} (-1)^{\beta} 5^{\gamma} D_{0}^{2},\quad &m &= 2^{\alpha'} (-1)^{\beta'} 5^{\gamma'}m_{0}^{2}\ &&(2),
\end{alignedat}
\]
wo jedesmal $\alpha$,~$\beta$,~$\gamma$ sowie $\alpha'$,~$\beta'$,~$\gamma'$ gleich $0$~oder~$1$ sein können, so ergeben sich in den unterschiedenen Fällen die Gleichungen: \Pg{328}
\[
\Tag{(6)}
\begin{aligned}
\left(\frac{D, m}{p_{\infty}}\right) &= \left(\frac{(-1)^{\beta}, (-1)^{\beta'}}{p_{\infty}}\right) \\
\left(\frac{D, m}{p}\right)          &= \left(\frac{p^{\alpha} w^{\beta}, p^{\alpha'} w^{\beta'}}{p}\right)\\
\left(\frac{D, m}{2}\right)          &= \left(\frac{2^{\alpha} (-1)^{\beta} 5^{\gamma}, 2^{\alpha'} (-1)^{\beta'} 5^{\gamma'}}{2}\right).
\end{aligned}
\]
Wendet man endlich auf diese Symbole den Dekompositionssatz an, und beachtet, daß nach den Formeln \aSeite{317} die folgenden Gleichungen bestehen: {\small\enlargethispage{12pt}
\[
\tag*{(7)}
\begin{gathered}
\makebox[0pt][c]{$\displaystyle
\left(\frac{-1, -1}{p_{\infty}}\right) = -1,\quad
\left(\frac{p, p}{p}\right) = \left(\frac{-1}{p}\right),\quad
\left(\frac{p, w}{p}\right) = -1,\quad
\left(\frac{w, w}{p}\right) = +1$,} \\
\left(\frac{2, 2}{2}\right) = +1,\quad
\left(\frac{2, -1}{2}\right) = +1,\quad
\left(\frac{-1, -1}{2}\right) = -1, \\
\left(\frac{-1, 5}{2}\right) = +1,\quad
\left(\frac{2, 5}{2}\right) = -1,\quad
\left(\frac{5, 5}{2}\right) = +1,
\end{gathered}
\]
} so ergeben sich aus~\Eq{(6)} die folgenden Gleichungen: {\small
\[
\tag*{(8)}
\begin{aligned}
\left(\frac{D, m}{p_{\infty}}\right)
  &= \left(\frac{-1, -1}{p_{\infty}}\right)^{\beta\beta'} = (-1)^{\beta\beta'} \\
\left(\frac{D, m}{p}\right)
  &= \left(\frac{p, p}{p}\right)^{\alpha\alpha'}
     \left(\frac{p, w}{p}\right)^{\alpha\beta'+\alpha'\beta}
     \left(\frac{w, w}{p}\right)^{\beta\beta'} \\
  &= \left(\frac{-1}{p}\right)^{\alpha\alpha'} (-1)^{\alpha\beta'+\beta\alpha'}
   = (-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'} \\
\left(\frac{D, m}{2}\right)
  &= \left(\frac{2, 2}{2}\right)^{\alpha\alpha'}
   · \left(\frac{2, -1}{2}\right)^{\alpha\beta'+\beta\alpha'}
     \left(\frac{-1, -1}{2}\right)^{\beta\beta'}
   · \left(\frac{2, 5}{2}\right)^{\alpha\gamma'+\alpha'\gamma} \\
  &{}· \left(\frac{-1, 5}{2}\right)^{\beta\gamma'+\beta'\gamma}
     \left(\frac{5, 5}{2}\right)^{\gamma\gamma'}
   = (-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}.
\end{aligned}
\]
} Aus diesen Gleichungen folgt sofort, daß unser Symbol in allen drei unterschiedenen Fällen stets und nur dann für \so{jedes}~$m$, \dh\ für jedes Exponentensystem~$(\beta')$ oder~$(\alpha', \beta')$, oder~$(\alpha', \beta', \gamma')$ gleich~$+1$ ist, wenn die zu $D$ gehörigen Exponenten~$(\beta)$ oder~$(\alpha, \beta)$ oder~$(\alpha, \beta, \gamma)$ sämtlich gleich Null sind, wenn also $D = D_{0}^{2}$ für den betreffenden Bereich eine Quadratzahl ist.

Ist dagegen auch nur einer von den Exponenten der zu $D$ gehörigen Systeme $(\beta)$,~$(\alpha, \beta)$, $(\alpha, \beta, \gamma)$ nicht Null, also gleich~$1$, so erkennt man \Pg{329} leicht, daß bei allen möglichen Wertsystemen $(\beta')$,~$(\alpha', \beta')$, $(\alpha', \beta', \gamma')$ von $m$ genau für die Hälfte die Potenzen
\[
(-1)^{\beta\beta'},\quad
(-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'},\quad
(-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}
\]
gleich~$+1$, für die andere Hälfte aber $-1$ werden. Ist nämlich \zB\ für den Bereich~$K(2)$ einer der Exponenten von~$D$, etwa~$\gamma$, gleich~$1$, während $\alpha$~und~$\beta$ beliebig sein können, und soll
\[
\left(\frac{D, m}{2}\right) = (-1)^{\beta\beta'+\alpha\gamma'+\alpha'} = (-1)^{\epsilon}
\]
sein, wo $\epsilon = 0$ oder~$1$ sein kann, so bestimmt sich aus der Kongruenz:
\[
\beta\beta' + \alpha\gamma' + \alpha' \equiv \epsilon\ (\mod.~2)
\]
$\alpha'$ eindeutig durch $\beta'$~und~$\gamma'$, da ja aus ihr:
\[
\alpha' \equiv \epsilon + \beta\beta' + \alpha\gamma'\ (\mod.~2),
\]
folgt. Alle und nur die Exponentensysteme $(\alpha', \beta', \gamma')$, welche je einem der beiden Werte $0$~und~$1$ von~$\epsilon$ entsprechen, sind also:
\[
(\alpha', \beta', \gamma') = (\epsilon + \beta\beta' + \alpha\gamma', \beta', \gamma'),
\]
wo $\beta'$ und $\gamma'$ gleich $0$~oder~$1$ sein können, und das gibt sowohl für $\epsilon = 0$ als für $\epsilon = 1$ wirklich je vier verschiedene Exponentensysteme.

Nach dem soeben in \Eq{(2^{b})}~\aSeite{326} bewiesenen Satze hat nun das Symbol $\left(\dfrac{D, m}{p}\right)$ für alle und nur die durch $f(x, y)$ innerhalb $K(p)$ darstellbaren Zahlen~$m$ einen und denselben Wert~$C_{p}$. Ist also $D = D_{0}^{2}$ für $K(p)$ eine Quadratzahl, so ist jenes Symbol für jede Zahl~$m$ gleich~$+1$; also ist in diesem Falle sicher $C_{p} = +1$, und jede rationale Zahl~$m$ ist für $K(p)$ durch $f(x, y)$ darstellbar. Ist dagegen $D$ innerhalb $K(p)$ keine Quadratzahl, so ist nach dem soeben bewiesenen Satze für die eine Hälfte aller Zahlklassen das Symbol $\left(\dfrac{D, m}{p}\right)$ gleich~$+1$, für die andere gleich~$-1$; je nachdem hier also das zugehörige $C_{p}$ den einen oder den anderen Wert hat, ist nur die eine oder nur die andere Hälfte aller rationalen Zahlen~$m$ durch die Form~$f(x, y)$ darstellbar. Den Wert von~$C_{p}$ findet man in jedem Falle, indem man für irgendeine durch $f(x, y)$ darstellbare \Pg{330} Zahl~$\bar{m}$, etwa für $a$,~$c$ oder $a + b + c$, das zugehörige Exponentensystem $(\bar{\beta})$,~$(\bar{\alpha}, \bar{\beta})$, oder $(\bar{\alpha}, \bar{\beta}, \bar{\gamma})$ bestimmt und dann aus~\Eq{(8)} den Wert von
\[
C_{p} = \left(\frac{D, \bar{m}}{p}\right)
\]
entnimmt.

Ich will eine Form $f(x, y)$ für einen Bereich $K(p)$ \so{indefinit} nennen, wenn durch sie alle rationalen Zahlen innerhalb $K(p)$ rational dargestellt werden können; dagegen soll $f(x, y)$ für $K(p)$ \so{definit} heißen, wenn nur die Hälfte aller rationalen Zahlen durch sie dargestellt werden kann. Dann kann das Resultat unserer letzten Untersuchung in dem einfachen Satze ausgesprochen werden:
\begin{Theorem}
Eine Form $f(x, y)$ ist stets und nur dann für $K(p)$ indefinit, wenn ihre Diskriminante $D = b^{2} - 4ac$ für jenen Bereich eine Quadratzahl ist. Sie ist also für $K(p_{\infty})$ indefinit, wenn $D$ positiv, sie ist für $K(p)$ bzw.\ für $K(2)$ indefinit, wenn $\left(\dfrac{D}{p}\right)$ bzw.\ $\left(\dfrac{D}{2}\right)$ gleich~$+1$ ist. Ist diese Bedingung nicht erfüllt, so ist $f(x, y)$ definit, \dh\ es werden von den in allen $2$,~$4$,~$8$ Zahlklassen enthaltenen Zahlen~$m$ immer nur die Hälfte, nämlich die in je $1$,~$2$,~$4$ Zahlklassen enthaltenen Zahlen durch $f(x, y)$ dargestellt.
\end{Theorem}

Wir wollen sagen, daß eine Zahl~$D$ oder~$m$ für den Bereich~$K(p_{\infty})$, $K(p)$~oder~$K(2)$ zur Zahlklasse $(\beta)$,~$(\alpha, \beta)$ oder $(\alpha, \beta, \gamma)$ bzw.\ $(\beta')$, $(\alpha', \beta')$, oder $(\alpha', \beta', \gamma')$ gehört, wenn sie für diesen Bereich das entsprechende Exponentensystem besitzt, und wir wollen diese Beziehung jedesmal durch eine Gleichung, \zB\ durch
\[
\Tag{(9)}
D = (\alpha, \beta, \gamma)  \quad\text{oder}\quad
m = (\alpha', \beta', \gamma')\quad (2)
\]
ausdrücken. Dann können die drei allgemeinen Gleichungen \aSeite{328}:
\[
\Tag{(10)}
\begin{aligned}
\left(\frac{D, m}{p_{\infty}}\right) &= (-1)^{\beta\beta'} \\
\left(\frac{D, m}{p}\right) &= (-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'} \\
\left(\frac{D, m}{2}\right) &= (-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}
\end{aligned}
\]
folgendermaßen spezialisiert werden: \Pg{331}

\Item{I)} Für den Bereich $K(p_{\infty})$ ist, falls
\begin{alignat*}{2}
D &= (0) \text{ ist,}\quad &\left(\frac{D, m}{p_{\infty}}\right) &= +1 \\
  &= (1),                  &                                     &= (-1)^{\beta'},
\end{alignat*}
wenn $m = (\beta')$ beliebig gegeben ist.

\Item{II)} Für einen Bereich $K(p)$ ist, falls
\begin{alignat*}{2}
D &= (0, 0) \text{ ist,}\quad &\left(\frac{D, m}{p}\right) &=  +1                                \\
  &= (0, 1),                  &                            &= (-1)^{\alpha'}                     \\
  &= (1, 0),                  &                            &= (-1)^{\efrac{p-1}{2}\alpha'+\beta'} \\
  &= (1, 1),                  &                            &= (-1)^{\efrac{p+1}{2}\alpha'+\beta'},
\end{alignat*}
wenn $m = (\alpha', \beta')$ ist.

\Item{III)}  Für den Bereich $K(2)$ ist, falls
\begin{alignat*}{2}
D &= (0, 0, 0) \text{ ist,}\quad &\left(\frac{D, m}{2}\right) &= +1                            \\
  &= (0, 0, 1),                  &                            &= (-1)^{\alpha'}                \\
  &= (0, 1, 0),                  &                            &= (-1)^{\beta'}                 \\
  &= (1, 0, 0),                  &                            &= (-1)^{\gamma'}                \\
  &= (0, 1, 1),                  &                            &= (-1)^{\alpha'+\beta'}         \\
  &= (1, 0, 1),                  &                            &= (-1)^{\alpha'+\gamma'}        \\
  &= (1, 1, 0),                  &                            &= (-1)^{\beta' +\gamma'}        \\
  &= (1, 1, 1),                  &                            &= (-1)^{\alpha'+\beta'+\gamma'},
\end{alignat*}
wenn $m = (\alpha', \beta', \gamma')$ beliebig gegeben ist.

Wählt man in diesen Gleichungen für $m$ irgendeine \emph{durch~$f(x, y)$ darstellbare Zahl~$\bar{m}$}, so bestimmt diese den Wert des betreffenden Charakters~$C_{p}$, und alle und nur die Zahlen~$m$ sind durch~$f(x, y)$ darstellbar, für welche
\[
\left(\frac{D, m}{p}\right) = C_{p}
\]
ist. \Pg{332}

Bei der Bestimmung dieser einzelnen Charaktere können und wollen wir uns auf den einfachsten Fall beschränken, daß $f(x, y)$ eine sogen.\ \so{primitive Form} ist. Ist nämlich zunächst
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
eine beliebige Form mit rationalen Koeffizienten, so sei:
\[
\delta = (a, b, c)
\]
der größte gemeinsame Teiler derselben, welcher dann und nur dann das negative Vorzeichen erhalten soll, wenn $a$~und~$c$ und~$a + b + c$ sämtlich negativ sind. Ist dann:
\[
\Tag{(11)}
\begin{gathered}
a = \delta a_{0},\quad b = \delta b_{0},\quad c = \delta c_{0}, \\
f(x, y) = \delta f_{0}(x, y) = \delta(a_{0} x^{2} + b_{0} xy + c_{0} y^{2}),
\end{gathered}
\]
so ist $f_{0}(x, y)$ eine ganzzahlige Form mit teilerfremden Koeffizienten, in welcher von den drei Zahlen $a_{0}$,~$c_{0}$, $a_{0} + b_{0} + c_{0}$ mindestens eine positiv ist. Eine solche Form soll \so{primitiv} genannt werden. Ist $D^{(0)} = b_{0}^{2} - 4a_{0} c_{0}$ ihre Diskriminante, so wird
\[
D = D^{(0)} \delta^{2}.
\]

Es sei nun $m = f(\xi, \eta)$ eine für irgendeinen Bereich~$K(p)$ durch $f(x, y)$ darstellbare Zahl; dann folgt aus der obigen Gleichung~\Eq{(11)} durch die Substitution $(x = \xi, y = \eta)$
\[
m = f(\xi, \eta) = \delta f_{0} (\xi, \eta) = \delta m_{0},
\]
wo $m_{0} = f_{0} (\xi, \eta)$ eine durch die zugehörige primitive Form darstellbare Zahl ist. Sind also $C_{p}$~und~$C_{p}^{(0)}$ die Charaktere von $f(x, y)$ und $f_{0}(x, y)$ für den Bereich~$K(p)$, so besteht zwischen ihnen immer die Beziehung:
\[
\Tag{(12)}
\begin{aligned}
C_{p}
  &= \biggl(\frac{D, m}{p}\biggr)
   = \biggl(\frac{D^{(0)}\delta^{2}, m_{0}\delta}{p}\biggr) \\
  &= \biggl(\frac{D^{(0)}, \delta}{p}\biggr)
     \biggl(\frac{D^{(0)}, m^{(0)}}{p}\biggr)\Sic{109}
  = \biggl(\frac{D^{(0)}, \delta}{p}\biggr) C_{p}^{(0)}.
\end{aligned}
\]
Es brauchen somit wirklich im Folgenden nur die Charaktere beliebiger primitiver Formen untersucht zu werden, da diejenigen für Formen vom Teiler~$\delta$ aus ihnen durch die Multiplikation mit $\left(\dfrac{D^{(0)}, \delta}{p}\right)$ hervorgehen. \Pg{333}

Es sei jetzt also $f(x, y)$ eine primitive Form; dann kann unter den durch sie darstellbaren Zahlen~$m$ stets eine Zahl~$\bar{m}$ so ausgewählt werden, daß sie positiv ist, falls der Bereich $K(p_{\infty})$ ist, oder daß sie für einen der anderen Bereiche $K(p)$ bzw.\ $K(2)$ die betreffende Primzahl nicht enthält. In der Tat ist ja von den drei durch $f(x, y)$ darstellbaren ganzen Zahlen
\[
(f(1, 0), f(1, 1), f(0, 1)) = (a, a + b + c, c)
\]
nach der Definition der primitiven Formen mindestens eine positiv, aber auch mindestens eine durch eine beliebig gegebene Primzahl~$p$ nicht teilbar, da der größte gemeinsame Teiler $(a, a + b + c, c) = (a, b, c) = 1$ ist. Wählt man also für den betreffenden Bereich $K(p_{\infty})$,~$K(p)$ oder~$K(2)$ für $\bar{m}$ jedesmal diejenige Zahl oder eine von den Zahlen $a$,~$a + b + c$,~$c$ aus, welche positiv ist bzw.\ welche $p$ oder~$2$ nicht enthält, so ist unserer Forderung in jedem Falle genügt. Für die so gewählte durch $f(x, y)$ darstellbare Zahl~$\bar{m}$ ist also in den drei unterschiedenen Fällen:
\[
\bar{m} = (0)\quad (p_{\infty}),\qquad
\bar{m} = (0, \bar{\beta})\quad (p),\qquad
\bar{m} = (0, \bar{\beta}, \bar{\gamma})\quad (2),
\]
wo $\bar{\beta}$ bzw.\ $\bar{\beta}$, $\bar{\gamma}$ durch dieses spezielle $\bar{m}$ bestimmt sind. Setzt man nun dieses $\bar{m}$ für $m$ in \Iref{I},~\Iref{II},~\Iref{III} ein und beachtet man zugleich, daß für ein ungerades~$p$
\[
(-1)^{\bar{\beta}} = \left(\frac{\bar{m}}{p}\right),
\]
für $p = 2$ aber nach \Seite{271} unten
\[
(-1)^{\bar{\beta}}  = (-1)^{\efrac{\bar{m}-1}{2}} = \left(\frac{-1}{\bar{m}}\right),\quad
(-1)^{\bar{\gamma}} = (-1)^{\efrac{\bar{m}^{2}-1}{8}} = \left(\frac{2}{\;\bar{m}\;}\right)
\]
ist, so ergeben sich für die gesuchten Charaktere $C_{p_{\infty}}$,~$C_{p}$,~$C_{2}$ die folgenden Werte:

\Item{I')} Für den Bereich $K(p_{\infty})$ ist, wenn
\[
D = (\beta) \text{ ist,}\quad
C_{p_{\infty}} = \left(\frac{D, \bar{m}}{p_{\infty}}\right) = +1.
\]

\Item{II')} Für einen Bereich $K(p)$ ist, wenn \Pg{334}
\begin{alignat*}{2}
D &= (0, \beta) \quad\text{ist,}\quad & C_{p} &= \left(\frac{D, \bar{m}}{p}\right) = +1, \\
  &= (1, \beta) \quad\Ditto{ist},& C_{p} &= (-1)^{\bar{\beta}} = \left(\frac{\bar{m}}{p}\right).
\end{alignat*}

\Item{III')} Für den Bereich $K(2)$ ist für:
\begin{alignat*}{4}
D &= (0, 0, \gamma) \quad & C_{2} &=  +1 \\
  &= (0, 1, \gamma)       &       &= (-1)^{\bar{\beta}}              &&= \left(\frac{-1}{\bar{m}}\right) &&= (-1)^{\efrac{\bar{m}-1}{2}}    \\
  &= (1, 0, \gamma)       &       &= (-1)^{\bar{\gamma}}             &&= \left(\frac{2}{\;\bar{m}\;}\right) &&= (-1)^{\efrac{\bar{m}^{2}-1}{8}} \\
  &= (1, 1, \gamma)       &       &= (-1)^{\bar{\beta}+\bar{\gamma}}
                                                                     &&= \left(\frac{-2}{\bar{m}}\right) &&= (-1)^{\efrac{(\bar{m}-1)(\bar{m}-3)}{8}},
\end{alignat*}
wobei in den unterschiedenen Fällen jedesmal $\beta$ bzw.\ $\gamma$ beliebig gewählt werden kann.

Zusammenfassend kann man alle diese Resultate über primitive Formen in dem folgenden einfachen Satze aussprechen:
\begin{Theorem}
Für eine beliebige primitive Form $f(x, y)$ ist stets $C_{p_{\infty}} = +1$; ferner ist für jede ungerade Primzahl~$p$
\begin{alignat*}{3}
\Tag{(13)}
C_{p} &= \left(\frac{\bar{m}}{p^{\alpha}}\right),   &&\text{wenn}\quad
D = p^{\alpha} w^{\beta} D_{0}^{2}                    &&(p),
\intertext{und}
\Tag{(13^{a})}
C_{2} &= \left(\frac{2^{\alpha} (-1)^{\beta}}{\bar{m}}\right),\quad &&\text{wenn}\quad
D = 2^{\alpha} (-1)^{\beta} 5^{\gamma} D_{0}^{2}\quad &&(2)
\end{alignat*}
ist, und wenn jedesmal $\bar{m}$ irgendeine durch $f$ darstellbare Einheit bedeutet.
\end{Theorem}

Nur für eine endliche Anzahl von Bereichen $K(p)$ kann $C_{p} = -1$ sein. Um diese Bereiche deutlicher charakterisieren zu können, setze ich
\[
\Tag{(14)}
D = \bar{D} Q^{2},
\]
wo $Q^{2}$ die größte in $D$ enthaltene rationale Quadratzahl ist, wo also die ganze Zahl~$\bar{D}$ lauter einfache Primfaktoren enthält. Dann soll $\bar{D}$ \so{der Kern der Diskriminante~$D$} genannt werden. Da sich \Pg{335} $D$~und~$\bar{D}$ um eine Quadratzahl unterscheiden, so besitzt $\bar{D}$ für jeden Bereich $K(p)$ dasselbe Exponentensystem $(\beta)$,~$(\alpha, \beta)$ oder $(\alpha, \beta, \gamma)$ wie~$D$, und für alle und nur die Primteiler des Kernes $\bar{D}$ ist $\alpha = 1$, für alle anderen $\alpha = 0$.

Aus den Gleichungen \Iref{I'},~\Iref{II'},~\Iref{III'} folgt nun, daß bei einer primitiven Form~$C_{p}$ überhaupt nur dann gleich $-1$ sein \emph{kann}, wenn $\alpha = 1$, wenn also $p$ oder~$2$ eine der im Kern~$\bar{D}$ enthaltenen Primzahlen ist; außerdem noch für $p = 2$, wenn $\alpha = 0$, $\beta = 1$, wenn also $\bar{D} = (-1) 5^{\gamma} D_{0}^{2} \equiv -1\ (\mod.~4)$ ist. In allen anderen Fällen ist ja $C_{p} = +1$, wie aus \Eq{(13)}~und~\Eq{(13^{a})} unmittelbar hervorgeht.

Es ist nun leicht anzugeben, welche Zahlklassen rationaler Zahlen~$m$ jedesmal durch eine gegebene primitive Form $f(x, y)$ von der Diskriminante~$D$, oder, was ja ganz dasselbe ist, vom Diskriminantenkern~$\bar{D}$ darstellbar sind. Soll nämlich eine Zahl~$m$, welche wir wieder je nach dem gerade betrachteten Körper $K(p_{\infty})$,~$K(p)$ oder~$K(2)$ in der Form schreiben:
\begin{alignat*}{2}
m &= (-1)^{\beta'} m_{0}^{2} && (p_{\infty}), \\
m &= p^{\alpha'} w^{\beta'} m_{0}^{2} && \PadTo{(p_{\infty})}{(p),} \\
m &= 2^{\alpha'} (-1)^{\beta'} 5^{\gamma'} m_{0}^{2}\quad && \PadTo{(p_{\infty})}{(2),}
\end{alignat*}
durch $f(x, y)$ darstellbar sein, so muß ja:
\[
\left(\frac{D, m}{p}\right) = C_{p},
\]
\dh\ es muß in den drei unterschiedenen Fällen:
\[
(-1)^{\beta\beta'},\quad
(-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'},\quad
(-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}
\]
gleich dem Werte $(-1)^{\epsilon}$ von $C_{p}$ sein, wie er in \Iref{I'},~\Iref{II'},~\Iref{III'} durch die Exponenten $0$,~$\bar{\beta}$,~$\bar{\gamma}$ einer durch $f(x, y)$ darstellbaren Einheit~$\bar{m}$ ausgedrückt wurde. Löst man also die so sich ergebenden Kongruenzen modulo~$2$:
\begin{gather*}
\beta\beta' \equiv 0, \qquad
\frac{p - 1}{2} \alpha\alpha' + \alpha\beta' + \beta\alpha'
  \equiv \alpha\bar{\beta}, \\
\beta\beta' + \alpha\gamma' + \gamma\alpha'
  \equiv \beta\bar{\beta} + \alpha\bar{\gamma},
\end{gather*}
wie \aSeite{329} auf, so ergibt sich leicht die folgende vollständige Tabelle aller durch $f(x, y)$ für den Bereich $K(p_{\infty})$,~$K(p)$ oder~$K(2)$ darstellbaren rationalen Zahlen: \Pg{336}

\Item{I'')} für den Bereich $K(p_{\infty})$: Ist
\begin{alignat*}{3}
D&=(0), \quad&&\text{so ist}\quad   &m &= (\beta') \\
 &=(1),      &&\Ditto{so}\ \Ditto{ist}   &m &= (0).
\end{alignat*}

\Item{II'')} für einen Bereich $K(p)$: Ist
\begin{alignat*}{3}
D &= (0, 0),\quad&&\text{so ist}\quad            &m &= (\alpha', \beta') \\
  &= (0, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (0, \beta') \\
  &= (1, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \frac{p - 1}{2}\alpha' + \bar{\beta}) \\
  &= (1, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \frac{p + 1}{2}\alpha' + \bar{\beta}).
\end{alignat*}

\Item{III'')} für den Bereich $K(2)$: Ist
\begin{alignat*}{3}
D &= (0, 0, 0),\quad&&\text{so ist}\quad            &m &= (\alpha', \beta', \gamma') \\
  &= (0, 0, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (0, \beta', \gamma') \\
  &= (0, 1, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \bar{\beta}, \gamma') \\
  &= (1, 0, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \beta', \bar{\gamma}) \dbrk
  &= (0, 1, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\beta'+ \bar{\beta}, \beta', \gamma') \\
  &= (1, 0, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\gamma'+\bar{\gamma}, \beta', \gamma') \\
  &= (1, 1, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \gamma'+\bar{\beta}+\bar{\gamma}, \gamma') \\
  &= (1, 1, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \alpha'+\gamma'+\bar{\beta}+\bar{\gamma}, \gamma'),
\end{alignat*}
wo $\bar{\beta}$, $\bar{\gamma}$ jedesmal die Exponenten der fest gewählten Einheit~$\bar{m}$ sind, während $\alpha'$,~$\beta'$,~$\gamma'$ unabhängig voneinander die Werte Null und Eins annehmen können. Man sieht hier direkt, daß wirklich jede indefinite Form, für welche also $D$ bzw.\ gleich $(0)$,~$(0, 0)$, $(0, 0, 0)$ ist, alle möglichen $2$,~$4$,~$8$ Zahlklassen für die Bereiche $K(p_{\infty})$,~$K(p)$,~$K(2)$ darstellt, daß aber jede definite primitive Form nur die Hälfte, nämlich bzw.\ $1$,~$2$,~$4$ solche Zahlklassen darstellen kann.

Ich wende mich nun zur Lösung der Frage, wann eine vorgelegte rationale Zahl~$m$ \so{überall}, \dh\ für jeden der unendlich vielen Bereiche $K(p)$,~$K(2)$ und~$K(p_{\infty})$ durch eine gegebene primitive Form $f(x, y)$ darstellbar ist. Ist wieder $D$ ihre Diskriminante, und
\[
\bar{D} = ±2^{\alpha} p_{1} p_{2} \dots p_{\mu}\qquad
\begin{Conditions}
(\alpha=0 \text{ oder } 1)
\end{Conditions}
\]
\Pg{337} ihr Diskriminantenkern, so ist $m$ stets und nur dann überall durch $f(x, y)$ darstellbar, wenn die unendlich vielen Gleichungen:
\[
\left(\frac{\bar{D}, m}{p}\right) = C_{p}
\]
für jeden Bereich $K(p)$ erfüllt sind. Setzen wir entsprechend wie für~$D$
\[
m = \bar{m}k^{2}, \quad\text{wo}\quad
\bar{m} = ±2^{\alpha'} \bar{p}_{1} \bar{p}_{2} \dots \bar{p}_{\nu},
\]
der Kern von~$m$, auch nur einfache Primfaktoren enthält, so reduzieren sich jene Bedingungen auf die einfacheren:
\[
\left(\frac{\bar{D}, \bar{m}}{p}\right) = C_{p}.
\]
Wir wollen von vornherein voraussetzen, daß $\bar{m}$ zu $2\bar{D}$ teilerfremd, daß also
\[
\bar{m} = ±\bar{p}_{1} \bar{p}_{2} \dots \bar{p}_{\nu}
\]
ungerade ist, und die $p_{i}$ von den $\bar{p}_{k}$ verschieden sind. Der allgemeinste Fall kann wegen der Dekomponierbarkeit des Hilbertschen Symboles leicht auf diesen reduziert werden. Wir stellen jetzt also die folgende Frage:
\begin{Theorem}
Wie muß eine Zahl~$m$, deren Kern zu $2\bar{D}$ teilerfremd ist, beschaffen sein, damit sie für jeden Bereich $K(p)$ durch eine gegebene primitive Form vom Kern~$\bar{D}$ darstellbar ist?
\end{Theorem}

Ist zunächst $\bar{D}$ positiv, so kann $\bar{m}$ sowohl positiv als negativ sein; ist $\bar{D}$ negativ, so muß $\bar{m}$ positiv sein.

Ist zweitens $\bar{p}_{k}$ ein Kernteiler von~$m$, \dh\ irgend einer der Primteiler von~$\bar{m}$, so folgt aus der \aSeite{317} angegebenen Fundamentaleigenschaft des Hilbertschen Symboles, daß
\[
\Tag{(15)}\
\left(\frac{\bar{D}, \bar{m}}{\bar{p}_{k}}\right)
  = \left(\frac{\bar{D}}{\bar{p}_{k}}\right) = +1
\]
sein muß, weil \ndV\ $\bar{D}$ nicht durch $\bar{p}_{k}$ teilbar, und weil nach \Eq{(II')} \aSeite{334} $C_{\bar{p}_{k}} = +1$ ist. Ist dagegen $p_{i}$ einer der $\mu$ Kernteiler von~$\bar{D}$, so muß für ihn \Pg{338}
\[
\Tag{(15^{a})}
\left(\frac{\bar{D}, \bar{m}}{p_{i}}\right) = \left(\frac{\bar{m}}{p_{i}}\right) = C_{p_{i}}
\]
sein, wo diese Charaktere gleich $+1$~oder~$-1$ sein können, je nach der Natur von~$f(x, y)$. Durch jede von diesen $\mu$ Gleichungen
\[
\Tag{(15^{b})}
\left(\frac{\bar{m}}{p_{i}}\right) = ±1
\]
wird der Kern $\bar{m}$ modulo~$p_{i}$ genau $\dfrac{p_{i} - 1}{2}$-deutig bestimmt, denn derselbe muß ja entweder einem der $\dfrac{p_{i} - 1}{2}$ Reste oder einem der $\dfrac{p_{i} - 1}{2}$ Nichtreste modulo~$p_{i}$ kongruent sein.

Ist endlich $p = 2$, so folgt aus \Eq{(III'')} \aSeite{336}, daß, falls
\begin{alignat*}{3}
\bar{D} &= (0, 0, \gamma)\quad &&\text{ist,}\quad &\bar{m}&= (0, \beta', \gamma') \\
        &= (0, 1, \gamma)      &&\Ditto{ist},     &       &= (0, \bar{\beta}, \gamma') \\
        &= (1, 0, \gamma)      &&\Ditto{ist},     &       &= (0, \beta', \bar{\gamma}) \\
        &= (1, 1, \gamma)      &&\Ditto{ist},     &       &= (0, \gamma' + \bar{\beta} + \bar{\gamma}, \gamma')
\end{alignat*}
sein muß. Ist also im ersten Falle $\bar{D} = (0, 0, \gamma)$, also
\[
\bar{D} \equiv 1\ (\mod.~4),
\]
so ist $\bar{m} \equiv 1$, $3$,~$5$,~$7\ (\mod.~8)$, \dh\ vierdeutig modulo~$8$ bestimmt; ist dagegen in den drei letzten Fällen:
\[
\bar{D} \equiv -1\ (\mod.~4),\quad
\bar{D} \equiv +2\ (\mod.~8),\quad
\bar{D} \equiv -2\ (\mod.~8),
\]
so ist jedesmal $\bar{m}$ nur zweideutig modulo~$8$ bestimmt.

Ist endlich $p$ eine ungerade Primzahl, welche weder in $\bar{D}$ noch in $\bar{m}$ enthalten ist, so ist ja die bezügliche Bedingungsgleichung
\[
\left(\frac{\bar{D}, \bar{m}}{p}\right) = C_{p} = +1
\]
nach dem Satze \aSeite{317} von selbst erfüllt.

Durch die Bedingungen \Eq{(15)}~und~\Eq{(15^{a})} zusammengenommen wird also der Kern~$\bar{m}$ von~$m$ modulo \Pg{339}
\[
\Delta = 8p_{1} p_{2} \dots p_{\mu}
\]
genau $r$-deutig bestimmt, wo
\[
r = 4 \prod \frac{p_{i} - 1}{2} \quad\text{oder}\quad
r = 2 \prod \frac{p_{i} - 1}{2}
\]
ist, je nachdem $\bar{D}$ von der Form $4n + 1$ ist oder nicht, \dh\ die Kerne aller durch $f(x, y)$ möglicherweise darstellbaren Zahlen~$m$ sind stets in $r$ arithmetischen Reihen:
\[
\Tag{(16)}
\bar{m} = \bar{m}_{0} + \Delta l
\]
enthalten, deren Anfangsglieder~$\bar{m}_{0}$ die $r$ kleinsten positiven modulo~$\Delta$ inkongruenten Lösungen der Gleichungen
\[
\left(\frac{\bar{m}_{0}}{p_{i}}\right) = C_{p_{i}},\quad
\left(\frac{\bar{D}, \bar{m}_{0}}{2}\right) = C_{2}
\]
sind.

Von diesen Zahlen~$\bar{m}$ in~\Eq{(16)} können nach der \aSeite{337} unten gemachten Bemerkung entweder die positiven und negativen Glieder oder nur die positiven Glieder durch $f(x, y)$ dargestellt werden, je nachdem~$\bar{D}$ positiv oder negativ ist.

Nach den Bedingungen~\Eq{(15)} ist endlich eine in den so beschränkten arithmetischen Reihen $\bar{m}_{0} + \Delta l$ enthaltene ganze Zahl~$\bar{m}$ stets und nur dann der Kern einer durch $f(x, y)$ überall darstellbaren Zahl $m = \bar{m} k^{2}$, wenn für alle ihre Primfaktoren~$\bar{p}$ der Kern $\bar{D}$ quadratischer Rest, wenn also der Kern von~$D$ quadratischer Rest des Kernes von~$m$ ist.

\Sect{12-8}{\S~8.}{Einteilung der binären quadratischen Formen in Geschlechter.}{§ 8. Einteilung der binären quadratischen Formen in Geschlechter.}

Wir wollen zwei Formen $f(x, y)$ und $f'(x, y)$ desselben Kernes~$\bar{D}$ \so{äquivalent} nennen und sie in ein und dasselbe \so{Formengeschlecht~$G$} rechnen, wenn sie dieselben rationalen Zahlen $(m, m', m'', \dots)$ überall darstellen, wenn sie also für alle Bereiche $K(p)$,~$K(p')$,~\dots\ dieselben Charaktere $C_{p}$,~$C_{p'}$,~\dots\ besitzen. Sind die betrachteten Formen primitiv, und sind wieder $(p_{1}, p_{2}, \dots p_{\mu})$ die ungeraden Primteiler des Kerns, so sind $f(x, y)$ und $f'(x, y)$ stets und nur dann äquivalent, wenn die $\mu$ bzw.\ $(\mu + 1)$ Gleichungen: \Pg{340}
\begin{align*}
C_{p_{1}} &= C'_{p_{1}},\quad C_{p_{2}} = C'_{p_{2}},\ \dots\quad C_{p_{\mu}} = C'_{p_{\mu}}
\intertext{bzw.}
C_{2} = C'_{2},\quad
C_{p_{1}} &= C'_{p_{1}},\quad C_{p_{2}} = C'_{p_{2}},\ \dots\quad C_{p_{\mu}} = C'_{p_{\mu}}
\end{align*}
sämtlich erfüllt sind, jenachdem $\bar{D}$ von der Form $4n + 1$ ist oder nicht, da ja für alle übrigen Bereiche~$K(p)$ stets $C_{p} = C'_{p} = +1$ ist. Ein Geschlecht, in welchem alle übrigen Charaktere~$+1$ sind, soll \so{ein primitives Formengeschlecht vom Kern~$\bar{D}$} genannt werden, obwohl dasselbe sehr wohl auch nicht primitive Formen enthalten kann. Nur mit solchen primitiven Geschlechtern wollen wir uns in den folgenden kurzen Betrachtungen beschäftigen. Wir wollen das vollständige System
\[
(C_{p_{i}}) \quad\text{bzw.}\quad (C_{2}, C_{p_{i}})
\]
der Charaktere, welche alle Formen eines solchen Geschlechtes für die Bereiche $(K(p_{i}))$ bzw.\ $(K(2), K(p_{i}))$ besitzen, den \so{primitiven Gesamtcharakter dieses Geschlechtes} nennen und ihn durch
\[
\Tag{(1)}
\frakC = (C_{p_{i}}) = (C_{p_{1}}, \dots C_{p_{\mu}}) \quad\text{bzw.}\quad
(C_{p_{0}}, C_{p_{1}}, \dots C_{p_{\mu}})
\]
bezeichnen, indem wir $p_{0} = 2$ setzen, falls diese Primzahl bei den Charakteren in Betracht kommt. Dann gehören zwei primitive oder nicht primitive Formen $f$~und~$f'$ stets und nur dann in dasselbe primitive Geschlecht, wenn sie dieselben primitiven Gesamtcharaktere $\frakC(f)$~und~$\frakC(f')$ haben, und wenn alle ihre übrigen Charaktere gleich~$+1$ sind.

Die Anzahl aller primitiven Geschlechter kann in den beiden oben unterschiedenen Fällen höchstens gleich $2^{\mu-1}$ bzw.\ $2^{\mu}$ sein, da nach dem \aSeite{327}~\Eq{(4)} bewiesenen Satze das Produkt $\prod C_{p_{i}}$ gleich~$+1$ und somit einer jener Charaktere durch die übrigen eindeutig bestimmt ist, während jeder von diesen übrigen Charakteren die beiden Werte $+1$ oder $-1$ haben kann.

Kann man für einen gegebenen Kern~$\bar{D}$ ein System von $N = 2^{\mu-1}$ bzw.\ $N = 2^{\mu}$ rationalen Formen vom Kern~$\bar{D}$ aufstellen, deren Gesamtcharaktere alle zulässigen Wertsysteme $(±1, ±1, \dots ±1)$ von $\mu$ bzw.\ $\mu + 1$ Elementen sind, während alle übrigen Charaktere $C_{p} = +1$ sind, so ist damit bewiesen, daß die Anzahl der primitiven Geschlechter vom Kern~$\bar{D}$ wirklich diesen größten möglichen Wert hat; und dieses Repräsentantensystem: \Pg{341}
\[
\Tag{(2)}
(f_{1}(x, y), f_{2}(x, y), \dots f_{N}(x, y))
\]
hat dann die wichtige Eigenschaft, daß jede rationale Zahl~$m$, welche überhaupt durch eine primitive Form vom Kern~$\bar{D}$ überall darstellbar ist, durch eine und nur eine Form dieses Repräsentantensystemes überall dargestellt werden kann.

Ich will jetzt ein einfaches Verfahren angeben, nach welchem für einen bestimmten Kern~$\bar{D}$ ein solches vollständiges Formensystem~\Eq{(2)} aufgestellt werden kann, und ich will dasselbe dann durch einige Beispiele erläutern.

Die Formen des hier in Betracht kommenden Repräsentantensystems können am einfachsten so geschrieben werden:
\[
\Tag{(3)}
f_{a}(x, y) = a(x^{2} - \bar{D} y^{2}).
\]
Für einen beliebigen Teiler~$a$ hat diese Form den Kern~$\bar{D}$, weil ihre Diskriminante offenbar gleich $4a^{2} \bar{D}$ ist. Ihr Charakter für einen beliebigen Bereich~$K(p)$ ist
\[
C_{p}^{(a)} = \left(\frac{\bar{D}, a}{p}\right),
\]
weil ja $a = f_{a}(1, 0)$ durch $f_{a}(x, y)$ darstellbar ist. Speziell sind für die sogen.\ Haupt- oder Einheitsform $f_{1}(x, y) = x^{2} - \bar{D} y^{2}$, durch welche ja die Zahl~$1$ dargestellt wird, die sämtlichen Charaktere $C_{p}^{(1)} = \left(\dfrac{\bar{D}, 1}{p}\right) = +1$. Eine Form $f_{a}(x, y)$ gehört stets und nur dann einem primitiven Formengeschlechte an, wenn für alle von den $(p\Sic{110})$ bzw.\ von den $(p_{0}, p_{i})$ verschiedenen Primzahlen~$p$\; $C_{p}^{(a)} = +1$ ist. So sollen diese Formenteiler~$a$ im Folgenden gewählt vorausgesetzt werden. Für eine solche Form ist also:
\[
\tag*{(4)}
\frakC(f_{a}) = \frakC(a)
  = \left(\!\left(\frac{\bar{D}, a}{p_{0}}\right),
          \left(\frac{\bar{D}, a}{p_{1}}\right), \dots
          \left(\frac{\bar{D}, a}{p_{\mu}}\right)\!\right)
  = \left(\!\left(\frac{\bar{D}, a}{p_{i}}\right)\!\right)
\]
der Gesamtcharakter; alle übrigen Charaktere sind gleich~$+1$. Speziell ist für die Einheitsform $f_{1}(x, y)$ der Charakter~$\frakC(1)$ gleich dem sogen.\ Einheitssystem $(+1, +1, \dots +1)$ oder kürzer geschrieben $(+, +, \dots +)$. Die Anzahl aller verschiedenen primitiven Gesamtcharaktere kann, wie oben bewiesen wurde, höchstens gleich $2^{\mu-1}$ bzw.\ $2^{\mu}$ sein. \Pg{342}

Sind $a$ und $a'$ zwei beliebige rationale Zahlen, so besteht für jeden Bereich $K(p)$ zwischen den Charakteren der drei Formen $f_{a}(x, y)$, $f_{a'}(x, y)$ und $f_{aa'}(x, y)$ die Beziehung:
\[
C_{p}^{(aa')} = C_{p}^{(a)}·C_{p}^{(a')},
\]
weil ja
\[
\left(\frac{\bar{D},aa'}{p}\right) =
\left(\frac{\bar{D},a  }{p}\right)·
\left(\frac{\bar{D}, a'}{p}\right)
\]
ist. Gehören also $f_{a}$ und $f_{a'}$ zu primitiven Geschlechtern, so gilt dasselbe für~$f_{aa'}$, und für ihre Gesamtcharaktere $\frakC(a)$,~$\frakC(a')$ und~$\frakC(aa')$ besteht die wichtige und einfache Beziehung:
\[
\Tag{(5)}
\frakC(a)·\frakC(a') = \frakC(aa'),
\]
wenn auch hier, wie früher \aSeite{201} \Eq{(2)} unter dem Produkt zweier Systeme $(C_{p_{i}}^{(a)})$ und $(C_{p_{i}}^{(a')})$ das System: $((C_{p_{i}}^{(a)}C_{p_{i}}^{(a')}))$ verstanden wird. Hieraus folgt zunächst, daß die Gesamtheit der primitiven Charaktere $(\frakC(a), \frakC(a'), \dots)$ aller Formen~$f_{a}(x, y)$ eine Gruppe bildet, wenn die Multiplikation zweier Gesamtcharaktere wie soeben angegeben definiert wird. Alsdann ist nämlich sowohl die Multiplikation als auch die Division dieser Charaktere unbeschränkt und eindeutig ausführbar. In der Tat besitzt auch die Gleichung
\[
\frakC(a)\,\frakC(x) = \frakC(a')
\]
die eindeutig bestimmte Lösung $\frakC(x) = \frakC(a) \frakC(a')$, weil ja
\[
\frakC(a)^{2} = \frakC(a^{2})
  = \left(\!\left(\frac{\bar{D}, a^{2}}{p_{i}}\right)\!\right)
  = (+1)
\]
ist, wo das vorher definierte Einheitssystem $(+1) = (+, +, \dots +)$ das Einheitselement für diesen Bereich aller Gesamtcharaktere ist.

Ich will jetzt ein einfaches sukzessives Verfahren angeben, mit dessen Hülfe man ein vollständiges System von Formen
\[
f_{a}(x, y) = a(x^{2} - \bar{D} y^{2})
\]
vom Kern~$\bar{D}$ aufstellen kann, welche alle überhaupt möglichen $2^{\mu-1}$ bzw.\ $2^{\mu}$ primitiven Gesamtcharaktere besitzen. Daraus folgt dann von \Pg{343} selbst, daß die Anzahl aller primitiven Formengeschlechter vom Kern~$\bar{D}$ wirklich genau diesen Wert hat.

Dazu beweise ich zuerst den folgenden Hülfssatz: Es sei
\[
\Tag{(6)}
f_{a_{1}}(x, y),\quad
f_{a_{2}}(x, y),\ \dots\quad
f_{a_{r}}(x, y)
\]
ein System von $r$~Formen $f_{a}(x, y) = a(x^{2} - \bar{D} y^{2})$, deren Gesamtcharaktere:
\[
\Tag{(6^{a})}
\frakC(a_{1}),\quad
\frakC(a_{2}),\ \dots\quad
\frakC(a_{r})
\]
sämtlich primitiv und voneinander verschieden sind und welche außerdem für sich eine Gruppe bilden, so daß das Produkt $\frakC(a_{i}) \frakC(a_{k}) = \frakC(a_{i} a_{k})$ von zwei solchen Charakteren wiederum derselben Reihe~\Eq{(6^{a})} angehört. Ist dann $p$ gleich~$-1$ oder gleich irgendeiner Primzahl, welche nur so gewählt sein soll, daß der zugehörige Charakter~$\frakC(p)$ ebenfalls primitiv ist und nicht in der Reihe~\Eq{(6^{a})} vorkommt, so bilden die $2r$ Formen
\[
\Tag{(7)}
f_{a_{i}}(x, y) \quad\text{und}\quad f_{pa_{i}}(x, y)
\]
ein neues ebensolches System, dessen $2r$ Charaktere:
\[
\Tag{(7^{a})}
\frakC(a_{i}) \quad\text{und}\quad \frakC(pa_{i})
\]
ebenfalls primitiv und alle von einander verschieden sind.

Zunächst bilden jene $2r$ Gesamtcharaktere wirklich eine Gruppe weil ja jedes Produkt:
\begin{align*}
&\frakC(a_{i})  \frakC(pa_{k}) = \frakC(pa_{i} a_{k}) \\
&\frakC(pa_{i}) C\Sic{111}(pa_{k}) = \frakC(p^{2} a_{i} a_{k}) = \frakC(a_{i} a_{k})
\end{align*}
in~\Eq{(7^{a})} vorkommt. Alle jene Charaktere sind auch primitiv, weil $\frakC(p)$ \ndV\ primitiv ist. Endlich sind alle jene $2r$ Gesamtcharaktere verschieden, weil ja aus
\begin{alignat*}{3}
\frakC(pa_{i}) &= \frakC(a_{k})       &&\text{bzw.}\quad   &\frakC(pa_{i}) &= \frakC(pa_{k}) \\
\frakC(p)      &= \frakC(a_{i} a_{k})\quad&&\Ditto{bzw.}   &\frakC(a_{i})  &= \frakC(a_{k})
\end{alignat*}
folgen würde, was beides im Widerspruch mit unseren Veraussetzungen\Sic{112} steht. \Pg{344}

Mit Hülfe dieses Satzes kann man nun folgendermaßen sukzessive ein vollständiges Formensystem $f_{a}(x, y)$ für alle primitiven Gesamtcharaktere aufbauen: Wir gehen aus von der Hauptform $f_{1}(x, y) = x^{2} - \bar{D} y^{2}$ mit dem Gesamtcharakter $\frakC(1) = (+1)$. Ist dann $f_{p}(x, y) = p(x^{2} - \bar{D} y^{2})$ irgendeine Form, deren Teiler eine Primzahl ist, und für welche der Gesamtcharakter~$\frakC(p)$ primitiv und von $\frakC(1)$ verschieden ist, so haben wir in $(\frakC(1), \frakC(p))$ ein System von zwei verschiedenen primitiven Gesamtcharakteren. Ist ferner $p'$ eine weitere Primzahl, für welche $\frakC(p')$ wieder primitiv und von $\frakC(1)$ und $\frakC(p)$ verschieden ist, so haben die vier Formen:
\[
f_{1}(x, y),\quad
f_{p}(x, y),\quad
f_{p'}(x, y),\quad
f_{pp'}(x, y)
\]
verschiedene primitive Charaktere $\frakC(1)$,~$\frakC(p)$, $\frakC(p')$,~$\frakC(pp')$. Geht man in derselben Weise fort, so erhält man, die Existenz immer weiterer solcher Primzahlen vorausgesetzt, zuletzt nach $(\mu - 1)$ bzw.\ $\mu$ Schritten ein System von Primzahlen:
\[
p,\ p',\ p'',\ \dots\ p^{(\mu-2)}  \quad\text{bzw.}\quad
p,\ p',\ \dots\ p^{(\mu-1)},
\]
die so ausgewählt sind, daß für die $2^{\mu-1}$ bzw.\ $2^{\mu}$ aus ihnen gebildeten Zahlen
\[
a = p^{\epsilon} p'^{\epsilon'} \dots p^{(\mu-2)^{\epsilon^{(\mu-2)}}} \quad\text{bzw.}\quad
a = p^{\epsilon} p'^{\epsilon'} \dots p^{(\mu-1)^{\epsilon^{(\mu-1)}}},
\]
in denen die Exponenten~$\epsilon^{(i)}$ Null oder Eins sein können, die zugehörigen Formen $f_{a}(x, y)$ genau ebenso viele verschiedene primitive Gesamtcharaktere haben, also wirklich ein vollständiges Formensystem für alle überhaupt möglichen primitiven Geschlechter bilden.

Hier muß also nur noch bewiesen werden, daß man erstens stets Primzahlen~$P$ so auswählen kann, daß der Gesamtcharakter~$\frakC(P)$ primitiv ist, und daß zweitens $P$ so bestimmt werden kann, daß $\frakC(P)$ einem beliebig gegebenen primitiven Gesamtcharakter $(\epsilon_{1}, \epsilon_{2}, \dots \epsilon_{\mu})$ bzw.\ $(\epsilon_{0}, \epsilon_{1}, \dots \epsilon_{\mu})$ gleich wird.

Wählt man nun zuerst $P = p_{r}$, also gleich einer der Zahlen $(p_{1}, \dots p_{\mu})$ für $\bar{D} = 4n + 1$ bzw.\ gleich einer der Zahlen $(p_{0}, p_{1}, \dots p_{\mu})$ für $\bar{D} = 4n + 2$,~$3$, so ist der zugehörige Gesamtcharakter~$\frakC(p_{r})$ von selbst primitiv; denn im zweiten Falle sind alle von den $(p_{0}, p_{i})$ verschiedenen \Pg{345} Primzahlen~$p$ sicher ungerade, also alle ihre Charaktere $C_{p} = \left(\dfrac{\bar{D}, p_{r}}{p}\right)$ gleich~$+1$, im ersten Falle ist für $p = 2$ der zugehörige Charakter $C_{2} = \left(\dfrac{\bar{D}, p_{r}}{2}\right) = (-1)^{\efrac{\bar{D}-1}{2}·\efrac{p_{r}-1}{2}} = +1$, weil $\bar{D} = 4n + 1$ ist.

Ist dagegen $P$ von den $(p_{i})$ bzw.\ $(p_{0}, p_{i})$ verschieden, so können zu den Charakteren~$C_{p_{i}}$ höchstens noch die beiden Charaktere:
\[
C_{P} = \left(\frac{\bar{D}, P}{P}\right) \quad\text{und}\quad
C_{2} = \left(\frac{\bar{D}, P}{2}\right)
\]
hinzukommen, der letztere aber nur, wenn $\bar{D} = 4n + 1$, und zugleich $P$ ungerade ist, denn für $P = 2$ fallen ja diese beiden Charaktere zusammen. Da aber dann wieder $C_{2} = (-1)^{\efrac{\bar{D}-1}{2}·\efrac{P-1}{2}} = +1$ ist, so kann also in jedem Falle nur der eine Charakter~$C_{P}$ hinzutreten, welcher möglicherweise nicht gleich~$+1$ sein könnte. Ist nun aber $P$ so gewählt, daß für alle übrigen $\mu$ bzw.\ $\mu + 1$ Charaktere:
\[
C_{p_{i}} = \epsilon_{i}
\]
ist, wo $(\epsilon_{1}, \epsilon_{2}, \dots \epsilon_{\mu})$ bzw.\ $(\epsilon_{0}, \epsilon_{1}, \dots \epsilon_{\mu})$ irgendein vorgelegter primitiver Gesamtcharakter ist, so muß auch dieser eine weitere Charakter\Sic{113} $C_{P} = +1$ sein. Denn nach dem Hauptsatze \aSeite{327} \Eq{(4)} muß dann sowohl die Anzahl der negativen Charaktere in dem System $(C_{P}, \epsilon_{i})$ als auch die Anzahl der negativen Charaktere im Systeme~$(\epsilon_{i})$ gerade, \dh\ es muß wirklich $C_{P} = +1$ sein.

Endlich darf man dann und nur dann auch $P = -1$ wählen, wenn $\bar{D} > 0$ ist, wenn also die Formen $f_{a}(x, y)$ für $K(p_{\infty})$ indefinit sind, da für ein negatives~$\bar{D}$ der dann allein hinzutretende Charakter $\left(\dfrac{\bar{D}, -1}{p_{\infty}}\right) = -1$ werden würde.

Man kann also stets und nur dann unser Verfahren zur Aufstellung eines vollständigen Formensystemes für alle primitiven Klassen vom Kern~$\bar{D}$ anwenden, wenn man immer eine in $\bar{D}$ bzw.\ $2\bar{D}$ nicht enthaltene Primzahl~$P$ finden kann, für welche der Gesamtcharakter~$\frakC(P)$ einem gegebenen primitiven Charakter~$(\epsilon_{i})$ gleich wird, für welche also die $\mu - 1$ bzw.\ $\mu$ Gleichungen: \Pg{346}
\[
\left(\frac{\bar{D}, P}{p_{i}}\right) = \epsilon_{i}\qquad
\begin{Conditions}
\left(
\begin{alignedat}{2}
& i = {} &&1, 2, \dots \mu \\
& \text{bzw.} \\
& i = 0, &&1, 2, \dots \mu
\end{alignedat}
\right)
\end{Conditions}
\]
sämtlich erfüllt sind. Nach dem \aSeite{339} geführten Beweise muß dazu die Primzahl~$P$ in einer von $r$ arithmetischen Reihen $\bar{m}_{0} + \Delta l$ enthalten sein, deren Anfangsglieder die kleinsten positiven Lösungen der Gleichungen:
\[
\left(\frac{\bar{D}, m}{p_{i}}\right) = \epsilon_{i}
\]
sind. Nach dem Dirichletschen Satze über die arithmetische Reihe sind aber in jeder solchen Reihe sogar unendlich viele Primzahlen $P$ enthalten, und damit ist also der verlangte Beweis, allerdings unter der Voraussetzung jenes Satzes von Dirichlet, vollständig erbracht.

\Sect{12-9}{\S~9.}{Beispiele.}{§ 9. Beispiele.}

Die für einen gegebenen Kern~$\bar{D}$ aufzustellenden Formen $f_{d}(x, y) = d(x^{2} - \bar{D} y^{2})$ können stets in der Form
\[
\delta (ax^{2} + cy^{2})
\]
angenommen werden, wo
\[
ac = -\bar{D}
\]
eine der Zerlegungen von $-\bar{D}$ in zwei komplementäre Faktoren und $\delta$~eine zu $\bar{D}$ teilerfremde Zahl ohne gleiche Faktoren ist. Setzt man nämlich den Teiler~$d$ von~$f_{d}(x, y)$ in die Form $d = \delta a$, wo $a = (d, \bar{D})$ alle in $\bar{D}$ vorhandenen Primfaktoren von~$d$ enthält, und ist $\bar{D} = -ac$, so wird ja in der Tat:
\[
d(x^{2} - \bar{D} y^{2})
  = \delta(ax^{2} + a^{2}cy^{2})
  = \delta(ax'^{2} + cy'^{2}),
\]
wenn $x' = x$, $y' = ay$ gesetzt wird. In dieser Form wollen wir jedesmal die Formen unseres Systemes hinschreiben.

Ich wähle dabei zunächst immer alle primitiven Formen $ax^{2} + cy^{2}$ aus, deren Gesamtcharaktere verschieden sind, und ziehe zu ihnen solche nicht primitive Formen $p(ax^{2} + cy^{2})$ hinzu, für welche der Teiler~$p$ \Pg{347} eine Primzahl ist und deren Gesamtcharakter~$\frakC(p)$ sich unter den vorhergehenden noch nicht findet.

Es sei zuerst
\[
\Tag{(I)}
\bar{D} = -105 = -3·5·7.
\]

Da hier $\bar{D} = 4n + 3$ ist, so sind für die Formen $f_{d}(x, y)$ die primitiven Gesamtcharaktere:
\[
\frakC(d) = (C_{2}, C_{3}, C_{5}, C_{7}),
\]
wo
\begin{align*}
C_{2} &= \left(\frac{-105, m_{0}}{2}\right)
       = \left(\frac{-1}{m_{0}}\right)
       = (-1)^{\efrac{m_{0}-1}{2}}, \\
C_{3} &= \left(\frac{-105, m_{0}}{3}\right)
       = \left(\frac{m_{0}}{3}\right),\quad
C_{5}  = \left(\frac{m_{0}}{5}\right),\quad
C_{7}  = \left(\frac{m_{0}}{7}\right)
\end{align*}
ist, und wo jedesmal $m_{0}$ eine durch die Form darstellbare Einheit für die betreffende Primzahl bedeutet. Da das Produkt der vier Charaktere gleich~$+1$ sein muß, so gibt es hier genau $2^{4-1} = 8$ verschiedene Gesamtcharaktere. Zunächst besitzen nun, wie man leicht berechnen kann, die vier primitiven Formen $ax^{2} + cy^{2}$, nämlich
\[
x^{2} + 105y^{2},\quad
3x^{2} + 35y^{2},\quad
5x^{2} + 21y^{2},\quad
7x^{2} + 15y^{2}
\]
lauter verschiedene Charaktere. In der Tat ist ja für die Hauptform $x^{2} + 105y^{2}$, wie immer, $\frakC(1) = (+ + + +)$; für die anderen Formen vom Teiler $3$,~$5$ und~$7$, für welchen letzteren auch $15 = 3·5$ gesetzt werden kann, ergibt sich:
\begin{align*}
\frakC(3) = \left(\!\left(\frac{-1}{3}\right),
                  \left(\frac{35}{3}\right),
                  \left(\frac{3}{5}\right),
                  \left(\frac{3}{7}\right)\!\right) &= (- - - -) \\
\frakC(5) = \left(\!\left(\frac{-1}{5}\right),
                  \left(\frac{5}{3}\right),
                  \left(\frac{21}{5}\right),
                  \left(\frac{5}{7}\right)\!\right) &= (+ - + -) \\
\frakC(7) = \frakC(3)·\frakC(5) = (- - - -)(+ - + -) &= (- + - +).
\end{align*}
Da nun endlich für die nicht in $\bar{D}$ enthaltene Primzahl $\delta = 2$ der Gesamtcharakter:
\[
\frakC(2) = \left(\!\left(\frac{-105, 2}{2}\right),
                  \left(\frac{2}{3}\right),
                  \left(\frac{2}{5}\right),
                  \left(\frac{2}{7}\right)\!\right) = (+ - - +)
\]
ist, weil hier $C_{2} = \left(\dfrac{2}{-105}\right) = +1$ ist, und da dieser Gesamtcharakter \Pg{348} unter den vier vorigen nicht vorkommt, so erhält man vier Formen mit den noch fehlenden Gesamtcharakteren, wenn man die vorigen mit $2$ multipliziert. So ergibt sich die folgende Tabelle:
\[
\begin{array}{@{\quad}r<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} & \ColHead{Gesamtcharakter} \\
\hline\Strut
\Z x^{2} +  105y^{2}\phantom{)} & \frakC(1)\Z = (+ + + +) \\
  3x^{2} + \Z35y^{2}\phantom{)} & \frakC(3)\Z = (- - - -) \\
  5x^{2} + \Z21y^{2}\phantom{)} & \frakC(5)\Z = (+ - + -) \\
  7x^{2} + \Z15y^{2}\phantom{)} & \frakC(7)\Z = (- + - +) = \frakC(3) \frakC(5) \\
\hline\Strut
2(\Z x^{2}+  105y^{2}) & \frakC(2)\Z = (+ - - +) \\
2(3x^{2} + \Z35y^{2}) & \frakC(6)\Z = (- + + -) = \frakC(2) \frakC(3) \\
2(5x^{2} + \Z21y^{2}) & \frakC(10)  = (+ + - -) = \frakC(2) \frakC(5) \\
2(7x^{2} + \Z15y^{2}) & \frakC(14)  = (- - + +) = \frakC(2) \frakC(3) \frakC(5).
\end{array}
\]
Alle und nur diese Formen können, wie man bei der rechts stehenden Darstellung sieht, auch in der Form $d(x^{2} - \bar{D} y^{2})$ geschrieben werden, wo
\[
d = 2^{\epsilon} 3^{\epsilon'} 5^{\epsilon''}
\]
ist, und $\epsilon$,~$\epsilon'$,~$\epsilon''$ unabhängig voneinander die Werte $0$~und~$1$ annehmen können.

Endlich mögen noch alle zu $2|\bar{D}| = 2·3·5·7$ teilerfremden Zahlen angegeben werden, welche durch diese acht Formen überall darstellbar sind. Soll nun eine solche Zahl~$m$ durch eine jener Formen $d(x^{2} - \bar{D} y^{2})$ überall darstellbar sein, so muß ja
\begin{align*}
\frakC(m) &= \left(
             \left(\frac{\bar{D}, m}{2}\right),
             \left(\frac{\bar{D}, m}{3}\right),
	     \left(\frac{\bar{D}, m}{5}\right),
	     \left(\frac{\bar{D}, m}{7}\right)\!\right)  \\
    &= \left((-1)^{\efrac{m-1}{2}},
             \left(\frac{m}{3}\right),
             \left(\frac{m}{5}\right),
             \left(\frac{m}{7}\right)\!\right)
  = (C_{2}, C_{3}, C_{5}, C_{7})
\end{align*}
sein, während für alle Teiler~$p$ von~$m$\; $\left(\dfrac{\bar{D}}{p}\right) = +1$ ist. Je nach dem Gesamtcharakter der untersuchten Form erhält man also jedesmal ein System von vier Kongruenzen: \Pg{349}
\begin{gather*}
m \equiv \Congr{1}{3}\ (\mod.~4),\quad
m \equiv \Congr{1}{2}\ (\mod.~3),\quad
m \equiv \Congr{1, 4}{2, 3}\ (\mod.~5), \\
m \equiv \Congr{1, 2, 4}{3, 5, 6}\ (\mod.~7),
\end{gather*}
wo jedesmal auf der rechten Seite die obere bzw.\ untere Reihe dem Falle entspricht, daß der betreffende Charakter~$C_{p}$ gleich $+1$ bzw.\ $-1$ ist.

Man erkennt so, daß $m$ modulo $4·3·5·7 = 420$ jedesmal auf $1·1·2·3 = 6$ verschiedene Arten bestimmt, daß also alle durch jene Form überall darstellbaren Zahlen in sechs arithmetischen Reihen $420l + m_{0}$ enthalten sind, wo $m_{0}$ sechs verschiedene Werte hat.

Die Ausführung jener einfachen Rechnung ergibt für die acht Formen das folgende Schema
\[
\begin{array}{@{\quad}r<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} & \ColHead{zugehörige arithmetische Reihen} \\
\hline\Strut
\Z x^{2} +  105y^{2}\phantom{)} & 420l + \Z1,  109, 121, 169, 289, 361 \\
  3x^{2} + \Z35y^{2}\phantom{)} & 420l +  47, \Z83, 143, 167, 227, 383 \\
  5x^{2} + \Z21y^{2}\phantom{)} & 420l +  41, \Z89, 101, 209, 269, 341 \\
  7x^{2} + \Z15y^{2}\phantom{)} & 420l +  43, \Z67, 127, 163, 247, 403 \\
\hline\Strut
2(\Z x^{2} +  105y^{2})         & 420l +  53,  113, 137, 197, 233, 317 \\
2(3x^{2}   + \Z35y^{2})         & 420l +  19, \Z31, 139, 199, 271, 391 \\
2(5x^{2}   + \Z21y^{2})         & 420l +  13, \Z73,\Z97, 157, 313, 397 \\
2(7x^{2}   + \Z15y^{2})         & 420l +  11, \Z71, 179, 191, 239, 359. \\
\end{array}
\]
Alle und nur die in diesen arithmetischen Reihen enthaltenen Zahlen~$m$ sind überhaupt durch eine Form vom Kern~$-105$ und von primitivem Gesamtcharakter darstellbar, falls jedesmal $\bar{D}$ für alle Primteiler von~$m$ Rest ist. Diese letzte Bedingung ist nach dem Beweise \aSeite{345} für alle in jenen Reihen enthaltenen Primzahlen von selbst erfüllt. Alle jene Zahlen~$m$ verteilen sich endlich gleichmäßig auf die acht Formen unseres Systems, je nachdem sie in den neben ihnen stehenden Reihen enthalten sind.

In genau derselben Weise sind die folgenden Beispiele behandelt, welche jetzt nur kurz angegeben zu werden brauchen:
\[
\Tag{(II)}
\bar{D} = -55 = -5·11 = 4n + 1.
\]
\Pg{350} Für die Formen $f_{d}(x, y) = d (x^{2} - \bar{D} y^{2})$ ist also:
\[
\frakC(d) = (C_{5}, C_{11})
  = \left(\!\left(\frac{\bar{m}_{0}}{5}\right), \left(\frac{\bar{m}_{0}}{11}\right)\!\right).
\]
Hier gibt es daher nur die beiden Gesamtcharaktere $(++)$~und~$(--)$, zu denen offenbar die Formen $x^{2} + 55y^{2}$ und $2(x^{2} + 55y^{2})$ gehören.

Alle zu $2|\bar{D}| = 110$ teilerfremden Zahlen~$m$, welche durch eine Form vom Kern~$-55$ überall darstellbar sind, müssen also einer der beiden Bedingungen
\[
\frakC(m) = \left(\!\left(\frac{m}{5}\right), \left(\frac{m}{11}\right)\!\right)
  = (++) \quad\text{oder}\quad = (--)
\]
genügen, \dh\ für sie muß:
\[
m \equiv \Congr{1, 4}{2, 3}\ (\mod.~5),\quad
m \equiv \Congr{1, 3, 4, 5, \Z9}{2, 6, 7, 8, 10}\ (\mod.~11)
\]
sein. So ergibt sich für die Formen vom Kern~$-55$ die folgende Tabelle:
\begin{gather*}
\begin{array}{r<{\;}|>{\;}c<{\;}|>{\;}l}
\hline
\hline
\ColHeadB{\small Form} &
\ColHeadB{\small \;Gesamtcharakter\;} &
\ColHead{\small zugehörige arithmetische Reihen} \\
\hline\Strut
  x^{2} +55y^{2}\phantom{)} & (++) & 110l +1, \Z9, 31, 49, 59, 69, 71, 81, 89, \Z91   \\
2(x^{2} +55y^{2})           & (--) & 110l +7,  13, 17, 43, 57, 63, 73, 83, 87,  107.
\end{array} \\
\Tag{(III)}
D = -42\Sic{114} = -2·3·7 = 8n + 6.
\end{gather*}
Hier ergibt sich für den Gesamtcharakter der Formen $f_{d}(x, y)$ nach \Eq{(III')} \aSeite{334}:
\[
\frakC(d) = (C_{2}, C_{3}, C_{7})
  = \left((-1)^{\efrac{(\bar{m}_{0}-1)(\bar{m}_{0}-3)}{8}},
          \left(\frac{\bar{m}_{0}}{3}\right),
          \left(\frac{\bar{m}_{0}}{7}\right)\!\right),
\]
und man erhält den vier möglichen Gesamtcharakteren entsprechend die vier primitiven Formen
\[
 x^{2} + 42y^{2},\quad
3x^{2} + 14y^{2},\quad
2x^{2} + 21y^{2},\quad
6x^{2} +  7y^{2}.
\]

Für die zu $|\bar{D}| = 42$ teilerfremden, durch eine Form vom Kern~$-42$ darstellbaren Zahlen~$m$ muß hier:
\[
m \equiv \Congr{1, 3}{5, 7}\ (\mod.~8),\quad
m \equiv \Congr{1}{2}\ (\mod.~3),\quad
m \equiv \Congr{1, 2, 4}{3, 5, 6}\ (\mod.~7)
\]
\Pg{351} sein; man erhält danach leicht die folgende Tabelle:
\begin{gather*}
\begin{array}{@{\quad}r<{\ }|>{\quad}c<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} &
\ColHeadB{\ Gesamtcharakter\ } &
\ColHead{\ zugehörige arithmetische Reihen} \\
\hline\Strut
 x^{2} +  42y^{2} & (+++) & 168l + \Z1, 25, 43, 67,  121, 163  \\
3x^{2} +  14y^{2} & (+--) & 168l +  17, 41, 59, 83, \Z89, 131 \\
2x^{2} +  21y^{2} & (--+) & 168l +  23, 29, 53, 71, \Z95, 149 \\
6x^{2} + \Z7y^{2} & (-+-) & 168l +  13, 31, 55, 61,  103, 157.
\end{array} \\
\Tag{(IV)}
\bar{D} = -78 = -2·3·13 = 8n + 2. \\
\frakC(d) = (\frakC_{2}, \frakC_{3}, \frakC_{13}\Sic{115})
  = \left((-1)^{\efrac{\bar{m}_{0}^{2}-1}{8}},
          \left(\frac{\bar{m}_{0}}{3}\right),
          \left(\frac{\bar{m}_{0}}{13}\right)\!\right).
\end{gather*}
Auch hier erhält man vier mögliche Gesamtcharaktere, denen wiederum die vier primitiven Formen $ax^{2} + cy^{2}$ vom Kern~$-78$ entsprechen. Alle zu $78$ teilerfremden durch solche Formen darstellbaren Zahlen~$m$ müssen hier den Kongruenzen:
\begin{gather*}
m \equiv \Congr{1, 7}{3, 5}\ (\mod.~8),\quad
m \equiv \Congr{1}{2}\ (\mod.~3), \\
m \equiv \Congr{1, 3, 4, 9, 10, 12}{2, 5, 6, 7, \Z8, 11}\ (\mod.~13)
\end{gather*}
genügen. Für jede von jenen vier Formen ergeben sich so $12$ arithmetische Reihen mit der Differenz $8·3·13 = 312$; man erhält hier leicht die folgende Tabelle:
\[
\begin{array}{@{\quad}r<{\ }|>{\ }c<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} &
\ColHeadB{\ Gesamtcharakter\ } & \ColHead{\ zugehörige arithmetische Reihen} \\
\hline\Strut
 x^{2} + 78y^{2} & (+++) & 312l + \Z\Z1, \Z25, \Z49, \Z55, \Z79, 103,\\
          &\qquad = \frakC(1) & \phantom{312l +{}}121, 127, 199, 207\Sic{116}, 289, 295 \\
2x^{2} + 39y^{2} & (+--) & 312l +  \Z41, \Z47, \Z71, \Z89, 119, 137,\\
          &\qquad = \frakC(2) & \phantom{312l +{}}161, 167, 215, 239, 281, 305 \\
3x^{2} + 26y^{2} & (--+) & 312l +  \Z29, \Z35, \Z53, \Z77, 101, 107,\\
          &\qquad = \frakC(3) & \phantom{312l +{}}131, 155, 173, 179, 251, 269 \\
6x^{2} + 13y^{2} & (-+-) & 312l +  \Z19, \Z37, \Z67, \Z85, 109, 115,\\
          & = \frakC(2)·\frakC(3) & \phantom{312l +{}}163, 187, 229, 253, 301, 307.
\end{array}
\]

Alle bisher betrachteten Formen sind definit; sie stellen somit immer nur die positiven in jenen arithmetischen Reihen enthaltenen Zahlen~$m$ \Pg{352} dar, für welche $D$ quadratischer Rest ist. Ich gebe endlich noch ein einfaches Beispiel für einen positiven Kern~$\bar{D}$, für welchen also alle positiven und negativen Zahlen in den zugehörigen arithmetischen Reihen durch die betr.\ Formen dargestellt werden und für welchen auch der Formenteiler $P = -1$ benutzt werden darf.\
\begin{gather*}
\Tag{(V)}
\bar{D} = + 70 = 2·5·7 = 8n + 6. \\
\frakC(d)
  = (C_{2}, C_{5}, C_{7})
  = \left((-1)^{\efrac{(\bar{m}_{0}-1)(\bar{m}_{0}-3)}{8}},
          \left(\frac{\bar{m}_{0}}{5}\right),
          \left(\frac{\bar{m}_{0}}{7}\right)\!\right).
\end{gather*}
Entsprechend den vier möglichen Charakteren kann man hier die Formen wählen, welche aus der Hauptform $x^{2} - 70y^{2}$ durch Multiplikation mit $-1$~und~$2$ hervorgehen, da die zugehörigen Charaktere:
\[
\frakC(-1) = (-+-) \quad\text{und}\quad \frakC(2) = (--+)
\]
voneinander verschieden sind. Die Bedingungen für die Darstellbarkeit aller zu $70$ teilerfremden positiven oder negativen Zahlen werden hier:
\[
m \equiv \Congr{1, 3}{5, 7}\ (\mod.~8),\quad
m \equiv \Congr{1, 4}{2, 3}\ (\mod.~5),\quad
m \equiv \Congr{1, 2, 4}{3, 5, 6}\ (\mod.~7).
\]

Diese Zahlen~$m$ sind somit hier modulo $8·5·7 = 280$ auf $2·2·3 = 12$ verschiedene Arten bestimmt. Man erhält hier die folgende Tabelle:
\[
\begin{array}{@{\ }r<{\ }|>{\ }c<{\quad}|>{\quad}l@{\ }}
\hline
\hline
\ColHeadB{Form} &
\ColHeadB{\ Gesamtcharakter\ } &
\ColHead{zugehörige arithmetische Reihen} \\
\hline\Strut
 x^{2} -     70y^{2} & (+++) & 280l + \Z1, \Z9, 11, 51, 81, 99, 121, \\
                     & \qquad= \frakC(1)  & \phantom{280l-{}}169, 179, 211, 219, 249 \\
70x^{2} - \Z\Z y^{2} & (-+-) & 280l - \Z1, \Z9, 11, 51, 81, 99, 121, \\
                     & \qquad= \frakC(-1) & \phantom{280l-{}}169, 179, 211, 219, 249 \\
2x^{2} -     35y^{2} & (--+) & 280l +  23,  37, 53, 93, 127, 183, \\
                     & \qquad= \frakC(2)  & \phantom{280l-{}}197, 207, 247, 253, 263, 277 \\
35x^{2} -   \Z2y^{2} & (+--) & 280l -  23,  37, 53, 93, 127, 183, \\
                     & \qquad= \frakC(-2) & \phantom{280l-{}}197, 207, 247, 253, 263, 277.
\end{array}
\]

\setcounter{footnote}{0}\PaperStart{15}{Sachregister und Druckfehler}
\HEAD{\Pg{353}Sachregister.}
{\centering\small (Die Ziffern bezeichnen die Seite, auf welcher sich das betreffende Wort meistens gesperrt gedruckt findet und erklärt wird.)\par}\medskip
\begin{multicols}{2}\small\raggedright
\IxM{Abgeleitete Reihe}{\Go{\Here-p-126}{126}}
\IxM{Ableitung einer Funktion}{\Go{\Here-p-130}{130}}
\IxS{einer Potenzreihe}{\Go{\Here-p-126}{126}}
\IxM{Absoluter Betrag einer $g$-adischen Zahl}{\Go{\Here-p-197}{197}}
\IxM{Absoluter Betrag einer $p$-adischen Zahl}{\Go{\Here-p-108}{108}}
\IxM{Absoluter Wert einer Zahl}{\Go{\Here-p-18}{18}}
\IxM{Addition der Logarithmen}{\Go{\Here-p-165}{165}}
\IxS{$g$-adischer Zahlen}{\Go{\Here-p-63}{63}}
\IxM{Äquivalente $g$-adische Zahlen}{\Go{\Here-p-202}{202}}
\IxS{Formen desselben Kernes}{\Go{\Here-p-339}{339}}
\IxS{quadratische Formen}{\Go{\Here-p-295}{295}}
\IxS{quadratische Formen modulo~$p$}{\Go{\Here-p-300}{300}}
\IxM{Anordnung $p$-adischer Zahlen nach ihrer Größe}{\Go{\Here-p-112}{112}}
\IxM{Anzahl der Divisoren einer Zahl}{\Go{\Here-p-35}{35}}
\IxM{Archimedisches Axiom}{\Go{\Here-p-114}{114}}
\IxM{Arithmetische Reihe, Primzahlen in einer}{\Go{\Here-p-32}{32}, \Go{\Here-p-303}{303}, \Go{\Here-p-346}{346}}
\IxM{Assoziatives Gesetz der Addition}{\Go{\Here-p-1}{1}}
\IxS{Gesetz der Multiplikation}{\Go{\Here-p-2}{2}}
\IxGap
\IxM{Basis eines Moduls}{\Go{\Here-p-10}{10}}
\IxM{Bedingt konvergente Reihen}{\Go{\Here-p-118}{118}}
\IxM{Binäre quadratische Formen}{\Go{\Here-p-294}{294}}
\IxGap
\IxM{Charakter einer Form in bezug auf~$p$}{\Go{\Here-p-327}{327}}
\IxGap
\IxM{Darstellung der Zahlen für den Bereich~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{Darstellung d.\ rationalen Zahlen durch binäre Formen}{\Go{\Here-p-325}{325}}
\IxM{Definite und indefinite Formen für~$K(p)$}{\Go{\Here-p-330}{330}}
\IxM{Dekompositionssatz f.\;d.\ Hilbert'sche Symbol}{\Go{\Here-p-318}{318}}
\IxM{Differentiation}{\Go{\Here-p-126}{126}}
\IxM{Differentialquotient}{\Go{\Here-p-130}{130}}
\IxM{Differenz der Logarithmen}{\Go{\Here-p-166}{166}, \Go{\Here-p-215}{215}}
\IxM{Differenzierbare Funktion}{\Go{\Here-p-130}{130}}
\IxM{Differenz zweier Potenzreihen}{\Go{\Here-p-124}{124}}
\IxM{Diskriminante binärer Formen}{\Go{\Here-p-302}{302}}
\IxM{Distributives Gesetz}{\Go{\Here-p-2}{2}}
\IxM{Division, Gesetz d.\ unbeschränkten eindeutigen}{\Go{\Here-p-3}{3}}
\IxM{Divisoren der Null}{\Go{\Here-p-92}{92}}
\IxM{Doppelreihe}{\Go{\Here-p-118}{118}}
\IxGap
\IxM{Eigentliche Darstellung e.\ ganzen Zahl durch eine Form}{\Go{\Here-p-300}{300}}
\IxM{Einheit modulo~$g$}{\Go{\Here-p-96}{96}}
\IxS{rationale für d.\ Bereich von~$g$}{\Go{\Here-p-38}{38}}
\IxM{Einheitselement für die Addition}{\Go{\Here-p-3}{3}}
\IxS{für die Multiplikation}{\Go{\Here-p-5}{5}}
\IxM{Einheitsklassen modulo~$g$}{\Go{\Here-p-41}{41}, \Go{\Here-p-96}{96}}
\IxM{Einheitswurzel, zu e.\ $p$-adischen Zahl gehörige}{\Go{\Here-p-163}{163}}
\IxM{Einheitswurzel, zu e.\ $g$-adischen Zahl gehörige}{\Go{\Here-p-197}{197}}
\IxM{\Pg{354}Einsklasse modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{Element einer Ordnungszahl}{\Go{\Here-p-200}{200}}
\IxM{Ergänzungssätze zum Reziprozitätsgesetz}{\Go{\Here-p-270}{270}}
\IxM{Euklidisches Teilerverfahren}{\Go{\Here-p-22}{22}}
\IxM{Eulersches Kriterium}{\Go{\Here-p-262}{262}}
\IxM{Exponent eines Elementes in einer Gruppe}{\Go{\Here-p-105}{105}}
\IxM{Exponentialfunktion für den Bereich von~$p$}{\Go{\Here-p-139}{139}}
\IxM{Exponentialfunktion für den Bereich von~$g$}{\Go{\Here-p-205}{205}}
\IxGap
\IxM{Fermatscher Satz (kleiner)}{\Go{\Here-p-103}{103}}
\IxM{Fundamentalsatz f.\;d.\ ternären Formen}{\Go{\Here-p-321}{321}}
\IxM{Funktion}{\Go{\Here-p-129}{129}}
\IxGap
\IxM{$g$-adische Darstellung d.\ rationalen Zahlen}{\Go{\Here-p-49}{49}}
\IxM{$g$-adische}{}
\IxS{Zahlen, allgemeine}{\Go{\Here-p-57}{57}, \Go{\Here-p-63}{63}}
\IxS{Zahlen, ganze und gebrochene}{\Go{\Here-p-58}{58}, \Go{\Here-p-61}{61}}
\IxM{Ganze und gebrochene rationale Zahlen modulo~$g$}{\Go{\Here-p-36}{36}}
\IxM{Ganzzahlige Lösungen d.\ Kongruenzen}{\Go{\Here-p-185}{185}}
\IxM{Gausssche Funktion~$\phi(g)$}{\Go{\Here-p-97}{97}}
\IxM{Gausssches Lemma}{\Go{\Here-p-266}{266}}
\IxM{Gemeinsamer Teiler, größter}{\Go{\Here-p-20}{20}}
\IxM{Gemeinsames Vielfaches, kleinstes}{\Go{\Here-p-26}{26}}
\IxM{Gesamtcharakter eines primitiven Geschlechts}{\Go{\Here-p-340}{340}}
\IxM{Geschlechter binärer Formen}{\Go{\Here-p-339}{339}}
\IxM{Gleichheit}{}
\IxS{der Indizes d.\ Einheiten}{\Go{\Here-p-177}{177}}
\IxS{der Indizes d.\ $g$-adischen Einheitswurzeln}{\Go{\Here-p-211}{211}}
\IxM{Gleichheit}{}
\IxS{der Logarithmen}{\Go{\Here-p-165}{165}}
\IxS{für den Bereich von~$g$}{\Go{\Here-p-75}{75}}
\IxS{$g$-adischer Zahlen}{\Go{\Here-p-60}{60}, \Go{\Here-p-63}{63}}
\IxS{zweier Ordnungszahlen}{\Go{\Here-p-202}{202}}
\IxS{zweier Ringe m.\ verschiedener Grundzahl}{\Go{\Here-p-76}{76}}
\IxM{Grenzwert}{\Go{\Here-p-114}{114}}
\IxM{Goldbachs Theorem}{\Go{\Here-p-29}{29}}
\IxM{Größe}{}
\IxS{d.\ $g$-adischen Zahlen}{\Go{\Here-p-202}{202}}
\IxS{d.\ $p$-adischen Zahlen}{\Go{\Here-p-112}{112}}
\IxM{Grundgesetze für Addition und Multiplikation (nach E.~Steinitz)}{\Go{\Here-p-1}{1}, \Go{\Here-p-2}{2}, \Go{\Here-p-3}{3}}
\IxM{Grundzahl, zu $g$ gehörige reduzierte}{\Go{\Here-p-198}{198}}
\IxM{Gruppen}{\Go{\Here-p-10}{10}}
\IxGap
\IxM{Halbsystem}{\Go{\Here-p-265}{265}}
\IxM{Haupteinheit}{}
\IxS{zu e.\ $p$-adischen Zahl gehörige}{\Go{\Here-p-163}{163}}
\IxS{zu e.\ $g$-adischen Zahl gehörige}{\Go{\Here-p-197}{197}}
\IxM{Haupteinheit modulo~$g$}{\Go{\Here-p-103}{103}}
\IxM{Hauptform, binäre}{\Go{\Here-p-314}{314}}
\IxM{Hauptklasse modulo~$g$}{\Go{\Here-p-103}{103}}
\IxM{Hauptlogarithmus}{}
\IxS{e.\ $p$-adischen Zahl}{\Go{\Here-p-164}{164}}
\IxS{e.\ $g$-adischen Zahl}{\Go{\Here-p-207}{207}}
\IxS{e.\ reellen Zahl für~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{Hilbertsches Symbol~$\left(\dfrac{d, e}{p}\right)$}{\Go{\Here-p-315}{315}}
\IxGap
\IxM{Index}{}
\IxS{einer Einheit modulo~$p^{k}$}{\Go{\Here-p-176}{176}}
\IxS{einer Einheit modulo~$2^{k}$}{\Go{\Here-p-177}{177}}
\IxS{einer Einheit modulo~$g$}{\Go{\Here-p-221}{221}}
\IxS{einer $g$-adischen Einheitswurzel}{\Go{\Here-p-211}{211}}
\IxS{einer $g$-adischen Zahl}{\Go{\Here-p-215}{215}}
\IxS{einer $p$-adischen Zahl}{\Go{\Here-p-163}{163}}
\IxS{einer reellen Zahl für~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{Indexteiler}{}
\IxS{einer $p$-adischen Zahl}{\Go{\Here-p-167}{167}}
\IxS{einer $g$-adischen Zahl}{\Go{\Here-p-217}{217}}
\IxM{Invariante e.\ Kongruenzklasse modulo~$p$}{\Go{\Here-p-160}{160}}
\IxM{Inverse Substitution}{\Go{\Here-p-295}{295}}
\IxGap
\IxM{Jacobi-Legendresches Symbol~$\left(\dfrac{P}{Q}\right)$}{\Go{\Here-p-281}{281}}
\IxGap
\IxM{Kern einer Driskiminante}{\Go{\Here-p-334}{334}}
\IxM{Kommutatives}{}
\IxS{Gesetz d.\ Addition}{\Go{\Here-p-2}{2}}
\IxS{Gesetz d.\ Multiplikation}{\Go{\Here-p-2}{2}}
\IxM{Komplementärer Teiler e.\ Indexsystemes}{\Go{\Here-p-213}{213}}
\IxM{\Pg{355}Komponente, $p$-adische e.\ $g$-adischen Zahl}{\Go{\Here-p-88}{88}}
\IxM{Kongruente}{}
\IxS{Zahlen}{\Go{\Here-p-183}{183}}
\IxS{Zahlen modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{Kongruenz}{}
\IxS{modulo~$g^{\rho}$}{\Go{\Here-p-51}{51}}
\IxS{$g$-adischer Zahlen}{\Go{\Here-p-59}{59}, \Go{\Here-p-63}{63}}
\IxM{Kongruenzklassen ganzer Zahlen modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{Konvergenz}{\Go{\Here-p-114}{114}}
\IxM{Konvergente $p$-adische Reihen}{\Go{\Here-p-117}{117}}
\IxM{Konvergenzkreis e.\ Potenzreihe}{\Go{\Here-p-121}{121}}
\IxM{Körper der Kongruenzklassen modulo~$p$}{\Go{\Here-p-47}{47}}
\IxM{Körper}{}
\IxS{$K(a, b, \dots c)$}{\Go{\Here-p-6}{6}}
\IxS{$K(1)$ d.\ rationalen Zahlen}{\Go{\Here-p-40}{40}}
\IxS{$K(p)$ d.\ $p$-adischen Zahlen}{\Go{\Here-p-107}{107}}
\IxGap
\IxM{Legendresches Zeichen~$\left(\dfrac{p}{q}\right)$}{\Go{\Here-p-250}{250}}
\IxM{Logarithmus}{}
\IxS{e.\ $p$-adischen Zahl}{\Go{\Here-p-164}{164}}
\IxS{e.\ $g$-adischen Zahl}{\Go{\Here-p-215}{215}}
\IxS{e.\ $p$-adischen Haupteinheit}{\Go{\Here-p-143}{143}}
\IxS{e.\ $g$-adischen Haupteinheit}{\Go{\Here-p-206}{206}}
\IxS{e.\ reellen Zahl für~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxGap
\IxM{Mehrfache Wurzeln e.\ Gleichung}{\Go{\Here-p-147}{147}}
\IxM{Minuendus}{\Go{\Here-p-3}{3}}
\IxM{Modul}{}
\IxS{$M(a, b, c, \dots)$}{\Go{\Here-p-8}{8}}
\IxS{einer Kongruenz}{\Go{\Here-p-40}{40}}
\IxM{Multiplikation $g$-adischer Zahlen}{\Go{\Here-p-63}{63}}
\IxGap
\IxM{Näherungswerte $g$-adischer Zahlen}{\Go{\Here-p-55}{55}, \Go{\Here-p-58}{58}}
\IxM{Näherungswerte unendlicher Reihen}{\Go{\Here-p-117}{117}}
\IxM{Näherungswerte der Potenzreihen}{\Go{\Here-p-119}{119}}
\IxM{Negative Ordnungszahlen}{\Go{\Here-p-202}{202}}
\IxM{Normalform, additive e.\ $g$-adischen Zahl}{\Go{\Here-p-88}{88}}
\IxM{Normalform, multiplikative e.\ $g$-adischen Zahl}{\Go{\Here-p-89}{89}}
\IxM{Normierte Darstellung e.\ rationalen Zahl}{\Go{\Here-p-38}{38}}
\IxM{Nullklasse modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{Nullkörper~$K(0)$}{\Go{\Here-p-7}{7}}
\IxM{Nullmodul~$M(0)$}{\Go{\Here-p-9}{9}}
\IxM{Numerus e.\ Logarithmus}{\Go{\Here-p-165}{165}}
\IxGap
\IxM{Ordnungszahl}{}
\IxS{für d.\ Bereich v.~$p$}{\Go{\Here-p-107}{107}}
\IxS{für d.\ Bereich v.~$g$}{\Go{\Here-p-199}{199}}
\IxGap
\IxM{$p$-adische Zahlen, ganze u.\ gebrochene}{\Go{\Here-p-108}{108}}
\IxM{Periode d.\ Indizes $g$-adischer Einheitswurzeln}{\Go{\Here-p-212}{212}}
\IxM{Primitive}{}
\IxS{Einheitswurzeln}{\Go{\Here-p-152}{152}}
\IxS{Formen}{\Go{\Here-p-332}{332}}
\IxS{Wurzeln modulo~$p$}{\Go{\Here-p-161}{161}}
\IxS{Wurzeln modulo~$p^{k}$}{\Go{\Here-p-173}{173}}
\IxM{Potenzreste für d.\ Bereich~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{Primteiler der Null}{\Go{\Here-p-92}{92}}
\IxM{Primzahlen}{\Go{\Here-p-28}{28}}
\IxM{Produkt zweier Potenzreihen}{\Go{\Here-p-124}{124}}
\IxGap
\IxM{Quadratische}{}
\IxS{Form}{\Go{\Here-p-214}{214}}
\IxS{Reste modulo~$p$}{\Go{\Here-p-260}{260}}
\IxS{Reste für~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{Quotient}{\Go{\Here-p-3}{3}, \Go{\Here-p-15}{15}}
\IxM{Quotient von Einheitsklassen modulo~$g$}{\Go{\Here-p-100}{100}}
\IxM{Quotient}{}
\IxS{$p$-adischer Zahlen}{\Go{\Here-p-109}{109}}
\IxS{$g$-adischer Zahlen}{\Go{\Here-p-189}{189}}
\IxGap
\IxM{Radius d.\ Konvergenzkreises e.\ Potenzreihe}{\Go{\Here-p-121}{121}}
\IxM{Reduzierte Form}{\Go{\Here-p-296}{296}}
\IxM{Reduzierter Bestandteil e.\ $g$-adischen Zahl}{\Go{\Here-p-251}{251}}
\IxM{Reduzierte u.\ nicht reduzierte $g$-adische Zahlen}{\Go{\Here-p-54}{54}, \Go{\Here-p-58}{58}}
\IxM{Restsystem, vollständiges, modulo~$g$}{\Go{\Here-p-43}{43}}
\IxM{Reziproke Einheit}{\Go{\Here-p-100}{100}}
\IxM{Reziprozitätsgesetz}{\Go{\Here-p-272}{272}}
\IxS{f.\;d.\ Jacobi-Legendresche Symbol}{\Go{\Here-p-282}{282}, \Go{\Here-p-324}{324}}
\IxM{Ring}{\Go{\Here-p-13}{13}}
\IxS{aus zwei Körpern komponierter}{\Go{\Here-p-15}{15}}
\IxS{aller modulo~$g$ ganzen Zahlen}{\Go{\Here-p-37}{37}}
\IxM{\Pg{356}Ring der Kongruenzklassen modulo~$g$}{\Go{\Here-p-47}{47}}
\IxGap
\IxM{Sieb d.\ Eratosthenes}{\Go{\Here-p-28}{28}}
\IxM{Stetige Funktionen}{\Go{\Here-p-130}{130}}
\IxM{Strahlen}{\Go{\Here-p-10}{10}}
\IxM{Subtrahendus}{\Go{\Here-p-3}{3}}
\IxM{Subtraktion}{}
\IxS{$g$-adischer Zahlen}{\Go{\Here-p-68}{68}}
\IxS{Gesetz d.\ unbeschränkten u.\ eindeutigen}{\Go{\Here-p-2}{2}}
\IxM{Summe}{}
\IxS{der Logarithmen}{\Go{\Here-p-165}{165}, \Go{\Here-p-215}{215}}
\IxS{e.\ $p$-adischen Reihe}{\Go{\Here-p-117}{117}}
\IxS{zweier Potenzreihen}{\Go{\Here-p-124}{124}}
\IxS{der Divisoren e.\ Zahl}{\Go{\Here-p-35}{35}}
\IxGap
\IxM{Taylorsche Entwickelung}{\Go{\Here-p-131}{131}}
\IxM{Teilbarkeit d.\ rationalen Zahlen modulo~$g$}{\Go{\Here-p-39}{39}}
\IxM{Teilbereich e.\ Ringes}{\Go{\Here-p-76}{76}}
\IxM{Teiler}{}
\IxS{der Null}{\Go{\Here-p-92}{92}}
\IxS{eines Indexsystemes}{\Go{\Here-p-213}{213}}
\IxS{des Hauptlogarithmus e.\ $g$-adischen Zahl}{\Go{\Here-p-217}{217}}
\IxS{e.\ quadratischen Form}{\Go{\Here-p-294}{294}}
\IxS{e.\ Kongruenzklasse modulo~$g$}{\Go{\Here-p-96}{96}}
\IxM{Teilerfremde Zahlen}{\Go{\Here-p-24}{24}}
\IxM{Ternäre quadratische Formen}{\Go{\Here-p-294}{294}}
\IxM{Tschebyscheffs Primzahlsatz}{\Go{\Here-p-31}{31}}
\IxGap
\IxM{Umgebung einer Zahl}{\Go{\Here-p-129}{129}}
\IxM{Unbedingt konvergente Reihen}{\Go{\Here-p-118}{118}}
\IxM{Unendlich kleine Werte}{\Go{\Here-p-129}{129}}
\IxM{Untergruppen}{\Go{\Here-p-12}{12}}
\IxGap
\IxM{Veränderliche oder variable Größe}{\Go{\Here-p-129}{129}}
\IxGap
\IxM{Wert e.\ $g$-adischen Zahl f.\;d.\ Bereich e.\ Teilers v.~$g$}{\Go{\Here-p-70}{70}, \Go{\Here-p-77}{77}}
\IxM{Wert e.\ Quotienten modulo~$M$}{\Go{\Here-p-186}{186}}
\IxM{Wurzeln der Gleichungen im Ringe~$R(g)$}{\Go{\Here-p-208}{208}}
\IxGap
\IxM{Zahlensysteme}{\Go{\Here-p-200}{200}}
\IxM{Zahlstrahl d.\ rationalen Einheiten}{\Go{\Here-p-39}{39}}
\IxM{Zerlegung, eindeutige, d.\ Zahlen in Primfaktoren}{\Go{\Here-p-33}{33}}
\end{multicols}
\HEAD{Druckfehler.}
\ErrLine{138}{Z.~14 von oben statt $\bar{\alpha}_{0}, \bar{\alpha}_{1}, \dots \bar{\alpha}_{\nu}$ lies $\bar{a}_{0}, \bar{a}_{1}, \dots \bar{a}_{\nu}$.}
\ErrLine{164}{Z.~10 von unten statt st lies ist.}
\ErrLine{238}{Z.~10 von unten statt $p^{\efrac{k}{}}$ lies $p^{\efrac{k}{\mu}}$.}
\ErrLine{263}{Seitenüberschrift ist § 1 hinzuzufügen.}
\ErrLine{299}{Z.~11 von unten statt m lies im.}
\ErrLine{301}{Z.~1 von unten statt $2b$ lies $b$.}
\ErrLine{317}{Z.~6 von oben statt sind lies ist.}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Title, dedication, preface}
\Pg{I}\TitleOfPrint{Number Theory}{by}{Dr.\ Kurt Hensel}{Full Professor of Mathematics at the University of Marburg}{Berlin and Leipzig}{G.\ J.\ Göschen'sche Verlagshandlung G.\ m.\ b.\ H.}{1913}
\begin{center}\Pg{III}\large Dedicated to my dear wife\end{center}

\HEAD{\Pg{V}Preface.}
The task of elementary number theory may be described as finding the relations that hold between all rational numbers~$m$, whether integers or fractions, on the one hand, and an arbitrarily chosen fixed \Example{36}base number~$g$, on the other. We can carry out this task in its widest scope by expanding all these numbers~$m$ into infinite \Example{66}series
\[
m = a_{0} + a_{1} g + a_{2} g^{2} + \dots
\]
that proceed in integer powers of this base number. Only by considering these series in full do we arrive at a complete solution to our problem; if, on the other hand, we confine ourselves to certain \Example{4}initial terms of the series, as is customary in number theory, we get approximate results, which will of course be of great value for particular purposes. But never can such approximations tell us, completely and exactly, how the numbers~$m$ that we are studying stand to the base number~$g$.

For this reason I have deliberately placed the study of the numerical quantities
\[
A = a_{0} + a_{1} g + a_{2} g^{2} + \dots,
\]
which I call \so{$g$-\Example{29}adic numbers}, at the forefront of this work. For these numbers, the notion of equality can be defined in such a way that every rational number~$m$ is equal to a single $g$-adic number, which can always be calculated to any desired accuracy, that is, as far as the purpose of the particular investigation requires. In the same way, addition and multiplication of $g$-adic numbers can be defined so that the sum or \Pg{VI} product of arbitrary rational numbers is equal to the sum or product of the $g$-adic numbers equal to them.

It is then easy to see that those $g$-adic numbers that are equal to rational numbers form only a subdomain of all the $g$-adic numbers. And the larger realm of all $g$-adic numbers stands in exactly the same relation to that of all rational numbers as, in the study of real numbers by \Example{33}magnitude, the \Example{10}domain of all rational and irrational numbers does to that of the rational numbers. Here too, after all, we can define $g$-adic numbers in general as quantities that need not themselves be equal to rational numbers but can be approximated by rational numbers to any prescribed accuracy. And just as a thorough study of all rational numbers by magnitude becomes simple, both in conception and in practice, only when we include the irrational numbers, so the study of all rational numbers in relation to a base number~$g$ yields unified and general results only when we adjoin all $g$-adic numbers.

Carrying out this investigation now leads, with the greatest simplicity, to the interesting result that all $g$-adic numbers form what is called a \so{number ring}: their domain is so extensive and at the same time so closed in itself that the operations of addition, subtraction, and multiplication can be performed without restriction and uniquely, and always lead back to $g$-adic numbers. By contrast, the fourth elementary \Example{63}arithmetic operation, division, can likewise always be performed uniquely only in the simplest case, when the base number~$g$ is a \Example{60}prime number~$p$; thus only then do all the $p$-adic numbers
\[
a_{0} + a_{1} p + a_{2} p^{2} + \dots
\]
taken together form what is called a \so{number field}, in which all four elementary arithmetic operations can always be performed.

In any \Example{49}field the elementary laws of arithmetic apply and are valid in just the same way as, for example, in the particular field of all rational \Example{31}fractions or in that of all real numbers, rational and irrational. In a \Example{71}ring, on the other hand, important theorems do not hold, especially the theorem that a product can be \Pg{VII} zero only if one of its factors is zero. It is therefore a result of fundamental importance for the number theory set out here that every ring of $g$-adic numbers can be composed in the simplest way from the fields of $p$-adic, $q$-adic,~\dots\ $r$-adic numbers whose base numbers $p$,~$q$, \dots\ $r$ are all the prime divisors of~$g$. With this, every question of number theory that concerns a composite base number is brought back, completely and with wonderful simplicity, to the same question for prime numbers, and the whole of number theory now reduces to the study of an arbitrary field of $p$-adic numbers.

One point deserves emphasis: studying these number rings and reducing them to the corresponding number fields is the only task posed by the whole of number theory, both the elementary theory treated here and the higher theory of algebraic numbers. Indeed, in the latter theory too, all we have to study are rings of $g$-adic numbers formed in exactly the same way as they are here, and the theory of ideal prime factors that we would otherwise have to introduce is replaced here by the decomposition of such a ring into the fields that make it up, a task that is already solved in full in this book. From this point of view, then, absolutely no new difficulties of principle arise in the higher theory of algebraic numbers.

The study of the fields of $p$-adic numbers, to which everything reduces, is now particularly simple in principle because we can represent all $p$-adic numbers as exponents of one and the same \Example{8}base, just as we can the real numbers when we study them by magnitude. All questions of multiplication and division—and these are, after all, almost the only questions that are treated and can be treated in number theory—thus reduce to questions of adding and subtracting the corresponding \Example{51}logarithms, and their solution is then completely obvious. This essential simplification of arithmetic rests on our being able to arrange the $p$-adic numbers in a certain way by their ``magnitude,'' so that the most essential \Example{35}fundamental laws of analysis remain valid for them and we can thus introduce the \Example{24}exponential function and its inverse, the logarithm, into arithmetic as well. \Pg{VIII}

Of the questions we take up with these new methods after the complete theory of linear equations and \Example{45}congruences, the first concerns solving \Example{67}pure equations and pure congruences in the ring of $g$-adic numbers; in the special treatment of quadratic equations, this inquiry comes to its natural conclusion in the \Example{70}reciprocity law. With the tools gained here, we can then, as a second topic, give a brief account of the most important results in the theory of \Example{11}binary and ternary quadratic forms that fall within this framework; here we arrive, finally, at the theorems on the representation of rational numbers by binary forms for the domain of each prime number, and at the classification of these forms into genera on that basis.

The account given in this book assumes no prior knowledge and is detailed enough for students of mathematics to read it with full understanding. I hope that I have also succeeded in giving the reader something of the great joy in this purest and, I would say, most mathematical part of mathematics that I myself have felt over the several years I have spent with these questions.

In editing this work I had the very welcome and valuable assistance of a student, Mr. \Name{A.~Fraenkel}, who worked tirelessly; another student, Mr. \Name{Ostrowski}, helped me prepare the subject index. Finally, my thanks go to the directors of the G.~J. Göschen publishing house, who made my task much easier and more pleasant by their sympathetic attention to my wishes and by the care they are known for in printing and design.

\Signature{\so{Marburg}, June~7, 1913.}{K. Hensel.}

\setcounter{footnote}{0}\PaperStart{2}{Table of contents}
\HEAD{\Pg{IX}Table of contents.}
\TocLine{1.4em}{}{\textbf{\Go{\Here-1}{Preface}}}{V--VIII}
\TocH{3}{Chapter One}{The elementary arithmetic operations and the number domains}{1--16}{1}
\TocE{1-1}{\S~1.}{The subject of arithmetic. The domain of rational numbers. The seven fundamental laws of arithmetic}{1}
\TocE{1-2}{\S~2.}{Fields}{6}
\TocE{1-3}{\S~3.}{Modules}{8}
\TocE{1-4}{\S~4.}{Groups or rays}{10}
\TocE{1-5}{\S~5.}{Rings}{13}
\TocH{4}{Chapter Two}{The field of rational numbers. Prime numbers}{17--35}{17}
\TocE{2-1}{\S~1.}{Divisibility of numbers. The greatest common divisor}{17}
\TocE{2-2}{\S~2.}{Determination of the greatest common divisor. The least common multiple of several numbers}{20}
\TocE{2-3}{\S~3.}{The prime numbers. The unique factorization of rational numbers into primes}{28}
\TocH{5}{Chapter Three}{The relations of all rational numbers to a base number~$g$. The $g$-adic representation of rational numbers}{36--56}{36}
\TocE{3-1}{\S~1.}{Rational numbers integral and fractional modulo~$g$}{36}
\TocE{3-2}{\S~2.}{Division of the numbers integral modulo~$g$ into congruence classes, and arithmetic with these classes}{40}
\TocE{3-3}{\S~3.}{The $g$-adic expansions of rational numbers. Their approximate values}{49}
\TocH{6}{Chapter Four}{The ring $R(g)$ of general $g$-adic numbers for an arbitrary base number~$g$}{57--69}{57}
\TocE{4-1}{\S~1.}{Definition of general $g$-adic numbers}{57}
\Pg{X}\TocE{4-2}{\S~2.}{Addition and multiplication in the domain of $g$-adic numbers}{63}
\TocH{7}{Chapter Five}{The decomposition of the ring of all $g$-adic numbers into its simplest parts}{70--106}{70}
\TocE{5-1}{\S~1.}{Subject and aim of the investigation}{70}
\TocE{5-2}{\S~2.}{The relations between $g$-adic numbers with different base numbers}{72}
\TocE{5-3}{\S~3.}{The decomposition of the ring~$R(G)$ into the two rings $R(P)$ and $R(Q)$}{78}
\TocE{5-4}{\S~4.}{The decomposition of the ring $R(g)$ into the rings~$R(p)$, $R(q)$,~\dots, whose base numbers are primes. The representation of the $g$-adic numbers in additive and multiplicative normal form}{86}
\TocE{5-5}{\S~5.}{The classification of integral $g$-adic numbers into number classes modulo~$g$}{92}
\TocE{5-6}{\S~6.}{Units and unit classes. Fermat's theorem for finite groups}{99}
\TocH{8}{Chapter Six}{The field~$K(p)$ of $p$-adic numbers whose base number is an arbitrary prime}{107--128}{107}
\TocE{6-1}{\S~1.}{The elementary arithmetic operations in the field~$K(p)$ of the $p$-adic numbers}{107}
\TocE{6-2}{\S~2.}{The ordering of the $p$-adic numbers by magnitude}{112}
\TocE{6-3}{\S~3.}{Limits of sequences of $p$-adic numbers}{114}
\TocE{6-4}{\S~4.}{Infinite series with $p$-adic terms and the criterion for their convergence}{116}
\TocE{6-5}{\S~5.}{Power series in the domain of the $p$-adic numbers}{118}
\TocE{6-6}{\S~6.}{The field of power series with a finite domain of convergence}{122}
\TocE{6-7}{\S~7.}{Infinite products}{127}
\TocH{9}{Chapter Seven}{The elements of analysis and algebra in the domain of the $p$-adic numbers}{129--152}{129}
\TocE{7-1}{\S~1.}{Variable quantities. Functions, continuity, and differentiability. $p$-adic power series are continuous and differentiable functions of their argument in their domain of convergence}{129}
\TocE{7-2}{\S~2.}{The exponential function in the domain of $p$-adic numbers}{131}
\Pg{XI}\TocE{7-3}{\S~3.}{The logarithm in the domain of $p$-adic numbers}{139}
\TocE{7-4}{\S~4.}{Algebraic equations in a field, in particular in the field of $p$-adic numbers}{145}
\TocH{10}{Chapter Eight}{The elements of number theory in the field of $p$-adic numbers}{153--187}{153}
\TocE{8-1}{\S~1.}{The roots of unity in the field of $p$-adic numbers}{153}
\TocE{8-2}{\S~2.}{The roots of unity are the invariants of the congruence classes modulo~$p$}{159}
\TocE{8-3}{\S~3.}{The logarithms of $p$-adic numbers}{161}
\TocE{8-4}{\S~4.}{Investigation of $p$-adic numbers with a prime power~$p^{k}$ as modulus}{168}
\TocE{8-5}{\S~5.}{Primitive roots modulo~$p^{k}$. The theory of indices with a prime power as modulus}{173}
\TocE{8-6}{\S~6.}{Applications: Wilson's theorem for an arbitrary prime power. Linear congruences in the $p$-adic number field}{181}
\TocH{11}{Chapter Nine}{The elements of number theory in the ring of $g$-adic numbers}{188--227}{188}
\TocE{9-1}{\S~1.}{The elementary arithmetic operations in the ring of $g$-adic numbers}{188}
\TocE{9-2}{\S~2.}{The absolute value, the root of unity, and the principal unit of a $g$-adic number}{196}
\TocE{9-3}{\S~3.}{The order numbers of the $g$-adic numbers}{199}
\TocE{9-4}{\S~4.}{The ordering of the $g$-adic numbers by magnitude. Infinite series, especially power series. The exponential function and the logarithm. The principal logarithm of the $g$-adic numbers}{202}
\TocE{9-5}{\S~5.}{The elements of algebra in the ring of $g$-adic numbers. The $g$-adic roots of unity}{208}
\TocE{9-6}{\S~6.}{The logarithms of the $g$-adic numbers}{215}
\TocE{9-7}{\S~7.}{Investigation of the $g$-adic numbers for an arbitrary composite modulus}{217}
\TocE{9-8}{\S~8.}{Wilson's theorem for an arbitrary modulus~$g$. --- The solution of the general linear congruence modulo~$g$}{223}
\TocH{12}{Chapter Ten}{The solution of pure equations and pure congruences. Quadratic equations and congruences}{228--258}{228}
\TocE{10-1}{\S~1.}{The solution of pure equations in the ring of $g$-adic numbers}{228}
\Pg{XII}\TocE{10-2}{\S~2.}{The solution of pure equations in the field of $p$-adic numbers}{234}
\TocE{10-3}{\S~3.}{Pure congruences for an arbitrary modulus~$g$}{236}
\TocE{10-4}{\S~4.}{Solving pure quadratic equations}{247}
\TocE{10-5}{\S~5.}{Solving pure quadratic congruences}{253}
\TocH{13}{Chapter Eleven}{The reciprocity law for quadratic residues}{259--291}{259}
\TocE{11-1}{\S~1.}{Quadratic residues for a prime modulus. Euler's criterion and Gauss's lemma}{259}
\TocE{11-2}{\S~2.}{The two supplementary theorems and the quadratic reciprocity law}{269}
\TocE{11-3}{\S~3.}{First proof of the quadratic reciprocity law}{273}
\TocE{11-4}{\S~4.}{Second proof of the reciprocity law}{277}
\TocE{11-5}{\S~5.}{The Jacobi–Legendre symbol $\left(\dfrac{Q}{P}\right)$}{281}
\TocE{11-6}{\S~6.}{The algorithm for determining~$\sqrt{E}\ (p)$}{289}
\TocH{14}{Chapter Twelve}{Quadratic forms}{292--352}{292}
\TocE{12-1}{\S~1.}{The field~$K(p_{\infty})$ of all real numbers}{292}
\TocE{12-2}{\S~2.}{Quadratic forms and their divisors}{294}
\TocE{12-3}{\S~3.}{Binary quadratic forms and their divisors}{300}
\TocE{12-4}{\S~4.}{Ternary quadratic forms and their divisors}{307}
\TocE{12-5}{\S~5.}{The representation of $p$-adic numbers by binary principal forms. The Hilbert symbol. The general decomposition theorem}{314}
\TocE{12-6}{\S~6.}{A fundamental theorem for the theory of ternary quadratic forms}{321}
\TocE{12-7}{\S~7.}{On the representation of rational numbers by binary forms}{325}
\TocE{12-8}{\S~8.}{Classification of binary quadratic forms into genera}{339}
\TocE{12-9}{\S~9.}{Examples}{346}
\par\addvspace{10pt}\TocLine{1.4em}{}{\textbf{\Go{\Here-15}{Index}}}{\Go{\Here-p-353}{353--356}}

\setcounter{footnote}{0}\PaperStart{3}{Chapter One. The elementary arithmetic operations and the number domains.}
\PartTitle{\Pg{1}Chapter One.}{The elementary arithmetic operations and the number domains.}
\Sect{1-1}{\S~1.}{The subject of arithmetic. The domain of rational numbers. The seven fundamental laws of arithmetic.}{§ 1. The subject of arithmetic. The domain of rational numbers. The seven fundamental laws of arithmetic.}

Arithmetic sets itself the task of discovering the properties of rational numbers, both integers and fractions. I will assume familiarity with these numbers themselves and with the four elementary arithmetic operations of \so{addition}, \so{subtraction}, \so{multiplication}, and \so{division}, by which they are combined.

But I must bring out right here the \so{seven fundamental laws} that hold for addition and multiplication, and thus of course for the two inverse operations, subtraction and division, and from which all the other laws of arithmetic governing addition and multiplication of rational numbers can be derived as purely \emph{logical} consequences.

\Axiom{I)}{The associative law of addition:} This holds for any sum of any number of summands, say three, $a$,~$b$,~$c$:
\[
(a + b) + c = a + (b + c).
\]

Parentheses can therefore be left out in addition, since they make no difference to the result; we have $(a + b) + c = a + (b + c) = a + b + c$. For example,
\[
(3 + 4) + 5 = 3 + (4 + 5) = 3 + 4 + 5,
\]
\Pg{2} i.e.,
\[
7 + 5 = 3 + 9.
\]

\Axiom{II)}{The associative law of multiplication:} This holds for any product of any number of factors, say three, $a$,~$b$,~$c$:
\[
(ab)c = a(bc).
\]

Here too, then, parentheses are unnecessary; we have $(ab)c = a(bc) = abc$. For example,
\[
(3·4)·5 = 3·(4·5) = 3·4·5,
\]
that is,
\[
12·5 = 3·20.
\]

\Axiom{III)}{The commutative law of addition:} This holds for any number of summands:
\begin{gather*}
a + b = b + a, \\
a + b + c = c + b + a = \dots.
\end{gather*}

\Axiom{IV)}{The commutative law of multiplication:} This holds for any number of factors:
\begin{gather*}
ab = ba, \\
abc = cba = \dots.
\end{gather*}

By the third and fourth laws, then, the summands in any sum and the factors in any product can be put in any order. For example,
\begin{gather*}
3 + 4 + 5 = 5 + 4 + 3 = 3 + 5 + 4 = \dots = 12, \\
3·4·5 = 5·4·3 = 3·5·4 = \dots = 60.
\end{gather*}

\Axiom{V)}{The distributive law of addition and multiplication:}
\[
a(b + c) = ab + ac.
\]
For example,
\[
4(3 + 5) = 4·3 + 4·5, \quad\text{\dh}\quad 4·8 = 12 + 20.
\]

\Axiom{VI)}{The law of unrestricted and unique subtraction:} If $a$~and~$b$ are arbitrary rational numbers, there is always exactly one rational number~$x$ for which
\[
a + x= b
\]
\Pg{3} holds. This number~$x$ is denoted by $b - a$ and called the \so{difference} of $b$~and~$a$; $b$ is called the \so{\Example{52}minuend} and $a$ the \so{subtrahend}. By this \Example{13}definition, then, we have in general:
\[
a + (b - a) = b.
\]

For example, the equations give the solutions as follows:
\begin{gather*}
5 + x = 8, \quad\text{and}\quad 8 + y = 5 \\
x = 8 - 5 = 3, \quad\text{and}\quad y = 5 - 8 = -3;
\end{gather*}
likewise,
\[
\frac{3}{4} + z = \frac{1}{3},\quad
z = \frac{1}{3} - \frac{3}{4}  = -\frac{5}{12}.
\]

\Axiom{VII)}{The law of unrestricted and unique division:} If $a$ is any nonzero rational number and $b$ is any rational number at all, there is always exactly one rational number~$x$ for which
\[
ax = b
\]
holds. This number~$x$ is denoted by $\dfrac{b}{a}$ or $b:a$ and called the \so{quotient} of $b$~and~$a$; $b$ is called the \so{numerator} or \so{dividend}, and $a$ the \so{denominator} or \so{divisor}. By this definition, then, we have in general, as long as $a$ is nonzero:
\[
a·\frac{b}{a} = b.
\]

For example, the equations give the solutions shown here:
\begin{gather*}
2x = 6, \quad\text{and}\quad \frac{2}{3} y = \frac{7}{12} \\
x = \frac{6}{2} = 3, \quad\text{and}\quad y = \frac{7}{12} : \frac{2}{3} = \frac{7}{8}.
\end{gather*}

The number zero, which occurs in the seventh law, can be \Example{12}characterized uniquely as the rational number for which, for \emph{every} rational number~$a$, we have
\[
\Tag{(1)}
a + 0 = a,
\]
so that adding it to any rational number leaves that number unchanged. We may therefore call the number zero the \so{\Example{19}identity element for addition}, if, in general, for an arbitrary \Example{79}operation of combination we call a number of the \Pg{4} domain an \so{identity element} for that operation whenever combining it with any number of the same domain leaves that number unchanged. With this definition, \emph{we can establish the existence of the rational number~$0$ from the fundamental laws alone by the following argument}, and do so \emph{without using the seventh}:

First, by \Iref{VI)} there is exactly one rational number~$0_{a}$ which, when added to an arbitrary but fixed rational number~$a$, leaves it unchanged, and for which, therefore, the equation
\[
\Tag{(1^{a})}
a + 0_{a} = a
\]
holds, so that $0_{a} = a - a$. For another rational number~$b$, it follows in the same way that there is exactly one rational number~$0_{b}$ for which
\[
\Tag{(2)}
b + 0_{b} = b,
\]
holds, so that $0_{b} = b - b$. Now we must always have $0_{a} = 0_{b}$. For if we choose a third number~$c$ so that
\[
\Tag{(3)}
a + c = b
\]
holds, which by \Iref{VI)} we can again always do in one and only one way, then adding~$c$ to both sides of~\Eq{(1^{a})} and using \Iref{I)}~and~\Iref{III)} gives
\[
(a + c) + 0_{a} = a + c, \quad\text{i.e., by~\Eq{(3)}:}\quad b + 0_{a} = b,
\]
and hence, by \Eq{(2)}~and~\Iref{VI)},
\[
0_{a} = 0_{b},
\]
which proves the assertion. We can therefore write, for the common value, $a - a = b - b = \dots = 0$.

If we now replace $c$ by~$0$ in the equation under the fifth fundamental law, it follows from the definition of~$0$ that
\[
a(b + 0) = ab = a·b + a·0;
\]
that is, \emph{for every rational number~$a$ we must always have $a·0 = 0$}. This is why $a$ must be assumed to be nonzero in the seventh fundamental law: for $a = 0$, however $x$ is chosen, we always have $0·x = x·0 = 0$, so the value $b$ in~\Iref{VII)} cannot then be chosen arbitrarily. \Pg{5}

Much as we did with zero, we can now define the number~$1$ as the uniquely determined rational number that leaves \emph{every} rational number~$a$ unchanged on multiplication, so that we always have
\[
a·1 = a.
\]
Accordingly, in the sense given above, we can call~$1$ \so{the identity element for multiplication}. With this definition, \emph{the existence of~$1$ follows directly from the fundamental laws (using the seventh this time)}, in just the same way as we proved the existence of zero. If $a$ and $b$ are both nonzero, then by \Iref{VII)} there is for each a uniquely determined rational number, $1_{a}$ and~$1_{b}$, for which
\[
\Tag{(4)}
a·1_{a} = a, \quad
b·1_{b} = b
\]
holds. If we again choose $c$ so that $ac = b$, then multiplying both sides of the first equation~\Eq{(4)} by~$c$ gives, by \Iref{II)} and~\Iref{IV)},
\[
(ac)·1_{a} = ac \quad\text{or}\quad b·1_{a} = b;
\]
so for arbitrary nonzero rational numbers $a$,~$b$,~\dots\ we must always have $1_{a} = 1_{b} = \dots = 1$. But even for $a = 0$ we have $0·1 = 0$ by the result of the last paragraph; thus for every~$a$ we do indeed have $a·1 = a$, as was to be proved.

It is a very attractive problem to derive the elementary laws of arithmetic directly as consequences of the seven fundamental laws just stated. This problem may be left to the reader. Here I will draw attention only to the following theorem, which is an immediate consequence of those laws, the seventh in particular.

\begin{Theorem}[\itshape]
A product is zero if and only if at least one of its factors is zero.
\end{Theorem}

For if $a$ and $b$ are two nonzero rational numbers, then $ab$ is different from $a·0 = 0$, since by \Iref{VII)} there is only one number~$x$ for which $ax = 0$. We have already proved that for every rational~$a$ we always have $a·0 = 0·a = 0$. \Pg{6}

Finally, let me add the following important point: in the domain of rational numbers, addition and multiplication are the familiar operations that ordinarily go by those names, and the same is true of the inverse operations, subtraction and division. But since all the laws of elementary arithmetic follow as purely logical consequences of the seven fundamental laws given above, these laws of arithmetic still hold unchanged if we consider any other domain in place of the domain of rational numbers and define addition and multiplication in any other way, provided only that those seven fundamental laws still hold for the operations defined in this other way. We will make very frequent use of this fact in what follows.

\Sect{1-2}{\S~2.}{Fields.}{§ 2. Fields.}

The domain of the rational numbers we have just considered gives us the first example of what is called a \so{field}. We will meet this concept so often in what follows that it makes sense to give a quite general definition right here. Suppose we are given a domain
\[
K(a, b, c, \dots)
\]
of elements of any kind (for example, the domain of all rational numbers, which we have just considered, or the domain of all real numbers); suppose also that two operations of combination are defined for these elements, which, as before, we will call addition and multiplication, and by which any two elements of the domain~$K$ always give a unique element, again in the \emph{same domain~$K$}. If the seven fundamental laws given above hold for these two operations, then we will call the domain~$K$ a field. Thus the rational numbers, when combined by the usual elementary arithmetic operations, the \Example{81}four species, form what is called the \so{field of rational numbers}; plainly, all its elements can be reached from the identity element~$1$ by applying these arithmetic operations in succession. For this reason we will also denote the field of the rational \Pg{7} numbers simply by~$K(1)$; the task of elementary arithmetic set out at the beginning can therefore be defined as the study of the properties of the elements of~$K(1)$. But there are infinitely many other fields besides~$K(1)$, and it is precisely the study of the properties of various such number fields that will later become one of our main tasks.

The simplest field is the one that consists of the single element zero when we use ordinary addition and multiplication; for it is easy to see that all seven fundamental laws are satisfied in this domain, since $0 + 0 = 0$ and $0·0 = 0$. We will call this field the \so{zero field} and denote it by $K(0)$. Other familiar fields are, for example, the field of all real numbers or the field of all real and complex numbers, with addition and multiplication defined in the usual sense in both cases. A field need not always consist of infinitely many elements; in fact, we will also meet fields later that have only finitely many elements.

Every field, as we proved in general in §~1, contains an element zero and, if it is not the zero field, also an element one distinct from zero, thus an identity element for addition and one for multiplication; further, by the proof \aSeite{5}, every field satisfies the theorem that a product~$ab$ is zero if and only if at least one of the factors is zero. The proof of this last theorem relied in particular on the validity of the seventh fundamental law.

The concept of a field, defined here and placed at the head of the whole discussion, is only one of the general concepts whose introduction into arithmetic has proved so fruitful; for arithmetic, though, it is probably also the most important of them. One characteristic of number theory, we might say, is the tendency to regard individual numbers as elements of larger number domains, which, like fields, are characterized by certain properties, and to replace the study of individual numbers with a thorough investigation of the properties of those domains. \Pg{8}

On this view, every number field can be characterized as a domain in which all four elementary arithmetic operations, that is, addition, subtraction, multiplication, and division, can be performed without restriction and uniquely. Closely related to them are domains in which only certain of these four fundamental operations can always be performed, but the others cannot. I will single out right here those that have become particularly important for arithmetic.

\Sect{1-3}{\S~3.}{Modules.}{§ 3. Modules.}

Suppose again that $M(a, b, c, \dots)$ is a domain of elements, and that just one operation of combination is defined for them, which we will call \so{addition}, and by which any two elements $a$ and~$b$ of~$M$ give an element $c = a + b$ again in the \emph{same domain} $M$. Let this addition again satisfy the three fundamental laws stated for it under \Iref{I)},~\Iref{III)}, and~\Iref{VI)} in §~1, namely:

\Axiom{I')}{The associative law of addition:}
\[
(a + b) + c = a + (b + c).
\]

\Axiom{II')}{The commutative law of addition:} $a + b = b + a$.

\Axiom{III')}{The law of unrestricted and unique subtraction:} If $a$~and~$b$ are arbitrary elements of~$M$, there is always exactly one element in~$M$, $x = b - a$, for which $a + x = b$.

Following \Name{Dedekind}, we call every such number domain~$M$ a \so{\Example{53}\Example{55}module}. It follows from \Iref{III')} that every module must contain the element $a - a = b - b = \dots = 0$. Every field is of course a module, but conversely not every module is a field.

If, for example, $a$~and~$b$ are two arbitrary integers, then all the integers formed from $a$~and~$b$ by addition and subtraction repeated as often as we please form a module: the numbers $(0, ±a, ±2a, \dots, ±b, ±2b, \dots, ±a ± b, ±a ± 2b,~\dots)$, or in general all numbers
\[
(ma + nb),
\]
\Pg{9} where $m$~and~$n$ independently run through all positive and negative integer values. If, for example, $a = 6$, $b = 10$, it is easy to see that the module $M = (6, 10) = (6m + 10n)$ contains all and only the integers \Example{76}divisible by $2$, that is, all the even numbers. Likewise, the module $(6l + 9m + 15n)$ contains all and only the numbers divisible by $3$, as one can easily check.

Here too the simplest module is what is called the \Example{57}zero module~$M(0)$, which consists of the single element~$0$, for the laws \Iref{I')},~\Iref{II')},~\Iref{III')} plainly hold for it. Every other module $M(a, b, \dots)$ must contain the element~$0$, since it certainly contains the quantity $a - a = b - b = \dots = 0$.

Other particular modules are, for example, the domain of all integers $(0, ±1, ±2, \dots)$, the domain of all real numbers, and that of all real and complex numbers, with addition understood in its usual sense in each case.

In general, suppose $M$ is an arbitrary module other than the \so{zero module}, which contains only the single element zero, so that besides $0$ it contains some other element~$a$. Then by its definition it contains not only $a$ but also all the elements
\[
a + a,\quad
a + a + a,\ \dots,\quad
a + a + \dots + a,\ \dots,
\]
for which we may use the shorter symbols $2a$,~$3a$,~\dots, $ma$,~\dots. If $M$ also contains the ordinary positive numbers $1$,~$2$, $3$,~\dots, and we are allowed to \Example{80}multiply the elements of~$M$ by these particular numbers, then those sums are simply equal to the products~$m·a$; otherwise the symbols~$ma$ are only abbreviations for the sums $a + a$, $a + a + a$,~\dots\ in~$M$ with two, three,~\dots\ equal summands~$a$. Let us also denote by $0·a$ the zero element, which, by the remark just made, is likewise in $M$. Likewise, by \Iref{III')}, $M$ contains the \Example{42}complementary element~$\bar{a}$ of $a$, for which $a + \bar{a} = 0$ and which we may again denote by $-a$. Finally, $M$ also contains the elements formed from $-a$ by repeatedly adding it to itself:
\[
(-a) + (-a),\quad
(-a) + (-a) + (-a),\ \dots,
\]
\Pg{10} which we will denote for short by $-2a$,~$-3a$,~\dots. All these elements~$ma$, where $m$ is a positive or negative integer or~$0$, are called the \so{integer multiples of}~$a$. Since, moreover, the definitions just given plainly imply that $ma + na = (m + n)a$ always holds, we see that the simplest modules after the zero module are those~$M(a)$ that consist of all and only the integer multiples of a single element, and that a module containing a nonzero element~$a$ must contain all its integer multiples, that is, the whole module~$M(a)$.

If $M$ contains, besides all the elements~$ma$, some other element~$b$, then $M$ also contains all integer multiples~$nb$ of~$b$ and hence all the elements $ma + nb$ that can be formed from the two kinds of multiples by addition; all these elements $ma + nb$ form a module of their own, which we will denote by $M(a, b)$. The elements $a$~and~$b$ will be called a \so{basis} for this module $M(a, b)$. If $c$ is a further element of~$M$ not among the elements $ma + nb$, then $M$ also contains all the elements $ma + nb + rc$, where $m$,~$n$,~$r$ independently run through all the integers; that is, $M$ contains the whole module $M(a, b, c)$, whose basis consists of the three elements $a$,~$b$,~$c$. In general, all elements of~$M$
\[
e = ma + nb + rc + \dots + sd,
\]
in which $m$,~$n$, $r$,~\dots~$s$ range over all possible positive or negative integers and for which the products $ma$,~\dots\ are defined as above form a module $M(a, b, c, \dots d)$, and the elements $(a, b, \dots d)$ are called a basis for it. Every element~$e$ of this module is called a \so{homogeneous linear function of the elements} $a$,~$b$,~$c$,~\dots\ \so{with integer coefficients}; so, for example, $4a - 3b - c + 9d$ is a homogeneous linear function of the elements $a$,~$b$,~$c$,~$d$ with integer coefficients.

\Sect{1-4}{\S~4.}{Groups or rays.}{§ 4. Groups or rays.}

Let $G(a, b, c, \dots)$ be a system of elements for which, again, only one operation of combination is defined; this time it is to be called \Pg{11} \so{multiplication}, and by it any two elements $a$ and~$b$ of~$G$ are always to give a uniquely determined element $c = ab$ again in the \emph{same domain}~$G$. Let the three fundamental laws stated for multiplication under \Iref{II)},~\Iref{IV)}, and~\Iref{VII)} in §~1 hold again for this operation (but here the last law is to hold \emph{without exception}, that is, for every divisor), namely:

\Axiom{I'')}{The associative law of multiplication:} $(ab)c = a(bc)$.

\Axiom{II'')}{The commutative law of multiplication:} $ab = ba$.

\Axiom{III'')}{The law of unrestricted and unique division:} If $a$~and~$b$ are arbitrary elements of~$G$, there is always exactly one element in~$G$, $x = \dfrac{b}{a}$, for which $ax = b$.

Following \Name{Weber}, we call every such system~$G$ a \so{\Example{37}group}, and following \Name{Fueter}, a \so{\Example{72}ray}. Since the assumptions made here agree word for word with those made for a module, apart from the name of the operation (multiplication instead of addition), it follows at once that exactly the same theorems must hold for groups as for modules. We would therefore have no reason to state those theorems separately were it not that we also want to apply them to the study of the rational numbers and, in doing so, to identify one of these two operations with ordinary addition, the other with ordinary multiplication. To begin with, then, we will now restate for groups or rays the theorems already found for modules. First note that every field is a group when its zero element is removed, but that the converse by no means holds.

Here too the single element~$0$ by itself would form a group, since the three laws \Iref{I')},~\Iref{II'')},~\Iref{III'')} plainly hold for it. But if a group~$G$ contains even a single nonzero element~$a$, it can never contain zero, since otherwise there can be no quantity $x$ in~$G$ for which $0·x = a$; the fundamental law~\Iref{III'')} would thus not hold without exception. For this reason we will set aside the improper ``zero group'' \Pg{12} in what follows. Every proper group, then, contains only nonzero elements.

Every group~$G$ necessarily contains the element~$1$, since the equation $ax = a$ must have a solution $x = \dfrac{a}{a}$ in~$G$. The element~$1$ forms a group all by itself, and indeed the simplest one. If $G$ contains at least one other element~$a$ besides $1$, then $G$ also contains all the elements $aa$,~$aaa$,~\dots, for which we may use the shorter symbols $a^{2}$,~$a^{3}$,~\dots; likewise, $G$ contains the complementary element~$\bar{a}$ of $a$, uniquely determined by the equation $a\bar{a} = 1$, which we may denote more simply by $a^{-1}$ or~$\dfrac{1}{a}$. Moreover, $G$ contains the products $(a^{-1})(a^{-1})$, $(a^{-1})(a^{-1})(a^{-1})$,~\dots, which we will denote by $a^{-2}$,~$a^{-3}$,~\dots. Thus if $G$ contains an element~$a$ other than $1$, it contains all the elements of the series~$(a^{m})$, where $m$ runs through all positive and negative integer values, including~$0$, and in particular we set $a^{0} = 1$. Since by this definition we again plainly have $a^{m}·a^{n} = a^{m+n}$, these elements already form a group of their own, which we will call the \so{subgroup belonging} \so{to} $a$, $G(a) = (\dots a^{m} \dots)$.

If $G$ contains, besides the elements of the subgroup~$G(a)$, some other element~$b$, then $G$ also contains every element of the whole subgroup $G(b) = (\dots b^{m} \dots)$, as well as the system formed from $G(a)$ and~$G(b)$,
\[
G(a, b) =(\dots a^{m}b^{n} \dots),
\]
which likewise forms a group, since $(a^{m} b^{n}) (a^{m'} b^{n'}) = a^{m+m'} b^{n+n'}$. More generally, if $G$ has the elements $a$,~$b$,~\dots~$c$, then $G$ also contains the subgroup belonging to these elements,
\[
G(a, b, \dots c)=(\dots, a^{m}b^{n} \dots c^{r}, \dots),
\]
which consists of all products of powers $a^{m}b^{n}\dots c^{r}$ with positive, negative, or zero integer exponents.

Examples of particular groups are the system~$(1, -1)$, the system of all positive rational numbers, and finally the system of all \Pg{13} positive real numbers, with multiplication understood in its usual sense in each case.

\Sect{1-5}{\S~5.}{Rings.}{§ 5. Rings.}

Let $R(a, b, c, \dots)$ be a domain of elements for which two operations of combination are defined, which we may call addition and multiplication, each of which again gives, from any two elements of $R$, a uniquely determined element of the \emph{same domain}~$R$. Let \emph{all the fundamental laws stated in §~1 except the seventh} hold for these operations; that is, addition, subtraction, and multiplication are to yield elements of the domain again, though this need not be true of division. Following \Name{Hilbert}, we call every such system a \so{ring}. A ring necessarily contains the element zero, but need not contain the element one, since the seventh fundamental law need not hold. Every field is also a ring, and every ring is also a module, since addition and subtraction can be performed in it without restriction and uniquely; the converses, of course, do not hold.

For example, the system of all integers plainly forms a ring, because the sum, difference, and product of integers are again integers. But the system of all even numbers also forms a number ring, as does, more generally, any system $(\dots ma \dots)$ of all integer multiples of an \emph{integer}~$a$; this is no longer true, however, if $a$ is a fraction. For example, the element $\frac{1}{3}·\frac{1}{3} = \frac{1}{9}$ does not occur in the domain $(\dots m\frac{1}{3} \dots)$, which therefore forms only a module.

Here is how we can form a ring from two arbitrary fields. Let
\[
K(a, b, c, \dots) \quad\text{and}\quad K'(a', b', c', \dots)
\]
be two arbitrary fields; let $0$~and~$1$ denote the zero element and the identity element of the first, and $0'$~and~$1'$ those of the second. If $a$,~$b$ are any two elements of $K$ and $a'$,~$b'$ any two elements of~$K'$, then
\[
a + b,\quad a - b,\quad ab,\quad \frac{a}{b} \quad\text{and}\quad
a'\Sic{2} + b',\quad a' - b',\quad a'b',\quad \frac{a'}{b'},
\]
\Pg{14} are uniquely determined elements of $K$ and~$K'$, respectively, with the proviso that in division the denominator $b$ or~$b'$ must not be zero.

I now form a new domain:
\[
R(A, B, C, \dots) = R(K, K'),
\]
whose elements
\[
A = (a, a'),\quad
B = (b, b'),\ \dots\quad
D = (d, d')
\]
are to be all and only the pairs $(d, d')$ with first component $d$ any element of $K$ and second component~$d'$ any element of~$K'$. Two elements $A = (a, a')$ and $B = (b, b')$ are to be called equal if and only if they are identical, that is, if
\[
a = b, \quad a' = b'
\]
holds.

For this domain I now define two operations of combination, addition and multiplication, by the following two equations:
\begin{gather*}
A + B = (a + b, a' + b'), \\
AB = (ab, a'b').
\end{gather*}
It is immediately clear that for this domain and the operations of combination defined in this way, the first five fundamental laws set out in §~1 hold, because by hypothesis they hold for the fields $K$~and~$K'$. For example,
\begin{align*}
&A + B = (a + b, a' + b') = (b + a, b' + a') = B + A, \\
&(AB)C = ((ab)c, (a'b')c') = (a(bc), a'(b'c')) = A(BC), \\
&A(B + C) = (a(b + c), a'(b' + c')) = (ab + ac, a'b' + a'c') = AB + AC,
\end{align*}
and so on. But the sixth law also holds for $R$. For if $A$~and~$B$ are arbitrary elements of~$R$, there is exactly one element $X = (x, x')$ for which
\[
A + X = B
\]
holds, and which can therefore be denoted by $B - A$, namely the element
\[
X = (b - a, b' - a').
\]
Finally, $R$ has both a zero and a one, namely the pairs \Pg{15}
\[
O = (0,0') \quad\text{and}\quad I = (1,1'),
\]
for they alone satisfy the respective equations
\[
A + O = A \quad\text{and}\quad AI = A.
\]
It follows, then, that the domain $R(K, K')$ really is a ring, since the first six fundamental laws hold in it. We will call it \so{the ring \Example{44}composed from the fields $K$~and~$K'$}.

But we see at once that $R$ is certainly not a field, so that the seventh fundamental law, the law of unrestricted and unique division, does not also hold for its elements. For if
\[
A = (a, a'), \quad B = (b, b')
\]
are two arbitrary elements of~$R$, then the equation
\[
\Tag{(1)}
AX = B
\]
has a solution $X = (x, x')$ if and only if we can find two elements $x$ and $x'$ of $K$ and $K'$ such that
\[
\Tag{(2)}
(ax, a'x') = (b, b')
\]
holds, that is, if the two equations
\[
\Tag{(2^{a})}
ax = b, \quad a'x' = b'
\]
have a solution in $K$ and $K'$. This can always be done, and in only one way, if neither $a = 0$ nor $a' = 0'$ holds; for then, however $b$ and $b'$ are chosen, $x = \dfrac{b}{a}$ and $x' = \dfrac{b'}{a'}$ are the uniquely determined solutions of the two equations~\Eq{(2^{a})}. The equation~\Eq{(2)} therefore always has the uniquely determined solution
\[
\Tag{(2^{b})}
X = \left(\frac{b}{a}, \frac{b'}{a'}\right),
\]
which we can denote by $\dfrac{B}{A}$ and call the \so{quotient of $B$~and~$A$}.

If, on the other hand, just one of the components of~$A$, say the first, \Pg{16} is zero and the other, $a'$, is nonzero, then $A = (0, a')$ is not zero, but the equation
\[
AX = B, \quad\text{\dh}\quad (0x, a'x') = (0, a'x') = (b, b')
\]
still has a solution only if the first component of $B = (0, b')$ is zero as well. In that case the equation has not one but infinitely many solutions, since the two equations
\[
0·x = 0,\quad a'x' = b'
\]
are clearly satisfied by every pair of values $X = \left(x, \dfrac{b'}{a'}\right)$ whose first component~$x$ can be chosen entirely arbitrarily in $K$.

\begin{Theorem}
The domain $R(K, K')$ thus does indeed always form a ring, since in it the division of a number~$B$ by another $A$ can be performed without restriction and uniquely if and only if neither of the two components $a$ and~$a'$ of the divisor $A = (a, a')$ is zero.
\end{Theorem}

I have deliberately gone into this way of forming a ring from any two number fields $K$ and~$K'$ in a little more detail at this early point, because we will see that all the number rings we will consider in number theory can be composed in essentially this way from two or more number fields, so that we will be able to reduce the more complicated study of these rings, completely and with the greatest simplicity, to the study of the number fields that make them up.

\setcounter{footnote}{0}\PaperStart{4}{Chapter Two. The field of rational numbers. Prime numbers.}
\PartTitle{\Pg{17}Chapter Two.}{The field of rational numbers. Prime numbers.}
\Sect{2-1}{\S~1.}{Divisibility of numbers. The greatest common divisor.}{§ 1. Divisibility of numbers. The greatest common divisor.}

I now turn first to the study of the rational numbers, or the numbers of the field~$K(1)$, and look in particular at the properties that concern their \emph{multiplicative} composition from simple elements. Strictly speaking, we should carry out this investigation for each of the two elementary arithmetic operations, for additive as well as multiplicative composition and decomposition. But the questions that come up in additive decomposition are either too trivial or too hard; we do not yet have an additive number theory that is really scientific and systematically built. Multiplicative arithmetic, by contrast, was developed with wonderful simplicity and system by \Name{Gauss} in his \textit{Disquisitiones arithmeticae}, which he had essentially finished as a youth of 19. We will concern ourselves with this multiplicative number theory in what follows. For the time being, we will confine ourselves to the domain $(0, ±1, ±2, \dots)$ of positive and negative integers including zero, since any given rational number can, after all, be represented multiplicatively as the quotient of two integers.

As we noted above, the rational integers form a number ring~$R(1)$, since in their domain addition, \Pg{18} subtraction, and multiplication can be performed without restriction and uniquely.

Let us think of the integers as \emph{ordered by magnitude} in the usual way, and use the notations $a > b$ and $b < a$ in their ordinary sense to compare them by magnitude. By the \so{absolute value} of a number~$a$ we mean the number~$a$ itself or the number~$-a$, depending on whether $a$ is positive or negative; thus the absolute value of an arbitrary positive or negative number is always positive. The absolute value of~$a$ will be denoted by $|a|$. For example, $|-6| = 6$, $|7| = 7$. Let $|0| = 0$ as well.

If $a$ and $b$ are two arbitrary integers, of which only $b$ must be nonzero, we can divide $a$ by $b$ and get an integer quotient~$m$ and a remainder of the division~$c$. We can require this remainder either to be positive or negative but as small as possible in absolute value, or to have the smallest possible nonnegative value. For now, though, let us set aside any such special rule and require only that the absolute value of the remainder~$c$ be less than the absolute value of the divisor~$b$, which in general leaves two possibilities for $c$. So there is always an equation
\[
a = mb + c, \quad\text{where } |c| < |b|.
\]
For example, for $a = 212$, $b = 13$, we have
\[
212 = 16·13 + 4 = 17·13 - 9,
\]
and both remainders of the division, $c = 4$, $c' = -9$, are less than~$13$ in absolute value.

If for the remainder of the division we have $c = 0$, and hence $a = mb$, then $a$ is called a \so{multiple} of~$b$, and $b$ a \so{divisor} of~$a$. Only then is $\dfrac{a}{b} = m$ an integer. Only in this case can the division be carried out in the ring~$R(1)$ of integers. The following theorem holds:

If $a$ is divisible by~$b$ and $b$ is divisible by~$c$, then $a$ is divisible by~$c$. \Pg{19} For from the two relations $a = mb$, $b = nc$ we have, of course, $a = (mn)c$.

If a number~$\delta$ divides several numbers $a$,~$b$,~\dots~$c$, then $\delta$ is called a \so{common divisor} of $a$,~$b$,~\dots~$c$. Since along with $\delta$ the number $-\delta$ is also a common divisor of $a$ and $b$, we can and will consider only positive divisors from now on.

\begin{Examples}
Examples: \Item{1)} $24$ and $36$ have the common divisors $\delta = 1$, $2$, $3$, $4$, $6$, $12$ and no others.

\Item{2)} $30$, $45$, and $75$ have the common divisors $\delta = 1$, $3$, $5$,~$15$.

\Item{3)} $120$, $180$, and $300$ have the common divisors $\delta = 1$, $2$, $3$, $4$, $5$, $6$, $10$, $12$, $15$, $20$, $30$,~$60$.
\end{Examples}

The most important problem of this chapter is now the following:
\begin{Theorem}
We are to find all the common divisors~$\delta$ of an arbitrary number of given integers $a$,~$b$,~\dots~$c$.
\end{Theorem}

If $\delta$ is any common divisor of $a$,~$b$,~\dots~$c$, so that $a = a_{0}\delta$, $b = b_{0}\delta$,~\dots $c = c_{0}\delta$, then every number formed from $a$,~$b$,~\dots~$c$ by addition or subtraction, that is, every number
\[
ra + sb + \dots + tc = (ra_{0} + sb_{0} + \dots + tc_{0})\delta
\]
in the module $M(a, b, \dots c)$ determined by the basis $a$,~$b$,~\dots~$c$, is also divisible by~$\delta$. So we can also state our problem this way:
\begin{Theorem}
We are to find all the common divisors~$\delta$ of all the elements of a module $M(a, b, \dots c)$ determined by the integers $a$,~$b$,~\dots~$c$.
\end{Theorem}

Now every such module of integers $M(a, b, \dots c)$ determined by an arbitrary basis is equal to a \Example{17}single-generator module~$M(d)$. Indeed, if $d$ is the least positive number that occurs in $M(a, b, \dots c)$, I will prove that this module is equal to the single-generator module~$M(d)$, which consists of all and only the multiples of $d$. First, by the definition of a module, $M(a, b, \dots c)$ certainly contains all multiples of~$d$, since it contains that element itself. Second, this module cannot contain even a single element that is not a multiple of $d$ \Pg{20}; for if, for example, $a$ is not divisible by $d$, so that $a = md + d_{0}$, where $d_{0}$ may be taken to be positive and less than $d$, then $a$ cannot belong to the module $M(a, b, \dots c, d)$, since otherwise $d_{0} = a - md < d$ would have to belong to it too, whereas by assumption $d$ is the least positive number in the module. Thus we have the theorem:
\begin{Theorem}
Every module of integers $M(a, b, \dots c)$ is equal to a single-generator module~$M(d)$ whose generator is the least positive number that occurs in $M(a, b, \dots c)$.
\end{Theorem}

It follows that all the common divisors~$\delta$ of the numbers $a$,~$b$,~\dots~$c$ are exactly the common divisors of all the numbers $(0, ±d, ±2d, \dots)$ of the single-generator module~$M(d)$; but these are plainly just all the divisors of the one number~$d$, including that number itself. $d$~is therefore the \so{\Example{34}greatest common divisor} of those numbers. We can thus state the following \Example{26}fundamental theorem, which gives a complete solution to the problem posed above:
\begin{Theorem}
All the common divisors of any number of integers $a$,~$b$,~\dots~$c$ are exactly the divisors of the greatest among them; this greatest common divisor is the least positive number that occurs in the module $M(a, b, \dots c)$. We will denote the greatest common divisor~$d$ of the numbers $a$,~$b$,~\dots~$c$ simply by $d = (a, b, \dots c)$.
\end{Theorem}

For example,
\[
12 = (24, 36);\quad
15 = (30, 45, 75);\quad
60 = (120, 180, 300);
\]
from the examples given \aSeite{19} we can see that all the common divisors of, for example, $120$, $180$, and $300$ really do divide~$60$, their greatest common divisor, and in fact make up the full set of divisors of that greatest common divisor.

\Sect{2-2}{\S~2.}{Determination of the greatest common divisor. The least common multiple of several numbers.}{§ 2. Determination of the greatest common divisor. The least common multiple of several numbers.}

There is a simple procedure for finding the least positive number~$d$ occurring in a module $M(a, b, \dots c)$, that is, the greatest common \Pg{21} divisor of $a$,~$b$,~\dots~$c$. To prepare for this, let us just state the following theorem, which we will also use several times elsewhere in this section:
\begin{Theorem}
A module $M(a, b, \dots c)$ stays unchanged if an integer multiple of one basis element is subtracted from or added to another. Thus we have
\[
M(a, b, \dots c) = M(a', b, \dots c), \quad\text{if $a' = a - tb$}.
\]
\end{Theorem}

For $a' = a - tb$ belongs to the module $M(a, b, \dots c)$ and $a = a' + tb$ to the module $M(a', b, \dots c)$, so the numbers representable homogeneously and linearly by the basis $(a, b, \dots c)$ are clearly exactly those representable in the same way by the basis $(a', b, \dots c)$.

In particular, if $a = tb$ is a multiple of~$b$, then $M(a, b, \dots c) = M(a - tb, b, \dots c) = M(0, b, \dots c)$, and since the element~$0$ can obviously be left out of any basis, in this case we have
\[
M(a, b, \dots c) = M(b, \dots c).
\]
\begin{Theorem}
So in a module we can simply leave out any element of its basis that is a multiple of another basis element.
\end{Theorem}

Let us now take the basis elements $a$,~$b$, $c$,~\dots~$e$ of the module~$M$, which can all be assumed positive, and order them by magnitude so that $a < b < c < \dots < e$. We can first find a suitable multiple~$ta$ of $a$ such that the difference $b' = b - ta$ is nonnegative and less than $a$; in the module $M(a, b', c, \dots e)$, which by the last theorem is the same as the original module, let us order the elements $a$,~$b'$,~\dots\ by magnitude again, for which we need only interchange $b'$ and $a$. Let us go on like this, step by step; if at some point the difference is zero, we can simply leave it out. Since the least of the elements under consideration decreases at each step, this procedure cannot go on forever; so after a finite number of steps we must reach a system \Example{5}equivalent to the original module and consisting of a single element~$d$. This element is therefore the greatest common divisor of the numbers $a$,~$b$, $c$,~\dots~$e$. \Pg{22}

Applying this method to find the greatest common divisor $d = (a, b)$ of just \emph{two} positive integers leads to the time-honored \so{\Example{21}Euclidean algorithm} (\Name{Euclid's} Elements, Book~VII, Proposition~2). If, say, $a > b$, we form the following equations by successive division:
\[
\Tag{(1)}
\begin{alignedat}{2}
a &= mb &&+ c\\
b &= nc &&+ d\\
c &= pd &&+ e\\
\PadTo{c}{\vdots} & \\
f &= sg &&+ h\\
g &= th.
\end{alignedat}
\]
The numbers $a$,~$b$ and the positive integer remainders of the divisions $c$,~$d$,~\dots~$h$ then form a decreasing series of positive numbers that must come to an end, so that the remainder of the division is finally zero. The last \emph{positive} remainder of the division~$h$ is then the least number we set out to find in the module~$(a, b)$. Indeed, since $c = a - mb$, $d = b - nc$,~\dots $h = f - sg$ all belong to the module~$(a, b)$, we have
\[
M(a, b) = M(a, b, c) = \dots = M(a, b, c, \dots g, h) = M(h);
\]
the last relation follows because, starting from the last equation in the system~\Eq{(1)} and working backward, we can see in turn that $g$,~$f$,~\dots $c$,~$b$,~$a$ are multiples of~$h$.

If $d$ is the greatest common divisor of $a$,~$b$,~\dots~$c$, then, since it belongs to the module $M(a, b, \dots c)$, this number can be expressed as a homogeneous linear function of $a$,~$b$,~\dots~$c$ with integer coefficients; in the special case of the greatest common divisor of just two numbers, we can readily find these coefficients from the equations~\Eq{(1)} of the Euclidean algorithm. Thus we have the theorem:
\begin{Theorem}
If $d$ is the greatest common divisor of $a$,~$b$,~\dots~$c$, then we can always choose integers $m$,~$n$,~\dots~$r$ so that the relation
\[
ma + nb + \dots + rc = d
\]
\Pg{23} holds. Clearly, these multipliers can be chosen in infinitely many different ways.
\end{Theorem}

Since every multiple of~$d$ also belongs to the module~$M(d)$, \emph{every} number divisible by $d$ can be represented in this form. But \emph{only} multiples of~$d$ admit such a representation, since an equation of the form
\[
Ma + Nb + \dots + Rc = D
\]
holds if and only if $D$ belongs to the module $M(a, b, \dots c)$; and since this module is equal to the module~$M(d)$, $D$ must be a multiple of~$d$.

\begin{Examples}
\emph{Example:} Let us find the greatest common divisor of the numbers $1551$ and $984$. The Euclidean algorithm goes as follows:
\begin{align*}
1551 &= 1·984 + 567\\
984 &= 1·567 + 417\\
567 &= 1·417 + 150\\
417 &= 2·150 + 117\\
150 &= 1·117 + 33\\
117 &= 3·33 + 18\\
33 &= 1·18 + 15\\
18 &= 1·15 + 3\\
15 &= 5·3.
\end{align*}
Thus $(1551, 984) = 3$. We can, incidentally, get this result more quickly if we always choose the positive or negative remainders that are smallest in absolute value. We then get
\begin{align*}
1551 &= 2·984 - 417\\
984 &= 2·417 + 150\\
417 &= 3·150 - 33\\
150 &= 5·33 - 15\\
33 &= 2·15 + 3\\
15 &= 5·3.
\end{align*}
Following the last series of equations, for example, we can express the greatest common divisor~$3$ we found in the form $3 = 93·984 - 59·1551 = 91512 - 91509$ \Pg{24}, homogeneously and linearly in $984$ and $1551$, with coefficients $93$ and $-59$.
\end{Examples}

Of particular importance is the case in which the greatest common divisor of the numbers $a$,~$b$,~\dots~$c$ has the smallest possible value~$1$, so that the corresponding module $M(a, b, \dots c)$ consists of \emph{all} the integers. In that case we call these numbers \so{\Example{77}relatively prime} or \so{\Example{68}coprime}. Only in this case, then, can we choose integer multipliers $m$,~$n$,~\dots~$r$ so that
\[
\Tag{(2)}
ma + nb + \dots + rc = 1.
\]
For example, $(12, 15, 10) = 1$, and the equation $-12·12 + 9·15 + 1·10 = 1$ holds. Since every integer is a multiple of~$1$, we can in fact represent any integer as a homogeneous linear function of relatively prime numbers $a$,~$b$,~\dots~$c$ with integer coefficients.

If $(a, b, \dots c) = d$, so that the elements
\[
a = da_{0},\quad
b = db_{0},\ \dots\quad
c = dc_{0}
\]
are all multiples of $d$, then the complementary numbers $a_{0}$,~$b_{0}$~\dots~$c_{0}$ are relatively prime as a set. For if these numbers still had a common divisor~$d'$, then $dd'$ would be a common divisor of $a$,~$b$,~\dots~$c$, contrary to the assumption that $d$ is the greatest common divisor of these numbers.

We can now easily prove some important consequences of the theorems we have found about the greatest common divisor.
\begin{Theorem}
If $(a, b, \dots c) = d$ and $r$ is an integer relatively prime to $b$,~\dots~$c$ but otherwise entirely arbitrary, then we also have $(ra, b, \dots c) = d$.
\end{Theorem}

First, $\bar{d} = (ra, b, \dots c)$ is certainly a multiple of~$d$, since by hypothesis the numbers $ra$,~$b$,~\dots~$c$ all have $d$ as a divisor. But since $(r, b, \dots c) = 1$, we can, as in~\Eq{(2)}, choose a set of integers $\rho$,~$\beta$,~\dots~$\gamma$ so that
\[
\rho r + \beta b + \dots + \gamma c = 1,
\]
from which, by multiplying by~$a$, we get
\[
\rho (ra) + (\beta a) b + \dots + (\gamma a) c = a.
\]
\Pg{25} Substituting this value in $d = (a, b, \dots c)$ gives
\[
d = (\rho ra + (\beta a)b + \dots + (\gamma a)c, b, \dots c) = (\rho ra, b, \dots c),
\]
since by the theorem proved at the top of \Seite{21} we may leave out the multiples of $b$,~\dots~$c$ from the first term. Finally, since $\bar{d} = (ra, b, \dots c)$ must be a divisor of $(\rho ra, b, \dots c) = d$, while we saw earlier that this same number is a multiple of~$d$, we must indeed have $d = \bar{d}$, as was to be proved.

In particular, \emph{we always have $(ra, b) = (a, b)$ as long as $(r, b) = 1$}. So when we find the greatest common divisor of two integers, we can leave out any factor of one that is relatively prime to the other. For example, $(840, 256) = (3·5·7·8, 256) = (8, 256) = 8$, since $3$,~$5$,~$7$ are all coprime to $256$.

This main theorem has three immediate and important consequences:
\begin{Theorem}
\Item{I)} The product of two numbers $a$~and~$b$ relatively prime to $c$ is itself relatively prime to $c$.
\end{Theorem}

For by the last theorem, $(b, c) = (a, c) = 1$ always gives $(ab, c) = (a, c) = 1$. For example, from $(5, 6) = 1$, $(7, 6) = 1$, we get $(35, 6) = 1$.

\begin{Theorem}
\Item{II)} If $r$ is relatively prime to~$b$ but $ar$ is divisible by $b$, then $a$ must be divisible by $b$.
\end{Theorem}

For by hypothesis $(ar, b) = b$, and so by the theorem above $b = (ar, b) = (a, b)$. For example, if we assume that $48 = 3·16$ is divisible by $8$, then $8$ must divide $16$, since $(3, 8) = 1$.

If we apply theorem~\Iref{I)} repeatedly, we get:
\begin{Theorem}
\Item{III)} If, among the numbers
\[
a, b, c, d, \dots \quad\text{and}\quad a', b', c', d', \dots,
\]
each unprimed number is relatively prime to each primed number, then the products
\[
abcd\dots \quad\text{and}\quad a'b'c'd'\dots
\]
\Pg{26} are also relatively prime to one another.
\end{Theorem}

If in this theorem we take all the elements in each series of numbers to be equal, we get:
\begin{Theorem}
\Item{IV)} If $a$ and $a'$ are coprime and $m$~and~$m'$ are arbitrary positive integers, then the powers $a^{m}$~and~$a'^{m'}$ are always coprime as well.
\end{Theorem}
For example, $(3, 5) = 1$ gives $(3^{6}, 5^{4}) = 1$, or $(729, 625) = 1$.

We can draw one more interesting consequence from the last theorem:
\begin{Theorem}
\Item{V)} The \Ord{$m$}{th} root of an integer~$A$ can never be a fraction; so it is either itself an integer or irrational.
\end{Theorem}

For if $\sqrt[m]{A} = \dfrac{a}{b}$ were a fraction, we could take the numerator and denominator to be relatively prime; otherwise we could use the Euclidean algorithm to find $d = (a, b)$ and cancel it from the numerator and denominator. But the assumption $\sqrt[m]{A} = \dfrac{a}{b}$ would give $A = \dfrac{a^{m}}{b^{m}}$, so that $a^{m}$ would be divisible by $b^{m}$, even though by~\Iref{(IV)} $a^{m}$ must be relatively prime to $b^{m}$.

Closely connected with the question we have just considered about the common divisors of several numbers is the question we turn to now, that of their common multiples. A number~$\mu$ is called a \so{common multiple} of several numbers $a$,~$b$,~\dots~$c$ if it is divisible by each of them, that is, if
\[
\mu = \alpha a = \beta b = \dots = \gamma c.
\]
The domain of all common multiples of $a$,~$b$,~\dots~$c$ plainly forms a module $M(\mu, \mu', \dots)$; for if $\mu$~and~$\mu'$ are both divisible by each of the numbers $a$,~$b$,~\dots~$c$, then of course the same holds for their sum and their difference. But if~$m$ is the least positive number in this module, that is, the \so{least common multiple} of $a$,~$b$,~\dots~$c$, then the theorem proved at the top of \Seite{20} tells us that every other common multiple is a multiple of~$m$. So we have the theorem: \Pg{27}
\begin{Theorem}
However many numbers $a$,~$b$,~\dots~$c$ are given, their common multiples are exactly all the multiples of the least among them. We will denote this least common multiple by
\[
m = [a, b, \dots c].
\]
\end{Theorem}

So we need only find this least common multiple, and it is plainly enough to do so for the case of just two numbers $a$,~$b$. The following theorem settles this question completely:
\begin{Theorem}
If $d = (a, b)$ is the greatest common divisor of the numbers $a$,~$b$, then their least common multiple $m$ satisfies the equation
\[
m = \frac{ab}{(a, b)} \quad\text{or}\quad md = ab.
\]
\end{Theorem}

For let $a = a_{0}d$, $b = b_{0}d$, where $(a_{0}, b_{0}) = 1$. A number~$\mu$ is a common multiple of $a$~and~$b$ if and only if $\dfrac{\mu}{a_{0}d}$ and $\dfrac{\mu}{b_{0}d}$ are integers. First of all, then, $\mu$ must be a multiple of~$d$: $\mu = \mu_{0}d$, and the two quotients $\dfrac{\mu_{0}}{a_{0}}$ and $\dfrac{\mu_{0}}{b_{0}}$ must also be integers. But since $a_{0}$~and~$b_{0}$ are relatively prime, it follows from $\mu_{0} = ka_{0}$, by theorem~\Iref{II)} on \Seite{25}, that $k = lb_{0}$, hence $\mu_{0} = l(a_{0}b_{0})$, that is, $\mu = l(a_{0}b_{0}d) = l\dfrac{ab}{d}$. We get the \emph{least} common multiple by taking $l = 1$: $m = \dfrac{ab}{d}$.

For example, $(12, 15) = 3$, $[12, 15] = 60$, and indeed $60·3 = 12·15$.

In particular, if $a$~and~$b$ are relatively prime, so that $d = 1$, the least common multiple equals~$ab$. More generally, it is easy to see that the following theorem is true; we leave the simple proof to the reader:
\begin{Theorem}
If $a$,~$b$, $c$,~\dots~$d$ are an arbitrary collection of numbers, any two of which are relatively prime to one another, then their least common multiple is equal to their product.
\end{Theorem}

\Sect{2-3}{\Pg{28}\S~3.}{The prime numbers. The unique factorization of rational numbers into primes.}{§ 3. The prime numbers. The unique factorization of rational numbers into primes.}

The notion of divisibility lets us define the most important numbers in number theory, the so-called \so{prime numbers}:
\begin{Definition}
An integer~$p$ that has no divisor other than the obvious (improper) divisors $p$~and~$1$ is called a prime number. Every other integer, which therefore has at least one \emph{proper} divisor, is called a \so{composite number}.
\end{Definition}

It is clear that we can always decide in a finite number of trials whether a given number~$a$ is prime or not. For since a proper divisor of $a$ must be less than $a$, at most we need to try whether $a$ is divisible by any of the numbers $2$,~$3$,~\dots~$a - 1$. We need not even carry these trials beyond $\sqrt{a}$, or the next smaller integer if necessary. For if $d$ is a proper divisor of~$a$, so that $a = dd'$, we can assume here without loss of generality that $d \leqq d'$, since otherwise we could interchange $d$ and $d'$; but from $d \leqq d'$ it follows that $a = dd' \geqq d^{2}$, so indeed $d \leqq \sqrt{a}$. Thus if $a$ has no divisor between $1$~and~$\sqrt{a}$, including the latter if applicable, then $a$ is a prime. For example, to decide whether $131$ is a prime, we need only check whether~$131$ is divisible by $2$,~$3$,~\dots~$11$.

We can use this fact to devise a simple procedure for singling out all the primes from the sequence of all odd numbers (after all, the even numbers are all composite except for the prime~$2$). This is what is called the \emph{sieve of Eratosthenes} (276--194 BC). To decide which positive odd numbers are prime, write down all the odd numbers in order and cross out first, starting at $3^{2} = 9$, every third number, then, starting at $5^{2} = 25$, every fifth number, and so on; in general, starting from the square of the next number~$p$ not yet crossed out, cross out every \Ord{$p$}{th}~number, always counting the numbers already crossed out as you go. Once we have carried \Pg{29} this procedure through to a number~$b$, the numbers left uncrossed give all the primes below $b^{2}$ if we also add the one even prime~$2$ to them. Why this works is so simple that nothing more needs to be said about it.

This gives the $25$~primes in the first hundred:
\begin{gather*}
2,\ 3,\ 5,\ 7,\ 11,\ 13,\ 17,\ 19,\ 23,\ 29,\ 31,\ 37,\ 41,\ 43,\ 47,\ 53,\ 59,\ 61,\ 67,\\
71,\ 73,\ 79,\ 83,\ 89,\ 97;
\end{gather*}
in the second hundred we find $21$~primes:
\begin{gather*}
101,\ 103,\ 107,\ 109,\ 113,\ 127,\ 131,\ 137,\ 139,\ 149,\ 151,\ 157,\ 163,\ 167,\\
173,\ 179,\ 181,\ 191,\ 193,\ 197,\ 199.
\end{gather*}
Apart from the numbers $3$,~$5$,~$7$, there are plainly no \emph{three} neighboring primes, since one of any three consecutive odd numbers must always be divisible by three.

We do not know the law by which the primes, easy as they are to determine, follow one another. The series of all primes certainly has gaps as large as we please, if only we follow it far enough; for however large the given number $n$, not one of the $n - 1$ consecutive numbers
\[
n! + 2,\quad
n! + 3,\quad
n! + 4,\ \dots \quad
n! + n,
\]
where $n! = 1·2·3 \dots n$, is prime, since for each $i = 2$, $3$,~\dots~$n$ it is clear, for example, that $n! + i$ is divisible by $i$.

Certain curious facts have been observed about the prime numbers that we have not yet managed to prove with the means our science has at its disposal today, although they are almost certainly true. Let me mention just two such statements here:
\begin{Theorem}
Every even number can be represented as the sum of two primes.
\end{Theorem}

This theorem was first put forward by \Name{Goldbach}, then by \Name{Waring}, but was not proved. Checking the first even numbers, say up to~$1000$, even shows that the number of representations of~$2n$ in this form, apart from minor fluctuations, \Pg{30} increases steadily as $n$ grows, making it more probable that the theorem is true.

\begin{Theorem}
Every even number can be represented in infinitely many different ways as the difference of two prime numbers. In particular, then, however far we go in the sequence of all prime numbers, we must always find further pairs of primes, such as the pairs $(3, 5)$, $(11, 13)$, $(29, 31)$, $(71, 73)$, $(137, 139)$,~\dots, whose difference is two, that is, which differ by only two \Example{18}units.
\end{Theorem}

Of course, the farther we go in the sequence of all prime numbers, the less often we find such pairs of neighboring primes. Thus, for example, there are eight\Sic{6} such pairs in the first hundred and only seven in the second, as we can see from the table on \Seite{29}.

It is also particularly remarkable that even for several theorems about prime numbers and their distribution for which a general proof was finally found, there is still a most striking disparity between the simplicity and intelligibility of the theorems and the laborious route and difficult tools it took to derive them.

That \emph{the total number of primes cannot be finite} was proved long ago by \Name{Euclid} in the following wonderfully simple and ingenious way: suppose there were only a finite number of primes, $2$,~$3$, $5$,~\dots~$p$, so that $p$ was the largest prime in existence. Then the number
\[
m = 2·3·5 \dots p + 1
\]
leaves a remainder of~$1$ when divided by each individual prime $2$,~$3$,~\dots~$p$; since $m$ is therefore divisible by none of these primes, $m$ must either be a new prime itself or have nothing but new prime factors. Euclid's proof is also especially beautiful and valuable because it gives us at once a finite interval in which a new prime must lie; indeed, it follows directly from Euclid's proof:
\begin{Theorem}
If $p$ is any given prime, there must be at least \emph{one} new prime in the \Pg{31} interval from~$p + 1$ to $2·3·5 \dots p + 1$, inclusive.
\end{Theorem}

Let me mention here only that mathematicians have succeeded in their efforts to find much smaller intervals in place of these large ones. The most beautiful and simplest result along these lines is probably the following theorem due to \Name{Chebyshev}, though considerably more advanced tools are needed to prove it:
\begin{Theorem}
If $a$ is any real number greater than $3$.$5$, there is always at least one prime between the bounds $a$ and $2a - 2$.
\end{Theorem}

Thus, for example, there must be at least one prime between $4$~and~$6$, between $5$~and~$8$, between $6$~and~$10$, between $12$~and~$22$, and so on.

Since $2$ is the only even prime, Euclid's theorem that there are infinitely many primes tells us in particular that the series
\[
1,\ 3,\ 5,\ 7,\ 9,\ 11,\ \dots
\]
of all odd numbers contains infinitely many primes. If we split this series into two partial series by starting at $1$ and at~$3$ and skipping one number each time, we get the series
\[
1,\ 5,\ 9,\ 13,\ \dots \quad\text{and}\quad 3,\ 7,\ 11,\ 15,\ \dots
\]
of all those numbers that leave the least positive remainder $1$ or~$3$, respectively, when divided by $4$, that is, all numbers of the forms $4n + 1$ and~$4n + 3$. If in the same way we start at $1$,~$3$,~$5$, or~$7$ in the series of all odd numbers above and skip three\Sic{7} numbers of our series at a time, we get the four partial series
\[
1,\ 9,\ 17,\ \dots;\quad
3,\ 11,\ 19,\ \dots;\quad
5,\ 13,\ 21,\ \dots;\quad
7,\ 15,\ 23,\ \dots
\]
of numbers of the forms $8n + 1$, $8n + 3$, $8n + 5$, $8n + 7$. In the same way we can split the series of odd numbers into other partial series. It is natural now to ask whether each of these partial series, like the whole series of odd numbers, contains infinitely many primes, or whether this holds only for some of them. \Pg{32}

This leads us to ask under what conditions an \Example{6}arithmetic progression
\[
r,\ r + m,\ r + 2m,\ \dots
\]
contains infinitely many primes. The following theorem, first proved rigorously by \Name{Dirichlet}, settles the question completely:
\begin{Theorem}
All and only the arithmetic progressions $r + km$ whose initial term~$r$ and common difference~$m$ are relatively prime contain infinitely many primes.
\end{Theorem}

It is immediately clear that this certainly cannot happen when $(r, m) = d > 1$, since every number in the arithmetic progression is then divisible by $d$. But to give the difficult proof of the positive assertion in the case $(r, m) = 1$, \Name{Dirichlet} had to use the tools of higher analysis; his aim is to show that if $p_{1}$,~$p_{2}$, $p_{3}$,~\dots\ are all the primes in the arithmetic progression under study, the sum of the series
\[
\frac{1}{p_{1}} + \frac{1}{p_{2}} + \frac{1}{p_{3}} + \dots
\]
grows without bound, from which it follows that this series certainly has infinitely many terms.

But the most important property of the primes is that they are, as it were, the elements from which every integer can be put together multiplicatively in a unique way. To begin with, it is easy to see that every positive integer~$a$ can indeed be decomposed into primes (for negative numbers, of course, the only extra step is multiplication by~$-1$): either $a$ is a prime, and that already proves what we wanted; or else $a$ has at least one proper divisor~$d$, that is, $a = dd'$, and then the original problem has been reduced to a different one, that of decomposing the numbers $d$ and~$d'$, both smaller than $a$. If we do the same with $d$ and~$d'$ and so on, then, since at each step each of the numbers involved is made smaller, we must eventually arrive at a decomposition of~$a$ entirely into primes; for every composite integer, then, a decomposition entirely into primes can be found in a finite number of \Pg{33} trials. But it would be quite conceivable that for the very same number~$a$ one could, in another way, get a decomposition into entirely different primes; in fact this does not happen in the field of rational numbers, but it does in other fields.

The fundamental proof that factorization in~$K(1)$ is unique is easy to give with the help of the following two theorems:
\begin{Theorem}
A prime~$p$ either divides an arbitrary integer~$a$ or is relatively prime to it.
\end{Theorem}

Indeed, the greatest common divisor $d = (p, a)$ is a divisor of the prime~$p$, so we must have either $d = p$ or $d = 1$. In the first case $p$ divides $a$; in the second it is relatively prime to $a$.

\begin{Theorem}
A product is divisible by a prime~$p$ if and only if that prime divides at least one of the factors.
\end{Theorem}

For if $p$ divided none of the numbers $a$,~$b$,~\dots~$c$, so that by the last theorem $(a, p) = (b, p) = \dots = (c, p) = 1$, then by theorem~\Iref{III)} on \Seite{25} we would have $(a·b \dots c, p) = 1$, contrary to the assumption that $a·b \dots c$ is divisible by $p$.

We now show that a positive integer~$a$ cannot be represented as a product of primes in two different ways (apart from inserting factors of one). For if two different products of primes were ever equal, so that we had a relation
\[
pp' \dots p^{(k)} = qq' \dots q^{(l)},
\]
in which the primes~$p$ and the primes~$q$ did not match throughout, we could obviously assume that no factor~$p$ was equal to any factor~$q$; after all, any equal primes could be canceled on both sides, leaving by hypothesis at least one factor~$p$ on at least one side, say the left. Since $p$ would then divide the product left on the right, by the theorem just proved there would have to be at least one number~$q$ left on the right that was divisible by $p$; and since that number, being itself a prime, could have no \Pg{34} proper divisor, it would have to be identical to $p$. But this conclusion contradicts the hypothesis that all matching primes had already been removed from both sides at the outset; the assumption that at least one factor was left on one side must therefore have been false. If we remember, too, that equal primes in the decomposition of a composite number can be grouped together, we have the following theorem, \emph{fundamental to the whole of multiplicative number theory}:
\begin{Theorem}
\textit{Fundamental theorem:} Every positive integer~$m$ can always be written in one and only one way as a product of prime powers, that is, in the form
\[
m = p^{a} q^{b} \dots r^{c}.
\]
\end{Theorem}

Here the exponents $a$,~$b$,~\dots~$c$ are restricted to positive integer values, except in the trivial case $m = 1$. Since every negative number comes from a positive one by multiplication by~$-1$, and every fraction can be represented uniquely as the quotient of two relatively prime integers, each of which can be factored into primes, the fundamental theorem just proved still holds \emph{for every positive or negative rational number} as soon as we allow the exponents $a$,~$b$,~\dots~$c$ to take negative integer values as well and allow~$-1$ to be included if needed. For example:
\[
1400 = 2^{3}5^{2}7, \quad
-\frac{189}{220} = (-1)·2^{-2}3^{3}5^{-1}7 · 11^{-1}.
\]

If we use the fact that every integer can be represented uniquely as a product of prime powers, the theorems proved in the previous section about the greatest common divisor and the least common multiple of several numbers follow with the utmost simplicity. Here we will prove only two more theorems about the divisors of a number.

\begin{Theorem}
If $m = p^{a}q^{b} \dots r^{c}$ is the factorization of an arbitrary positive integer~$m$ into primes, then the number of all the divisors of~$m$ (including $1$~and~$m$) is \Pg{35}
\[
(a + 1)(b + 1) \dots (c + 1).
\]
\end{Theorem}

For if $\delta$ is to be a divisor of $m$, then $\dfrac{m}{\delta}$ must be an integer; that is, $\delta$ cannot contain any prime divisor of~$m$ to a higher power than $m$ itself does. Thus $\delta$ must always have the form
\[
\delta = p^{\alpha} q^{\beta} \dots r^{\gamma} \qquad
\begin{Conditions}
\left(
\begin{aligned}
\alpha &= 0,\ 1,\ \dots\ a\\
\beta  &= 0,\ 1,\ \dots\ b\\
\PadTo{\beta}{\vdots} \\
\gamma &= 0,\ 1,\ \dots\ c
\end{aligned}
\right)
\end{Conditions}.
\]
But the number of all these divisors is indeed
\[
(a + 1)(b + 1) \dots (c + 1).
\]
For example, $1080 = 2^{3}·3^{3}·5$ has exactly $32 = 4·4·2$ distinct divisors.

The sum $S_{d}(m)$ of all the divisors of~$m$ is easy to find as well. A simple argument gives
\begin{align*}
S_{d}(m)
  &= \sum \delta
   = \sum_{\alpha=0}^{a} \sum_{\beta=0}^{b} \dots \sum_{\gamma=0}^{c} (p^{\alpha}q^{\beta} \dots r^{\gamma})\\
  &= (1 + p + p^{2} + \dots + p^{a})
    (1 + q + \dots + q^{b}) \dots
    (1 + r + \dots + r^{c})\\
  &= \frac{p^{a+1} - 1}{p - 1}
   · \frac{q^{b+1} - 1}{q - 1} \dots
     \frac{r^{c+1} - 1}{r - 1}.
\end{align*}

We have thus found:
\begin{Theorem}
If $m = p^{a}q^{b} \dots r^{c}$ is the factorization of an arbitrary positive integer~$m$ into primes, then the sum of all the divisors of~$m$ is
\[
S_{d}(m)
  = \frac{p^{a+1} - 1}{p - 1}
  · \frac{q^{b+1} - 1}{q - 1} \dots
    \frac{r^{c+1} - 1}{r - 1}.
\]
\end{Theorem}

For example, for $1080 = 2^{3}·3^{3}·5$ we have
\[
S_{d}(1080)
  = \frac{2^{4} - 1}{1}
  · \frac{3^{4} - 1}{2}
  · \frac{5^{2} - 1}{4}
  = 15·40·6 = 3600.
\]

In much the same way we can very easily calculate the sum of the powers of all the divisors of a given number, no matter how high a power we take.

\setcounter{footnote}{0}\PaperStart{5}{Chapter Three. The relations of all rational numbers to a base number g. The g-adic representation of rational numbers.}
\PartTitle{\Pg{36}Chapter Three.}{The relations of all rational numbers to a base number~$g$. The $g$-adic representation of rational numbers.}
\Sect{3-1}{\S~1.}{Rational numbers integral and fractional modulo~$g$.}{§ 1. Rational numbers integral and fractional modulo g.}

Now that we have learned in the previous chapter the main theorems on the multiplicative decomposition of rational numbers, we will look more closely at the relations between all rational numbers and an arbitrary but fixed positive integer $g > 1$, called the \so{base number} or the \so{modulus}.\footnote {This sense of the word, in which it denotes a particular \emph{number}, must be distinguished from the other one, introduced in Chapter I, §~3, where a module was understood to be a particular \emph{number domain}; the two senses have nothing to do with one another.} By analogy with the distinction we made earlier between integers and fractions, we again divide the rational numbers into those integral and those fractional modulo~$g$, but this time we define them quite differently:
\begin{Definition}
A rational number $A = \dfrac{m}{n}$, which from now on we always take to be given in \Example{64}reduced form (that is, after canceling any common divisors in the numerator and denominator), is called \so{\Example{54}integral modulo~$g$} or \so{integral \Example{27}for the domain of~$g$} if its denominator~$n$ is relatively prime to $g$, and so has not a single prime divisor in common with~$g$. Of course, we count zero as integral modulo~$g$ as well. Every \Pg{37} other number~$A$, whose denominator thus contains at least one of the prime divisors of $g$, is called a number \so{fractional modulo~$g$}.
\end{Definition}

If in particular the base number~$g$ is a prime~$p$ or a prime power~$p^{k}$, then the reduced fractions integral modulo~$g$ are all and only those whose denominators do not contain $p$.

In defining numbers integral and fractional modulo~$g$, then, we disregard all prime divisors of the denominator except those that occur in $g$. To distinguish them, we will also call the ordinary integers considered up to now, $0$,~$±1$,~$±2$,~\dots, \so{absolutely integral}.

In this chapter, lowercase Latin letters will denote absolutely integral numbers, and uppercase Latin letters will denote numbers that are integral or fractional modulo~$g$. By an integer without qualification we will now always mean a number $A = \dfrac{m}{n}$ integral modulo~$g$. All absolutely integral numbers are of course integral for \emph{every} modulus~$g$, but for the domain of $g$ we have in addition all the infinitely many fractions $A = \dfrac{m}{n}$ for which $(n, g) = 1$.

For example, the two numbers $\dfrac{7}{5}$ and $-\dfrac{12}{17}$ are integral modulo~$12$, since their denominators are divisible by neither $2$ nor $3$.

\begin{Theorem}
All numbers integral modulo~$g$, like all absolute integers, form a number ring: adding, subtracting, or multiplying its elements gives elements of the same ring again.
\end{Theorem}

Indeed, if $A = \dfrac{m}{n}$ and $A' = \dfrac{m'}{n'}$ are integral modulo~$g$, the same is true of $A + A'$, $A - A'$, and~$AA'$. For the denominators of the fractions (which may not yet be reduced)
\[
\frac{m}{n} ± \frac{m'}{n'} = \frac{mn' ± nm' }{ nn'} \quad\text{and}\quad
\frac{m}{n}·\frac{m'}{n'} = \frac{mm'}{nn'}
\]
are relatively prime to $g$ if this is true of $n$~and~$n'$, and all the more so are the denominators of the reduced fractions we get from them. \Pg{38}

For example, the numbers
\[
\frac{7}{5} + \frac{12}{17} = \frac{179}{85}, \quad
\frac{7}{5} - \frac{12}{17} = \frac{59}{85} \quad\text{and}\quad
\frac{7}{5} · \frac{12}{17} = \frac{84}{85}
\]
are integral modulo~$12$, since this holds for $\dfrac{7}{5}$ and $\dfrac{12}{17}$.

\begin{Theorem}
Every number fractional modulo~$g$ can be represented as the quotient of two numbers integral modulo~$g$, and in fact we can always arrange it (if we forgo reduced representation) so that the denominator is precisely a power of the base number~$g$.
\end{Theorem}

To see this, write any fraction~$A$ in the form $A = \dfrac{m}{\gamma·n}$, where $\gamma$ is the product of all those prime factors of the denominator that also occur in $g$, so that $n$ is relatively prime to $g$. Let $g^{\nu}$ be the lowest power of~$g$ divisible by $\gamma$, and let $g^{\nu} = \gamma·\gamma'$. Since we can now write~$A$ in the form
\[
\Tag{(1)}
A = \frac{\;\dfrac{m\gamma'}{n}\;}{g^{\nu}}
  = \frac{G}{g^{\nu}},
\]
where $G = \dfrac{m\gamma'}{n}$ is integral modulo~$g$, our assertion is proved. We will call the form~\Eq{(1)}, in which every number~$A$ fractional modulo~$g$ can be written, the \so{normalized representation of~$A$}.

For example, the normalized representation of $\dfrac{4}{9}$ modulo~$6$ is~$\dfrac{16}{6^{2}}$.

\begin{Definition}
Definition: A number $E = \dfrac{m}{n}$ that is itself integral modulo~$g$ and whose reciprocal $\dfrac{1}{E} = \dfrac{n}{m}$ is also integral modulo~$g$ will be called a \so{unit for the domain of~$g$}.
\end{Definition}

This corresponds exactly to the definition of the absolute units~$±1$: they and only they, after all, are \Pg{39} absolutely integral together with their reciprocals. A reduced fraction is therefore obviously a unit modulo~$g$ if and only if both its numerator and its denominator are relatively prime to $g$. For a prime $g = p$ as base number, then, the units modulo~$p$ are all and only the reduced fractions whose numerators and denominators do not contain~$p$.

\begin{Theorem}
All the units modulo~$g$ form a number ray or a number group, since the product and the quotient of two units are plainly units again.
\end{Theorem}

For example, for the modulus~$12$ the numbers $\dfrac{5}{7}$ and $\dfrac{55}{49}$ are units, since each of the four numbers $5$,~$7$, $55$,~$49$ is coprime to $12$. So their product $\dfrac{275}{343}$ and their quotient $\dfrac{7}{11}$ must also be units for the domain of~$12$; indeed, none of these numerators or denominators has $2$ or $3$ as a factor either. On the other hand, $\dfrac{10}{7}$, for example, is integral modulo~$12$ but is not a unit, since the numerator shares the prime factor~$2$ with $12$, so its reciprocal $\dfrac{7}{10}$ is fractional modulo~$12$.

\begin{Definition}
Definition: Of two numbers $A$~and~$B$ integral modulo~$g$, we say that $A$ is \so{divisible modulo~$g$} by $B$ if the quotient $G = \dfrac{A}{B}$ is integral modulo~$g$, that is, if $A = B·G$, where $G$ is integral modulo~$g$. In that case we also call $A$ a \so{multiple of~$B$ for the domain of~$g$}.
\end{Definition}

We will look in particular at when a number $A = \dfrac{m}{n}$ integral modulo~$g$ is divisible by a power~$g^{\nu}$ of the modulus. For $\dfrac{m}{ng^{\nu}}$ to be integral modulo~$g$, given that $(n, g) = 1$, $m$ must be divisible by $g^{\nu}$. Hence:
\begin{Theorem}
A number $A = \dfrac{m}{n}$ integral modulo~$g$ is divisible by $g^{\nu}$ if and only if its numerator~$m$ is a multiple of $g^{\nu}$. Moreover, it is clear that every number~$A$ integral modulo~$g$ is divisible modulo~$g$ by every unit~$E$.
\end{Theorem}

\Pg{40} For if $A$ is integral, so is $\dfrac{A}{E} = A·\dfrac{1}{E}$, since $\dfrac{1}{E}$ is integral.

For example, $\dfrac{4}{7}$ is divisible by $\dfrac{2}{5}$ modulo~$12$, but not by~$\dfrac{3}{5}$, since $\dfrac{4}{7} : \dfrac{3}{5} = \dfrac{20}{21}$ is fractional modulo~$12$, its denominator~$21$ having the prime divisor~$3$ in common with $12$; $\dfrac{4}{7} = \dfrac{2}{5}·\dfrac{10}{7}$ is a multiple modulo~$12$ of~$\dfrac{2}{5}$. By contrast, $\dfrac{11}{7}$ is not divisible by $\dfrac{2}{5}$ modulo~$12$, but it is divisible by~$\dfrac{1}{5}$, since $\dfrac{1}{5}$ is a unit modulo~$12$.

\Sect{3-2}{\S~2.}{Division of the numbers integral modulo~$g$ into congruence classes, and arithmetic with these classes.}{§ 2. Division of the numbers integral modulo g into congruence classes, and arithmetic with these classes.}

We will now divide the numbers integral modulo~$g$ into classes for this very modulus, the so-called \so{\Example{46}congruence classes}, by \emph{putting into one and the same class all and only the integers that differ from one another additively by a multiple of $g$}. Thus the multiples of~$g$ themselves all belong to the same class~$C_{0}$, the so-called \so{zero class}; likewise all numbers of the form $gN + 1$ fall into the same class~$C_{1}$, which we will call the \so{class of one}, and in general we have:
\begin{Theorem}
One and the same class~$C_{A}$ contains all and only the numbers of the form~$gN + A$, where $A$ denotes any number in this class and $N$ runs through all numbers integral modulo~$g$.
\end{Theorem}

Let us now lay down the following:
\begin{Definition}
Definition: Any two numbers $A$~and~$A'$ in the same class are said to be \so{congruent for the modulus~$g$}, for which we write:
\[
\Tag{(1)}
A' \equiv A\ (\mod.~g)\quad
\text{(read: $A'$ is congruent to $A$ modulo~$g$).}
\]
\end{Definition}

This congruence, then, simply stands for an equation
\[
\Tag{(1^{a})}
A' = A + Ng,
\]
\Pg{41} in which $N$ is integral modulo~$g$; or, what comes to the same thing, it says that the difference $A' - A$ is divisible by $g$.

For example,
\[
7 \equiv 31 \ (\mod.~12),
\]
since $31 - 7 = 24$ is divisible by $12$, so that $7 = 31 + (-2)·12$ lies in the same class as $31$. We likewise have
\[
  9 \equiv  23 \ (\mod.~7);\quad
-11 \equiv   7 \ (\mod.~9);\quad
-13 \equiv -25 \ (\mod.~6).
\]
But for the numbers $\dfrac{7}{5}$ and $\dfrac{169}{35}$, which are integral modulo~$12$, we also have the congruence
\[
\frac{7}{5} \equiv \frac{169}{35} \ (\mod.~12),
\]
because their difference $\dfrac{169}{35} - \dfrac{7}{5} = \dfrac{24}{7} = 12·\dfrac{2}{7}$ is a multiple of the modulus~$12$. We also have, for example,
\[
\frac{1}{7} \equiv -2 \ (\mod.~5); \quad
\frac{2}{3} \equiv \frac{12}{13} \ (\mod.~10),
\]
since $\dfrac{1}{7} + 2 = \dfrac{15}{7}$ is divisible by~$5$ and $\dfrac{2}{3} - \dfrac{12}{13} =-\dfrac{10}{39}$ by $10$.

\begin{Theorem}
Any number congruent to a unit is itself a unit. Thus a class~$C_{A}$ that contains even one unit consists entirely of units. Such a class will be called \so{a unit class}.
\end{Theorem}

Indeed, if $A = \dfrac{m}{n}$ is a unit, the same is true of every number congruent to $A$,
\[
A' = A + Ng = \frac{m}{n} + g·\frac{m'}{n'} = \frac{mn' + gm'n}{nn'};
\]
for by hypothesis $(m, g) = (n, g) = (n', g) = 1$, so we have both $(nn', g) = 1$ and $(mn' + g·m'n, g) = (mn', g) = 1$, as was to be proved.

If we restrict ourselves for the moment to the domain of the \emph{absolute} integers $(0, ±1, ±2, \dots)$, then by our definition two such integers \Pg{42} $a$~and~$a'$ are plainly congruent modulo~$g$ if and only if $a' = a + gn$, where $n$ is an absolute integer. Since every absolute integer~$a$ can be written in one and only one way in the form
\[
a = a_{0} + gn
\]
with $a_{0}$ one of the numbers $0$,~$1$, $2$,~\dots~$g - 1$, it follows that every absolute integer is congruent to one and only one of these $g$ numbers. Thus, modulo~$g$, the absolute integers fall into exactly $g$ classes, incongruent to one another. We will now use the uniquely determined least nonnegative remainders of their elements to label them:
\[
\Tag{(2)}
C_{0},\ C_{1},\ C_{2},\ \dots\ C_{g-1}.
\]

But it is easy to see that all numbers $A = \dfrac{m}{n}$ \emph{integral modulo~$g$} also fall entirely into these $g$~classes, so that \emph{every such number~$A$ is congruent modulo~$g$ to one and only one number in the series $0$,~$1$, $2$,~\dots~$g - 1$}. For by hypothesis $(n, g) = 1$, and so, by the result at the top of \Seite{24}, the module $M(n, g)$ contains all absolute integers and thus certainly the numerator~$m$ of~$A$ as well. We can therefore choose two multipliers $\bar{a}_{0}$~and~$m_{0}$ that are absolute integers so that
\[
m = n\bar{a}_{0} + gm_{0},
\]
and hence
\[
\Tag{(3)}
A = \frac{m}{n} = \bar{a}_{0} + g \frac{m_{0}}{n} = \bar{a}_{0} + gN,
\]
where $N = \dfrac{m_{0}}{n}$ is again a number integral modulo~$g$. Thus we have the congruence
\[
\Tag{(3^{a})}
A \equiv \bar{a}_{0} \ (\mod.~g);
\]
that is, every number~$A$ integral modulo~$g$ is certainly congruent modulo~$g$ to some absolute integer~$\bar{a}_{0}$, and at the same time to all and only the absolute integers $\bar{a}_{0} + gn$ of the number class \Pg{43} to which $\bar{a}_{0}$ belongs. If $a_{0}$ is the least nonnegative of these numbers, then we also have
\[
\Tag{(3^{b})}
A \equiv a_{0} \ (\mod.~g), \quad\text{\dh}\quad A = a_{0} + N'g,
\]
where $a_{0}$ belongs to the series $0$,~$1$, $2$,~\dots~$g - 1$. This least integer~$a_{0}$ to which $A$ is congruent is uniquely determined, since the numbers $0$,~$1$,~\dots~$g - 1$ are of course incongruent modulo~$g$; this completes the proof of our assertion.

So we have, for example, as a little calculation shows, the congruences
\begin{alignat*}{2}
\frac{2}{3} &\equiv 4 \ (\mod.~10), \quad&-\frac{1}{3} &\equiv 3 \ (\mod.~10). \\
\frac{3}{8} &\equiv 1 \ (\mod.~5),       &-\frac{1}{8} &\equiv 3 \ (\mod.~5).
\end{alignat*}

It follows at once from what we have just proved that, instead of using the least nonnegative absolute integers in the classes $C_{0}$, $C_{1}$,~\dots\ $C_{g-1}$, we can characterize the classes completely by taking any one of their elements integral modulo~$g$ from each, say $r_{0}$, $r_{1}$,~\dots\ $r_{g-1}$. These too then form a complete system of numbers incongruent modulo~$g$, or a \so{complete \Example{69}residue system modulo~$g$}; that is, every number integral modulo~$g$ is congruent to one and only one of these numbers.

For example, with the modulus $g = 10$, not only do the numbers $(0, 1, 2, \dots 9)$ form a complete residue system, but so, just as well, do the numbers
\[
\left(20, 11, 2, -\frac{1}{3}, 4, 75, \frac{12}{7}, -3, -\frac{2}{11}, 99\right),
\]
since they are congruent modulo~$10$ to the numbers $(0, 1, 2, \dots 9)$ in that order.

Working with congruences is almost as easy as working with equations. Here too, in fact, the following theorems hold:
\begin{Theorem}
Congruent quantities added to, subtracted from, or multiplied by congruent quantities give congruent quantities.
\end{Theorem}

\Pg{44} Indeed, if
\[
A' \equiv A \quad\text{and}\quad
B' \equiv B \quad\text{for the same modulus~$g$},
\]
so that the differences $A' - A$ and $B' - B$ are both divisible by $g$, then the three differences
\[
\Tag{(4)}
\hspace*{-2em}
\begin{gathered}[t]
(A' ± B') - (A ± B) = (A' - A) ± (B' - B)\\
A'B' - AB = A'(B' - B) + B(A' - A)
\end{gathered}
\]
are also multiples of $g$; that is, for the modulus~$g$ we do indeed have the congruences
\[
A' ± B' \equiv A ± B,\quad
A'B' \equiv AB, \ (\mod.~g),
\]
as was to be proved. As for quotients, however, when dividing congruent quantities by congruent quantities we can be sure of getting congruent quantities again only if the divisors are \emph{units} modulo~$g$. For if modulo~$g$ we have $A' \equiv A$ and $B' \equiv B$, with~$B$, and hence the congruent number~$B'$, a unit, then we do indeed get
\[
\Tag{(5)}
\frac{A'}{B'} \equiv \frac{A}{B} \ (\mod.~g),
\]
since the difference
\[
\Tag{(5^{a})}
\frac{A'}{B'} - \frac{A}{B} = \frac{A'B - AB'}{BB'}
  = \frac{1}{B'} (A' - A) - \frac{A}{BB'} (B' - B)
\]
is clearly a multiple of $g$: by hypothesis, $\dfrac{1}{B'}$ and $\dfrac{A}{BB'}$ are, of course, integral modulo~$g$.

For example, by adding, subtracting, and multiplying, we get from the congruences $\dfrac{2}{3} \equiv 34$ and $-2 \equiv 8$ modulo~$10$:
\[
-\frac{4}{3} \equiv 42,\quad
 \frac{8}{3} \equiv 26,\quad
-\frac{4}{3} \equiv 272 \ (\mod.~10).
\]
But the quotients $\dfrac{\dfrac{2}{3}}{\;-2\;} = -\dfrac{1}{3}$ and $\dfrac{34}{8} = \dfrac{17}{4}$, of which the second is fractional modulo~$10$ while the first is integral, are of course not congruent. On the other hand, from \Pg{45}
\[
\frac{2}{3} \equiv 34 \quad\text{and}\quad
-1 \equiv 9 \ (\mod.~10),
\]
where $-1$, and hence $9$, are units, it follows that the quotients $-\dfrac{2}{3}$ and~$\dfrac{34}{9}$ are congruent.

If $A$ runs through all the numbers in an arbitrary but fixed class~$C_{A}$ and $B$ through all the numbers in another fixed congruence class~$C_{B}$, then by the theorem we have just proved, the sums $A + B$, doubly infinite in number, are all congruent to one another modulo~$g$. So all these sums belong to one and the same class~$C_{s}$, which we will also denote by $C_{A+B}$. Conversely, every element~$S$ of the class~$C_{s}$ can also be represented as the sum of one number~$\bar{A}$ from~$C_{A}$ and one number~$\bar{B}$ from~$C_{B}$. For if $A_{0}$ is any element of~$C_{A}$ and $B_{0}$ any element of~$C_{B}$, then by the definition of $C_{A+B} = C_{s}$ we have
\[
S \equiv A_{0} + B_{0}, \quad\text{hence}\quad
S = A_{0} + B_{0} + Ng = (A_{0} + Ng) + B_{0} = \bar{A} + \bar{B},
\]
if, for example, we take $\bar{A} = A_{0} + Ng$, $\bar{B} = B_{0}$; thus $S$ has been represented in the required way. In exactly the same way it follows that all the differences $A - B$, and likewise all the products~$AB$, are congruent to one another modulo~$g$ and so likewise all belong to a class~$C_{A-B}$ and a class~$C_{AB}$, respectively, every element of which can also be represented as a difference or a product, as the case may be, of one number from $C_{A}$ and one from~$C_{B}$.

I now consider these $g$~classes $C_{0}$, $C_{1}$,~\dots~$C_{g-1}$ themselves as the elements of a \emph{domain} $R(C_{0}, C_{1}, \dots C_{g-1})$ and define two operations of combination for them, which I will again call \so{addition} and \so{multiplication}:
\begin{Definition}
\Item{1)} By the sum $C_{a} + C_{b}$ of two classes $C_{a}$~and~$C_{b}$ I mean the uniquely determined class formed by all the sums $A + B$ of one number~$A$ from~$C_{a}$ and one number~$B$ from~$C_{b}$.

\Item{2)} By the product $C_{a}C_{b}$ of two classes $C_{a}$~and~$C_{b}$ I mean the uniquely determined class formed by all the products~$AB$ of one number~$A$ from~$C_{a}$ and one number~$B$ from~$C_{b}$.
\end{Definition}

\Pg{46} These definitions give the following important theorem at once:
\begin{Theorem}
If the \Example{40}index of a class denotes any one of its elements, we have
\[
C_{A} + C_{B} = C_{A+B}, \quad
C_{A}C_{B} = C_{AB};
\]
the operations of addition and multiplication thus defined for the domain of all congruence classes modulo~$g$ can be carried out within this domain without restriction and with unique results, and satisfy the six fundamental laws \Iref{I)}--\Iref{VI)} in Chapter I, §~1.
\end{Theorem}

The first assertions of this theorem follow directly from the definitions we have given and the remarks that preceded them; but these also show that the fundamental laws \Iref{I)}--\Iref{VI)} hold, since the integers that determine those classes satisfy the very same laws. Let us emphasize just one more point: when we denote classes by using any of their elements as indices, \emph{every equation between classes can be replaced by the corresponding congruence between their indices, and conversely}; this follows from the relation $C_{A} = C_{A+Ng}$, which then holds in general, together with the definitions adopted for addition and multiplication. In particular, the fact that the sixth fundamental law holds for class addition gives us:
\begin{Theorem}
The congruence
\[
A + X \equiv B \ (\mod.~g)
\]
always has a solution $X \equiv B - A$ (and hence also infinitely many solutions congruent modulo~$g$).
\end{Theorem}

The seventh fundamental law of unrestricted and unique division (except for division by the zero element), on the other hand, does not always hold. For by \Eq{(5)} on \Seite{44}, the equation
\[
C_{A}C_{X} = C_{B},
\]
or equivalently the congruence $AX \equiv B \ (\mod.~g)$, is guaranteed to have, for every $C_{B}$, a solution $X \equiv \dfrac{B}{A} \ (\mod.~g)$ or $C_{X} = C_{B}·\dfrac{1}{C_{A}}$ only if $A$ is a unit modulo~$g$, that is, if $C_{A}$ is a unit class. \Pg{47}

\begin{Theorem}
Thus the equation $C_{A}C_{X} = C_{B}$ is guaranteed to have a uniquely determined solution $C_{X} = \dfrac{C_{B}}{C_{A}}$ for every~$C_{B}$, and hence the congruence $AX \equiv B \ (\mod.~g)$ a solution $X \equiv \dfrac{B}{A}$, only when $A$ is a unit, that is, when $C_{A}$ is a unit class.
\end{Theorem}

Accordingly, we will take class quotients to be defined only when their denominators are unit classes.

It is easy to see that if the modulus is a prime~$p$, all classes with the sole exception of the zero class are unit classes; for the denominator of a number fractional modulo~$p$ is necessarily divisible by $p$, that is, every absolutely integral number not divisible by $p$, for example any of the numbers $1$,~$2$,~\dots~$p - 1$, is a unit modulo~$p$. In this case, then, division by every class except the zero class is allowed.

But if $g$ is a composite number, say $g = g_{1}·g_{2}$, then, for example, the two numbers $g_{1}$ and $g_{2}$ in the series $1$,~$2$,~\dots~$g - 1$ are not units, since $\dfrac{1}{g_{1}}$ and $\dfrac{1}{g_{2}}$ are fractional modulo~$g$. So in this case there are certainly classes other than the zero class that are not unit classes. If we recall the definitions of a field and a ring, we can therefore see that the following theorem is true:
\begin{Theorem}
If the modulus $g = p$ is a prime, then with the given definitions of addition and multiplication, the domain $R(C_{0}, C_{1}, \dots C_{p-1})$ of all congruence classes forms a field, since division in it can be carried out without restriction and with unique results, except for division by the zero class. Hence, in particular, the product of two numbers integral modulo~$p$ is congruent to zero for this modulus if and only if at least one of the factors is already congruent to zero.

If, on the other hand, the modulus~$g$ is a composite number, the domain of all congruence classes forms only a ring, not a field as well. Only by unit classes can we then divide without restriction and with unique results. With a composite number as modulus, it is quite possible for a \Pg{48} product $g_{1}g_{2}$ of factors neither of which is divisible by $g$ to be congruent to zero.

In both cases the zero class is the zero element and the class of one is the identity element.

For arbitrary $g$, all the unit classes form a group or a ray under the multiplication we have defined.
\end{Theorem}

The last assertion follows because the product and the quotient of two units are again units.

This is the first time we have come across fields, rings, and groups with only a \emph{finite} number of elements.

\begin{Examples}
\emph{Example: The congruence classes $C_{0}$, $C_{1}$, $C_{2}$,~\dots\ $C_{11}$ modulo~$12$:} The zero class~$C_{0}$ contains all multiples of~$12$, and the class of one~$C_{1}$ all numbers of the form $12·N + 1$, where $N$ runs through all numbers integral modulo~$12$; so it contains, for example, the number $-\dfrac{5}{7} = 1 + 12·\left(-\dfrac{1}{7}\right)$ as well. Here are examples of adding, subtracting, and multiplying the classes:
\begin{gather*}
C_{3} + C_{5} = C_{8}, \quad
C_{9} + C_{6} = C_{3}; \quad
C_{7} - C_{10} = C_{9};\\
C_{3}C_{4} = C_{0},\quad
C_{5}C_{8} = C_{4}.
\end{gather*}

Written as congruences, these relations read
\[
3 + 5 \equiv 8,\quad
9 + 6 \equiv 3,\quad
7 - 10 \equiv 9,\quad
3·4 \equiv 0,\quad
5·8 \equiv 4 \ (\mod.~12);
\]
so $x \equiv 6$ is the solution of the congruence $9 + x \equiv 3 \ (\mod.~12)$.

The unit classes are $C_{1}$,~$C_{5}$, $C_{7}$,~$C_{11}$, so, for example, the congruence $5x \equiv 7 \ (\mod.~12)$, or the equation $C_{5}C_{x} = C_{7}$, has the solution
\[
x \equiv \frac{7}{5} \equiv 11 \quad\text{or}\quad
C_{x} = \frac{C_{7}}{C_{5}} = C_{11},
\]
while there is no class~$C_{x}$ satisfying the equation $C_{x}·C_{9} = C_{2}$. The classes $C_{1}$,~$C_{5}$, $C_{7}$,~$C_{11}$, on the other hand, form a group, since the product of two unit classes is again a unit class. \Pg{49}

By contrast, the congruence classes for the prime modulus~$5$, $C_{0}'$,~$C_{1}'$, $C_{2}'$,~$C_{3}'$, $C_{4}'$, form a field; for example, $\dfrac{C_{2}'}{C_{4}'} = {C_{3}'}$, since $\dfrac{2}{4} \equiv 3 \ (\mod.~5)$.
\end{Examples}

\Sect{3-3}{\S~3.}{The $g$-adic expansions of rational numbers. Their approximate values.}{§ 3. The g-adic expansions of rational numbers. Their approximate values.}

What we worked out in the last section gives us a way, for certain investigations, to replace a number~$A$ integral modulo~$g$ by its least nonnegative integer residue~$a_{0}$ for this modulus. But for a closer study of the relations between~$A$ and $g$, this reduction would not yet go far enough; we might need to know the least residue of~$A$ modulo~$g^{2}$ or~$g^{3}$, or for a still higher power of~$g$ as modulus. The most general question of this kind can now be answered by the following representation of~$A$ for the domain of~$g$:

Let $a_{0}$ be the least nonnegative integer remainder of~$A$ modulo~$g$; then, as we saw in~\Eq{(3^{b})} on \Seite{43}, we have the following uniquely determined equation:
\[
\Tag{(1)}
A = a_{0} + gA_{1},
\]
where $A_{1}$ is again integral modulo~$g$. Thus an equation of exactly the same form holds for $A_{1}$. If we go on in the same way, we get a series of equations:
\[
\Tag{(1^{a})}
\begin{alignedat}{2}
A_{1} &= a_{1} &&+ gA_{2}\\
A_{2} &= a_{2} &&+ gA_{3}\\
\PadTo{A_{\rho}}{\vdots}\\
A_{\rho} &= a_{\rho} &&+ gA_{\rho+1}
\end{alignedat}.
\]
If we multiply the equations \Eq{(1)}~and~\Eq{(1^{a})}, in order, by $1$,~$g$, $g^{2}$,~\dots~$g^{\rho}$ and add them, the products $A_{1}g$, $A_{2}g^{2}$,~\dots~$A_{\rho} g^{\rho}$ cancel from the two sides, and we get the following representation of any number integral modulo~$g$:
\[
\Tag{(2)}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots + a_{\rho}g^{\rho} + A_{\rho+1}g^{\rho+1},
\]
\Pg{50} where the coefficients~$a_{i}$ are uniquely determined numbers from the series $0$,~$1$, $2$,~\dots~$g - 1$, and $A_{\rho+1}$ denotes a number integral modulo~$g$. Thus:
\begin{Theorem}
Every number integral modulo~$g$ can be expanded in a unique way for the domain of $g$ in positive integer powers of $g$ with coefficients reduced modulo~$g$, with a remainder divisible by any power of~$g$, however high, if the series is carried far enough.
\end{Theorem}

It remains to prove that this representation is unique. If there were two different representations
\[
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots + a_{\rho}g^{\rho} + A_{\rho+1}g^{\rho+1}
\]
and
\[
A = a'_{0} + a'_{1}g + a'_{2}g^{2} + \dots  + a'_{\rho}g^{\rho} + A'_{\rho+1}g^{\rho+1}
\]
of the same number~$A$, subtracting would give
\begin{gather*}
0 = (a_{0} - a'_{0})
  + (a_{1} - a'_{1})g
  + (a_{2} - a'_{2})g^{2} + \dots
  + (a_{\rho} - a'_{\rho})g^{\rho}\\
  + (A_{\rho+1} - A'_{\rho+1})g^{\rho+1};
\end{gather*}
if $a_{k} - a'_{k}$ were the first nonzero coefficient here, then $(a_{k} - a'_{k})g^{k}$ would have to be divisible by $g^{k+1}$, which would give $a_{k} = a'_{k}$, contrary to the assumption, since the coefficients $a_{i}$ and $a'_{i}$ all belong to the series $0$,~$1$,~\dots~$g - 1$. So there cannot be two different representations of this kind for the same number.

\begin{Theorem}
Numbers fractional modulo~$g$ can also be expanded in powers of $g$ in much the same way, except that each series then begins with a finite number of terms containing negative integer powers of $g$:
\begin{align*}
\Tag{(3)}
B &= \frac{b_{-\nu}}{g^{\nu}}
   + \frac{b_{-(\nu-1)}}{g^{\nu-1}} + \dots
   + \frac{b_{-1}}{g}\\
  &+ b_{0} + b_{1}g + \dots
   + b_{\rho} g^{\rho}
   + B_{\rho+1}g^{\rho+1}.
\end{align*}
\end{Theorem}

For if $B = \dfrac{A}{g^{\nu}}$ is the normalized representation of a number fractional modulo~$g$ (cf. the bottom of \Seite{38}), and we expand the number~$A$ integral modulo~$g$ on its own until the remainder term is of sufficiently \Pg{51} high order, division by $g^{\nu}$ gives the expansion above, which, like that of $A$, is unique.

We will now define the congruence of two numbers for an \emph{arbitrary, even negative} power of $g$ as modulus, in just the same way as we did at the bottom of \Seite{40} for the arbitrarily chosen number~$g$:
\begin{Theorem}
Two numbers $A$~and~$B$ are said to be \so{congruent for the modulus~$g^{\rho}$}, or to satisfy the congruence
\[
\Tag{(3)}
A \equiv B \ (\mod.~g^{\rho}),
\]
where $\rho$ denotes a positive or even a negative absolute integer, if their difference~$A - B$ is divisible by $g^{\rho}$, that is, if
\[
\Tag{(3^{a})}
A = B + Ng^{\rho}
\]
holds with $N$ denoting a number integral modulo~$g$.
\end{Theorem}

From now on, so that we are not always tied to a remainder term of some particular order when we expand a number~$A$ in a series in successive powers of the base number, we will consider the \emph{series continued as far as we please, with no remainder term} in place of the terminating series with its remainder term, and call it \so{the $g$-adic expansion of the number~$A$} or \so{the $g$-adic series for~$A$}. We can therefore state the following theorem:
\begin{Theorem}
Every rational number~$A$ can be expanded in one and only one way into a $g$-adic series
\[
\Tag{(4)}
A = a_{n}g^{n} + a_{n+1}g^{n+1} + a_{n+2}g^{n+2} + \dots
  + a_{n+\rho}g^{n+\rho} + \dots
\]
with coefficients reduced modulo~$g$.
\end{Theorem}

We are to understand the equation we have defined between the number~$A$ and its $g$-adic expansion as saying that $A$ differs from the sum of the first $\rho + 1$~terms of the series above by a remainder term $A_{n+\rho+1}g^{n+\rho+1}$ which, if $\rho$ is chosen large enough, is divisible by any prescribed power of $g$, however high. Thus for every positive integer power~$g^{r+1}$ of~$g$, however high, we have the congruence:
\[
\Tag{(5)}
A \equiv a_{n}g^{n} + a_{n+1}g^{n+1} + \dots + a_{r}g^{r} \ (\mod.~g^{r+1}).
\]

\Pg{52} If $A = a$ is a positive absolutely integral number, its $g$-adic expansion terminates after finitely many terms, that is, the coefficients~$a_{k}$ are all zero from some point on. This follows directly from the reduction equation~\Eq{(1)}, which here takes the form
\[
a = a_{0} + ga_{1}^{(1)},
\]
because here $a_{1}^{(1)}$ is clearly again a positive absolutely integral number \emph{smaller than} $a$, and the same holds for all the further equations~\Eq{(1^{a})}. It is equally obvious that all numbers~$\dfrac{a}{g^{r}}$ fractional modulo~$g$ whose numerator in normalized form is positive and absolutely integral have terminating expansions. The $g$-adic series for all other numbers, by contrast, in particular for those numbers integral modulo~$g$ that are negative or fractional, can never terminate, since, after all, the terminating $g$-adic series represent certain positive integers.

We will often also use the following shorthand for a $g$-adic series:
\[
\Tag{(6)}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots
  = a_{0}\MathOrd{,}a_{1}\,a_{2}\,a_{3} \dots\ (g)
\]
or, if the number represented is fractional modulo~$g$:
\begin{gather*}
\Tag{(6^{a})}
B = \frac{b_{-\nu}}{g^{\nu}} + \frac{b_{-(\nu-1)}}{g^{\nu-1}} + \dots
  + \frac{b_{-1}}{g} + b_{0} + b_{1}g + \dots \\
  = b_{-\nu}\,b_{-(\nu-1)} \dots b_{-1}\,b_{0}\MathOrd{,}b_{1}\,b_{2} \dots\ (g),
\end{gather*}
so that the comma always comes after the term~$b_{0}$ that is free of $g$.

\begin{Examples}
\emph{Examples:} We have
\begin{gather*}
5673 = 3 + 7·10 + 6·10^{2} + 5·10^{3}
  = 3\MathOrd{,}7650\dots
  = 3\MathOrd{,}765\ (10).\\
523\,000 = 0\MathOrd{,}00325\ (10);
\end{gather*}
we also have
\[
-3 = 7\MathOrd{,}9999 \dots\ (10),
\]
as the identities
\[
-3 = 7 + 10·(-1),\
-1 = 9 + 10·(-1),\ \dots\
-1 = 9 + 10·(-1)
\]
\Pg{53} show. From them it follows that
\[
-3 = 7 + 10·9 + 10^{2}·9 + \dots  + 10^{\rho}·9 + 10^{\rho+1}·(-1).
\]
The following equations are just as easy to check:
\begin{align*}
\tfrac{2}{3}   &= 4\MathOrd{,}333\dots                     \ (10).\\
\tfrac{172}{5} &= \tfrac{344}{10} = 44\MathOrd{,}3         \ (10).\\
-\tfrac{7}{5}  &= -\tfrac{14}{10} = 68\MathOrd{,}999\dots  \ (10).\\
-\tfrac{5}{12} &= -\tfrac{15}{36} = 335\MathOrd{,}555\dots \ (6).\\
\tfrac{3}{8}   &= 1\MathOrd{,}\overline{30}\,30\,30\dots   \ (5).\\
216 &= 1\MathOrd{,}331                                     \ (5).\\
-\tfrac{4}{7}  &= \overline{3,02\,142}\,302\,142\dots      \ (5);
\end{align*}
the last equation follows, for example, from the relations
\begin{gather*}
-\tfrac{4}{7} = 3 + 5·(-\tfrac{5}{7}),\quad
-\tfrac{5}{7} = 0 + 5·(-\tfrac{1}{7}),\quad
-\tfrac{1}{7} = 2 + 5(-\tfrac{3}{7}),\\
-\tfrac{3}{7} = 1 + 5(-\tfrac{2}{7}),\quad
-\tfrac{2}{7} = 4 + 5(-\tfrac{6}{7}),\quad
-\tfrac{6}{7} = 2 + 5(-\tfrac{4}{7}),\\
-\tfrac{4}{7} = 3 + 5(-\tfrac{5}{7}) \quad\text{etc.}
\end{gather*}
\end{Examples}

The same number will have entirely different expansions for different base numbers, as we can see by comparing the following examples with the last two just given:
\begin{align*}
216 &= 0\MathOrd{,}0011011                                 \ (2).\\
-\tfrac{4}{7} &= \overline{2\MathOrd{,}01021}\,201021\dots \ (3).
\end{align*}

In the pentadic expansion of $\dfrac{3}{8}$ and in the pentadic and triadic expansions of $-\dfrac{4}{7}$, the horizontal bar is meant to show that the period formed by the digits in question repeats over and over.

On \Seite{42}, in deriving equation~\Eq{(3)}, I already pointed out that, when dividing $A$ by $g$, instead of the least nonnegative ordinary integer remainder~$a_{0}$ to which $A$ is congruent modulo~$g$, we may also choose any number~$\bar{a}_{0}$ congruent to $a_{0}$ as the remainder of the division. If we do this, in place of equations \Eq{(1)}~and~\Eq{(1^{a})} \aSeite{49} we get the more general equations \Pg{54}
\[
A = \bar{a}_{0} + g\bar{A}_{1},\quad
\bar{A}_{1} = \bar{a}_{1} + g\bar{A}_{2},\ \dots,
\]
and by the same reasoning as there we get a \emph{more general $g$-\Example{28}adic representation of~$A$}, which, if $A$ is integral modulo~$g$, can be written as follows:
\[
\Tag{(7)}
A = \bar{a}_{0} + \bar{a}_{1}g + \bar{a}_{2}g^{2} + \dots + \bar{a}_{\rho}g^{\rho} + \bar{A}_{\rho+1} g^{\rho+1}.
\]
Here again the coefficients~$\bar{a}_{i}$ are integral modulo~$g$, but they need not belong to the list $0$,~$1$,~\dots~$g - 1$. Here too there is a congruence for every power of $g$, however high:
\[
\Tag{(7^{a})}
A \equiv \bar{a}_{0} + \bar{a}_{1}g + \dots + \bar{a}_{\rho} g^{\rho} \ (\mod.~g^{\rho+1}).
\]
We will therefore again set $A$ equal to the $g$-adic series thought of as continuing indefinitely; the equation
\[
A = \bar{a}_{0} + \bar{a}_{1} g + \bar{a}_{2} g^{2} + \dots \ (g)
\]
is once again to mean that $A$ differs from the sum of the first $\rho + 1$ terms of the series on the right by a remainder term $\bar{A}_{\rho+1} g^{\rho+1}$, which, for sufficiently large $\rho$, is always divisible by any given power of $g$, however high. We will call such a series, which we write here too in the abbreviated form
\[
\Tag{(7^{b})}
A = \bar{a}_{0}\MathOrd{,}\bar{a}_{1}\,\bar{a}_{2} \dots \ (g),
\]
a \so{nonreduced $g$-adic series for~$A$} or a \so{nonreduced $g$-adic expansion of~$A$}, while the series representation considered so far, in which all the coefficients are reduced modulo~$g$, will be called the \so{reduced} representation of $A$.

The expansions just given plainly carry over at once to numbers fractional modulo~$g$ as well.

\begin{Definition}
Definition: If
\[
A = a_{0} + a_{1}g + \dots + a_{k}g^{k} + \dots
\]
is the representation of any rational number integral modulo~$g$ for the domain of $g$, in reduced or in some nonreduced form, then the rational numbers
\[
\Tag{(8)}
\begin{gathered}
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1}g,\ \dots \\
A^{(k)} = a_{0} + a_{1}g + \dots + a_{k}g^{k},\ \dots
\end{gathered}
\]
\Pg{55} will be called the \so{\Example{56}approximate values of zeroth, first},~\dots, \Ord{$k$}{th} \so{order}, or, more briefly, \so{the zeroth, first},~\dots, \Ord{$k$}{th} \so{approximate value of this expansion of~$A$}. Hence for every \Ord{$k$}{th}~approximate value $A^{(k)}$ of $A$ we have the congruence
\[
\Tag{(9)}
A \equiv A^{(k)} \ (\mod.~g^{k+1}).
\]
These same approximate values are also to be defined for every number fractional modulo~$g$
\[
A = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots
  + \frac{a_{-1}}{g} + a_{0} + a_{1}g + \dots;
\]
the only difference is that in this case approximate values of negative order,
\[
\Tag{(10)}
\begin{gathered}
A^{(-\rho)} = \frac{a_{-\rho}}{g^{\rho}},\quad
A^{(-\rho+1)} = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}},\ \dots \\
A^{(-1)} = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots + \frac{a_{-1}}{g},
\end{gathered}
\]
are added to those of nonnegative order,
\[
\Tag{(10^{a})}
A^{(0)}
  = \frac{a_{-\rho}}{g^{\rho}}
  + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots
  + \frac{a_{-1}}{g} + a_{0} \quad\text{etc.}
\]
Congruence~\Eq{(9)} then remains valid for the values $k = -\rho$, $k = -(\rho - 1)$,~\dots\ $k = -1$ as well.
\end{Definition}

For example, the number $A = 216 = 0\MathOrd{,}0011011\ (2)$ has the approximate values
\begin{gather*}
A^{(0)} = A^{(1)} = A^{(2)} =0,\quad
A^{(3)} = 2^{3} = 8,\quad
A^{(4)} = A^{(5)} = 8 + 16 = 24,\\
A^{(6)} = 88,
\end{gather*}
while $A^{(7)}$ and all subsequent approximate values are identical with the number $A = 216$ itself. The number $A = -\dfrac{7}{5} = 68\MathOrd{,}999\dots\ (10)$ has the approximate values
\[
A^{(-1)} = \tfrac{6}{10} = \tfrac{3}{5},\quad
A^{(0)} = \tfrac{3}{5} + 8 = 8\tfrac{3}{5},\quad
A^{(1)} = 98\tfrac{3}{5} \quad\text{etc.}
\]
And indeed, for example, \Pg{56}
\[
98\tfrac{3}{5} \equiv -\tfrac{7}{5} \ (\mod.~10^{2}),
\]
because $98\frac{3}{5} + \frac{7}{5} = 100$ is divisible by $10^{2}$. Finally, for instance, the nonreduced pentadic representation of zero, $A = 0 = 5\MathOrd{,}444\dots\ (5)$, has the approximate values
\[
A^{(0)} = 5,\quad
A^{(1)} = 25,\quad
A^{(2)} = 125,\quad
A^{(3)} = 625,\ \dots,
\]
which plainly become divisible by arbitrarily high powers of $5$.

\setcounter{footnote}{0}\PaperStart{6}{Chapter Four. The ring R(g) of general g-adic numbers for an arbitrary base number g.}
\PartTitle{\Pg{57}Chapter Four.}{The ring $R(g)$ of general $g$-adic numbers for an arbitrary base number~$g$.}
\Sect{4-1}{\S~1.}{Definition of general $g$-adic numbers.}{§ 1. Definition of general g-adic numbers.}

Our work so far has shown that we can assign to every rational number $A =\dfrac{m}{n}$ one series $a_{n}g^{n} + a_{n+1}g^{n+1} + \dots$, and, if we do not insist on reduced representations alone, as many mutually equivalent series as we please, with coefficients that are well defined and can be computed as far as we like. These infinite series, or, more precisely, their approximate values of sufficiently high order, let us discern to any desired accuracy all the properties that $A$ has in relation to the base number~$g$. Now we will see later that for numbers that are not rational too, and in particular for the so-called algebraic numbers, we can likewise characterize their relations to the base number~$g$ by using the approximate values of a uniquely determined $g$-adic series in each case. So we will give the \emph{general definition of $g$-adic numbers} right here, and show at the same time that we can calculate with them, and how, just as with ordinary numbers, once the elementary arithmetic operations have been defined for them too.

\begin{Definition}
Definition: From now on, we will call every series
\[
\Tag{(1)}
A = a_{\rho} g^{\rho} + a_{\rho+1}g^{\rho+1} + \dots
\]
\Pg{58} with arbitrary rational coefficients $a_{\rho}$,~$a_{\rho+1}$,~\dots\ integral modulo~$g$ a \so{$g$-adic number}, provided a rule is given by which these coefficients can be calculated as far as we like. Here too we will use the abbreviated notation
\[
\Tag{(1^{a})}
A = 0\MathOrd{,}0 \dots 0\,a_{\rho}\,a_{\rho+1} \dots.
\]
\end{Definition}

Thus the series we were able to assign to each rational number~$\dfrac{m}{n}$ are $g$-adic numbers.

I distinguish \so{reduced $g$-adic numbers} from \so{nonreduced ones}. For the former, the coefficients~$a_{i}$ must always be numbers reduced modulo~$g$, and so must belong to the list $0$,~$1$,~\dots~$g - 1$, whereas for the latter they may be any rational numbers integral modulo~$g$. A reduced number
\[
A = a_{\rho} g^{\rho} + a_{\rho+1} g^{\rho+1} + \dots
\]
will be called \so{integral} or \so{fractional} according as it begins with a nonnegative or a negative power of $g$, that is, according as $\rho \geqq 0$ or $\rho < 0$. The $g$-adic number assigned to a rational number~$\dfrac{m}{n}$ is therefore integral or fractional according as $\dfrac{m}{n}$ itself is integral or fractional modulo~$g$.

If we break off the expansion of an \Example{30}integral $g$-adic number $A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots$ after the first, second,~\dots, $(k + 1)$st term, we again get a sequence of rational numbers integral modulo~$g$ and following a definite rule,
\[
\Tag{(2)}
\begin{gathered}
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1}g,\ \dots \\
A^{(k)} = a_{0} + a_{1}g + \dots + a_{k}g^{k},\ \dots,
\end{gathered}
\]
which we will again call the \so{zeroth}, \so{first},~\dots, \Ord{$k$}{th}~\so{approximate value of the $g$-adic number~$A$}. If
\[
A = \frac{a_{-\rho}}{g^{\rho}} + \frac{a_{-(\rho-1)}}{g^{\rho-1}} + \dots
\]
\Pg{59} begins with negative powers of~$g$, then the sequence of approximate values $A^{(-\rho)}$,~$A^{(-\rho+1)}$,~\dots\ also begins with values of negative order, and every approximate value
\[
A^{(k)} = \frac{a_{-\rho}}{g^{\rho}} + \dots + a_{k} g^{k}
\]
is a rational number fractional modulo~$g$ whose denominator in its normalized representation is $g^{\rho}$. In what follows I will often start with integral $g$-adic numbers for simplicity, but I should point out that the theorems we derive and their proofs hold for all $g$-adic numbers.

\begin{Definition}
Definition: Two $g$-adic numbers
\[
A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots a_{k} \dots \quad\text{and}\quad
A' = a_{0}'\MathOrd{,}a_{1}'\,a_{2}' \dots a_{k}' \dots
\]
are called \so{congruent modulo~$g^{k+1}$} if their \Ord{$k$}{th}~approximate values are congruent modulo~$g^{k+1}$ according to the definition given \aSeite{51}, that is, if
\[
A^{(k)} \equiv A'^{(k)} \ (\mod.~g^{k+1}),
\]
or, written out in full,
\[
a_{0} + a_{1}g + \dots + a_{k}g^{k}
  \equiv a_{0}' + a_{1}'g + \dots + a_{k}'g^{k} \ (\mod.~g^{k+1}).
\]
\end{Definition}

It follows at once from this congruence that we certainly have $A \equiv A' \ (\mod.~g^{k+1})$ if $A$~and~$A'$ agree in their first $k + 1$~digits. The same congruence also shows directly that if it holds modulo~$g^{k+1}$, it holds for every lower power of $g$ as modulus. Finally, it is easy to see that two reduced $g$-adic numbers can be congruent modulo~$g^{k+1}$ \emph{only} if their first $k + 1$~digits agree term by term. Indeed, suppose that congruence holds and that, in the two lists of the first $k + 1$ coefficients, $a_{i}$ and $a_{i}'$ are the first pair that differ. We can then start by omitting the first $i$~terms on both sides; if we consider the resulting congruence only modulo~$g^{i+1}$ instead of modulo~$g^{k+1}$, we get
\[
a_{i}g^{i} \equiv a_{i}' g^{i} \ (\mod.~g^{i+1}),
\]
that is, the difference $a_{i}' - a_{i}$ must be divisible by $g$. Since by \Pg{60} hypothesis $a_{i}$~and~$a_{i}'$ are both reduced modulo~$g$, this requires that $a_{i} = a_{i}'$.

On these considerations I now base the fundamental \emph{definition of equality of two $g$-adic numbers:}
\begin{Definition}
Two $g$-adic numbers will be called \so{equal} if and only if they are congruent for every power of the base number~$g$, however high.
\end{Definition}
This definition clearly meets the requirements that any definition of equality must meet: by it every number is equal to itself; furthermore, $A = B$ always implies $B = A$; and finally, equality as defined is also, as we say, \so{transitive}, in that $A = B$ and $B = C$ always imply $A = C$.

In particular, it follows that two \emph{reduced} $g$-adic numbers are equal if and only if they are identical; for, as we have just proved, their first $k$~coefficients must agree term for term for every $k$, however large, if the numbers themselves are to be equal.

We now have the important theorem:
\begin{Theorem}
Every $g$-adic number is equal to a uniquely determined reduced number.
\end{Theorem}

Indeed, let
\[
\bar{A} = a_{0} + a_{1}g + \dots + a_{k-1}g^{k-1}
  + \bar{a}_{k}g^{k} + \bar{a}_{k+1}g^{k+1} + \dots
\]
be given arbitrarily, and let $\bar{a}_{k}$ be the first digit not yet reduced. Then, as we saw in the middle of \Seite{42}, $\bar{a}_{k}$ is congruent modulo~$g$ to a uniquely determined number~$a_{k}$ in the list $0$,~$1$,~\dots~$g - 1$; that is, there is an equation
\[
\bar{a}_{k} = a_{k} + \epsilon_{k+1} g,
\]
in which $\epsilon_{k+1}$ is rational and integral modulo~$g$. If we insert this value into the series for $\bar{A}$ and combine the product~$\epsilon_{k+1}g^{k+1}$ with the term $\bar{a}_{k+1}g^{k+1}$, we get the new $g$-adic number
\[
\bar{A}' = a_{0} + a_{1}g + \dots + a_{k}g^{k}
  + (\bar{a}_{k+1} + \epsilon_{k+1}) g^{k+1} + \dots,
\]
which by our definition is equal to $\bar{A}$, since all its approximate values \Pg{61} are congruent to the corresponding ones of $\bar{A}$. But $\bar{A}'\Sic{10}$ has one more reduced term than $\bar{A}\Sic{11}$, and since we can keep going in the same way as far as we like, there is indeed a reduced number equal to $\bar{A}$. But $\bar{A}\Sic{12}$ cannot be equal to more than \emph{one} reduced number: any two such reduced numbers would have to be equal to each other, and as we know, that is possible only if they agree in each of their digits.

The procedure just given for converting a nonreduced number into the reduced number equal to it is extremely simple to carry out in practice. We get the equations in succession:
\[
\Tag{(3)}
\begin{alignedat}{2}
                 \bar{a}_{k}   &= a_{k}   &&+ \epsilon_{k+1}g \\
\epsilon_{k+1} + \bar{a}_{k+1} &= a_{k+1} &&+ \epsilon_{k+2}g \\
\epsilon_{k+2} + \bar{a}_{k+2} &= a_{k+2} &&+ \epsilon_{k+3}g \quad\text{etc.},
\end{alignedat}
\]
from which we can determine one after another the coefficients $a_{k+1}$,~$a_{k+2}$,~\dots\ of the reduced number for which we have the equation
\[
a_{0}\MathOrd{,}a_{1}\,a_{2} \dots a_{k-1}\,\bar{a}_{k}\,\bar{a}_{k+1}\,\bar{a}_{k+2} \dots =
a_{0}\MathOrd{,}a_{1}\,a_{2} \dots a_{k-1}\,a_{k}\,a_{k+1}\,a_{k+2} \dots.
\]

Now that we have these results, we will extend the definition of integral and fractional $g$-adic numbers so that it applies to nonreduced numbers as well:
\begin{Definition}
A $g$-adic number is called \so{integral} or \so{fractional} according as the reduced number equal to it is integral or fractional.
\end{Definition}

By the procedure just given, every nonreduced $g$-adic number~$A$ can be put into a form in which its initial term is a number reduced modulo~$g$. Since this term does not change in the rest of the reduction, it alone decides whether $A$ is integral or fractional. Thus we may suppose from the outset that even the nonreduced numbers~$A$ are given with their initial term reduced modulo $g$.

\begin{Examples}
\emph{Examples} of converting arbitrary $g$-adic numbers into reduced ones: \Pg{62}
\begin{gather*}
8\MathOrd{,}30976
  = 3\MathOrd{,}40976
  = 3\MathOrd{,}40486
  = 3\MathOrd{,}40437
  = 3\MathOrd{,}404321 \ (5). \\
75\MathOrd{,}8295 = 10\MathOrd{,}33301 \ (6). \\
1\MathOrd{,}\,2\,3\,4\,5\,6\,7\,8\,9\,10\,11\,12\,13 \dots
  = 1\MathOrd{,}\overline{2\,3\,4\,0}\,2\,3\,4\,0\,2\,3\,4\,0 \dots \ (5). \\
g\MathOrd{,}g{-}1\ g{-}1\ g{-}1 \dots
  = 0\MathOrd{,}00 \dots 0\,g\,g{-}1\ g{-}1 \dots
  = 0 \ (g). \\
g\MathOrd{,}2g{-}1\ 3g{-}2\ 4g{-}3 \dots = 0 \ (g). \\
g^{2}\MathOrd{,}2g^{2}{-}2g\ 3g^{2}{-}4g{+}1\ 4g^{2}{-}6g{+}2 \dots = 0 \ (g).
\end{gather*}
\end{Examples}
Right here I would like to point out how important it is to practice the few simple rules for calculating with $g$-adic numbers using as many examples of your own choosing as possible. In particular, let us state explicitly once more the equation that holds for every number:
\[
a_{0}\MathOrd{,}\dots a_{i}\,a_{i+1} \dots
  = a_{0}\MathOrd{,}\dots a_{i}{+}g\ a_{i+1}{-}1 \dots.
\]
With different notation for the coefficients, it can also be written:
\[
b_{0}\MathOrd{,}\dots b_{i}{-}g\ b_{i+1}{+}1 \dots
  = b_{0}\MathOrd{,}\dots b_{i}\,b_{i+1} \dots.
\]
From these two identities we can read off the following two rules, used again and again in every reduction:
\begin{Theorem}
Every $g$-adic number remains unchanged if we borrow a unit from any of its digits and in return increase the immediately preceding digit by $g$~units. Every $g$-adic number remains unchanged if we decrease one of its digits by $g$~units and in return increase the immediately following digit by one unit.
\end{Theorem}

With the definition given here for equality of two $g$-adic numbers, every \so{rational} number~$A$ is still equal to the series $a_{n} g^{n} + a_{n+1} g^{n+1} + \dots$ assigned to it in~\Eq{(4)} \aSeite{51}; for the approximate values of the series of sufficiently high order are congruent, for any power of $g$ as modulus, however high, to the approximate values of~$A$, which of course are all equal to $A$ itself.

Finally, we will extend the definition of $g$-adic numbers given earlier by also calling, from now on, every infinite series
\[
A = A_{0} + A_{1}g + A_{2}g^{2} + \dots
\]
\Pg{63} a \so{$g$-adic number} if its coefficients $A_{0}$,~$A_{1}$,~\dots\ are themselves integral \emph{$g$-adic numbers}, provided only that a rule is again given by which these coefficients~$A_{i}$ can be calculated as far as we like. For these numbers too we can keep the definition of their approximate values
\[
A^{(0)} = A_{0},\quad
A^{(1)} = A_{0} + A_{1}g,\ \dots
\]
unchanged, and once again call two such numbers $A$~and~$A'$ \so{congruent modulo~$g^{k+1}\Sic{13}$} if their \Ord{$k$}{th}~approximate values are congruent modulo~$g^{k+1}\Sic{14}$. If, then, we again call two such numbers \so{equal for the domain of $g$} when they are congruent for every power of $g$ as modulus, however high, we see that this extension of the definition of a $g$-adic number has not enlarged the domain of these numbers. That is, every one of these more general $g$-adic numbers is also equal, for the domain of $g$, to a single reduced number $a_{0}$,~$a_{1}$, $a_{2}$~\dots. Indeed, for every $g$-adic number $A_{0}$,~$A_{1}$, $A_{2}$,~\dots\ that occurs among the coefficients of $A$, say for~$A_{0}$, there is always an equation of the form
\[
A_{0} = a_{0} + g\epsilon_{1},
\]
where $a_{0}$ is a number in the list $0$,~$1$,~\dots~$g - 1$, and $\epsilon_{1}$ is again an integral $g$-adic number. If we apply to these numbers exactly the procedure explained on \Seite{60}, here too we get a series of equations
\[
A = A_{0}\MathOrd{,}A_{1}\, A_{2} \dots
  = a_{0}\MathOrd{,}A_{1}{+}\epsilon_{1}\ A_{2} \dots
  = a_{0}\MathOrd{,}a_{1}\,A_{2}{+}\epsilon_{2} \dots,
\]
by which $A$ is converted step by step into a uniquely determined reduced number. It follows that all the theorems proved so far about $g$-adic numbers remain valid for these more general numbers as well.

\Sect{4-2}{\S~2.}{Addition and multiplication in the domain of $g$-adic numbers.}{§ 2. Addition and multiplication in the domain of g-adic numbers.}

We define the two operations of combination, addition and multiplication, for $g$-adic numbers as follows:
\begin{Theorem}
If $A$~and~$B$ are any two $g$-adic numbers, we will mean by their \so{sum} $A + B$ or their \so{product}~$AB$ \Pg{64} a number~$C$ or~$D$ whose approximate values of sufficiently high order are congruent to the corresponding sum or product of the approximate values of $A$~and~$B$, for every power of the base number as modulus, however high. So however large a number~$k'$ may be given, it must be possible to choose the number~$k$ so large that for the \Ord{$k$}{th} and all subsequent approximate values the following congruences hold:
\[
\Tag{(1)}
\begin{alignedat}{2}
C^{(k)} &= (A+B)^{(k)} \equiv A^{(k)} + B^{(k)}\quad &&(\mod.~g^{k'}) \\
D^{(k)} &= (A B)^{(k)} \equiv A^{(k)}   B^{(k)}      &&(\mod.~g^{k'}).
\end{alignedat}
\]
\end{Theorem}

It is now easy to see that the following fundamental theorem holds:
\begin{Theorem}
In the domain of $g$-adic numbers, addition and multiplication can be carried out without restriction and with unique results.
\end{Theorem}

First, it is very easy to see that we can at once give \emph{one} way to add and multiply $g$-adic numbers that meets the conditions in the definition and can be carried out without restriction. Indeed, if
\[
A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots \quad\text{and}\quad
B = b_{0}\MathOrd{,}b_{1}\,b_{2} \dots
\]
are any two integral $g$-adic numbers, then for the numbers
\[
\Tag{(2)}
\begin{aligned}
C &= (a_{0} + b_{0}) + (a_{1} + b_{1})g + (a_{2} + b_{2})g^{2} + \dots \\
D &= a_{0}b_{0} + (a_{0}b_{1} + a_{1}b_{0})g + (a_{0}b_{2} + a_{1}b_{1} + a_{2}b_{0})g^{2} + \dots
\end{aligned}
\]
we plainly have, for every value of $k$, however high, the relations
\[
\MarginTag[0.5\baselineskip]{(3)}
\begin{aligned}
C^{(k)} &= (a_{0} + b_{0}) + (a_{1} + b_{1})g + \dots + (a_{k} + b_{k})g^{k} \\
  &= (a_{0} + a_{1}g + \dots + a_{k}g^{k})
   + (b_{0} + b_{1}g + \dots + b_{k}g^{k}) \\
  &= A^{(k)} + B^{(k)} \\
D^{(k)} &= a_{0}b_{0} + (a_{0}b_{1} + a_{1}b_{0})g + \dots
  + (a_{0}b_{k} + a_{1}b_{k-1} + \dots + a_{k}b_{0})g^{k} \\
  &\equiv (a_{0} + a_{1}g + \dots + a_{k}g^{k})
         (b_{0} + b_{1}g + \dots + b_{k}g^{k}) \\
  &= A^{(k)}B^{(k)} \ (\mod.~g^{k+1}).
\end{aligned}
\]
So $C$ and $D$ certainly meet the requirements for the sum and the product; that is,
\[
\Tag{(4)}
C = A + B, \quad D = AB \ (g).
\]

The congruences~\Eq{(1)} also determine the approximate values $C^{(k)}$ and $D^{(k)}$ of $A + B$ and~$AB$, for sufficiently large values of $k$, for \Pg{65} any power of $g$, however high, taken as modulus, and this alone shows that the operations of addition and multiplication just defined are not only unrestricted but also unique. Indeed, any number~$C'$ or $D'$ that by this definition is also equal to $A + B$ or $AB$ must be equal to $C$ or $D$, as the case may be: after all, its approximate values of sufficiently high order are congruent to those of $C$ or of $D$ for any power of $g$ as modulus, however high. The very same reasoning shows, too, that the two fundamental theorems “Equals added to equals (or multiplied by equals) give equals” remain valid in the domain of $g$-adic numbers.

If $A$~and~$B$ are fractional $g$-adic numbers, so that, for example,
\[
\Tag{(5)}
\begin{alignedat}{4}
A &= \frac{a_{-2}}{g^{2}} &&+ \frac{a_{-1}}{g} &&+ a_{0} &&+ \dots\ (g), \\
B &= \frac{b_{-2}}{g^{2}} &&+ \frac{b_{-1}}{g} &&+ b_{0} &&+ \dots\ (g),
\end{alignedat}
\]
then for the numbers formed in the same way as before,
\[
\MarginTag[0.5\baselineskip]{(6)}
\begin{gathered}
C = \frac{a_{-2} + b_{-2}}{g^{2}}
  + \frac{a_{-1} + b_{-1}}{g}
  + (a_{0} + b_{0}) + (a_{1} + b_{1})g + \dots \\
D = \frac{a_{-2}b_{-2}}{g^{4}}
  + \frac{a_{-2}b_{-1} + a_{-1}b_{-2}}{g^{3}}
  + \frac{a_{-2}b_{0} + a_{-1}b_{-1} + a_{0}b_{-2}}{g^{2}} + \dots,
\end{gathered}
\]
the following congruences and equations plainly hold for every value of $k$, however high:
\[
\MarginTag[-0.5\baselineskip]{(7)}
\begin{gathered}
C^{(k)} = A^{(k)} + B^{(k)} \\
D^{(k)} = \frac{a_{-2}b_{-2}}{g^{4}} + \dots
  + (a_{-2}b_{k+2} + a_{-1}b_{k+1} + a_{0}b_{k} + \dots + a_{k+2}b_{-2})g^{k} \\
  \equiv \left(\frac{a_{-2}}{g^{2}} + \dots + a_{k}g^{k}\right)
         \left(\frac{b_{-2}}{g^{2}} + \dots + b_{k}g^{k}\right)
  = A^{(k)}B^{(k)} \ (\mod.~g^{k-1});
\end{gathered}
\]
for in the last relation the terms multiplied by powers~$g^{l}$ of $g$ with exponent~$l$ less than $k - 1$ are plainly identical on both sides, while the higher powers of $g$ can be dropped modulo~$g^{k-1}$. But since the exponent $k' = k - 1$ grows without bound with $k$ in this case too, here too $C = A + B$, $D = A·B$. \Pg{66}

As we can see, adding and multiplying two $g$-adic numbers is exactly like carrying out the same operations on two decimal fractions (and, for that matter, on two fractions written in a number system with a base number other than $10$); for if
\[
\Tag{(8)}
\begin{alignedat}{4}
\alpha &= a_{0} &&+ a_{1} · 10^{-1} &&+ a_{2} · 10^{-2} &&+ \dots, \\
\beta  &= b_{0} &&+ b_{1} · 10^{-1} &&+ b_{2} · 10^{-2} &&+ \dots,
\end{alignedat}
\]
then of course
\[
\Tag{(9)}
\begin{aligned}
\alpha + \beta
  &= (a_{0} + b_{0}) + (a_{1} + b_{1})·10^{-1} + (a_{2} + b_{2})·10^{-2} + \dots, \\
\alpha·\beta
  &= \begin{aligned}[t]
    a_{0}b_{0} &+ (a_{0}b_{1} + a_{1}b_{0})·10^{-1} \\
    &+ (a_{0}b_{2} + a_{1}b_{1} + a_{2}b_{0})10^{-2} + \dots.
  \end{aligned}
\end{aligned}
\]

But if we want to bring the sum or the product into \emph{reduced} form after getting such a nonreduced representation, then with $g$-adic numbers we must start at the first term on the \emph{left} and, using~\Eq{(3)} on \Seite{61}, reduce that term, then the second, the third, and so on, whereas with decimal fractions, as we know, the reduction goes just the other way, beginning at the last term considered on the far \emph{right} and continuing from right to left.

\begin{Examples}
\emph{Examples:}
\begin{gather*}
\begin{gathered}
\begin{array}{c@{\,}l}
  & 2\MathOrd{,}3102114 \\
+ & 3\MathOrd{,}141202132 \\
\cline{2-2}\Strut
  & 5\MathOrd{,}451413532\\
= & 0\MathOrd{,}012413042
\end{array}
\quad(5)
\end{gathered}
\qquad\qquad
\begin{gathered}
\begin{array}{c@{\,}l}
  &35\MathOrd{,}213024 \\
+ &\Z0\MathOrd{,}0251535 \\
  &\PadTo{00\MathOrd{,}025}{}\SmDigit{1}\Z\SmDigit{1}\SmDigit{1}\SmDigit{1} \\
\cline{2-2}\Strut
  &35\MathOrd{,}23221201
\end{array}
\quad(6)
\end{gathered} \\
\begin{array}{l}
1\MathOrd{,}314 · 0\MathOrd{,}2103 \\
\hline\Strut
\PadTo{1\MathOrd{,}{}}{}2628 \\
\PadTo{1\MathOrd{,}3}{}1314 \\
\PadTo{1\MathOrd{,}314}{}393\,12 \\
\PadTo{1\MathOrd{,}31}{}
  \SmDigit{1}\SmDigit{1}\SmDigit{2}\SmDigit{3}\,\Z\SmDigit{1}\SmDigit{2} \\
\hline\Strut 0\MathOrd{,}221301\,\Z32
\end{array}
\quad (5).
\end{gather*}
\end{Examples}

In the first example the sum was first written in nonreduced form and only then converted to reduced form; in the second it was written in reduced form at once, just as in adding decimal fractions, by carrying the multiples of $g$ that arose in adding the columns \Pg{67} straight into the neighboring places to the right. In the third example we proceeded in the same way when we carried out the multiplication.

If, in particular, $A$~and~$B$\; are $g$-adic representations of two \emph{rational} numbers $\bar{A}$~and~$\bar{B}$, then the $g$-adic numbers $A + B$ and~$AB$ defined here are equal, for the domain of $g$, to the sum and the product of those rational numbers, since their approximate values of sufficiently high order~$k$ are congruent to $\bar{A}^{(k)} + \bar{B}^{(k)}$ and $\bar{A}^{(k)}\bar{B}^{(k)}$ for every power of $g$ as modulus, however high. For example, on \Seite{53} we had
\[
-3 = 7\MathOrd{,}999\dots\ (10) \quad\text{and}\quad
\tfrac{2}{3} = 4\MathOrd{,}333\dots\ (10),
\]
which gives
\[
\begin{gathered}
  \begin{gathered}
    \begin{array}{c@{\,}l@{\,}l}
        &7\MathOrd{,}999&\dots \\
      + &4\MathOrd{,}333&\dots \\
      \cline{2-2}\Strut
        &1\MathOrd{,}333&\dots
    \end{array}
    \ (10)
  \end{gathered}
  \quad\text{and}\quad
  \\
  \rule{0pt}{3\baselineskip}
\end{gathered}
\begin{gathered}
\begin{array}{r@{\,}l}
(7\MathOrd{,}999\dots) & \!\rlap{${}·(4\MathOrd{,}333\dots)$} \\
\hline\Strut
28\MathOrd{,}36\,36\,36&\dots\quad\null \\
             21\,27\,27&\dots \\
                 21\,27&\dots \\
                     21&\dots \\
\SmDigit{2}\,\Z\SmDigit{5}\,\Z\SmDigit{8}& \\
\cline{1-1}\Strut
8\MathOrd{,}\Z\,9\Z\,9\Z\,9&\dots
\end{array}
\quad (10).
\end{gathered}
\]
And indeed, as we can easily check, $1\MathOrd{,}333\dots$ is the reduced decadic expansion of $-3 + \frac{2}{3} = -\frac{7}{3}$, and $8\MathOrd{,}999\dots$ that of $(-3)·\frac{2}{3} = -2$.

We can now easily prove that the domain of $g$-adic numbers forms a number ring in the sense of Chapter~1, §~5, since within it addition, subtraction, and multiplication can be carried out without restriction and with unique results.

First we note that the domain of $g$-adic numbers has an identity element for addition and one for multiplication, namely the elements $0$~and~$1$. Indeed, for every $g$-adic number~$A$ we have
\[
A + 0 = A \ (g), \quad A·1 = A \ (g).
\]

It now follows easily that:
\begin{Theorem}
For \Pg{68} addition and multiplication as defined within the domain of $g$-adic numbers, the first six of the fundamental laws laid down at the beginning of the first chapter hold.
\end{Theorem}

That the commutative and \Example{7}associative laws hold for both operations, and that the distributive law
\[
A(B + C) = AB + AC
\]
holds as well, follows directly, of course, from the definition of addition and multiplication together with the fact that congruences for an arbitrary power of $g$ as modulus satisfy those laws.

But we can now also easily prove that the sixth law, the law of unrestricted and unique subtraction in the domain of $g$-adic numbers, holds. Indeed, if
\[
A = a_{0}\MathOrd{,}a_{1}\,a_{2} \dots \quad\text{and}\quad
B = b_{0}\MathOrd{,}b_{1}\,b_{2} \dots
\]
are any two $g$-adic numbers, which for brevity we take to be integral, then to begin with there is certainly always a number
\[
\Tag{(10)}
X = (b_{0} - a_{0}) + (b_{1} - a_{1})g + (b_{2} - a_{2})g^{2} + \dots,
\]
that satisfies the condition
\[
\Tag{(11)}
A + X = B
\]
and is therefore to be denoted by $B - A$ and called the \so{difference} of $B$~and~$A$. In particular, for $B = 0$,
\[
X = -A = -a_{0} - a_{1}g - a_{2}g^{2} - \dots
\]
is a $g$-adic number for which $A + (-A) = 0$. From this, though, it follows easily that the number~$X$ defined by~\Eq{(11)} is uniquely determined. Indeed, if $X$~and~$X'$ both satisfy equation~\Eq{(11)}, then
\[
A + X = A + X',
\]
or, after adding $A' = -A$ to both sides,
\begin{gather*}
(A' + A) + X = (A' + A) + X', \quad\text{\dh}\\
X = X', \quad\text{\wzbw.}
\end{gather*}

\Pg{69} In carrying out subtraction, it is often useful or necessary to add a nonreduced representation of zero to the minuend, for example $0\MathOrd{,}00\dots 0\,g\,g{-}1\ g{-}1 \dots\ (g)$. For example,
\[
\begin{gathered}
  \begin{gathered}
    \begin{array}{c@{\,}l}
          &4\MathOrd{,}35452 \\
        - &0\MathOrd{,}2531  \\
        \cline{2-2}\Strut
          &4\MathOrd{,}10142
    \end{array}
    \quad(6)
  \end{gathered}
  \\
  \rule{0pt}{\baselineskip}
\end{gathered}
\qquad\qquad
\begin{gathered}
\begin{array}{c@{\,}ll}
  &\SmDigit{0}\MathOrd{,}\SmDigit{0}\SmDigit{5}\SmDigit{4}
                         \SmDigit{4}\SmDigit{4}\SmDigit{4}
                         \SmDigit{4}\SmDigit{4}\SmDigit{4}
                         \SmDigit{4}\SmDigit{4}&\SmDigit{4}\dots \\
  &2\MathOrd{,}123102114 \\
- &0\MathOrd{,}03141202132 \\
\cline{2-2}
= &2\MathOrd{,}14613453712&44 \dots\Strut \\
= &2\MathOrd{,}14123404222&44 \dots
\end{array}
\quad(5).
\end{gathered}
\]

In the first problem we can subtract the corresponding digits one by one directly, working from left to right; in the second this is already impossible at the third digit. So we first add to the minuend the number $0\MathOrd{,}0544\dots$ written above it, which of course is equal to zero, and can now carry out the subtraction for each digit; but the expression this gives for the difference is in general in nonreduced form and must afterward be brought into reduced form.

\setcounter{footnote}{0}\PaperStart{7}{Chapter Five. The decomposition of the ring of all g-adic numbers into its simplest parts.}
\PartTitle{\Pg{70}Chapter Five.}{The decomposition of the ring of all $g$-adic numbers into its simplest parts.}
\Sect{5-1}{\S~1.}{Subject and aim of the investigation.}{§ 1. Subject and aim of the investigation.}

Up to now we have kept the arbitrarily chosen base number~$g$ fixed throughout the whole investigation. But we will see that the systematic study of the properties of all $g$-adic numbers becomes considerably simpler if we study the same numbers, in a sense to be defined shortly, for the domain of certain base numbers that are divisors of $g$.

Indeed, if
\[
g = PQ
\]
is any decomposition of the base number~$g$ into two factors, then to every $g$-adic number, that is, to every number of the ring~$R(g)$,
\[
A_{g} = a_{0} + a_{1}g + a_{2}g^{2} + \dots
  = a_{0} + a_{1}(PQ) + a_{2}(PQ)^{2} + \dots,
\]
we can assign a uniquely determined number in each of the two rings $R(P)$ and $R(Q)$,
\begin{alignat*}{3}
\bar{A}_{P} &= a_{0} + (a_{1}Q)P &&+ (a_{2}Q^{2})P^{2} &&+ \dots \ (P)\\
\bar{A}_{Q} &= a_{0} + (a_{1}P)Q &&+ (a_{2}P^{2})Q^{2} &&+ \dots \ (Q),
\end{alignat*}
which we will call \so{the values of $A_{g}$ for the domain of $P$ and for the domain of~$Q$}. If, in addition, the two factors $P$~and~$Q$ are relatively prime, we will show the converse in this chapter as well: to every pair $(\bar{A}_{P}, \bar{A}_{Q})$ of arbitrarily \Pg{71} chosen $P$-adic and $Q$-adic numbers there corresponds a single $g$-adic number~$A_{g}$ whose values for the domain of~$P$ and for the domain of~$Q$ are $\bar{A}_{P}$ and $\bar{A}_{Q}$, respectively. For this reason we can write every number~$A_{g}$ as follows:
\[
A_{g} = (\bar{A}_{P}, \bar{A}_{Q}).
\]

If then
\[
A_{g} = (\bar{A}_{P}, \bar{A}_{Q}), \quad
B_{g} = (\bar{B}_{P}, \bar{B}_{Q})
\]
are any $g$-adic numbers written in this form, we can and will show, without any calculation, that the following two equations hold for their sum\Sic{15} and their product:
\begin{align*}
A_{g} + B_{g} &= (\bar{A}_{P} + \bar{B}_{P}, \bar{A}_{Q} + \bar{B}_{Q})\\
A_{g}   B_{g} &= (\bar{A}_{P}   \bar{B}_{P}, \bar{A}_{Q}   \bar{B}_{Q}).
\end{align*}

Thus the ring~$R(g)$ is composed of the two rings $R(P)$ and $R(Q)$ in exactly the same way as the ring~$R(K, K')$ was composed of the fields $K$ and~$K'$ \aSeite{14} ff. It follows that instead of studying the ring~$R(g)$ we can consider the two simpler rings $R(P)$ and $R(Q)$, whose base numbers are relatively prime \Example{41}complementary divisors of $g$. We can apply the same decomposition again to the new number rings $R(P)$ and $R(Q)$ and continue until the base numbers of all the resulting number rings have become prime powers~$p^{s}$. Finally, I will show that in these simplest number rings $R(p^{s})$, not only addition, subtraction, and multiplication but also division can be carried out without restriction and with unique results; these are therefore number fields in which all four elementary arithmetic operations can be carried out; and so we can replace the question of the properties of all number rings of $g$-adic numbers entirely with the study of certain number fields, a study that presents no difficulties in principle. For example, the theory of the hexadic numbers
\[
A_{6} = a_{0} + a_{1}·6 + a_{2}·6^{2} + \dots
\]
reduces to that of the dyadic and triadic numbers \Pg{72}
\begin{align*}
\bar{B}_{2} &= b_{0} + b_{1}·2 + b_{2}·2^{2} + \dots
\intertext{and}
\bar{C}_{3} &= c_{0} + c_{1}·3 + c_{2}·3^{2} + \dots.
\end{align*}

For example, the hexadic number $1\MathOrd{,}50321$ is uniquely determined by its dyadic value $1\MathOrd{,}1100100110101$ and its triadic value $1\MathOrd{,}10110021$, which we express by the equation
\[
1\MathOrd{,}50321_{6}
  = (1\MathOrd{,}1100100110101_{2},\ 1\MathOrd{,}10110021_{3}).
\]

Likewise, for the two decadic numbers
\[
5\MathOrd{,}213023\dots_{10} \quad\text{and}\quad 2\MathOrd{,}110100\dots_{10}
\]
we have the two equations
\begin{align*}
5\MathOrd{,}213023\dots_{10}
  &= (1\MathOrd{,}010110\dots_{2},\ 0\MathOrd{,}000000\dots_{5})\\
2\MathOrd{,}110100\dots_{10}
  &= (0\MathOrd{,}000000\dots_{2},\ 2\MathOrd{,}240130\dots_{5}).
\end{align*}

\Sect{5-2}{\S~2.}{The relations between $g$-adic numbers with different base numbers.}{§ 2. The relations between g-adic numbers with different base numbers.}

Before carrying out the reduction of our problem just outlined, I will make a few almost self-evident remarks about the relations between $g$-adic numbers with different base numbers.

If
\[
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots
\]
is any $g$-adic number, assumed integral only for simplicity, and
\[
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1}g,\ \dots
\]
are its successive approximate values, then in general
\[
A^{(i)} - A^{(i-1)} = a_{i}g^{i} \quad(i = 1, 2, \dots),
\]
so that we get the following representation of the number~$A$ in terms of its approximate values:
\[
A = A^{(0)} + (A^{(1)} - A^{(0)}) + (A^{(2)} - A^{(1)}) + \dots.
\]
We can just as well represent $A$, for example, in terms of the approximate values \Pg{73}
\[
A^{(2)},\quad A^{(5)},\quad A^{(8)},\quad A^{(11)},\ \dots
\]
in the form
\begin{gather*}
A = A^{(2)} + (A^{(5)} - A^{(2)}) + (A^{(8)} - A^{(5)}) + \dots \\
  = (a_{0} + a_{1}g + a_{2}g^{2})
  + (a_{3} + a_{4}g + a_{5}g^{2})g^{3}
  + (a_{6} + a_{7}g + a_{8}g^{2})g^{6} + \dots,
\end{gather*}
that is, as a number with base number~$g^{3}$, as follows directly from the definition of equality. More generally, in the same way we find a representation of $A$ in terms of the approximate values
\[
A^{(k-1)},\quad A^{(2k-1)},\quad A^{(3k-1)},\ \dots,
\]
where $k$ denotes any positive integer, in the form
\begin{gather*}
A = A^{(k-1)} + (A^{(2k-1)} - A^{(k-1)}) + (A^{(3k-1)} - A^{(2k-1)}) + \dots \\
  = (a_{0} + a_{1}g + \dots + a_{k-1}g^{k-1})
  + (a_{k} + a_{k+1}g + \dots + a_{2k-1}g^{k-1})g^{k} \\
  + (a_{2k} + a_{2k+1}g + \dots + a_{3k-1}g^{k-1})g^{2k} + \dots;
\end{gather*}
thus the $g$-adic number~$A$ is represented as a series in successive powers of the base number~$g^{k}$.

Conversely, of course, every $g^{k}$-adic number
\[
A = a^{(0)} + a^{(1)}g^{k} + a^{(2)}g^{2k} + \dots
\]
can be viewed as a series in successive powers of $g$ with nonreduced coefficients, in which, in particular, the coefficients of $g$,~$g^{2}$,~\dots~$g^{k-1}$, $g^{k+1}$,~\dots\ are all zero, and this series can then be converted into its reduced form. Hence, in particular:
\begin{Theorem}
If the base number $g = p^{k}$ is a prime power, then all numbers with base number~$p^{k}$
\[
A = a_{0} + a_{1}p^{k} + a_{2}p^{2k} + \dots
\]
can also be represented as $p$-adic numbers, that is, in the form
\[
A = a^{(0)} + a^{(1)}p + a^{(2)}p^{2} + \dots.
\]
\end{Theorem}

For example, the number
\[
800 = 8 + 7·9 + 0·9^{2} + 1·9^{3} = 8,701 \ (9)
\]
\Pg{74} can also be written as
\[
800 = (2 + 2·3) + (1 + 2·3)3^{2} + (0 + 0·3)·3^{4} + 1·3^{6} = 2\MathOrd{,}212001 \ (3);
\]
likewise, the representation of $-\frac{1}{15}$ for the base number~$25$,
\[
-\tfrac{1}{15}
  = \tfrac{15}{25} + 16 + 16·25 + 16·25^{2} + \dots
  = 15\,16\MathOrd{,}16\,16\,16\dots\ (25),
\]
gives the pentadic representation of~$-\frac{1}{15}$:
\begin{gather*}
-\tfrac{1}{15}
  = (0 + 3·5)·5^{-2} + (1+ 3·5) + (1 + 3·5)5^{2} + \dots \\
  = 31\MathOrd{,}3131 \dots\ (5).
\end{gather*}

If, further, $g$~and~$g'$ are two base numbers that contain the same prime factors $p$,~$q$,~\dots~$r$, only to different powers, then there is certainly a lowest power~$g^{k}$ of~$g$ divisible by $g'$ and likewise a lowest power~$g'^{k'}$ of~$g'$ that is a multiple of $g$. We see at once that every $g$-adic number~$A$ can also be represented as a $g'$-adic number, and conversely every $g'$-adic number as a $g$-adic number. For we have
\begin{gather*}
A = A^{(k-1)} + (A^{(2k-1)} - A^{(k-1)}) + (A^{(3k-1)} - A^{(2k-1)}) + \dots \\
  = a_{0}' + a_{1}'g' + a_{2}'g'^{2} + \dots,
\end{gather*}
since the differences above,
\[
(A^{(2k-1)} - A^{(k-1)}),\quad
(A^{(3k-1)} - A^{(2k-1)}),\ \dots,
\]
are divisible, in order, by $g^{k}$,~$g^{2k}$,~\dots, and hence by $g'$,~$g'^{2}$~\dots. Conversely, for a $g'$-adic number~$A'$ we have in the same way
\begin{gather*}
A' = A'^{(k'-1)} + (A'^{(2k'-1)} - A'^{(k'-1)})
  + (A'^{(3k'-1)} - A'^{(2k'-1)}) + \dots \\
  = a_{0} + a_{1}g + a_{2}g^{2} + \dots,
\end{gather*}
that is, $A'$ can also be represented as a $g$-adic number. From this we draw the following consequence, which is important in practice:
\begin{Theorem}
In studying arbitrary $g$-adic numbers, we can replace the base number $g = p^{h}q^{k} \dots r^{l}$ by the \Example{65}reduced base number $g_{0} = pq \dots r$, which contains the same prime factors as~$g$, but each only to the first power.
\end{Theorem}

For example, the reduced number corresponding in this sense to $12 = 2^{2}·3$ is $2·3 = 6$. Since $12^{1}$ is divisible by~$6$, we have $k = 1$. Thus, for example, \Pg{75}
\begin{align*}
-\tfrac{5}{12}
  &= 7·12^{-1} + 11 + 11·12 + 11·12^{2} + \dots \\
  &= 21·6^{-2} + 11 + 22·6 + 44·6^{2} + \dots \\
  &= \begin{aligned}[t]
    (3 + 3·6) 6^{-2} + (5 + 1·6) &+ (4 + 3·6)·6 \\
    &\quad+ (2 + 1·6 + 1·6^{2}) 6^{2} + \dots
  \end{aligned} \\
  &= 3·6^{-2} + 3·6^{-1} + 5 + 5·6 + 5·6^{2} + \dots;
\end{align*}
so instead of studying the number $7\,11\MathOrd{,}\,11\,11\dots\ (12)$ we can just as well study the hexadic number $3\,3\,5\MathOrd{,}\,5\,5\dots\ (6)$.

On the basis of these considerations we will give the following \emph{extended definition of equality of two numbers}
\[
A = a_{0} + a_{1}g + \dots\ (g),\quad
A' = a_{0}' + a_{1}'g' + \dots\ (g')
\]
\emph{whose base numbers $g$~and~$g'$ are different}. Here too we consider the two sequences of approximate values
\begin{alignat*}{3}
A^{(0)}  &= a_{0},       &A^{(1)}  &= a_{0}  + a_{1}g,\quad && \dots \ (g) \\
A'^{(0)} &= a_{0}',\quad &A'^{(1)} &= a_{0}' + a_{1}'g',    && \dots \ (g')
\end{alignat*}
and call $A$ and $A'$ \so{equal for the domain of~$g'$} if their approximate values of sufficiently high order are congruent to each other for every power of $g'$ as modulus, however high. Likewise, $A$~and~$A'$ will be called \so{equal for the domain of~$g$} if the corresponding congruences hold for every power of $g$.

Thus, for example, the two numbers considered earlier,
\begin{align*}
A  &= A^{(0)} + (A^{(1)} - A^{(0)}) + (A^{(2)\Sic{16}} - A^{(1)}) + \dots \ (g) \\
A' &= A^{(2)} + (A^{(5)} - A^{(2)}) + (A^{(8)} - A^{(5)}) + \dots \ (g^{3}),
\end{align*}
the first a number with base number~$g$ and the second one with base number~$g^{3}$, are by this new definition equal to each other both for the domain of $g$ and for that of~$g^{3}$. For their respective approximate values are
\[
A^{(0)},\ A^{(1)},\ A^{(2)},\ A^{(3)},\ \dots \quad\text{and}\quad
A^{(2)},\ A^{(5)},\ A^{(8)},\ A^{(11)},\ \dots,
\]
and for any power of either $g$ or $g^{3}$ as modulus, however high, these eventually become congruent to each other. More generally, if $g^{k}$ is divisible by $g'$, then the two numbers \Pg{76}
\begin{gather*}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots \ (g) \\
A' = A^{(k-1)} + (A^{(2k-1)} - A^{(k-1)}) + (A^{(3k-1)} - A^{(2k-1)}) + \dots \ (g'),
\end{gather*}
the second of which, by the last result, is equal to a $g'$-adic number for the domain of $g'$, are equal to each other for this domain, because the approximate values of $A$~and~$A'$
\begin{gather*}
A^{(0)},\ A^{(1)},\ A^{(2)},\ \dots \\
A^{(k-1)},\ A^{(2k-1)},\ A^{(3k-1)},\ \dots
\end{gather*}
become congruent to each other for every power of $g'$ as modulus, however high, once the indices are sufficiently large.

A ring~$R(g')$ of $g'$-adic numbers will be called a \so{subdomain} of another ring~$R(g)$ of $g$-adic numbers\Sic{17} if to every number~$A$ in $R(g)$ there corresponds a number $A'$ in $R(g')$ equal to it for the domain of $g'$. If, then, $A$~and~$B$ are any two numbers in~$R(g)$, and $A'$~and~$B'$ are the numbers in the subdomain~$R(g')$ equal to them, then the numbers $A + B$, $A - B$,~$AB$ are plainly equal, respectively, to the numbers $A' + B'$, $A' - B'$,~$A'B'$ in the subdomain.

\begin{Theorem}
If $R(g)$ is a subdomain of $R(g')$ and, conversely, $R(g')$ is also a subdomain of~$R(g)$, the two rings will be called \so{equal}; I write this relation in the form
\[
R(g) = R(g').
\]
\end{Theorem}

From what we have just shown, $R(g) = R(g')$ if the two base numbers $g$~and~$g'$ contain the same prime factors, that is, if $g^{k}$ is divisible by $g'$ and $g'^{k'}$ by $g$. In particular, for example,
\[
R(p^{k}) = R(p),\quad
R(p^{k}q^{l} \dots r^{m}) = R(pq \dots r).
\]

On the other hand, $R(P)$ is a \emph{proper} subdomain of~$R(g)$ if the base number~$P$ is a divisor of $g$ that leaves out at least one prime factor of $g$. For to every $g$-adic number~$A$ there then corresponds a uniquely determined $P$-adic number~$\alpha$ equal to it for the domain of $P$. Indeed, if
\[
g = PQ,
\]
then \Pg{77}
\begin{gather*}
A = a_{0} + a_{1}g + a_{2}g^{2} + \dots
  = a_{0} + (a_{1} Q) P +(a_{2} Q^{2}) P^{2} + \dots \\
  = \alpha_{0} + \alpha_{1} P + \alpha_{2} P^{2} + \dots
  = \alpha\ (P),
\end{gather*}
where in general $\alpha_{i} = a_{i} Q^{i}$. $\alpha$ is then a uniquely determined $P$-adic number; for any two numbers $\alpha$~and~$\alpha'$ equal to $A$ for the domain of $P$ are equal to each other for that domain, precisely because they are both equal to $A$ for that domain. As we have already said, we will call~$\alpha$ the \so{value of $A$ for the domain of~$P$}.

Thus to every number~$A$ in $R(g)$ there corresponds an equal~$\alpha$ in $R(P)$, but the converse does not hold. For a $P$-adic number
\[
\alpha = \alpha_{0} + \alpha_{1} P + \alpha_{2} P^{2} + \dots
\]
has approximate values that can be considered approximate values of a $g$-adic number only if, as the index~$i$ increases, each term~$\alpha_{i} P^{i}$ of sufficiently high order becomes divisible by every power of $g = PQ$, however high. But in general this is not the case as soon as $Q$ contains even one prime factor that does not occur in $P$. In this case, then, $R(P)$ really is a proper subdomain of~$R(g)$. For example, to the triadic number
\[
\alpha = 3 + (5·2)·3
  + (3·2^{2})3^{2}
  + (5·2^{3})3^{3}
  + (3·2^{4})3^{4} + \dots
\]
there does correspond the equal hexadic number
\[
A = 3 + 5·6 + 3·6^{2} + 5·6^{3} + 3·6^{4} + \dots,
\]
whereas for the triadic number
\[
\bar{\alpha} = 3 + 5·3 + 3·3^{2} + 5·3^{3} + \dots
\]
there is no equal hexadic number.

Likewise, there is plainly a uniquely determined $Q$-adic value of the $g$-adic number~$A$ given above, namely the number
\[
\beta = \beta_{0} + \beta_{1} Q + \beta_{2} Q^{2} + \dots
  = a_{0} + (a_{1} P)Q + (a_{2} P^{2})Q^{2} + \dots,
\]
where in general, then, $\beta_{i} = a_{i} P^{i}$. But here too the converse does not hold, so $R(Q)$ is likewise a proper subdomain of~$R(g)$.

\Sect{5-3}{\Pg{78}\S~3.}{The decomposition of the ring~$R(g)$ into the two rings $R(P)$ and $R(Q)$.}{§ 3. The decomposition of the ring R(g) into the two rings R(P) and R(Q).}

I now want to examine how the numbers of a ring~$R(g)$ are related to those of a proper subdomain $R(P)$ whose base number~$P$ is a divisor of $g = PQ$. Here I may assume, without loss of generality, that the two complementary factors $P$~and~$Q$ are relatively prime, that is, that they have no prime factor in common. For if~$g$ has no repeated prime factors, as we are free to assume, this assumption holds for \emph{every} decomposition $g = PQ$ of $g$. By what we proved above, to every number~$A$ in $R(g)$ there then corresponds a uniquely determined $P$-adic number~$\alpha$ equal to it for the domain of $P$, namely the value of $A$ for the domain of~$P$.

Conversely, if a $P$-adic number
\[
\alpha = \alpha_{0} + \alpha_{1}P + \alpha_{2}P^{2} + \dots
\]
is given quite arbitrarily in the ring~$R(P)$, then, as we will now prove, there is at least one $g$-adic number
\[
X = x_{0} + x_{1}g + x_{2}g^{2} + \dots,
\]
for which $X = \alpha\ (P)$, so that this very number~$\alpha$ is the $P$-adic value of $X$. Indeed, if we want
\[
x_{0} + x_{1}PQ + x_{2}P^{2}Q^{2} + \dots
  = \alpha_{0} + \alpha_{1}P + \alpha_{2}P^{2} + \dots \ (P),
\]
we can first take $x_{0} = \alpha_{0}$. If we then drop the two equal numbers $\alpha_{0}$~and~$x_{0}$ and divide both sides by~$PQ$, the equation above can be written
\[
x_{1} + x_{2}PQ + \dots = Q^{-1} (\alpha_{1} + \alpha_{2}P + \dots) \ (P).
\]
Since $(P, Q) = 1$, $Q^{-1}$ is a number integral modulo~$P$ and can therefore be written as a reduced integral $P$-adic number. Multiplying out the right-hand side then gives a $P$-adic number:
\[
\beta_{1} + \beta_{2}P + \dots.
\]
In the resulting equation \Pg{79}
\[
x_{1} + x_{2}PQ + \dots = \beta_{1} + \beta_{2}P + \dots \ (P)
\]
we can again put $x_{1} = \beta_{1}$, after which exactly the same procedure as before gives us a new equation to determine the remaining $x_{i}$:
\[
x_{2} + x_{3}PQ + \dots = \gamma_{2} + \gamma_{3}P + \dots \ (P).
\]
If we continue in the same way, we can determine the unknown coefficients $x_{0}$,~$x_{1}$, $x_{2}$,~\dots\ as far as we like; that is, we get a well-defined $g$-adic number~$X$ whose $P$-adic value is equal to the arbitrarily chosen $P$-adic number~$\alpha$.

Likewise, of course, we can find a $g$-adic number~$Y$ whose $Q$-adic value equals any $Q$-adic number $\beta = \beta_{0} + \beta_{1}Q + \dots$ chosen at will.

In neither case, however, does the one requirement by itself determine the $g$-adic number~$X$ or~$Y$ uniquely; on the contrary, I will now show that we can always choose a $g$-adic number~$A$ so that its value for the domain of $P$ is equal to a $P$-adic number~$\alpha$ chosen quite arbitrarily, and its value for the domain of $Q$ is equal to any given $Q$-adic number $\beta$. Only when we impose both these conditions together is $A$ uniquely determined. I will thus prove the remarkable and important theorem:
\begin{Theorem}
In the ring~$R(g)$ of $g$-adic numbers there is a single number~$A$ whose values for the subdomains $R(P)$ and $R(Q)$ are any given $P$-adic and $Q$-adic numbers, respectively.
\end{Theorem}
The full proof of this fundamental theorem can be reduced to the proof of the following special case:
\begin{Theorem}
In the ring of $g$-adic numbers there is a number with value~$1$ for the domain of $P$ and value~$0$ for the domain of $Q$. From now on this number will be denoted by $1_{P}$.
\end{Theorem}

We can form such a $g$-adic number as follows. Since $(P, Q) = 1$, we can use \Eq{(2)} on \Seite{24} to find two integer multipliers $\lambda$~and~$\mu$ such that
\[
\mu Q - \lambda P = 1;
\]
then in \Pg{80}
\[
\xi = 1 + \lambda P = \mu Q
\]
we have a number that satisfies the two congruences
\[
\Tag{(1)}
\xi \equiv 1 \ (\mod.~P),\quad
\xi \equiv 0 \ (\mod.~Q).
\]
But it follows at once that the numbers of the sequence
\[
\xi,\ \xi^{g},\ \xi^{g^{2}},\ \xi^{g^{3}},\ \dots
\]
have the property that the following relations hold in general:
\[
\Tag{(2)}
\xi^{g^{i}} \equiv 1 \ (\mod.~P^{i+1}),\quad
\xi^{g^{i}} \equiv 0 \ (\mod.~Q^{i+1}).
\]
To begin with, the second set of congruences is plainly true, since by the second congruence~\Eq{(1)}, $\xi^{g^{i}}$ is even divisible by the much higher power $Q^{g^{i}}$ of $Q$. We prove the first set of congruences~\Eq{(2)} by induction, starting with the first assertion~\Eq{(1)} already proved for $i = 0$. Suppose, then, that for some particular value $i = k - 1$\Sic{18} we have already proved that
\[
\Tag{(3)}
\xi^{g^{k-1}} \equiv 1 \ (\mod.~P^{k}),
\]
which can also be written as
\[
\xi^{g^{k-1}} = 1 + h P^{k}.
\]
If we raise this equation to the \Ordsup{$g$}{th}${}={}$\Ordsup{$(PQ)$}{th} power and expand the right-hand side by the binomial theorem, we get
\[
\xi^{g^{k}} = (1 + h P^{k})^{PQ}
  = 1 + PQh P^{k} + \frac{PQ(PQ - 1)}{1·2}h^{2}P^{2k} + \dots,
\]
where on the right all the terms after the second are divisible by at least the \Ordsup{$(2k)$}{th}~power of $P$. But since the second term on the right is divisible by $P^{k+1}$, and $2k \geqq k + 1$ always holds for $k \geqq 1$, congruence~\Eq{(3)} implies the other congruence
\[
\xi^{g^{k}} \equiv 1 \ (\mod.~P^{k+1}).
\]
And since by the first congruence~\Eq{(1)} relation~\Eq{(3)} holds for $k = 1$, we have indeed shown that the first set of congruences~\Eq{(2)} holds in general as well. \Pg{81}

From the powers $\xi$,~$\xi^{g}$,~$\xi^{g^{2}}$,~\dots\ of $\xi$ we can easily form a $g$-adic number with value one for the domain of $P$ and value zero for the domain of $Q$, namely
\[
\Tag{(4)}
1_{P} = \xi + (\xi^{g} - \xi) + (\xi^{g^{2}} - \xi^{g}) + (\xi^{g^{3}} - \xi^{g^{2}}) + \dots.
\]
To show first of all that this series really does represent a $g$-adic number, it is enough to show that
\[
\xi^{g} - \xi = g\xi_{1},\quad
\xi^{g^{2}} - \xi^{g} = g^{2}\xi_{2},\ \dots,
\]
where $\xi_{1}$,~$\xi_{2}$,~\dots\ are integers. This is indeed the case: for by~\Eq{(2)}, for every $i \geqq 1$\; the numbers $\xi^{g^{i}}$ and $\xi^{g^{i-1}}$ are congruent to one modulo~$P^{i}$ and to zero modulo~$Q^{i}$, and so are congruent to each other for each modulus. Thus their difference $\xi^{g^{i}} - \xi^{g^{i-1}}$ is divisible by both $P^{i}$ and~$Q^{i}$, hence also by $P^{i}Q^{i} = g^{i}$, as we had to show. So $1_{P}$ can be written in the form
\[
1_{P} = \xi_{0} + \xi_{1}g + \xi_{2}g^{2} + \dots,
\]
that is, as a reduced or nonreduced $g$-adic number. Moreover, the \Ordsup{$i$}{th}~approximate value of~$1_{P}$,
\[
1_{P}^{(i)} = \xi_{0} + \xi_{1} g + \dots + \xi_{i} g^{i}
  = \xi + (\xi^{g} - \xi) + \dots + (\xi^{g^{i}} - \xi^{g^{i-1}}) = \xi^{g^{i}},
\]
is by \Eq{(2)} congruent to~$1$ modulo~$P^{i+1}$ and to zero modulo~$Q^{i+1}$; that is, by the definition of equality, we do indeed have
\[
\Tag{(5)}
1_{P} = 1\ (P),\quad
1_{P} = 0\ (Q).
\]

In just the same way, of course, we can find a $g$-adic number~$1_{Q}$ such that
\[
\Tag{(5^{a})}
1_{Q} = 0\ (P),\quad
1_{Q} = 1\ (Q).
\]

Finally, we can now also find a $g$-adic number~$X_{P}$ whose value for the domain of $P$ equals any given $P$-adic number~$\alpha$, while its value for the domain of $Q$ is zero. For if, by the procedure explained \aSeite{78}~ff., we find a $g$-adic number~$X$ with $X = \alpha\ (P)$, leaving the $Q$-adic value of $X$ unspecified, then the $g$-adic number
\[
X_{P} = X·1_{P}
\]
\Pg{82} has the two required properties. For we have
\[
X_{P} = X·1_{P} = \alpha·1 = \alpha\ (P),\quad
X_{P} = X·1_{P} = X·0 = 0\ (Q).
\]

In exactly the same way we can find a $g$-adic number~$X_{Q}$ that is equal to zero for the domain of $P$, and for the domain of $Q$ is equal to any given $Q$-adic number $\beta = \beta_{0} + \beta_{1}Q + \dots$.

Now the number $X = X_{P} + X_{Q}$, formed by adding these two $g$-adic numbers, plainly has the property that its values for the domains of $P$~and~$Q$ are $\alpha$~and~$\beta$, respectively. Indeed,
\[
X = X_{P} + X_{Q} = \alpha + 0 = \alpha\ (P),\quad
X = X_{P} + X_{Q} = 0 + \beta\ (Q).
\]

So there really is always such a $g$-adic number. But there can be no more than \emph{one} number meeting both requirements. For if $X'$ were a second such number, then the difference $Y = X - X'$ would be a $g$-adic number equal to $\alpha - \alpha = 0$ for the domain of $P$, and to $\beta - \beta$, so also to zero, for the domain of $Q$. Now such a number~$Y$ must be equal to zero for the domain of $g$ as well. For its approximate values of sufficiently high order must be congruent to zero for every power of $P$ and of~$Q$ as modulus, however high, hence for every such power of $PQ = g$ as well. That is, we do indeed have $Y = 0$ and thus $X = X'\ (g)$, as we were to prove. In particular, then, the $g$-adic numbers $1_{P}$~and~$1_{Q}$ formed earlier, as well as the numbers $X_{P}$~and~$X_{Q}$, are \emph{uniquely} determined by the conditions imposed on them.

Thus if $A_{g}$ is any $g$-adic number and $A_{P}$~and~$A_{Q}$ are the uniquely determined $g$-adic numbers for which
\begin{alignat*}{4}
A_{P} &= A_{g}\ &&(P),\quad &A_{P} &= 0      &&(Q) \\
A_{Q} &= 0      &&(P),      &A_{Q} &= A_{g}\ &&(Q),
\end{alignat*}
then, as we already explained in §~1 of this chapter, $A_{g}$ can indeed be represented as follows:
\[
A_{g} = (A_{P}, A_{Q}),
\]
since $A_{P}$ equals the value of $A$ for the domain of $P$, and $A_{Q}$ its value for the domain of~$Q$. But these values $A_{P}$ and $A_{Q}$ are also chosen \Pg{83} to be zero for the domains of $Q$ and of~$P$, respectively, so by the proof just given we have the much simpler equation
\[
A_{g} = A_{P} + A_{Q}.
\]
Conversely, if
\[
\alpha_{P} = a_{0} + a_{1} P + \dots \ (P),\quad
\alpha_{Q} = a'_{0} + a'_{1} Q + \dots \ (Q)
\]
are any two numbers at all in the rings $R(P)$ and $R(Q)$, then there is a single pair $(A_{P}, A_{Q})$ of $g$-adic numbers for which
\begin{alignat*}{4}
A_{P} &= \alpha_{P}\ &&(P),\quad &A_{P} &= 0           &&(Q) \\
A_{Q} &= 0           &&(P),      &A_{Q} &= \alpha_{Q}\ &&(Q),
\end{alignat*}
and the number
\[
A = A_{P} + A_{Q}
\]
formed from them by ordinary addition is the uniquely determined number whose values for the domain of $P$ and for the domain of $Q$ are $\alpha_{P}$ and $\alpha_{Q}$, respectively.

Finally, if
\[
A = A_{P} + A_{Q}, \quad
B = B_{P} + B_{Q}
\]
are any two $g$-adic numbers in this representation by \Example{43}components, then by the general rules of arithmetic in the ring~$R(g)$ the sum, difference, and product of these two numbers satisfy the equations
\[
\Tag{(6)}
\begin{aligned}
A + B &= (A_{P} + B_{P}) + (A_{Q} + B_{Q}) \\
A - B &= (A_{P} - B_{P}) + (A_{Q} - B_{Q}) \\
AB &= (A_{P}B_{P}) + (A_{Q}B_{Q}).
\end{aligned}
\]
Here we should also note that in the last equation the two products $A_{P}B_{Q}$ and $A_{Q}B_{P}$, which would otherwise appear, are both zero for the domain of $g$, since, for example,
\[
A_{P}B_{Q} = A_{P}·0 = 0\ (P),\quad
A_{P}B_{Q} = 0·B_{Q} = 0\ (Q).
\]

We also see at once that the numbers in parentheses on the right in~\Eq{(6)} are the $P$- and $Q$-components of $A + B$, $A - B$, and $AB$, in that order. That is, for example, \Pg{84}
\[
\Tag{(6^{a})}
\begin{aligned}
(A + B)_{P} &= A_{P} + B_{P}, \\
(A - B)_{P} &= A_{P} - B_{P}, \\
   (AB)_{P} &= A_{P}   B_{P}
\end{aligned}
\rlap{\quad (g)},
\]
and the corresponding equations hold for the $Q$-components. Indeed, for example,
\begin{alignat*}{2}
A_{P} + B_{P} &= &A + B\ &(P) \\
A_{P} + B_{P} &= &    0\ &(Q),
\end{alignat*}
and these two equations uniquely determine the $P$-component $(A + B)_{P}$. From the uniqueness of the representation of $g$-adic numbers in normal form it follows that a number $A = A_{P} + A_{Q}$ is zero if and only if the two components are each zero. And from this it follows that two numbers $A = A_{P} + A_{Q}$ and $A' = A'_{P} + A'_{Q}$ are equal only if $A_{P} = A'_{P}$, $A_{Q} = A'_{Q}$.

Calculating the $g$-adic numbers $1_{P}$~and~$1_{Q}$ to several places by the method given \aSeite{80}~ff. would be difficult because of the high powers of $\xi$. In practice it is much easier to find approximate values of $1_{P}$~and~$1_{Q}$ of arbitrarily high order as follows. Since the two numbers $P^{k+1}$ and $Q^{k+1}$ are relatively prime for any $k$, we can use the Euclidean algorithm to find two integer multipliers $\lambda_{k}$~and~$\mu_{k}$ such that
\[
\Tag{(7)}
\lambda_{k} P^{k+1} + \mu_{k} Q^{k+1} = 1.
\]
So the two integers
\[
\Tag{(7^{a})}
\begin{alignedat}{4}
1^{(k)}_{P} &= 1 - \lambda_{k} &&P^{k+1} &&= \mu_{k}     &&Q^{k+1} \\
1^{(k)}_{Q} &= 1 - \mu_{k}     &&Q^{k+1} &&= \lambda_{k} &&P^{k+1}
\end{alignedat}
\]
are equal to the \Ordsup{$k$}{th}~approximate values of $1_{P}$~and~$1_{Q}$, respectively; for from the equation above we get the congruences
\begin{alignat*}{4}
1^{(k)}_{P} &\equiv 1\ &&(\mod.~P^{k+1}),\quad &1^{(k)}_{P} &\equiv 0\ &&(\mod.~Q^{k+1}) \\
1^{(k)}_{Q} &\equiv 0\ &&(\mod.~P^{k+1}),      &1^{(k)}_{Q} &\equiv 1\ &&(\mod.~Q^{k+1}).
\end{alignat*}

If, for example,
\[
g = 10 = 2·5,
\]
\Pg{85} so that $P = 2$, $Q = 5$, then the Euclidean algorithm applied to $(2^{5}, 5^{5}) = (32, 3125)$ readily gives the equation
\[
293·2^{5} - 3·5^{5} = 1.
\]
So the \Ordsup{$4$}{th}~approximate values of $1_{2}$~and~$1_{5}$ are given by the equations
\begin{alignat*}{2}
1_{2}^{(4)} &= 1 -{}& 293·2^{5} &= -9375 \\
1_{5}^{(4)} &= 1 +{}&   3·5^{5} &= +9376.
\end{alignat*}
If, then, we write $1_{2}$ and $1_{5}$ as decadic numbers, with the digits thus in reverse order, we get
\[
\begin{aligned}
1_{2} &= -5\MathOrd{,}7390\dots = +5\MathOrd{,}2609\dots  \\
1_{5} &= +6\MathOrd{,}7390\dots = +6\MathOrd{,}7390\dots.
\end{aligned}
\quad(10).
\]

For a second example, let
\[
g = 6 = 2·3, \quad\text{so}\quad P = 2,\ Q = 3;
\]
then applying the Euclidean algorithm to the numbers $(2^{7}, 3^{7}) = (128, 2187)$ gives at once the equation
\[
35·3^{7} - 598·2^{7} = 1.
\]

So as the sixth approximate value of~$1_{2}$ we get
\[
1_{2}^{(6)} = 1 + 598·2^{7} = 76545,
\]
and if we write this as a hexadic number by the method given \aSeite{49}, we have
\[
\Tag{(8)}
1_{2} = 3\MathOrd{,}\,1\,2\,0\,5\,3\,1\dots\ (6).
\]
There is no need to calculate the second component of one,~$1_{3}$, separately, since in general we always have
\[
1 = 1_{P} + 1_{Q}, \quad\text{so}\quad
1_{Q} = 1 - 1_{P}\ (g).
\]
So in this case
\[
\Tag{(8^{a})}
1_{3} = 1 - 1_{2} = 4\MathOrd{,}\,4\,3\,5\,0\,2\,4\dots\ (6).
\]

Once we know the representation
\[
\Tag{(9)}
1 = 1_{P} + 1_{Q}\ (g)
\]
\Pg{86} of one in normal form, the corresponding representation of any other $g$-adic number~$A$ follows at once simply by multiplying equation~\Eq{(9)} above by $A$. For in the equation
\[
A = A·1_{P} + A·1_{Q} \ (g),
\]
for example, $A·1_{P}$ is indeed equal to~$A_{P}$, since for this product we have
\[
A·1_{P} = A·1 = A\ (P),\quad
A·1_{P} = A·0 = 0\ (Q),
\]
and these two equations uniquely determine~$A_{P}$.

So, for example, simply by multiplying the equation
\[
1 = 3\MathOrd{,}\,1\,2\,0\,5\,3\,1\dots + 4\MathOrd{,}\,4\,3\,5\,0\,2\,4\dots\ (6)
\]
that follows from \Eq{(8)} and~\Eq{(8^{a})}, we get the following representation of the number $44 = 2\MathOrd{,}11\ (6)$ in normal form:
\[
2\MathOrd{,}11 = 0\MathOrd{,}\,0\,3\,4\,0\,1\,0\dots + 2\MathOrd{,}\,1\,4\,1\,5\,4\,5\dots.\ (6).
\]

\Sect{5-4}{\S~4.}{The decomposition of the ring $R(g)$ into the rings~$R(p)$, $R(q)$,~\dots, whose base numbers are primes. The representation of the $g$-adic numbers in additive and multiplicative normal form.}{§ 4. The decomposition of the ring R(g) into the rings R(p), R(q), …, whose base numbers are primes. The representation of the g-adic numbers in additive and multiplicative normal form.}

In exactly the same way as in the preceding section, any $g$-adic number can now be represented, for each decomposition of $g$ into more than two factors relatively prime to one another, as a sum of more than two components. I will give this decomposition at once for the final decomposition that $g$ allows. As we saw at the bottom of \Seite{74}, we may assume without loss of generality that each prime divisor of $g$ occurs only once. Let
\[
\Tag{(1)}
g = p·q \dots r
\]
be the factorization of $g$ into its primes. If $P = q \dots r$ is then the factor of~$g$ complementary to $p$, $g = pP$ is one of the decompositions considered in the preceding section. So by the method given there we can form a $g$-adic number~$1_{p}$ that is equal to~$1$ for the domain of $p$ and zero for the domain of $P = q \dots r$, and hence \Pg{87} also for the domain of each of the primes $q$,~\dots~$r$ other than $p$.

If then $\alpha = \alpha_{0} + \alpha_{1} p + \dots$ is an arbitrary $p$-adic number, we can, as we have already proved, form a $g$-adic number~$X$ equal to $\alpha$ for the domain of $p$. Then
\[
X_{p} = X·1_{p}
\]
is the uniquely determined $g$-adic number equal to~$\alpha$ for the domain of $p$ and to zero for the domain of each of the other primes $q$,~\dots~$r$. Likewise, using the decomposition $g = q\ (p \dots r) = qQ$, we can form a $g$-adic number~$X_{q}$ equal, for the domain of $q$, to any given $q$-adic number $\beta = \beta_{0} + \beta_{1} q + \dots$, while for the domain of each of the remaining primes $p$,~\dots~$r$ it is zero, and so on. If, then, the $g$-adic numbers $X_{q}$,~\dots~$X_{r}$ play the same part for the primes $q$,~\dots~$r$ as $X_{p}$ does for~$p$, then
\[
\Tag{(2)}
X = X_{p} + X_{q} + \dots + X_{r}
\]
is a $g$-adic number whose values for the domains of~$p$, of $q$,~\dots, of~$r$ are the arbitrarily prescribed values $\alpha$,~$\beta$,~\dots~$\gamma$, respectively. Conversely, every $g$-adic number~$A$ can be expressed as such a sum
\[
\Tag{(2^{a})}
A = A_{p} + A_{q} + \dots + A_{r}
\]
in which, for example, the first component is determined by the equations
\[
\Tag{(2^{b})}
A_{p} = A\ (p),\quad
A_{p} = 0\ (q),\ \dots\quad
A_{p} = 0\ (r).
\]
In this general case too a $g$-adic number can be represented in this way in only one way. For if
\[
\begin{aligned}
A &= A_{p}  + A_{q}  + \dots + A_{r}   \\
  &= A'_{p} + A'_{q} + \dots + A'_{r}
\end{aligned}
\quad(g)
\]
were two different representations of the same number~$A$, then by subtraction we would have
\begin{alignat*}{3}
0 &= (A_{p} - A'_{p}) &&+ (A_{q} - A'_{q}) &&+ \dots + (A_{r} - A'_{r}) \\
  &=  B_{p}           &&+  B_{q}           &&+ \dots + B_{r},
\end{alignat*}
\Pg{88} where the $g$-adic numbers $B_{p} = A_{p} - A'_{p}$,~\dots\ would not all be zero, while for $B_{p}$, for example, the equations
\[
B_{p} = A - A = 0\ (p),\quad
B_{p} = 0\ (q),\ \dots\quad
B_{p} = 0\ (r)
\]
would have to hold. But it follows from them that $B_{p} = 0\ (g)$, that is, that $A_{p} = A'_{p}$ must hold. The same is true of all the other numbers $A_{q}$,~\dots~$A_{r}$.

\begin{Theorem}
Thus if $g$ is any base number and $p$,~$q$,~\dots~$r$ are all the distinct prime factors of $g$, every $g$-adic number~$A$ can be represented in one way only in the form
\[
\Tag{(3)}
A = A_{p} + A_{q} + \dots + A_{r}\ (g),
\]
in which the $g$-adic numbers $A_{p}$,~\dots\ are uniquely determined by the equations
\[
\Tag{(3^{a})}
A_{p} = A\ (p),\quad
A_{p} = 0\ (q),\ \dots\quad
A_{p} = 0\ (r),
\]
and so on. Conversely, if $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ are arbitrarily given $p$-adic, $q$-adic,~\dots\ $r$-adic numbers, respectively, then in the ring~$R(g)$ there is a single number~$A$ whose values for the domains of $p$,~$q$,~\dots~$r$ are $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$, in that order.

We will call the uniquely determined numbers $A_{p}$,~$A_{q}$,~\dots~$A_{r}$ in the equation above, for short, the \so{$p$-component}, \so{$q$-component},~\dots\ \so{$r$-component} of $A$. The representation~\Eq{(3)} of a number~$A$ as a sum of its components will be called its \so{\Example{3}additive normal form}.
\end{Theorem}

If then
\[
\Tag{(4)}
\begin{aligned}
A &= A_{p} + A_{q} + \dots + A_{r} \\
B &= B_{p} + B_{q} + \dots + B_{r}
\end{aligned}
\]
gives the representation of any two $g$-adic numbers in normal form, equations
\[
\Tag{(4^{a})}
\begin{aligned}
A ± B &= (A_{p} ± B_{p}) + (A_{q} ± B_{q}) + \dots + (A_{r} ± B_{r}) \\
   AB &= A_{p}B_{p} + A_{q}B_{q} + \dots +A_{r}B_{r}
\end{aligned}
\]
give the sum, difference, and product of $A$~and~$B$ in the same form; for $A_{p} ± B_{p}$, for example, is a $g$-adic number equal, for the domain \Pg{89} of $p$, to the $p$-adic value of $A ± B$, and equal to zero for the domain of every other prime divisor of $g$. For the second equation we must also bear in mind that products of components with different labels, such as~$A_{p}B_{q}$, vanish because they are equal to zero for the domain of \emph{every} divisor of $g$.

Thus if
\[
(\alpha_{p}, \alpha_{q}, \dots \alpha_{r}) \quad\text{and}\quad
(\beta_{p}, \beta_{q}, \dots \beta_{r})
\]
are two systems of arbitrary numbers in the rings $R(p)$,~$R(q)$,~\dots~$R(r)$, and $A$~and~$B$ are the uniquely determined $g$-adic numbers whose values for those subdomains are $(\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ and $(\beta_{p}, \beta_{q}, \dots \beta_{r})$, respectively, then the systems of values
\[
(\alpha_{p} ± \beta_{p}, \alpha_{q} ± \beta_{q}, \dots \alpha_{r} ± \beta_{r}) \quad\text{and}\quad
(\alpha_{p}\beta_{p}, \alpha_{q}\beta_{q}, \dots \alpha_{r}\beta_{r})
\]
have as their uniquely determined $g$-adic numbers
\[
A ± B \quad\text{and}\quad AB.
\]

Alongside the representation of all $g$-adic numbers in additive normal form just introduced, I now introduce a \so{multiplicative normal form} for these numbers, which will be of great importance later. It follows directly from the additive decomposition of the $g$-adic numbers, with the help of the following simple theorem:
\begin{Theorem}
If
\[
\Tag{(5)}
B = B_{p} + B_{q} + \dots + B_{r}\ (g)
\]
is the representation of any $g$-adic number in additive normal form, then we always have the equation
\[
\Tag{(5^{a})}
1 + B = (1 + B_{p}) (1 + B_{q}) \dots (1 + B_{r})\quad (g).
\]
\end{Theorem}

We can see at once that this equation is correct by multiplying out its right-hand side and noting that every product~$B_{p}B_{q}$,~\dots\ of two or more components is always equal to zero.

If in this equation we put
\[
1 + B = A;\quad
1 + B_{p} = \frakA_{p},\ \dots\quad
1 + B_{r} = \frakA_{r},
\]
so that we have \Pg{90}
\[
B = A - 1;\quad
\frakA_{p} = 1 + (A - 1)_{p} = A_{p} + 1 - 1_{p},\ \dots,
\]
we get the following multiplicative decomposition of an arbitrary $g$-adic number~$A$:
\[
\Tag{(6)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r}\ (g).
\]
The components $\frakA_{p}$,~\dots~$\frakA_{r}$ are the $g$-adic numbers uniquely determined by the following equations:
\[
\Tag{(6^{a})}
\begin{alignedat}{6}
\frakA_{p} &= A\ &&(p),\quad &\frakA_{p} &= 1  &&(q),\ \dots\quad &\frakA_{p} &= 1  &&(r) \\
\frakA_{q} &= 1  &&(p),      &\frakA_{q} &= A\ &&(q),\ \dots\quad &\frakA_{q} &= 1  &&(r) \\
           & \vdots \\
\frakA_{r} &= 1  &&(p),      &\frakA_{r} &= 1  &&(q),\ \dots\quad &\frakA_{r} &= A\ &&(r).
\end{alignedat}
\]
For $\frakA_{p}$, for example, the correctness of these equations follows at once if we consider the equation
\[
\frakA_{p} = A_{p} + 1 - 1_{p}\ (g)
\]
in turn for the domains of $p$,~$q$,~\dots~$r$.

For example, from the equations derived \aSeite{85}~ff.\ for the domain of hexadic numbers,
\begin{align*}
  1 &= \PadTo{A_{2}}{1_{2}} + \PadTo{A_{3}}{1_{3}}
     = 3\MathOrd{,}\,1\,2\,0\,5\,3\,1\dots
     + 4\MathOrd{,}\,4\,3\,5\,0\,2\,4\dots\ (6)  \\
  A = 2\MathOrd{,}11
   &= A_{2} + A_{3}
    = 0\MathOrd{,}\,0\,3\,4\,0\,1\,0\dots
    + 2\MathOrd{,}\,1\,4\,1\,5\,4\,5\dots\ (6): \\
  \frakA_{2} &= A_{2} + 1 - 1_{2} = 4\MathOrd{,}\,4\,0\,4\,1\,3\,4 \dots \\
  \frakA_{3} &= A_{3} + 1 - 1_{3} = 5\MathOrd{,}\,2\,0\,2\,4\,2\,1 \dots\
  \smash{\raisebox{0.5\baselineskip}{(6),}},
\end{align*}
we get the following multiplicative representation of the hexadic number~$2\MathOrd{,}\,11$:
\[
2\MathOrd{,}11 = (4\MathOrd{,}\,4\,0\,4\,1\,3\,4\dots)\
                 (5\MathOrd{,}\,2\,0\,2\,4\,2\,1\dots)\quad (6),
\]
which we can check directly by multiplying out.

Conversely, if
\[
\alpha_{p},\ \alpha_{q},\ \dots\ \alpha_{r}
\]
are arbitrarily given $p$-adic, $q$-adic,~\dots\ $r$-adic numbers, then the uniquely determined $g$-adic number~$A$ that is equal for the \Pg{91} domains of $p$,~$q$,~\dots~$r$ to $\alpha_{p}$,~$\alpha_{q}$,\dots $\alpha_{r}$, respectively, can now be written in multiplicative normal form as well, and in only one way. Indeed,
\[
\Tag{(7)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r},
\]
where, for example, $\frakA_{p}$ is the $g$-adic number uniquely determined by the equations
\[
\Tag{(7^{a})}
\frakA_{p} = \alpha_{p}\ (p),\quad
\frakA_{p} = 1\ (q),\ \dots\quad
\frakA_{p} = 1\ (r).
\]

In what follows I will call the component $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ of $A$ in this multiplicative normal form~\Eq{(6)} \emph{the factor of~$A$ corresponding to $p$,~$q$,~\dots~$r$}. Each is uniquely determined by equations~\Eq{(6^{a})}.

If
\[
\Tag{(8)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r},\quad
B = \frakB_{p} \frakB_{q} \dots \frakB_{r}\ (g)
\]
gives the representation of any two $g$-adic numbers in multiplicative normal form, then
\[
\Tag{(8^{a})}
AB = (\frakA_{p} \frakB_{p})
     (\frakA_{q} \frakB_{q}) \dots
     (\frakA_{r} \frakB_{r})\ (g),
\]
and we see at once that the products in parentheses on the right are the factors of $AB$ corresponding to $p$,~$q$,~\dots~$r$, so that, for example,
\[
(AB)_{p} = \frakA_{p} \frakB_{p}.
\]
Indeed, for this first product, for example, we have the equations
\[
\frakA_{p} \frakB_{p} = AB\ (p),\quad
\frakA_{p} \frakB_{p} = 1\ (q),\ \dots\quad
\frakA_{p} \frakB_{p} = 1\ (r),
\]
which uniquely determine the factor of~$AB$ corresponding to~$p$.

From the uniqueness of the representation of a number in multiplicative normal form, it follows, just as it did above at the bottom of \Seite{87} for the additive normal form, that two numbers
\[
A = \frakA_{p} \frakA_{q} \dots \frakA_{r},\quad
A'= \frakA'_{p}\frakA'_{q}\dots \frakA'_{r}\ (g)
\]
are equal if and only if
\[
\frakA_{p} = \frakA'_{p},\quad
\frakA_{q} = \frakA'_{q},\ \dots\quad
\frakA_{r} = \frakA'_{r}\ (g).
\]
\Pg{92}

In particular, zero decomposes multiplicatively as follows:
\[
\Tag{(9)}
0 = O_{p} O_{q} \dots O_{r}\ (g),
\]
where, for example, the $g$-adic number~$O_{p}$ is uniquely determined by the equations
\[
\Tag{(9^{a})}
O_{p} = 0\ (p),\quad
O_{p} = 1\ (q),\ \dots\quad
O_{p} = 1\ (r).
\]
I call each of these numbers $O_{p}$,~$O_{q}$,~\dots~$O_{r}$ \so{the factor corresponding to $p$,~$q$,~\dots~$r$} or \so{divisor of zero}.

A number~$A$ will be called a \so{\Example{74}divisor of zero} if it contains at least one of these factors of zero, that is, if, for example,
\[
A = O_{p} \frakA_{q} \dots \frakA_{r}\ (g).
\]
This is the case if and only if, for example, we have
\[
A = O_{p} = 0\ (p)
\]
in the equation above. Thus $A$ is a divisor of zero if and only if at least one of the values of $A$ for the domain of $p$,~$q$,~\dots~$r$ is zero. So only in this case, in the additive representation as well,
\[
A = A_{p} + A_{q} + \dots + A_{r},
\]
is at least one of the components zero. Each of these factors~$O_{p}$,~\dots\ will be called \so{a prime divisor of zero}. The following plainly correct theorem justifies this name.

\begin{Theorem}
A product of two $g$-adic numbers contains a prime divisor of zero if and only if at least one of the factors is divisible by that same divisor.
\end{Theorem}

\Sect{5-5}{\S~5.}{The classification of integral $g$-adic numbers into number classes modulo~$g$.}{§ 5. The classification of integral g-adic numbers into number classes modulo g.}

I will first use the representation of integral $g$-adic numbers in additive normal form that we found in the previous section \Pg{93} to divide them too into classes for this modulus, just as we did before with \emph{rational} numbers integral modulo~$g$.

Let
\[
\Tag{(1)}
g = p^{k} q^{l} \dots r^{m}
\]
be the factorization of the base number~$g$, and let
\[
\Tag{(2)}
A = A_{p} + A_{q} + \dots + A_{r}
\]
be the representation of an arbitrary $g$-adic number in additive normal form. I take each component to be written in its reduced form, and let
\[
\Tag{(2^{a})}
\begin{aligned}
A_{p} &= a_{p}^{(0)} + a_{p}^{(1)}g + a_{p}^{(2)}g^{2} + \dots \\
A_{q} &= a_{q}^{(0)} + a_{q}^{(1)}g + a_{q}^{(2)}g^{2} + \dots \\
\DotRow{2} \\
A_{r} &= a_{r}^{(0)} + a_{r}^{(1)}g + a_{r}^{(2)}g^{2} + \dots
\end{aligned}\quad (g)
\]
be the resulting series, with at least one of the initial terms nonzero. For simplicity, those series are assumed to be of order zero. If they begin with $g^{\alpha}$, the same reasoning can be applied to the number~$\dfrac{A}{g^{\alpha}}$, whose expansions then begin with $g^{0}$.

Then
\begin{align*}
A &= a_{0} + a_{1} g + a_{2} g^{2} + \dots \\
  &= (a^{(0)}_{p} + a^{(0)}_{q} + \dots + a^{(0)}_{r})
   + (a^{(1)}_{p} + \dots + a^{(1)}_{r}) g + \dots,
\end{align*}
that is, for the initial coefficient of $A$ we have the congruence
\[
\Tag{(3)}
a_{0} \equiv a^{(0)}_{p} + a^{(0)}_{q} + \dots + a^{(0)}_{r}\ (\mod.~g).
\]

Now if $P = q^{l} \dots r^{m}$ is the divisor of $g = p^{k}P$ complementary to $p^{k}$, then
\[
a^{(0)}_{p} = \alpha_{p}·P
\]
is divisible by $P$. For if we read the equation for the $p$-component of $A$ from \Eq{(2^{a})},
\[
A_{p} = a^{(0)}_{p} + a^{(1)}_{p}g + \dots = 0\ (P),
\]
as a congruence modulo~$P$, we get $a^{(0)}_{p}\equiv 0\ (\mod.~P)$. \Pg{94} Since, moreover, $a_{p}^{(0)} = \alpha_{p} P$ is reduced modulo $g = p^{k} P$, $\alpha_{p}$ must take one of the values $0$,~$1$,~\dots~$(p^{k} - 1)$. If, correspondingly, $Q$,~\dots~$R$ are the divisors of~$g$ complementary to $q^{l}$,~\dots~$r^{m}$, so that
\[
\Tag{(4)}
g = p^{k} P = q^{l} Q = \dots = r^{m} R,
\]
then in the same way we can show that the initial terms $a_{q}^{(0)}$,~\dots~$a_{r}^{(0)}$ are divisible by $Q$,~\dots~$R$, respectively. We can therefore write congruence~\Eq{(3)} as follows:
\[
\Tag{(5)}
a_{0} \equiv \alpha_{p} P + \alpha_{q} Q + \dots + \alpha_{r} R \ (\mod.~g),
\]
where $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ must be integers in the lists
\[
0,\ 1,\ \dots\ (p^{k} - 1);\ \dots\quad
0,\ 1,\ \dots\ (r^{m} - 1).
\]
Any two numbers represented in this form are congruent modulo~$g$ only if they are identical. For if the number~$a_{0}$ above were congruent to another one,
\[
\bar{a}_{0} \equiv \bar{\alpha}_{p}P + \bar{\alpha}_{q}Q + \dots + \bar{\alpha}_{r}R \ (\mod.~g),
\]
their difference would have to satisfy
\[
a_{0} - \bar{a}_{0}
  = (\alpha_{p} - \bar{\alpha}_{p})P + \dots
       + (\alpha_{r} - \bar{\alpha}_{r})R
  \equiv 0\ (\mod.~g).
\]
But if we consider this congruence for the modulus~$p^{k}$ and note that this modulus divides $Q$,~\dots~$R$ but is relatively prime to $P$, it follows that
\[
\alpha_{p} \equiv \bar{\alpha}_{p}\ (\mod.~p^{k}),
\]
and since the two coefficients are reduced modulo~$p^{k}$, this congruence holds only if $\alpha_{p} = \bar{\alpha}_{p}$. Since we prove that the remaining coefficients are identical in exactly the same way, our theorem is proved.

Thus all $g$-adic numbers $A = a_{\alpha} g^{\alpha} + a_{\alpha+1} g^{\alpha+1} + \dots$ that in reduced form begin with the \Ordsup{$\alpha$}{th}~power of $g$ can be represented in the form
\[
A = (\alpha_{p} P + \alpha_{q} Q + \dots + \alpha_{r} R) g^{\alpha} + \dots,
\]
where at least one of the coefficients $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$ is not \Pg{95} zero. Consequently for every integral $g$-adic number $A = a_{0} + a_{1} g + \dots$ there is a congruence
\[
\Tag{(5^{a})}
A \equiv \alpha_{p}P + \alpha_{q}Q + \dots + \alpha_{r}R\ (\mod.~g).
\]

I will now divide the integral \emph{$g$-adic} numbers into congruence classes for the modulus~$g$, just as we did \aSeite{40}~ff.\ for the \emph{rational} numbers integral modulo~$g$. So we put in the same class all and only the integral $g$-adic numbers
\[
A = a + a'g + a''g^{2} + \dots,
\]
that are congruent to one another modulo~$g$, and thus have the same initial term $a$ in their reduced representation. I denote this class by~$C_{a}$, but, just as in the passage cited, I stipulate at once that we may also replace the index~$a$ by any number $\bar{a} = a + gt$ congruent to $a$, so that $C_{a} = C_{a±g} = C_{a±2g} = \dots$. So all integral numbers~$A$ fall into exactly $g$ classes modulo~$g$:
\[
\Tag{(6)}
C_{0},\ C_{1},\ \dots\ C_{g-1}.
\]

We regard these classes as the elements of a system $S = (C_{0}, C_{1}, \dots C_{g-1})$ and again define the operations of addition, subtraction, and multiplication for them uniquely as follows:

As $A$ and $B$ range over all the numbers in the two classes $C_{a}$~and~$C_{b}$, we have in every case
\[
\Tag{(7)}
A \equiv a,\quad
B \equiv b \ (\mod.~g).
\]
It follows that their sums, differences, and products all belong, respectively, to the three uniquely determined classes
\[
C_{a+b},\quad
C_{a-b},\quad
C_{ab},
\]
since from \Eq{(7)} we get the congruences
\[
A ± B \equiv a ± b,\quad
AB \equiv ab \ (\mod.~g).
\]
For this reason we define the sum, difference, and product of two classes $C_{a}$~and~$C_{b}$ by the equations
\[
\Tag{(8)}
C_{a} + C_{b} = C_{a+b},\quad
C_{a} - C_{b} = C_{a-b},\quad
C_{a} C_{b} = C_{ab}.
\]
\Pg{96} With this definition of the elementary arithmetic operations for those classes, we see that the system $S = (C_{0}, C_{1}, \dots C_{g-1})$ of these $g$~number classes forms a ring, since addition, subtraction, and multiplication can be carried out in it without restriction and with unique results.

All the numbers in one and the same class~$C_{a}$ are of the form
\[
A = a + gN,
\]
where $N$ denotes any integral $g$-adic number. They include all the \so{rational} integers congruent to $a$ modulo~$g$; so if we restrict ourselves to the domain of these numbers, this division into classes agrees exactly with the one given on \Seite{42}. All the \emph{rational} numbers in one and the same class~$C_{a}$ have a greatest common divisor~$d_{a}$. This must then be a common divisor of the two rational numbers $a$~and~$a + g$ in $C_{a}$, so $d_{a}$ is certainly a divisor of $(a, a + g) = (a, g)$. But every number $a + gn$ is divisible by $(a, g)$, so $d_{a} = (a, g)$ itself. We will call this number~$d_{a}$ \so{the divisor of the class~$C_{a}$}.

If
\[
a \equiv \alpha_{p} P + \alpha_{q} Q + \dots + \alpha_{r} R \ (\mod.~g)
\]
is the representation of $a$ modulo~$g$ in form~\Eq{(5)}, then
\[
d_{a} = (a, g) = p^{k_{0}} q^{l_{0}} \dots r^{m_{0}},
\]
where $p^{k_{0}}$,~$q^{l_{0}}$,~\dots~$r^{m_{0}}$ are the highest powers of $p$,~$q$,~\dots~$r$ contained in $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$, in that order; for then, for example,~$a$ is clearly divisible by exactly $p^{k_{0}}$.

If, in particular, $d_{a} = (a, g) = 1$, so that every rational number in $C_{a}$ is relatively prime to $g$, we will call $C_{a}$ \so{a unit class} and every number~$A$ in $C_{a}$ \so{a unit modulo~$g$}. The argument we have just given for an arbitrary divisor~$d_{a}$ thus yields the following theorem for $d = 1$:
\begin{Theorem}
A number
\[
e \equiv \epsilon_{p}P + \epsilon_{q}Q + \dots + \epsilon_{r}R\ (\mod.~g)
\]
\Pg{97} is a unit modulo~$g$, or in other words is relatively prime to $g$, if and only if none of the numbers $\epsilon_{p}$,~$\epsilon_{q}$,~\dots~$\epsilon_{r}$ is divisible by its corresponding prime $p$,~$q$,~\dots~$r$, that is, if $\epsilon_{p}$,~\dots~$\epsilon_{r}$ are relatively prime to $p$,~\dots~$r$, in that order.
\end{Theorem}

Following \so{Gauss} (Disq.\ Arithm.\ art.~38), we denote the number of unit classes modulo~$g$, or, what comes to the same thing, the number of integers incongruent to one another modulo~$g$ and relatively prime to $g$, by~$\phi(g)$. From the results just derived it is easy to find this number for any $g$.

First take the special case where $g = p^{k}$ is an arbitrary prime power. Then $P = 1$, and an integer reduced modulo $g = p^{k}$,
\[
a_{0} = a^{(0)} + a^{(1)}p + a^{(2)}p^{2} + \dots + a^{(k-1)}p^{k-1}\quad
(a^{(i)} = 0, 1, \dots p - 1),
\]
is a unit modulo~$p^{k}$ if and only if it is not divisible by $p$, that is, if $a^{(0)}$ is not zero. Now all the numbers in this list divisible by $p$ are of the form
\[
a^{(1)}p + a^{(2)}p^{2} + \dots + a^{(k-1)}p^{k-1}\quad
(a^{(i)} = 0, 1, \dots p - 1),
\]
so there are clearly $p^{k-1}$ of them. Hence the number of all incongruent units modulo~$p^{k}$ is
\[
\Tag{(9)}
\phi(p^{k}) = p^{k} - p^{k-1} = p^{k} \left(1 - \frac{1}{p}\right).
\]

Now let $g = p^{k} q^{l} \dots r^{m}$, as before, be an arbitrary composite number. By what we proved above,
\[
e = \epsilon_{p} P + \epsilon_{q} Q + \dots + \epsilon_{r} R
\]
is one of the $\phi(g)$ incongruent units modulo~$g$ if and only if $\epsilon_{p}$ is one of the $\phi(p^{k})$ incongruent units modulo~$p^{k}$, $\epsilon_{q}$~is one of the $\phi(q^{l})\Sic{20}$ incongruent units modulo~$q^{l}\Sic{21}$, and so on. Thus the number we are looking for, that of the unit classes modulo~$g$, is given by the simple equation
\begin{gather*}
\Tag{(9^{a})}
\phi(g) = \phi(p^{k}) \phi(q^{l}) \dots \phi(r^{m}) \\
  = p^{k} q^{l} \dots r^{m}
    \left(1 - \frac{1}{p}\right)
    \left(1 - \frac{1}{q}\right) \dots\Sic{22}
    \left(1 - \frac{1}{r}\right)
  = g \prod \left(1 - \frac{1}{p}\right),
\end{gather*}
\Pg{98} where the product is taken over all the distinct prime factors of $g$. We can read off the following theorem at once from this equation:
\begin{Theorem}
If $g = g_{1} g_{2}$ is any decomposition of $g$ into two \emph{relatively prime} factors, then we always have
\[
\Tag{(9^{b})}
\phi(g) = \phi(g_{1}) \phi(g_{2}).
\]
\end{Theorem}

This makes it very easy to compute the numbers~$\phi(g)$ for the first few integers~$g$. For example,
\[
\Tag{(10)}
\begin{aligned}
\phi(1) = 1,\quad \phi(2) &= 1,\quad \phi(3) = 2,\quad \phi(4) = 2,\quad \phi(5) = 4, \\
                  \phi(6) &= \phi(2) \phi(3) = 2, \\
\phi(7) = 6,\quad \phi(8) &= 4,\quad \phi(9) = 6,\quad \phi(10) = 4,\quad \phi(11) = 10, \\
                 \phi(12) &= \phi(3) \phi(4) = 4.
\end{aligned}
\]

The number~$\phi(g)$ of all incongruent units modulo~$g$ is always even as soon as $g > 2$; for to each unit~$e$ there corresponds another unit~$-e$, and we have $e \equiv -e\ (\mod.~g)$ only when $2e$, and hence $2$ as well, is divisible by $g$, that is, when $g$ is equal to $1$ or to $2$.

It is just as easy now to answer the more general question of how many congruence classes modulo~$g$ have exactly the divisor~$d$, where
\[
d = p^{k_{0}} q^{l_{0}}\Sic{23} \dots r^{m_{0}}
\]
is any divisor of $g$. For a number $A = a_{0}\MathOrd{,}a_{1}a_{2} \dots$ has exactly the divisor~$d$ in common with~$g$ when, in its initial term
\[
a_{0} = \alpha_{p}P + \alpha_{q}Q + \dots + \alpha_{r}R,
\]
$\alpha_{p}$~is divisible by exactly~$p^{k_{0}}$, $\alpha_{q}$~by exactly $q^{l_{0}}$, and so on. For example, we must therefore have
\[
\alpha_{p} = p^{k_{0}} (\alpha_{0} + \alpha_{1}p + \dots + \alpha_{k-k_{0}-1} p^{k-k_{0}-1}),
\]
where $\alpha_{0} > 0$, while $\alpha_{1}$,~\dots~$\alpha_{k-k_{0}-1}$ can be any of the numbers $0$,~$1$,~\dots~$p - 1$. We therefore count all the incongruent numbers of this kind modulo~$p^{k}$ in exactly the same way as in~\Eq{(9)} on the preceding page and find that their number is
\[
\phi(p^{k-k_{0}}) = p^{k-k_{0}} - p^{k-k_{0}-1}.
\]
\Pg{99} Thus the number of all classes belonging to the divisor~$d\Sic{24}$, or the number of all incongruent numbers modulo~$g$ whose greatest common divisor with $g$ is~$d$, is equal to
\[
\Tag{(11)}
\phi(p^{k-k_{0}}) \phi(q^{l-l_{0}}) \dots \phi(r^{m-m_{0}}) = \phi(\delta)
\]
if
\[
\Tag{(11^{a})}
\delta = p^{k-k_{0}} q^{l-l_{0}} \dots r^{m-m_{0}}
\]
is the complementary divisor to $d = p^{k_{0}} q^{l_{0}} \dots r^{m_{0}}$ in $g = d\delta$.

\begin{Theorem}
The number of congruence classes that have a given divisor~$d$ of $g = d\delta$ is therefore always equal to~$\phi(\delta)$.
\end{Theorem}

Now each of the $g$ congruence classes $C_{0}$,~$C_{1}$,~\dots~$C_{g-1}$ has one of the divisors~$d$ of $g$, so the sum of the numbers~$\phi(\delta)$ taken over all divisors~$d$, or, what comes to the same thing, over all divisors~$\delta$ of $g$, must equal $g$. We thus have the following theorem:
\begin{Theorem}
If $g$ is an arbitrary integer, then
\[
\Tag{(12)}
\sum_{\delta/g} \phi(\delta) = g,
\]
where the sum is taken over all divisors of $g$, including $1$ and $g$.
\end{Theorem}

Thus, for example, the table~\Eq{(10)} gives
\begin{align*}
 9 &= \phi(1) + \phi(3) + \phi(9) = 1 + 2 + 6 \\
12 &= \phi(1) + \phi(2) + \phi(3) + \phi(4) + \phi(6) + \phi(12) \\
   &= 1 + 1 + 2 + 2 + 2 + 4.
\end{align*}

\Sect{5-6}{\S~6.}{Units and unit classes. Fermat's theorem for finite groups.}{§ 6. Units and unit classes. Fermat's theorem for finite groups.}

I now take a closer look at the $g$-adic units and the unit classes they form. If
\[
E = e_{0} + e_{1}g + \dots,\quad
E' = e'_{0} + e'_{1}g + \dots
\]
are any two units, whose initial terms $e_{0}$~and~$e'_{0}$ are therefore relatively prime to $g$, then their product
\[
EE' = e_{0}e'_{0} + (e_{0}e'_{1} + e_{1}e'_{0})g + \dots
\]
\Pg{100} is clearly a unit again. Thus if $C_{e_{0}}$~and~$C_{e'_{0}}$ are the two corresponding unit classes, their product $C_{e_{0}} C_{e'_{0}} = C_{e_{0}e'_{0}}$ is again a unit class:
\begin{Theorem}
Thus the product of any number of unit classes is again a unit class. The $\phi(g)$ unit classes therefore form a domain in which multiplication can be carried out without restriction and with unique results.
\end{Theorem}

I now go on to show that division by a unit~$E$ in the ring~$R(g)$ can also be carried out without restriction and with a unique result, that is, that the equation
\[
\Tag{(1)}
EY = B
\]
always has a uniquely determined solution if $E$~is a unit and $B$~is an arbitrary number. We will denote this solution by $Y = \dfrac{B}{E}$ and call it \so{the quotient of $B$~and~$E$}. To do so, I prove the following special theorem:
\begin{Theorem}
If $E$ is an arbitrary unit, there is always a single number~$X$ satisfying the equation
\[
\Tag{(2)}
EX = 1;
\]
we will denote this number~$X$ by $E^{-1}$ or by $\dfrac{1}{E}$ and call it \so{the reciprocal of~$E$}.
\end{Theorem}

First, it is easy to see that \emph{a} solution $X = x_{0} + x_{1}g + \dots$ of this equation exists. For the equation
\begin{align*}
\Tag{(2^{a})}
EX &= e_{0}x_{0} + (e_{1}x_{0} + e_{0}x_{1})g
   + (e_{2}x_{0} + e_{1}x_{1} + e_{0}x_{2}\Sic{25})g^{2}\Sic{26} + \dots \\
   &= 1 + 0·g + 0·g^{2} + \dots
\end{align*}
will certainly hold if $x_{0}$,~$x_{1}$,~\dots\ are chosen so that the equations
\[
\Tag{(2^{b})}
\begin{alignedat}{2}
&e_{0}x_{0}                           &&= 1 \\
&e_{1}x_{0} + e_{0}x_{1}              &&= 0 \\
&e_{2}x_{0} + e_{1}x_{1} + e_{0}x_{2} &&= 0 \\
\DotRow{4}
\end{alignedat}
\]
\Pg{101} are satisfied. The numbers $x_{0}$,~$x_{1}$,~$x_{2}$~\dots\ are determined successively from them as follows:
\[
\Tag{(2^{c})}
x_{0} = \frac{1}{e_{0}},\quad
x_{1} = -\frac{e_{1}}{e_{0}^{2}},\quad
x_{2} =  \frac{e_{1}^{2} - e_{0}e_{2}}{e_{0}^{3}},\ \dots,
\]
or, more clearly, using determinants:
\[
\Tag{(2^{d})}
x_{0} = \frac{1}{e_{0}},\quad
x_{1} = -\frac{e_{1}}{e_{0}^{2}},\quad
x_{2} = +\frac{\begin{vmatrix}e_{1}&e_{0}\\e_{2}&e_{1}\end{vmatrix}}{e_{0}^{3}},\quad
x_{3} = -\frac{\begin{vmatrix}e_{1}&e_{0}&0\\
                              e_{2}&e_{1}&e_{0}\\
                              e_{3}&e_{2}&e_{1}\end{vmatrix}}{e_{0}^{4}},\ \dots.
\]

Thus all the coefficients are fractions whose numerators are polynomial functions of the~$e_{i}$ with integer coefficients, and hence ordinary integers, while their denominators are powers of the number~$e_{0}$, which is itself a unit modulo~$g$. Thus all the $x_{i}$ are integral modulo~$g$, so the corresponding number
\[
\Tag{(3)}
X = \frac{1}{E} = E^{-1}
  = \frac{1}{e_{0}} - \frac{e_{1}}{e_{0}^{2}} g
  + \frac{e_{1}^{2} - e_{0}e_{2}}{e_{0}^{3}} g^{2} + \dots
\]
is an \emph{integral} $g$-adic number. It is also a unit, since its initial term $\dfrac{1}{e_{0}}$ is a unit modulo~$g$ just as $e_{0}$ is.

Apart from this number, the equation $EX = 1$ has no other solution~$X'$; for multiplying the equation
\[
EX' = 1
\]
by the number~$X$ just found gives
\[
(EX)X' = 1·X' = X.
\]

Finally we see in the same way that \Eq{(1)} gives the uniquely determined value of $Y$:
\[
\Tag{(4)}
Y = BX = B·E^{-1} = \frac{B}{E}.
\]
If, in particular, $B = E' = e'_{0} + e'_{1} g + \dots$ is also a unit, then $\dfrac{E'}{E} = E'·\dfrac{1}{E} = \dfrac{e'_{0}}{e_{0}} + \dots$ is a unit too, because its initial term $\dfrac{e'_{0} }{ e_{0}}$ is relatively prime to $g$. \Pg{102}

\begin{Theorem}
The quotient of two units is therefore always a unit again.
\end{Theorem}

We see, then, that in the domain of the $g$-adic numbers division by units can also be carried out without restriction and with a unique result. We will see later that we cannot divide without restriction by every $g$-adic number~$A$. Here I will add only that we can also divide uniquely by a number $A = g^{\alpha} E$ if $\alpha$~is a positive or negative integer and $E$~is a unit, for the equation
\[
AX = B
\]
then clearly has the uniquely determined solution $X = B\dfrac{1}{A}$, where $\dfrac{1}{A} = \dfrac{1}{g^{\alpha}}·\dfrac{1}{E}$ and $\dfrac{1}{E}$ is the $g$-adic unit given in~\Eq{(3)}.

I now carry over the results just found for units to their unit classes. If $C_{e_{0}}$~and~$C_{e'_{0}}$ are any two unit classes and
\[
E = e_{0} + e_{1}g + \dots,\quad
E' = e'_{0} + e'_{1}g + \dots
\]
are two units in them, then their product and their quotient,
\begin{align*}
EE' &= e_{0}e'_{0} + (e_{0}e'_{1} + e_{1}e'_{0})g + \dots \\
\frac{E'}{E} &= \frac{e'_{0}}{e_{0}}
  + \frac{e'_{1}e_{0} - e'_{0}e_{1}}{e_{0}^{2}}g + \dots,
\end{align*}
belong, in that order, to the two uniquely determined unit classes
\[
C_{e_{0}e'_{0}} \quad\text{and}\quad C_{\efrac{e'_{0}}{e_{0}}}.
\]
The arithmetic operations of multiplication and division for the $\phi(g)$ unit classes are thus defined by the equations
\[
C_{e}C_{e'} = C_{ee'} \quad\text{and}\quad
\frac{C_{e'}}{C_{e}} = C_{\efrac{e'}{e}},
\]
and we see that the following theorem holds:
\begin{Theorem}
With the definitions of multiplication and division given above, the $\phi(g)$ unit classes~$C_{e}$ form a finite group or a finite ray, since within their domain multiplication \Pg{103} and division can be carried out without restriction and with unique results.
\end{Theorem}

This group, like every group, must contain an identity element; this is obviously the class~$C_{1}$, which consists of all the units
\[
1\MathOrd{,}\,e_{1}\,e_{2} \dots = 1 + e_{1}g + e_{2}g^{2}\Sic{27} + \dots
\]
whose initial term in reduced form is equal to one. Every such unit will be called \so{a \Example{39}principal unit modulo~$g$}; we call the class~$C_{1}$ of principal units \so{the principal class} for short, and when calculating with unit classes we will sometimes also denote it simply by $1$.

For \emph{every} finite group there is a fundamental theorem, usually called \so{\Example{25}Fermat's little theorem} because a very special part of it was first proved by \Name{Fermat}.

\begin{Theorem}
If
\[
G = (1, E_{1}, E_{2}, \dots E_{\nu-1})
\]
is a finite group of $\nu$ elements (in which, then, multiplication and division can be carried out without restriction and with unique results), the equation
\[
\Tag{(5)}
E^{\nu} = 1,
\]
holds for each of its elements, where $1$ denotes the identity element of $G$.
\end{Theorem}

For if we form the $\nu$~products
\[
\Tag{(6)}
E·1,\
EE_{1},\
EE_{2},\ \dots\
EE_{\nu-1},
\]
they are all elements of~$G$, to begin with. Moreover, they are all distinct by the uniqueness of division, since dividing $EE_{i} = EE_{k}$ by $E$ necessarily gives $E_{i} = E_{k}$. Thus these products, apart from their order, are identical to the $\nu$~elements $1$,~$E_{1}$,~\dots~$E_{\nu-1}$ of $G$. So the two products
\[
(E·1)(EE_{1}) \dots (EE_{\nu-1}) = E^{\nu} (1\,E_{1} \dots E_{\nu-1})
\]
\Pg{104} and $(1·E_{1} \dots E_{\nu-1})$ are equal, and dividing the resulting equation
\[
E^{\nu} (1·E_{1} \dots E_{\nu-1}) = (1·E_{1} \dots E_{\nu-1})
\]
by $(1·E_{1} \dots E_{\nu-1})$ does indeed give
\[
E^{\nu} = 1.
\]

Now if we take $G = (1, E_{1}, \dots E_{\nu-1})$ to be specifically the group of unit classes, for which $\nu = \phi(g)$, then Fermat's theorem just proved tells us that the \Ordsup{$\phi(g)$}{th}~power of every unit class is equal to the principal class. Passing from the classes to their elements, the statement says this: the product of any $\nu$~numbers in one and the same unit class~$C_{e}$, and so in particular the \Ordsup{$\nu$}{th}~power of any unit $E = e\MathOrd{,}e_{1} e_{2} \dots$, is always a principal unit $1$,~$e'_{1}\,e'_{2} \dots$\Sic{28}. If we read this relation as a congruence modulo~$g$, we get the theorem:
\begin{Theorem}
If $g$ is an arbitrary integer, $\phi(g)$~is the number of all incongruent numbers modulo~$g$ that are relatively prime to $g$, and $e$ is any one of these numbers, then we always have the congruence
\[
\Tag{(7)}
e^{\phi(g)} \equiv 1 \ (\mod.~g).
\]
\end{Theorem}

If, in particular, $g = p^{k}$ is a prime power, then $\phi(p^{k}) = p^{k} - p^{k-1}$, so here any number not divisible by $p$ always satisfies the congruence
\[
\Tag{(8)}
e^{p^{k} - p^{k-1}} \equiv 1 \ (\mod.~p^{k}).
\]
In particular, for $k = 1$ we therefore have
\[
\Tag{(8^{a})}
e^{p-1} \equiv 1 \ (\mod.~p);
\]
this is the theorem first proved by Fermat.

For the modulus $9 = 3^{2}$, for example, we have $\phi(9) = 6$, and the six numbers $(1, 2, 4, 5, 7, 8)$ form a complete system of all incongruent units modulo~$9$; indeed, as you can easily check by calculation (multiples of $9$ can be dropped at any step),
\[
1^{6} \equiv 2^{6} \equiv 4^{6} \equiv 5^{6} \equiv 7^{6} \equiv 8^{6} \equiv 1 \ (\mod.~9).
\]

\Pg{105} I now prove a second fundamental theorem for finite groups $G = (1, E_{1}, \dots E_{\nu-1})$ that is used again and again throughout number theory.

Let $E$ be any element of a finite group~$G$ of $\nu$~elements. Then, as already mentioned \aSeite{12}, all the powers
\[
(\dots E^{r} \dots) = (\dots E^{-2}, E^{-1}, 1, E, E^{2}, \dots)
\]
of $E$, with $E^{-r}$ in general denoting the reciprocal element of $E^{r}$, form a subgroup of~$G$ on their own, called there the subgroup of $G$ belonging to $E$. Now since this group too is finite, some of the powers of $E$ in this infinite sequence must be equal. Let $E^{r}$ and $E^{r+d}$ be the first two elements in this group with nonnegative exponents that are equal to one another; then $r = 0\Sic{29}$ must hold, for otherwise $E^{r} = E^{r+d}$ would give $1 = E^{d}$ at once. If $E^{d}$ is the least positive power of~$E$ that is equal to one, we say that $E$ \so{belongs to the exponent~$d$}; the elements
\[
1,\ E,\ E^{2},\ \dots\ E^{d-1}
\]
are then all distinct. If, on the other hand, $k' = k + rd$ is any positive number greater than or equal to $d$, it follows from the equation
\[
E^{k'} = E^{k+rd} = E^{k}(E^{d})^{r} = E^{k},
\]
that $E^{k'}$ is equal to the power~$E^{k}$ in that sequence whose exponent is congruent to~$k'$ modulo~$d$. Finally, the equation $E^{k}E^{d-k} = 1$, which holds for every $k \leqq d$, shows that in general
\[
E^{-k} = E^{d-k},
\]
so that the sequence $(E^{-d}, E^{-(d-1)}, \dots E^{-1})$ of the first $d$ negative powers agrees with the sequence $(1, E, E^{2}, \dots E^{d-1})$. Taken together, these two arguments thus show that the whole subgroup $(\dots E^{r} \dots)$ belonging to $E$, made up of all positive and negative powers of $E$, consists of the repeating period
\[
(\dots 1, E, E^{2}, \dots E^{d-1}, 1, E, E^{2}, \dots E^{d-1}, \dots)
\]
of the $d$ distinct powers of $E$. Two powers $E^{k}$~and~$E^{k'}$ with positive or negative exponents are \Pg{106} equal if and only if their exponents are congruent modulo~$d$. In particular, the only powers of $E$ equal to one are those whose exponents are multiples of $d$. Now by Fermat's theorem $E^{\nu} = 1$, so $\nu$ too is a multiple of~$d$. This gives the following important theorem:
\begin{Theorem}
Every element of a finite group of \Ordsup{$\nu$}{th}~order belongs to an exponent~$d$ that is a divisor of $\nu$.
\end{Theorem}
Thus, for example, for the modulus~$9$, of the $\phi(9) = 6$ incongruent units $(1, 2, 4, 5, 7, 8)$,\; $1$~belongs to the exponent~$1$; $8 \equiv -1$ to the exponent~$2$; $7$ and~$4$ to the exponent~$3$; and $2$~and~$5$ to the exponent~$6$. Likewise, of the $\phi(20) = 8$ units $(±1, ±3, ±7, ±9)$, three, namely $±9$~and~$-1$, belong to the exponent~$2$, and $4$, namely $±3$,~$±7$, to the exponent~$4$.

Representing the $g$-adic numbers in additive and multiplicative normal form reduces the elementary arithmetic operations in the ring~$R(g)$ of the general $g$-adic numbers completely and uniquely to the same operations in the rings $R(p)$,~$R(q)$,~\dots~$R(r)$, whose base numbers are all the distinct primes $p$,~$q$,~\dots~$r$ contained in $g$.

We will therefore begin, in the next chapters, with a detailed study of the $p$-adic numbers, whose base number~$p$ is an arbitrary prime, and afterward extend the results we find here to the $g$-adic numbers.

\setcounter{footnote}{0}\PaperStart{8}{Chapter Six. The field K(p) of p-adic numbers whose base number is an arbitrary prime.}
\PartTitle{\Pg{107}Chapter Six.}{The field~$K(p)$ of $p$-adic numbers whose base number is an arbitrary prime.}
\Sect{6-1}{\S~1.}{The elementary arithmetic operations in the field~$K(p)$ of the $p$-adic numbers.}{§ 1. The elementary arithmetic operations in the field K(p) of the p-adic numbers.}

Let $p$ now be any prime. We consider the domain of all $p$-adic numbers
\[
A = a_{\alpha}p^{\alpha} + a_{\alpha+1}p^{\alpha+1} + \dots \ (p),
\]
whose coefficients may be rational numbers integral modulo~$p$, or even integral $p$-adic numbers. If $A \neq 0$, we assume that this representation has already been put in a form in which the initial coefficient~$a_{\alpha}$ is not divisible by $p$. To each such number~$A$ we then assign an \so{\Example{58}order number}, namely the exponent~$\alpha$ of its initial term. To the one number
\[
0 = 0 + 0·p + 0·p^{2} + \dots
\]
we must, for consistency, assign the order number $\alpha = +\infty$. Every number~$A$ then has a uniquely determined order number, positive, zero, or negative; conversely, for every ordinary integer~$\alpha$, which may also be equal to $+\infty$, there are $p$-adic numbers with exactly that order number. On the other hand, $R(p)$ contains no number with order number~$-\infty$, since every number~$A$ begins with at most a \emph{finite} number of negative powers of $p$. \Pg{108}

We call $A$ an \so{integral} or a \so{fractional $p$-adic number}, according as its order number~$\alpha$ is nonnegative or negative. If, in particular, $A$ is the $p$-adic expansion of a rational number, then by this definition it is integral or fractional according as the corresponding rational number is integral or fractional modulo~$p$.

By the definition given at the bottom of \Seite{96}, an integral $p$-adic number $E = e_{0} + e_{1}p + \dots$ is a unit if $(e_{0}, p) = 1$, that is, if $e_{0}$ is not divisible by $p$; so we have the following theorem:
\begin{Theorem}
A number
\[
E = e_{0} + e_{1} p + e_{2} p^{2} + \dots
\]
is a unit if and only if its order number is zero.
\end{Theorem}

Every integral or fractional number other than zero can be represented in a single way in the form
\[
A = p^{\alpha}(a_{\alpha} + a_{\alpha+1}p + \dots) = p^{\alpha} E,
\]
where $E$~is a unit and $\alpha$~is the order number of $A$. We will call this highest power~$p^{\alpha}$ of $p$ contained in $A$ \so{the \Example{2}absolute value of~$A$} and denote it by
\[
|A| = p^{\alpha}.
\]

In the previous chapter we already proved that the domain $R(g)$ of all $g$-adic numbers forms a number ring, since the first six fundamental laws of the first chapter hold in it, so that in particular addition, subtraction, and multiplication can be carried out without restriction and with unique results. I will now show that if the base number is a prime~$p$, and indeed only under this assumption, the seventh fundamental law, the law of unrestricted and unique division, holds as well; that is, the domain $R(p)$ of all $p$-adic numbers is a field~$K(p)$ in which all four elementary arithmetic operations can be carried out without restriction and with unique results. So I will prove the following theorem:
\begin{Theorem}
If $A$ is a nonzero $p$-adic number and $B$~is any $p$-adic number at all, there is always a single $p$-adic number~$X$ for which \Pg{109}
\[
\Tag{(1)}
AX = B \ (p)
\]
holds. This number~$X$ is denoted by $\dfrac{B}{A}$ and called \so{the quotient of $B$ and~$A$}.
\end{Theorem}

This important theorem follows simply from the fact that in the domain $R(p)$ every number~$A$ can be represented in the form~$p^{\alpha}E$, where $E$~denotes a $p$-adic unit. For by the theorem proved at the top of \Seite{102}, equation~\Eq{(1)} then has the uniquely determined solution
\[
\Tag{(1^{a})}
X = \frac{B}{A} = p^{-\alpha}·B·E^{-1},
\]
where $E^{-1}$ denotes the reciprocal unit of $E$.

This completes the proof that the seventh fundamental law holds. Since the ring~$R(p)$ of $p$-adic numbers is thus a field, from now on we will always denote it by $K(p)$.

In practice, dividing one $p$-adic unit $B = b_{0}\MathOrd{,}\,b_{1}\,b_{2} \dots$ by another $A = a_{0}\MathOrd{,}\,a_{1}\,a_{2}\dots$, which we have just shown can be done without restriction and with a unique result, is done in exactly the same way as dividing one decimal fraction by another. Only here, just as in multiplication, we must start the operation at the initial terms $b_{0}$~and~$a_{0}$ and then proceed step by step from left to right. To divide a reduced unit $b_{0}\MathOrd{,}\,b_{1}\,b_{2} \dots$ by another $a_{0}\MathOrd{,}\,a_{1}\,a_{2} \dots$, then, first divide $b_{0}$ by~$a_{0}$, that is, find, most easily by trial, the reduced number~$x_{0}$ for which $a_{0} x_{0} \equiv b_{0}\ (\mod.~p)$ holds. Then form the difference $B - Ax_{0}$, or, writing it out,
\[
\begin{array}{c@{\,}r@{\,}r@{\,}r@{\,}l}
 &     b_{0}, &      b_{1} &      b_{2} & \dots \\
-&x_{0}a_{0}, & x_{0}a_{1} & x_{0}a_{2} & \dots \\
\cline{2-5}\Strut
 &        0,  &     b_{1}' &     b_{2}' & \dots\rlap{,}
\end{array},
\]
and continue in exactly the same way with this difference. Thus, for example, for the base number $p = 5$ we have \Pg{110}
\[
\begin{array}{l@{\,}*{6}{l}}
\multicolumn{7}{l}{
  \rlap{$3\MathOrd{,}12 : 4\MathOrd{,}21
    = 2\MathOrd{,}\,\overline{4220}\,\overline{4220} \dots\ (5)$,}} \\
3\MathOrd{,} &0&3 \\
\cline{1-7}\Strut
             &1&4&4&4& \rlap{\,\dots} \\
             &1&1&1&1& \\
\cline{2-7}\Strut
             & &3&3&3&4&4 \rlap{\,\dots} \\
             & &3&0&3 \\
\cline{3-7}\Strut
             & & &3&0&4&4 \rlap{\,\dots} \\
             & & &3&0&3& \\
\cline{4-7}\Strut
             & & & &0&1&444 \rlap{\,\dots} \\
             & & & & &1&111 \\
\cline{6-7}\Strut
             & & & & & &33344 \rlap{\,\dots} \\
             & & & & & &\Z\Z\vdots
\end{array},
\]
and we see in passing that this quotient is periodic.

If
\[
E = e_{0}\MathOrd{,}e_{1}\,e_{2}\dots \quad\text{and}\quad
E' = e'_{0}\MathOrd{,}e'_{1}\,e'_{2} \dots
\]
are any two units, then, as was proved in general on \Seite{100} and 102, their product and their quotient
\begin{gather*}
EE' = e_{0}e'_{0} + p (e_{0}e'_{1} + e_{1}e'_{0}) + \dots \\
\frac{E}{E'} = \frac{e_{0}}{e'_{0}} + p\frac{e_{1}e'_{0} - e_{0}e'_{1}}{{e'_{0}}^{2}} + \dots
\end{gather*}
are also units. The following general theorem follows at once:
\begin{Theorem}
The order number of a product is the sum of the order numbers of its factors; the order number of a quotient is the difference between the order numbers of the numerator and denominator.
\end{Theorem}

For the equations $A = p^{\alpha} E_{1}$, $B = p^{\beta} E_{2}$ give
\[
AB = p^{\alpha+\beta} E_{1}E_{2},\quad
\frac{A}{B} = p^{\alpha-\beta} \frac{E_{1}}{E_{2}},
\]
and $E_{1} E_{2}$ and $\dfrac{E_{1}}{E_{2}}$ are both units again. \Pg{111}

As a simple application of these considerations, I solve a problem that will be important later: to determine, for the domain of $p$, the order number~$\mu_{m}$ of the product
\[
m! = 1·2\dots m
\]
of the first $m$ numbers, for any given $m$.

The simplest way to do this is probably to use the following theorem, which is easy to prove:
\begin{Theorem}
The order number~$\nu$ of an arbitrary rational integer~$n$ is equal to
\[
\Tag{(2)}
\nu = \frac{s_{n-1} - s_{n} + 1}{p - 1},
\]
where in general $s_{r}$ denotes the $p$-adic digit sum of the integer~$r$ in its representation in reduced form.
\end{Theorem}

For if
\[
n = 0\MathOrd{,}0\,0\dots 0\,a_{\nu}\,a_{\nu+1} \dots a_{r}\ (p)
\]
is the representation of this number~$n$ in reduced form, then
\[
n - 1 = p{-}1\MathOrd{,}\ p{-}1 \dots p{-}1\ a_{\nu}{-}1\ a_{\nu+1} \dots a_{r} \ (p),
\]
and from the two digit sums
\begin{alignat*}{2}
&s_{n}   &&= a_{\nu} + a_{\nu+1} + \dots + a_{r} \\
&s_{n-1} &&= \nu(p - 1) + (a_{\nu} - 1) +  a_{\nu+1} + \dots + a_{r}
\end{alignat*}
we do indeed get, by subtraction, the equation above for the order number~$\nu$. This equation holds for $n = 1$ as well, since the digit sum~$s_{0}$ of zero is, of course, zero.

From this formula we get at once, for the order number~$\mu_{m}$ of the product $1·2·3\dots m = m!$, the equation
\[
\Tag{(3)}
\mu_{m} = \frac{1}{p - 1} \sum_{n=1}^{m} (s_{n-1} - s_{n} + 1) = \frac{m - s_{m}}{p - 1};
\]
that is, we have the following theorem:
\begin{Theorem}
If $m = a_{0}\MathOrd{,}a_{1} \dots a_{r}$ is the representation of an arbitrary ordinary integer in reduced form, then the product~$m!$ \Pg{112} is divisible by exactly $p^{\efrac{m-s_{m}}{p-1}}$, where $s_{m} = a_{0} + a_{1} + \dots +a_{r}$ denotes the $p$-adic digit sum of~$m$.
\end{Theorem}

\Sect{6-2}{\S~2.}{The ordering of the $p$-adic numbers by magnitude.}{§ 2. The ordering of the p-adic numbers by magnitude.}

The notion of the order number of the $p$-adic numbers, introduced at the beginning of the last section, lets us classify these numbers by their magnitude for the domain of $p$ in such a way that many theorems on the ordering by magnitude of ordinary rational or irrational numbers still hold for the $p$-adic numbers; but whereas some of them are hard to prove there, for our $p$-adic numbers their truth is mostly almost obvious.

\begin{Theorem}
Of two numbers $\gamma$~and~$\delta$, we will call $\gamma$ \so{smaller} than $\delta$ for the domain of $p$ ($\gamma < \delta\ (p)$) if the order number of $\gamma$ is greater than that of $\delta$. For example, if $\gamma$ and $\delta$ are integral and their $p$-adic representations are
\[
\gamma = 0\MathOrd{,}0\dots 0\,c_{r}\,c_{r+1}\dots, \quad
\delta = 0\MathOrd{,}0\dots 0\,d_{s}\,d_{s+1}\dots,
\]
this means that $r$ is greater than $s$, and so $\gamma$ has more zeros after the comma than~$\delta$. We will call the two numbers \so{equivalent} or \so{of equal magnitude} for the domain of $p$ ($\gamma \sim \delta\ (p)$) if $r$ is equal to $s$, that is, if they have the same order number.
\end{Theorem}

For example,
\[
36 < 12\ (3),\quad
6 \sim 15\ (3),
\]
because $36 = 0\MathOrd{,}0\,1\,1\ (3)$ has order number~$2$, while $12 = 0\MathOrd{,}1\,1\ (3)$ is of the first order; $6$~and~$15$, on the other hand, are both of the first order, and so they are indeed equivalent.

If $\gamma \lesssim \delta$, there is an equation
\[
\gamma = \delta g,
\]
where $g$ denotes an \emph{integral} $p$-adic number; that is, only on this condition is $\gamma$ divisible by $\delta$. Thus a number~$\gamma$ is divisible by every equivalent number and by every larger number, but by no smaller number. \Pg{113}

As we know, ordinary complex numbers $a + bi$ of the same absolute value $r = \sqrt{a^{2} + b^{2}}$ are represented geometrically by points on one and the same circle drawn in the complex plane with center at the origin and radius~$r$. Similarly, if it should ever help us to picture things, we will represent all equivalent $p$-adic numbers $A$,~$A'$,~$A''$,~\dots, with the same absolute value $|A| = p^{\alpha} = |A'| = |A''| = \dots$, by points, arranged in any order, on a circle drawn with center at the origin and radius $\dfrac{1}{p^{\alpha}} = \dfrac{1}{|A|}$, though here not every point on the circle need in turn correspond to a $p$-adic number, as it does for the complex numbers. Then all $p$-adic numbers of order numbers \dots~$-2$, $-1$, $0$, $1$, $2$,~\dots\ correspond to points on concentric circles with radii \dots~$p^{2}$, $p$, $1$, $\dfrac{1}{p}$, $\dfrac{1}{p^{2}}$~\dots; the origin itself corresponds to the number zero, whose order, of course, is equal to $+\infty$, and of two numbers $\gamma$~and~$\delta$, $\gamma$ is the smaller if the point assigned to it lies closer to the origin than the point belonging to $\delta$. We could also assign to all numbers with the same order number~$\alpha$ the single point~$P_{\alpha}$ whose abscissa on an axis is $p^{-\alpha}$.

In the theory of algebraic numbers, the domain of the rational $p$-adic numbers must be enlarged to include numbers of the form
\[
\alpha = a_{r} p^{\efrac{r}{n}} + a_{r+1} p^{\efrac{r+1}{n}} + \dots,
\]
which proceed in fractional powers of $p$ with coefficients integral modulo~$p$; if its initial coefficient is again assumed to be a unit modulo~$p$, a number~$\alpha$ of this kind has the fractional order number $d = \dfrac{r}{n}$. In this more general case too, we can assign to the numbers~$\alpha$ of a given fractional order number~$d$ points on the circumference of the circle of radius~$p^{-d}$ centered at the origin. The theorems stated below about the relative magnitudes of the rational numbers then hold, \Pg{114} as I mention here only in passing, in exactly the same way for these algebraic numbers with fractional order numbers.

If $\gamma_{1}$,~$\gamma_{2}$,~\dots~$\gamma_{\nu}$ are all no larger than~$\delta$, so that they are all divisible by $\delta$, then clearly the same holds for their sum
\[
\gamma_{1} + \gamma_{2} + \dots + \gamma_{\nu}.
\]
In particular, then, if $\gamma \lesssim \delta$, we also have, for every natural number~$\nu$, $\nu\gamma \lesssim \delta$; this is clear in itself, since every integer satisfies $\nu \lesssim 1\ (p)$.

Here, then, we have an ordering by magnitude of the $p$-adic numbers that differs quite fundamentally from that of ordinary numbers in that the so-called \emph{axiom of measurement}, or \emph{Archimedean axiom}, does not hold for them. According to this axiom, a sufficiently large multiple~$\nu\gamma$ of any number~$\gamma$, however small, is greater than any given number, however large. It is all the more remarkable that, with this completely different ordering by magnitude of the $p$-adic numbers, the fundamental theorems of algebra, the theory of series, differential calculus, and the theory of functions remain valid, as we will show, but reveal altogether different properties of the numbers and functions we study.

\Sect{6-3}{\S~3.}{Limits of sequences of $p$-adic numbers.}{§ 3. Limits of sequences of p-adic numbers.}

Let
\[
\Tag{(1)}
s_{0},\ s_{1},\ s_{2},\ \dots
\]
be an infinite sequence of $p$-adic numbers formed according to a rule, which can be computed as far as we like. If there is then a $p$-adic number~$s$ such that, however small we choose $\delta$, there is a sufficiently large~$n$ for which
\[
\Tag{(2)}
s - s_{\nu} < \delta\ (p)
\]
holds as soon as $\nu > n$, we say that the sequence~\Eq{(1)} \so{has the \Example{32}limit~$s$}, or that it \so{converges to~$s$}, and we express this relation by the equation
\[
\Tag{(3)}
\lim_{\nu=\infty} s_{\nu} = s\ (p).
\]
\Pg{115}

For example, the sequence of $p$-adic numbers
\begin{align*}
&s_{1} = 1\MathOrd{,}1\,1\,1\,1 \dots,\quad
 s_{2} = 1\MathOrd{,}2\,2\,2\,2 \dots,\quad
 s_{3} = 1\MathOrd{,}2\,3\,3\,3 \dots,\\
&s_{4} = 1\MathOrd{,}2\,3\,4\,4 \dots,\ \dots
\end{align*}
clearly converges to the $p$-adic number
\[
s = 1\MathOrd{,}2\,3\,4\,5\,6 \dots,
\]
because
\[
s - s_{\nu} = 0\MathOrd{,}0\,0 \dots 1\,2\,3 \dots
  = p^{\nu} + 2p^{\nu+1} + \dots < p^{n}
\]
holds as soon as we choose $\nu > n$.

Again, if, for example,
\[
A = a_{0} + a_{1} p + a_{2} p^{2} + \dots\ (p)
\]
is any $p$-adic number, then the sequence of its approximate values
\[
A^{(0)} = a_{0},\quad
A^{(1)} = a_{0} + a_{1} p,\quad
A^{(2)} = a_{0} + a_{1} p + a_{2} p^{2},\ \dots
\]
converges to the limit~$A$ itself, because for an arbitrarily small $\delta = p^{n}$ all the differences satisfy
\[
A - A^{(\nu)} = a_{\nu+1} p^{\nu+1} + a_{\nu+2} p^{\nu+2} + \dots
  < \delta = p^{n}
\]
as soon as we take $\nu \geqq n$.

If the sequence~\Eq{(1)} has the limit~$s$, then for a sufficiently large $n$ and any positive~$k$, the two equations
\[
s - s_{\nu+k} < \delta,\quad
s - s_{\nu} < \delta\ (p),
\]
imply that we must always have
\[
\Tag{(4)}
s_{\nu+k} - s_{\nu} < \delta\ (p)
\]
as soon as $\nu$ is greater than $n$.

In particular, taking $k = 1$ shows that the sequence~\Eq{(1)} can have a limit only if, for any arbitrarily small $\delta$, we have from some sufficiently large $n$ onward
\[
\Tag{(5)}
s_{\nu+1} - s_{\nu} < \delta\ (p)\quad (\nu > n).
\]
If this necessary condition is satisfied, it follows further that the general condition~\Eq{(4)} is satisfied too, since for any~$k$ we then have \Pg{116}
\[
s_{\nu+k} - s_{\nu}
  = (s_{\nu+1} - s_{\nu})
  + (s_{\nu+2} - s_{\nu+1}) + \dots
  + (s_{\nu+k} - s_{\nu+k-1}) < \delta.
\]

Finally, it is now easy to see that the necessary condition~\Eq{(5)} for the sequence~\Eq{(1)} to have a limit is also sufficient. For if it is satisfied, the series
\[
s = s_{0} + (s_{1} - s_{0}) + (s_{2} - s_{1}) + \dots + (s_{\nu} - s_{\nu-1}) + \dots\ (p)
\]
represents a $p$-adic number that can be computed to any prescribed accuracy, because its terms $(s_{\nu+1} - s_{\nu})$ are divisible, for sufficiently large $\nu$, by any power of $p$, however high. And since for every $\nu$ this series can also clearly be written in the form
\[
s = s_{\nu} + (s_{\nu+1} - s_{\nu}) + (s_{\nu+2} - s_{\nu+1}) + \dots\ (p),
\]
it follows that for this number~$s$ we do indeed have
\[
s - s_{\nu} = (s_{\nu+1} - s_{\nu}) + (s_{\nu+2} - s_{\nu+1}) + \dots < \delta\ (p)
\]
as soon as $\nu$ is chosen greater than a sufficiently large $n$.

\Sect{6-4}{\S~4.}{Infinite series with $p$-adic terms and the criterion for their convergence.}{§ 4. Infinite series with p-adic terms and the criterion for their convergence.}

I will now apply what we have just worked out to study infinite series of $p$-adic numbers and to derive the one criterion that settles the question of convergence here, completely and with wonderful simplicity.

I now also consider infinite series
\[
\Tag{(1)}
A_{0} + A_{1} + A_{2} + \dots
\]
whose terms are arbitrary $p$-adic numbers, and write the finite partial sums formed from them as
\[
\Tag{(2)}
\begin{aligned}
s_{0} &= A_{0} \\
s_{1} &= A_{0} + A_{1} \\
\PadTo{s_{\nu}}{\vdots} & \\
s_{\nu} &= A_{0} + A_{1} + \dots + A_{\nu} \\
\DotRow{2}.
\end{aligned}
\]
\Pg{117} as \so{the zeroth}, \so{first},~\dots\ \Ordsup{$\nu$}{th},~\dots\ \so{approximate values of that series}. Now if the sequence
\[
s_{0},\ s_{1},\ s_{2},\ \dots
\]
of these approximate values converges to a definite limit, we will call that limit \so{the sum of the series} and call the series \so{a convergent $p$-adic series}. The sum~$s$ of a convergent series is then represented to any prescribed accuracy by one of its approximate values~$s_{\nu}$ of sufficiently high order.

Now, by the result of the previous section, the sequence of approximate values~$s_{\nu}$ converges to a definite limit if and only if their differences $s_{\nu+1} - s_{\nu}$ become infinitely small as the index grows, or, in other words, converge to the limit zero; and since it is obvious from \Eq{(2)} that in general
\[
s_{\nu+1} - s_{\nu} = A_{\nu+1},
\]
we have the following law of convergence for all $p$-adic series, as simple as it is comprehensive:
\begin{Theorem}
A $p$-adic series $A_{0} + A_{1} + A_{2} + \dots$ converges if and only if its terms converge to zero as the index increases. Thus the equation
\[
\Tag{(3)}
\lim_{\nu=\infty} A_{\nu} = 0
\]
gives the necessary and sufficient condition for the convergence of any $p$-adic series.
\end{Theorem}

If we sum the terms of a convergent $p$-adic series in any other order, in which of course every term must actually be included once, we always get the same sum~$s$. For if, given an arbitrarily small $\delta$, all the terms $A_{n+1}$,~$A_{n+2}$,~\dots\ are smaller than~$\delta$, then whatever the order of summation the series is represented to accuracy~$\delta$ by the finite sum
\[
s_{n} = A_{0} + A_{1} + \dots + A_{n},
\]
since the sum \Pg{118}
\[
A_{\nu_{1}} + A_{\nu_{2}} + \dots + A_{\nu_{k}}
\]
of any terms, however many, with indices greater than~$n$ is always smaller than $\delta$ for the domain of $p$. In this respect too, the $p$-adic series differ quite fundamentally from infinite series of ordinary numbers: among the latter there are both \so{unconditionally convergent} series, which always have the same sum whatever the order of summation, and \so{\Example{9}conditionally convergent} ones, which can converge to any limit with a suitable order of summation. So here we have the theorem:
\begin{Theorem}
Every convergent $p$-adic series is unconditionally convergent.
\end{Theorem}

In particular, a so-called \so{double series}
\[
\sum_{i=0}^{\infty} \sum_{k=0}^{\infty} A_{ik}
  = A_{00} + A_{10} + A_{01} + A_{20} + A_{11} + A_{02} + \dots
\]
converges if and only if, for the domain of $p$, its terms become arbitrarily small as soon as even one of the indices is sufficiently large; the order of summation is then immaterial, so the double series, too, converges unconditionally if it converges at all.

\Sect{6-5}{\S~5.}{Power series in the domain of the $p$-adic numbers.}{§ 5. Power series in the domain of the p-adic numbers.}

I now apply these considerations to the study of \emph{power series} with $p$-adic coefficients, and I note at once that the convergence criteria we find here agree exactly with those we find by studying power series whose coefficients are ordinary numbers.

\begin{Theorem}
Let
\[
\frakP(x) = a_{0} + a_{1} x + a_{2} x^{2} + \dots
\]
be a power series with arbitrary integral or fractional $p$-adic coefficients~$a_{k}$. If $\xi$~is a $p$-adic number for which every term $a_{k} \xi^{k}$ of the series stays below a finite bound~$g$, then the series converges unconditionally for all $x < \xi\ (p)$.
\end{Theorem}

\Pg{119} For if for every~$k$ we have
\[
\Tag{(1)}
a_{k} \xi^{k} < g\ (p),
\]
and if $x < \xi$, so that $\dfrac{x}{\xi} \sim p^{\rho}$ is of positive order and hence $< 1\ (p)$, then
\[
a_{k} x^{k} = a_{k} \xi^{k} \left(\frac{x}{\xi}\right)^{k}
  < g\left(\frac{x}{\xi}\right)^{k}
  \sim gp^{k\rho}
\]
is of arbitrarily high positive order as the index~$k$ increases; that is, we do indeed have
\[
\lim a_{k} x^{k} = 0\ (p).
\]

Here too, as on \Seite{117}, I call the polynomial functions of~$x$ of \Ordsup{$0$}{th}, \Ordsup{$1$}{st}, \Ordsup{$2$}{nd}~\dots\ degree,
\[
\frakP_{0}(x) = a_{0},\quad
\frakP_{1}(x) = a_{0} + a_{1} x,\quad
\frakP_{2}(x) = a_{0} + a_{1} x + a_{2} x^{2},\ \dots,
\]
\so{the zeroth}, \so{first}, \so{second},~\dots\ \so{approximate values of the power series~$\frakP(x)$}. Now let $\xi$ again have the meaning given above in \Eq{(1)}, and let $x$~be a fixed $p$-adic number that is smaller than $\xi$ for the domain of $p$, so that
\[
\frac{x}{\xi} \sim p^{\rho} < 1\ (p)
\]
holds, where $\rho$ is positive. If, for a given accuracy~$\delta$, we choose $n$~large enough that for all $\nu > n$ we have
\[
g p^{\nu\rho} < \delta\ (p),
\]
then for all the terms after $a_{n} x^{n}$ we have
\[
a_{\nu} x^{\nu} = (a_{\nu} \xi^{\nu})·\left(\frac{x}{\xi}\right)^{\nu}
  < g p^{\nu\rho} < \delta\ (p),
\]
and the same holds for sums of any number of these terms. Thus the value $\frakP(x)$ of the power series at this $x$ is represented to accuracy~$\delta$ by its \Ordsup{$n$}{th}~approximate value
\[
\frakP_{n}(x) = a_{0} + a_{1} x + \dots + a_{n} x^{n},
\]
and the same holds for all numbers $x_{0} \lesssim x$, since for them we have \Pg{120}
\[
a_{\nu} x_{0}^{\nu} = a_{\nu} x^{\nu} \left(\frac{x_{0}}{x}\right)^{\nu}
  \lesssim a_{\nu} x^{\nu}.
\]

A series $\frakP(x)$ is called \so{uniformly convergent} within a certain domain of $x$ if, for all values that $x$ can take within this domain, it is represented by one and the same approximate value $\frakP_{n}(x)$ of the series with the \emph{same} accuracy~$\delta$. We can therefore state the result just obtained in the following theorem:
\begin{Theorem}
If a power series converges for a given value $x$ of the variable, it converges unconditionally and uniformly for all $x_{0} \lesssim x\ (p)$; if, on the other hand, the series does not converge for a value of x, then it does not converge for any $x' \gtrsim x\ (p)$ either; for by the theorem just proved, it would have to converge for $x$ if it converged for $x'$.
\end{Theorem}

The corresponding theorems hold for power series in several variables as well and are proved in exactly the same way. In particular, it follows that a power series
\[
\frakP(x, y) = \sum a_{ik} x^{i}y^{k},
\]
in which, for a pair of values $(\xi, \eta)$, all the terms $a_{ik}\xi^{i}\eta^{k}$ are smaller than a finite bound~$g$ converges unconditionally and uniformly for all $x < \xi$, $y < \eta\ (p)$; its terms can thus be summed in any order. In particular, then,
\begin{alignat*}{4}
\frakP(x, y)
  &= \frakP_{0}(x) &&+ \frakP_{1}(x)y &&+ \frakP_{2}(x)y^{2} &&+ \dots \\
  &= \bar{\frakP}_{0}(y) &&+ \bar{\frakP}_{1}(y)x &&+ \bar{\frakP}_{2}(y)x^{2} &&+ \dots,
\end{alignat*}
where in general we have
\[
\frakP_{k}(x) = \sum_{i=0}^{\infty} a_{ik}x^{i}, \quad
\bar{\frakP}_{i}(y) = \sum_{k=0}^{\infty} a_{ik}y^{k}.
\]

If we state the results found so far using the geometric representation of the $p$-adic numbers given on \Seite{113}, we get the following theorem:
\begin{Theorem}
If the series~$\frakP(x)$ converges at a point~$x$, it converges inside and on the circumference of the circle with \Pg{121} center~$0$ that passes through $x$. If it fails to converge at a point~$\bar{x}$, the same is true of all points outside and on the circumference of the circle with center~$0$ that passes through that point.
\end{Theorem}

It follows that for every power series~$\frakP(x)$ that converges at all for nonzero values of $x$, there is a circle~$K$ centered at zero such that the series converges at all points inside $K$ and diverges at all points outside $K$, while it cannot converge at a single point on the circumference. Let us call this uniquely determined circle the \so{\Example{48}circle of convergence of~$\frakP(x)$}. If $r = p^{\rho}$ is the absolute value of the numbers corresponding to the points on the circumference of $K$, then $\frakP(x)$ converges for all and only those numbers $x < p^{\rho}\ (p)$. The number $r = p^{\rho}$ is called \so{the radius of the circle of convergence of~$\frakP(x)$}.

For a power series with nonzero radius of convergence, we can always mark out a finite domain about the origin in which the series has no zero except possibly at the point $x = 0$. For suppose, say, that $a_{m} x^{m}$ is the first term with a nonzero coefficient, and write the series in the form
\[
\frakP(x) = a_{m} x^{m} + a_{m+1} x^{m+1} + \dots = a_{m} x^{m} (1 + \phi(x)),
\]
where the power series
\[
\phi(x) = \frac{a_{m+1}}{a_{m}}x + \frac{a_{m+2}}{a_{m}}x^{2} + \dots
\]
converges uniformly in the same domain as the original series. We can then choose $x = \xi$ so small that all the terms of~$\phi(x)$, and thus $\phi(x)$ itself, are smaller than one, that is, divisible by $p$. For if, at some particular $x_{0}$, all the terms $\dfrac{a_{m+i}}{a_{m}}\Sic{30}·x_{0}^{i}$ lie below a finite bound~$g$, and we set $|\xi| = |x_{0}|p^{\rho}$, then for each term of the series~$\phi(\xi)$ we have
\[
\left|\frac{a_{m+i}}{a_{m}}\Sic{31}\xi^{i}\right|
  = \left|\frac{a_{m+i}}{a_{m}}\Sic{32}x_{0}^{i}\right| · \left|\frac{\xi}{x_{0}}\right|^{i}
  < gp^{i\rho}\ (p);
\]
\Pg{122} so if we choose $\rho$ positive and large enough that $gp^{\rho} < 1\ (p)$, the same holds a~fortiori for each term of~$\phi(\xi)$, and hence for $\phi(\xi)$ itself; so for all $x \lesssim \xi$ we also have
\[
\frakP(x) = a_{m} x^{m} (1 + \phi(x)) \sim a_{m}x^{m} > 0\ (p),
\]
which proves our assertion.

From this we get the following theorem:
\begin{Theorem}
A power series with a finite (that is, nonzero) \Example{47}domain of convergence is zero throughout that domain if and only if all its coefficients are zero.
\end{Theorem}

For if $a_{m}$ were again the first nonzero coefficient of the series just considered, we could always choose $x < \xi$ so small that, contrary to our assumption, we would have
\[
\frakP(x) \sim a_{m} x^{m} > 0.
\]
It follows at once:
\begin{Theorem}[\noindent]
Two power series with a finite domain of convergence are equal to one another throughout that domain if and only if they are identical;
\end{Theorem}
for only then can their difference be zero throughout their common domain of convergence.

\Sect{6-6}{\S~6.}{The field of power series with a finite domain of convergence.}{§ 6. The field of power series with a finite domain of convergence.}

If
\[
\Tag{(1)}
A(x) = \sum a_{i} x^{i},\quad
B(x) = \sum b_{k} x^{k}
\]
are two power series with a finite domain of convergence, then the power series formed from them,
\[
\Tag{(2)}
\begin{aligned}
S(x) &= \sum (a_{i} + b_{i})x^{i} \\
D(x) &= \sum (a_{i} - b_{i})x^{i} \\
P(x) &= \sum\sum a_{i} b_{k} x^{i+k},
\end{aligned}
\]
also converge unconditionally \Pg{123} and uniformly in their common domain of convergence, and for each $x$ in this domain they represent the values $A(x) + B(x)$, $A(x) - B(x)$, $A(x)B(x)$; finally, these three requirements determine those series uniquely. Indeed, if $x$ lies in the domain of convergence of $A(x)$~and~$B(x)$, then
\[
\lim_{i=\infty} (a_{i} x^{i}) = 0,\quad
\lim_{k=\infty} (b_{k} x^{k}) = 0,
\]
and moreover for every term of either series we have
\[
a_{i} x^{i} < g,\quad
b_{k} x^{k} < g,
\]
where $g$ denotes a finite number. Thus for each of the three series above we have
\begin{gather*}
\lim (a_{i} ± b_{i})x^{i} = 0 \\
\lim (a_{i} b_{k} x^{i+k})
  = \PadTo{\lim}{\lim\limits_{\Strut[8pt]i\text{ or }k=\infty}}
     (a_{i} x^{i})(b_{k} x^{k}) = 0,
\end{gather*}
since in the last case one of the two factors is sure to stay below $g$, while the other is arbitrarily small for a sufficiently large index. All three series therefore converge unconditionally and uniformly for the same $x$ and can be summed in any order.

Now let $A_{n}(x)$ and $B_{n}(x)$ be the \Ord{$n$}{th} approximate values of $A(x)$ and $B(x)$, and let $S_{n}(x)$, $D_{n}(x)$, $P_{n}(x)$ be the corresponding approximate values of the three \Example{1}derived series~\Eq{(2)}. If we also note that for sufficiently large $n$ every term $a_{\nu} x^{\nu}$ or $b_{\nu} x^{\nu}$ with $\nu > n$ is divisible by any number~$\delta$, however small, it follows that for any~$\delta$, however small, and sufficiently large~$n$ we have
\[
\left.
\begin{aligned}
S_{n} &\equiv A_{n} + B_{n} \\
D_{n} &\equiv A_{n} - B_{n} \\
P_{n} &\equiv A_{n} B_{n}
\end{aligned}
\right\}\ (\mod.~\delta);
\]
that is, the series $S(x)$,~$D(x)$ and~$P(x)$ do indeed represent the values $A(x) ± B(x)$ and $A(x)B(x)$ to any prescribed accuracy~$\delta$. But these series are also uniquely determined by this requirement, for a second series~$\bar{S}(x)$, for example, that, like $S(x)$, was equal to $A(x) + B(x)$ for all values of $x$ in the common domain of convergence of $A(x)$ and $B(x)$ would have to be identical to $S(x)$. \Pg{124}

We will therefore call the series we have found \so{the sum}, \so{the difference}, and \so{the product of $A(x)$ and $B(x)$}, and denote them by $A(x) ± B(x)$ and $A(x) B(x)$, as appropriate.

Similarly, one can show that in the domain of convergent power series every nonzero series~$A(x)$ has a uniquely determined reciprocal series~$\bar{A}(x)$, which also has a finite domain of convergence and is equal there to $\dfrac{1}{A(x)}$.

Let
\[
A(x) = a_{m} x^{m} (1 + \alpha_{1} x + \alpha_{2} x^{2} + \dots);
\]
we look for $\bar{A}(x)$ in the form
\[
\bar{A}(x) = \frac{1}{a_{m} x^{m}}(1 + \bar{\alpha}_{1} x + \bar{\alpha}_{2} x^{2} + \dots).
\]
We must then choose the unknown coefficients~$\bar{\alpha}_{i}$ so that
\[
(1 + \alpha_{1} x + \alpha_{2} x^{2} + \dots)
(1 + \bar{\alpha}_{1} x + \bar{\alpha}_{2} x^{2} + \dots)
  = 1 + 0x + 0x^{2} + \dots
\]
holds, and this gives the equations
\[
\Tag{(3)}
\begin{gathered}
\bar{\alpha}_{1} + \alpha_{1} = 0 \\
\bar{\alpha}_{2} + \bar{\alpha}_{1} \alpha_{1} + \alpha_{2} = 0 \\
\vdots \\
\bar{\alpha}_{i} + \bar{\alpha}_{i-1} \alpha_{1} + \bar{\alpha}_{i-2} \alpha_{2} + \dots + \alpha_{i} = 0 \\
\DotRow{1},
\end{gathered}
\]
for the unknown coefficients $\bar{\alpha}_{1}$,~$\bar{\alpha}_{2}$,~\dots, which determine them uniquely, as was already proved in general on \Seite{101}.

I now show that the series so determined,
\[
1 + \bar{\alpha}_{1} x + \bar{\alpha}_{2} x^{2} + \dots,
\]
converges in a finite domain and is equal there to the reciprocal of the value of the series
\[
1 + \alpha_{1} x + \alpha_{2} x^{2} + \dots.
\]
Since by assumption this latter series has a finite domain of convergence in which $\lim (\alpha_{i} x^{i}\Sic{33}) = 0$, we can first mark out within this domain \Pg{125} a smaller domain for $x$ such that, for every value of $x$ in it and every~$i$, $\alpha_{i} x^{i}$~is divisible by at least $p^{i}$.

Indeed, if for a finite $x_{0}$ we have in general
\[
\alpha_{i} x_{0}^{i} < g\ (p),
\]
where $g$~denotes a finite number, and we then choose $\xi < x_{0}$ so that
\[
\frac{\xi}{x_{0}} \sim p^{\nu}\ (p),
\]
where $\nu$~is a positive number that we are about to determine, then we have
\[
\alpha_{i} \xi^{i} = (\alpha_{i} x_{0}^{i}) \left(\frac{\xi}{x_{0}}\right)^{i}
  < gp^{\nu i},
\]
and however $g$ is given, we can always choose $\nu$ large enough that for every $i = 1$, $2$,~\dots\ we have $gp^{\nu i} \lesssim p^{i}\ (p)$; then, indeed, for all $x \lesssim \xi$ we have
\[
\alpha_{i} x^{i} < p^{i},
\]
as we wanted to prove.

I now claim, second, that for all these values of $x$ each term $\bar{\alpha}_{i} x^{i}\Sic{34}$ is also divisible by at least $p^{i}$; and since then we certainly have $\lim(\bar{\alpha}_{i} x^{i}) = 0$, this proves that the second series converges at least in this domain $x \lesssim \xi\ (p)$.

To prove this, I assume that we have already shown that for all indices $k = 1$, $2$,~\dots~$i - 1$, $\bar{\alpha}_{k} x^{k}$~is divisible by at least $p^{k}$. If we then multiply the \Ordsup{$i$}{th}~equation~\Eq{(3)} by~$x^{i}$, write it in the form
\[
(\bar{\alpha}_{i} x^{i})·1
  + (\bar{\alpha}_{i-1} x^{i-1})(\alpha_{1} x)
  + (\bar{\alpha}_{i-2} x^{i-2})(\alpha_{2} x^{2}) + \dots
  + (\alpha_{i} x^{i}) = 0,
\]
and note that, by assumption, all the products in it except the first are divisible by $p^{i}$, it follows that the same must hold for $\bar{\alpha}_{i} x^{i}$. Now since by the first equation in~\Eq{(3)} $\bar{\alpha}_{1} x = -\alpha_{1} x$ contains at least $p^{1}$, the assertion is fully proved.

Since the two series $\sum \alpha_{i} x^{i}$ and $\sum \bar{\alpha}_{i} x^{i}$ thus have a finite domain of convergence and their product is one in that domain, it follows from the theorem proved above for products that in this \Pg{126} domain the second series is equal to the reciprocal of the value of the first, and this property uniquely determines it.

It follows that the domain of all convergent power series forms a field, since the four elementary arithmetic operations are defined in it so that they can be carried out without restriction and with unique results. For if $A(x)$ is not identically zero, then every equation
\[
A·X = B
\]
has the uniquely determined solution
\[
X = B·A^{-1} = \frac{B}{A}.
\]

I add here a remark that will be important for what follows: in the field of convergent power series, what is known as \so{differentiation} can likewise be carried out without restriction and with a unique result.

For if
\[
A(x) = a_{0} + a_{1} x + a_{2} x^{2} + \dots
\]
is any series, then we call the power series
\[
A'(x) = a_{1} + 2a_{2} x + 3a_{3} x^{2} + \dots.
\]
the \so{derived series} or \so{derivative} $A'(x)$ of $A(x)$. Now if for a particular~$x$ the series $A(x)$~converges, so that
\[
\lim_{i=\infty} (a_{i} x^{i}) = 0,
\]
the same holds for~$A'(x)$ at that same $x$, for
\[
\lim_{i=\infty} (ia_{i} x^{i-1}) = \frac{1}{x} \lim_{i=\infty} i(a_{i} x^{i}) = 0,
\]
since every integer satisfies $i \lesssim 1$. Naturally the same holds for the derivative of~$A'(x)$,
\[
A''(x) = 1·2a_{2} + 2·3a_{3}\Sic{35} x + \dots,
\]
which is called \so{the second derivative of~$A(x)$}, and in general for all derivatives $A'''(x)$, $A''''(x)$,~\dots\ of~$A(x)$, of arbitrarily high order.

\Sect{6-7}{\Pg{127}\S~7.}{Infinite products.}{§ 7. Infinite products.}

We may mention briefly here that infinite products
\[
\Tag{(1)}
P = B_{0} B_{1} B_{2} \dots
\]
of $p$-adic numbers can also be studied arithmetically in just the same way as infinite sums, provided that such a product converges, that is, that as the number of factors increases it approaches a uniquely determined $p$-adic number, so that this number is represented to any prescribed accuracy by the product of a number of these factors whose indices lie below a bound chosen sufficiently large. We exclude here the trivial case in which one (or more) of these factors is zero.

Such a product converges to a definite limit if and only if, after taking an arbitrarily high power~$p^{k}$ of $p$ as the modulus, we can specify a bound~$n$ such that the product
\[
B_{\nu_{1}} B_{\nu_{2}} \dots B_{\nu_{r}}
\]
of any number of factors of~$P$ whose indices~$\nu_{i}$ are greater than $n$ is congruent to one modulo~$p^{k}$, that is, if the product of any number of sufficiently far-off terms differs from one by as little as we please. For then $P$ converges to the uniquely determined $p$-adic number~$P$ whose \Ord{$k$}{th} approximate value is
\[
P^{(k)} = B_{0} B_{1} B_{2} \dots B_{n}\Sic{36},
\]
that is, to the number
\[
\Tag{(2)}
P = P^{(0)} + (P^{(1)} - P^{(0)}) + (P^{(2)} - P^{(1)}) + \dots\ (p).
\]

For this, it is first necessary that each individual factor~$B_{\nu}$ whose index is greater than $n$ should itself be congruent to one modulo~$p^{k}$. Thus if we put, in general,
\[
B_{\nu} = 1 + A_{\nu},
\]
then for sufficiently large~$\nu$, $A_{\nu}$~must be divisible by any power of $p$, however high, or, in other words, we must have \Pg{128}
\[
\lim A_{\nu} = 0\ (p).
\]
But this necessary condition is also sufficient; for if it is satisfied, then clearly every product
\begin{align*}
B_{\nu_{1}} B_{\nu_{2}} \dots B_{\nu_{r}}
  &= (1 + A_{\nu_{1}}) (1 + A_{\nu_{2}}) \dots (1 + A_{\nu_{r}}) \\
  &= 1 + A_{\nu_{1}} + \dots + A_{\nu_{r}}
  + A_{\nu_{1}} A_{\nu_{2}} + \dots
\end{align*}
of any number of such factors is also congruent to one modulo~$p^{k}$, since each of the products $A_{\nu_{1}} A_{\nu_{2}} \dots$ is divisible by $p^{k}$. This gives us the following simple result:
\begin{Theorem}
An infinite product
\[
P = B_{1} B_{2} B_{3} \dots = (1 +A_{1}) (1 + A_{2}) (1 + A_{3}) \dots
\]
represents a uniquely determined $p$-adic number to any prescribed accuracy if and only if
\[
\lim_{\nu=\infty\Sic{37}} A_{\nu} = 0\ (p)
\]
holds.
\end{Theorem}

\setcounter{footnote}{0}\PaperStart{9}{Chapter Seven. The elements of analysis and algebra in the domain of the p-adic numbers.}
\PartTitle{\Pg{129}Chapter Seven.}{The elements of analysis and algebra in the domain of the $p$-adic numbers.}
\Sect{7-1}{\S~1.}{Variable quantities. Functions, continuity, and differentiability. $p$-adic power series are continuous and differentiable functions of their argument in their domain of convergence.}{§ 1. Variable quantities. Functions, continuity, and differentiability. p-adic power series are continuous and differentiable functions of their argument in their domain of convergence.}

I now turn to the question of how the value of a power series~$A(x)$ depends on the value of its argument, and for this purpose I extend the concept of a continuous and differentiable function, familiar from elementary analysis, to the domains of $p$-adic numbers considered here.

In a given domain~$B$\; of $p$-adic numbers, a quantity~$x$ is said to be \so{free to vary or variable} if it can take on every numerical value in that domain. If $x_{0}$ is a number in that domain, all the numbers~$x$ in it for which the difference $x - x_{0}$ lies below a bound~$\delta$ chosen sufficiently small form a subdomain of~$B$ called \so{the \Example{78}neighborhood of~$x_{0}$}. A variable quantity~$x$ can take \so{infinitely small values} in a domain if the domain contains numbers smaller than any nonzero magnitude~$\delta$, however small.

A quantity~$y$ is called \so{a function of the independent variable~$x$ within a given domain~$B$} if there is a procedure for computing $y$ to any prescribed accuracy as soon as $x$ is given arbitrarily in that domain. For example, \Pg{130}
\[
y = \frakf(x) = a_{k} x^{k} + a_{k-1} x^{k-1} + \dots + a_{0}\ (p)
\]
is an integral rational function of~$x$ when the coefficients~$a_{i}$ are arbitrary $p$-adic numbers. More generally,
\[
y = A(x) = a_{0} + a_{1} x + a_{2} x^{2} + \dots\ (p),
\]
when $A(x)$ is any convergent power series, is also a function of~$x$ in its domain of convergence.

A function $y = \frakf(x)$ is called \so{continuous} at a point $x = \xi$ of its domain if the limit of the difference
\[
\frakf(\xi + h) - \frakf(\xi)
\]
becomes infinitely small as $h$ converges to zero in any way whatever. Such a function is called \so{differentiable} at the point $\xi$ if
\[
\lim_{h=0} \frac{\frakf(\xi + h) - \frakf(\xi)}{h} = \frakf'(\xi)
\]
converges to a limit independent of the values of $h$ and of the way $h$ decreases, and hence dependent only on $\xi$. This limit is called the \so{derivative} or \so{the differential quotient of $\frakf(x)$ with respect to $x$ at the point~$\xi$}.

\begin{Theorem}
A power series $A(x) = \sum a_{i} x^{i}$ is continuous and differentiable for every value of $x$ within its domain of convergence, and its derivative at each point is equal to the derived series $A'(x) = \sum i a_{i} x^{i-1}$.
\end{Theorem}

For let $r$ be the radius of convergence of that series and let $\xi < r$ be any number in its domain of convergence. If $h < r$ is another value of the argument in this same domain, then $\xi + h < r$ belongs to this domain as well, and the corresponding value of $A(x)$ is equal to
\begin{align*}
A(\xi + h)
  &= a_{0} + a_{1} (\xi + h) + a_{2} (\xi + h)^{2} + \dots \\
  &= a_{0} + a_{1} \xi + a_{1} h + a_{2} \xi^{2} + 2 a_{2} \xi h + a_{2} h^{2} + \dots.
\end{align*}
For the chosen values $\xi$~and~$h$, the second representation of this series also converges unconditionally and uniformly. For if, as is always possible, we choose $\rho$~in the domain of convergence of $A(x)$ so that \Pg{131}
\[
\xi \lesssim \rho < r,\quad h \lesssim \rho < r\ (p),
\]
holds, then for its general term $a_{i}\dbinom{i}{k} \xi^{k} h^{i-k}$ we have
\[
a_{i}\binom{i}{k} \xi^{k} h^{i-k}
  \lesssim a_{i} \rho^{k} \rho^{i-k}
  = a_{i} \rho^{i}\ (p),
\]
because every binomial coefficient $\dbinom{i}{k}$ is an integer and hence at most equivalent to one. Thus each term of this series approaches the limit zero when $k$ or $i - k$ grows without bound.

If, then, we arrange this series in powers of $h$, as we are now allowed to do, and note that the coefficients of the successive powers of $h$ are clearly, apart from the factors $\dfrac{1}{2!}$,~$\dfrac{1}{3!}$,~\dots, the successive derived series of $A(\xi)$, we see that what is known as the \so{\Example{73}Taylor expansion} holds also for the domain of any prime~$p$ and for all increments~$h$ in the domain of convergence of $A(x)$:
\[
A(\xi + h) = A(\xi) + A'(\xi)h + \frac{A''(\xi)}{2!} h^{2} + \dots.
\]
Now let $h$~become infinitely small, as we can always do for any convergent power series. The last equation then shows that we do indeed have
\[
\lim_{h=0} \frac{A(\xi + h) - A(\xi)}{h} = A'(\xi),
\]
that is, that $A(x)$ is continuous and differentiable at every point $\xi$ in its domain of convergence, and that its differential quotient there is equal to $A'(\xi)$.

\Sect{7-2}{\S~2.}{The exponential function in the domain of $p$-adic numbers.}{§ 2. The exponential function in the domain of p-adic numbers.}

I now ask whether there is a function
\[
\Tag{(1)}
E(x) = e_{0} + e_{1} x + e_{2} x^{2} + \dots\ (p)
\]
of $x$ that can be represented by a convergent power series in a finite neighborhood of the point $x = 0$ and that satisfies the functional equation \Pg{132}
\[
\Tag{(2)}
E(x + y) = E(x)E(y)
\]
in its domain.

We exclude the two trivial constant solutions $E(x) = 0$ and $E(x) = 1$ of this problem. Then, taking $y = 0$ in equation~\Eq{(2)} gives
\[
E(x) = E(x + 0) = E(x)·E(0) = e_{0}·E(x),
\]
so $e_{0} = 1$ must hold.

Further, from \Eq{(2)} we get, for the derivative of the series
\[
E(x) = 1 + e_{1} x + e_{2} x^{2} + \dots,
\]
the equation
\begin{align*}
\Tag{(3)}
&E'(x) = \lim_{h=0} \frac{E(x + h) - E(x)}{h}
       = \lim \frac{E(x)·E(h) - E(x)}{h} \\
&= E(x) \lim \frac{E(h) - 1}{h}
 = E(x)·\lim_{h=0} (e_{1} + h e_{2} + h^{2} e_{3} + \dots) \\
&= e_{1}·E(x).
\end{align*}
Thus $e_{1} \neq 0$ must hold, for otherwise the equation
\[
E'(x) = e_{1} + 2e_{2} x + 3e_{3} x^{2} + \dots = 0
\]
would give $e_{1} = e_{2} = \dots = 0$, and hence $E(x) = 1$.

Finally, if $E(x) = 1 + e_{1} x + \dots$ is a power series satisfying the requirement~\Eq{(2)} and converging for all $x < \rho$, and if $c$ denotes any constant, then
\[
\bar{E}(x) = E(cx) = 1 + ce_{1} x + c^{2} e_{2} x^{2} + \dots
\]
is also a solution of our problem, for
\[
\bar{E}(x) \bar{E}(y) = E(cx)E(cy) = E(c(x + y)) = \bar{E}(x + y),
\]
and the new series converges for all $cx < \rho$, or $x < \dfrac{\rho}{c}$, and so has a finite domain of convergence as well.

Thus if equation~\Eq{(2)} has a solution at all,
\[
\Tag{(4)}
E(x) = 1 + e_{1} x + \dots,
\]
it also has a solution \Pg{133}
\[
\Tag{(4^{a})}
\bar{E}(x) = E\left(\frac{x}{e_{1}}\right)
  = 1 + x + \frac{e_{2}}{e_{1}^{2}} x^{2} + \dots,
\]
in which $e_{1} = 1$, and conversely every solution~\Eq{(4^{a})} gives a single solution~\Eq{(4)} in which $e_{1}$ has any prescribed nonzero value. We can therefore assume from the outset that the solution is in the form
\[
E(x) = 1 + x + e_{2} x^{2} + e_{3} x^{3} + \dots.
\]

Since for this solution we must have $E'(x) = E(x)$ by~\Eq{(3)}, it follows further that for all its derivatives we have
\[
E(x) = E'(x) = E''(x) = \dots,
\]
and these conditions uniquely determine the series we are looking for. Indeed, taking $x = 0$ in them gives
\[
E(0) = E'(0) = E''(0) = \dots = 1,
\]
and so Taylor's theorem gives the following series for $E(x)$:
\[
\Tag{(5)}
\begin{aligned}
E(x) &= E(0 + x) = E(0) + E'(0)x + \frac{E''(0)}{2!} x^{2} + \dots \\
     &= 1 + \frac{x}{1} + \frac{x^{2}}{2!} + \frac{x^{3}}{3!} + \dots.
\end{aligned}
\]
If the series~\Eq{(5)} thus determined converges in a finite domain, it really does satisfy the functional equation~\Eq{(2)} there. For one thing, as we can see by differentiating term by term, $E(x) = E'(x) = E''(x) = \dots$. And if $x$~and~$y$ are two numbers in the domain of convergence of our series, then by Taylor's theorem we do indeed have
\[
\Tag{(5^{a})}
\begin{aligned}
E(x + y)
  &= E(x) + E'(x)·\frac{y}{1} + E''(x) \frac{y^{2}}{2!} + \dots \\
  &= E(x) \left(1 + \frac{y}{1!} + \frac{y^{2}}{2!} + \dots\right) = E(x)E(y).
\end{aligned}
\]

By the observation made above, all and only the solutions of equation~\Eq{(2)} arise from the one just found by \Pg{134} replacing $x$ by $cx$, where $c$~is an arbitrary constant. Thus the most general power series satisfying the functional equation~\Eq{(2)} is
\[
\Tag{(5^{b})}
\bar{E}(x) = E(cx)
  = 1 + \frac{cx}{1} + \frac{c^{2} x^{2}}{2!} + \frac{c^{3} x^{3}}{3!} + \dots,
\]
and for each $c$ it is uniquely determined by the further condition that $\bar{E}'(x) = c\bar{E}(x)$, or by the simpler condition that
\[
\Tag{(5^{c})}
\bar{E}'(0) = c
\]
holds. In what follows we will always consider the series $E(x)$ given by \Eq{(5)}.

It remains, then, only to examine the domain of convergence of the series~\Eq{(5)}, that is, to find the values of $x$ for which
\[
\lim_{m=\infty} \frac{x^{m}}{m!} = 0
\]
holds. Since $m!$ is of nonnegative order for every $m$, we see first that the series~$E(x)$ certainly diverges if $x$ is of order zero or of negative order. If, on the other hand, $x = px_{0}$ has order~$1$ or higher, then by the result at the bottom of \Seite{111} the general term
\[
\frac{x^{m}}{m!} = \frac{p^{m}}{m!} x_{0}^{m}
\]
has order number at least
\[
\Tag{(6)}
m - \frac{m - s_{m}}{p - 1} = \frac{m(p - 2) + s_{m}}{p - 1},
\]
and this number grows without bound as $m$ increases if $p > 2$, that is, if $p$ is any odd prime; for it is then greater than $\dfrac{m}{p - 1}$. If, on the other hand, $p = 2$, then the order number of $\dfrac{p^{m}}{m!}$ is equal to~$s_{m}$, that is, the digit sum of the dyadic representation of~$m$. This number certainly does not tend to infinity with $m$, for all the powers $2$,~$2^{2}$,~\dots\ of $2$, for example, have the very smallest possible digit sum, one. If, however, in this case $x = 2^{2} x_{0}$, where $x_{0}$ is integral, then the order number \Pg{135} of $\dfrac{x^{m}}{m!} = \dfrac{2^{2m}}{m!} x_{0}^{m}$ is equal to or greater than
\[
\Tag{(6^{a})}
2m - \mu_{m} = 2m - (m - s_{m}) = m + s_{m};
\]
that is, the power series~$E(x)$ converges for all these values.

In either case, then, we have the following simple and interesting result:
\begin{Theorem}
For an odd $p$, the series
\[
E(x) = 1 + \frac{x}{1} + \frac{x^{2}}{2!} + \frac{x^{3}}{3!} + \dots\ (p)
\]
represents a $p$-adic number if and only if $x$~is a multiple of $p$. If, on the other hand, $p = 2$, then $x$ must be a multiple of $4$.
\end{Theorem}

From the fundamental property~\Eq{(2)} of the power series~$E(x)$, provided that $x$~and~$y$ both belong to its domain of convergence, we get the equations
\begin{gather*}
E(x)E(y) = E(x + y) \\
E(x)E(-x) = E(0) = 1, \quad\text{hence}\quad
E(-x) = \frac{1}{E(x)},
\end{gather*}
hence
\[
\Tag{(7)}
\frac{E(y)}{E(x)} = E(y)E(-x) = E(y - x),
\]
and for any integer~$m$,
\[
\Tag{(7^{a})}
E(x)^{m} = E(mx).
\]

The equation $y = E(x)$ defines the variable~$y$ as a single-valued function of $x$ within the domain of convergence of $E(x)$, since a single number~$y$ belongs to each number~$x$. But the converse holds too: for a given~$y$ there is at most one number~$x$ in the domain of convergence of our series that satisfies the equation $E(x) = y$. For if there were two distinct values $x$~and~$x'$ for a particular $y$ such that
\[
E(x) = y, \quad E(x') = y
\]
held, then by~\Eq{(7)} we would have to have \Pg{136}
\[
E(x' - x) = \frac{y}{y} = 1.
\]
There would thus have to be a nonzero number $\xi = x' - x$ in the domain of convergence of $E(x)$ for which
\[
\Tag{(8)}
E(\xi) = 1 + \xi + \frac{\xi^{2}}{2!} + \dots = 1
\]
holds. But this is impossible. Indeed, subtracting $1$ from both sides of this equation and dividing by~$\xi$ would give
\[
\Tag{(8^{a})}
1 + \frac{\xi}{2!} + \frac{\xi^{2}}{3!} + \dots + \frac{\xi^{m-1}}{m!} + \dots = 0\ (p).
\]
But this equation cannot hold if $\xi$ is taken to be any nonzero number in the domain of convergence of the series. For if $\xi = p^{k} \xi_{0}$ is of the \Ordsup{$k$}{th}~order, where $k$ must be at least~$1$ for an odd $p$ but at least $2$ for $p = 2$, then $\dfrac{\xi^{m-1}}{m!}$ has order
\[
\Tag{(9)}
(m - 1)k - \frac{m - s_{m}}{p - 1}.
\]
Now since this number can be written in the two cases we have distinguished in the forms
\[
\Tag{(9^{a})}
(m - 1)(k - 1) + \frac{(m - 1)(p - 3) + (m - 2) + s_{m}}{p - 1}
\]
and
\[
\Tag{(9^{b})}
(m - 1)(k - 2) + (m - 2) + s_{m},
\]
in that order, we see that this order number is at least one for every $m = 2$,~$3$,~\dots, since in the first case $m - 2$,~$k - 1$,~$p - 3$ and in the second $m - 2$,~$k - 2$ are nonnegative, while in both cases $s_{m}$ is certainly positive. Hence all the terms of the series~\Eq{(8^{a})} except the first, and thus their sum as well, are smaller than one; so equation~\Eq{(8^{a})} is impossible.

If in the power series~$E(x)$ we give the variable~$x$ any $p$-adic value belonging to its domain of convergence, that is, one divisible by $p$, or by $4$ when $p = 2$, then \Pg{137}
\[
y = E(x) = 1 + x\left(1 + \frac{x}{2!} + \frac{x^{2}}{3!} + \dots\right) = 1 + z
\]
is a principal unit for the odd prime~$p$, or a principal unit modulo~$4$ when $p = 2$. For the series in parentheses on the right is equivalent to one by the proof just given, so in this equation we always have $z \sim x\ (p)$. We can therefore state the following theorem:
\begin{Theorem}
Within its domain of convergence the function~$E(x)$ represents only principal units modulo~$p$ when $p$ is odd, and only principal units modulo~$4$ when $p = 2$; in both cases the equation
\[
\Tag{(10)}
y = E(x) = 1 + z,
\]
holds, and between the corresponding $p$-adic numbers $z$~and~$x$ we always have the congruence
\[
\Tag{(11)}
\frac{z}{x} \equiv 1\ (\mod.~p).
\]
Thus they always have the same order number and the same initial coefficient.
\end{Theorem}

If in the series~$E(x)$ we replace the variable~$x$ by a power series~$\phi(\xi)$ that converges in a domain $\xi < \xi_{0}$, and whose individual terms in that domain are all divisible by at least $p$ (or by at least~$2^{2}$ when $p = 2$), then
\[
E(\phi(\xi)) = 1 + \frac{\phi(\xi)}{1!} + \frac{\phi(\xi)^{2}}{2!} + \dots
\]
is an unconditionally convergent power series in~$\xi$ in the same domain, and so can be arranged in powers of $\xi$.

For if we first assume that $p$ is an odd prime, we can write $\phi(\xi)$, for all $\xi < \xi_{0}$, in the form
\[
\phi(\xi) = p \bar{\phi}(\xi),
\]
where now
\[
\bar{\phi}(\xi) = \bar{a}_{0} + \bar{a}_{1} \xi + \bar{a}_{2} \xi^{2} + \dots
\]
is a power series whose terms $\bar{a}_{i} \xi^{i}$ are all integral modulo~$p$. \Pg{138}

Now in the double series
\[
E(\phi(\xi)) = 1 + \frac{p}{1!}\, \bar{\phi}(\xi) + \frac{p^{2}}{2!}\, \bar{\phi}(\xi)^{2} + \dots,
\]
first, for sufficiently large $n$ all the terms in all the power series after $\dfrac{p^{n}}{n!}\bar{\phi}(\xi)^{n}$ are divisible by any given power~$p^{s}$ of $p$, however high, because $\lim\limits_{\nu=\infty} \dfrac{p^{\nu}}{\nu!} = 0$, while all the terms of $\bar{\phi}(\xi)^{\nu}$ are integral modulo~$p$. Second, in the truncated double series
\[
1 + \frac{p}{1!}\, \bar{\phi}(\xi)
  + \frac{p^{2}}{2!}\, \bar{\phi}(\xi)^{2} + \dots
  + \frac{p^{n}}{n!}\, \bar{\phi}(\xi)^{n}
\]
left after dropping all those series, for sufficiently large $\nu$ all the terms following the term $\bar{a}_{\nu} \xi^{\nu}$ of $\bar{\phi}(\xi)$ are likewise divisible by $p^{s}$, because $\bar{\phi}(\xi)$ converges; that is, we have
\[
\bar{\phi}(\xi)
  \equiv \bar{a}_{0} + \bar{a}_{1} \xi + \dots + \bar{a}_{\nu} \xi^{\nu}\ (\mod.~p^{s}),
\]
and from this we get the further congruences
\[
\bar{\phi}(\xi)^{i}
  \equiv (\bar{a\Sic{40}}_{0}
        + \bar{a\Sic{41}}_{1} \xi + \dots
        + \bar{a\Sic{42}}_{\nu} \xi^{\nu})^{i}
  \ (\mod.~p^{s}) \quad (i = 1, 2, \dots n).
\]

It follows that the series~$E(\phi(\xi))$ is indeed unconditionally convergent for all values $\xi < \xi_{0}$, so that its terms can be summed in any order. The same theorem is proved in exactly the same way for the case $p = 2$, provided that in this case all the terms of the power series~$\phi(\xi)$ are divisible by at least $2^{2}$ for all $\xi < \xi_{0}$.

It follows, finally, that under the assumption just made the power series $\eta = E(\phi(\xi))$ is a differentiable function of~$\xi$ throughout the domain $\xi < \xi_{0}$, and that
\[
\frac{d\eta}{d\xi} = \frac{dE}{d\xi} = E(\phi(\xi)) \phi'(\xi).
\]
For if, in the two equations
\[
\eta = E(x),\quad x = \phi(\xi),
\]
$d\xi$ is an infinitely small increment of~$\xi$ and $dx$~and~$d\eta$ are the increments of~$x$ and of~$\eta$ that correspond to this $d\xi$, then we have \Pg{139}
\[
\Tag{(12)}
\frac{d\eta}{d\xi}
  = \frac{d\eta}{dx}·\frac{dx}{d\xi}
  = \frac{dE}{dx}·\frac{dx}{d\xi}
  = E(\phi(\xi)) \phi'(\xi),
\]
which proves the assertion above.

Following the customary notation of elementary function theory, I will denote this series by $e^{x}$ only for those values of~$x$ that lie in the domain of convergence of $E(x)$, and I will call the function defined for all $x < 1\ (p)$, or, when $p = 2$, for all $x < 2\ (2)$, and nowhere else,
\[
y = e^{x} = 1 + \frac{x}{1!} + \frac{x^{2}}{2!} + \dots\ (p),
\]
\so{the exponential function for the domain of~$p$}.

\Sect{7-3}{\S~3.}{The logarithm in the domain of $p$-adic numbers.}{§ 3. The logarithm in the domain of p-adic numbers.}

On the basis of the results we have found so far, we now want to examine more closely the function defined by the equation
\[
\Tag{(1)}
y = e^{x}
\]
and show that, just as $y$ can be represented in a certain domain of $x$ by a convergent power series, so too $x$ can be represented uniquely by a power series in $y$. For if $x \lesssim p$ for an odd~$p$, or $x \lesssim 2^{2}$ for $p = 2$, then we have
\[
y = 1 + \frac{x}{1!} + \frac{x^{2}}{2!} + \dots = 1 + z,
\]
where $z \sim x\ (p)$. Thus between the two variables $x$~and~$z$ we have the equation
\[
\Tag{(2)}
z = \frac{x}{1!} + \frac{x^{2}}{2!} + \dots.
\]

We now ask: Is there a power series in~$z$, which we will write as \Pg{140}
\[
\Tag{(3)}
\frakL(z) = b_{0} + b_{1} z + \dots,
\]
for which $x = \frakL(z)$, and which therefore satisfies
\[
\Tag{(4)}
e^{\frakL(z)} = y = 1 + z
\]
?

I assume that the series~\Eq{(3)} we are looking for converges in a finite domain and that in this domain all its terms $b_{i} z^{i}$ are divisible by at least $p$ or $2^{2}$, as the case may be. The theorem proved on \Seite{137}~ff.\ then tells us that
\[
\Tag{(4^{a})}
e^{\frakL(z)} = 1 + \frac{\frakL(z)}{1!} + \frac{\frakL(z)^{2}}{2!} + \dots
\]
is unconditionally convergent in the same domain and can be rearranged into a power series proceeding in powers of $z$. The question is how to choose the coefficients~$b_{i}$ of~$\frakL(z)$ so that the infinite series~\Eq{(4^{a})} is equal to $1 + z$.

First, in the series~\Eq{(3)} we must have $b_{0} = 0$, since by the theorem we have just proved on \Seite{136}, for $z = 0$ and thus $y = 1$, we must have $x = \frakL(0) = 0$.

Now suppose there were such a power series~\Eq{(3)} with a finite domain of convergence. If we then differentiate equation~\Eq{(4)} with respect to $z$, using equation~\Eq{(12)} on \Seite{139}, and note that $\dfrac{d e^{x}}{dx} = e^{x} = 1 + z$, we get
\[
\Tag{(4^{b})}
e^{\frakL(z)} \frakL'(z) = (1 + z) \frakL'(z) = 1.
\]
The series~$\frakL'(z)$ must therefore satisfy the equation
\begin{align*}
(1 + z) \frakL'(z)
  &= (1 + z)(b_{1} + 2b_{2} z + 3b_{3} z^{2} + \dots) \\
  &= b_{1} + (b_{1} + 2b_{2}) z + (2b_{2} + 3b_{3}) z^{2} + \dots = 1,
\end{align*}
and by comparing coefficients in it we get for the $b_{i}$ the values
\[
b_{1} = 1,\quad
b_{2} = -\tfrac{1}{2},\quad
b_{3} = +\tfrac{1}{3},\quad
b_{4} = -\tfrac{1}{4},\ \dots.
\]
So if there is any power series at all satisfying equation~\Eq{(4)}, it is the following: \Pg{141}
\[
\Tag{(5)}
\frakL(z) = z - \frac{z^{2}}{2} + \frac{z^{3}}{3} - \frac{z^{4}}{4} + \dots.
\]
First we see that this series really does have a finite domain of convergence: it converges for all $z \lesssim p$ but diverges for $z \gtrsim 1$. For if $z$ is of order zero or of negative order, then so is~$z^{m}$, and hence a~fortiori~$\dfrac{z^{m}}{m}$. If, on the other hand, $z = pz_{0}$ is of the first or higher order, then certainly
\[
\lim_{m=\infty} \frac{z^{m}}{m} = \lim_{m=\infty} \frac{p^{m}}{m}·z_{0}^{m} = 0.
\]

Indeed, the order number of $\dfrac{p^{m}}{m}$, by \Eq{(2)} on \Seite{111}, is
\[
\Tag{(6)}
\begin{gathered}
m - \frac{s_{m-1} - s_{m} + 1}{p - 1}
  = \frac{m(p - 1) - 1 - s_{m-1}}{p - 1} + \frac{s_{m}}{p - 1} \\
  \geqq \frac{(m - 1) - s_{m-1}}{p - 1} + \frac{s_{m}}{p - 1}
  = \mu_{m-1} + \frac{s_{m}}{p - 1},
\end{gathered}
\]
that is, it is greater than the order number~$\mu_{m-1}$ of~$(m - 1)!$, which of course grows without bound as $m$ increases. It follows further from the same inequality that for $z = pz_{0}$ each individual term has order number at least~$1$, since the order number~\Eq{(6)} is greater than the number $\mu_{m-1} + \dfrac{s_{m}}{p - 1}$, in which $s_{m}$ is certainly positive. If, in particular, $p = 2$ and $z = 2^{2} z_{0}$, then $\dfrac{z^{m}}{m} = \dfrac{2^{2m}}{m} z_{0}^{m}$ has order number at least
\[
\Tag{(7)}
\begin{aligned}
2m - s_{m-1} + s_{m} - 1
  &= (m - 1) - s_{m-1} + m + s_{m} \\
  &= \mu_{m-1} + m + s_{m},
\end{aligned}
\]
and this is always at least~$2$, since $m$ and $s_{m}$ are both $\geqq 1$.

So if in~$e^{x}$ we replace $x$ by
\[
\frakL(z) = \frac{z}{1} - \frac{z^{2}}{2} + \frac{z^{3}}{3} - \dots
\]
and take $z < 1\ (p)$ for an odd~$p$, but $z < 2^{1}\ (2)$ for $p = 2$, then the power series~$\frakL(z)$ converges unconditionally, and each of its terms is \Pg{142} divisible by at least $p$ or by at least~$2^{2}$, as the case may be. By the theorem proved on \Seite{137}~f., the series
\[
\Tag{(8)}
e^{\frakL(z)} = 1 + \frac{\frakL(z)}{1!} + \frac{\frakL(z)^{2}}{2!} + \dots = \chi(z)
\]
therefore converges unconditionally and can be arranged in powers of $z$. We can now easily see that in the series so arranged,
\[
\chi(z) = 1 + z + c_{2} z^{2} + \dots,
\]
in which $c_{0} = c_{1} = 1$, as we can see directly from the expansion, all the remaining coefficients must be zero. For if we differentiate the equation~\Eq{(8)} above with respect to~$z$, then by \Eq{(12)} on \Seite{139} we get
\[
e^{\frakL(z)}·\frakL'(z) = \chi'(z);
\]
or, since $e^{\frakL(z)} = \chi(z)$ and by~\Eq{(4^{b})} we have $\frakL'(z) = \dfrac{1}{1 + z}$, this equation becomes
\[
\chi(z) = \chi'(z) (1 + z),
\]
that is,
\[
1 + z + c_{2} z^{2} + \dots = (1 + 2c_{2} z + 3c_{3} z^{2} + \dots) (1 + z).
\]
Carrying out the multiplication and comparing coefficients then gives
\[
2c_{2} + 1 = 1,\quad
3c_{3} + 2c_{2} = c_{2},\ \dots,
\]
that is,
\[
c_{2} = c_{3} = c_{4} = \dots = 0;
\]
our assertion is thus proved in full.

The considerations we have just gone through show that if $p$ is odd, then for every $\zeta < 1$ we have
\begin{align*}
e^{\zeta}
   = 1 + \frac{\zeta}{1!} + \frac{\zeta^{2}}{2!} + \dots
  &= 1 + \epsilon_{1} p + \epsilon_{2} p^{2} + \dots \\
  &= 1\MathOrd{,}\epsilon_{1}\,\epsilon_{2}\dots = \epsilon = 1 + \eta,
\end{align*}
where $\epsilon = 1 + \eta$ is a principal unit modulo~$p$, that is, a unit congruent to~$1$ modulo~$p$. Conversely, they show that if $\epsilon = 1 + \eta$ is any principal unit modulo~$p$, then there is a number divisible by $p$, uniquely determined by what was shown at the bottom of \Seite{135}, \Pg{143}
\[
\zeta = \frac{\eta}{1} - \frac{\eta^{2}}{2} + \frac{\eta^{3}}{3} - \dots,
\]
for which $e^{\zeta} = \epsilon$. The same holds for the even prime~$2$; only now $\zeta$ must be divisible at least by $4$, and the equation $e^{\zeta} = \epsilon$ then gives
\[
\epsilon = 1\MathOrd{,}0\,\epsilon_{2} \dots = 1 + \eta
\]
as a principal unit modulo~$4$, so that $\eta$ too is divisible at least by $4$.

In keeping with the corresponding terminology of elementary analysis, we will call the $p$-adic number~$\zeta$ determined by the equation
\[
e^{\zeta} = \epsilon
\]
\so{the logarithm of $\epsilon$ for the domain of~$p$} and denote it by $\ilg \epsilon$. Conversely, if we should want a name for it, we will call \so{$\epsilon$ the antilogarithm of~$\zeta$}. We can then state the result of the considerations we have just gone through in the following fundamental theorem, in which $p$ denotes an odd prime:
\begin{Theorem}
Every principal unit modulo~$p$ or modulo~$4$ always has a single logarithm divisible by $p$ or by $4$, respectively, and conversely, every number divisible by $p$ or by $4$ is the logarithm of a uniquely determined principal unit modulo~$p$ or modulo~$4$, respectively.

If
\[
e^{\zeta} = \epsilon \quad\text{and}\quad
e^{\zeta'} = \epsilon'
\]
are any two principal units for $p$ or $4$, then the equations
\[
e^{\zeta+\zeta'\Sic{43}} = \epsilon\epsilon',\quad
e^{\zeta-\zeta'} = \frac{\epsilon}{\epsilon'},\quad
e^{\zeta m}  = \epsilon^{m}
\]
give the relations
\[
\ilg (\epsilon\epsilon') = \ilg \epsilon + \ilg \epsilon',\quad
\ilg \frac{\epsilon}{\epsilon'} = \ilg \epsilon - \ilg \epsilon',\quad
\ilg (\epsilon^{m}) = m\ilg \epsilon.
\]
\end{Theorem}

To show how easily the logarithms of principal units can be calculated for the domain of a prime that is not too large, I will \Pg{144} work out a few logarithms for the domain of $3$, accurate to $7$ places. For this I first give the triadic values of the coefficients in the series
\[
\ilg (1 + x)
  = \frac{x}{1} - \frac{x^{2}}{2} + \frac{x^{3}}{3} - \frac{x^{4}}{4} + \dots\ (3)
\]
to seven places, as far as we need them for the present purpose:
\[
\begin{aligned}
            1 &= \phantom{0\,}1\MathOrd{,}0\,0\,0\,0\,0\,0\,0 \dots \\
-\tfrac{1}{2} &= \phantom{0\,}1\MathOrd{,}1\,1\,1\,1\,1\,1\,1 \dots \\
+\tfrac{1}{3} &= 1\,0\MathOrd{,}0\,0\,0\,0\,0\,0\,0 \dots \\
-\tfrac{1}{4} &= \phantom{0\,}2\MathOrd{,}0\,2\,0\,2\,0\,2\,0 \dots \\
+\tfrac{1}{5} &= \phantom{0\,}2\MathOrd{,}0\,1\,2\,1\,0\,1\,2 \dots \\
-\tfrac{1}{6} &= 1\,1\MathOrd{,}1\,1\,1\,1\,1\,1\,1 \dots \\
+\tfrac{1}{7} &= \phantom{0\,}1\MathOrd{,}1\,0\,2\,1\,2\,0\,1 \dots
\end{aligned}
\qquad(3).
\]
These coefficients are very easy to calculate with the help of the formulas
\begin{align*}
-\tfrac{1}{2}
  &= \frac{1}{1 - 3}
   = 1 + 3 + 3^{2} + \dots
   = 1\MathOrd{,}1\,1\,1\dots \dbrk
-\tfrac{1}{4}
  &= -\frac{1}{1 + 3}
   = -(1 - 3 + 3^{2} - \dots)
   = -(1\MathOrd{,}{-}1\ 1\ {-}1\ 1\dots) \dbrk
+\tfrac{1}{5}
  &= -\frac{1}{1 - 2·3}
   = -(1 + 2·3 + 2^{2}·3^{2} + \dots)
   = -(1\MathOrd{,}2\,4\,8\,16\dots) \dbrk
+\tfrac{1}{7}
  &= \frac{1}{1 + 2·3}
   = 1 - 2·3 + 2^{2}·3^{2} - \dots.
\end{align*}
In this way we find without difficulty the following values for the logarithms of the principal units modulo~$3$: \PageLabel{145}
\begin{alignat*}{2}
&\ilg(-20) &&= 0\MathOrd{,}2\,0\,1\,1\,0\,0\,2 \dots \dbrk
&\ilg(-17) &&= 0\MathOrd{,}0\,1\,2\,0\,0\,0\,2 \dots \dbrk
&\ilg(-14) &&= 0\MathOrd{,}1\,0\,0\,0\,2\,2\,0 \dots\Sic{44} \dbrk
&\ilg(-11) &&= 0\MathOrd{,}2\,1\,2\,2\,1\,0\,1 \dots\Sic{45} \dbrk
&\ilg(-8)  &&= 0\MathOrd{,}0\,2\,2\,0\,0\,1\,1 \dots \dbrk
&\ilg(-5)  &&= 0\MathOrd{,}1\,1\,2\,0\,1\,0\,1 \dots \dbrk
&\ilg(-2)  &&= 0\MathOrd{,}2\,2\,0\,0\,1\,1\,0 \dots \dbrk
&\ilg(1)   &&= 0\MathOrd{,}0\,0\,0\,0\,0\,0\,0 \dots \dbrk
&\ilg(4)   &&= 0\MathOrd{,}1\,2\,1\,0\,2\,2\,0 \dots \dbrk
\Pg{145}
&\ilg(7)  &&=0\MathOrd{,}2\,0\,2\,2\,0\,1\,0 \dots\Sic{46} \dbrk
&\ilg(10) &&=0\MathOrd{,}0\,1\,0\,1\,2\,1\,1 \dots \dbrk
&\ilg(13) &&=0\MathOrd{,}1\,0\,1\,2\,1\,2\,0 \dots\Sic{47} \dbrk
&\ilg(16) &&=0\MathOrd{,}2\,1\,0\,1\,1\,2\,1 \dots \dbrk
&\ilg(19) &&=0\MathOrd{,}0\,2\,0\,1\,1\,2\,0 \dots \dbrk
&\ilg(22) &&=0\MathOrd{,}1\,1\,0\,0\,0\,2\,1 \dots\Sic{48} \dbrk
&\ilg(25) &&=0\MathOrd{,}2\,2\,1\,1\,2\,0\,2 \dots \dbrk
&\ilg(28) &&=0\MathOrd{,}0\,0\,1\,0\,0\,1\,1 \dots\Sic{49}.
\end{alignat*}

I add here that, of course, only the logarithms of the principal units that are positive or negative primes actually need to be calculated; for the logarithms of all composite numbers simply follow from these by addition.

\Sect{7-4}{\S~4.}{Algebraic equations in a field, in particular in the field of $p$-adic numbers.}{§ 4. Algebraic equations in a field, in particular in the field of p-adic numbers.}

I now turn to the question of when an equation in the field of $p$-adic numbers has a root. Since the theorems to be proved here hold for any number field whatsoever, and since we will need them later for other fields too, I will derive them right away for arbitrary fields.

Let $K$, then, be an arbitrary number field and let
\[
\Tag{(1)}
F(x) = A_{0}x^{n} + A_{1}x^{n-1} + \dots + A_{n-1}x + A_{n} = 0
\]
be an equation whose coefficients~$A_{i}$ are elements of $K$. Such an equation need not always have a number~$\xi$ in $K$ as a root; that is, there need not always be a number~$\xi$ in $K$ for which $F(\xi) = 0$. It may very well be that $K$ is not large enough to contain roots of those equations. For example, the equation
\[
x^{2} - 2 = 0\ (5)
\]
has no root in the domain of pentadic numbers, because the initial term of such a root
\[
\xi = a_{0} + a_{1} 5 + a_{2} 5^{2} + \dots\ (5)
\]
\Pg{146} would of course have to satisfy the congruence
\[
a_{0}^{2} - 2 \equiv 0\ (\mod.~5),
\]
which none of the numbers $a_{0} = 0$,~$1$, $2$,~$3$,~$4$ does; nor, for example, can the equation
\[
x^{2} - 3 = 0\ (7)
\]
be solved in the field of heptadic numbers. In contrast, the equation
\[
x^{3} - 2 = 0\ (5)
\]
has the one root $\xi = \sqrt[3]{2} = 3\MathOrd{,}0\,2\,2\,3\dots\ (5)$, but no other, as a simple argument shows; the equation
\[
x^{2} + 1 = 0\ (5)
\]
has the two pentadic roots
\[
\begin{alignedat}{2}
x_{1} &=  &\sqrt{-1} &= 2\MathOrd{,}1\,2\,1\,3\,4 \dots \\
x_{2} &= -&\sqrt{-1} &= 3\MathOrd{,}3\,2\,3\,1\,0 \dots,
\end{alignedat}
\quad (5),
\]
as we can easily check by substituting these values.

If an equation $F(x) = 0$ has one or more roots in a field~$K$, exactly the same theorems hold for these roots as in elementary algebra, and their proofs are word for word the same as well. So we will briefly point out only the most important of them.

An integral rational function~$F(x)$ of~$x$ with coefficients in~$K$ can always be expanded by Taylor's theorem in powers of any linear factor $x - \xi$, provided $\xi$ is a number in the field. The expansion is then
\[
\MarginTag{(2)}
\begin{aligned}
&F(x) = F(\xi + (x - \xi)) \\
&\quad= A_{0} (\xi + (x - \xi))^{n} + \dots + A_{n-1} (\xi + (x - \xi)) + A_{n} \\
&\quad= F(\xi) + (x - \xi) F'(\xi) + (x - \xi)^{2} \frac{F''(\xi)}{1·2} + \dots
    + (x - \xi)^{n} \frac{F^{(n)}(\xi)\Sic{50}}{n!},
\end{aligned}
\]
where, as we can easily check by working them out,
\begin{align*}
\Tag{(2^{a})}
F'(\xi) &= nA_{0} \xi^{n-1} + (n - 1)A_{1} \xi^{n-2} + \dots + A_{n-1}, \\
\Pg{147}
\Tag{(2^{b})}
F''(\xi) &= \begin{aligned}[t]
  n(n - 1)A_{0} \xi^{n-2} &+ (n - 1)(n - 2)A_{1} \xi^{n-3} \\
  &\qquad\qquad+ \dots + 2A_{n-2},
\end{aligned} \\[-\baselineskip]
\dots& \\
\dots&
\end{align*}
are the values that the so-called first, second,~\dots\ derivatives of~$F$ take at $x = \xi$.

In particular, every polynomial~$F(x)$ with $p$-adic coefficients can be viewed as a terminating power series, which therefore converges for every value of the argument. So in this case the fact that it can be expanded in powers of $x - \xi$ also follows directly from Taylor's theorem for power series proved \aSeite{131}.

Now if in particular $\xi$ is a root of $F(x) = 0$ in the field~$K$, then the initial term~$F(\xi)$ in~\Eq{(2)} vanishes, and we get
\[
\Tag{(3)}
F(x) = (x - \xi)
  \biggl(F'(\xi) + \frac{F''(\xi)}{1·2}(x - \xi) + \dots\biggr)
     = (x - \xi)·F_{1}(x),
\]
that is, $F(x)$ is divisible by the linear factor $x - \xi$. Conversely, if the last equation holds, then setting $x = \xi$ in it gives $F(\xi) = 0$, that is, $\xi$ is a root of the equation $F(x) = 0$.

\begin{Theorem}
Thus the equation $F(x) = 0$ has the root $x = \xi$ if and only if its left-hand side is divisible by the corresponding linear factor $x - \xi$.
\end{Theorem}

Thus, for example, for the equations we gave earlier as examples, we find
\begin{align*}
x^{2} + 1
  &= (x-2\MathOrd{,}1\,2\,1\,3\,4\dots)
     (x-3\MathOrd{,}3\,2\,3\,1\,0\dots)\ (5), \\
x^{3} - 2
  &= (x-3\MathOrd{,}0\,2\,2\,3\dots)
     (x^{2}+3\MathOrd{,}0\,2\,2\,3\dots x+4\MathOrd{,}1\,2\,4\,4\dots)\ (5).
\end{align*}

The number~$\xi$ is called a \so{root of multiplicity $h$} of our equation if its left-hand side is divisible by the \Ord{$h$}{th}~power of~$x - \xi$ but by no higher power, that is, if we have an identity
\[
\Tag{(4)}
F(x) = (x - \xi)^{h} F_{1}(x)
\]
in which the polynomial $F_{1}(x)$, which plainly has degree~$n - h$, is no longer divisible by $x - \xi$. It follows at once from equation~\Eq{(4)} that $\xi$ is a root of multiplicity $h$ of the equation $F(x) = 0$ if and only if \Pg{148}
\[
F(\xi) = F'(\xi) = \dots = F^{(h-1)}(\xi) = 0, \quad\text{but}\quad
F^{(h)}(\xi) \neq 0;
\]
for only in this case do we have
\[
F(x) = (x - \xi)^{h} \left(\frac{F^{(h)}(\xi)}{h!}
  + (x - \xi) \frac{F^{(h+1)}(\xi)}{(h + 1)!} + \dots\right)
  = (x - \xi)^{h}·F_{1}(x),
\]
where $F_{1}(\xi) = \dfrac{F^{(h)}(\xi)}{h!} \neq 0$. In what follows we will always treat a root of multiplicity $h$ as equivalent to $h$ distinct simple roots.

After these considerations we can now easily see that the following theorem is true:
\begin{Theorem}
If the equation $F(x) = 0$, whose coefficients belong to the field~$K$, has the $k$ equal or distinct roots $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{k}$ in~$K$, then its left-hand side is divisible by the product of the $k$ corresponding linear factors $(x - \xi_{1})(x - \xi_{2})\dots(x - \xi_{k})$. In particular, an equation of the \Ord{$n$}{th}~degree with at least one nonzero coefficient can therefore never have more than $n$ roots.
\end{Theorem}

We will prove this theorem by mathematical induction. Indeed, by the preceding considerations it is true for $k = 1$ in the case of a simple root~$\xi_{1}$, and even for $k = h$ if, more generally, $\xi_{1}$ is a root of multiplicity $h$. Now assume that the theorem has already been proved for a value $k = m$. We may of course suppose that among the equal or distinct roots in the list $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{m}$, each already occurs as often as its corresponding linear factor occurs in $F(x)$. Thus let it already have been shown that
\[
F(x) = (x - \xi_{1})(x - \xi_{2}) \dots (x - \xi_{m}) F_{m+1}(x).
\]
If $\xi_{m+1}$ is another root of the equation, then, since by hypothesis $\xi_{m+1}$ is distinct from each of the roots $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{m}$, we have, on setting $x = \xi_{m+1}$,
\[
F(\xi_{m+1}) = 0
  = (\xi_{m+1} - \xi_{1})
    (\xi_{m+1} - \xi_{2}) \dots
    (\xi_{m+1} - \xi_{m}) F_{m+1}(\xi_{m+1}),
\]
and hence $F_{m+1}(\xi_{m+1}) = 0$, since in a field a product vanishes only if at least one factor is zero. Thus $\xi_{m+1}$ is a root of the equation $F_{m+1}(x) = 0$, that is, we have \Pg{149}
\[
F_{m+1}(x) = (x - \xi_{m+1}) F_{m+2}(x).
\]
Since our assumption thus gives the identity
\[
F(x) = (x - \xi_{1})(x - \xi_{2}) \dots (x - \xi_{m})(x - \xi_{m+1}) F_{m+2}(x),
\]
the first assertion of our theorem really does hold for every $k$. But if our equation is of the \Ord{$n$}{th} degree and has exactly $n$ equal or distinct roots $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$, then the result we have just proved gives, for $k = n$, the identity
\[
F(x) = (x - \xi_{1})(x - \xi_{2}) \dots (x - \xi_{n}) F_{n+1}(x),
\]
where $F_{n+1}(x)$ must plainly equal a constant, namely the coefficient~$A_{0}$ of $x^{n}$, as we see by comparing the coefficients of $x^{n}$ on both sides. Since, then, an $(n + 1)$th number~$\xi_{n+1}$ distinct from $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$ can also be a root of the equation only if $A_{0} = F_{n+1}(x) = 0$, we see in turn that the second part of our theorem is true as well. In particular, we can draw this further conclusion:
\begin{Theorem}
If the equation of the \Ord{$n$}{th}~degree $F(x) = 0$ has exactly $n$ distinct roots, then every divisor $\phi(x)$ of $F(x) = \phi(x)\psi(x)$ also has exactly as many roots as its degree indicates.
\end{Theorem}

For if $\mu$ and~$\nu$ are the degrees of the factors $\phi(x)$ and~$\psi(x)$, then $\mu + \nu = n$. Now if the equation $F(x) = 0$ has the $n$ roots $\xi_{1}$,~$\xi_{2}$,~\dots~$\xi_{n}$, then for each of them $F(\xi_{i}) = \phi(\xi_{i})\psi(\xi_{i}) = 0$, so $\xi_{i}$ is a root of $\phi(x) = 0$ or $\psi(x) = 0$. If the first of these two equations had fewer than $\mu$~roots~$\xi_{i}$, the other, $\psi(x) = 0$, would have to have the rest as roots, and their number would then exceed the degree~$\nu$ of $\psi(x)$, contrary to the theorem we have just proved. The same theorem holds when the equation $F(x) = 0$ has multiple roots, and the proof is word for word the same.

As a simple application, but a very important one for what follows, I consider the equation
\[
x^{m} - 1 = 0
\]
\Pg{150} for an arbitrary $m$ and assume that it has $m$ roots
\[
w_{0},\ w_{1},\ \dots\ w_{m-1}
\]
in the field we are working in, one of which, say~$w_{0}$, must plainly be $1$. All these roots are distinct, for otherwise the equation $mx^{m-1} = 0$ found by differentiation would have to have the same root, whereas its only root is $x = 0$, of multiplicity $(m - 1)$. These $m$ distinct \Example{20}roots of unity~$w_{i}$ plainly form a group of the \Ordsup{$m$}{th}~degree; for the product~$ww'$ of any two roots of unity is again one of them, since $(ww')^{m} = w^{m} w'^{m} = 1$. The identity element of this group is of course $w_{0} = 1$. By the general theorem proved \aSeite{106}, then, each root of unity~$w$ belongs to an exponent~$d$, where $d$ is the smallest positive exponent for which $w^{d} = 1$, and this exponent~$d$ is a divisor of the degree~$m$ of the group. Then in the sequence
\[
1,\ w,\ w^{2},\ \dots\ w^{d-1},\ \dots
\]
of all powers of $w$, only the first $d$ are distinct, while the higher powers keep repeating in the same order. Thus we have the following general theorem:
\begin{Theorem}
Every root of the equation $x^{m} = 1$ belongs to an exponent~$d$ that is a divisor of~$m$ (and so may also be equal to $m$ itself).
\end{Theorem}

We now take up the important question that is, in a sense, the converse of the preceding theorem: let $d$ be any divisor of~$m$; how many of the $m$ roots of the equation $x^{m} = 1$ belong to precisely the exponent~$d$? The following observations lead to the answer. If the number~$w$ belongs to the exponent~$d$, it satisfies the equation $x^{d} = 1$. If, further, $dd' = m$, then the identity
\[
x^{m} - 1 = (x^{d} - 1)(1 + x^{d} + x^{2d} + \dots + x^{(d'-1)d}),
\]
shows that $x^{d} - 1$ is a divisor of $x^{m} - 1$. Since, by hypothesis, the equation $x^{m} - 1 = 0$ has as many roots as its degree indicates, the theorem on the preceding page says the same of $x^{d} - 1 = 0$. Now if there is at least one root~$w$ belonging to the exponent~$d$, then \Pg{151} the $d$ distinct powers $1$,~$w$, $w^{2}$,~\dots~$w^{d-1}$ also satisfy the last equation, for $(w^{k})^{d} = (w^{d})^{k} = 1$. Hence we have the identity
\[
x^{d} - 1 = (x - 1)(x - w) \dots (x - w^{d-1}),
\]
and this equation can have no other roots. To find how many of these roots~$w^{k}$ belong to the exponent~$d$, we denote the greatest common divisor $(k, d)$ of $k$ and~$d$ by~$\delta$, so that
\[
k = k_{0}\delta,\quad d = d_{0}\delta,\quad (k_{0}, d_{0}) = 1.
\]
Now for
\[
(w^{k})^{\bar{d}} = w^{k_{0}\delta\bar{d}} = 1
\]
to hold, the exponent $k_{0}\delta\bar{d}$ must be divisible by $d = d_{0}\delta$, which means that $k_{0}\bar{d}$ must be divisible by $d_{0}$, or, since $(k_{0}, d_{0}) = 1$, that $\bar{d}$ must be divisible by $d_{0}$. Thus the smallest possible positive value of~$\bar{d}$ for which the equation above holds is $d_{0} = \dfrac{d}{(k, d)}$. The root~$w^{k}$ therefore belongs to the exponent~$d$ itself if and only if $(k, d) = 1$, that is, if $k$ is relatively prime to $d$. So if there is any root~$w$ belonging to the exponent~$d$, there are exactly $\phi(d)$ such roots, where $\phi(d)$ again denotes the number of incongruent units modulo~$d$, that is, the number of terms in the list $1$,~$2$,~\dots~$d - 1$ that have no prime in common with $d$; for the roots belonging to $d$ are all and only the powers~$w^{k}$ of~$w$ whose exponent is less than $d$ and relatively prime to it.

For each divisor $d$ of $m$ taken as exponent, then, there are either no roots~$w$ at all or exactly $\phi(d)$ roots. Thus if $\psi(d)$ is the number of roots~$w$ belonging to $d$ as exponent, either $\psi(d) = \phi(d)$ or $\psi(d) = 0$. Now the latter possibility can never occur. For each of the $m$ roots must belong to a single one of the divisors of $m$ as exponent, so the numbers $\psi(d)$ satisfy the relation
\[
\sum_{d/m} \psi(d) = m,
\]
where the sum is to be taken over all divisors $d$ of $m$. But since \Pg{152} by \Seite{99}~\Eq{(12)} exactly the same equation holds for all the numbers $\phi(d)$, we must have
\[
\sum (\phi(d) - \psi(d)) = 0;
\]
and since each of these differences can only be $0$ or positive, this equation holds only if, for every divisor~$d$,
\[
\psi(d) = \phi(d).
\]
Thus we have the theorem:
\begin{Theorem}
For each divisor $d$ of $m$, there are exactly $\phi(d)$\; \Ord{$m$}{th}~roots of unity belonging to that exponent. In particular, there are always $\phi(m)$\; \Ord{$m$}{th}~roots of unity that belong to the exponent~$m$ itself; these are called \so{primitive} \Ord{$m$}{th}~\so{roots of unity}.
\end{Theorem}

Since the number $\phi(d)$ of terms in the list $1$,~$2$,~\dots~$d$ relatively prime to $d$ is certainly positive, because at least the number~$1$ is among them, there is, for every divisor~$d$ of $m$, at least one root of our equation belonging to precisely that exponent. In particular, among the $m$ roots there is at least one that belongs to $m$ itself, or in other words is primitive.

If $w$ is any one of these primitive roots of unity, then by our earlier observation the $m$ numbers
\[
1,\ w,\ w^{2},\ \dots\ w^{m-1}
\]
are $m$ distinct \Ord{$m$}{th}~roots of unity,
\begin{Theorem}[\noindent]
so all the \Ord{$m$}{th} roots of unity can be expressed as powers of a primitive root of unity.
\end{Theorem}

Finally, setting $x = 0$ in the identity
\[
x^{m} - 1 = (x - w_{0})(x - w_{1}) \dots (x - w_{m-1})
\]
gives the equation
\[
w_{0} w_{1} \dots w_{m-1} = (-1)^{m-1}.
\]

If $m$ is even, then the equation $x^{m} - 1 = 0$ also has the root~$-1$. If $w$ is a \Example{59}primitive root of this equation, then we always have $\bar{w} = w^{\efrac{m}{2}} = -1$; for since $\bar{w}^{2} = w^{m} = 1$, we can have only $\bar{w} = w^{\efrac{m}{2}} = +1$ or $-1$, and the first case cannot occur, since $w$ is a primitive root.

\setcounter{footnote}{0}\PaperStart{10}{Chapter Eight. The elements of number theory in the field of p-adic numbers.}
\PartTitle{\Pg{153}Chapter Eight.}{The elements of number theory in the field of $p$-adic numbers.}
\Sect{8-1}{\S~1.}{The roots of unity in the field of $p$-adic numbers.}{§ 1. The roots of unity in the field of p-adic numbers.}

After these analytic and algebraic preparations, I turn to an investigation of the most important questions of elementary number theory. All these questions, which, as mentioned earlier (\aSeite{17}), concern the multiplication or division of numbers, now become wonderfully simple if we can assign a logarithm uniquely to every $p$-adic number, just as we already succeeded in doing in the preceding chapter for the principal units modulo~$p$ or modulo~$4$, as the case may be. Indeed, every question about the product or quotient of given numbers then becomes the corresponding question about the sum or difference of their logarithms, and this is of course much easier to solve than the original one.

The task of this chapter will be to determine the logarithms of all $p$-adic numbers and to solve the most important questions of elementary arithmetic by calculating with these logarithms. We will need the $p$-adic roots of unity for this, so I will first settle the question of which roots of unity exist in the field~$K(p)$ of $p$-adic numbers, that is, for which exponents~$m$ the equation
\[
x^{m} - 1 = 0\ (p)
\]
has roots in $K(p)$. I begin by proving the following important theorem: \Pg{154}
\begin{Theorem}
If $p$ is any odd prime, then the equation
\[
\Tag{(1)}
x^{p-1} - 1 = 0\ (p)
\]
has exactly $(p - 1)$ distinct roots in the field~$K(p)$, that is, as many roots as its degree indicates.
\end{Theorem}

I prove this theorem by giving a way to construct, for each of the $p - 1$ numbers $i = 1$, $2$,~\dots~$p - 1$, an integral $p$-adic number
\[
w_{i} = i + i_{1} p + i_{2} p^{2} + \dots
\]
with initial term~$i$ for which $w_{i}^{p-1} = 1$. These $p - 1$ numbers $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ are then already incongruent modulo~$p$, and so are certainly distinct for the domain of $p$. This will complete the proof of our theorem.

Let $i$, then, be any one of the $p - 1$ numbers $1$,~$2$,~\dots~$p - 1$; by \Name{Fermat}'s theorem it then satisfies the following congruences in turn for the powers $p$,~$p^{2}$,~$p^{3}$,~\dots\ $p^{k+1}$,~\dots\ as moduli:
\begin{align*}
i^{\phi(p)} = i^{p-1} &\equiv 1 \quad(\mod.~p) \\
i^{\phi(p^{2})} = i^{p(p-1)} &\equiv 1 \quad(\mod.~p^{2}) \\
i^{\phi(p^{3})} = i^{p^{2}(p-1)} &\equiv 1 \quad(\mod.~p^{3}) \\
\PadTo[l]{i^{(p)} = i^{p^{2}(p-1)}}{\vdots} & \\
\Tag{(2)}
i^{\phi(p^{k+1})} = i^{p^{k}(p-1)} &\equiv 1 \quad(\mod.~p^{k+1}) \\
\PadTo[l]{i^{(p)} = i^{p^{2}(p-1)}}{\vdots} &
\end{align*}

Writing these congruences in the general form
\[
\Tag{(2^{a})}
\frac{i^{p^{k+1}}}{i^{p^{k}}} \equiv 1 \quad\text{or}\quad
i^{p^{k+1}} \equiv i^{p^{k}} \quad(\mod.~p^{k+1}),
\]
we see that the powers
\[
\Tag{(3)}
i,\ i^{p},\ i^{p^{2}},\ i^{p^{3}},\ \dots
\]
approach a limit $w_{i}$ for the domain of $p$, which is a well-defined $p$-adic number and can be calculated to any prescribed accuracy. For if we form the series
\[
\Tag{(4)}
w_{i} = i + (i^{p} - i) + (i^{p^{2}} - i^{p}) + \dots \quad(p)
\]
\Pg{155} and note that by \Eq{(2^{a})} we can in general write $i^{p^{k+1}} - i^{p^{k}} = i_{k+1} p^{k+1}$, we get the $p$-adic representation of $w_{i}$:
\[
\Tag{(5)}
w_{i} = i + i_{1} p + i_{2} p^{2} + \dots\ (p);
\]
on the other hand, the approximate values of $w_{i}$ are as follows:
\[
\Tag{(5^{a})}
w_{i}^{(0)} = i,\quad
w_{i}^{(1)} = i + (i^{p} - i) = i^{p},\ \dots\quad
w_{i}^{(k)} = i^{p^{k}},\ \dots.
\]

It follows that the number~$w_{i}$ so defined satisfies the equation
\[
w_{i}^{p-1} = 1\ (p),
\]
since by \Eq{(2)}, for every power of $p$ as modulus, however high, the approximate values of $w_{i}$ satisfy the congruence
\[
(w_{i}^{(k)})^{p-1} = i^{p^{k}(p-1)} \equiv 1\ (\mod.~p^{k+1}).
\]

Each of the $p - 1$ distinct $p$-adic numbers $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ is therefore indeed a root of the equation
\[
x^{p-1} - 1 = 0\ (p),
\]
and by the theorem \aSeite{148} the equation can have no more roots than those given. Thus in the field~$K(p)$ there are exactly~$p - 1$ $(p - 1)$th roots of unity $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$, the index~$i$ in each case denoting the initial term of the $p$-adic representation~\Eq{(4)} of $w_{i}$.

Instead of representing the $(p - 1)$ roots of unity~$w_{i}$ by the infinite series~\Eq{(4)}, we can also define them by the infinite products
\[
\Tag{(6)}
\begin{aligned}
\frac{i}{1}·\frac{i^{p}}{i}·\frac{i^{p^{2}}}{i^{p}} \dots
  &= i^{1}·i^{\phi(p)}·i^{\phi(p^{2})}·i^{\phi(p^{3})} \dots \\
  &= i^{1+\phi(p)+\phi(p^{2})+\dots}\ (p).
\end{aligned}
\]
For since, by Fermat's theorem, for each factor of these products we have
\[
i^{\phi(p^{k+1})} = i^{p^{k+1}-p^{k}} = 1 + i_{k+1} p^{k+1},
\]
the products converge unconditionally, and their successive approximate values are
\[
\frac{i}{1} = i,\quad
\frac{i}{1}·\frac{i^{p}}{i} = i^{p},\quad
\frac{i}{1}·\frac{i^{p}}{i}·\frac{i^{p^{2}}}{i^{p}} = i^{p^{2}},\ \dots,
\]
\Pg{156} so they agree with the approximate values of the roots of unity $w_{i}$ given in \Eq{(5^{a})}.

Of the $(p - 1)$th roots of unity $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$, the first and the last are always rational numbers. Indeed,
\[
w_{1} = 1 + (1^{p} - 1) + \dots = 1,
\]
and since $(-1)^{p-1} = 1$ as well, the root of unity congruent to $-1$ modulo~$p$ must be $w_{p-1} = -1$. The other $p - 3$ roots, on the other hand, are plainly not rational numbers.

Thus, for example, the equation
\[
x^{6} - 1 = 0\ (7)
\]
has the six roots
\[
\Tag{(7)}
\begin{aligned}
w_{1} &= 1\MathOrd{,}00\,00 \dots; &w_{2} &= 2\MathOrd{,}46\,30\dots; &w_{3} &= 3\MathOrd{,}46\,30 \dots ;\\
w_{4} &= 4\MathOrd{,}20\,36 \dots; &w_{5} &= 5\MathOrd{,}20\,36\dots; &w_{6} &= 6\MathOrd{,}66\,66 \dots = -1.
\end{aligned}
\]

Our discussion just now shows that the equation $x^{m} - 1 = 0\ (p)$ for $m = p - 1$ has as many roots in the field of $p$-adic numbers as its degree indicates. It follows, then, that all the theorems proved \aSeite{149}~ff.\ about the \Ord{$m$}{th} roots of unity apply to these $(p - 1)$th roots of unity. We can therefore state the following theorems about these numbers $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$:
\begin{Theorem}
Every $(p - 1)$th root of unity~$w$ belongs to a divisor $d$ of $p - 1$ as its exponent, that is, $d$ is the smallest positive number for which $w^{d} = 1\ (p)$; conversely, for each divisor $d$ of $p - 1$ there are exactly $\phi(d)$ among these roots of unity that belong to precisely the exponent~$d$. In particular, if $w$ is one of the $\phi(p - 1)$ primitive $(p - 1)$th roots of unity, then all $p - 1$ roots occur in the list
\[
1,\ w,\ w^{2},\ \dots\ w^{p-2}.
\]
\end{Theorem}

So if we want to calculate all the $(p - 1)$th roots of unity for a particular $p$ to a given number of places, we need only do so for one of the \emph{primitive} roots~$w$; we find all the others \Pg{157} simply by taking powers of~$w$, and we also have a simple check that the calculation is right: at the end we must get $w^{p-1} = 1\MathOrd{,}000 \dots$.

Thus, for example, for the base number $p = 13$,\; $w = w_{6} = 6\MathOrd{,}1\,9\,10\,3 \dots$ is a primitive root, and by taking powers we find $w^{2} = 10\MathOrd{,}1\,6\,3\,5 \dots$ and so on. To make this primitive root easier to calculate, let me point out that, for example, when $p = 13$ the factorization
\[
x^{12} - 1 = (x^{6} - 1) (x^{2} + 1) (x^{4} - x^{2} + 1)
\]
readily shows that the $\phi(12) = 4$ primitive twelfth roots of unity satisfy the equation
\[
x^{4} - x^{2} + 1 = 0\ (13).
\]
Hence one of these roots is
\[
x = \sqrt{\frac{1 + \sqrt{-3}}{2}}\ (13),
\]
and from this we can easily calculate it. Here is the calculation in full, by way of example; it is easy to see that the method used to extract square roots is exactly analogous to the one usually used for ordinary numbers, and that the abbreviated method of finding roots can be used here too:
\begin{gather*}
\begin{array}{rcl*{5}{@{\,}r}@{\,}ll}
\sqrt{-3} ={}
  &\multicolumn{1}{l}{
    \rlap{$\sqrt{10\MathOrd{,}12\,12\,12 \dots}
                = 6\MathOrd{,} 3\,12\:6\,10 \dots\ (13)$}} \\
  &\phantom{\surd}
     &10& 2 \\
\cline{3-8}\Strut
  &  &  &10&12&12\rlap{\,$\dots$} &&&: 12 \\
  &  &  &10&11 \\
\cline{4-8}\Strut
  &  &  &  & 1&12&12&12 &\dots &: 12\:6 \\
  &  &  &  & 1& 5& 7&11 & \\
\cline{5-8}\Strut
  &  &  &  &  & 7& 5& 1 &\dots &: 12\:6\,11 \\
  &  &  &  &  & 7& 2& 4 &\dots \\
\cline{6-8}\Strut
  &  &  &  &  &  & 3&10 &\dots &: 12\dots
\end{array} \dbrk
\frac{1 + \sqrt{-3}}{2}
  = \frac{7\MathOrd{,}3\,12\,6\,10\dots}{2}
  = 10\MathOrd{,}1\,6\,3\,5\dots.
\end{gather*}
Thus we get: \Pg{158}
\[
\begin{array}{rcl*{4}{@{\,}r}*{2}{@{\,}l}}
w_{6} ={}
  &\multicolumn{1}{l}{
    \rlap{$\sqrt{10\MathOrd{,}\,\Z1\,\Z6\,\Z3\,\Z5\dots}
                = 6\MathOrd{,}\,  1\,9\,10\,3\dots$}} \\
  &\phantom{\surd}
     &10\MathOrd{,}
        & 2 \\
\cline{3-8}\Strut
  &  &  &12&\Z5&\Z3& 5& \dots &: 12 \\
  &  &  &12& 1 \\
\cline{4-8}\Strut
  &  &  &  & 4& 3& 5& \dots &: 12\MathOrd{,} 2 \\
  &  &  &  & 4& 0& 5 \\
\cline{5-8}\Strut
  &  &  &  &  & 3& 0& \dots &: 12\MathOrd{,} 2 \dots \\
  &  &  &  &  & 3& 3& \dots \\
\cline{6-8}\Strut
  &  &  &  &  &  &10& \dots &: 12 \dots \\
  &  &  &  &  &  &10 \\
\cline{7-8}\Strut
  &  &  &  &  &  & 0& \dots
\end{array}.
\]

By taking powers of $w = w_{6}$ we find all the roots of the equation $x^{12} - 1 = 0\ (13)$ as follows: {\small
\begin{alignat*}{6}
w^{0} &= w_{1} &&= 1\MathOrd{,}0\,0\,0\,0· &
w^{4} &= w_{9} &&= 9\MathOrd{,}1\,6\,3\,5· &
w^{8} &= w_{3} &&= 3\MathOrd{,}11\,6\,9\,7· \\
w   &=w_{6}  &&= 6\MathOrd{,}1\,9\,10\,3· &
w^{5} &= w_{2} &&= 2\MathOrd{,}6\,2\,2\,4·  &
w^{9} &= w_{5} &&= 5\MathOrd{,}5\,1\,0\,5· \\
w^{2} &= w_{10}&&=10\MathOrd{,}1\,6\,3\,5· &
w^{6} &= w_{12}&&=12\MathOrd{,}12\,12\,12\,12·\ &
w^{10} &= w_{4} &&= 4\MathOrd{,}11\,6\,9\,7· \\
w^{3} &= w_{8} &&= 8\MathOrd{,}7\,11\,12\,7·\ &
w^{7} &= w_{7} &&= 7\MathOrd{,}11\,3\,2\,9· &
w^{11} &= w_{11} &&= 11\MathOrd{,}6\,10\,10\,8·
\end{alignat*}
} and by multiplying once more by $w$ we get, as a check to $4$ places,
\[
w^{12} = 1\MathOrd{,}0\,0\,0\,0\dots.
\]

Finally, let me note that for the domain of the even prime~$2$ there are the two dyadic roots of unity $+1$ and~$-1$, which are the two roots of the quadratic equation
\[
x^{2} - 1 = 0\ (2).
\]
Of these, $w = -1$ is the primitive root, since both roots can be expressed in terms of it as $w^{0} = 1$, $w^{1} = -1$. When $p = 2$, the two roots of unity $+1$ and~$-1$ are congruent modulo~$2$ and become incongruent only modulo~$2^{2}$, whereas for odd $p$ all the roots of unity are already incongruent modulo~$p$. Only later will I prove that for any $p$ the field~$K(p)$ of $p$-adic numbers contains no roots of unity other than the ones given here.

\Sect{8-2}{\Pg{159}\S~2.}{The roots of unity are the invariants of the congruence classes modulo~$p$.}{§ 2. The roots of unity are the invariants of the congruence classes modulo p.}

The results we found in the preceding section can be generalized considerably, and this reveals an important relation between the roots of unity we have just considered and the congruence classes modulo~$p$ that we studied earlier.

Let
\[
A = a + a'p + a''p^{2} + \dots
\]
be an arbitrary integral $p$-adic number, whose initial term~$a$ can be any of the $p$ numbers $0$,~$1$,~\dots~$p - 1$. If we then form from it the series
\[
\Tag{(1)}
A + (A^{p} - A) + (A^{p^{2}} - A^{p}) + \dots
\]
just as in~\Eq{(4)} of the preceding section, or the infinite product
\[
\Tag{(1^{a})}
\frac{A}{1}·\frac{A^{p}}{A}·\frac{A^{p^{2}}}{A^{p}}\dots,
\]
as in \Eq{(6)}, we can repeat the proof \aaO\ word for word to show that both converge unconditionally, and to the same limit~$w_{A}$. Indeed, the two quantities have the same approximate values, namely the numbers
\[
A,\ A^{p},\ A^{p^{2}},\ \dots,
\]
and if $A$ is divisible by $p$, these plainly converge to the limit zero. If, on the other hand, $A$ is a unit modulo~$p$, then from Fermat's theorem, which now applies for an arbitrarily high power~$p^{k+1}$ of~$p$, it follows that we again have the congruence
\[
(A^{p^{k}})^{p-1} \equiv 1\ (\mod.~p^{k+1}).
\]
In this case the limit~$w_{A}$ is again one of the $p - 1$ roots of the equation $x^{p-1} - 1 = 0$, and plainly it is the root of unity~$w_{a}$ whose index equals the initial term of $A = a$, $a'$,~$a''$~\dots.

Thus, by forming this series or product, we always reach, starting from an arbitrary integral $p$-adic number~$A$, one of the $p$ limits \Pg{160}
\[
\Tag{(2)}
w_{0} = 0,\quad
w_{1},\quad
w_{2},\ \dots\
w_{p-1}.
\]
All and only the numbers $A$, $A'$, $A''$,~\dots\ that are congruent modulo~$p$, and thus belong to the same congruence class~$C_{a}$ modulo~$p$, lead to the same limit~$w_{a}$. We can therefore call these $p$ numbers \Eq{(2)} \so{the invariants of the $p$ congruence classes}
\[
C_{0},\quad
C_{1},\quad
C_{2},\ \dots\
C_{p-1}
\]
modulo~$p$.

These $p$ invariants are the $p$ roots of the rational equation
\[
\Tag{(3)}
x^{p} - x = x(x^{p-1} - 1) = (x - w_{0})(x - w_{1}) \dots (x - w_{p-1}) = 0.
\]
Examining this equation leads to quite a number of conclusions about the congruence classes modulo~$p$.

For if we read any integral rational equation with integer coefficients relating the invariants $(w_{0}, w_{1}, \dots w_{p-1})$,
\[
\Tag{(4)}
F(w_{0}, w_{1}, \dots w_{p-1}) = 0\ (p),
\]
as a congruence modulo~$p$, we get the following congruence among the numbers $(0, 1, 2, \dots p - 1)$:
\[
\Tag{(4^{a})}
F(0, 1, \dots p - 1) \equiv 0\ (\mod.~p).
\]
Thus every such equation among the numbers~$w_{i}$ has a corresponding congruence among their initial terms. If we thus transfer the theorems proved \aSeite{156}~ff.\ about the roots of unity $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ to their initial terms $1$,~$2$,~\dots~$p - 1$, we get the following theorems:
\begin{Theorem}
All units modulo~$p$ satisfy the congruence
\[
x^{p-1} - 1 \equiv 0\ (\mod.~p);
\]
that is, for a variable $x$ we have the factorization
\[
\Tag{(4^{b})}
x^{p-1} - 1 \equiv (x - 1)(x - 2) \dots (x - (p-1))\ (\mod.~p).
\]
For $x = 0$ it gives the congruence
\[
\Tag{(4^{c})}
(p - 1)! = 1·2 \dots (p - 1) \equiv -1\ (\mod.~p),
\]
\Pg{161} the theorem for primes known as \Name{Wilson}'s theorem. Every number~$a$ not divisible by $p$ belongs, modulo~$p$, to a divisor~$d$ of~$p - 1$, that is, $d$ is the smallest positive number for which
\[
\Tag{(5)}
a^{d} \equiv 1\ (\mod.~p).
\]
Conversely, for each divisor~$d$ of $p - 1$ there are exactly $\phi(d)$ incongruent numbers modulo~$p$ that belong to precisely the exponent~$d$; they are congruent to those $\phi(d)$ roots of unity that belong to the exponent~$d$. In particular, there are exactly $\phi(p - 1)$ incongruent numbers~$g$ that belong to the highest exponent $p - 1$ itself. These are called \so{primitive roots modulo~$p$}. They are congruent to the initial terms of the $\phi(p - 1)$ primitive $(p - 1)$th roots of unity~$w_{g}$. If $g$ is a primitive root modulo~$p$, then all $p - 1$ powers
\[
\Tag{(6)}
1,\quad g,\quad g^{2},\ \dots\ g^{p-2}
\]
are incongruent modulo~$p$. So, apart from their order, they are congruent modulo~$p$ to the $p - 1$ incongruent units $1$,~$2$,~\dots~$p - 1$.
\end{Theorem}

I will go into these questions in more detail very soon (\aSeite{170}~ff.), when we come to derive the corresponding results for a prime power $p^{k}$ as modulus.

\Sect{8-3}{\S~3.}{The logarithms of $p$-adic numbers.}{§ 3. The logarithms of p-adic numbers.}

Since for every odd $p$ the $p$ numbers $w_{0}$,~$w_{1}$,~\dots~$w_{p-1}$, like the numbers $0$,~$1$,~\dots~$p - 1$ congruent to them, form a complete residue system modulo~$p$, they too can be used as coefficients in the representation of $p$-adic numbers. We will use them whenever we need a representation that is as simple as possible from a theoretical standpoint.

\begin{Theorem}
Thus every nonzero $p$-adic number can be represented, and in just one way, in the form
\[
A = w^{(\alpha)} p^{\alpha} + w^{(\alpha+1)} p^{\alpha+1} + \dots,
\]
where $w^{(\alpha)}$,~$w^{(\alpha+1)}$,~\dots\ are roots of the equation \Pg{162} $x^{p} - x = 0$, that is, $(p - 1)$th roots of unity or zero, and $w^{(\alpha)} \neq 0$.
\end{Theorem}

This form of $A$ leads us straight to the logarithmic representation we are looking for of an arbitrary $p$-adic number, provided $p$ is any \emph{odd} prime. For if we write $A$ in the form
\[
A = w^{(\alpha)} p^{\alpha} (1 + w_{1} p + w_{2} p^{2} + \dots),
\]
where $w_{1} = \dfrac{w^{(\alpha+1)}}{w^{(\alpha)}}$,~\dots\ are again roots of unity or zero, the part in parentheses is a principal unit, which by the theorem proved on \Seite{143} can be written as~$e^{\gamma}$, where $\gamma$ is a $p$-adic number divisible by $p$. Further, $w^{(\alpha)}$ is a $(p - 1)$th root of unity and is therefore equal to a power~$w^{\beta}$ of a primitive root~$w$ chosen once and for all. We thus have the following fundamental theorem:
\begin{Theorem}
If $p$ is any odd prime and $w$ is any fixed primitive $(p - 1)$th root of unity, every nonzero $p$-adic number can be represented in the form
\[
A = p^{\alpha} w^{\beta} e^{\gamma},
\]
where $\alpha$ and~$\beta$ are ordinary integers and $\gamma$ is a $p$-adic number divisible at least by $p$.
\end{Theorem}

The exponents $\alpha$ and~$\gamma$ are uniquely determined, whereas $\beta$, since $w^{p-1} = 1$, is determined only up to an arbitrary multiple of $p - 1$. If we therefore restrict $\beta$ to the numbers $0$,~$1$,~\dots~$p - 2$, the whole \Example{23}system of exponents $(\alpha, \beta, \gamma)$ is uniquely determined by $A$.

Exactly the same representation exists for the one \emph{even} prime~$2$ too; only there the number~$w$ has a somewhat different meaning. For in the domain of $2$, every unit in the reduced form
\[
\epsilon
  = 1\MathOrd{,}\epsilon_{1}\,\epsilon_{2}\,\epsilon_{3} \dots
  = 1 + \epsilon_{1}·2 + \epsilon_{2}·2^{2} + \dots\ (2),
\]
where the coefficients $\epsilon_{i}$ can only be $0$ or $1$, is a principal unit modulo~$2$. Of the two units
\[
\begin{array}{r@{\,}c@{\,}l*{3}{@{\ }c}@{\,}l}
 \epsilon &=& 1, &\epsilon_{1}    &\epsilon_{2}    &\epsilon_{3}    &\dots \\
-\epsilon &=& 1, &1{-}\epsilon_{1}&1{-}\epsilon_{2}&1{-}\epsilon_{3}&\dots
\end{array}
\]
\Pg{163} just one is then also a principal unit modulo~$4$, namely $\epsilon$ itself or~$-\epsilon$, according as $\epsilon_{1} = 0$ or $1$. Thus every nonzero dyadic number can be written in just one way in the form
\[
A = 2^{\alpha} (-1)^{\beta} (1 + e_{2}·2^{2} + e_{3}·2^{3} + \dots),
\]
where $2^{\alpha}$ is the greatest power of~$2$ contained in it, $\beta = 0$ or $1$, and the series in parentheses is a uniquely determined principal unit modulo~$4$. By \Seite{143} this last can again be set equal to~$e^{\gamma}$, where $\gamma$ is a multiple of $4$. Thus if we set $(-1) = w$ in this case, we have here too the representation
\[
A = 2^{\alpha} w^{\beta} e^{\gamma},
\]
where the second exponent is now determined only modulo~$2$, while the integer~$\alpha$ and the dyadic number $\gamma = 4\gamma_{0}$ are uniquely given by $A$.
\begin{Theorem}
Thus if $p$ is any prime, every nonzero $p$-adic number~$A$ has the exponential representation
\[
\Tag{(1)}
A = p^{\alpha} w^{\beta} e^{\gamma},
\]
in which $w$ is a primitive $(p - 1)$th root of unity for odd $p$, while $w$ denotes the primitive second root of unity, namely~$-1$, for $p = 2$. In either case $\alpha$ is the order number of~$A$ and $\gamma$ is the logarithm of the principal unit belonging to $A$.
\end{Theorem}

In this representation the first factor
\[
|A| = p^{\alpha}
\]
is the absolute value of the number~$A$ defined \aSeite{108}; the second factor~$w^{\beta}$ will be called \so{the root of unity belonging to $A$}; and finally the exponential factor~$e^{\gamma}$ will be called \so{the principal unit belonging to $A$}. In what follows we choose the primitive root of unity~$w$ arbitrarily, but once and for all, from the $\phi(p - 1)$ available. Of the three exponents $\alpha$,~$\beta$,~$\gamma$ by which $A$ is then uniquely determined, the first is the order number of~$A$, the second we will call \so{the index}, and the third \so{the \Pg{164} logarithm of the principal unit belonging to~$A$} or \so{the principal logarithm of~$A$}.\PageLabel{164}

In what follows, we will call the system of exponents $(\alpha, \beta, \gamma)$ belonging to an arbitrary number $A = p^{\alpha} w^{\beta} e^{\gamma}$ the \so{logarithm of~$A$} (for the domain of~$p$) and denote it by $\lg_{p} A$ or, where there is no danger of misunderstanding, omit the index~$p$ and write
\[
\Tag{(2)}
\lg A = (\alpha, \beta, \gamma).
\]

Every $p$-adic number~$A$ thus has a logarithm $(\alpha, \beta, \gamma)$, and since $w^{k(p-1)} = 1$, we have more generally
\[
A = p^{\alpha} w^{\beta} e^{\gamma} = p^{\alpha} w^{\beta+k(p-1)} e^{\gamma},
\]
so that every number~$A$ has infinitely many logarithms
\[
\Tag{(2^{a})}
\lg A = (\alpha, \beta + k(p-1), \gamma).
\]
We get them from any one of them by increasing the second exponent by an arbitrary multiple of $(p - 1)$. In particular, the number $1 = p^{0} w^{0} e^{0}$ has the logarithm $(0, 0, 0)$ and, more generally, the logarithms $(0, k(p - 1), 0)$. Since the equation
\[
p^{\alpha} w^{\beta} e^{\gamma}
  = p^{\alpha} w^{\beta} (1 + \frac{\gamma}{1} + \dots) = 1
\]
holds if and only if $\alpha = 0$, $\beta = k(p - 1)$, $\gamma = 0$, it follows that $A = 1$ if and only if $\lg A = (0, k(p - 1), 0)$. Thus we always have $\lg(1) = (0, 0, 0) = (0, k(p - 1), 0)$. From this we get at once the general theorem:
\begin{Theorem}
Two $p$-adic numbers are equal if and only if their logarithms differ only in the second exponent, by a multiple of $p - 1$.
\end{Theorem}

For indeed, from the equation
\[
A = p^{\alpha} w^{\beta} e^{\gamma} = A' = p^{\alpha'} w^{\beta'} e^{\gamma'},
\]
it follows that
\[
\frac{A}{A'} = p^{\alpha-\alpha'} w^{\beta-\beta'} e^{\gamma-\gamma'} = 1,
\]
\Pg{165} so we must have $\alpha = \alpha'$, $\gamma = \gamma'$, $\beta = \beta' + k(p - 1)$.

Further, $0$ has the logarithm
\[
\Tag{(3)}
\lg (0) = (+\infty, \beta ,\gamma),
\]
where $\beta$ and $\gamma$ may be chosen arbitrarily.

Conversely, provided only that the first exponent~$\alpha$ is not negative infinity, every logarithm $(\alpha, \beta, \gamma)$ has a uniquely determined $p$-adic number $A = p^{\alpha} w^{\beta} e^{\gamma}$ corresponding to it. Its logarithm is $(\alpha, \beta, \gamma)$, and we will call it \so{the antilogarithm of~$(\alpha, \beta, \gamma)$}. No $p$-adic number corresponds to $(-\infty, \beta, \gamma)$, since a $p$-adic number can never have an order number of negative infinity.

For logarithms too we will define equality and an operation of combination that we will call \so{addition}. We can see at once that the fundamental properties of addition hold for it and that in the domain of logarithms addition can be carried out without restriction and with a unique result.

\begin{Theorem}
Two logarithms
\[
a = (\alpha, \beta, \gamma) \qquad a' = (\alpha', \beta', \gamma')
\]
are called \so{equal} $(a = a')$ precisely in the following cases: their first exponents are equal, their third exponents are equal, and their second exponents differ by a multiple of~$p - 1$, that is, are congruent modulo~$(p - 1)$; or $\alpha = \alpha' = \infty$.

If
\[
a = (\alpha, \beta, \gamma) \quad\text{and}\quad a' = (\alpha', \beta', \gamma')
\]
are any two logarithms, then by their \so{sum}~$a + a'$ we will mean the logarithm
\[
a + a' = (\alpha + \alpha', \beta + \beta', \gamma + \gamma').
\]
\end{Theorem}

The addition of logarithms as just defined is plainly an associative and commutative operation, and if we rule out $\lg (0) = (+\infty, \beta, \gamma)$ as subtrahend, it obeys the law of unrestricted and unique subtraction. For if $a = (\alpha, \beta, \gamma)$ \Pg{166} and $a' = (\alpha', \beta', \gamma')$ are any two logarithms, then, provided $a$ is not $\lg (0)$, there is a single logarithm $x = (\xi, \eta, \zeta)$ for which
\[
a + x = a',
\]
namely the logarithm
\[
x = (\alpha' - \alpha, \beta' - \beta, \gamma' - \gamma).
\]
This, then, is what we will call the \so{difference} of the logarithms $a'$ and~$a$ and denote by $a' - a$.

If, on the other hand, $a = \lg (0)$, $a' \neq \lg (0)$, then the equation
\[
(+\infty, \beta, \gamma) + (\xi, \eta, \zeta) = (\alpha', \beta', \gamma')
\]
has no solution in the domain of logarithms, since we would have to have $\xi = \alpha' - \infty = -\infty$.

Thus, with $\log(0)$ excluded, the logarithms of all $p$-adic numbers form a module in which the two mutually inverse operations just defined, addition and subtraction, can be carried out without restriction and with a unique result.

Thus there is a single zero element
\[
0 = (0, 0, 0) = (0, k(p - 1), 0) = \lg (1),
\]
which can be taken as the identity element for addition, since it alone satisfies $a + 0 = a$.

If $A = p^{\alpha} w^{\beta} e^{\gamma}$ and $A' = p^{\alpha'} w^{\beta'} e^{\gamma'}$ are any two $p$-adic numbers, to which the logarithms
\[
a = \lg A = (\alpha, \beta, \gamma) \quad\text{and}\quad
a' = \lg A' = (\alpha', \beta', \gamma')
\]
therefore belong, then first of all, by the theorem proved \aSeite{164}, $A$ and~$A'$ are equal if and only if their logarithms $a$ and~$a'$ are equal. Further, the logarithms belonging to the product and quotient
\[
A·A' = p^{\alpha+\alpha'} w^{\beta+\beta'} e^{\gamma+\gamma'} \quad\text{and}\quad
\frac{A}{A'} = p^{\alpha-\alpha'} w^{\beta-\beta'} e^{\gamma-\gamma'}
\]
of any two given numbers $A$ and~$A'$ are $a + a'$ and $a - a'$, that is, we have exactly the same equations as in elementary analysis: \Pg{167}
\[
\Tag{(4)}
\lg (AA') = \lg A + \lg A', \quad
\lg \left(\frac{A}{A'}\right) = \lg A - \lg A'.
\]
Applying the first equation to a product of $m$ equal factors gives
\[
\Tag{(4^{a})}
\lg (A^{m}) = m\lg A = (m\alpha, m\beta, m\gamma).
\]

From the logarithmic representation that holds for all $p$-adic numbers, I draw the following further important conclusion, which I have already pointed to at the bottom of \Seite{158}:
\begin{Theorem}
The only roots of unity in the field~$K(p)$ of $p$-adic numbers are the $p - 1$\; $(p - 1)$th roots of unity $(1, w, w^{2}, \dots w^{p-2})$, or, for $p = 2$, the numbers~$±1$.
\end{Theorem}

For if $A = p^{\alpha} w^{\beta} e^{\gamma}$ is to satisfy an equation $x^{m} = 1$, then we must have
\[
A^{m} = p^{m\alpha} w^{m\beta} e^{m\gamma} = 1,
\]
and hence $m\alpha = m\gamma = 0$; that is, only the numbers $A = w^{\beta}$ are roots of unity.

If
\[
\Tag{(5)}
A = p^{\alpha} w^{\beta} e^{\gamma}
\]
is any number, I will call the greatest power~$p^{\kappa}$ of $p$ contained in the principal logarithm~$\gamma$ the \so{\Example{75}divisor of the principal logarithm}. Thus this divisor is at least~$p^{1}$ for odd $p$, and at least~$2^{2}$ for $p = 2$. Further, for odd $p$, the greatest common divisor
\[
\Tag{(6)}
\delta = (\beta, p - 1)
\]
of the index and~$p - 1$ will be called \so{the divisor of this index} or \so{the index divisor of~$A$}. For $p = 2$ the corresponding divisor is
\[
\Tag{(6^{a})}
\delta = (\beta, 2),
\]
that is, it is $2$ or~$1$\Sic{52} according as $\beta$ is even or odd. In the first case the index divisor is~$1$ if and only if $(\beta, p - 1) = 1$, that is, if $w^{\beta}$ is a primitive root of unity. It takes its greatest value $\delta = p - 1$ or $\delta = 2$ when $\beta$ is a multiple of $p - 1$ or of~$2$, respectively, that is, when $w^{\beta} = 1$. The index divisor~$\delta$ is \Pg{168} quite independent of the choice of the primitive root~$w$; for if $w'$ is one of the $\phi(p - 1)$ primitive roots, then $w = w'^{r}$, where $(r, p - 1) = 1$, and we have $w^{\beta} = w'^{r\beta}$. Thus for the primitive root~$w'$ we have
\[
\delta' = (r\beta, p - 1) = (\beta, p - 1) = \delta.
\]
Now if we set
\[
\beta = \delta\beta_{0} , \quad
\gamma = p^{\kappa} \gamma_{0},
\]
in~\Eq{(5)}, we get for every number~$A$ the representation
\[
\Tag{(7)}
A = p^{\alpha} w^{\delta\beta_{0}} e^{p^{\kappa}\gamma_{0}},
\]
which we will often use in more detailed investigations.

\Sect{8-4}{\S~4.}{Investigation of $p$-adic numbers with a prime power~$p^{k}$ as modulus.}{§ 4. Investigation of p-adic numbers with a prime power pk as modulus.}

I now turn to a closer study of the $p$-adic numbers $A = p^{\alpha} w^{\beta} e^{\gamma}$ for an arbitrary power~$p^{k}$ of $p$ as modulus. We can assume from the outset that the order number satisfies $\alpha = 0$, that is, that the numbers $E = w^{\beta} e^{\gamma}$ under consideration are units, since it comes to the same thing whether we study $A = p^{\alpha} E$ modulo~$p^{k}$ or $E$ modulo~$p^{k-\alpha}$.

First I dispose of the two trivial cases in which the modulus~$p^{k}$ is~$2^{1}$ or~$2^{2}$. Now since for the domain of~$2$ every unit satisfies
\[
E = (-1)^{\beta} e^{\gamma} \equiv (-1)^{\beta} \equiv ±1\ (\mod.~4),
\]
because here the principal logarithm~$\gamma$\Sic{53} is divisible at least by $4$, and since modulo~$2$ the two roots of unity $+1$ and~$-1$ also become congruent, we get the following two theorems, which are self-evident in their own right:
\begin{Theorem}
Modulo $2$, all dyadic units are congruent to~$+1$; for the modulus~$4$ there are only the two incongruent units $+1$ and~$-1$.
\end{Theorem}

\Pg{169} In what follows, then, we can and will always assume that $k \geqq 3$ if $p = 2$. Then we have the following general theorem:
\begin{Theorem}
A $p$-adic unit $E = w^{\beta} e^{\gamma}$ is congruent to~$1$ modulo~$p^{k}$ if and only if
\[
w^{\beta} = 1, \quad \gamma \equiv 0\ (\mod.~p^{k}),
\]
that is, if its index~$\beta$ is divisible by $p - 1$ or by $2$, as the case may be, and its principal logarithm~$\gamma$ is divisible by $p^{k}$.
\end{Theorem}

For if we first consider the congruence
\[
\Tag{(1)}
E = w^{\beta} e^{\gamma} \equiv 1\ (\mod.~p^{k}) \quad\text{or}\quad
E = (-1)^{\beta} e^{\gamma} \equiv 1\ (\mod.~2^{k})
\]
modulo~$p$, or modulo~$2^{2}$ for $p = 2$, and note that for this modulus $e^{\gamma} \equiv 1$, we get
\[
w^{\beta} \equiv 1\ (\mod.~p) \quad\text{or}\quad
(-1)^{\beta} \equiv 1\ (\mod.~4);
\]
and since the powers $(1, w, \dots w^{p-2})$ are incongruent modulo~$p$ and $(-1, +1)$ are incongruent modulo~$4$, we must have $w^{\beta} = 1$ or $(-1)^{\beta} = 1$, respectively. Now by \Eq{(11)} \aSeite{137}, the congruence
\[
e^{\gamma} \equiv 1\ (\mod.~p^{k})
\]
that then follows from~\Eq{(1)} holds only if $\gamma$ is divisible by $p^{k}$.

Thus two units
\[
E =\Sic{54} w^{\beta} e^{\gamma}, \quad
E' = w^{\beta'} e^{\gamma'}
\]
are congruent modulo~$p^{k}$ only if their quotient satisfies
\[
\frac{E}{E'} = w^{\beta-\beta'} e^{\gamma-\gamma'} \equiv 1\ (\mod.~p^{k}),
\]
that is, only if
\begin{align*}
\beta  &\equiv \beta'\ (\text{$\mod.~p - 1$, or $\mod.~2$}), \\
\gamma &\equiv \gamma'\ (\mod.~p^{k}).
\end{align*}
Thus for odd $p$ the $(p - 1) p^{k-1} = \phi(p^{k})$ units \Pg{170}
\[
\Tag{(2)}
w^{\beta} e^{p(c_{0}+c_{1}p+\dots+c_{k-2}p^{k-2})}
\quad
\begin{Conditions}
\left(
\begin{aligned}
 \beta &= 1, 2, \dots p-1 \\
 c_{i}   &= 0, 1, \dots p-1
\end{aligned}
\right)
\end{Conditions},
\]
and for $p = 2$ the $2·2^{k-2} = 2^{k-1} = \phi(2^{k})$ numbers
\[
\Tag{(2^{a})}
(-1)^{\beta}·e^{4(c_{0}+c_{1}·2+\dots+c_{k-3}·2^{k-3})}
\quad
\begin{Conditions}
\left(
\begin{aligned}
 \beta &= 1, 2 \\
 c_{i}   &= 0, 1
\end{aligned}
\right)
\end{Conditions},
\]
form a complete system of incongruent units modulo $p^{k}$.

The $\phi(p^{k})$ incongruent units modulo~$p^{k}$, or, what comes to the same thing, the corresponding unit classes for the modulus~$p^{k}$, form a finite group, as was already explained at the bottom of \Seite{102}. This alone gave us, by Fermat's theorem, the congruence
\[
\Tag{(3)}
E^{\phi(p^{k})} \equiv 1\ (\mod.~p^{k})
\]
for every unit~$E$. But it also follows from the study of finite groups \aSeite{105} that every unit~$E$ belongs to a divisor $d$ of $\phi(p^{k})$ as exponent, where $d$ is the smallest positive number for which
\[
E^{d} \equiv 1\ (\mod.~p^{k}).
\]
The first $d$ powers $(1, E, E^{2}, \dots E^{d-1})$ are then all incongruent modulo~$p^{k}$.

I now want to find the exponent~$d$ to which a given unit
\[
E = w^{\beta} e^{\gamma} = w^{\delta\beta_{0}} e^{p^{\kappa} \gamma_{0}}
\]
belongs when its index divisor is~$\delta$ and the divisor of its principal logarithm is~$p^{\kappa}$. For
\[
\Tag{(4)}
E^{d} = w^{\delta d\beta_{0}} e^{p^{\kappa} d\gamma_{0}} \equiv 1\ (\mod.~p^{k})
\]
to hold, the theorem proved on the preceding page says that $\delta d\beta_{0}$ must be divisible by $p - 1$ or by~$2$, respectively, and $p^{\kappa} d\gamma_{0}$ must be divisible by $p^{k}$. That is, we must have
\[
\Tag{(4^{a})}
\begin{aligned}
\delta d &\equiv 0\ (\text{$\mod.~p-1$, or $\mod.~2$}) \\
p^{\kappa} d &\equiv 0\ (\mod.~p^{k}).
\end{aligned}
\]
Thus if $\delta'$ is the complementary divisor to $\delta$ in $p - 1$ or in~$2$, and~$p^{\kappa'}$ is the complementary divisor to~$p^{\kappa}$ in~$p^{k}$, so that \Pg{171}
\[
\Tag{(5)}
\begin{aligned}
\delta\delta' &= p - 1 \text{ or} = 2 \\
p^{\kappa}·p^{\kappa'} &= p^{k},
\end{aligned}
\]
then dividing~\Eq{(4^{a})} by~$\delta$ and by~$p^{\kappa}$, respectively, gives the two congruences for $d$:
\[
\Tag{(4^{b})}
d \equiv 0\ (\mod.~\delta'), \quad
d \equiv 0\ (\mod.~p^{\kappa'}).
\]
That is, the congruence~\Eq{(4)} holds only if $d$ is divisible by the least common multiple $[\delta', p^{\kappa'}]$ of the two divisors complementary to $\delta$ and $p^{\kappa}$. We thus have the general theorem:
\begin{Theorem}
A unit~$E$ whose index has divisor $\delta$ and whose principal logarithm has divisor $p^{\kappa}$ belongs modulo~$p^{k}$ to the exponent
\[
\Tag{(6)}
d = [\delta', p^{\kappa'}],
\]
where $\delta'$ and $p^{\kappa'}$ are the complementary divisors to $\delta$ and $p^{\kappa}$ in $p - 1$ (or~$2$) and $p^{k}$, respectively.
\end{Theorem}

Now if $p$ is an odd prime, $\delta'$ and $p^{\kappa'}$ are relatively prime, that is, we always have $d = \delta' p^{\kappa'}$. If, on the other hand, $p = 2$, then $\delta' = 1$ or~$2$, so $\delta'$ is always a divisor of~$2^{\kappa'}$, and hence $d = 2^{\kappa'}$, except in the trivial case where $\delta' = 2$, $2^{\kappa'} = 1$, that is, where $\delta = 1$, $2^{\kappa} = 2^{k}$. Here $E = (-1)e^{2^{k}} \equiv -1\ (\mod.~2^{k})$, and in fact $(-1)$ then belongs not to the exponent $2^{\kappa'} = 1$ but to the exponent $\delta' = 2$. So if we exclude this trivial case, we have the theorem:
\begin{Theorem}
A unit whose index has divisor $\delta$ and whose principal logarithm has divisor $p^{\kappa}$ belongs modulo~$p^{k}$ to the exponent
\[
\Tag{(6^{a})}
d = \delta' p^{\kappa'} = \tfrac{p-1}{\delta} p^{k-\kappa} \quad\text{or}\quad
2^{\kappa'} = 2^{k-\kappa},
\]
according as $p$ is odd or is the even prime~$2$.
\end{Theorem}

Since for an odd prime the divisor $p^{\kappa}$ of the principal logarithm must be at least~$p^{1}$, but for $p = 2$ the divisor $2^{\kappa}$ must be at least $4$, while in the first case $\delta$ is always a divisor of $p - 1$, we see once again that for odd $p$ every exponent~$d$ must be a divisor of $\phi(p^{k}) = (p - 1) p^{k-1}$, whereas for $p = 2$ it must already be a divisor of $\phi(2^{k-1}) = 2^{k-2}$. \Pg{172}

\begin{Theorem}
Thus every unit belongs modulo~$p^{k}$ to an exponent that is a divisor of $\phi(p^{k})$, or for $p = 2$ already of $\phi(2^{k-1})$.
\end{Theorem}

Now conversely, let
\[
\Tag{(7)}
d = \delta' p^{\kappa'} \quad\text{or}\quad d = 2^{\kappa'}
\]
be an arbitrary divisor of $\phi(p^{k})$ or of~$\phi(2^{k-1})$, respectively; we ask how many units
\[
E = w^{\delta\beta_{0}} e^{p^{\kappa} \gamma_{0}} \quad\text{or}\quad
E = (-1)^{\beta} e^{2^{\kappa} \gamma_{0}}
\]
belong to precisely this exponent~$d$, and which ones they are. By the theorem we have just proved, for odd $p$ the unit above belongs to the exponent~$d$ if its index divisor~$\delta$ and the divisor $p^{\kappa}$ of its principal logarithm are complementary to $\delta'$ and to $p^{\kappa'}$, respectively. For $p = 2$, $\beta$ is arbitrary, while $2^{\kappa}$ must likewise be complementary to $2^{\kappa'}$. If, then, $\delta$ and $p^{\kappa}$ are chosen in this way, the units~$E$ belonging to the exponent~$d$ are all and only those for which, for every odd~$p$,
\[
\Tag{(8)}
\begin{alignedat}{5}
&(\delta\beta_{0}, p - 1)      &&= (\delta\beta_{0}, \delta\delta')               &&=   &\delta,    \quad &\text{hence}\quad  &(\beta_{0}, \delta')      &= 1, \\
&(p^{\kappa}\gamma_{0}, p^{k}) &&= (p^{\kappa}\gamma_{0}, p^{\kappa} p^{\kappa'}) &&={} &p^{\kappa},\quad &\Ditto{also} &(\gamma_{0}, p^{\kappa'}) &= 1;
\end{alignedat}
\]
whereas for $p = 2$,\; $\beta = 1$ or $2$ is allowed, while we must have
\[
\Tag{(8^{a})}
(\gamma_{0}, 2^{\kappa'}) = 1.
\]
Now the number of incongruent numbers~$\beta_{0}$ relatively prime to $\delta'$ is~$\phi(\delta')$, and the number of numbers~$\gamma_{0}$ incongruent modulo~$p^{\kappa'}$ and relatively prime to $p^{\kappa'}$ is~$\phi(p^{\kappa'})$. Hence for odd $p$ the number of units belonging to the exponent~$d$ is $\phi(\delta') \phi(p^{\kappa'}) = \phi(d)$, and for $p = 2$ it is~$2\phi(2^{\kappa'})$, because for each $e^{2^{\kappa} \gamma_{0}}$ the corresponding root of unity $(-1)^{\beta}$ can be~$±1$. In the trivial case we excluded before, $p = 2$, $d = 2^{0} = 1$, plainly the only unit that belongs to the exponent~$1$ modulo~$2^{k}$ is $E = +1$; so only in this case $d = 2^{0}$ is the number of units belonging to this exponent $\phi(2^{0}) = 1$ and not $2\phi(2^{0}) = 2$. Thus if we again leave this trivial exception aside, we get the following general result: \Pg{173}
\begin{Theorem}
The number of units incongruent modulo~$p^{k}$ that belong to an arbitrary divisor $d$ of $\phi(p^{k})$ or of $\phi(2^{k-1})$ as exponent is always $\phi(d)$ or~$2\phi(d)$, respectively.
\end{Theorem}

\Sect{8-5}{\S~5.}{Primitive roots modulo~$p^{k}$. The theory of indices with a prime power as modulus.}{§ 5. Primitive roots modulo pk. The theory of indices with a prime power as modulus.}

Among units modulo a prime power~$p^{k}$, too, of particular importance are those that belong to the highest possible exponent for that modulus, namely $c = \phi(p^{k})$ or $c = \phi(2^{k-1})$, respectively. Let us call these units \so{primitive roots modulo~$p^{k}$} here too. For them, in~\Eq{(7)} on the preceding page, we must have
\[
\delta = 1,\ p^{\kappa} = p \quad\text{or}\quad 2^{\kappa} = 2^{2}.
\]
Thus all the primitive roots are included in the form
\[
\Tag{(1)}
r = w^{\beta_{0}} e^{p\gamma_{0}} \quad\text{or}\quad ±e^{4\gamma_{0}},
\]
where $(\gamma_{0}, p) = 1$ and $(\beta_{0}, p - 1) = 1$, so that $\bar{w} = w^{\beta_{0}}$ denotes an arbitrary \emph{primitive} root of unity. Finally, the total number of incongruent primitive roots modulo~$p^{k}$ is
\[
\Tag{(2)}
\phi(c) = \phi(\phi(p^{k})) \quad\text{or}\quad
\phi(c) = \phi(\phi(2^{k-1})) = 2^{k-3}.
\]

We can state the necessary and sufficient condition for a unit
\[
g = g_{0}\MathOrd{,}g_{1}\,g_{2}\dots
\]
to be a primitive root for an arbitrary prime power~$p^{k}$ much more simply. For if $p$ is odd, to begin with, we must have
\[
\Tag{(3)}
g = \bar{w}·e^{p\gamma_{0}}.
\]
If we first read this equation modulo~$p$ and note that $e^{p\gamma_{0}} \equiv 1\ (\mod.~p)$, we get the necessary condition
\[
\Tag{(4)}
g_{0} \equiv \bar{w}\ (\mod.~p),
\]
that is, $g$ must be congruent modulo~$p$ to one of the $\phi(p - 1)$ primitive roots of unity. If $k = 1$, this condition is also sufficient, \Pg{174} and we recover the result already found \aSeite{161} that the $\phi(p - 1)$ incongruent primitive roots modulo~$p$ are the initial terms of the primitive roots of unity. If instead $k > 1$, and we now read equation~\Eq{(3)} modulo~$p^{2}$, then, since
\[
e^{p\gamma_{0}} \equiv 1 + p\gamma_{0}\ (\mod.~p^{2}),
\]
we get, in addition to \Eq{(4)}, the second congruence
\[
\Tag{(4^{a})}
g \equiv \bar{w}(1 + p\gamma_{0})\ (\mod.~p^{2}),
\]
with the sole requirement that $\gamma_{0}$ not be divisible by $p$. Conversely, if these two conditions hold, then by \Seite{172}~\Eq{(8)}, $g$ is a primitive root modulo~$p^{k}$.

Now the second condition plainly holds if and only if
\[
g \not\equiv \bar{w}\ (\mod.~p^{2}).
\]
So we have the simple result:
\begin{Theorem}
A number~$g$ is a primitive root for an arbitrary power~$p^{k}$ of an odd prime ($k > 1$) if and only if it satisfies the two conditions
\[
g \equiv \bar{w}\ (\mod.~p),\quad
g \not\equiv \bar{w}\ (\mod.~p^{2}),
\]
where $\bar{w}$ denotes any one of the $\phi(p - 1)$ primitive $p$-adic roots of unity.

Plainly we can also state this condition as follows:

A number $g = g_{0}\MathOrd{,}g_{1}\dots$ is a primitive root for a prime power~$p^{k}$ if and only if it agrees in the first place with the reduced representation of a primitive root of unity $\bar{w} = \bar{w}_{0}\MathOrd{,}\bar{w}_{1} \dots$ but differs from it in the second place.
\end{Theorem}

So we are sure to find a primitive congruence root modulo~$p^{k}$ by changing the second place of any primitive root of unity as we please; the later places can be chosen arbitrarily or simply left off.

Thus, for example, the two primitive sixth roots of unity in the field~$K(7)$ are, according to \Seite{156}, \Pg{175}
\[
w = 3\MathOrd{,}46\dots,\quad
w^{5} = 5\MathOrd{,}20\dots.
\]
It follows that the two numbers
\[
g = 3\MathOrd{,}00\dots,\quad
g' = 5\MathOrd{,}00\dots
\]
are primitive roots for any power of $7$ as modulus.

Similarly, it follows from the table \aSeite{158} that for any power of $13$ as modulus, $2$,~$6$,~$11$, and~$7$, for example, must be primitive roots, since they agree with the four primitive roots of unity $w = 6\MathOrd{,}19\dots$, $w^{5}$,~$w^{7}$,~$w^{11}$ in the first place but differ from them in the second.

Finally, we can put the same condition in a form that does not require us to calculate the primitive roots of unity to the second place beforehand. For if $a$ is an integer not divisible by $p$, say one of the numbers $1$,~$2$,~\dots~$p - 1$, and $w_{a}$ is the corresponding root of unity, then
\[
w_{a} = a + (a^{p} - a) + (a^{p^{2}} - a^{p}) + \dots,
\]
and it is a primitive root of unity whenever $a$ belongs modulo~$p$ to the exponent $p - 1$, that is, whenever $a$ is a primitive congruence root modulo~$p$. Further, since all the differences $(a^{p^{2}} - a^{p})$,~\dots\ after the second term are divisible by $p^{2}$ by \Eq{(2^{a})} on \Seite{154}, the equation above gives the congruence
\[
w_{a} \equiv a + (a^{p} - a)\ (\mod.~p^{2}).
\]
Thus $a$ is congruent to $w_{a}$ modulo~$p^{2}$ as well if and only if $a^{p} - a$, or equivalently $a^{p-1} - 1$, is divisible not just by~$p$ but by $p^{2}$ as well. If it is not, $a$ is accordingly a primitive root for every power~$p^{k}$ of~$p$ as modulus.

\begin{Theorem}
Thus an integer~$a$ is a primitive root modulo~$p^{k}$ if and only if it is a primitive root modulo~$p$ and, in addition, $(a^{p-1} - 1)$ is not divisible by $p^{2}$.
\end{Theorem}

Thus, for example, the two numbers $g = 3$, $g' = 5$ are primitive roots modulo~$7^{k}$ because modulo~$7$ they belong to the exponent~$6$, and because, in addition, \Pg{176}
\[
3^{6} - 1 \equiv 5^{6} - 1 \equiv -7\ (\mod.~49),
\]
so neither difference is divisible by $7^{2}$.

In the case $p = 2$, according to \Eq{(1)} on \Seite{173}, for $k > 2$ every unit
\[
\Tag{(5)}
g = ±e^{4\gamma_{0}} = ±(1 + 4\gamma_{0} + \dots)
\]
for which $\gamma_{0}$ is not divisible by $2$ belongs modulo~$2^{k}$ to the highest possible exponent~$2^{k-2}$. If we read this equation as a congruence modulo~$8$ and note that all the terms after the second term of $e^{4\gamma_{0}}$ are divisible by $8$, while $4\gamma_{0}$ is congruent to~$4$ or to zero according as $\gamma_{0}$ is a unit or not, we get the simple theorem:
\begin{Theorem}
An odd number~$g$ belongs to the highest exponent~$2^{k-2}$ modulo~$2^{k}$, and is therefore a primitive root for that modulus, if and only if
\[
\Tag{(5^{a})}
g \equiv ± 5\ (\mod.~8).
\]
In particular, $g = 5$ and $g = 3$ are primitive roots for every power~$2^{k}$ whose exponent is greater than $2$.
\end{Theorem}

If $p$ is odd and $g$ is a primitive root modulo~$p^{k}$, so that $g$ belongs to the exponent $c = \phi(p^{k})$ for that modulus, then the $\phi(p^{k})$ powers
\[
1,\ g,\ g^{2},\ \dots\ g^{c-1}
\]
are all incongruent units modulo~$p^{k}$. Since the number of incongruent units for this modulus is also~$c$, we get the theorem:
\begin{Theorem}
Every unit modulo~$p^{k}$, where $p$ denotes an odd prime, can be represented in just one way in the form
\[
\Tag{(6)}
E \equiv g^{\epsilon}\ (\mod.~p^{k})\quad
\begin{Conditions}
(\epsilon = 0, 1, \dots c - 1)
\end{Conditions}.
\]
With the primitive root~$g$ fixed once and for all,\; we call $\epsilon$ \so{the index of~$E$ modulo~$p^{k}$} and write the relation as
\[
\Tag{(6^{a})}
(\epsilon) = \Ind E.
\]
\end{Theorem}

\Pg{177} If $p = 2$ and we assume $k \geqq 2$, then by \Eq{(5)} on the preceding page every unit
\[
g = +e^{4\gamma_{0}},
\]
in particular $g = +5$, belongs modulo~$2^{k}$ to the exponent $c = 2^{k-2}$. The $2c = 2^{k-1} = \phi(2^{k})$ powers
\[
\Tag{(7)}
\begin{alignedat}{4}
  1,  &&  g,  &&  g^{2},\ \dots\ && g^{c-1}& \\
 -1,\ && -g,\ && -g^{2},\ \dots\ &&-g^{c-1}&
\end{alignedat}
\]
then represent units that are all incongruent modulo~$2^{k}\Sic{58}$. For the numbers in either of the two rows are incongruent modulo~$2^{k}$, and two numbers in different rows are already incongruent modulo $2^{2} = 4$: $g$ and hence all powers of~$g$ are congruent to~$1$ modulo~$4$, whereas all numbers~$-g^{h}$ in the second row are congruent to~$-1$ modulo~$4$. Here, then, for $g = 5$ in particular we have the theorem:
\begin{Theorem}
Every dyadic unit can be written modulo~$2^{k}$ in just one way in the form
\[
\Tag{(8)}
E \equiv (-1)^{\delta} 5^{\epsilon}\ (\mod.~2^{k})\quad
\begin{Conditions}
\left(
\begin{aligned}
  \delta &= 0, 1 \\
\epsilon &= 0, 1, \dots c - 1
\end{aligned}
\right)
\end{Conditions}.
\]
Here we call the system of digits~$(\delta, \epsilon)$ \so{the index of~$E$ modulo~$2^{k}$} and write this relation as
\[
\Tag{(8^{a})}
(\delta, \epsilon) = \Ind E.
\]
\end{Theorem}

The index~$(\epsilon)$ of a unit~$E$ modulo~$p^{k}$, or the index system~$(\delta, \epsilon)$ modulo~$2^{k}$, has exactly the same fundamental properties as the logarithm of an arbitrary $p$-adic number for the domain of $p$. To bring this out more clearly, I will define here, much as I did there, what it means for two indices to be equal and how to add them, and then show that the indices of units obey exactly the same laws as the logarithms of numbers.

\begin{Theorem}
Two indices $(\epsilon)$ and~$(\epsilon')$ for an odd prime power~$p^{k}$ are to be called \so{equal} ($(\epsilon) = (\epsilon')$) if their numerical values differ only by a multiple of $c = \phi(p^{k})$, that is, if \Pg{178}
\[
\Tag{(9)}
\epsilon \equiv \epsilon' \ (\mod.~(p - 1) p^{k-1}).
\]
Two index systems $(\delta, \epsilon)$, $(\delta', \epsilon')$ for a power~$2^{k}$ are called equal if $\delta$ and~$\delta'$ are congruent modulo $2$, and $\epsilon$ and~$\epsilon'$ are congruent modulo $c = \phi(2^{k-1}) = 2^{k-2}$. The equation $(\delta, \epsilon) = (\delta', \epsilon')$ is thus just another way of saying that the congruences
\[
\Tag{(9^{a})}
\delta \equiv \delta'\ (\mod.~2),\quad
\epsilon \equiv \epsilon'\ (\mod.~2^{k-2}).
\]
hold. Further, I define the sum and the difference of two indices by the equations
\[
\Tag{(9^{b})}
(\epsilon) ± (\epsilon') = (\epsilon ± \epsilon'),\quad
(\delta, \epsilon) ± (\delta', \epsilon')
  = (\delta ± \delta', \epsilon ± \epsilon').
\]
\end{Theorem}

We then have the following theorems here too, which give a complete and very simple set of rules for calculating with indices:
\begin{Theorem}
If $p$ is odd, two units modulo~$p$
\[
b \equiv g^{\beta} \quad\text{and}\quad
b' \equiv g^{\beta'}\ (\mod.~p^{k})
\]
are congruent modulo~$p^{k}$ if and only if their indices $(\beta)$ and~$(\beta')$ are equal, that is, if their index exponents $\beta$ and~$\beta'$ are congruent modulo $c = \phi(p^{k})$; the corresponding statement holds for the indices of two dyadic units congruent modulo~$2^{k}$.
\end{Theorem}

If
\[
b \equiv g^{\beta}\quad b' \equiv g^{\beta'}\ (\mod.~p^{k})
\]
are any two units, so that $(\beta)$ and~$(\beta')$ are their indices, then from the congruences
\[
bb' \equiv g^{\beta+\beta'}\quad
\frac{b}{b'} \equiv g^{\beta-\beta'}\ (\mod.~p^{k})
\]
we get the theorem that agrees exactly with the corresponding one for logarithms:
\begin{Theorem}
The index of a product is the sum of the indices of its factors; the index of a quotient is the difference between the indices of the numerator and the denominator.

Indeed, the two congruences above give \Pg{179}
\begin{align*}
\Ind (bb') &= (\beta + \beta') = \Ind b + \Ind b',  \\
\Ind \left(\frac{b}{b'}\right) &= (\beta - \beta') = \Ind b - \Ind b'.
\end{align*}
\end{Theorem}
The corresponding congruences
\[
\begin{alignedat}{2}
b &\equiv (-1)^{\delta} 5^{\epsilon} &
b' &\equiv (-1)^{\delta'} 5^{\epsilon'}  \\
bb' &\equiv (-1)^{\delta+\delta'} 5^{\epsilon+\epsilon'}\quad &
\frac{b}{b'} &\equiv (-1)^{\delta-\delta'} 5^{\epsilon-\epsilon'}
\end{alignedat}
\ (\mod.~2^{k})
\]
show that the same theorem is also true for $p = 2$.

When studying congruences with a given prime power~$p^{k}$ as modulus, it is useful, just as with logarithms, to use \emph{tables}, known as index tables, and always to use a pair of them, one arranged by the numbers (antilogarithms)~$b$, the other by the indices~$\beta$; for the number theorist such tables are quite simply indispensable. \Name{C.~G.~J. Jacobi} gave methods for calculating such tables that were so simple that he could guide an artillery noncommissioned officer in preparing an extensive set of tables of this kind, the ``Canon arithmeticus'', which covers all primes and all prime powers below $1000$. The following table may serve as an example, with $p = 13$, $g = 2$:
\begin{gather*}
\begin{array}{|@{\quad}r*{11}{@{\quad}r}@{\quad}|}
\hline\Strut
    b = 1 &\Z2 &\Z3 &\Z4 &\Z5 &\Z6 &\Z7 &\Z8 &\Z9 & 10 & 11 & 12 \\
\beta = 0 &  1 &  4 &  2 &  9 &  5 & 11 &  3 &  8 & 10 &  7 &  6 \\
\hline
\end{array} \\
\begin{array}{|@{\quad}r*{11}{@{\quad}r}@{\quad}|}
\hline\Strut
\beta = 0 &\Z1 &\Z2 &\Z3 &\Z4 &\Z5 &  6 &  7 &\Z8 &\Z9 & 10 & 11 \\
    b = 1 &  2 &  4 &  8 &  3 &  6 & 12 & 11 &  9 &  5 & 10 &  7 \\
\hline
\end{array}.
\end{gather*}

The first table gives for each unit~$b$ the corresponding index~$\beta$, and the second gives for each index~$\beta$ the corresponding number~$b$. Thus the first gives the solution of every congruence $g^{x} \equiv b$ (modulo~$13$), and the second gives the solutions of all congruences $y \equiv g^{\beta}\ (\mod.~13)$.

For example, for $p = 13$ and $g = 2$ we have $\Ind 9 = 8$, $\Ind 10 = 10$, hence $\Ind (9·10) \equiv 8 + 10 \equiv 6\ (\mod.~12)$ and $\Ind \left(\dfrac{9}{10}\right) \equiv 8 - 10 \equiv -2 \equiv +10\ (\mod. 12)$, so the second table gives \Pg{180}
\[
9·10 \equiv 12\ (\mod.~13),\quad \frac{9}{10} \equiv 10\ (\mod.~13).
\]

For the prime power $27 = 3^{3}$, for example, for which $c = \phi(3^{3}) = 2·3^{2} = 18$ and we can take $2$ as a primitive root, we also find the following two tables (cf.\ \aaO\ \aSeite{222}), whose arrangement is easy to see: {\small
\[
\begin{array}{|@{\,}c@{\,}||*{9}{@{\,}c@{\,}|}@{\,}c@{\,}|}
\multicolumn{11}{c}{\text{Antilogarithms}} \\
\hline\Strut
\text{I.}
   &  0 &  1 &  2 &  3 &  4 &  5 &  6 &  7 &  8 &  9 \\
\hline\Strut
   &  1 &  2 &  4 &  8 & 16 &  5 & 10 & 20 & 13 & 26 \\
1. & 25 & 23 & 19 & 11 & 22 & 17 &  7 & 14 &    &    \\
\hline
\multicolumn{11}{c}{} \\
\end{array}\quad
\begin{array}{|@{\,}c@{\,}||*{9}{@{\,}c@{\,}|}@{\,}c@{\,}|}
\multicolumn{11}{c}{\text{Indices}} \\
\hline\Strut
\text{N.}
  &\PadTo{10}{0}
      & 1 & 2 & 3 & 4 & 5 &\PadTo{10}{6}
                              &  7 &\PadTo{10}{8}
                                       & 9  \\
\hline\Strut
  &   & 0 & 1 & · & 2 & 5 & · & 16 & 3 & ·  \\
1 & 6 &13 & · & 8 &17 & · & 4 & 15 & · & 12 \\
2 & 7 & · &14 &11 &·  &10 & 9 &    &   &    \\
\hline
\end{array}
\]
}.

The first table gives the antilogarithms for all the indices in the list $0$,~$1$,~$2$,~\dots~$17$, and the second gives the indices for all the units in the list $1$,~$2$,~\dots~$26$. In the second table the multiples of~$3$ naturally have no indices, since they are not units modulo~$27$.

For the modulus~$27$, for example, the second table gives
\[
\Ind 13 = 8,\quad \Ind 10 = 6,
\]
so with the help of the first table we find
\begin{gather*}
\Ind (10· 13) \equiv 14 = \Ind 22,\quad
\Ind \left(\frac{13}{10}\right) \equiv 2 = \Ind 4,\ (\mod.~18) \\
\Ind \left(\frac{13}{10}\right)^{16} \equiv 16·2 \equiv 14 = \Ind 22\ (\mod.~18).
\end{gather*}

We thus get the congruences modulo~$27$:
\[
10·13 \equiv 22,\quad
\frac{13}{10} \equiv 4,\quad
\left(\frac{13}{10}\right)^{16} \equiv 22\ (\mod.~27),
\]
of which at least the first two are easily checked directly.

To find an index system modulo~$p^{k}$, we must choose a fixed primitive root~$g$. If we take a different primitive root~$g'$ for the same modulus~$p^{k}$ and determine the corresponding index system, then each index in the first \Pg{181} system is the corresponding index in the new one multiplied by one and the same number, namely the index of $g'$ in the first system, just as when we pass from one system of logarithms to another. Indeed, if $g' \equiv g^{\alpha}\ (\mod.~p^{k})$, we have at once for the same modulus $g'^{\beta'} \equiv g^{\alpha\beta'}$.

In this change the indices of individual numbers change in general, but for any odd modulus~$p^{k}$ two indices always stay the same for every primitive root. For with any primitive root $g = we^{p\gamma_{0}}$ we have
\[
g^{0} \equiv 1,\quad
g^{\efrac{c}{2}} = g^{\efrac{p-1}{2}\, p^{k-1}}
  = \left(w^{\efrac{p-1}{2}}\right)^{p^{k-1}} e^{p^{k} \gamma_{0}·\efrac{p-1}{2}}
  \equiv -1\ (\mod.~p^{k}),
\]
since $w^{\efrac{p-1}{2}} = -1$ by what was shown at the bottom of \Seite{152}, and $p^{k-1}$ is odd. Thus we always have
\[
\Tag{(10)}
\Ind (1) = 0,\quad
\Ind (-1) = \frac{c}{2}.
\]

\Sect{8-6}{\S~6.}{Applications: Wilson's theorem for an arbitrary prime power. Linear congruences in the $p$-adic number field.}{§ 6. Applications: Wilson's theorem for an arbitrary prime power. Linear congruences in the p-adic number field.}

I use the exponential representation of the units modulo~$p^{k}$ to prove the generalized form of Wilson's theorem:
\begin{Theorem}
The product of all incongruent units modulo~$p^{k}$ is congruent for that modulus to~$-1$ if $p$ is odd and to~$+1$ if $p = 2$. The only exception is the modulus~$2^{2}$, for here the product~$1·3$ is of course congruent to~$-1$.
\end{Theorem}

Indeed, if we write all those units modulo~$p^{k}$ as powers of a primitive root~$g$, then for an odd $p$, using~\Eq{(10)}, we find
\[
\Tag{(1)}
\prod E \equiv g^{1+2+\dots+(c-1)}
  = \left(g^{\efrac{c}{2}}\right)^{c-1}
  \equiv (-1)^{c-1} \equiv -1\ (\mod.~p^{k}),
\]
since $(c - 1)$ is odd.

When $p = 2$, the representation \Eq{(7)} on \Seite{177} of all the units modulo~$2^{k}$ gives, since $c = 2^{k-2}$ is even for $k > 2$, the congruence \Pg{182}
\[
\Tag{(1^{a})}
\prod E \equiv (-1)^{c}(g^{1+2+\dots+(c-1)})^{2}
  = +(g^{c})^{c-1} \equiv +1\ (\mod.~2^{k}),
\]
and with that Wilson's theorem is proved in general.

Even without using primitive roots, Wilson's theorem follows at once from the exponential representation of the units~$E$ modulo~$p^{k}$. Indeed, for an odd $p$, every unit has the form
\[
E_{rs} \equiv w_{r} e^{ps}\ (\mod.~p^{k})\qquad
\begin{Conditions}
\left(
\begin{aligned}
r &= 1, 2, \dots p - 1\\
s &= 0, 1, \dots (p^{k-1} - 1)
\end{aligned}
\right)
\end{Conditions},
\]
where $w_{1}$,~$w_{2}$,~\dots~$w_{p-1}$ are the $(p - 1)$th roots of unity with initial terms $1$,~$2$,~\dots~$p - 1$. Now let us first fix $r$ and take the product over all $p^{k-1}$ values of~$s$:
\[
\Tag{(2)}
\begin{aligned}
\prod_{(s)}E_{rs}
   = \prod_{s=0}^{p^{k-1}-1} w_{r} e^{ps}
  &= w_{r}^{p^{k-1}} · e^{p(1+2+\dots+(p^{k-1}-1))} \\
  &= w_{r} e^{p^{k}\efrac{p^{k-1}-1}{2}} \equiv w_{r}\ (\mod.~p^{k}),
\end{aligned}
\]
since $w_{r}^{p} = w_{r}$ and hence also $w_{r}^{p^{k}} = w_{r}$, and since the exponent of~$e$ is divisible by $p^{k}$. If we now multiply this equation over all values of $r$ and recall that $w_{1} w_{2} \dots w_{p-1} = -1$, we do indeed get
\[
\prod_{r} \prod_{s} E_{rs} \equiv -1\ (\mod.~p^{k}).
\]

Wilson's theorem is proved in just the same way for a power~$2^{k}$ of~$2$ as modulus, provided $k > 2$. Here let us write all the units in the form \Eq{(2^{a})} \aSeite{170}:
\[
±E_{s} \equiv ±e^{2^{2}·s}\ (\mod.~2^{k})\qquad
\begin{Conditions}
(s = 0, 1, \dots (2^{k-2} - 1))
\end{Conditions}.
\]
If we first multiply the $2^{k-2}$ units with the same sign, $+1$~or~$-1$, we get
\[
\Tag{(2^{a})}
\begin{aligned}
\prod_{s} (±1) E_{s}
  &\equiv (±1)^{2^{k-2}}·e^{2^{2}(1+2+\dots+(2^{k-2}-1))} \\
  &=+ e^{2^{2}·2^{k-3}(2^{k-2}-1)}
   \equiv +e^{2^{k-1}}\ (\mod.~2^{k}),
\end{aligned}
\]
since the exponent of~$e$ is congruent to~$2^{k-1}$ modulo~$2^{k}$. Thus the product of those two partial products is congruent to $e^{2·2^{k-1}} \equiv +1\ (\mod.~2^{k})$. \Pg{183}

The two congruences derived in \Eq{(2)}~and~\Eq{(2^{a})},
\begin{alignat*}{2}
&\prod_{(s)} E_{rs} \equiv w_{r}\ &&(\mod.~p^{k}) \\
&\prod_{(s)} ±E_{s} \equiv 1\ &&(\mod.~2^{k-1}),
\end{alignat*}
also give us these two interesting theorems:
\begin{Theorem}
The product of all the units incongruent modulo~$p^{k}$ that are congruent to~$r$ for this modulus, and so are of the form $np + r$, is congruent, for the same modulus, to the corresponding root of unity~$w_{r}$.

The product of all the units incongruent modulo~$2^{k}$ of the form $4n + 1$, or of all those of the form $4n + 3$, is congruent to~$1$ modulo~$2^{k-1}$.
\end{Theorem}

As a final application of what we have worked out so far, I solve the general linear congruence
\[
\Tag{(3)}
AX \equiv A'\ (\mod.~M),
\]
in which $A$,~$A'$ and the modulus~$M$ can be arbitrary integral or fractional $p$-adic numbers, and determine how many of its solutions are incongruent modulo~$M$. To do this, I first give the most general definition of congruence of two $p$-adic numbers for an arbitrary $p$-adic modulus~$M$. It agrees completely with the definition given earlier for an arbitrary power~$p^{k}$ of $p$ as modulus and can be reduced to it at once:
\begin{Theorem}
Two numbers $B$~and~$B'$ are said to be \so{congruent for the modulus~$M$} if their difference is divisible by $M$.
\end{Theorem}

Thus, just as \aSeite{40} at the bottom, the congruence
\[
\Tag{(4)}
B \equiv B'\ (\mod.~M)
\]
is simply another way of saying that the equation
\[
\Tag{(4^{a})}
B' = B + MG,
\]
holds, with $G$~an arbitrary \emph{integral} $p\Sic{59}$-adic number. If $M = p^{m}E$, where $E$~is a unit, equation~\Eq{(4^{a})} becomes
\[
\Tag{(4^{b})}
B' = B + p^{m}EG = B + p^{m}\bar{G}
\]
\Pg{184} and it holds if and only if $\bar{G} = EG$ is also an integral $p$-adic number, that is, if
\[
\Tag{(4^{c})}
B' \equiv B\ (\mod.~p^{m}) \quad\text{or}\quad (\mod.~|M|)
\]
holds, where $|M|$ denotes the absolute value of $M$. Thus we have the theorem:
\begin{Theorem}
Congruence~\Eq{(4)} for the $p$-adic modulus~$M$ holds if and only if it holds for its absolute value.
\end{Theorem}

Finally, since equation~\Eq{(4^{a})} continues to hold when we multiply it by an arbitrary nonzero number~$C$ or divide it by $C$, we have the following theorem:
\begin{Theorem}
A congruence
\[
\Tag{(4)}
B \equiv B'\ (\mod.~M)
\]
remains valid when multiplied or divided by a $p$-adic number $C \neq 0$, provided its modulus is changed in the same way. Thus if $B$~and~$B'$ satisfy congruence~\Eq{(4)}, then for every nonzero number~$C$ we have
\[
\Tag{(4^{d})}
CB \equiv CB'\ (\mod.~CM), \quad
\frac{B}{C} \equiv \frac{B'}{C}\ \left(\mod.~\frac{M}{C}\right).
\]
\end{Theorem}

From congruence~\Eq{(3)}\Sic{60} above we now get, by \Eq{(4^{d})}~and~\Eq{(4^{c})},
\[
\Tag{(5)}
X \equiv \frac{A'}{A} = x_{0}\ \left(\mod.~\left|\frac{M}{A}\right|\right),
\]
where $x_{0}$ is thus uniquely determined modulo $\left|\dfrac{M}{A}\right|$. Hence $X$ satisfies congruence~\Eq{(3)}\Sic{61} if and only if
\[
\Tag{(6)}
X = x_{0} + \left|\frac{M}{A}\right|G,
\]
where $G$~is an arbitrary integer.

How many of these numbers~\Eq{(6)} are incongruent modulo~$M$? For two solutions \Pg{185}
\[
x_{0} + \left|\frac{M}{A}\right|G \quad\text{and}\quad
x_{0} + \left|\frac{M}{A}\right|G'
\]
to be congruent modulo~$M$, their difference must satisfy
\[
\left|\frac{M}{A}\right|(G' - G) \equiv 0\ (\mod.~|M|),
\]
or, on dividing by $\left|\dfrac{M}{A}\right|$,
\[
G' \equiv G\ (\mod.~|A|).
\]
Thus all and only the mutually incongruent solutions modulo~$M$ of the given congruence~\Eq{(3)}\Sic{62} are given by
\[
\frac{A'}{A} + \left|\frac{M}{A}\right|G,
\]
where $G$ runs through a complete system of all integers incongruent modulo $|A| = p^{a}$.

If the order number~$a$ of $A$ is positive, the number of integers
\[
G = g_{0} + g_{1}p + \dots + g_{a-1} p^{a-1}
\]
incongruent modulo~$p^{a}$ is $p^{a} = |A|$; if, on the other hand, $a = -\bar{a} \leqq 0$, all integers~$G$ are congruent modulo~$p^{-\bar{a}}$. In that case, then, our congruence has just the one solution $x = \dfrac{A'}{A}$.

\begin{Theorem}
Thus the number of all solutions of the congruence
\[
AX \equiv A'\ (\mod.~M)
\]
that are incongruent modulo~$M$ is $|A|$ or~$1$, depending on whether $A$ is integral or fractional. So this number is always the least common multiple~$[1, |A|]$ of $1$~and~$|A|$.
\end{Theorem}

I now examine whether the congruence
\[
\Tag{(1)}
AX \equiv A'\ (\mod.~M)
\]
has \so{integral} solutions and, if so, how many. I can assume here that $A$,~$A'$, and \Pg{186} $M$ are of nonnegative order, for the most general congruence can easily be reduced to this case by multiplying congruence~\Eq{(1)} by a suitable power of $p$.

Further, we can and will assume $|A| > |M|$: for if $|A|\lesssim |M|$, the congruence $0·X \equiv A'\ (\mod.~M)$ is satisfied by integral $X$ only in the trivial case where $A' \equiv 0$, and hence where $|A'| \lesssim |M|$ as well. In that case it is satisfied by all $p^{m} = |M|$ integers incongruent modulo~$M$. If, on the other hand, $|A| > |M|$, then in the general solution
\[
X = \frac{A'}{A} + \left|\frac{M}{A}\right|G
\]
the second summand is integral. So our congruence has an integral solution if and only if $\dfrac{A'}{A}$ is integral too, that is, if $A'$ is divisible by $A$; and by the general result it then has exactly $p^{a} = |A|$ integral solutions incongruent modulo~$M$. If we again write $(A, M) = (p^{a}, p^{m})$ for the greatest common divisor of $A$~and~$M$, that is, the lower of the two powers $p^{a}$~and~$p^{m}$, then in either of the two cases we have distinguished, congruence~\Eq{(1)} has a solution if and only if $A'$ is divisible by $(A, M)$; and then it has exactly $(A, M)$ solutions incongruent modulo~$M$.

We will call each solution of the congruence $AX \equiv A'\ (\mod.~M)$ \so{a value of the quotient $\dfrac{A'}{A}$ modulo~$M$}, and call $A'$~and~$A$ its \so{numerator} and \so{denominator}. We can then state the result of the whole investigation as follows:
\begin{Theorem}
The quotient $\dfrac{A'}{A}$ has an integral value modulo~$M$ if and only if its numerator~$A'$ is divisible by $(A, M)$; it then has exactly $(A, M)$ values incongruent modulo~$M$ that differ by multiples of~$|M/A|$.
\end{Theorem}

Thus, for example, for the domain of $3$ the congruence
\[
18X \equiv 63\ (\mod.~81)
\]
\Pg{187} has at least one integral solution, since $63$ is divisible by $(18, 81) = 9$. All the roots of this congruence that are incongruent modulo~$81$ are given by
\[
X = \frac{63}{18} + \left|\frac{81}{18}\right|n = \frac{7}{2} + 9n,
\]
where $\dfrac{7}{2}$ is determined modulo $\left|\dfrac{81}{18}\right| = 9$ and so can be taken to be~$8$, and where $n$~runs through a complete residue system modulo $|18| = 9$, for example the list $0$,~$±1$, $±2$, $±3$,~$±4$. Thus the full set of $9$ solutions $X = 8 + 9n$ is
\[
-28,\ -19,\ -10,\ -1,\ +8,\ +17,\ +26,\ +35,\ +44.
\]

Likewise, for the domain of $2$ the congruence
\[
12X \equiv 40\ (\mod.~32)
\]
has the solutions
\[
X = \frac{40}{12} + \left|\frac{32}{12}\right|·n = \frac{10}{3} + 8n,
\]
where $\dfrac{10}{3}$ is congruent to~$6$ modulo~$8$ and $n$~runs through a complete residue system modulo $|12| = 4$. The four solutions of this congruence that are incongruent modulo~$32$ are therefore $6$,~$14$,~$22$,~$30$.

If we exclude the trivial case in which $A$ is divisible by $M$, the final result derived on the preceding page can be put more simply as follows:
\begin{Theorem}
The congruence
\[
AX \equiv A'\ (\mod.~M)
\]
has integral solutions if and only if $A'$ is divisible by $|A|$. It then has exactly $|A|$ roots incongruent modulo~$M$, which differ by multiples of $|M/A|$.
\end{Theorem}

\setcounter{footnote}{0}\PaperStart{11}{Chapter Nine. The elements of number theory in the ring of g-adic numbers.}
\PartTitle{\Pg{188}Chapter Nine.}{The elements of number theory in the ring of $g$-adic numbers.}
\Sect{9-1}{\S~1.}{The elementary arithmetic operations in the ring of $g$-adic numbers.}{§ 1. The elementary arithmetic operations in the ring of g-adic numbers.}

In the fifth chapter (\Seite{86}~ff.)\ it was shown how, for an arbitrary composite base number~$g$, the study of all $g$-adic numbers can be reduced entirely to the study of the fields $K(p)$,~$K(q)$,~\dots~$K(r)$ whose base numbers $p$,~$q$,~\dots~$r$ are all the distinct primes contained in $g$. I now want to show how simple it is to study the numbers of the $g$-adic number ring~$R(g)$ in more detail, using the results found in the previous chapter for the $p$-adic number fields.

The main result of the fifth chapter was that every $g$-adic number can be represented in one and only one way, whether in what is called additive normal form or in multiplicative normal form. We will make essential use of the latter kind of representation in what follows, so let us state once more the theorems found earlier:
\begin{Theorem}
If $g$ is an arbitrary integer and $p$,~$q$,~\dots~$r$ are all its distinct prime factors, then every $g$-adic number can be represented in one and only one way in what is called multiplicative normal form:
\[
A = \frakA_{p} \frakA_{q} \dots \frakA_{r}\ (g).
\]
\Pg{189} Here the $g$-adic numbers $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$, the so-called \so{components of~$A$}, are uniquely determined by the following conditions: for the first, for example, we require
\[
\frakA_{p} = A\ (p),\quad
\frakA_{p} = 1\ (q),\ \dots\quad
\frakA_{p} = 1\ (r),
\]
and there are corresponding equations determining the others. Conversely, if
\[
\alpha_{p},\quad \alpha_{q},\ \dots\quad \alpha_{r}
\]
are arbitrarily given $p$-adic, $q$-adic,~\dots\ $r$-adic numbers, there is a unique $g$-adic number~$A$ that for the domains of $p$,~$q$,~\dots~$r$ equals $\alpha_{p}$,~$\alpha_{q}$,~\dots~$\alpha_{r}$, respectively.
\end{Theorem}

From this theorem the next followed at once:
\begin{Theorem}
If
\[
A = \frakA_{p} \frakA_{q} \dots \frakA_{r};\quad
B = \frakB_{p} \frakB_{q} \dots \frakB_{r}
\]
are any two $g$-adic numbers in normal form, then
\[
AB = (\frakA_{p}\frakB_{p})(\frakA_{q}\frakB_{q}) \dots (\frakA_{r}\frakB_{r})
\]
is the representation of their product in normal form.
\end{Theorem}

The investigations in the fourth chapter showed, \aSeite{67} at the bottom, that in the domain of $g$-adic numbers the fundamental laws \Iref{I)}--\Iref{VI)} hold without restriction. But while in the ring~$R(g)$ subtraction can be carried out without restriction and with a unique result, the same is not true of division; it is now easy, however, to state the rules for division in this ring too, fully and simply.

If $A$~and~$B$ are any two $g$-adic numbers, then here too we will write any $g$-adic number~$X$ satisfying the equation
\[
\Tag{(1)}
AX = B\ (g)
\]
as
\[
\Tag{(1^{a})}
X = \frac{B}{A}\ (g),
\]
and call it \so{a quotient of $B$~and~$A$} or \Pg{190} \so{a fraction}, with numerator~$B$ and denominator $A$. If again
\[
A = \frakA_{p}\frakA_{q} \dots \frakA_{r}, \quad
B = \frakB_{p}\frakB_{q} \dots \frakB_{r}
\]
gives $A$~and~$B$ in normal form, and if $X = X_{p}X_{q} \dots X_{r}$ is the same representation for the unknown number~$X$, then its components are determined by the requirement that, for example, $X_{p}$ must satisfy the equations
\[
\Tag{(2)}
\frakA_{p}X_{p} = \frakB_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r).
\]
The first comes from considering equation~\Eq{(1)} for the domain of $p$, while the remaining ones must hold for $X_{p}$~to be a $p$-component. For the other components we have the corresponding equations
\[
\Tag{(2^{a})}
\begin{gathered}
\frakA_{q}X_{q} = \frakB_{q}\ (q),\quad X_{q} = 1\ (p),\ \dots\quad X_{q} = 1\ (r) \\
\DotRow{1}.
\end{gathered}
\]
Conversely, if a system $(X_{p}, X_{q}, \dots X_{r})$ of $g$-adic numbers satisfies all of equations \Eq{(2)}~and~\Eq{(2^{a})}, then equation~\Eq{(1)} holds for the number~$X$ formed by multiplying them together. Finally, if $(X_{p}, X_{q}, \dots X_{r})$ and $(X'_{p}, X'_{q}, \dots X'_{r})$ are two different solutions of \Eq{(2)}~and~\Eq{(2^{a})}, then their corresponding solutions $X$~and~$X'$ are different too, since a $g$-adic number~$X$ is uniquely determined by its components $(X_{p}, X_{q}, \dots X_{r})$.

We therefore need only examine how many solutions the systems of equations \Eq{(2)}~and~\Eq{(2^{a})} have for the various components $X_{p}$,~$X_{q}$,~\dots~$X_{r}$, and what those solutions are. In doing so we can confine ourselves to the one component~$X_{p}$ and the equations~\Eq{(2)} that determine it.

As before, we will write each solution $X_{p}$ of equations~\Eq{(2)} as
\[
\Tag{(3)}
X_{p} = \frac{\frakB_{p}}{\frakA_{p}},
\]
and call it a \so{fraction} or \so{a quotient of the two $p$-components $\frakB_{p}$~and~$\frakA_{p}$}; we will again call $\frakB_{p}$~\so{the numerator} and $\frakA_{p}$~\so{the denominator} of this fraction. Each value of that fraction is then determined by the conditions \Pg{191}
\[
\Tag{(3^{a})}
\frakA_{p}\left(\frac{\frakB_{p}}{\frakA_{p}}\right) = \frakB_{p}\ (p),\quad
\frac{\frakB_{p}}{\frakA_{p}} = 1\ (q),\ \dots\quad
\frac{\frakB_{p}}{\frakA_{p}} = 1\ (r).
\]
We will likewise denote the solutions $X_{q}$,~\dots~$X_{r}$ of equations~\Eq{(2^{a})} by $\dfrac{\frakB_{q}}{\frakA_{q}}$,~\dots~$\dfrac{\frakB_{r}}{\frakA_{r}}$, respectively. We then have the theorem:
\begin{Theorem}
If
\[
A = \frakA_{p}·\frakA_{q} \dots \frakA_{r},\quad
B\Sic{64} = \frakB_{p}·\frakB_{q} \dots \frakB_{r}
\]
are any two $g$-adic numbers in normal form, then
\[
\Tag{(4)}
\frac{B}{A}
  = \frac{\frakB_{p}}{\frakA_{p}}·\frac{\frakB_{q}}{\frakA_{q}} \dots \frac{\frakB_{r}}{\frakA_{r}}\ (g)
\]
is the representation of each value of their quotient in normal form, if any such values exist at all.
\end{Theorem}

So what we have to ask now, given arbitrary $g$-adic numbers $A$~and~$B$, or arbitrary $p$-components $\frakA_{p}$ and~$\frakB_{p}$, is whether the equations
\[
\Tag{(5)}
\frakA_{p}X_{p} = \frakB_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
have solutions $X_{p} = \dfrac{\frakB_{p}}{\frakA_{p}}$, and, if they do, what those solutions are. Now these equations have solutions~$X_{p}$ if and only if the first one alone has solutions, and to each solution~$\xi_{p}$ of that one equation,
\[
\Tag{(5^{a})}
\frakA_{p}\xi_{p} = \frakB_{p}\ (p),
\]
there corresponds a unique solution~$X_{p}$ of equations~\Eq{(5)}. For if~$\xi_{p}$ is a $p$-adic number that solves~\Eq{(5^{a})}, then by \Seite{87}~\Eq{(2)} there is a unique $g$-adic number~$X_{p}$ that satisfies all the equations
\[
X_{p} = \xi_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
and is therefore a solution of~\Eq{(5)}.

Now since the domain $K(p)$ of the $p$-adic numbers is a field, equation~\Eq{(5^{a})} always has a unique solution \Pg{192} if $\frakA_{p} \neq 0\ (p)$, that is, if the value of $A$ for the domain of $p$ is nonzero, or, what amounts to the same thing, if $A$ does not contain the prime divisor~$O_{p}$ of zero corresponding to $p$.

In this case, then,
\[
X_{p} = \frac{\frakB_{p}}{\frakA_{p}}\ (g)
\]
is uniquely determined. If the same holds for all the components $\frakA_{q}$,~\dots~$\frakA_{r}$, so that the values of $A$ for the domains of all the primes contained in $g$ are nonzero, and $A$ therefore contains no prime divisor of zero at all, then it follows that all the components $\dfrac{\frakB_{p}}{\frakA_{p}}$,~\dots~$\dfrac{\frakB_{r}}{\frakA_{r}}$ of~$\dfrac{B}{A}$, and hence also $\dfrac{B}{A}$ itself, are uniquely determined.

\begin{Theorem}
The quotient $\dfrac{B}{A}$ of two $g$-adic numbers is thus a uniquely determined $g$-adic number if the denominator $A$ contains no prime divisor of zero. In this case, then, division can always be carried out without restriction and with a unique result.
\end{Theorem}

Now let
\[
A = O_{p}\frakA_{q} \dots \frakA_{r}
\]
contain one of the prime divisors of zero, say the one corresponding to $p$, while the other components may be arbitrary. Then equation~\Eq{(5^{a})} for the $p$-component of $X$ becomes
\[
0·\xi_{p} = \frakB_{p}\ (p),
\]
and it has any solution at all if and only if $\frakB_{p} = 0\ (p)$ as well, that is, if
\[
B = O_{p}\frakB_{q} \dots \frakB_{r}
\]
also contains the prime factor of zero corresponding to $p$. But if that is the case, the equation
\[
0·\xi_{p} = 0\ (p)
\]
is satisfied by every $p$-adic number. Thus the corresponding equations \Pg{193}
\[
X_{p} = \xi_{p}\ (p),\quad
X_{p} = 1\ (q),\ \dots\quad
X_{p} = 1\ (r)
\]
for the $p$-component of $X$ are satisfied by every $g$-adic number whose $p$-component is entirely arbitrary while its value for the domains of $q$,~\dots~$r$ is~$1$. In this case, then, this $p$-component,
\[
\Tag{(6)}
X_{p} = \frac{\frakB_{p}}{\frakA_{p}} = \frac{O_{p}}{O_{p}},
\]
has infinitely many values; it appears here in the indeterminate form $\dfrac{O_{p}}{O_{p}}$ of a $p$-component that can take any value for the domain of $p$. If, on the other hand, $\frakA_{p} = O_{p}$, $\frakB_{p} \neq O_{p}$, then equation~\Eq{(5^{a})} has no solution in $R(g)$, and the same is true in this case of the whole equation $AX = B\ (g)$, since $X$ then simply cannot have a $p$-component. Here too we will introduce the numerical quantity
\[
X_{p} = \frac{\frakB_{p}}{O_{p}},
\]
but note that it does not occur in the ring~$R(g)$ of $g$-adic numbers. The same, of course, holds for the other components. We can therefore state the final result of our investigation as follows:
\begin{Theorem}
The quotient
\[
\frac{B}{A} = \frac{\frakB_{p}}{\frakA_{p}}·\frac{\frakB_{q}}{\frakA_{q}} \dots \frac{\frakB_{r}}{\frakA_{r}}
\]
of two $g$-adic numbers is \emph{uniquely} determined if and only if the denominator contains no prime divisor of zero. If, on the other hand, the denominator~$A$ contains certain prime divisors of zero, the quotient~$B/A$ exists if and only if the numerator contains at least those same prime divisors; for each corresponding component that appears in indeterminate form
\[
\frac{O_{p}}{O_{p}} \quad\text{or}\quad \frac{O_{q}}{O_{q}},\ \dots,
\]
we can then substitute any $p$-~or $q$-component, as appropriate. But if even one component denominator is a prime divisor of zero without \Pg{194} the same being true of the corresponding component numerator, this fraction $\dfrac{B}{A}$ does not exist in the domain of $g$-adic numbers.
\end{Theorem}

Thus, for example, the complete solution of the equation
\[
\Tag{(7)}
AX = 0\ (g)
\]
takes the form
\[
X = \frac{0}{A} = \frac{O_{p}}{\frakA_{p}}·\frac{O_{q}}{\frakA_{q}} \dots \frac{O_{r}}{\frakA_{r}}
\]
and always gives at least one $g$-adic number~$X$, whatever $A$ may be. If $A$ contains no prime divisor of zero, then $X = 0$ is the only solution of the equation above; that is, in this case $AX$ is zero only if $X = 0$. If, on the other hand, we have, say, $\frakA_{p} = O_{p}$, then there are infinitely many different solutions of our equation~\Eq{(7)}, all given by
\[
X = \frac{O_{p}}{O_{p}}·\frac{O_{q}}{\frakA_{q}} \dots \frac{O_{r}}{\frakA_{r}}.
\]

Further, the equation
\[
\Tag{(7^{a})}
AX = 1
\]
gives for $X$ the solution
\[
X = \frac{1}{A}
  = \frac{1_{p}}{\frakA_{p}}·\frac{1_{q}}{\frakA_{q}} \dots \frac{1_{r}}{\frakA_{r}},
\]
and this solution exists in the ring~$R(g)$ if and only if $A$ contains no prime divisor of zero, in which case it is uniquely determined.

Finally, I would add that, for example, the $g$-adic numbers equal to rational numbers~$\dfrac{m}{n}$ can never contain a prime divisor of zero. For if such a number had the divisor~$O_{p}$, for example, it would have to be divisible by every power of $p$, however high, and this is the case only for the number zero. Thus the domain of all $g$-adic numbers equal to rational numbers forms a field, \Pg{195} since, of course, division, along with the other three elementary arithmetic operations, can be carried out in it without restriction and with a unique result.

Finally, let me at least mention briefly the corresponding results for the representation of $g$-adic numbers in additive normal form. If
\[
A = A_{p} + A_{q} + \dots + A_{r},\quad
B = B_{p} + B_{q} + \dots + B_{r}
\]
are any two $g$-adic numbers represented in additive normal form, then their sum, difference, product, and quotient are determined by the equations
\[
\Tag{(8)}
\begin{gathered}
A + B = (A_{p} + B_{p}) + (A_{q} + B_{q}) + \dots + (A_{r} + B_{r}) \\
A - B = (A_{p} - B_{p}) + (A_{q} - B_{q}) + \dots + (A_{r} - B_{r}) \\
AB = A_{p}B_{p} + A_{q}B_{q} + \dots + A_{r}B_{r} \\
\frac{B}{A} = \frac{B_{p}}{A_{p}} + \frac{B_{q}}{A_{q}} + \dots + \frac{B_{r}}{A_{r}}.
\end{gathered}
\]
In these four equations, for example, the $p$-components are the $g$-adic numbers that for the domain of $p$ equal, respectively,
\[
A + B,\quad A - B,\quad AB,\quad \frac{B}{A},
\]
but are zero for the domains of all the other primes. Here too these components are always uniquely determined for $A + B$, $A - B$, $AB$. For the quotient~$\dfrac{B}{A}$, on the other hand, these components are uniquely determined if and only if not one of the denominator components $A_{p}$,~$A_{q}$,~\dots~$A_{r}$ is zero, that is, if the denominator has no prime divisor of zero at all. If, on the other hand, we have, for example, $A_{p} = 0$, the fraction $\dfrac{B}{A}$ exists in~$R(g)$ if and only if $B_{p} = 0$ as well; in this case the symbol $\dfrac{0_{p}}{0_{p}} = \dfrac{0}{0}$ represents any $g$-adic number whose $p$-adic value can be entirely arbitrary, while its value for the domains of $q$,~\dots~$r$ is zero. The proofs of these theorems go exactly as they did for the multiplicative representation of the numbers.

\Sect{9-2}{\Pg{196}\S~2.}{The absolute value, the root of unity, and the principal unit of a $g$-adic number.}{§ 2. The absolute value, the root of unity, and the principal unit of a g-adic number.}

I now use the representation of $g$-adic numbers in multiplicative normal form first to extend the concepts of a number's absolute value, its root of unity, and its principal unit from the $p$-adic numbers to the most general $g$-adic numbers.

If
\[
\Tag{(1)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r}\ (g)
\]
is the representation of an arbitrary $g$-adic number in normal form, then each of its components, for example $\frakA_{p}$, is uniquely determined by its value for the domain of $p$, or in other words by the $p$-adic number~$a_{p}$ to which $\frakA_{p}$, or $A$ itself, is equal for the domain of $p$. Now for the domain of $p$ we were able to write every such $p$-adic number~$a_{p}$ uniquely in the following form:
\[
\Tag{(2)}
a_{p} = p^{\alpha_{p}} w_{p} E_{p}\ (p).
\]
Here $p^{\alpha_{p}} = |a_{p}|$ is the absolute value of the number~$a_{p}$, so $\alpha_{p}$ is its order number, $w_{p}$~is its associated $(p - 1)$th root of unity or, for $p = 2$, one of the units~$±1$, and $E_{p}$~is the corresponding principal unit modulo~$p$ or modulo~$4$, as the case may be.

Now to represent the $g$-adic $p$-component $\frakA_{p}$ corresponding to the $p$-adic number~$a_{p}$ in the same way, I denote by
\[
\bar{p},\quad \bar{w}_{p} \quad\text{and}\quad \bar{E}_{p}
\]
the uniquely determined $g$-adic numbers whose values for the domain of $p$ are, respectively,
\[
p,\quad w_{p} \quad\text{and}\quad E_{p},
\]
and which all have the value one for the domains of $q$,~\dots~$r$. Then the component~$\frakA_{p}$ is plainly represented as follows:
\[
\Tag{(2^{a})}
\frakA_{p} = \bar{p}^{\alpha_{p}} \bar{w}_{p} \bar{E}_{p}\ (g).
\]
If we make the corresponding definitions for the other domains of $q$,~\dots~$r$ and then represent the values $a_{q}$,~\dots~$a_{r}$ of $A$ for these \Pg{197} domains as we did for $a_{p}$ in~\Eq{(2)}, we get the equations
\[
\Tag{(3)}
\begin{aligned}
\frakA_{q} &= \bar{q}^{\alpha_{q}} \bar{w}_{q} \bar{E}_{q} \\
\PadTo{\frakA_{q}}{\vdots} \\
\frakA_{r} &= \bar{r}^{\alpha_{r}} \bar{w}_{r} \bar{E}_{r}
\end{aligned}
\quad (g),
\]
for $\frakA_{q}$,~\dots~$\frakA_{r}$; and multiplying all these equations finally gives the following simple representation of an arbitrary $g$-adic number~$A$:
\[
\Tag{(4)}
A = \frakA_{p} \frakA_{q} \dots \frakA_{r} = GwE,
\]
where we have set
\[
\Tag{(4^{a})}
G = \bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}},\quad
w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r},\quad
E = \bar{E}_{p} \bar{E}_{q} \dots \bar{E}_{r}.
\]

The $g$-adic number~$G$ is uniquely determined by being equal, for the domain of each prime $p$,~$q$,~\dots~$r$, to the absolute value of $A$ for that domain. Likewise, $w$ and $E$ are the $g$-adic numbers that for the domains of $p$,~$q$,~\dots~$r$ equal the root of unity associated with $A$ and its corresponding principal unit, respectively. For that reason, from now on
\[
\Tag{(5)}
G = |A| = \bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}}
\]
will be called \so{the absolute value of the $g$-adic number}, and I call $w$ and $E$ \so{its root of unity} and \so{its principal unit}.

The last two names are justified by the fact that $w$ really is a certain $g$-adic root of unity and $E$~a principal unit for a certain modulus~$g_{0}$ that is easy to specify. Indeed, in the equation $w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r}$ each factor on the right, say~$\bar{w}_{p}$, belongs for the domain of $g$ to an exponent~$d_{p}$ that is a divisor of $p - 1$ or of $2$, depending on whether $p$ is odd or equal to~$2$. For
\[
\bar{w}_{p}^{d_{p}} = 1\ (g),
\]
holds if and only if the same equation holds for the domain of $p$, since it holds for the domains of $q$,~\dots~$r$ for every $d_{p}$. So $d_{p}$ is simply the \Pg{198} exponent to which the $p$-adic root of unity~$w_{p}$ belongs. Now if $d_{p}$,~$d_{q}$,~\dots~$d_{r}$ are the exponents to which $\bar{w}_{p}$,~$\bar{w}_{q}$,~\dots~$\bar{w}_{r}$ belong, and
\[
d = [d_{p}, d_{q}, \dots d_{r}]
\]
is their least common multiple, then $w$ satisfies the equation
\[
w^{d} = (\bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r})^{d}
  = \bar{w}_{p}^{d} \bar{w}_{q}^{d} \dots \bar{w}_{r}^{d} = 1\ (g),
\]
for the domain of $g$, because the same equation holds for each of the factors $\bar{w}_{p}^{d}$,~\dots~$\bar{w}_{r}^{d}$ separately. Thus $w$ really is a $g$-adic root of unity; what is more, $w$ \emph{belongs} to this very exponent~$d$, for a power
\[
w^{\bar{d}} = \bar{w}_{p}^{\bar{d}} \bar{w}_{q}^{\bar{d}} \dots \bar{w}_{r}^{\bar{d}}\ (g)
\]
can equal one only if each of the powers on the right equals one on its own, that is, only if $\bar{d}$ is divisible by the least common multiple $d$ of $d_{p}$,~\dots~$d_{r}$.

The principal unit $E = \bar{E}_{p} \bar{E}_{q} \dots \bar{E}_{r}$ is determined by the requirement that, if $p$,~$q$,~\dots~$r$ are odd, it must be congruent to one modulo each of these primes and hence modulo their product as well. If, on the other hand, one of them, say~$p$, is~$2$, then $E$ must be congruent to one for the moduli $4$,~$q$,~\dots~$r$, and hence also for their product $4q \dots r$. If, then, in the two cases we set
\[
\Tag{(6)}
g_{0} = pq \dots r \quad\text{or}\quad g_{0} = 4q \dots r,
\]
and from now on call this number \so{the reduced base number associated with $g$}, we can state the theorem:
\begin{Theorem}
A number $E = \bar{E}_{p} \bar{E}_{q} \dots \bar{E}_{r}$ is the principal unit of a $g$-adic number if and only if it is of the form $1 + g_{0}n$, that is, if it is a principal unit in the ordinary sense for the reduced base number associated with $g$, namely $g_{0} = pq \dots r$ or $4q \dots r$.
\end{Theorem}

Finally, if we note that the representation of a number~$A$ found in this way is unique for the domain of $g$, because it is uniquely determined by the components $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$, we have the theorem:
\begin{Theorem}
Every $g$-adic number~$A$ can be represented in one and only one way in the form \Pg{199}
\[
A = |A|·w·E,
\]
where $|A|$ is the absolute value of~$A$, $w$~is a $g$-adic root of unity, and $E$~is a principal unit modulo~$g_{0}$.
\end{Theorem}

If
\[
\Tag{(7)}
A = GwE \qquad A' = G'w'E'
\]
are any two $g$-adic numbers, the equations for their product and quotient are
\[
\Tag{(7^{a})}
\begin{aligned}
         AA' &= (GG') · (ww') · (EE') \\
\frac{A}{A'} &= \left(\frac{G}{G'}\right) · \left(\frac{w}{w'}\right) · \left(\frac{E}{E'}\right).
\end{aligned}
\]
Now the product and the quotient of two absolute values, of two roots of unity, or of two principal units, when they exist, are again an absolute value, a root of unity, or a principal unit, as follows at once from the corresponding results for the fields $K(p)$,~\dots~$K(r)$; so in~\Eq{(7^{a})} we have the representation of a product or a quotient of two numbers in normal form. Only the quotient
\[
\frac{|A|}{|A'|} = \frac{G}{G'}
  = \bar{p}^{\alpha_{p}-\alpha'_{p}}
    \bar{q}^{\alpha_{q}-\alpha'_{q}} \dots
    \bar{r}^{\alpha_{r}-\alpha'_{r}}
\]
does not always exist in the ring~$R(g)$: as we saw at the bottom of \Seite{193}, it fails to exist if and only if the denominator $A'$ contains a prime divisor of zero that does not occur in the numerator. In this case, for example, $\alpha'_{p} = +\infty$ while $\alpha_{p}$ is finite; only then does $\dfrac{G}{G'}$ contain at least the factor~$\bar{p}$ raised to the power~$-\infty$.

\Sect{9-3}{\S~3.}{The order numbers of the $g$-adic numbers.}{§ 3. The order numbers of the g-adic numbers.}

Just as I did earlier for the $p$-adic numbers, I now want to assign to every $g$-adic number
\[
A= |A|·w·E
\]
an \so{order number for the domain of~$g$}. If \Pg{200}
\[
|A| = \bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}}
\]
is its absolute value, then by its order number I mean the system
\[
\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})
\]
of exponents that occur in $|A|$, or the system of order numbers that $A$ has for the domains of $p$,~$q$,~\dots~$r$.

Let the individual exponents $\alpha_{p}$,~\dots~$\alpha_{r}$ be called \so{the elements of~$\alpha$}. In general these elements are finite integers; for example, $\alpha_{p} = +\infty$ only if $A$ contains the corresponding prime divisor~$O_{p}$ of zero. On the other hand, no element of $\alpha\Sic{65}$ can equal $-\infty$; if the calculation leads to an order number with an element equal to negative infinity, this means that the corresponding number does not exist in $R(g)$.

Every number $A = \frakA_{p} \frakA_{q} \dots \frakA_{r}$ has a unique order number $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$, whose elements are precisely the order numbers of the individual components $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ for the domains of $p$,~$q$,~\dots~$r$; conversely, for every order number~$\alpha$ there are $g$-adic numbers with just that order number. In particular, if $A = \dfrac{m}{n}$ is a rational number, its order number is simply the system of exponents of the powers of $p$,~$q$,~\dots~$r$ contained in $A$; so nonzero rational numbers always have order numbers with all their elements finite.

In the order numbers of the $g$-adic numbers we now meet \emph{\Example{82}number systems} that we will have to calculate with as we do with numbers. So that we can do this just as easily as we calculate with numbers, I want to define the four elementary arithmetic operations for arbitrary number systems right here. Let $B_{1}$,~$B_{2}$,~\dots~$B_{t}$ be arbitrary number domains, in each of which the elementary arithmetic operations are defined as in the first chapter. Then I consider systems
\[
\Tag{(1)}
b = (b_{1}, b_{2}, \dots b_{t}), \quad
b' = (b'_{1}, b'_{2}, \dots b'_{t}),\ \dots,
\]
whose elements belong to the domains $B_{1}$,~$B_{2}$,~\dots~$B_{t}$ in that order. Now, just as we did in the first chapter \aSeite{14}~ff., I define the four elementary arithmetic operations on \Pg{201} these new elements $(b, b', \dots)$ by the equations
\[
\Tag{(2)}
\begin{alignedat}{3}
b + b' &={} &
  (b_{1} + b'_{1}, &&   b_{2} + b'_{2}, &\dots b_{t} + b'_{t}) \\
b - b' &={} &
  (b_{1} - b'_{1}, &&\, b_{2} - b'_{2}, &\dots b_{t} - b'_{t}) \\
bb' &={} &
  (b_{1} b'_{1}, &&     b_{2} b'_{2}, &\dots b_{t} b'_{t})   \\
\frac{b}{b'} &={} &
  \biggl(\frac{b_{1}}{b'_{1}},
                &&\frac{b_{2}}{b'_{2}}, &\dots \frac{b_{t}}{b'_{t}}\biggr).
\end{alignedat}
\]
In particular, $1 = (1, 1, \dots 1)$ is the identity element and $0 = (0, 0, \dots 0)$ the zero element for these number systems. In general, $1 + 1 + \dots + 1 = m$ must be understood as the system $(m, m, \dots m)$. Finally, if $b$ is any system and $m = (m, m, \dots)$ is a system with all its elements equal, then
\[
\Tag{(2^{a})}
mb = (mb_{1}, mb_{2}, \dots mb_{t}),\quad
\frac{b}{m} = \left(\frac{b_{1}}{m}, \frac{b_{2}}{m}, \dots \frac{b_{t}}{m}\right).
\]

If we apply this definition of the sum and difference of two number systems to the order numbers $\alpha = (\alpha_{p}, \dots \alpha_{r})$, $\alpha' = (\alpha'_{p}, \dots \alpha'_{r})$ of two numbers $A$~and~$A'$, then the two equations for the absolute value of a product and a quotient give us
\[
\Tag{(3)}
\begin{aligned}
|AA'| &= |A||A'|,\quad \left|\frac{A}{A'}\right| = \frac{|A|}{|A'|}: \\
|AA'| &= \bar{p}^{\alpha_{p}+\alpha'_{p}} \bar{q}^{\alpha_{q}+\alpha'_{q}} \dots \bar{r}^{\alpha_{r}+\alpha'_{r}} \\
\left|\frac{A}{A'}\right|
      &= \bar{p}^{\alpha_{p}-\alpha'_{p}} \bar{q}^{\alpha_{q}-\alpha'_{q}} \dots \bar{r}^{\alpha_{r}-\alpha'_{r}}.
\end{aligned}
\]
In other words, we have the theorem:
\begin{Theorem}
The order number of the product of two numbers is the sum of the order numbers of the factors, and the order number of a quotient is the difference between the order numbers of the numerator and the denominator.
\end{Theorem}

For if $\alpha = (\alpha_{p}, \dots \alpha_{r})$, $\alpha' = (\alpha'_{p}, \dots \alpha'_{r})$ are the order numbers of $A$~and~$A'$, the order numbers of $AA'$~and~$\dfrac{A}{A'}$ are, respectively,
\[
(\alpha_{p} ± \alpha'_{p},
 \alpha_{q} ± \alpha'_{q}, \dots
 \alpha_{r} ± \alpha'_{r}) = \alpha ± \alpha'.
\]

\Pg{202} The order number $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ is to be called \so{negative} if even one of its constituents is a negative integer. We say that $\alpha$ is \so{zero} if all its constituents are zero. On the other hand, we call an order number \so{$\alpha$~nonnegative} if all its constituents are positive or zero. It then follows from the theorems proved \aSeite{96} f.\ that a $g$-adic number is a unit if and only if it has the order number $0 = (0, 0, \dots 0)$; for only then are all its components $\frakA_{p}$,~$\frakA_{q}$,~\dots~$\frakA_{r}$ units for the domains of $p$,~$q$,~\dots~$r$, respectively. All and only the integral $g$-adic numbers are of nonnegative order, while all fractional numbers have a negative order number. A number contains a prime divisor of zero if and only if its order number has an infinitely large constituent.

Given two order numbers $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ and $\alpha' = (\alpha'_{p}, \alpha'_{q}, \dots \alpha'_{r})$, we will say that \so{$\alpha$~is equal to or greater than~$\alpha'$} if each element of $\alpha$ is equal to or greater than the corresponding element of $\alpha'$, that is, if $\alpha - \alpha'$ is nonnegative. If all the corresponding elements of $\alpha$~and~$\alpha'$ are equal, then $\alpha = \alpha'$. It is clear that in general two order numbers need not be such that one is equal to or greater than the other, since some elements of $\alpha$ may be greater and others smaller than their counterparts in~$\alpha'$.

\Sect{9-4}{\S~4.}{The ordering of the $g$-adic numbers by magnitude. Infinite series, especially power series. The exponential function and the logarithm. The principal logarithm of the $g$-adic numbers.}{§ 4. The ordering of the g-adic numbers by magnitude. Infinite series, especially power series. The exponential function and the logarithm. The principal logarithm of the g-adic numbers.}

I now want to order the $g$-adic numbers by magnitude too, just as I did earlier with the $p$-adic numbers.

Let $A$ and $A'$ be any two $g$-adic numbers, and $\alpha = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ and $\alpha' = (\alpha'_{p}, \alpha'_{q}, \dots \alpha'_{r})$ their order numbers. We will say that \so{$A$~is smaller than $A'$ or equivalent to~$A'$} ($A \lesssim A'$) according as the order number of $A$ is greater than that of $A'$ or equal to it, that is, when, by the definition given \aSeite{112}, each of the components $\frakA_{p}$,~\dots~$\frakA_{r}\Sic{66}$ \Pg{203} of $A$ is smaller than the corresponding component of $A'$ or equivalent to it in the corresponding fields $K(p)$,~\dots~$K(r)$. Of course, under this definition there are numbers $A$~and~$A'$ to which this relation of magnitude does not apply, since, for example, $\alpha_{p} > \alpha'_{p}$, $\alpha_{q} < \alpha'_{q}$,~\dots\ may hold between the corresponding elements of their order numbers.

If $A \lesssim A'$, then there is an equation
\[
A = DA',
\]
where $D$ has the nonnegative order number $\alpha - \alpha' = (\alpha_{p} - \alpha'_{p}, \dots \alpha_{r} - \alpha'_{r})$, so it is an \emph{integral} number. Thus here too every $g$-adic number~$A$ is divisible by every number equivalent to it or greater than it, and only by such numbers. One point deserves particular emphasis: in the ring of $g$-adic numbers we again have the theorem that the sum of arbitrarily many numbers $A_{1}$,~$A_{2}$,~\dots~$A_{\nu}$, all no greater than $D$, is itself no greater than that number. This theorem alone lets us extend directly to $g$-adic series all the theorems proved for the convergence of $p$-adic series.

For $g$-adic numbers too we will again consider infinite series
\[
A^{(0)} + A^{(1)} + A^{(2)} + \dots,
\]
provided that they converge for the domain of $g$, that is, that they represent uniquely determined numbers. Here again we give exactly the same definition of convergence as for series in the field~$K(p)$:
\begin{Theorem}
A $g$-adic series converges if and only if, given an arbitrarily small but nonzero $\delta$, we can choose a natural number~$n$ so large that the sum of any terms, however many,
\[
A^{(\nu_{1})} + A^{(\nu_{2})} + \dots + A^{(\nu_{m})},
\]
whose indices are all above $n$, is smaller than $\delta$.
\end{Theorem}

Repeating word for word the reasoning for the earlier, simpler case, we arrive here too at the one necessary and sufficient condition for convergence: \Pg{204}
\begin{Theorem}
A $g$-adic series $A^{(0)} + A^{(1)} + \dots$ is convergent if and only if the condition
\[
\lim_{n=\infty} A^{(n)} = 0\ (g)
\]
is satisfied.
\end{Theorem}

If we write all the terms of the series in additive normal form
\[
A^{(n)} = A_{p}^{(n)} + A_{q}^{(n)} + \dots + A_{r}^{(n)}
\]
and note that $A^{(n)}$, for sufficiently large $n$, becomes arbitrarily small for the domain of $g$ if and only if the same holds for its individual components in the domains of the corresponding primes, we can also state the general convergence criterion as follows:
\begin{Theorem}
A series
\[
\sum A^{(n)} = \sum A_{p}^{(n)} + \sum A_{q}^{(n)} + \dots + \sum A_{r}^{(n)}
\]
converges if and only if each of the series formed from the components of its terms converges for the domain of the corresponding prime.
\end{Theorem}

All the theorems about the convergence of series, particularly those for power series in the field of $p$-adic numbers, rested solely on the classification of these numbers by magnitude and on the theorem that the sum of arbitrarily many numbers, none greater than a number~$\delta$, is itself no greater than $\delta$. Now since this theorem also holds for the ordering by magnitude of the $g$-adic numbers, we can carry over all the considerations of the sixth chapter word for word to $g$-adic series, in particular to $g$-adic power series. Thus for these series too we have the following theorem:
\begin{Theorem}
If
\[
y = a_{0} + a_{1} x + a_{2} x^{2} + \dots
\]
is a power series with $g$-adic coefficients and $\xi$ is a $g$-adic value of~$x$ for which all the terms $a_{i} \xi^{i}$ of the series lie below a finite magnitude, then the series converges unconditionally and uniformly for every $x < \xi$ and is a continuous and differentiable function of~$x$ throughout this domain.
\end{Theorem}

\Pg{205} Here too I apply this result to the study of the exponential series
\[
e^{\zeta} = 1 + \frac{\zeta}{1} + \frac{\zeta^{2}}{1·2} + \dots,
\]
assuming that $\zeta$~is a $g$-adic number. The convergence condition
\[
\lim_{n=\infty} \frac{\zeta^{n}}{n!} = 0\ (g)
\]
is satisfied for the domain of $g$ if and only if it holds for the domains of $p$,~$q$,~\dots~$r$, that is, if $\zeta$ is divisible by $p$,~$q$,~\dots~$r$, or, if $p = 2$, if $\zeta$ is divisible by $4$,~$q$,~\dots~$r$. Thus $\zeta$~must be a multiple of $(pq \dots r)$ or of $(4q \dots r)$, as the case may be, for the series for $e^{\zeta}$ to converge. Using the notation introduced \aSeite{198}~\Eq{(6)}, we can state the result as follows:
\begin{Theorem}
The exponential series $e^{\zeta}$ converges unconditionally and uniformly in the domain of the $g$-adic numbers if and only if $\zeta$~is a multiple of the reduced base number~$g_{0}$.
\end{Theorem}

If this is the case, the series
\[
e^{\zeta} = 1 + \eta = 1 + g_{0} G\ (g)
\]
represents a principal unit modulo~$g_{0}$; and conversely, for every such principal unit $1 + \eta$ there is a unique multiple $\zeta$ of~$g_{0}$ for which $e^{\zeta} = 1 + \eta$, namely the number represented by the series
\[
\zeta = \lg(1 + \eta)
  = \frac{\eta}{1} - \frac{\eta^{2}}{2} + \frac{\eta^{3}}{3} - \dots.
\]
This series converges under exactly the same condition on $\eta$ as the exponential series.

This result lets us write every principal unit~$e^{\zeta}$ modulo~$g_{0}$ in multiplicative normal form. If we express $\zeta$ in additive normal form
\[
\zeta = \zeta_{p} + \zeta_{q} + \dots + \zeta_{r},
\]
then, for example, $\zeta_{p}$ is divisible by $p$ for the domain of $p$ but is zero for the domains of all the other primes. Thus in \Pg{206}
\[
e^{\zeta} = e^{\zeta_{p}+\zeta_{q}+\dots+\zeta_{r}}
  = e^{\zeta_{p}} e^{\zeta_{q}} \dots e^{\zeta_{r}},
\]
the factor $e^{\zeta_{p}} = 1 + \eta_{p}$, for example, equals the $p$-adic value of~$e^{\zeta}$ for the domain of $p$, and is therefore a principal unit modulo~$p$, whereas for the domains of $q$,~\dots~$r$ it equals one. The same holds for the other powers $e^{\zeta_{q}}$,~\dots~$e^{\zeta_{r}}$.

For an arbitrary principal unit $E = e^{\zeta} = e^{\zeta_{p}} e^{\zeta_{q}} \dots e^{\zeta_{r}}$ I will therefore call the $g$-adic number~$\zeta$ \so{its logarithm} and the $g$-adic numbers $\zeta_{p}$,~$\zeta_{q}$,~\dots~$\zeta_{r}$ the components of this logarithm. I will again express this relation between $E$ and $\zeta$, or the system $(\zeta_{p}, \zeta_{q}, \dots \zeta_{r})$, by the equation
\[
\lg E = \zeta = (\zeta_{p}, \zeta_{q}, \dots \zeta_{r})\quad (g).
\]
Each component of $\lg E$, for example~$\zeta_{p}$, is then the unique $g$-adic number for which
\[
\zeta_{p} = \lg E\ (p),\quad
\zeta_{p} = 0\ (q),\ \dots\quad
\zeta_{p} = 0\ (r)
\]
holds, and $\zeta_{p}$ and $E_{p}$ are related by the equations
\[
E_{p} = e^{\zeta_{p}}\quad
\zeta_{p} = \lg E_{p}\ (g).
\]

If
\[
E = e^{\gamma} = 1 + \eta
\]
is an arbitrary principal unit modulo~$g_{0}$, then $\gamma$~and~$\eta$ are related by the equation
\[
\gamma = \eta - \frac{\eta^{2}}{2} + \frac{\eta^{3}}{3} - \dots
   = \eta \left(1 - \frac{\eta}{2} + \frac{\eta^{2}}{3} - \dots\right).
\]
The series in parentheses on the right is itself a principal unit for $g_{0}$, since it is one for each divisor $4$,~$p$, $q$,~\dots~$r$ of~$g_{0}$. So here too, just as in~\Eq{(11)} \aSeite{137}, we have the equivalence
\[
\gamma \sim \eta\ (g),
\]
that is, $\gamma$ is divisible by an arbitrary power \Pg{207} $G = p^{K} q^{L} \dots r^{M}$ if and only if the same is true of $\eta\Sic{67}$. Thus we have the theorem:
\begin{Theorem}
A unit $E = 1 + \eta$ is a principal unit for an arbitrary number $G = p^{K} \dots r^{L}$ with no prime divisors other than those of $g$ if and only if its logarithm is divisible by $G$.
\end{Theorem}

From the defining equation for the logarithm
\[
e^{\lg E} = E
\]
and the fundamental property of the exponential function we get the equations
\begin{align*}
                    \lg (EE') &= \lg E + \lg E' \\
\lg \left(\frac{E}{E'}\right) &= \lg E - \lg E'.
\end{align*}

I apply this result to the representation
\[
A = GwE\ (g)
\]
of an arbitrary $g$-adic number, where
\[
E = 1 + \eta = 1 + g_{0}\bar{\eta}
\]
denotes a principal unit modulo~$g_{0}$. We can now, in fact, set
\[
E = e^{\gamma},
\]
and so we have the important theorem:
\begin{Theorem}
Every $g$-adic number~$A$ can be written in one and only one way in the form
\[
A = Gwe^{\gamma}\ (g),
\]
where $G$ is the absolute value, $w$~the root of unity, and $e^{\gamma}$~the principal unit of $A$. Just as we did \aSeite{164} at the top for the $p$-adic numbers, we will call $\gamma$ \so{the logarithm of the principal unit, or the principal logarithm} of $A$.
\end{Theorem}

\Sect{9-5}{\Pg{208}\S~5.}{The elements of algebra in the ring of $g$-adic numbers. The $g$-adic roots of unity.}{§ 5. The elements of algebra in the ring of g-adic numbers. The g-adic roots of unity.}

Finally, I turn to algebraic equations in the domain of the $g$-adic numbers, to carry over to these more general domains the results found \aSeite{145}~ff.\ for a field~$K(p)$.

If
\[
\Tag{(1)}
F(x) = A^{(0)} x^{m} + A^{(1)} x^{m-1} + \dots + A^{(m)} = 0\ (g)
\]
is any equation of the \Ord{$m$}{th} degree, then a $g$-adic number~$x$ is called \so{a root of this equation} if $F(x) = 0\ (g)$.

Now if $x$ is such a root, and we write it in additive or multiplicative normal form, so that
\[
\Tag{(2)}
x = x_{p} + x_{q} + \dots + x_{r} = \frakx_{p} \frakx_{q} \dots \frakx_{r}\ (g)
\]
holds, then, on considering the equation $F(x) = 0$ in turn for the domains of $p$,~$q$,~\dots~$r$, we find
\[
\Tag{(3)}
\begin{aligned}
0 &= F(x) = F(x_{p}) = F(\frakx_{p})\ (p) \\
\DotRow{2} \\
0 &= F(x) = F(x_{r}) = F(\frakx_{r})\ (r),
\end{aligned}
\]
that is, those components are roots of the same equation for the domains of $p$,~$q$,~\dots~$r$. Conversely, if
\[
\Tag{(4)}
\xi_{p},\ \xi_{q},\ \dots\ \xi_{r}
\]
are one $p$-adic, one $q$-adic,~\dots\ and one $r$-adic root of our equation, and if
\[
x = x_{p} + x_{q} + \dots + x_{r} = \frakx_{p} \frakx_{q} \dots \frakx_{r}
\]
is the unique $g$-adic number in additive or multiplicative normal form whose values for the domains of $p$,~$q$,~\dots~$r$ are $\xi_{p}$,~$\xi_{q}$,~\dots~$\xi_{r}$, respectively, then
\[
F(x) = 0\ (g),
\]
holds, since the same equation holds for the domains of $p$,~$q$,~\dots~$r$. We thus have the following important theorem, which reduces the solution \Pg{209} of an arbitrary equation in the domain of the $g$-adic numbers to solving that equation completely in the domains of the fields $K(p)$,~\dots~$K(r)$:
\begin{Theorem}
An equation
\[
F(x) = 0\ (g)
\]
has at least one $g$-adic root if and only if the same equation has at least one root in each of the fields $K(p)$,~$K(q)$,~\dots~$K(r)$. Further, if $m_{p}$,~$m_{q}$,~\dots~$m_{r}$ are the numbers of distinct roots of this equation in those fields, then the same equation has exactly $m_{p}·m_{q} \dots m_{r}$ distinct $g$-adic roots.
\end{Theorem}

I apply this result to the question of how many $g$-adic numbers are roots of unity, and which ones they are. Now the solutions of the equation
\[
\Tag{(5)}
x^{m} = 1\ (g)
\]
for the domain of $g$ are put together in the way described above from the roots of the same equation for the domains of $p$,~$q$,~\dots~$r$, that is, from the roots of the equations
\[
\Tag{(5^{a})}
x^{m} = 1\ (p),\quad
x^{m} = 1\ (q),\ \dots\quad
x^{m} = 1\ (r);
\]
and the number of distinct roots of equation~\Eq{(5)} is equal to the product of the corresponding numbers for equations~\Eq{(5^{a})}. Thus a number~$w$ is a $g$-adic root of unity if and only if its values for the domains of $p$,~$q$,~\dots~$r$ are roots of unity for those domains. So if
\[
\Tag{(6)}
w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r}\ (g)
\]
is the multiplicative decomposition of~$w$, then $\bar{w}_{p}$ must equal one of the $p - 1$ or $2$ (for $p = 2$) $p$-adic roots of unity for the domain of $p$, and so on. Hence the number of all distinct $g$-adic roots of unity is
\[
(p - 1)(q - 1) \dots (r - 1) \quad\text{or}\quad 2(q - 1) \dots (r - 1),
\]
depending on whether $g$ is odd or contains the prime factor~$2$. So in both cases that number is~$\phi(g_{0})$ if, as \aSeite{198}~\Eq{(6)}, \Pg{210} $g_{0} = pq \dots r$ or, in the other case, $4q \dots r$ denotes the reduced base number associated with~$g$. Thus there really are only these $\phi(g_{0})$\; $g$-adic roots of unity $w = \bar{w}_{p} \bar{w}_{q} \dots \bar{w}_{r}$, which we already met \aSeite{198}, and each belongs to the exponent
\[
d = [d_{p}, d_{q}, \dots d_{r}]
\]
if $d_{p}$,~$d_{q}$,~\dots~$d_{r}$ are the exponents to which $w$ belongs for the domains $K(p)$,~$K(q)$,~\dots~$K(r)$. Since $d_{p}$ is a divisor of $p - 1$ or of~$2$, depending on whether $p$ is odd or $p = 2$, and the same holds for $d_{q}$,~\dots~$d_{r}$, all $g$-adic roots of unity satisfy the equation
\[
\Tag{(7)}
x^{\mu} = 1\ (g),
\]
where in the two cases distinguished above
\[
\Tag{(7^{a})}
\mu = [p - 1, q - 1, \dots r - 1] \quad\text{or}\quad [2, q - 1, \dots r - 1].
\]
And among the roots of unity that belong to this highest exponent itself are all those whose values for the domains of $p$,~$q$,~\dots~$r$ are \emph{primitive} roots of unity.

Each of the $\phi(g_{0})$ distinct $g$-adic roots of unity can therefore be written as a $g_{0}$-adic number
\[
\Tag{(8)}
w^{(r)} = r + r_{1} g_{0} + r_{2} g_{0}^{2} + \dots
  = r\MathOrd{,}r_{1}\,r_{2}\,\dots\ (g_{0}),
\]
and is then congruent to one of the $\phi(g_{0})$ units~$r$ modulo~$g_{0}$ and uniquely determined by this initial term $r$. This follows at once from the fact that the same holds, by \Seite{154}~\Eq{(4)}, for its components $\bar{w}_{p}$,~$\bar{w}_{q}$,~\dots~$\bar{w}_{r}$ and the moduli $p$,~$q$,~\dots~$r$. It follows that a $g$-adic root of unity~$w$ can be congruent to~$r$ modulo~$g_{0}$ if and only if it is equal to $w^{(r)}$.

To represent the $g$-adic roots of unity just as simply as we did \aSeite{156}, at the bottom, in the field of the $p$-adic numbers, I now denote by $w_{p}$~a $g$-adic root of unity whose value for the domain of $p$ is a $p$-adic root of unity, \emph{primitive and fixed once and for all}, while its value for the domains of $q$,~\dots~$r$ is one. If $w_{q}$,~\dots~$w_{r}$ have the corresponding \Pg{211} meaning for the fields $K(q)$,~\dots~$K(r)$, then all and only the $g$-adic roots of unity are represented uniquely in the form
\[
\Tag{(9)}
w = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}
\]
when, for example, $\beta_{p}$ runs through a complete residue system modulo~$p - 1$ or modulo~$2$, as appropriate, and the corresponding condition holds for the other exponents.

Here too I will call the system of exponents
\[
\Tag{(10)}
(\beta) = (\beta_{p}, \beta_{q}, \dots \beta_{r}),
\]
that uniquely determines the root of unity~$w$ \so{the index of~$w$}, and express this relation by the equation
\[
\Tag{(11)}
(\beta) = \Ind w.
\]
Two roots of unity represented in this form,
\[
\Tag{(12)}
w  = w_{p}^{\beta_{p}} \dots w_{r}^{\beta_{r}} \quad\text{and}\quad
w' = w_{p}^{\beta'_{p}}\dots w_{r}^{\beta'_{r}},
\]
are equal if and only if their corresponding exponents differ only by integer multiples of the corresponding numbers in
\[
p - 1,\ q - 1,\ \dots\ r - 1 \quad\text{or}\quad 2,\ q - 1,\ \dots\ r - 1.
\]

To calculate with these indices, I will again use the rules given \aSeite{201} at the top, so that
\[
\Tag{(13)}
\begin{aligned}
      (\beta) ± (\beta') &= (\beta_{p} ± \beta'_{p}, \dots \beta_{r} ± \beta'_{r}\Sic{68}) \\
         (\beta)(\beta') &= (\beta_{p}\beta'_{p}, \dots \beta_{r}\beta'_{r}) \\
\frac{(\beta)}{(\beta')} &= \left(\frac{\beta_{p}}{\beta'_{p}}, \dots \frac{\beta_{r}}{\beta'_{r}}\right)
\end{aligned}
\]
is to hold. I call two indices $(\beta)$~and~$(\beta')$ \so{equal} if the corresponding roots of unity~\Eq{(12)} are equal, that is, if
\[
\Tag{(14)}
\begin{aligned}
(\beta') &= (\beta_{p} + k_{p}(p - 1), \dots \beta_{r} + k_{r}(r - 1)) \\
         &= (\beta) + (k) (P),
\end{aligned}
\]
where $(k) = (k_{p}, k_{q}, \dots k_{r})$ denotes an arbitrary system of integers and \Pg{212}
\[
\Tag{(15)}
P = (p - 1, q - 1, \dots r - 1), \quad\text{or}\quad (2, q - 1, \dots r - 1),
\]
depending on whether the base number~$g$ is odd or even. This index~$P$ will be called \so{the period of the indices~$(\beta)$}. Then the equation just proved says
\begin{Theorem}[\noindent]
that two roots of unity $w$~and~$w'$ are equal if and only if their indices are equal, that is, if they differ by an integer multiple~$(k)$ of the period~$(P)$, or, more briefly, if their indices are congruent modulo~$(P)$.
\end{Theorem}

Under this definition of congruence of two indices, the congruence
\[
(\beta') \equiv (\beta)\ (\mod.~(P))
\]
means that the ordinary congruences
\[
\beta'_{p} \equiv \beta_{p}\ (\mod.~(p - 1)),\ \dots\quad
\beta'_{r} \equiv \beta_{r}\ (\mod.~(r - 1)),
\]
hold. Here, as always in what follows, for $p = 2$\; we must replace $p - 1$~by $2$. If
\[
w  = w_{p}^{\beta_{p}} \dots w_{r}^{\beta_{r}},\quad
w' = w_{p}^{\beta'_{p}}\dots w_{r}^{\beta'_{r}}
\]
are any two roots of unity, then the content of the two equations
\[
ww' = w_{p}^{\beta_{p}+\beta'_{p}} \dots w_{r}^{\beta_{r}+\beta'_{r}},\quad
\frac{w}{w'} = w_{p}^{\beta_{p}-\beta'_{p}} \dots w_{r}^{\beta_{r}-\beta'_{r}}
\]
can be expressed by the index equations
\[
\Tag{(16)}
\begin{aligned}
\Ind (ww') &= \Ind w + \Ind w' \\
\Ind \left(\frac{w}{w'}\right) &= \Ind w - \Ind w'.
\end{aligned}
\]

If, from each element $\beta_{p}$,~\dots~$\beta_{r}$ of an index system $(\beta) = (\beta_{p}, \dots \beta_{r})$, we factor out its greatest common divisor with the corresponding element $p - 1$,~\dots~$r - 1$ of the period~$(P)$, so that
\[
\Tag{(17)}
\beta_{p} = \delta_{p}·\beta_{p}^{(0)},\ \dots\quad
\beta_{r} = \delta_{r}·\beta_{r}^{(0)},
\]
then every index can be written in the form \Pg{213}
\[
\Tag{(17^{a})}
(\beta) = (\delta)(\beta^{(0)}),
\]
where the system $(\delta) = (\delta_{p}, \dots \delta_{r})$ is a divisor of the period~$(P)$. I will call the system~$(\delta)$ \so{the divisor of the index system~$(\beta)$} and the complementary index system~$(\delta')$ for which
\[
\Tag{(18)}
(\delta)(\delta') = (\delta_{p} \delta'_{p}, \dots \delta_{r} \delta'_{r}) = (P)
\]
\so{the complementary divisor of that index system}. Then in~\Eq{(17^{a})} the system~$(\beta^{(0)})$ is plainly relatively prime to the system~$(\delta')$ complementary to $(\delta)$, in the sense that its corresponding elements $\beta_{p}^{(0)}$,~\dots~$\beta_{r}^{(0)}$ are coprime to $\delta'_{p}$,~\dots~$\delta'_{r}$, respectively.

We can now express the exponent~$d$ to which any $g$-adic root of unity~$w$ belongs very simply in terms of the complementary divisor of its index system. Indeed, $d$ is the least positive exponent for which $w^{d} = 1$, that is, for which
\[
d \Ind w \equiv 0\ (\mod.~(P)).
\]
If we now write $\Ind w$~and~$(P)$ in the form $(\delta)(\beta^{(0)})$ and $(\delta)(\delta')$, the condition above becomes
\[
d(\delta)(\beta^{(0)}) \equiv 0\ (\mod.~(\delta)(\delta')),
\]
or, for the individual elements, the congruence
\[
d\delta_{p}\beta_{p}^{(0)} \equiv 0\ (\mod.~\delta_{p}\delta'_{p}),\ \dots,
\]
that is, the simpler congruences
\[
d \equiv 0\ (\mod.~\delta'_{p}),\quad
d \equiv 0\ (\mod.~\delta'_{q}),\ \dots.
\]
In other words, the index system $(d) = (d, d, \dots d)$ is the smallest system with all its elements equal for which
\[
(d) \equiv 0\ (\mod.~(\delta')),
\]
holds, and hence the smallest such system divisible by the system~$(\delta')$ complementary to $(\delta)$. Thus the exponent
\[
\Tag{(19)}
d = [(\delta')] = [\delta'_{p}, \delta'_{q}, \dots \delta'_{r}]
\]
\Pg{214} is the least common multiple of the elements of the divisor~$(\delta')$ complementary to $(\delta)$.

Now that we have this representation of the $\phi(g_{0})$\; $g$-adic roots of unity, I will also settle the question of what the product of all these numbers is. It follows from the last theorem proved \aSeite{152}, with $m = p - 1$, that the product $w_{1}w_{2} \dots w_{p-1}$ of all the $p$-adic roots of unity is always equal to $-1$, and the same holds for the product $(+1)(-1)$ of the two dyadic roots of unity. I now prove the general theorem:
\begin{Theorem}
The product of all $\phi(g_{0})$\; $g$-adic roots of unity is~$-1$ or~$+1$, depending on whether $g$~is a prime power or contains at least two distinct prime factors.
\end{Theorem}

For if
\[
w = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}
\]
is the representation of all $\phi(g_{0})$\; $g$-adic roots of unity, then among them each factor, say~$w_{p}^{\beta_{p}}$, occurs exactly as often as there are distinct combinations of exponents $(\beta_{q}, \dots \beta_{r})$: that is, exactly $\phi\left(\dfrac{g_{0}}{p}\right)$ or $\phi\left(\dfrac{g_{0}}{4}\right)$ times, depending on whether $p$ is odd or even. So if in the two cases we set $g_{0} = pP$ or $4P$, as appropriate, and likewise for the other prime factors
\[
g_{0} = qQ = \dots = rR,
\]
then the product of all the $g$-adic roots of unity plainly satisfies the equation
\begin{align*}
\prod w &= (\prod_{(\beta_{p})} w_{p}^{\beta_{p}})^{\phi(P)}
           (\prod_{(\beta_{q})} w_{q}^{\beta_{q}})^{\phi(Q)} \dots
           (\prod_{(\beta_{r})} w_{r}^{\beta_{r}})^{\phi(R)}\ (g)\\
        &= (-1)_{p}^{\phi(P)}
           (-1)_{q}^{\phi(Q)} \dots
           (-1)_{r}^{\phi(R)}\ (g),
\end{align*}
where, for example, $(-1)_{p}$ equals~$-1$ for the domain of $p$ but equals $+1$ for the domains of $q$,~\dots~$r$. For indeed the product, for example, of all the $p - 1$ units $w_{p}^{\beta_{p}}$ is~$-1$ for the domain of $p$ by the earlier theorem for that special case. Finally, since each of the exponents $\phi(P)$,~\dots~$\phi(R)$ \Pg{215} is even, by the result in the middle of \Seite{98}, as soon as $P$,~\dots~$R$ are greater than one (the only other case $P = 2$ in which $\phi(P)$ would be odd never occurs here), that product is in fact always~$+1$ as soon as $g_{0}$ contains more than one prime, since the same is true for the domains of all the primes $p$,~$q$,~\dots~$r$ contained in $g$.

\Sect{9-6}{\S~6.}{The logarithms of the $g$-adic numbers.}{§ 6. The logarithms of the g-adic numbers.}

With the exponential representation of the absolute value, the root of unity, and the principal unit of an arbitrary $g$-adic number
\[
A = GwE = (\bar{p}^{\alpha_{p}} \bar{q}^{\alpha_{q}} \dots \bar{r}^{\alpha_{r}})
          (w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}})
          (e^{\gamma_{p}} e^{\gamma_{q}} \dots e^{\gamma_{r}})
\]
now complete, we can define the logarithm of such a number just as simply as we could before for the $p$-adic numbers. Of the three number systems
\[
(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r}),\quad
( \beta) = ( \beta_{p},  \beta_{q}, \dots  \beta_{r}),\quad
(\gamma) = (\gamma_{p}, \gamma_{q}, \dots \gamma_{r}),
\]
I will now call the first, as I said at the top of \Seite{200}, \so{the order number}, the second \so{the index}, and the third \so{the principal logarithm} of the $g$-adic number~$A$. I will now call the new system formed from these three systems,
\[
\tag*{(1)}
\lg A = ((\alpha), (\beta), (\gamma))
  = ((\alpha_{p}, \dots \alpha_{r}),
      (\beta_{p}, \dots  \beta_{r}),
     (\gamma_{p}, \dots \gamma_{r}))\ (g),
\]
\so{the logarithm of~$A$}. Here too, by \so{the sum} and \so{the difference of two logarithms} I will mean the systems
\[
\Tag{(2)}
((\alpha), (\beta), (\gamma)) ± ((\alpha'), (\beta'), (\gamma'))
  = ((\alpha ± \alpha'), (\beta ± \beta'), (\gamma ± \gamma')).
\]

A number~$A$ contains a divisor of zero, say~$O_{p}$, if and only if the corresponding element~$\alpha_{p}$ of its order number equals~$+\infty$, while the associated elements $\beta_{p}$~and~$\gamma_{p}$ of the index and the principal logarithm can be arbitrary. For in the $p$-component $\frakA_{p} = \bar{p}^{\infty} w_{p} E_{p}$\; $w_{p}$~and~$E_{p}$ are then entirely arbitrary. Apart from this case, each number~$A$ has a \emph{uniquely} determined logarithm \Pg{216} $((\alpha), (\beta), (\gamma))$, and conversely each logarithm corresponds to a unique $g$-adic number, \so{its antilogarithm}.

If $A$ and $A'$ are any two $g$-adic numbers, and
\[
((\alpha), (\beta), (\gamma)) = \lg A,\quad
((\alpha'), (\beta'), (\gamma')) = \lg A',
\]
then the logarithms of their product and their quotient, if the quotient exists, satisfy the equations {\small
\begin{align*}
\lg(AA')
  &= ((\alpha + \alpha'), (\beta + \beta'), (\gamma + \gamma'))
   = ((\alpha), (\beta), (\gamma)) + ((\alpha'), (\beta'), (\gamma')) \\
\lg \frac{A}{A'}
  &= ((\alpha - \alpha'), (\beta - \beta'), (\gamma - \gamma'))
   = ((\alpha), (\beta), (\gamma)) - ((\alpha'), (\beta'), (\gamma')),
\end{align*}
}. In other words, the fundamental formulas for calculating with logarithms hold here too:
\[
\Tag{(3)}
\begin{aligned}
       \lg (AA') &= \lg A + \lg A' \\
\lg \frac{A}{A'} &= \lg A - \lg A'.
\end{aligned}
\]
These equations follow at once from the formulas~\Eq{(7^{a})}
\[
AA' = (GG')(ww')(EE'),\quad
\frac{A}{A'} = \frac{G}{G'}·\frac{w}{w'}·\frac{E}{E'},
\]
derived \aSeite{199}.

Division by $A'$ fails only in the case where $A'$ contains certain divisors of zero that do not also occur in the numerator~$A$. Only then does the order number $(\alpha - \alpha')$ in the logarithm of $\dfrac{A}{A'}$ have elements that equal $-\infty$ and so correspond to no $g$-adic number. If, on the other hand, $A$~and~$A'$ both have, say, the divisor of zero~$O_{p}$, then the corresponding element $\alpha_{p} - \alpha'_{p}$ of the order number $(\alpha - \alpha')$ equals $\infty - \infty$, so it can have any integer value. The same holds for the elements $\beta_{p} - \beta'_{p}$ and $\gamma_{p} - \gamma'_{p}$, since for these both the minuend and the subtrahend can be chosen arbitrarily. So we can also see from $\lg \dfrac{A}{A'}$ that in this case the $p$-adic value of $\dfrac{A}{A'}$ can be any $p$-adic number at all.

In what follows I will often replace the system $(\gamma) = (\gamma_{p}, \gamma_{q}, \dots \gamma_{r})$ by the single corresponding number \Pg{217}
\[
\gamma = \gamma_{p} + \gamma_{q} + \dots + \gamma_{r},
\]
so that we then have
\[
\Tag{(1^{a})}
\lg A = ((\alpha), (\beta), \gamma).
\]

Let $(\delta) = (\delta_{p}, \delta_{q}, \dots \delta_{r})$ again be the divisor of the index~$(\beta)$, so that
\[
(\beta) = (\delta)(\beta^{(0)}),
\]
where $(\delta)$~is a divisor of the period $P = (p - 1, \dots r - 1)$ or $= (2, \dots r - 1)$ and $(\beta^{(0)})$ is coprime to the complementary divisor~$(\delta')$ of the period. Likewise, let
\[
\bar{g} = \bar{p}^{\bar{k}} \bar{q}^{\bar{l}} \dots \bar{r}^{\bar{m}} = |\gamma|
\]
be the absolute value of the principal logarithm~$\gamma$, so that
\[
\gamma = \bar{g}·\gamma_{0},
\]
where $\gamma_{0}$~is a $g$-adic unit and certainly $\bar{g} \lesssim g_{0}$. Thus we can represent the logarithm of a $g$-adic number in just the same form as that of a $p$-adic number:
\[
\lg A = ((\alpha), (\delta)(\beta^{(0)}), \bar{g}\gamma_{0}).
\]
Here too I will call the system~$(\delta)$ \so{the index divisor} and the number~$\bar{g}$ \so{the divisor of the principal logarithm of~$A$}.

\Sect{9-7}{\S~7.}{Investigation of the numbers for an arbitrary composite modulus~$g$.}{§ 7. Investigation of the numbers for an arbitrary composite modulus g.}

I apply the results of the preceding section to a closer study of the numbers~$A$ with an arbitrary composite number
\[
g = p^{k} q^{l} \dots r^{m}
\]
as modulus. Here too, as \aSeite{168} in the middle of the page, I can assume from the start that the number to be \Pg{218} studied is a unit and hence that its order number $(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ is zero.

Every $g$-adic unit can now be represented uniquely in the form
\[
E = we^{\gamma} = w_{d} e^{\bar{g}\gamma_{0}},
\]
where
\[
w = w_{d} = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}
\]
denotes a root of unity that we suppose belongs to the exponent~$d$, so that $w_{d}^{d}$ is the least power of $w_{d}$ with positive exponent that equals~$1$. Further, let
\[
\bar{g} = p^{\bar{k}} q^{\bar{l}} \dots r^{\bar{m}}
\]
denote the divisor of the principal logarithm of $E$, which must always be a multiple of $g_{0}$.

I now examine all these units modulo~$g$ and, for simplicity, also take $g$ to be a multiple of the reduced base number~$g_{0}$, that is, I assume that if the modulus~$g$ happens to be even, it is divisible by at least $4$. The corresponding results for a modulus $g = 2q^{l} \dots r^{m}$ can easily be stated separately.
\begin{Theorem}
A unit $E = we^{\gamma}$ is congruent to~$1$ modulo~$g$, that is, is a principal unit modulo~$g$, if and only if its root of unity~$w$ equals one and its principal logarithm~$\gamma$ is divisible by $g$.
\end{Theorem}

Indeed, if we consider the congruence
\[
E = we^{\gamma} \equiv 1\ (\mod.~g)
\]
first modulo~$g_{0}$ and note that $e^{\gamma} \equiv 1$ for this modulus, we find that $w \equiv 1\ (\mod.~g_{0})$ is necessary, and by the bottom of \Seite{210} this condition is satisfied only if $w = 1$. But by the top of \Seite{207}, the remaining congruence
\[
e^{\gamma} \equiv 1\ (\mod.~g)
\]
is satisfied only if $\gamma$ is divisible by $g$. And that proves our claim. \Pg{219}

So two units
\[
E = we^{\gamma} \quad
E' = w'e^{\gamma'}
\]
are congruent modulo~$g$ if and only if
\[
w = w' \quad\text{and}\quad \gamma \equiv \gamma'\ (\mod.~g)
\]
holds, that is, if their roots of unity are equal and their principal logarithms are congruent modulo~$g$; for only then is their quotient
\[
\frac{E}{E'} = \frac{w}{w'}\, e^{\gamma-\gamma'}
\]
congruent to~$1$ modulo~$g$. Thus the form
\[
E = w^{(r)} e^{g_{0}s}
\]
gives all the units incongruent modulo~$g$ when $w$ runs through all $\phi(g_{0})$ roots of unity and $s$ runs through all $\dfrac{g}{g_{0}}$ numbers $0$,~$1$,~\dots~$\left(\dfrac{g}{g_{0}} - 1\right)$. So the number of all these incongruent units is $\dfrac{g}{g_{0}} \phi(g_{0})$, that is, $\phi(g)$, as a simple calculation shows.

Each of the $\phi(g)$ units incongruent modulo~$g$,
\[
E = w_{d} e^{\bar{g} \gamma_{0}},
\]
now belongs for this modulus to an exponent~$\delta$, namely the least positive number for which
\[
E^{\delta} = w_{d}^{\delta} e^{\bar{g} \delta \gamma_{0}} \equiv 1\ (\mod.~g)
\]
holds. So $\delta$ is the least positive number that is, first, itself divisible by $d$ and, second, makes $\bar{g}\delta$ divisible by $g$, that is,
\[
\Tag{(1)}
\delta = \left[d, \frac{g}{\,\bar{g}\,}\right].
\]
We get the greatest exponent~$\bar{\delta}$ to which any unit $E = we^{\gamma}$ can belong modulo~$g$ by choosing for $w$~a primitive root~$w_{\mu}$ belonging to the highest exponent
\[
\mu = [p - 1, q - 1, \dots r - 1] \quad\text{or}\quad [2, q - 1, \dots r - 1]
\]
\Pg{220} and at the same time taking the divisor~$\bar{g}$ of the principal logarithm as small as possible, that is, equal to $g_{0}$, so that
\[
\Tag{(1^{a})}
\bar{\delta} = \left[\mu, \frac{g}{g_{0}}\right].
\]
For every other exponent $\delta = \left[d, \dfrac{g}{\,\bar{g}\,}\right]$ is a divisor of~$\bar{\delta}$, since, by \Seite{210}~\Eq{(7)}, $d$~is a divisor of $\mu$ and $\dfrac{g}{\,\bar{g}\,}$~is a divisor of $\dfrac{g}{g_{0}}$. Hence the theorem:
\begin{Theorem}
Every unit belongs modulo~$g$ to an exponent~$\delta$, and all these exponents are divisors of the greatest among them, $\bar{\delta}$. Thus every unit satisfies the congruence
\[
\Tag{(2)}
x^{\bar{\delta}} \equiv 1\ (\mod.~g),
\]
modulo~$g$, where $\bar{\delta} = \left[\mu, \dfrac{g}{g_{0}}\right]$; this is the congruence of lowest degree that all $\phi(g)$ units modulo~$g$ satisfy.
\end{Theorem}

The simplest way to represent the units incongruent modulo $g = p^{k} q^{l} \dots r^{m}$, whether additively or multiplicatively, without any assumption about $g$, is to use the primitive roots modulo $p^{k}$,~$q^{l}$,~\dots~$r^{m}$ that we brought into the calculation \aSeite{173}. Every unit~$E$ could be represented uniquely as the sum or product of its components for the domains of $p$,~$q$,~\dots~$r$ in one of the forms
\[
\Tag{(3)}
E = E_{p} + E_{q} + \dots + E_{r}\ (g) \quad
E = \frakE_{p} \frakE_{q} \dots \frakE_{r}\ (g),
\]
where, for example, $E_{p}$~and~$\frakE_{p}$ were the uniquely determined $g$-adic numbers equal to~$E$ for the domain of $p$, but equal to zero or one, respectively, for the domains of $q$,~\dots~$r$. Now if we treat these equations as congruences modulo~$g$, we get the congruences
\[
E \equiv E_{p}^{(0)} + E_{q}^{(0)} + \dots + E_{r}^{(0)}\ (\mod.~g),\quad
E \equiv \frakE_{p}^{(0)} \frakE_{q}^{(0)} \dots \frakE_{r}^{(0)}\ (\mod.~g),
\]
where, for example, the rational integers $E_{p}^{(0)}$ and $\frakE_{p}^{(0)}$ are the initial terms of $E_{p}$ and $\frakE_{p}$, congruent to~$E$ modulo~$p^{k}$, but congruent to zero and one, respectively, modulo $q^{l}$,~\dots~$r^{m}$. Now let $c_{p}$ and $\frakc_{p}$ each be a rational number that is a primitive root modulo the \Pg{221} prime power~$p^{k}$, which we assume to be odd, but is congruent to~$0$ and to one, respectively, modulo $q^{l}$,~\dots~$r^{m}$; and let $c_{q}$ and $\frakc_{q}$,~\dots~$c_{r}$ and $\frakc_{r}$ have the corresponding meaning for the odd prime powers $q^{l}$,~\dots~$r^{m}$. Then if $g = p^{k} \dots r^{m}$ is odd, we have the following two representations, additive and multiplicative, of all $\phi(g)$ units incongruent modulo~$g$:
\[
\Tag{(4)}
\begin{aligned}
E \equiv c_{p}^{b_{p}} + c_{q}^{b_{q}} + \dots + c_{r}^{b_{r}}
  \equiv \frakc_{p}^{b_{p}} \frakc_{q}^{b_{q}} \dots \frakc_{r}^{b_{r}}\ (\mod.~g)& \\
\begin{Conditions}
(b_{p} = 0, 1, \dots \phi(p^{k}) - 1;\ \dots)
\end{Conditions}.&
\end{aligned}
\]

If, on the other hand, $g = 2^{k} q^{l} \dots r^{m}$ is even, recall that we were able to represent all $\phi(2^{k}) = 2^{k-1}$ dyadic units incongruent modulo~$2^{k}$ uniquely in the form
\[
(-1)^{\alpha} 5^{\beta}\quad
\begin{Conditions}
\left(
\begin{aligned}
\alpha &= 0, 1 \\
\beta  &= 0, 1, \dots \phi(2^{k-1}) - 1
\end{aligned}
\right)\end{Conditions}.
\]
If here, then, we denote by $(\bar{-1})$~and~$\bar{5}$, or by $(\ubar{-1})$~and~$\ubar{5}$, in each case two rational numbers that are congruent to $-1$~and~5 modulo~$2^{k}$, but are congruent to~$0$~or~$1$, respectively, modulo $q^{l}$,~\dots~$r^{m}$, we get the representation
\[
E \equiv (\bar{-1})^{\alpha} \bar{5}^{\beta} + c_{q}^{b_{q}} + \dots + c_{r}^{b_{r}}
  \equiv (\ubar{-1})^{\alpha} \ubar{5}^{\beta} \frakc_{q}^{b_{q}} \dots \frakc_{r}^{b_{r}}\ (\mod.~g).
\]
Here we should note that if $p^{k} =2 ^{1}$, we must set $\alpha = \beta = 0$, while for $p^{k} = 2^{2}$ we must set $\alpha = 0$,~$1$, but $\beta = 0$.

In what follows we will always start from representation~\Eq{(4)} of the units modulo~$g$, bearing in mind that if $p$ happens to be even, we must replace the power~$c_{p}^{b_{p}}$ by the product of powers $(\bar{-1})^{\alpha} \bar{5}^{\beta}$, and hence the exponent~$b_{p}$ by the system of exponents $(\alpha, \beta)$. I now call the system of exponents $(b_{p}, b_{q}, \dots b_{r})$ that then uniquely determines each of the $\phi(g)$ units~$E$ incongruent modulo~$g$ \so{the index of~$E$ modulo~$g$}, and set
\[
\Ind E = (b_{p}, b_{q}, \dots b_{r})\ (\mod.~g),
\]
where the individual exponents $b_{p}$,~\dots~$b_{r}$ are taken only modulo $\phi(p^{k})$,~\dots~$\phi(r^{m})$, respectively. In other words, as before \aSeite{211} at the bottom, we consider two indices $(b_{p}, \dots b_{r})$ and $(b'_{p}, \dots b'_{r})$ equal if their corresponding elements $b_{p}$~and~$b'_{p}$ are congruent modulo $\phi(p^{k})\Sic{70}$,~\dots\ and $b_{r}$~and~$b'_{r}$ are congruent modulo $\phi(r^{m})$. \Pg{222}

In particular, then,
\[
\Ind 1 = (0, 0, \dots 0),
\]
and we again have the equations
\begin{align*}
\Ind (EE') &= \Ind E + \Ind E' \\
\Ind \left(\frac{E}{E'}\right) &= \Ind E - \Ind E',
\end{align*}
if the sum and the difference of two indices are again defined as \aSeite{211}~\Eq{(13)}.

If $E$ belongs to the exponent~$\delta$ modulo~$g$, then $\delta$ is the least positive number for which $E^{\delta} \equiv 1\ (\mod.~g)$, and hence for which
\[
\Ind (E^{\delta}) = (\delta b_{p}, \delta b_{q}, \dots \delta b_{r}) = (0, 0, \dots 0),
\]
that is, for which, if $g$ is odd,
\[
\delta b_{p} \equiv 0\ (\mod.~\phi(p^{k})),\ \dots\quad
\delta b_{r} \equiv 0\ (\mod.~\phi(r^{m})),
\]
but if $g$ is even,
\[
\delta\alpha \equiv 0\ (\mod.~2),\quad
\delta\beta  \equiv 0\ (\mod.~2^{k-2}),\ \dots\quad
\delta b_{r} \equiv 0\Sic{71}\ (\mod.~\phi(r^{m})).
\]
We get the largest value $\bar{\delta}$ of $\delta$ by taking all the exponents $b_{p}$,~\dots~$b_{r}$ to be relatively prime to $\phi(p^{k})$,~\dots~$\phi(r^{m})$, respectively, as when, for example, we take them all to be~$1$. So in the four cases we have distinguished,
\[
g = p^{k} q^{l} \dots r^{m},\quad
2^{k} q^{l} \dots r^{m},\quad
2^{2} q^{l} \dots r^{m},\quad
2q^{l} \dots r^{m},
\]
the units
\[
\Tag{(5)}
\bar{E} = \frakc_{p} \frakc_{q} \dots \frakc_{r},\quad
(\ubar{-1}) \ubar{5} \frakc_{q} \dots \frakc_{r},\quad
(\ubar{-1}) \frakc_{q} \dots \frakc_{r},\quad
\frakc_{q} \dots \frakc_{r},
\]
for example, belong modulo~$g$ to the highest exponent~$\bar{\delta}$, where $\bar{\delta}$ is plainly the least common multiple of the exponents to which the components of~$\bar{E}$ in~\Eq{(5)} belong. Thus in the four cases we have distinguished,
\[
\Tag{(6)}
\begin{alignedat}{2}
\bar{\delta} &=  &[\phi(p^{k}), \phi(q^{l}), \dots \phi(r^{m})]& \\
             &={}&[2, 2^{k-2}, \phi(q^{l}), \dots \phi(r^{m})]& \\
             &=  &[2, \phi(q^{l}), \dots \phi(r^{m})]&          \\
             &=  &[\phi(q^{l}), \dots \phi(r^{m})]&.
\end{alignedat}
\]
\Pg{223} It follows first that this highest exponent~$\bar{\delta}$ is a divisor of $\phi(g)$, for in each of the four cases just distinguished the product of the numbers in square brackets is exactly $\phi(g)$, and that product is of course always divisible by their least common multiple.

Now the least common multiple~$\bar{\delta}$ of the numbers in square brackets is \emph{equal} to their product~$\phi(g)$ only if all those numbers are pairwise relatively prime. Only in this case, then, are the $\phi(g)$ powers
\[
1,\ \bar{E},\ \bar{E}^{2},\ \dots\ \bar{E}^{\phi(g)-1}
\]
incongruent modulo~$g$; so for these moduli~$g$ alone can all the units modulo~$g$ be represented as powers of a single primitive unit. As we proved earlier, this is certainly the case for $g = 2$, $4$, or~$p^{k}$, where $p$ denotes any odd prime. Now if, in the first of the four cases distinguished in~\Eq{(6)}, $g$ contains even two odd prime factors $p$~and~$q$, then $\phi(p^{k}) = (p - 1) p^{k-1}$ and $\phi(q^{l}) = (q - 1) q^{l-1}$ are certainly not relatively prime, since both are divisible by $2$. In the second case, since $k \geqq 3$, the first two entries $2$~and~$2^{k-2}$ have the common divisor~$2$; the same is true in the third case of $2$~and~$\phi(q^{l})$. So here the condition for such a primitive root to exist is met only if $g = 2^{2}$. Similarly, in the fourth case $g = 2q^{l} \dots r^{m}$, the condition is met if and only if $g$ contains, besides $2$, either no odd prime factor or just one. So we now have the general theorem:
\begin{Theorem}
All the incongruent units modulo $g$ can be represented for this modulus as powers of a primitive unit if and only if
\[
g = 2,\ 4,\ p^{k} \quad\text{or}\quad 2p^{k},
\]
where $p$ denotes an odd prime.
\end{Theorem}

\Sect{9-8}{\S~8.}{Wilson's theorem for an arbitrary modulus~$g$. --- The solution of the general linear congruence modulo~$g$.}{§ 8. Wilson's theorem for an arbitrary modulus g. — The solution of the general linear congruence modulo g.}

As a first application I will now prove Wilson's theorem for an arbitrary composite number \Pg{224}
\[
g = p^{k} q^{l} \dots r^{m} \quad\text{or}\quad
g = 2^{k} q^{l} \dots r^{m}.
\]
I may assume that $g$ contains at least two distinct prime factors, $p$,~$q$ in the first case and $2$,~$q$ in the second, since the case of a single prime power has already been dealt with in full. Wilson's theorem can then be stated as follows:
\begin{Theorem}
The product of all $\phi(g)$ incongruent units modulo~$g$ is always congruent to~$+1$ modulo~$g$; it is congruent to~$-1$ only when $g = 2q^{l}$ is twice an odd prime power.
\end{Theorem}

If we write each of the incongruent units modulo~$g$ in multiplicative normal form,
\[
E = \frakE_{p} \frakE_{q} \dots \frakE_{r},
\]
then, for example, the values of $\frakE_{p}$ modulo~$p^{k}$ run through a complete system of incongruent units, and so on. If we now form the product over all $\phi(g)$ incongruent units~$E$, each component~$\frakE_{p}$ occurs as many times as there are products of $\frakE_{q}\Sic{73}$,~\dots~$\frakE_{r}\Sic{74}$ incongruent modulo $P = q^{l} \dots r^{m}$, that is, each $\frakE_{p}\Sic{75}$ occurs exactly $\phi(P)$ times in that product. This gives the following representation of the product of all the units~$E$:
\[
\prod E = (\prod \frakE_{p})^{\phi(P)}·(\prod \frakE_{q})^{\phi(Q)} \dots (\prod \frakE_{r})^{\phi(R)},
\]
where $P$,~$Q$,~\dots~$R$ are again the factors of $g$ complementary to $p^{k}$,~$q^{l}$,~\dots~$r^{m}$. Now by the theorem proved \aSeite{181}~ff., each of the partial products $\prod\frakE_{p}$,~\dots\ on the right is congruent to~$-1$ modulo $p^{k}$,~\dots, and by the result in the middle of \Seite{98}, every exponent, for example~$\phi(P)$, is even except when $P = 2$, that is, when $g = 2q^{l}$; and since here $\prod \frakE_{q} \equiv -1$, this does indeed prove the theorem stated above. To sum up, then, we can state the general Wilson's theorem in the following form:
\begin{Theorem}
The product of all $\phi(g)$ incongruent units modulo~$g$ is always congruent to~$±1$ modulo~$g$. It is congruent to~$-1$ only in the cases
\[
g = 4,\ p^{k},\ 2p^{k},
\]
and to~$+1$ in all other cases.
\end{Theorem}

\Pg{225} I would like to indicate only briefly how the direct proof of Wilson's theorem given \aSeite{181} for a prime power~$p^{k}$ extends to an arbitrary composite modulus, so as to prove an interesting theorem that generalizes the one \aSeite{183}. Let us again suppose the $\phi(g)$ incongruent units modulo~$g$ given in the form
\[
E_{rs} = w_{r} e^{g_{0}s},
\]
where $w_{r}$ is to be the uniquely determined root of unity congruent to~$r$ modulo~$g_{0}$. Then for a fixed $r$ the units~$E_{rs}$ for $s = 0$, $1$,~\dots~$\left(\dfrac{g}{g_{0}} - 1\right)$ are all and only the incongruent units modulo~$g$ that are congruent to~$r$ modulo~$g_{0}$, and hence lie in the arithmetic progression $r + g_{0}h$. So the product of these $\dfrac{g}{g_{0}}$ units is
\[
\Tag{(1)}
\prod_{s=0}^{\efrac{g}{g_{0}}-1}E_{rs}
  = w_{r}^{\efrac{g}{g_{0}}} e^{g_{0}\left(1+2+\dots+\left(\efrac{g}{g_{0}}-1\right)\right)}
  = w_{r}^{\efrac{g}{g_{0}}} e^{g·\efrac{1}{2}\left(\efrac{g}{g_{0}}-1\right)}.
\]
Now if $\dfrac{g}{g_{0}}$ is odd, so that no power of two greater than $4$ divides g, then $\dfrac{1}{2} \left(\dfrac{g}{g_{0}} - 1\right)$ is an integer, and so the exponential factor is congruent to~$1$ modulo~$g$. But if $\dfrac{g}{g_{0}}$ is even, so that $g$ is divisible by at least the power $8$ of two, then the exponent of $e$ is divisible only by $\dfrac{g}{2}$, and so the exponential factor is congruent to~$1$ only modulo~$\dfrac{g}{2}$. This gives the theorem:
\begin{Theorem}
The product of all the incongruent units modulo~$g$ in an arithmetic progression of the form $r + g_{0}h$ is always congruent to the $\left(\dfrac{g}{g_{0}}\right)$-th power of the corresponding root of unity~$w_{r}$ for the modulus~$g$ or the modulus~$\dfrac{g}{2}$, according as $g$ is divisible by no power of two greater than $4$ or by $8$ or a higher power of two.
\end{Theorem}

If we also multiply \Eq{(1)} over all $\phi(g_{0})$ values of~$r$, we recover Wilson's theorem. \Pg{226}

To conclude these investigations, let us now reduce the problem of solving the general linear integral congruence with an arbitrary composite number $g = p^{k} q^{l} \dots r^{m}$ as modulus to the case already treated \aSeite{183}, in which the modulus is a prime power. The following simple theorem holds here, as we will now prove:
\begin{Theorem}
The congruence in integers
\[
\Tag{(2)}
AX \equiv A'\ (\mod.~g)
\]
has an integer solution if and only if $A'$ is also divisible by the greatest common divisor
\[
\Tag{(3)}
d = (A, g) = p^{k_{0}} q^{l_{0}} \dots r^{m_{0}}
\]
of $A$~and~$g$, and in that case the number of all its integer solutions incongruent modulo~$g$ is exactly~$d$.
\end{Theorem}

For if we write the numbers $A$,~$A'$ and~$X$ modulo~$g$ in multiplicative normal form, the given congruence becomes
\[
(\frakA_{p} X_{p}) (\frakA_{q} X_{q}) \dots (\frakA_{r} X_{r})
  \equiv \frakA'_{p} \frakA'_{q} \dots \frakA'_{r}\ (\mod.~g),
\]
which holds if and only if each of the congruences
\[
\Tag{(4)}
\frakA_{p} X_{p} \equiv \frakA'_{p}\ (\mod.~p^{k}),\ \dots\quad
\frakA_{r} X_{r} \equiv \frakA'_{r}\ (\mod.~r^{m})
\]
holds on its own; and each system of solutions to these congruences gives a uniquely determined solution of the given congruence. Now, as I proved in the place cited, the first of the congruences~\Eq{(4)}, for example, has an integer solution if and only if $\frakA'_{p}$ is divisible by the greatest common divisor given by $(\frakA_{p}, p^{k}) = d_{p}$, and then the number of all incongruent solutions is $d_{p}$. The corresponding statement holds for the other congruences in~\Eq{(4)}. Further, it is clear that
\[
(\frakA_{p}, p^{k}) = (A, p^{k}) = p^{k_{0}},
\]
where $p^{k_{0}}$ denotes the power of $p$ contained in $d = (A, g) = (A, p^{k} q^{l} \dots r^{m})$, and so on. So the congruence~\Eq{(2)} has any \Pg{227} integer solution at all only if $\frakA'_{p}$ is divisible by~$p^{k_{0}}$, $\frakA'_{q}$ by $q^{l_{0}}$,~\dots\ and $\frakA'_{r}$ by~$r^{m_{0}}$, that is, only if $A'$ is divisible by~$d$. If it is, the number of all systems of solutions $X_{p}$,~\dots~$X_{r}$ in~\Eq{(4)} incongruent modulo $p^{k}$,~$q^{l}$,~\dots~$r^{m}$ is $p^{k_{0}} q^{l_{0}} \dots r^{m_{0}} = d$, and so the congruence~\Eq{(2)} does indeed have exactly $d$ incongruent solutions. This completes the proof of our claim.

\setcounter{footnote}{0}\PaperStart{12}{Chapter Ten. The solution of pure equations and pure congruences. Quadratic equations and congruences.}
\PartTitle{\Pg{228}Chapter Ten.}{The solution of pure equations and pure congruences. Quadratic equations and congruences.}
\Sect{10-1}{\S~1.}{The solution of pure equations in the ring of $g$-adic numbers.}{§ 1. The solution of pure equations in the ring of g-adic numbers.}

I now turn to the question of when an arbitrary pure equation
\[
\Tag{(1)}
x^{\mu} = A\ (g)
\]
has roots in the domain of $g$-adic numbers and, if it does, how many roots it has. We begin by assuming that $A$ contains no divisor of zero.

The second question can now, to begin with, be answered completely and very easily. For if equation~\Eq{(1)} has even \emph{one} solution~$x_{0}$, so that
\[
\Tag{(1^{a})}
x_{0}^{\mu} = A\ (g),
\]
and if $x$ is any other solution of the same equation, then neither of them contains a divisor of zero either, and for their quotient $\left(\dfrac{x}{x_{0}}\right) = w$ we get from \Eq{(1)}~and~\Eq{(1^{a})} the equation
\[
\Tag{(1^{b})}
\left(\frac{x}{x_{0}}\right)^{\mu} = w^{\mu} = 1\ (g).
\]
So every solution of our equation is related to any one of them by an equation
\[
\Tag{(1^{c})}
x = x_{0} w\ (g)
\]
\Pg{229} in which $w$ is a \Ord{$\mu$}{-th} root of unity, and conversely every such number~\Eq{(1^{c})} really is a solution of~\Eq{(1)}.

So all we have to do is find how many \Ord{$\mu$}{-th} roots of unity
\[
\Tag{(2)}
w = w_{p}^{\beta_{p}} w_{q}^{\beta_{q}} \dots w_{r}^{\beta_{r}}\ (g)
\]
there are in the ring~$R(g)$. Such a number satisfies the equation $w^{\mu} = 1$ if and only if
\[
\mu \Ind w = \mu(\beta_{p}, \beta_{q}, \dots \beta_{r}) = 0,
\]
that is, if and only if
\[
\Tag{(2^{a})}
(\mu)(\beta) \equiv 0\ (\mod.~(P)),
\]
where $(\mu) = (\mu, \mu, \dots \mu)$ is the index system belonging to $\mu$, and $(P) = (p - 1, \dots r - 1)$ or $(2, \dots r - 1)$ is the period of the index systems. Now if
\[
\Tag{(3)}
(\mu) = (\delta)(\mu^{(0)}),
\]
so that $(\delta)$ is the index divisor of~$(\mu)$ and hence
\[
(\delta) = ((\mu), (P)) = ((\mu, p - 1), (\mu, q - 1), \dots (\mu, r - 1)),
\]
and if $(\delta')$ denotes the complementary divisor of~$(\delta)$, so that $(P) = (\delta) (\delta')$, it follows from~\Eq{(2^{a})} that
\[
(\delta)(\mu^{(0)})(\beta) \equiv 0\ (\mod.~(\delta)(\delta')),
\]
and so, since $(\mu^{(0)})$ is relatively prime to $(\delta')$,
\[
(\beta) \equiv 0\ (\mod.~(\delta')).
\]
That is, we must have
\[
\Tag{(4)}
(\beta) = (\delta')(\beta^{(0)}),
\]
where the system $(\beta^{(0)}) = (\beta_{p}^{(0)}, \beta_{q}^{(0)}, \dots \beta_{r}^{(0)})$ can be chosen quite arbitrarily. Conversely, if the index system~$(\beta)$ is divisible by $(\delta')$, then indeed
\[
(\mu)(\beta) = (\delta)(\delta')(\mu^{(0)})(\beta^{(0)})
\]
is divisible by $(P) = (\delta)(\delta')$, so the number~$w$ in~\Eq{(2)} is a \Ord{$\mu$}{-th} root of unity. So we get all the distinct \Ord{$\mu$}{-th} roots of unity, that is, all those incongruent modulo $(P) = (\delta)(\delta')$, by letting the entries of $(\beta^{(0)})$ in the index system \Pg{230}
\[
(\delta')(\beta^{(0)})
  = (\delta'_{p} \beta^{(0)}_{p}, \dots \delta'_{r} \beta^{(0)}_{r})
\]
run through a complete residue system modulo~$(\delta)$; for then the entries of $(\delta')(\beta^{(0)})$ run through all the indices incongruent modulo $(P) = (\delta') (\delta)$ that are divisible by $(\delta')$. Thus the number of all the distinct \Ord{$\mu$}{-th} roots of unity is
\[
\Tag{(5)}
n((\delta)) = \delta_{p}·\delta_{q} \dots \delta_{r} = \prod (\mu, p - 1),
\]
with $n((\delta))$ denoting here, as it always will in what follows, the product of all the entries of a system~$(\delta)$. We thus have the following theorem:
\begin{Theorem}
The number of all $g$-adic roots of the equation
\[
x^{\mu} = A\ (g)
\]
is either zero or equal to
\[
\Tag{(5)}
n((\mu), (P)) = \prod_{p/g} (\mu, p - 1),
\]
where the product is to be taken over all the distinct prime divisors of $g$. All the roots of this equation are obtained from one of them by multiplying by a \Ord{$\mu$}{-th} root of unity.
\end{Theorem}
Note here that if $g$ contains the prime factor~$2$, then in the first factor of the product~\Eq{(5)} above, $p - 1$ must be replaced by $2$.

I now ask when equation~\Eq{(1)} has a $g$-adic root~$x$ at all. If $(\xi)$ is the order number, $(\eta)$ the index, and $\zeta$ the principal logarithm of~$x$, so that
\[
\lg x = ((\xi), (\eta), \zeta),
\]
then it follows from that equation that we must have
\[
\mu \lg x = (\mu·(\xi), \mu·(\eta), \mu·\zeta) = \lg A.
\]
So if
\[
\lg A = ((\alpha), (\beta), \gamma)
\]
is the logarithm of~$A$, equation~\Eq{(1)} has a solution if and only if we can find systems $(\xi)$ and~$(\eta)$ and a principal logarithm~$\zeta$ that satisfy the three equations \Pg{231}
\[
\Tag{(6)}
\mu·(\xi) = (\alpha),\quad
\mu·(\eta) = (\beta),\quad
\mu·\zeta = \gamma.
\]

The first equation determines the system~$(\xi)$ of $x$ uniquely by the equation
\[
\Tag{(7)}
(\xi) = \left(\frac{\alpha}{\mu}\right),
\]
and it gives a uniquely determined integer system if and only if $\left(\dfrac{\alpha}{\mu}\right)$ is integral,
\begin{Theorem}[\noindent]
that is, if all the exponents in $(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ are divisible by $\mu$.
\end{Theorem}

To solve the third equation~\Eq{(6)} first, let
\[
\mu = g_{\mu}·\epsilon_{\mu},\quad
\gamma = g_{\gamma}·\epsilon_{\gamma},
\]
where
\[
g_{\mu}    = |\mu|    = \bar{p}^{k_{\mu}}    \bar{q}^{l_{\mu}}    \dots \bar{r}^{m_{\mu}},\quad
g_{\gamma} = |\gamma| = \bar{p}^{k_{\gamma}} \bar{q}^{l_{\gamma}} \dots \bar{r}^{m_{\gamma}},
\]
are the absolute values of $\mu$~and~$\gamma$, so that $\epsilon_{\mu}$~and~$\epsilon_{\gamma}$ are $g$-adic units. Solving this third equation then gives
\[
\Tag{(7^{a})}
\zeta = \frac{\gamma}{\mu}
  = \frac{g_{\gamma}}{g_{\mu}}·\frac{\epsilon_{\gamma}}{\epsilon_{\mu}}
  = \frac{g_{\gamma}}{g_{\mu}} \epsilon,
\]
which is a principal logarithm only if the absolute value $\dfrac{g_{\gamma}}{g_{\mu}}$ of $\zeta$ is divisible at least by~$g_{0}$,
\begin{Theorem}[\noindent]
that is, only if $\gamma$ is divisible at least by $|\mu g_{0}|$,
\end{Theorem}
where $g_{0} = pq \dots r$ or $4q \dots r$ again denotes the reduced base number. If that is the case, the principal logarithm $\zeta = \dfrac{\gamma}{\mu}$ is also uniquely determined.

Finally, the second equation~\Eq{(6)} has at least one solution~$(\eta)$ if and only if it satisfies the system equation
\[
(\mu)(\eta) = (\beta)
\]
\Pg{232} or, by the definition of equality of two index systems given \aSeite{211}, if it satisfies the congruence
\[
\Tag{(8)}
(\mu)(\eta) \equiv (\beta)\ (\mod.~(P)),
\]
where $(P) = (p - 1, \dots r - 1)$ or $(2, \dots r - 1)$ again denotes the index period. This congruence for those systems then simply stands for the corresponding ordinary congruences
\[
\mu \eta_{p} \equiv \beta_{p}\ (\mod.~(p - 1)),\ \dots\quad
\mu \eta_{r} \equiv \beta_{r}\ (\mod.~(r - 1)),
\]
which it merely gathers into one.

Let $(\delta)$ again be the divisor of the index system~$(\mu)$ belonging to the exponent~$\mu$, so that
\[
\Tag{(9)}
(\delta) = ((\mu), (P)) = ((\mu, p - 1), (\mu, q - 1), \dots (\mu, r - 1)),
\]
and let $(\delta')$ be the divisor of the period complementary to~$(\delta)$. Then
\[
\Tag{(10)}
(\mu) = (\delta)(\mu^{(0)})\quad (P) = (\delta)(\delta'),
\]
and the system~$(\mu^{(0)})$ is relatively prime to $(\delta')$. If we now write congruence~\Eq{(8)} in the form
\[
(\delta) (\mu^{(0)}) (\eta) \equiv (\beta)\ (\mod.~(\delta)(\delta')),
\]
we see that it can hold only if
\[
(\beta) = (\delta) (\beta^{(0)}),
\]
that is, if this system too is divisible by $(\delta)$. If it is, our congruence reduces to the simpler one
\[
\Tag{(11)}
(\mu^{(0)}) (\eta) \equiv (\beta^{(0)})\ (\mod.~(\delta')),
\]
and since $(\mu^{(0)})$ is a system of units modulo~$(\delta')$, this has the following solution, uniquely determined modulo~$(\delta')$:
\[
\Tag{(11^{a})}
(\eta_{0}) \equiv \left(\frac{\beta^{(0)}}{\mu^{(0)}}\right)\ (\mod.~(\delta')).
\]
This integer system satisfies congruence~\Eq{(11)} and is therefore \emph{one} solution of congruence~\Eq{(8)}\Sic{78}. If $(\eta)$ is any other solution of the same congruence, then from the two congruences
\[
(\mu) (\eta) \equiv (\beta)\quad (\mu) (\eta_{0}) \equiv (\beta)\ (\mod.~(P))
\]
\Pg{233} we get, for the difference
\[
(\bar{\beta}) = (\eta - \eta_{0})
\]
of those two systems, the congruence
\[
\Tag{(12)}
(\mu) (\bar{\beta}) \equiv 0\ (\mod.~(P)).
\]
But this is exactly the congruence~\Eq{(2^{a})} whose complete solution gave us the index systems~$(\bar{\beta})$ of all the \Ord{$\mu$}{-th} roots of unity $w$. So if equation~\Eq{(1)} has a root~$x_{0}$ at all, for which
\[
\Tag{(13)}
\lg x_{0} = ((\xi), (\eta_{0}), \zeta),
\]
then the logarithm of every other solution~$x$ is given by the equation
\begin{align*}
\Tag{(13^{a})}
\lg x
  &= ((\xi), (\eta_{0} + \bar{\beta}), \zeta)
   = ((\xi), (\eta_{0}), \zeta) + ((0), (\bar{\beta}), 0) \\
  &= \lg x_{0} + \lg w = \lg (wx_{0}),
\end{align*}
in which $w$ is again one of the $n((\delta))$ distinct \Ord{$\mu$}{-th} roots of unity. Finally, taking the antilogarithm in this equation gives, just as in~\Eq{(1^{c})},
\[
\Tag{(14)}
x = x_{0}w.
\]
Putting all these results together gives the following theorem, which completely settles the question of the roots of arbitrary pure equations:
\begin{Theorem}
The equation
\[
x^{\mu} = A\ (g)
\]
has a root in the ring of $g$-adic numbers if and only if
\begin{Enum}
\Item{1)} the order number~$(\alpha)$ of $A$ is divisible by~$\mu$,

\Item{2)} its index~$(\beta)$ is divisible by the index divisor~$(\delta)$ of the index~$(\mu)$,

\Item{3)} its principal logarithm~$\gamma$ is divisible by the product $g_{0} |\mu|$.
\end{Enum}
If these three conditions hold, the equation has exactly $n((\delta))$ roots, which differ only by \Ord{$\mu$}{-th} roots of unity as factors.
\end{Theorem}

\Pg{234} The second condition, on the index of $A$, can be put in another simple form by means of the following theorem:
\begin{Theorem}
The index~$(\beta)$ is divisible by the index divisor~$(\delta)$ of the index~$(\mu)$ if and only if, for its complementary divisor~$(\delta')$, the index equation
\[
\Tag{(15)}
(\delta') (\beta) = 0
\]
holds.
\end{Theorem}
Indeed, multiplying the congruence
\[
\Tag{(16)}
(\beta) \equiv 0\ (\mod.~(\delta))
\]
by the system~$(\delta')$ gives
\[
\Tag{(16^{a})}
(\delta') (\beta) \equiv 0\ (\mod.~(P)),
\]
since $(\delta) (\delta') = (P)$, and hence gives equation~\Eq{(15)}. Conversely, if the second congruence~\Eq{(16^{a})} holds, then so does the first,~\Eq{(16)}.

\Sect{10-2}{\S~2.}{The solution of pure equations in the field of $p$-adic numbers.}{§ 2. The solution of pure equations in the field of p-adic numbers.}

I first specialize the most general result we have just reached to the case in which the base number is an \emph{odd} prime. We can then state it in the following theorem:
\begin{Theorem}
The equation
\[
x^{\mu} = A = p^{\alpha} w^{\beta} e^{\gamma}\ (p)
\]
has at least one root in the field of $p$-adic numbers if and only if
\begin{Enum}
\Item{1)} the order number~$\alpha$ is a multiple of $\mu$,

\Item{2)} the index~$\beta$ is divisible by the greatest common divisor~$\delta$ of $\mu$ and $p - 1$, or, what comes to the same thing, $\beta·\dfrac{p - 1}{\delta}$ is divisible by $p - 1$. \Pg{235}

\Item{3)} the principal logarithm~$\gamma$ is divisible at least by $p^{m+1}$, where $p^{m}$ denotes the power of $p$ contained in $\mu$.
\end{Enum}

If these three conditions hold and
\[
x_{0} = p^{\efrac{\alpha}{\mu}}·w^{\efrac{\beta}{\mu}}·e^{\efrac{\gamma}{\mu}}\ (p)
\]
is a root of the equation above, then it has exactly $\delta$ distinct $p$-adic roots, namely
\[
x_{0},\quad
w_{\delta} x_{0},\quad
w_{\delta}^{2} x_{0},\ \dots\quad
w_{\delta}^{\delta-1} x_{0},
\]
where $w_{\delta}$ denotes a primitive \Ord{$\delta$}{-th} root of unity.
\end{Theorem}

For the domain of the dyadic numbers we get the following result:
\begin{Theorem}
The equation
\[
x^{\mu} = 2^{\alpha} (-1)^{\beta} e^{\gamma}\ (2)
\]
has at least one solution in the field of dyadic numbers if and only if
\begin{Enum}
\Item{1)} the order number~$\alpha$ is divisible by $\mu$,

\Item{2)} the index~$\beta$ is divisible by $\delta = (\mu, 2)$, that is, for even $\mu$ we have $\beta = 0$,

\Item{3)} $\gamma$ is divisible at least by $2^{m+2}$, where $m$ again denotes the order number of $\mu$.
\end{Enum}
If these conditions hold, the equation above has one root~$x_{0}$ or two roots~$±x_{0}$, according as $\mu$ is odd or even.
\end{Theorem}
In the particular case $A = 0$, the equation $x^{\mu} = 0\ (p)$ has, in both the cases considered here, only the one root $x = 0\ (p)$, but with multiplicity~$\mu$.

Of course, we can also go the other way and derive the general solution of the equation
\[
\Tag{(1)}
x^{\mu} = A\ (g)
\]
in the ring~$R(g)$ from the theorems just proved for the corresponding fields $K(p)$,~\dots~$K(r)$. For if we apply the general theorems proved \aSeite{209} to the equation~\Eq{(1)} at hand, we get at once the theorem: \Pg{236}
\begin{Theorem}
Equation~\Eq{(1)} has a root at all for the domain of the composite number~$g$ if and only if the same equation has at least one root in each of the fields $K(p)$,~$K(q)$,~\dots~$K(r)$, that is, if and only if the equations
\[
\Tag{(2)}
x^{\mu} = A\ (p),\quad
x^{\mu} = A\ (q),\ \dots\quad
x^{\mu} = A\ (r)
\]
are all solvable. If they are, and if, as the theorem proved above shows,
\[
\Tag{(3)}
\delta_{p} = (\mu, p - 1),\quad
\delta_{q} = (\mu, q - 1),\ \dots\quad
\delta_{r} = (\mu, r - 1)
\]
are the numbers of distinct roots of those equations~\Eq{(2)}, then equation~\Eq{(1)} has exactly $\delta_{p}·\delta_{q} \dots \delta_{r}$ distinct roots.
\end{Theorem}

If $A$ contains one or more divisors of zero, so that, for example, $A = 0\ (p)$, then the first of equations~\Eq{(2)} has just the one $p$-adic solution $x = 0\ (p)$. In this case, then, the corresponding $\delta_{p}$ is to be taken as~$1$, and the number of all distinct $g$-adic roots of equation~\Eq{(1)} is $\delta_{q} \dots \delta_{r}$.

\Sect{10-3}{\S~3.}{Pure congruences for an arbitrary modulus~$g$.}{§ 3. Pure congruences for an arbitrary modulus g.}

I will use the investigation carried out in §~1 to solve the following important problem:
\begin{Theorem}
How many solutions, and which ones, does the congruence
\[
\Tag{(1)}
x^{\mu} \equiv A\ (\mod.~g)
\]
have with an arbitrary integer
\[
\Tag{(1^{a})}
g = p^{k} q^{l} \dots r^{m}
\]
as modulus?
\end{Theorem}

To solve this problem in complete generality and yet simply, I first prove the following fundamental theorem about general congruences, which is used in all similar problems:
\begin{Theorem}
Let
\[
\Tag{(2)}
F(x) \equiv 0\ (\mod.~g)
\]
\Pg{237} be an arbitrary congruence in integers, and let
\[
g = g_{1}g_{2}\quad
(g_{1}, g_{2}) = 1
\]
be any decomposition of its modulus into two relatively prime factors. If
\[
\Tag{(2^{a})}
F(x) \equiv 0\ (\mod.~g_{1}) \quad\text{and}\quad
F(x) \equiv 0\ (\mod.~g_{2})
\]
are the same congruence with one of those factors as modulus in each case, then the number of roots of \Eq{(2)} incongruent modulo~$g$ is equal to the product of the numbers of solutions\Sic{79} of the two congruences~\Eq{(2^{a})} incongruent modulo~$g_{1}$ and~$g_{2}$, respectively.
\end{Theorem}
For if $x$ is any solution of~\Eq{(2)}, the same $x$ plainly satisfies each of the two congruences~\Eq{(2^{a})}, since $g_{1}$~and~$g_{2}$ are divisors of $g$; and if $x$~and~$x'$ are two roots of~\Eq{(2)} incongruent modulo~$g$, then they cannot be congruent for both moduli~$g_{1}$ and~$g_{2}$. Conversely, if $x_{1}$~and~$x_{2}$ are roots, one from each of the two congruences~\Eq{(2^{a})}, then by the result on \Seite{94} there is a uniquely determined number~$x$ modulo~$g$ for which
\[
x \equiv x_{1}\ (\mod.~g_{1}),\quad
x \equiv x_{2}\ (\mod.~g_{2}).
\]
And since for this number
\[
F(x) \equiv F(x_{1}) \equiv 0\ (\mod.~g_{1}),\quad
F(x) \equiv F(x_{2}) \equiv 0\ (\mod.~g_{2}),
\]
the same congruence also holds, because $(g_{1}, g_{2}) = 1$, modulo $g_{1} g_{2} = g$; that is, this number really is a root of~\Eq{(2)}, as was to be proved.

Now in the congruence~\Eq{(1)} we are to investigate, let
\[
(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})
\]
be the order number of $A$ in the ring~$R(g)$, while, by~\Eq{(1^{a})},
\[
(\kappa) = (k, l, \dots m)
\]
is that of the modulus~$g$. Then under the ordering by magnitude given \aSeite{202} at the bottom, in general we will have neither $A \lesssim g\ (g)$ nor $A > g\ (g)$, since, comparing corresponding order numbers two at a time, we may have, for example, $\alpha_{p} \geqq k$ and $\alpha_{q} < l$. If neither of those two cases occurs, however, we can plainly decompose $g$ in one and only one way into a product~$g_{1} g_{2}$ of two relatively prime factors such that in the ring~$R(g_{1})$ we have $A \lesssim g_{1}$, \Pg{238} whereas in the ring~$R(g_{2})$ we have $A > g_{2}$. If we then write $\psi(A, g)$ for the number of roots of congruence~\Eq{(1)} incongruent modulo~$g$, and give $\psi(A, g_{1})$ and $\psi(A, g_{2})$ the same meaning for the corresponding congruences with moduli~$g_{1}$~and~$g_{2}$, the theorem just proved gives
\[
\psi(A, g) = \psi(A, g_{1})·\psi(A, g_{2}).
\]
The complete solution of the general congruence~\Eq{(1)} thus comes down to two cases: in one, $A \lesssim g\ (g)$, so that $A$ is divisible by $g$; in the other, $A > g\ (g)$, with \emph{each} order number $\alpha_{p}$,~$\alpha_{q}$,~\dots\ less in the ordinary sense than the corresponding $k$,~$l$,~\dots\ of~$g$. So I need only investigate the two cases in which, in the original congruence, $A$ is either divisible by $g$ or satisfies $A > g\ (g)$.

Now in the first case a number~$x$ satisfies the congruence
\[
\Tag{(4)}
x^{\mu} \equiv A \equiv 0\ (\mod.~g),
\]
if and only if $x^{\mu} \lesssim g\ (g)$, that is, if and only if
\[
x \lesssim g^{\efrac{1}{\mu}}
  = {p^{\efrac{k}{\mu}}\Sic{80}} q^{\efrac{l}{\mu}} \dots r^{\efrac{m}{\mu}}\ (g).
\]
I now denote by
\[
\Tag{(5)}
\Bigl\{g^{\efrac{1}{\mu}}\Bigr\}
  = p^{\left\{\efrac{k}{\mu}\right\}}
    q^{\left\{\efrac{l}{\mu}\right\}} \dots
    r^{\left\{\efrac{m}{\mu}\right\}}\ (g)
\]
the least positive integer in the ordinary sense for which
\[
\Tag{(5^{a})}
g^{\efrac{1}{\mu}} \gtrsim \Bigl\{g^{\efrac{1}{\mu}}\Bigr\}\ (g).
\]
This is the product~\Eq{(5)} whose exponents $\left\{\dfrac{k}{\mu}\right\}$,~\dots\ $\left\{\dfrac{m}{\mu}\right\}$ are the least integers greater than or equal, in the ordinary sense, to the fractions $\dfrac{k}{\mu}$,~\dots\ $\dfrac{m}{\mu}$. Thus a number~$x$ is a root of~\Eq{(4)} if $x \lesssim \Bigl\{g^{\efrac{1}{\mu}}\Bigr\}$, that is, if
\[
x = \Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi
\]
\Pg{239} where $\xi$ is an arbitrary integer; and two such solutions
\[
\Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi \quad\text{and}\quad
\Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi'
\]
are congruent modulo~$g$ if and only if
\[
\xi \equiv \xi'\
\quad \mod.~\biggl(\frac{g}{\bigl\{g^{\efrac{1}{\mu}}\bigr\}}\biggr).
\]
So we get all and only the incongruent solutions of~\Eq{(4)} modulo~$g$ in the form
\[
x = \Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi,
\]
where $\xi$ runs through a complete residue system modulo $\dfrac{g}{\bigl\{g^{\efrac{1}{\mu}}\bigr\}}$. And since the number of entries in a residue system for an arbitrary absolutely integral modulus~$M$ is $M$, we have our first result:
\begin{Theorem}[\noindent]
The number of all incongruent roots modulo~$g$ of the congruence
\[
x^{\mu} \equiv 0\ (\mod.~g)
\]
is always
\[
\Tag{(6)}
\psi(0, g) = \frac{g}{\bigl\{g^{\efrac{1}{\mu}}\bigr\}}
  = p^{k-\left\{\efrac{k}{\mu}\right\}}
    q^{l-\left\{\efrac{l}{\mu}\right\}} \dots
    r^{m-\left\{\efrac{m}{\mu}\right\}},
\]
and they are all of the form
\[
\Tag{(7)}
x = \Bigl\{g^{\efrac{1}{\mu}}\Bigr\} \xi,
\]
where $\xi$ runs through a complete residue system for the divisor $\psi(0, g)$ above.
\end{Theorem}

I now turn to the second case, the congruence
\[
\Tag{(8)}
x^{\mu} \equiv A\ (\mod.~g),
\]
where $|A|$ now contains each of the prime factors $p$,~$q$,~\dots~$r$ fewer times than~$g$ does, so that $\dfrac{g}{|A|}$ is divisible at least by $(pq \dots r)$, that is, by $g_{0}$ or \Pg{240} $\dfrac{g_{0}}{2}$, according as $g$ is odd or even. For simplicity, I will assume for the time being that $\dfrac{g}{|A|}$ is divisible by $g_{0}$ in both cases. If $x$ is to satisfy the congruence above, then, with $\lg x = ((\xi), (\eta), \zeta)$ again, we must have
\[
|x|^{\mu} = |A|,
\]
and hence
\[
\Tag{(9)}
(\mu\xi) = (\alpha)\qquad
(\xi) = \left(\frac{\alpha}{\mu}\right);
\]
that is, the order number~$(\alpha)$ of $A$ must again be divisible by $\mu$. So if we put
\[
x = |A^{\efrac{1}{\mu}}| \bar{x},
\]
in~\Eq{(8)}, divide that congruence by $|A|$, and note that $\dfrac{A}{|A|} = E = we^{\gamma}$ is the unit belonging to $A$, we get for the unknown unit $\bar{x} = \bar{w} e^{\bar{\gamma}}$ the congruence
\[
\bar{x}^{\mu} \equiv E\ (\mod.~\bar{g}),
\]
where $\bar{g} = \dfrac{g}{|A|}$ by hypothesis denotes a number divisible at least by $g_{0}$. If we now consider this congruence,
\[
\bar{w}^{\mu} e^{\mu\bar{\gamma}} \equiv we^{\gamma}\ (\mod.~\bar{g}),
\]
at first only modulo~$g_{0}$, and note that for this modulus $e^{\gamma}$ and $e^{\mu\bar{\gamma}}$ are both congruent to~$1$, we get first, just as \aSeite{218},
\[
\bar{w}^{\mu} \equiv w\ (\mod.~g_{0}).
\]
Since all roots of unity are incongruent modulo~$g_{0}$, this congruence is possible only if
\[
\bar{w}^{\mu} = w\ (g);
\]
that is, each root of unity belonging to a root~$x$ of the congruence is defined by the same equation as those that belonged to the roots of the equation before. So the congruence~\Eq{(8)} too has \Pg{241} a root only if the index~$(\beta)$ of $w$ is divisible by the index divisor $(\delta) = ((\mu), (P))$ of the index~$(\mu)$, and in that case the root of unity belonging to a solution takes exactly $n((\delta)) = \prod(\mu, p - 1)$ distinct values.

Now consider the congruence
\[
\Tag{(10)}
e^{\mu\bar{\gamma}} \equiv e^{\gamma}\ (\mod.~\bar{g}),
\]
left after we cancel using $\bar{w}^{\mu} = w$. By the result on \Seite{206} and following, it holds if and only if the exponents on the two sides are congruent modulo~$\bar{g}$, that is, if
\[
\Tag{(10^{a})}
\mu \bar{\gamma} \equiv \gamma\ (\mod.~\bar{g}),
\]
and if in addition $\gamma$~and~$\bar{\gamma}$ are both divisible by $g_{0}$. So if we put
\[
\gamma = g_{0} \gamma_{0}\qquad
\bar{\gamma} = g_{0} \bar{\gamma}_{0},
\]
then $\bar{\gamma}_{0}$ is to be chosen as an integer such that
\[
\Tag{(10^{b})}
\mu \bar{\gamma}_{0} \equiv \gamma_{0}\ \left(\mod.~\frac{\bar{g}}{g_{0}}\right).
\]
By the result on \Seite{226}, this congruence has a solution if and only if $\gamma_{0}$ is divisible by
\[
\delta = \left(\mu, \frac{\bar{g}}{g_{0}}\right),
\]
that is, if and only if $\gamma$ is divisible by
\[
g_{0} \delta = (\mu g_{0}, \bar{g}) = \left(\mu g_{0}, \frac{g}{|A|}\right).
\]
If this last condition is met, then by dividing \Eq{(10^{b})} by~$\mu$, with the modulus only having to be divided by $\delta$, we get
\[
\bar{\gamma}_{0} \equiv \frac{\gamma_{0}}{\mu}\ \left(\mod.~\frac{\bar{g}}{g_{0}\delta}\right),
\]
or, after multiplying by~$g_{0}$,
\[
\bar{\gamma} \equiv \frac{\gamma}{\mu}\ \left(\mod.~\frac{\bar{g}}{\delta}\right).
\]
\Pg{242} So all and only the solutions $\bar{\gamma}$,~$\bar{\gamma}'$,~\dots\ of~\Eq{(10^{a})} are in the progression
\[
\frac{\gamma}{\mu} + t\frac{\bar{g}}{\delta},\quad
\frac{\gamma}{\mu} + t'\frac{\bar{g}}{\delta},\ \dots,
\]
where $t$,~$t'$,~\dots\ are arbitrary integers. Two such solutions $\bar{\gamma}$,~$\bar{\gamma}'$ are congruent modulo~$g$ only if
\[
(t' - t) \frac{\bar{g}}{\delta} \equiv 0\ (\mod.~g),
\]
that is, if
\[
t' \equiv t\ \left(\mod.~\frac{g\delta}{\bar{g}}\right).
\]
Thus the number of principal logarithms~$\bar{\gamma}$ of the roots~$x$ that are incongruent modulo~$g$ is
\[
\frac{g\delta}{\bar{g}}
  = \frac{g \left(\mu, \dfrac{g}{g_{0} |A|}\right)·|A|}{g}
  = \left(\mu |A|, \frac{g}{g_{0}}\right).
\]
Putting the results of this investigation together gives the theorem:
\begin{Theorem}
The congruence
\[
x^{\mu} \equiv A\ (\mod.~g),
\]
in which $g$ is divisible by $g_{0} |A|$, has roots if and only if
\begin{Enum}
\Item{1)} the order number~$(\alpha)$ of $A$ is divisible by~$\mu$,

\Item{2)} the index~$(\beta)$ of $A$ is divisible by the index divisor $(\delta) = ((\mu), (P))$ of the index~$(\mu)$,

\Item{3)} the principal logarithm~$\gamma$ of $A$ is divisible by $\left(\mu g_{0}, \dfrac{g}{|A|}\right)$.
\end{Enum}
If these three conditions hold, the congruence above has exactly
\[
\left(\mu |A|, \frac{g}{g_{0}}\right) n ((\delta))
  = \left(\mu |A|, \frac{g}{g_{0}}\right) \prod (\mu, p - 1)
\]
solutions incongruent modulo~$g$.
\end{Theorem}
\Pg{243} These conditions agree exactly with those found for the solvability of the binomial equation, except that in the third condition the divisor $g_{0} |\mu|$ is replaced by its greatest common divisor with~$\dfrac{g}{|A|}$, and the number of solutions of the congruence is $\left(\mu |A|, \dfrac{g}{g_{0}}\right)$ times the corresponding number for the associated equation.

In particular, if the modulus~$g$ is of such high order in relation to $|A|$ that $g$ is divisible by $|g_{0} \mu A|$, then the three conditions for the solvability of our congruence are identical to those for the solvability of the corresponding equation, since in that case $\left(\mu g_{0}, \dfrac{g}{|A|}\right) = \mu g_{0}$; and since the divisor $\left(|\mu A|, \dfrac{g}{g_{0}}\right)$ that occurs in the expression for the number of congruence roots is now equal to $|\mu A|$, we have the following simple theorem:
\begin{Theorem}[\noindent]
The congruence
\[
\Tag{(11)}
x^{\mu} \equiv A\ (\mod.~g),
\]
provided $g$ is divisible by $|g_{0} \mu A|$, has a solution if and only if the corresponding equation
\[
\Tag{(11^{a})}
x^{\mu} = A\ (g)
\]
has one, and the number of roots of the congruence incongruent modulo~$g$ is then exactly $|\mu A|$ times the number of roots of the equation.
\end{Theorem}

So as long as $g$ is not yet divisible by $|\mu g_{0} A|$, the \emph{equation}~\Eq{(11^{a})} need not be solvable even though the \emph{congruence}~\Eq{(11)} has a solution. That is, $A$ may very well be congruent modulo~$g$ to a \Ordsup{$\mu$}{-th} power without being a \Ordsup{$\mu$}{-th} power for the domain of $g$. If, on the other hand, $g$ is a multiple of~$|\mu g_{0} A|$, then $A$ is a \Ordsup{$\mu$}{-th} power for the domain of $g$ if and only if the same is true modulo~$g$; and whereas for the irregular moduli~$g$ mentioned first, the number of roots of the congruence modulo~$g$ also increases as $g$ grows, from the bound $|\mu g_{0} A|$ onward it stays constant at $|\mu A|$ times the number of roots of the equation.

If, in particular, $A = E$ is a unit, and $\mu$ likewise contains none of the prime divisors of~$g$, we get the simpler result: \Pg{244}
\begin{Theorem}[\noindent]
The equation
\[
\Tag{(12)}
x^{\mu} = E\ (g),
\]
whose degree is relatively prime to $g$, has a solution if and only if the corresponding congruence
\[
\Tag{(12^{a})}
x^{\mu} \equiv E\ (\mod.~g_{0})
\]
with the reduced base number as modulus is solvable, that is, if and only if the same is true of all the simpler congruences
\[
\Tag{(12^{b})}
x^{\mu} \equiv E\ (\mod.~p) \quad
x^{\mu} \equiv E\ (\mod.~q),\ \dots\quad
x^{\mu} \equiv E\ (\mod.~r)
\]
(here, for even $g$, the modulus~$p$ must be replaced by $4$). Under this assumption, equation~\Eq{(12)} and congruence~\Eq{(12^{a})} have the same number of distinct solutions, namely exactly $\prod(\mu, p - 1)$.
\end{Theorem}

I next take the special case in which I require only the root exponent~$\mu$ to be relatively prime to the modulus~$g$. Then the third condition for the solvability of congruence~\Eq{(1)} drops out, since by the assumption stated \aSeite{240} at the top we now have
\[
\left(\mu g_{0}, \frac{g}{|A|}\right) = \left(g_{0}, \frac{g}{|A|}\right) = g_{0},
\]
and since $\gamma$ is always divisible by $g_{0}$; the same holds in this case for the corresponding equation, as we saw at the bottom of \Seite{233}. Moreover, under the same assumption, the number of solutions in this case is $|A| n((\delta))$. We have, then, the following simple theorem:
\begin{Theorem}[\noindent]
The congruence
\[
x^{\mu} \equiv A\ (\mod.~g),
\]
if its degree is relatively prime to its modulus, has a solution if and only if the order number of $A$ is divisible by $\mu$ and its index is divisible by $(\delta) = ((\mu), (P))$. The number of solutions incongruent modulo~$g$ in this case is $|A|·n((\delta))$.
\end{Theorem}

Finally, here too I specialize the general result to the case in which the modulus~$g$ of our congruence is an arbitrary power~$p^{k}$ of a prime~$p$. But I note that here we must sometimes distinguish the case of an \Pg{245} odd prime~$p$ from that of the even prime~$2$.

I will first take separately the simplest case, where $p = 2$ and the order number~$\alpha$ of $A$ is $k - 1$, that is, the congruence
\[
\Tag{(13)}
x^{\mu} \equiv 2^{k-1} u\ (\mod.~2^{k}),
\]
where $u = (-1)^{\beta} e^{\gamma}$ denotes an arbitrary odd number. For this is the only case that does not follow from our general theorem, since here $\dfrac{g}{|A|} = 2$ and so is not divisible by $g_{0} = 2^{2}$. But there is not the slightest difficulty in solving the congruence directly here.

First of all, $k - 1$ must of course be divisible by $\mu$ here too, and this is the only condition for the congruence above to have a solution. For if it holds and we put
\[
x = 2^{\efrac{k-1}{\mu}}·\bar{u},
\]
then $\bar{u}$ must be odd and satisfy the congruence
\[
\bar{u}^{\mu} \equiv u\ (\mod.~2),
\]
which holds for every odd number~$\bar{u}$, without restriction. The congruence~\Eq{(13)} then has all the solutions
\[
2^{\efrac{k-1}{\mu}}\bar{u},\quad
2^{\efrac{k-1}{\mu}}\bar{u}',\ \dots,
\]
where $\bar{u}$,~$\bar{u}'$,~\dots\ are arbitrary odd numbers. Two such solutions are congruent modulo~$2^{k}$ only if the corresponding numbers $\bar{u}$~and~$\bar{u}'$ satisfy the congruence
\[
\bar{u} \equiv \bar{u}'\ \left(\mod.~2^{k-\efrac{k-1}{\mu}}\right),
\]
and since the number of all odd numbers or units incongruent modulo~$2^{k-\efrac{k-1}{\mu}}$ is
\[
\phi\left(2^{k-\efrac{k-1}{\mu}}\right)
  = 2^{k-1-\efrac{k-1}{\mu}}
  = 2^{\alpha-\efrac{\alpha}{\mu}}
\]
\Pg{246} because the order number here is $\alpha = k - 1$, we get the following simple result:
\begin{Theorem}
In the case $\alpha = k - 1$ the congruence
\[
\Tag{(14)}
x^{\mu} \equiv A\ (\mod.~2^{k})
\]
has a solution at all if and only if the order number~$\alpha$ of $A$ is divisible by $\mu$, and it then has exactly
\[
\Tag{(14^{a})}
\psi(A, 2^{k}) = 2^{\alpha-\efrac{\alpha}{\mu}}
\]
roots incongruent modulo~$2^{k}$.
\end{Theorem}

We see that in this single exceptional case $\alpha = k - 1$, the number $2^{\alpha-\efrac{\alpha}{\mu}} = 2^{\alpha-\left\{\efrac{\alpha}{\mu}\right\}}$ agrees with the number $2^{k-\left\{\efrac{k}{\mu}\right\}}$ that we get in the next higher case $\alpha = k$ by specializing \Eq{(6)}~\aSeite{239} to $g = 2^{k}$.

In all other cases the two theorems \aSeite{239} and 242 give the following result at once:
\begin{Theorem}
The congruence
\[
\Tag{(15)}
x^{\mu} \equiv A = p^{\alpha} w^{\beta} e^{\gamma}\ (\mod.~p^{k}),
\]
if $\alpha \geqq k$, so that $A \equiv 0\ (\mod.~p^{k})$, always has exactly
\[
\Tag{(15^{a})}
\psi(A, p^{k}) = p^{k-\left\{\efrac{k}{\mu}\right\}}
\]
roots incongruent modulo~$p^{k}$.

If, on the other hand, $\alpha < k$, so that $A$ is not divisible by $p^{k}$, it has solutions if and only if:
\begin{Enum}
\Item{1)} $\alpha$ is divisible by $\mu$,

\Item{2)} $\beta$ is divisible by $(\mu, p - 1)$ or by $(\mu, 2)$, respectively,

\Item{3)} $\gamma$ is divisible by $p (|\mu|, p^{k-\alpha-1})$ or by $4(|\mu|, 2^{k-\alpha-2})$, respectively.
\end{Enum}

If all three conditions are met, this congruence has
\begin{align*}
\Tag{(15^{b})}
\psi(A, p^{k})
  &=(p^{\alpha}  |\mu|, p^{k-1}) (\mu, p - 1) \\
  &= p^{\alpha} (|\mu|, p^{k-\alpha-1}) (\mu, p - 1)
\end{align*}
\Pg{247} or
\begin{align*}
\Tag{(15^{c})}
\psi(A, 2^{k})
  &= (2^{\alpha} |\mu|, 2^{k-2}) (\mu, 2) \\
  &= 2^{\alpha} (|\mu|, 2^{k-\alpha-2}) (\mu, 2)
\end{align*}
incongruent solutions, according as the modulus is a power of an odd prime or a power of $2$.
\end{Theorem}

These special results now also give us at once another simple way to solve the general congruence, this time without any restrictive assumption. For the general theorem at the bottom of \Seite{236} plainly yields the following theorem:
\begin{Theorem}
The congruence
\[
x^{\mu} \equiv A\ (\mod.~g)
\]
for an arbitrary composite modulus $g = p^{k} q^{l} \dots r^{m}$ has a solution at all if and only if the same holds for each of the congruences
\[
x^{\mu} \equiv A\ (\mod.~p^{k}),\ \dots\quad
x^{\mu} \equiv A\ (\mod.~r^{m}),
\]
and the number $\psi(A, g)$ of its incongruent solutions satisfies the equation
\[
\psi(A, g) = \psi(A, p^{k}) \dots \psi(A, r^{m}).
\]
\end{Theorem}

\Sect{10-4}{\S~4.}{Solving pure quadratic equations.}{§ 4. Solving pure quadratic equations.}

I apply the general investigations of this chapter to solving the pure quadratic equation
\[
\Tag{(1)}
x^{2} = A\ (g),
\]
an equation to which, as will be shown at the end of this section, the solution of any quadratic equation can be reduced completely. To deal with our equation, we need only set $\mu = 2$ in the general theorem stated on \Seite{233}. At first I assume that $A$ contains no divisor of zero. That theorem then tells us that the equation above can have a root in the ring~$R(g)$ only if its order number $(\alpha) = (\alpha_{p}, \alpha_{q}, \dots \alpha_{r})$ is divisible by $2$. We \Pg{248} will from now on call a system of integers \so{even} if all its elements are even numbers. We can then put our first condition this way: the order number $(\alpha) = (2\alpha^{(0)})$ of $A$ must be an even system.

Second, when $\mu = 2$, the index divisor~$(\delta)$ of the corresponding system $(\mu) = (2)$ is
\[
(\delta) = ((2), (P)) = ((2, 2), (2, q - 1), \dots (2, r - 1)) = (2),
\]
because every system $(P) = (p - 1, \dots r - 1)$ or $(2, q - 1, \dots r - 1)$ is plainly even and hence divisible by the system~$(2)$. So the second condition, that the index~$(\beta)$ of $A$ be divisible by the index divisor~$(\delta)$ of the system~$(2)$, holds if and only if this index $(\beta) = (2\beta^{(0)})$ is also an even system.

Finally, in the case $\mu = 2$, the absolute value~$|\mu|$ for the domain of $g$ is clearly~$1$ if $g$ is odd, but~$2$ as soon as $g$ is even. So in our case the third condition says that the principal logarithm~$\gamma$ of $A$ must be divisible by $g_{0}$ or by $2g_{0}$, according as $g$ is odd or even. For odd $g$ this condition is therefore met automatically; for even $g$ it is met if and only if the principal logarithm is divisible not just by~$4$ but at least by~$8$, or, what comes to the same thing, if the principal unit belonging to $A$ is of the form $8n + 1$.

If these conditions are met, equation~\Eq{(1)} has a solution, so the $g$-adic number~$A$ is a $g$-adic \Example{62}square. One of these solutions is then plainly the following uniquely determined $g$-adic number:
\[
x_{0} = \sqrt{A}
  = \bar{p}^{\efrac{\alpha_{p}}{2}} ·
    \bar{q}^{\efrac{\alpha_{q}}{2}} \dots
    \bar{r}^{\efrac{\alpha_{r}}{2}} ·
    \bar{w}_{p}^{\efrac{\beta_{p}}{2}} ·
    \bar{w}_{q}^{\efrac{\beta_{q}}{2}} \dots
    \bar{w}_{r}^{\efrac{\beta_{r}}{2}}\Sic{83} · e_{\vphantom{r}}^{\efrac{\gamma}{2}},
\]
whose exponents $\dfrac{\alpha_{p}}{2}$~\dots\ $\dfrac{\beta_{p}}{2}$,~\dots\ are absolutely integral, while $\dfrac{\gamma}{2}$ is again divisible by $g_{0}$ and so is a principal logarithm. By the theorem \aSeite{233} at the bottom, the number of all distinct roots of this equation is then
\[
n((\delta)) = n(2, 2, \dots 2) = 2^{\rho},
\]
where $\rho$ denotes the number of all the distinct prime factors $(p, q, \dots r)$ or $(2, q, \dots r)$ of $g$, and the roots differ from $x_{0}$ by \Pg{249} one of the $2^{\rho}$ square roots of unity as a factor, that is, by a root~$\epsilon$ of the pure equation
\[
\Tag{(2)}
\epsilon^{2} = 1\ (g).
\]
All and only these $2^{\rho}$ square roots of unity are given by the formula
\[
\Tag{(2^{a})}
\epsilon = (-1)_{p}^{\epsilon_{p}}
           (-1)_{q}^{\epsilon_{q}} \dots
           (-1)_{r}^{\epsilon_{r}},
\]
where, for example, $(-1)_{p}$ equals~$-1$ for the domain of $p$ and~$+1$ for the domains of $q$,~\dots~$r$, and so on, and each of the $\rho$ exponents $\epsilon_{p}$,~\dots\ can be zero or one. Thus we have the following general result:
\begin{Theorem}
The equation
\[
x^{2} = A\ (g)
\]
has roots in the ring of $g$-adic numbers if and only if the order number~$(\alpha)$ and the index~$(\beta)$ of $A$ are even systems and, if $g$ is even, the principal logarithm~$\gamma$ of $A$ is divisible by $8$. If these conditions are met, the equation has $2^{\rho}$ distinct roots when $g$ has $\rho$ distinct prime factors, and they differ only by multiplication by one of the $2^{\rho}$ square roots of unity.
\end{Theorem}

I now specialize this result to the case in which the domain $R(g)$ is a $p$-adic number field whose base number may be any odd prime or $2$, but this time I do not exclude the case in which the number~$A$ under investigation is zero. We then have the following theorem:
\begin{Theorem}
The equation
\[
\Tag{(3)}
x^{2} = A = p^{\alpha} w^{\beta} e^{\gamma}\ (p),
\]
if $A \neq 0$, has a solution if and only if—that is, $A$ is a $p$-adic square if and only if—$\alpha$ and $\beta$ are even numbers and, in addition, if $p = 2$, $\gamma$ is divisible by~$8$. If these conditions are met, the equation has the two distinct values
\[
±\sqrt{A}, \quad\text{where}\quad
\sqrt{A} = p^{\efrac{\alpha}{2}} w^{\efrac{\beta}{2}} e^{\efrac{\gamma}{2}}.
\]
\Pg{250} If $A = 0$, the equation above has only the one root $x = 0$, which, however, is to be counted twice.
\end{Theorem}

Making a substantial generalization of a notation introduced by \Name{Legendre}, we will use the symbol $\left(\dfrac{A}{p}\right)$ to mean the numbers $+1$,~$-1$, or~$0$, according as $A$ is a nonzero $p$-adic square or is not a square, or, finally, $A = 0$. Thus
\[
\Tag{(4)}
\setlength{\TmpLen}{0.6\textwidth}
\begin{alignedat}{2}
\left(\frac{A}{p}\right) &= +1,\quad
&&\parbox[t]{\TmpLen}{if $A \neq 0$, if $\alpha$ and~$\beta$ are even, and if (for $p = 2$) $\gamma$ is divisible by~$8$,} \\
\left(\frac{A}{p}\right) &= -1,
&&\parbox[t]{\TmpLen}{if $A \neq 0$ and at least one of the preceding conditions is not satisfied,}\\
\left(\frac{A}{p}\right) &= 0,
&&\text{if $A = 0$},
\end{alignedat}
\]
and the theorem above can be stated more briefly as follows:
\begin{Theorem}
The number of $p$-adic roots of the quadratic equation
\[
x^{2} = A\ (p)
\]
is always equal to
\[
1 + \left(\frac{A}{p}\right);
\]
\end{Theorem}
for in the three cases we have distinguished it is $2$,~$0$, or~$1$.

If we apply this result to solving the general equation~\Eq{(1)} in an arbitrary number ring~$R(g)$, the theorem \aSeite{209} gives the following simple result in this case:
\begin{Theorem}
The number of distinct $g$-adic roots of the equation
\[
\Tag{(5)}
x^{2} = A\ (g)
\]
is always equal to
\[
\Tag{(5^{a})}
\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right),
\]
where the product is to be taken over all the distinct prime divisors of $g$.
\end{Theorem}
\Pg{251} Finally, this gives us the theorem:
\begin{Theorem}
If the equation above has a solution at all, then it has exactly $2^{\rho-\sigma}$ distinct roots, where $\rho$ is the number of distinct prime factors of~$g$ and $\sigma$ the number of divisors of zero of $A$.
\end{Theorem}
Indeed, under this assumption, exactly $\sigma$ of the $\rho$ factors in the product~\Eq{(5^{a})} are~$1$, and the remaining $\rho - \sigma$ are~$2$.

If in equation~\Eq{(5)} we extract from the number~$A$ the greatest square it contains, it can always be written uniquely in the form
\[
A = A_{0} A_{1}^{2}\ (g),
\]
where $A_{0}$, the so-called \so{reduced part of~$A$}, has the following form:
\[
A_{0} = \bar{p}^{\alpha_{p}^{(0)}} \dots \bar{r}^{\alpha_{r}^{(0)}}
  · w_{p}^{\beta_{p}^{(0)}} \dots w_{r}^{\beta_{r}^{(0)}}
  · e^{4\gamma_{\vphantom{r}}^{(0)}}.
\]

Here the systems $(\alpha^{(0)})$~and~$(\beta^{(0)})$ are plainly the least nonnegative remainders of the order number~$(\alpha)$ and the index~$(\beta)$ of $A$ modulo~$(2)$, so their entries $(\alpha_{p}^{(0)}, \dots) (\beta_{p}^{(0)}, \dots)$ are all $0$~or~$1$. The principal logarithm~$4\gamma^{(0)}$, on the other hand, is always zero if $g$ is odd, and is $0$~or~$4$ if $g$ is even, since $4\gamma^{(0)}$ is the least nonnegative remainder of the principal logarithm~$4\gamma$ of $A$ modulo~$8$; so $\gamma^{(0)}$ itself is also either zero or~$1$. If $A$ contains a divisor of zero, so that, say, $\alpha_{p} = +\infty$, it must be included with $A_{1}$; in that case $\alpha_{p}^{(0)}$,~$\beta_{p}^{(0)}$ and, if $p = 2$, also $\gamma^{(0)}$ are zero.

By the theorem just proved, the equation
\[
x^{2} = A = A_{0} A_{1}^{2}\ (g)
\]
has a solution—that is, $A$ is a $g$-adic square—if and only if, for its reduced part, $A_{0} = 1$, that is, if
\[
\lg A_{0} = ((\alpha^{(0)}), (\beta^{(0)}), 4\gamma^{(0)}) = 0.
\]

If we put all $g$-adic numbers~$A$ \Pg{252} that differ only by a square factor into one and the same class, then two such numbers $A$~and~$A'$ belong to the same class if and only if their reduced numbers $A_{0}$~and~$A_{0}'$ are equal. The number of these classes is therefore equal to the number of all distinct reduced numbers. If $\rho\Sic{85}$ is again the number of distinct prime factors of~$g$, then there are exactly $2^{2\rho}$ or $2^{2\rho+1}$ distinct index systems $((\alpha^{(0)}), (\beta^{(0)}), 4\gamma^{(0)})$, according as $g$ is odd or even, since each of the $2\rho$ indices $\alpha_{p}^{(0)}$,~\dots\ $\beta_{p}^{(0)}$,~\dots\ and, for even $g$, $\gamma^{(0)}$ as well, can be zero or one.

Now that we have completely solved the pure equation~\Eq{(1)}, we can, as already mentioned, reduce to it the problem of solving the general quadratic equation
\[
\Tag{(6)}
ax^{2} + bx + c = 0\ (g).
\]
Here we can, and will, assume that the coefficient~$a$ of the highest power of $x$ contains no divisor of zero. For if $a$ had, say, the divisor of zero~$O_{p}$, then for the domain of $p$, \Eq{(6)} would reduce to the linear equation
\[
bx + c = 0\ (p),
\]
that is, we would have $x = -\dfrac{c}{b}\ (p)$, and we would need to solve the quadratic equation only for the domain of the remaining prime factors of $g$. But if $a$ has no divisor of zero, then solving \Eq{(6)} in the usual way gives the equation for $x$:
\[
\Tag{(6^{a})}
x = \frac{-b + \sqrt{A}}{2a},
\]
where $A = b^{2} - 4ac$ is the \Example{15}discriminant of our equation, and to each of the distinct values of $\sqrt{A}$ there corresponds a root of our equation.

\begin{Theorem}
So the number of all distinct $g$-adic roots of equation~\Eq{(6)} is always equal to
\[
\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right),
\]
where $A = b^{2} - 4ac$ denotes the discriminant of the equation.
\end{Theorem}

\Pg{253} In exactly the same way, we can solve the general cubic and quartic equations completely in an arbitrary number ring~$R(g)$.

\Sect{10-5}{\S~5.}{Solving pure quadratic congruences.}{§ 5. Solving pure quadratic congruences.}

I now apply the results of §~3 to solve the general pure quadratic congruence
\[
\Tag{(1)}
x^{2} \equiv A\ (\mod.~g)
\]
completely for an arbitrary modulus and an arbitrary integer $A$.

If in the first of the two cases distinguished \aSeite{238}, $(A \equiv 0\ (\mod.~g))$, we put $\mu = 2$, then for the number $\psi(0, g)$ of incongruent roots modulo~$g$ we get the equation
\[
\psi(0, g)
  = \frac{g}{\bigl\{g^{\efrac{1}{2}}\bigr\}}
  = \prod p^{k-\left\{\efrac{k}{2}\right\}}
  = \prod p^{\left[\efrac{k}{2}\right]}
  = [\sqrt{g}],
\]
where $\left[\dfrac{k}{2}\right]$ again denotes the greatest integer contained in the fraction $\dfrac{k}{2}$ and, correspondingly, $[\sqrt{g}]$ the greatest integer contained in $\sqrt{g}$.

\begin{Theorem}
So the number of all incongruent roots modulo~$g$ of the congruence
\[
\Tag{(2)}
x^{2} \equiv 0\ (\mod.~g)
\]
is always equal to
\[
\Tag{(2^{a})}
\psi(0, g) = [\sqrt{g}].
\]
\end{Theorem}

For example, the congruence
\[
x^{2} \equiv 0\ (\mod.~360)
\]
has exactly $[\sqrt{360}] = [2^{\efrac{3}{2}}·3·5^{\efrac{1}{2}}] = 6$ roots, namely the six incongruent multiples modulo~$360$ of
\[
2^{\bigl\{\efrac{3}{2}\bigr\}}
  · 3^{\bigl\{1\bigr\}}
  · 5^{\bigl\{\efrac{1}{2}\bigr\}} = 60.
\]

\Pg{254} The second of the cases distinguished in the place cited is, in substance, completely settled by the theorem that follows from the one proved on \Seite{243} when we take $\mu = 2$:
\begin{Theorem}
The congruence
\[
x^{2} \equiv A\ (\mod.~g),
\]
in which $\dfrac{g}{g_{0}}$ is divisible by $|A|$, has a solution, provided $\dfrac{g}{g_{0}}$ is also divisible by $|2A|$, if and only if the corresponding equation has one; and the number of its incongruent solutions is $|2A|$ times the number of roots of the equation found \aSeite{249}.
\end{Theorem}

This completely settles the question of whether the pure quadratic congruence is solvable for an odd modulus~$g_{u}$, and settles it for an even modulus $g = 2^{k} g_{u}$ in all but the two cases in which $A$ is exactly divisible by $2^{k-2}$ or $2^{k-1}$, that is, in which $\left|\dfrac{g}{A}\right|_{2}$ is $2$ or $2^{2}$. For with an odd modulus we have $|2A| = |A|$, while with an even one we have $|2A| = 2|A|$, and except in those two cases $\dfrac{g}{g_{0}}$ is divisible by $|2A|$ whenever it is divisible by $|A|$. So we have the following general theorem:
\begin{Theorem}
The congruence
\[
x^{2} \equiv A\ (\mod.~g),
\]
in which $g$ is divisible by $|A|$, always has exactly
\[
\Tag{(3)}
\psi(A, g) = |2A|·\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right)
\]
roots incongruent modulo~$g$. The only exceptions are the two cases in which $\left|\dfrac{g}{A}\right|_{2}$ is $2$ or $4$.
\end{Theorem}

That number, then, is $|2A|·2^{\rho}$ or~$0$, according as we have $\left(\dfrac{A}{p}\right) = 1$ for all $\rho$ symbols or even one of them equals~$-1$. Finally, the cases excluded here follow very simply from the theorem proved \aSeite{238} at the top, which says that for $g = 2^{k} g_{u}$ \Pg{255}
\[
\Tag{(4)}
\begin{aligned}
\psi(A, g)
  &= \psi(A, 2^{k}) \psi(A, g_{u}) \\
  &= \psi(A, 2^{k}) |2A|_{g_{u}} \prod_{p/g_{u}} \left(1 + \left(\frac{A}{p}\right)\!\right).
\end{aligned}
\]
So in those two cases all that remains is to calculate $\psi(A, 2^{k})$.

Now if $A = 2^{\alpha} (-1)^{\beta} e^{4\gamma_{0}}$ and we take first $\alpha = k - 2$, then by the result on \Seite{246}, $\alpha$~and~$\beta$ must be even, while the principal logarithm~$4\gamma_{0}$ must be divisible by $(4|2|, 2^{2}) = 2^{2}$, which imposes no new condition here. We then get from \Eq{(15^{c})}~\aSeite{247}
\[
\psi(A, 2^{k}) = 2^{k-2} (2, 1) (2, 2) = 2^{k-1} = 2·2^{\alpha},
\]
and finally from~\Eq{(4)}
\[
\Tag{(5)}
\psi(A, g) = |2A| \prod_{p/g_{u}} \left(1 + \left(\frac{A}{p}\right)\!\right),
\]
except that here the product is to be taken over only the odd prime factors of $g$.

Finally, if $\alpha = k - 1$, it follows from the top of \Seite{246} that here only the order number~$\alpha$ need be even, while the index and the principal logarithm may be arbitrary. In that case $\psi(A, 2^{k}) = 2^{\efrac{k-1}{2}} = 2^{\efrac{\alpha}{2}}$, so
\[
\Tag{(5^{a})}
\psi(A, g) = 2^{\efrac{\alpha}{2}}·|2A|_{g_{u}}
  \prod_{p/g_{u}} \left(1 + \left(\frac{A}{p}\right)\!\right).
\]
Thus we have the following very simple result:
\begin{Theorem}
The congruence
\[
x^{2} \equiv A\ (\mod.~g)
\]
has, if $|A|$ is divisible by $g$, exactly~$[\sqrt{g}]$ solutions incongruent modulo~$g$, and, if $\dfrac{g}{g_{0}}$ is divisible by $|2A|$, exactly
\[
\Tag{(6)}
|2A|·\prod_{p/g} \left(1 + \left(\frac{A}{p}\right)\!\right)
\]
such solutions. In the only two cases not covered, $A = 2^{k-2} A_{u}$ and $A = 2^{k-1} A_{u}$, equations \Eq{(5)}~and~\Eq{(5^{a})}, respectively, apply.
\end{Theorem}

\Pg{256} The most important case for applications is when
\[
A = E = we^{\gamma}\ (g)
\]
is a unit for the domain of $g$; the last theorem then gives us the following one:
\begin{Theorem}
The congruence
\[
\Tag{(7)}
x^{2} \equiv E\ (\mod.~g),
\]
provided $\dfrac{g}{g_{0}}$ is divisible by $|2|$, has exactly
\[
\Tag{(7^{a})}
|2|·\prod_{p/g} \left(1 + \left(\frac{E}{p}\right)\!\right)
\]
solutions incongruent modulo~$g$.
\end{Theorem}
The only time $\dfrac{g}{g_{0}}$ is not divisible by $|2|$ is when $g$ is even and the power of~$2$ contained in $g$ is $2^{1}$ or~$2^{2}$, that is, when $g = 2g_{u}$ or~$4g_{u}$. In these two cases \Eq{(5)}~and~\Eq{(5^{a})} give
\[
\Tag{(7^{b})}
\begin{aligned}
\psi(E, 4g_{u}) &=  2\prod_{p/g_{u}} \left(1 + \left(\frac{E}{p}\right)\!\right) \\
\psi(E, 2g_{u}) &= \Z\prod_{p/g_{u}} \left(1 + \left(\frac{E}{p}\right)\!\right).
\end{aligned}
\]

Putting these results together in a clear form gives us the following theorem:
\begin{Theorem}
A congruence
\[
x^{2} \equiv E\ (\mod.~g_{u})
\]
has a root if and only if for every one of the $\rho$ primes~$p$ contained in the odd modulus we have
\[
\left(\frac{E}{p}\right) = +1,
\]
and then the number of its incongruent roots is~$2^{\rho}$.

The same holds when the modulus $g = 2g_{u}$ is twice an odd number. But if $g = 4g_{u}$ is four times an odd number, then besides the previous $\rho$ conditions we also require that $E$ be of the form $4n + 1$, and the number \Pg{257} of roots is then $2^{\rho+1}$, where, as before, $\rho$ denotes the number of distinct \so{odd} prime factors of $g\Sic{86}$. Finally, if $g$ is divisible by $8$, then $E$ must also be of the form $8n + 1$, and the same congruence then has exactly $2^{\rho+2}$ roots incongruent modulo~$g$.
\end{Theorem}

If $x_{0}$ and $x$ are any two solutions of congruence~\Eq{(7)}, then $\dfrac{x}{x_{0}}= \epsilon$ is a root of the congruence
\[
\Tag{(8)}
\epsilon^{2} \equiv 1\ (\mod.~g),
\]
hence a square root of unity modulo~$g$; and conversely every product $x = x_{0}\epsilon$ gives one of the roots of~\Eq{(7)}. So all the roots of this congruence come from one of them by multiplying it by each square root of unity modulo~$g$ in turn. For an arbitrary modulus the congruence~\Eq{(8)} always has solutions, for example $\epsilon = +1\Sic{87}$. So by the theorem just proved, the number $\psi(1, g)$ of all square roots of unity~$\epsilon$ modulo~$g$ in the cases distinguished above is $2^{\rho}$,~$2^{\rho}$, $2^{\rho+1}$, and~$2^{\rho+2}$, in that order. This number is always a multiple of~$4$ except when $g$ is an odd prime power or twice an odd prime power, or is equal to $4$, for these are the only cases in which $\psi(1, g) = 2^{\rho}$ and $\rho = 1$, or in which $\psi(1, 4) = 2$.

To each of these square roots of unity~$\epsilon$ there corresponds another,~$-\epsilon$, and their product is $-\epsilon^{2} = -1$. This at once gives the theorem:
\begin{Theorem}
The product $\prod \epsilon$ of all square roots of unity modulo~$g$ is congruent, for this modulus, to $(-1)^{\efrac{1}{2}\psi(1, g)}$; so it is congruent to~$-1$ if and only if $g$ is $4$ or $p^{k}$ or $2p^{k}$, and in all other cases it is congruent to~$+1$.
\end{Theorem}

This theorem at once gives a new and very simple proof of Wilson's theorem. For if we consider all $\phi(g)$ units~$E$ incongruent modulo~$g$ and separate the $\psi(1, g)$ square roots of unity~$\epsilon$ among them from the other units~$\bar{E}$, then
\[
\prod E \equiv \prod \bar{E}·\prod \epsilon
  \equiv (-1)^{\efrac{1}{2}\psi(1, g)}\Sic{88} \prod \bar{E}\ (\mod.~g).
\]

Now the product $\prod \bar{E}$ on the right, of all the incongruent units that are not square roots of unity, is congruent to~$+1$, since \Pg{258} for each such unit~$\bar{E}$ there is \emph{another} unit~$\bar{E}'$ for which $\bar{E} \bar{E}' \equiv 1\ (\mod.~g)$. For if $\bar{E} \equiv \bar{E}'$ for such a unit, then we would indeed have $\bar{E}^{2} \equiv 1$, so $\bar{E}$ would be a square root of unity. Thus we do in fact have $\prod \bar{E} = \prod (\bar{E}\bar{E}') \equiv +1$, that is,
\[
\prod E \equiv (-1)^{\efrac{1}{2}\psi(1, g)}\Sic{89}\ (\mod.~g),
\]
and with that Wilson's theorem is proved once again.

\setcounter{footnote}{0}\PaperStart{13}{Chapter Eleven. The reciprocity law for quadratic residues.}
\PartTitle{\Pg{259}Chapter Eleven.}{The reciprocity law for quadratic residues.}
\Sect{11-1}{\S~1.}{Quadratic residues for a prime modulus. Euler's criterion and Gauss's lemma.}{§ 1. Quadratic residues for a prime modulus. Euler's criterion and Gauss's lemma.}

The investigations of the tenth chapter have settled completely, in theory, the question of whether a number~$A$ is a $g$-adic square or not. In practice, though, this solution is not yet very useful, because it presupposes the exponential representation of $A$, which cannot be given in any particular case without some calculation. To be sure, we can always decide whether the order number $(\alpha) = (\alpha_{p}, \dots \alpha_{r})$ of $A$ is even or not without that representation. So in what follows we can and will always assume that $A$ is a $g$-adic unit and hence that $(\alpha) = (0)$. If we now set $A = E$ and $\mu = 2$, so that $|g_{0} \mu A| = |2g_{0}|$, in the theorem \aSeite{243}, we have the following simple theorem:
\begin{Theorem}
A unit~$E$ is a $g$-adic square if and only if the corresponding congruence
\[
\Tag{(1)}
x^{2} \equiv E\ (\mod.~|2g_{0}|)
\]
has a solution.
\end{Theorem}

So, for the sake of generality, let us take
\[
g = 2^{h} p^{k} \dots r^{l}
\]
to be even from the outset. The number~$E$ is then a $g$-adic square if and only if the following simple congruences for it \Pg{260}
\[
\Tag{(1^{a})}
x^{2} \equiv E\ (\mod.~8),\quad
x^{2} \equiv E\ (\mod.~p),\ \dots\quad
x^{2} \equiv E\ (\mod.~r)
\]
all have a solution. These alone, then, need to be investigated in what follows.

By the result at the top of \Seite{257}, the first of these congruences can be satisfied if and only if $E$ is of the form $8n + 1$. Further, if $p$ is an arbitrary odd prime, and we put $A = E$, $\mu = 2$ in the result given \aSeite{242} at the bottom, we see that the congruence
\[
x^{2} \equiv E = w^{\beta} e^{\gamma} \equiv w^{\beta}\ (\mod.~p)
\]
has a root if and only if $\beta = \Ind E$ is even. If
\[
w = g + g_{1}p + \dots\ (p)
\]
is the $p$-adic expansion of the primitive root of unity~$w$, then its initial term $g$ is a primitive congruence root modulo~$p$, and we always have
\[
E \equiv w^{\beta} \equiv g^{\beta}\ (\mod.~p).
\]
So we can state the result of this investigation in the following theorem:
\begin{Theorem}
A unit~$E$ is a square for the domain of $2$ if and only if it has the form $8n + 1$; for the domain of an odd prime~$p$ it is a square if its index \emph{for the domain of~$p$}, or, what comes to the same thing, its index \emph{modulo~$p$}, is even.
\end{Theorem}

If the congruence
\[
x^{2} \equiv E\ (\mod.~8) \quad\text{or}\quad
x^{2} \equiv E\ (\mod.~p)
\]
has a root, we will call $E$ \so{a \Example{61}quadratic residue modulo~$2$} or \so{modulo~$p$}, respectively; on the other hand, we will call $E$ \so{a nonresidue for $2$ or} $p$, respectively, when those congruences have no root. Thus $E$ is a quadratic residue or a nonresidue according as $\left(\dfrac{E}{2}\right)$ or $\left(\dfrac{E}{p}\right)$ is $+1$~or~$-1$, that is, according as $E$ is or is not a square for the domain of $2$ or of $p$, respectively.

In the case $p = 2$, by the result at the bottom of \Seite{249}, the equation \Pg{261}
\[
\Tag{(2)}
x^{2} = E = (-1)^{\beta} e^{4\gamma}\ (2)
\]
has a solution if and only if \emph{both $\beta$ and~$\gamma$} are even, or, what comes to the same thing, if $E$ is of the form $8n + 1$. So here, since both the index and the principal logarithm of $E$ have a condition of their own to meet, we will set the symbol $\left(\dfrac{E}{2}\right)$ equal to the system
\[
\Tag{(3)}
\left(\frac{E}{2}\right) = ((-1)^{\beta}, (-1)^{\gamma}),
\]
which can take the four values $(+1, +1)$, $(-1, -1)$, $(+1, -1)$, and $(-1, +1)$; then $E$ is a square, so that $\left(\dfrac{E}{2}\right) = +1$, if and only if the system on the right, to which it is equal, is $(+1, +1)$.

If we consider the equation $E = (-1)^{\beta}·e^{4\gamma}$ first modulo~$4$, and then the equation $E^{2} = e^{8\gamma}$ that follows from it for the modulus~$16$, we get, since $e^{4\gamma} \equiv 1\ (\mod.~4)$ and $e^{8\gamma} \equiv 1 + 8\gamma\ (\mod.~16)$, the congruences
\begin{gather*}
E \equiv (-1)^{\beta} \equiv (1 - 2)^{\beta} \equiv 1 - 2\beta\ (\mod.~4) \\
\Tag{(4)}
\frac{E - 1}{2} \equiv \beta,\quad
\frac{E^{2} - 1}{8} \equiv \gamma\ (\mod.~2).
\end{gather*}
Thus from~\Eq{(3)} we also get the following representation of the \Example{50}Legendre symbol in this case:
\[
\Tag{(5)}
\left(\frac{E}{2}\right) = \left((-1)^{\efrac{E-1}{2}}, (-1)^{\efrac{E^{2}-1}{8}}\right).
\]

Two units
\[
\Tag{(6)}
E = (-1)^{\beta} e^{4\gamma} \quad\text{and}\quad
E'= (-1)^{\beta'} e^{4\gamma'}
\]
are congruent modulo~$8$ if and only if $\beta \equiv \beta'$ and $\gamma \equiv \gamma'\ (\mod.~2)$. So if $E$~and~$E'$ are congruent modulo~$8$, then
\[
\Tag{(6^{a})}
\left(\frac{E}{2}\right) = \left(\frac{E'}{2}\right).
\]
\Pg{262} So if $E = 8n + \epsilon$, where $\epsilon = 1$, $3$,~$5$, or~$7$, we get
\[
\Tag{(7)}
\left(\frac{E}{2}\right)
  = \left((-1)^{\efrac{\epsilon-1}{2}}, (-1)^{\efrac{\epsilon^{2}-1}{8}}\right).
\]
In the four cases we have distinguished, the symbol on the right takes the values $(++)$, $(--)$, $(+-)$, and $(-+)$, in that order, so we have the theorem:
\begin{Theorem}
The symbol $\left(\dfrac{E}{2}\right)$ is $(++)$, $(--)$, $(+-)$, or $(-+)$, according as $E = 8n+ 1$, $3$,~$5$, or~$7$.
\end{Theorem}

Further, since for the product of the two units in~\Eq{(6)} we have
\[
EE' = (-1)^{\beta+\beta'} e^{4(\gamma+\gamma')},
\]
the following general equation holds:
\[
\Tag{(8)}
\left(\frac{EE'}{2}\right) = \left(\frac{E}{2}\right) \left(\frac{E'}{2}\right).
\]
For the common value of the two sides is just $((-1)^{\beta+\beta'}, (-1)^{\gamma+\gamma'})$, if we define the product of two systems as \aSeite{201} at the top.

Second, if $p$ is an odd prime and $E = w^{\beta} e^{\gamma}$ is an arbitrary unit modulo~$p$, then by the theorem \aSeite{260},
\[
\left(\frac{E}{p}\right) = (-1)^{\beta}.
\]
Or, since $-1 = w^{\efrac{p-1}{2}}$ and $E \equiv w^{\beta}\ (\mod.~p)$,
\[
\Tag{(9)}
\left(\frac{E}{p}\right) = w^{\beta·\efrac{p-1}{2}} \equiv E^{\efrac{p-1}{2}}\ (\mod.~p).
\]
So we have the following theorem, known as \so{\Example{22}Euler's criterion}:
\begin{Theorem}
A unit~$E$ is a quadratic residue or a nonresidue for an odd prime~$p$ according as $E^{\efrac{p-1}{2}}$ is congruent to~$+1$ or~$-1$ modulo~$p$. So the symbol $\left(\dfrac{E}{p}\right)$ is the residue of least absolute value of $E^{\efrac{p-1}{2}}$ modulo~$p$.
\end{Theorem}

This gives us the following two corollaries at once: \Pg{263}
\begin{Theorem}
If $E$~and~$E'$ are congruent modulo~$p$, then
\[
\Tag{(10)}
\left(\frac{E}{p}\right) = \left(\frac{E'}{p}\right).
\]

If $E$~and~$E'$ are arbitrary units, we always have
\[
\Tag{(11)}
\left(\frac{EE'}{p}\right) = \left(\frac{E}{p}\right) \left(\frac{E'}{p}\right);
\]
\end{Theorem}
for in the first case we have $E^{\efrac{p-1}{2}} \equiv {E'}^{\efrac{p-1}{2}}\ (\mod.~p)$, of course, and in the second the common value of the two symbols is congruent to~$(EE')^{\efrac{p-1}{2}}$. In particular, taking $E' = E$ gives the obvious consequence that for every unit~$E$,
\[
\Tag{(11^{a})}
\left(\frac{E^{2}}{p}\right) = +1.
\]

Thus we need only examine the quadratic character of the incongruent units $1$,~$2$,~\dots~$p - 1$ modulo~$p$, or of the $(p - 1)$-th roots of unity
\[
1,\ w,\ w^{2},\ \dots\ w^{p-2},
\]
which, apart from their order, are congruent to them modulo~$p$. Among the latter, plainly exactly half, namely the even powers
\[
\Tag{(12)}
1,\ w^{2},\ w^{4},\ \dots\ w^{p-3},
\]
are residues, while the $\dfrac{p - 1}{2}$ odd powers
\[
\Tag{(12^{a})}
w,\ w^{3},\ \dots\ w^{p-2}
\]
are nonresidues. It is easy to write down the two equations of degree $\left(\dfrac{p - 1}{2}\right)$ that the residues and the nonresidues satisfy, respectively. For if
\[
\bar{w} = w^{2\alpha+\epsilon},
\]
where $\epsilon = 0$ or $1$ according as $\bar{w}\Sic{90}$ is a residue or a nonresidue, then of course
\[
\bar{w}^{\efrac{p-1}{2}} = (-1)^{\epsilon},
\]
\Pg{264} that is, equal to~$+1$ or~$-1$, according as $\epsilon$ is zero or one. So if we put, once and for all,
\[
\pi = \frac{p - 1}{2},
\]
we have the following simple theorem:
\begin{Theorem}
Among the $p - 1 = 2\pi$ distinct roots of unity, there are exactly $\pi$ quadratic residues and just as many nonresidues, and they are all the roots of the two equations of the \Ord{$\pi$}{-th} degree
\[
\Tag{(13)}
x^{\pi} - 1 = 0 \quad\text{and}\quad
x^{\pi} + 1 = 0,
\]
whose left-hand sides are the two factors into which the function
\[
x^{p-1} - 1 = (x^{\pi} - 1) (x^{\pi} + 1)
\]
splits.
\end{Theorem}

From the two factorization identities
\[
\Tag{(13^{a})}
x^{\pi} - 1 = \prod (x - w^{2\alpha}),\quad
x^{\pi} + 1 = \prod (x - w^{2\alpha+1})
\]
we get, on setting $x = 0$,
\[
\Tag{(14)}
\prod w^{2\alpha} = (-1)^{\pi-1},\quad
\prod w^{2\alpha+1} = (-1)^{\pi};
\]
and for every $p > 3$, comparing the coefficients of~$x^{\pi-1}$ in~\Eq{(13^{a})} gives the equations
\[
\Tag{(14^{a})}
\sum w^{2\alpha} = 0,\quad
\sum w^{2\alpha+1} = 0.
\]

Let
\[
\Tag{(15)}
w^{(1)^{2}},\ w^{(2)^{2}},\ \dots\ w^{(\pi)^{2}}
\]
be the complete system of all $\pi$ distinct quadratic residues among the $p - 1$ roots of unity. Then the $2\pi = p - 1$ roots of unity
\[
\Tag{(15^{a})}
±w^{(1)},\ ±w^{(2)},\ \dots\ ±w^{(\pi)}
\]
are all distinct: after all, we could have $±w^{(i)} = ±w^{(k)}$ only if $w^{(i)^{2}} = w^{(k)^{2}}$, hence only if $k = i$, and the two numbers $+w^{(i)}$ and~$-w^{(i)}$ are always distinct. Thus the \Pg{265} $p - 1$ numbers in~\Eq{(15^{a})} form a complete system of all the distinct $(p - 1)$st roots of unity. Since we can denote either of the two square roots of $w^{(i)^{2}}$ by $+w^{(i)}$, we get $2^{\pi}$ different systems $(w^{(1)}, w^{(2)}, \dots w^{(\pi)})$ of this kind, which I will call \so{\Example{38}half-systems}. Each of the $2^{\pi}$~half-systems can be obtained from one of them by changing signs. In particular, $(1, w, w^{2}, \dots w^{\pi-1})$ is such a half-system, since the squares $(1, w^{2}, w^{4}, \dots w^{p-3})$ are all distinct; but the roots of unity $(w_{1}, w_{2}, \dots w_{\pi})$ congruent modulo~$p$ to the first $\dfrac{p - 1}{2}$ numbers $(1, 2, \dots \pi)$ also form a half-system. For two such roots of unity we can never have $w_{i} = -w_{k}$ or $w_{i} + w_{k} = 0$, since otherwise the sum $i + k$ of their initial terms would have to be divisible by $p$, though both terms are positive and less than $\dfrac{p}{2}$.

Using these half-systems, we can derive a new expression for the quadratic character~$\left(\dfrac{\bar{w}}{p}\right)$ of an arbitrary root of unity, which will be of fundamental importance in what follows. For if $(w^{(1)}, w^{(2)}, \dots w^{(\pi)})$ is an arbitrary half-system and $\bar{w}$ is any root of unity, then $(\bar{w} w^{(1)}\Sic{91}, \bar{w} w^{(2)}, \dots \bar{w} w^{(\pi)})$ is also a half-system, since any equation $\bar{w} w^{(i)}\Sic{92} = ±\bar{w} w^{(k)}$ would give $w^{(i)} = ±w^{(k)}$. And since this half-system can differ from the previous one only in signs and order, the following equations hold:
\[
\Tag{(16)}
\begin{aligned}
\bar{w} w^{(1)}   &= \epsilon_{1}   w^{(1')} \\
\bar{w} w^{(2)}   &= \epsilon_{2}   w^{(2')} \\
\DotRow{2} \\
\bar{w} w^{(\pi)} &= \epsilon_{\pi} w^{(\pi')},
\end{aligned}
\]
where $\epsilon_i = ±1$ and the indices $(1', 2', \dots \pi')$ stand for the numbers $(1, 2, \dots \pi)$ in a different order. Multiplying these equations together and canceling the factor $(w^{(1)} \dots w^{(\pi)})$ gives the equation
\[
\bar{w}^{\pi}
  = \left(\frac{\bar{w}}{p}\right)
  = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi}.
\]

\Pg{266} So if $\mu$ is the number of signs~$-1$ on the right-hand side, it follows that
\[
\left(\frac{\bar{w}}{p}\right) = (-1)^{\mu}.
\]
This gives the following theorem, which we will call \so{Gauss's lemma}, because it was Gauss who first proved it in its most important special case:
\begin{Theorem}
If $(w^{(i)})$ is any half-system at all and $\bar{w}$ is any root of unity, then we always have
\[
\Tag{(17)}
\left(\frac{\bar{w}}{p}\right) = (-1)^{\mu},
\]
where $\mu$ is the number of sign changes by which the half-system~$(\bar{w} w^{(i)})$ differs from the half-system~$(w^{(i)})$.
\end{Theorem}

Since every number~$c$ not divisible by $p$ is congruent modulo~$p$ to its root of unity~$w_{c}$, all the theorems just proved for roots of unity hold for all units modulo~$p$ as well. Here, then, we need only state them:
\begin{Theorem}
A number $c \equiv g^{\beta}\ (\mod.~p)$ is a quadratic residue modulo~$p$ if and only if its index~$\beta$ modulo~$p$ is even; thus $c$ is a residue or a nonresidue according as
\[
\Tag{(18)}
c^{\efrac{p-1}{2}} \equiv +1 \quad\text{or}\quad -1\ (\mod.~p).
\]
(Euler's criterion.) Among the numbers $1$,~$2$,~$\dots$~$p - 1$, which are incongruent modulo~$p$, there are therefore always equally many residues and nonresidues. We will always denote them in what follows by
\[
a_{1},\ a_{2},\ \dots\ a_{\pi} \quad\text{and}\quad
b_{1},\ b_{2},\ \dots\ b_{\pi}.
\]
These are all the incongruent roots of the congruences
\[
\Tag{(19)}
\begin{alignedat}{4}
x^{\pi} - 1 &\equiv (x - a_{1})&&(x - a_{2})&& \dots (x - a_{\pi}) &&\equiv 0 \\
x^{\pi} + 1 &\equiv (x - b_{1})&&(x - b_{2})&& \dots (x - b_{\pi}) &&\equiv 0
\end{alignedat}
\quad (\mod.~p).
\]
\Pg{267}

Both the sum of all the residues and the sum of all the nonresidues are divisible by $p$ whenever $p > 3$; their products satisfy the congruences
\[
a_{1} a_{2} \dots a_{\pi} \equiv (-1)^{\efrac{p+1}{2}},\quad
b_{1} b_{2} \dots b_{\pi} \equiv (-1)^{\efrac{p-1}{2}} \ (\mod.~p).
\]
\end{Theorem}

For the modulus $p = 7$, for example, a short calculation gives
\[
(1, 2, 4) \quad\text{all the residues,} \qquad
(3, 5, 6) \quad\text{all the nonresidues.}
\]
Similarly, modulo~$11$, we have
\[
(1, 3, 4, 5, 9) \quad\text{the residues,} \qquad
(2, 6, 7, 8, 10) \quad\text{the nonresidues};
\]
for the modulus~$13$ we get
\[
(a_{i}) = (1, 3, 4, 9, 10, 12), \qquad
(b_{i}) = (2, 5, 6, 7, 8, 11),
\]
and for the prime~$17$,
\[
(a_{i}) = (1, 2, 4, 8, 9, 13, 15, 16), \quad
(b_{i}) = (3, 5, 6, 7, 10, 11, 12, 14).
\]
For the modulus~$11$, for example, the residues and nonresidues satisfy the two congruences
\[
\begin{aligned}
x^{5} - 1 &\equiv (x-1)(x-3)(x-4)(x-5)(x-9) \\
x^{5} + 1 &\equiv (x-2)(x-6)(x-7)(x-8)(x-10)
\end{aligned}
\quad (\mod.~11).
\]
In these examples we can check at once that the sum of the residues and the sum of the nonresidues are each divisible by the prime in question; for the corresponding products we get, for example, the following congruences for the moduli $7$,~$11$, and~$13$: {\small
\begin{alignat*}{3}
\prod a_{i} &= 1·2·4         \equiv +1      &\prod b_{i} &= 3·5·6        \equiv -1  &&(\mod.~7),  \\
\prod a_{i} &= 1·3·4·5·9     \equiv +1      &\prod b_{i} &= 2·6·7·8·10   \equiv -1  &&(\mod.~11), \\
\prod a_{i} &= 1·3·4·9·10·12 \equiv -1\quad &\prod b_{i} &= 2·5·6·7·8·11 \equiv +1\ &&(\mod.~13).
\end{alignat*}
}.

There are $2^{\pi}$ different ways to choose a half-system $(c^{(1)}, c^{(2)}, \dots c^{(\pi)})$ from the sequence $(1, 2, \dots p - 1)$ so that the $p - 1$ numbers $(±c^{(i)})$ form a complete system of incongruent units. For example, the $\pi$ numbers $(1, g, g^{2}, \dots g^{\pi-1})$ form such a half-system, but so do the first $\pi$ numbers $(1, 2, \dots \pi)$; and \Pg{268} it was for this latter system in particular that Gauss stated and proved his lemma. For if $c$ is any unit modulo~$p$ and we reduce the $\pi$ products $(1·c, 2·c, \dots \pi·c)$ modulo~$p$ to their least absolute residues $(\epsilon_{1}·1', \epsilon_{2}·2', \dots \epsilon_{\pi} \pi')$ modulo~$p$, then it follows from Gauss's lemma, proved in general \aSeite{265}, that
\[
\Tag{(20)}
\left(\frac{c}{p}\right) = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi} = (-1)^{\mu}
\]
where $\mu$ counts the products~$ic$ whose least absolute residue~$\epsilon_{i} i'$ is negative, that is, those for which $\epsilon_{i} = -1$.

If, instead of the least residues of the products~$ic$ in \emph{absolute value}, we choose their least \emph{positive} residues in each case, then all and only those products whose least residues in absolute value were negative now have positive residues greater than~$\pi$, that is, greater than $\dfrac{p - 1}{2}$. So we can also state Gauss's lemma as follows:
\begin{Theorem}
If we reduce the $\pi$ products $(c, 2c, \dots \pi c)$ to their least positive residues modulo~$p$, then $\left(\dfrac{c}{p}\right)$ is equal to~$+1$ or to~$-1$ according as the number of residues greater than $\dfrac{p - 1}{2}$ is even or odd.
\end{Theorem}

Take, for example, $p = 17$, so that $\pi = 8$, and $c = 5$. If we form the least positive residues of the first eight multiples of~$5$ by successively adding $5$ and subtracting $17$ as needed, we get the sequence
\[
5,\ 10,\ 15,\ 3,\ 8,\ 13,\ 1,\ 6;
\]
and since it contains three numbers greater than $8$, we find $\left(\dfrac{5}{17}\right) = -1$.

If $p = 13$, $\pi = 6$, and $c = 10$, then from the sequence formed in the same way,
\[
10,\ 7,\ 4,\ 1,\ 11,\ 8,
\]
we see, since it contains four numbers above $6$, that $\left(\dfrac{10}{13}\right) = +1$; and indeed we find at once \Pg{269} that
\[
6^{2} \equiv 10\ (\mod.~13).
\]

We can see how simple it is, when $p$ is not too large, to find the quadratic character by Gauss's lemma.

\Sect{11-2}{\S~2.}{The two supplementary theorems and the quadratic reciprocity law.}{§ 2. The two supplementary theorems and the quadratic reciprocity law.}

Now let $E$ be an arbitrary absolutely integral rational number not divisible by $p$. Finding the Legendre symbol $\left(\dfrac{E}{p}\right)$ then comes down entirely to the three special cases in which $E = -1$,~$2$, or~$q$, where $q$~denotes any odd prime; that is, to the three simplest symbols:
\[
\Tag{(1)}
\left(\frac{-1}{p}\right),\quad
\left(\frac{2}{p}\right),\quad
\left(\frac{q}{p}\right).
\]
For if we write
\[
E = PQ^{2},
\]
where $Q^{2}$ is the largest rational square contained in $E$, so that
\[
P = ±qr \dots s
\]
contains only prime factors that occur once, which may include $2$, then by \Eq{(11)} and~\Eq{(11^{a})} \aSeite{263} we have the equation
\[
\left(\frac{E}{p}\right)
  = \left(\frac{P}{p}\right)
  = \left(\frac{±1}{p}\right) \left(\frac{q}{p}\right) \dots \left(\frac{s}{p}\right)\Sic{93}.
\]
So it is indeed only these three simple symbols~\Eq{(1)} that we need to examine more closely.

The values of the first two symbols, $\left(\dfrac{-1}{p}\right)$ and $\left(\dfrac{2}{p}\right)$, are easy to find for an arbitrary prime~$p$. For, to begin with,
\[
-1 = w^{\efrac{p-1}{2}}
\]
and hence the index is~$\dfrac{p - 1}{2}$, so $-1$ is a $p$-adic square \Pg{270} or not according as $\dfrac{p - 1}{2}$ is even or odd, that is, according as $p$ is of the form $4n + 1$ or $4n + 3$. So we have what is called the \so{first supplementary theorem}:
\begin{Theorem}
The number~$-1$ is a quadratic residue for all primes $5$,~$13$, $17$, $29$, $37$,~$\dots$ of the form $4n + 1$, and a quadratic nonresidue for all primes $3$,~$7$, $11$, $19$, $23$,~$\dots$ of the form~$4n + 3$.
\end{Theorem}

This supplementary theorem also follows at once from Gauss's lemma. For if $(w^{(1)}, w^{(2)}, \dots w^{(\pi)})$ is an arbitrary half-system and $\bar{w} = -1$, then the half-system
\[
(\bar{w} w^{(i)}) = (-w^{(1)}, -w^{(2)}, \dots -w^{(\pi)})
\]
differs from the previous one in exactly $\pi$ changes of sign; that is,
\[
\Tag{(2)}
\left(\frac{-1}{p}\right) = (-1)^{\pi} = (-1)^{\efrac{p-1}{2}}.
\]

Gauss's lemma gives the second supplementary theorem just as readily, that is, the value of the symbol $\left(\dfrac{2}{p}\right)$. For if we put $c = 2$ in the theorem \aSeite{268}, all $\pi$ products $(2, 4, \dots 2\pi)$ are less than~$p$ and so are their own least positive residues modulo~$p$. The first $\left[\dfrac{\pi}{2}\right]$ of them, $2$,~$4$,~$\dots$~$2\left[\dfrac{\pi}{2}\right]$, are obviously no greater than~$\pi$, whereas the $\pi - \left[\dfrac{\pi}{2}\right]$ that follow are all greater than $\pi$. So if, as before \aSeite{238}~\Eq{(5)}, we use $\left\{\dfrac{\pi}{2}\right\}$ for the least integer that is $\geqq \dfrac{\pi}{2}$, and note that we obviously always have
\[
\left[\frac{\pi}{2}\right] + \left\{\frac{\pi}{2}\right\} = \pi \quad\text{hence}\quad
\left\{\frac{\pi}{2}\right\} = \pi - \left[\frac{\pi}{2}\right],
\]
then we get the following general expression for the Legendre symbol in question:
\[
\left(\frac{2}{p}\right)
  = (-1)^{\bigl\{\efrac{\pi}{2}\bigr\}}
  = (-1)^{\bigl\{\efrac{p-1}{4}\bigr\}}.
\]
\Pg{271} If we put $p = 8n + \epsilon$, where $\epsilon= 1 $,~$3$, $5$, or~$7$, then
\[
\left\{\frac{p - 1}{4}\right\}
  = 2n + \left\{\frac{\epsilon - 1}{4}\right\}
  \equiv \left\{\frac{\epsilon - 1}{4}\right\}\ (\mod.~2);
\]
and since in the four cases under consideration $\dfrac{\epsilon - 1}{4}$ takes the values $0$,~$\dfrac{1}{2}$, $1$,~$\dfrac{3}{2}$, so that $\left\{\dfrac{\epsilon - 1}{4}\right\} = 0$, $1$, $1$,~$2$, the second supplementary theorem can be stated as follows:
\begin{Theorem}
The even prime~$2$ is a quadratic residue for all primes of the form $8n ± 1$ and a quadratic nonresidue for all primes of the form~$8n ± 5$.
\end{Theorem}

Finally, if we make use of the fact that we obviously always have
\[
\left\{\frac{p - 1}{4}\right\}
  \equiv \frac{p^{2} - 1}{8}
  = \frac{(p - 1)(p + 1)}{8}\ (\mod.~2),
\]
since this congruence holds in the only four cases we need to distinguish here, $p \equiv ±1$ or $p \equiv ±5\ (\mod.~8)$, the same supplementary theorem can also be stated in the form
\[
\Tag{(3)}
\left(\frac{2}{p}\right) = (-1)^{\efrac{p^{2}-1}{8}}.
\]

If we write the prime~$p$ for the domain of $2$ in the form
\[
p = (-1)^{\beta} e^{4\gamma}\ (2),
\]
where by \Eq{(4)} \aSeite{261} we have
\[
\frac{p - 1}{2} \equiv \beta,\quad
\frac{p^{2} - 1}{8} \equiv \gamma\ (\mod.~2),
\]
then the expression for the symbol~$\left(\dfrac{p}{2}\right)$ in \Eq{(5)}~\aSeite{261} now gives the following equation:
\[
\Tag{(4)}
\biggl(\frac{p}{2}\biggr)
   = \biggl(\!\biggl(\frac{-1}{p}\biggr), \biggl(\frac{2}{p}\biggr)\!\biggr).
\]

Thus we have the general theorem: \Pg{272}
\begin{Theorem}
A prime~$p$ is a quadratic residue for~$2$ if and only if both $-1$ and $2$ are quadratic residues for $p$.
\end{Theorem}

I now turn to the third question, about the value of the symbol $\left(\dfrac{q}{p}\right)$ when $q$~and~$p$ are any two odd primes. The complete answer comes from one of the most important theorems of number theory, which has come to be called the \so{reciprocity law} because it is symmetric in the two primes $p$~and~$q$ that occur in it. It can be stated as follows:
\begin{Theorem}
If $p$ and $q$ are two positive odd primes, at least one of the form $4n + 1$, then we always have
\[
\Tag{(5)}
\left(\frac{p}{q}\right) = \left(\frac{q}{p}\right);
\]
that is, $p$ is a residue (nonresidue) of~$q$ when $q$ is a residue (nonresidue) of~$p$. If, however, both primes are of the form~$4n + 3$, then we have
\[
\Tag{(5^{a})}
\left(\frac{p}{q}\right) = -\left(\frac{q}{p}\right);
\]
that is, $p$ is a residue (nonresidue) of~$q$ when $q$ is a nonresidue (residue) of~$p$.
\end{Theorem}

This theorem can obviously be stated in the following symmetric form, valid in both cases:
\[
\Tag{(5^{b})}
\left(\frac{p}{q}\right) \left(\frac{q}{p}\right)
  = (-1)^{\efrac{p-1}{2}·\efrac{q-1}{2}}
\]
for the exponent $\dfrac{p - 1}{2}·\dfrac{q - 1}{2}$ of~$(-1)$ is odd if and only if $p$ and~$q$ are both of the form~$4n + 3$. So it is only in this case that the product on the left is~$-1$; otherwise it is always~$+1$.

By this theorem, for example,
\[
\left(\frac{3}  {7}\right) = -\left(\frac {7} {3}\right),\quad
\left(\frac{13} {7}\right) =  \left(\frac {7}{13}\right),\quad
\left(\frac{17}{29}\right) =  \left(\frac{29}{17}\right),
\]
\Pg{273} because in the first case both primes are of the form $4n + 3$, while in the other two cases it is first one prime, then both, that are of the form $4n + 1$.

\Sect{11-3}{\S~3.}{First proof of the quadratic reciprocity law.}{§ 3. First proof of the quadratic reciprocity law.}

Gauss was the first to prove the reciprocity law completely and rigorously. In the course of his life he succeeded in giving eight different proofs of this ``theorema fundamentale'', and since Gauss's time this remarkable theorem has had such a hold on people's minds that the number of proofs has now risen to more than fifty; almost all of them, though, can be placed in the five classes characterized by those proofs of Gauss. I will give here only two proofs of this law, due essentially to Kronecker; both rest on Gauss's lemma and are closely related to Gauss's third proof.

Any rational number~$\alpha$ that is not itself an integer always lies between two consecutive integers, namely the next smaller one $[\alpha]$ and the next larger one $\{\alpha\}$; and if it is not an integer multiple of~$\dfrac{1}{2}$, it is closer to one or the other. We can therefore divide all real numbers~$\alpha$ that are not integer multiples of~$\dfrac{1}{2}$ into two classes $K^{(+)}$ and~$K^{(-)}$, according as $\alpha$ is closer to $[\alpha]$ or to $\{\alpha\}$, that is, according as the absolute value of
\[
\alpha - [\alpha] \quad\text{or of}\quad
\alpha - \{\alpha\}
\]
is less than $\dfrac{1}{2}$. Finally, we could put all integer multiples of~$\dfrac{1}{2}$ into a third class~$K^{(0)}$; but these numbers will never occur in the investigation that follows. We will set the symbol
\[
\Tag{(1)}
((\alpha)) \quad\text{equal to}\quad +1 \quad\text{or equal to}\quad -1
\]
according as $\alpha$ belongs to the class $K^{(+)}$ or~$K^{(-)}$. Then \Pg{274} the value of this symbol is always given by the equation
\[
\Tag{(2)}
((\alpha)) = (-1)^{[2\alpha]}.
\]
For if $\alpha$ belongs to the first class or to the second, we have
\[
\alpha = [\alpha] + \frac{\delta}{2} \quad\text{or, respectively,}\quad
\alpha = \{\alpha\} - \frac{\delta}{2},
\]
where in both cases $0 < \delta < 1$, and from this it follows that
\[
2\alpha = 2[\alpha] + \delta \quad\text{or, respectively,}\quad
2\alpha = 2\{\alpha\} - \delta;
\]
that is, in the two cases we have distinguished, for the integer next below~$2\alpha$ we get
\[
[2\alpha] = 2[\alpha] \quad\text{or, respectively,}\quad
[2\alpha] = 2\{\alpha\} - 1.
\]
This integer is therefore even or odd according as $\alpha$ belongs to the first or the second class, and this proves equation~\Eq{(2)}.

Now let $\alpha$ be a positive fraction; then for any nonzero number~$a$ let us denote by
\[
\Tag{(3)}
\sgn(a) \quad\text{denote the unit}\quad +1 \quad\text{or}\quad -1,
\]
according as $a$ is positive or negative. We can then express the value of our symbol~$((\alpha))$ in another way:
\[
\Tag{(4)}
\begin{aligned}
((\alpha)) &= \sgn (1 - 2\alpha) (2 - 2\alpha) \dots \\
           &= \sgn \prod_{g} (g - 2\alpha),
\end{aligned}
\]
where the product is to be carried as far as the factors $g - 2\alpha$ are still negative, that is, obviously through the values $g = 1$, $2$,~$\dots$~$[2\alpha]$. For there are then exactly $[2\alpha]$ negative factors on the right, so the sign of these products is~$(-1)^{[2\alpha]}$, which is indeed~$((\alpha))$. But notice that in~\Eq{(4)} we may carry the multiplication beyond $g = [2\alpha]$ as far as we like, since all later factors are positive. Finally, if we divide each factor on the right by the \emph{positive} number~$2$, the sign is of course \Pg{275} unchanged, and we can write equation~\Eq{(4)} as follows:
\[
\Tag{(4^{a})}
((\alpha)) = \sgn \prod_{g=1}^{g \geqq [2\alpha]} \left(\frac{g}{2} - \alpha\right).
\]
If for all numbers $\alpha = g\dfrac{1}{2}$ in the third class~$K^{(0)}$ we set $((\alpha)) = 0$, and likewise set $\sgn(0) = 0$, then equation~\Eq{(4^{a})} obviously holds for the numbers in~$K^{(0)}$ too, since for these numbers the left-hand side and one factor on the right are zero. As mentioned above, however, we will not need this case in what follows.

With this theorem the reciprocity law is now easily proved as follows. Let $p$ and~$q$ be two arbitrary odd primes, and let
\[
\Tag{(5)}
\pi =\frac{p - 1}{2}, \quad
\kappa = \frac{q - 1}{2};
\]
then $(1, 2, \dots \pi)$ is a half-system for $p$. If we reduce the $\pi$ products $(q, 2q, \dots \pi q)$ modulo~$p$ to their least absolute residues, we get the new half-system $(\epsilon_{1} 1', \epsilon_{2} 2', \dots \epsilon_{\pi} \pi')$, and then by Gauss's lemma, \Seite{268}, we have
\[
\Tag{(6)}
\left(\frac{q}{p}\right)
  = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi}
  = \prod_{1}^{\pi} \epsilon_{h}.
\]

This first proof, then, consists in transforming the product of signs on the right into another product whose form shows at once that interchanging $p$ and $q$ does no more than multiply it by $(-1)^{\pi\kappa}$, so that $\left(\dfrac{p}{q}\right) = (-1)^{\pi\kappa} \left(\dfrac{q}{p}\right)$ does indeed follow.

For if we write any one of the $\pi$~congruences
\[
\Tag{(7)}
qh \equiv \epsilon_{h} h'\ (\mod.~p),
\]
in which $h$ and~$h'$ both belong to the sequence $1$,~$2$,~$\dots$~$\pi$, as an equation of the form
\[
\Tag{(7^{a})}
qh = \epsilon_{h} h' + pk,
\]
we get \Pg{276}
\[
\Tag{(7^{b})}
\frac{qh}{p} = \epsilon_{h}·\frac{h'}{p} + k.
\]
Now since $\dfrac{h'}{p}$ is positive and less than $\dfrac{1}{2}$, the fraction $\dfrac{qh}{p}$ belongs to the class $K^{(+)}$ or~$K^{(-)}$ according as $\epsilon_{h}$ is~$+1$ or~$-1$; that is, for each of the $\pi$ units~$\epsilon_{h}$ we have
\[
\Tag{(8)}
\epsilon_{h} = \left(\!\left(\frac{qh}{p}\right)\!\right).
\]

Now replace $\alpha$ in~\Eq{(4^{a})} by $\dfrac{qh}{p}$ and then divide each of the factors by the positive number~$q$, as we may. This gives the following expression for $\epsilon_{h}$:
\[
\Tag{(9)}
\epsilon_{h}
  = \sgn \prod_{g=1}^{g \geqq \left[\frac{2qh}{p}\right]} \left(\frac{g}{2} - \frac{qh}{p}\right)
  = \sgn \prod_{g=1}^{2\kappa} \left(\frac{g}{2q} - \frac{h}{p}\right),
\]
because for each~$h$ we have $2q\dfrac{h}{p} < 2q·\dfrac{1}{2}$, and hence $\left[\dfrac{2qh}{p}\right] \leqq q - 1 = 2\kappa$. If in this product we let~$g$ run first through all the even numbers and then through all the odd numbers
\[
g = 2k = 2,\ 4,\ \dots\ 2\kappa \quad\text{respectively,}\quad
g = q - 2k = q - 2,\ q - 4,\ \dots\ 1,
\]
the product splits into two others as follows:
\[
\Tag{(9^{a})}
\epsilon_{h} = \sgn \prod_{k=1}^{\kappa} \left(\frac{k}{q} - \frac{h}{p}\right)
  · \prod_{k=1}^{\kappa} \left(\frac{1}{2} - \frac{k}{q} - \frac{h}{p}\right),
\]
and from~\Eq{(6)} we get the expression for $\left(\dfrac{q}{p}\right)$:
\[
\tag*{(10)}
\left(\frac{q}{p}\right)
  = \!\prod_{1}^{\pi}\! \epsilon_{h}
  = \sgn \prod_{h=1}^{\pi} \prod_{k=1}^{\kappa}
      \left(\frac{k}{q} - \frac{h}{p}\right)
  · \prod_{1}^{\pi} \prod_{1}^{\kappa}
      \left(\frac{1}{2} - \frac{k}{q} - \frac{h}{p}\right),
\]
in which each of the two products has $\pi\kappa$~factors. But if we interchange $q$ and~$p$ in this equation, the second product is obviously unchanged, while each of the $\pi\kappa$~factors in the first becomes $\left(\dfrac{h}{p} - \dfrac{k}{q}\right)$ and so is multiplied by $-1$. It follows \Pg{277} that in fact
\[
\left(\frac{p}{q}\right) = (-1)^{\pi\kappa} \left(\frac{q}{p}\right);
\]
the reciprocity law is thus completely proved.

\Sect{11-4}{\S~4.}{Second proof of the reciprocity law.}{§ 4. Second proof of the reciprocity law.}

In \Eq{(10)} of the preceding section, the Legendre symbol $\left(\dfrac{q}{p}\right)$ is represented by two products, the second of which is symmetric in $p$~and~$q$ and thus remains unchanged when we pass to the reciprocal symbol $\left(\dfrac{p}{q}\right)$. We can now easily see that the sign of that first product alone is enough to give the symbol, so we can simply omit the second product in~\Eq{(10)}, since it is always positive. The following new proof of the reciprocity law brings us to this conclusion:

Here too I start from congruence \Eq{(7)} \aSeite{275}:
\[
\Tag{(1)}
qh \equiv \epsilon_{h} h'\ (\mod.~p) \quad
\begin{Conditions}
(h, h' = 1, 2, \dots \pi)
\end{Conditions},
\]
where $\epsilon_{h} h'$ again denotes the least absolute residue of~$qh$ modulo~$p$. According as $\epsilon_{h}$ is~$1$ or~$-1$, we can write this congruence as an equation of the form
\[
\Tag{(2)}
qh = q_{h}p + h' \quad\text{or, respectively,}\quad
qh = q_{h}p + p - h'
\]
where in both cases
\[
\Tag{(3)}
q_{h} =\left[\frac{qh}{p}\right]
\]
denotes the greatest integer contained in $\dfrac{qh}{p}$, as we see at once by dividing~\Eq{(2)} by~$p$.

Now let $p$~be an arbitrary odd prime; we may have $q = 2$ or an odd value. If we then regard equations~\Eq{(2)} as congruences modulo~$2$, they become
\[
\Tag{(4)}
qh \equiv q_{h} + h' \quad\text{or, respectively,}\quad
qh \equiv q_{h} + h' + 1\ (\mod.~2),
\]
\Pg{278} and so we can write them together in the form
\[
\Tag{(4^{a})}
qh \equiv q_{h} + h' + \delta_{h}\ (\mod.~2),
\]
where $\delta_{h} = 0$ or~$1$ according as $\epsilon_{h}$ is~$+1$ or~$-1$. Thus $\sum_{1}^{\pi} \delta_{h} = \mu$ if, as before, $\mu$ denotes the number of negative least absolute residues modulo~$p$ in the system $(q, 2q, \dots \pi q)$. The value of~$\mu$ modulo~$2$, which is all that matters here, is now easy to find in the two cases we have distinguished.

Take first $q = 2$. Then in~\Eq{(4^{a})} we have $q_{h} = \left[\dfrac{2h}{p}\right] = 0$ throughout, since $2h < p$ always holds, and adding the resulting $\pi$ congruences
\[
0 \equiv h' + \delta_{h}\ (\mod.~2)\qquad
\begin{Conditions}
(h' = 1, 2, \dots \pi)
\end{Conditions}
\]
gives
\begin{gather*}
\mu + \sum h' = \mu + \frac{\pi(\pi + 1)}{2} \equiv 0\ (\mod.~2) \\
\mu \equiv \frac{p^{2} - 1}{8}\ (\mod.~2);
\end{gather*}
so in this case we have
\[
\Tag{(5)}
\left(\frac{2}{p}\right) = (-1)^{\mu} = (-1)^{\efrac{p^{2}-1}{8}},
\]
which proves the second supplementary theorem again.

If, on the other hand, $q$ is also odd, congruence~\Eq{(4^{a})} becomes
\[
\Tag{(6)}
h \equiv q_{h} + h' + \delta_{h}\ (\mod.~2)\qquad
\begin{Conditions}
(h, h' = 1, 2, \dots \pi)
\end{Conditions};
\]
and summing, since $\sum h = \sum h'$, gives
\[
\Tag{(6^{a})}
\mu = \sum \delta_{h} \equiv \sum q_{h} = \sum_{1}^{\pi} \left[\frac{qh}{p}\right].
\]
Gauss still had considerable difficulty evaluating the sum on the right. But we can now show at once that for~$\mu$ as determined by \Eq{(6^{a})} the equation \Pg{279}
\[
\Tag{(7)}
(-1)^{\mu} = \sgn \prod_{1}^{\kappa} \prod_{1}^{\pi} \left(\frac{k}{q} - \frac{h}{p}\right)
\]
holds, so that Gauss's lemma gives
\[
\Tag{(8)}
\left(\frac{q}{p}\right)
  = \sgn \prod_{1}^{\kappa} \prod_{1}^{\pi} \left(\frac{k}{q} - \frac{h}{p}\right).
\]
For if we multiply each factor of the double product on the right in~\Eq{(7)} by the positive number~$q$, we get
\[
\sgn \prod_{h} \prod_{k} \left(k - \frac{hq}{p}\right);
\]
and here we see that for a fixed $h$, all and only the $\left[\dfrac{hq}{p}\right]$ factors for which $k = 1$, $2$,~$\dots$~$\left[\dfrac{hq}{p}\right]$ are negative. So the product in~\Eq{(7)} does indeed have exactly $\mu$ negative factors; that is, equation~\Eq{(8)} is proved. Finally, if in this equation~\Eq{(8)} we interchange $q$ and~$p$, we get
\[
\Tag{(8^{a})}
\left(\frac{p}{q}\right)
  = \sgn \prod_{1}^{\kappa} \prod_{1}^{\pi} \left(\frac{h}{p} - \frac{k}{q}\right)
  = (-1)^{\efrac{p-1}{2}·\efrac{q-1}{2}} \left(\frac{q}{p}\right),
\]
and this proves the reciprocity law for the second time.

The three fundamental laws \Eq{(10)},~\Eq{(11)} and~\Eq{(11^{a})} \aSeite{263} for the Legendre symbol, together with the two supplementary theorems and the reciprocity law, make it very easy to decide whether a number~$A$ is a quadratic residue for an arbitrary prime~$p$ or, what comes to the same thing, whether it is a $p$-adic square, even for large primes~$p$. For example, it is easy to show that of the two congruences
\[
x^{2} \equiv 501\ (\mod.~827),\quad
x^{2} \equiv 693\ (\mod.~839)
\]
the first has two solutions and the second none. In fact, the theorems just mentioned readily give \PageLabel{280}
\begin{align*}
\left(\frac{501}{827}\right)
  &= \left(\frac{3}{827}\right)\! \left(\frac{167}{827}\right)
   = \left(-\left(\frac{827}{3}\right)\!\right)\!
     \left(-\left(\frac{827}{167}\right)\!\right)
   = \left(\frac{-1}{3}\right)\! \left(\frac{-8}{167}\right) \\
  &= (-1)\left(\frac{-1}{167}\right)\! \left(\frac{2}{167}\right)^{3}
   = (-1)(-1)(+1) = +1 \displaybreak[1]\\
\Pg{280}
\left(\frac{693}{839}\right)
  &= \left(\frac{3}{839}\right)^{2}\!
     \left(\frac{7}{839}\right)\!
     \left(\frac{11}{839}\right)
   = \left(\frac{7}{839}\right)\! \left(\frac{11}{839}\right)
   =+\left(\frac{839}{7}\right)\! \left(\frac{839}{11}\right) \\
  &= \left(\frac{-1}{7}\right)\! \left(\frac{3}{11}\right)
   = (-1)(-1) \left(\frac{11}{3}\right)
   = \left(\frac{-1}{3}\right) = -1,
\end{align*}
and with the Canon arithmeticus we can check that the first congruence really does have the two roots~$±486$.

Using the reciprocity law, we can state laws for the quadratic character of the smaller primes~$±q$, for example $-2$,~$3$, $-3$, $5$,~$-5$, for an arbitrary odd prime~$p$, just as simple as the two supplementary theorems for $-1$ and~$2$. Thus, for example,
\[
\left(\frac{-2}{p}\right)
  = \left(\frac{-1}{p}\right) \left(\frac{2}{p}\right)
  = (-1)^{\efrac{p-1}{2}+\efrac{p^{2}-1}{8}}
  = (-1)^{\efrac{(p-1)(p+5)}{8}},
\]
so the following theorem holds:
\begin{Theorem}
\Item{I)} The number~$-2$ is a residue for all primes of the forms $8n + 1$,~$3$, and a nonresidue for all primes of the forms $8n + 5$,~$7$.
\[
\left(\frac{-3}{p}\right)
  = (-1)^{\efrac{p-1}{2}} \left(\frac{3}{p}\right)
  = +\left(\frac{p}{3}\right).
\]
\end{Theorem}
Now all odd primes except $3$ are of the form $6n ± 1$, and since $\left(\dfrac{6n ± 1}{3}\right) = ±1$, we have the theorem:
\begin{Theorem}
\Item{II)} The number~$-3$ is a residue for all primes~$6n + 1$ and a nonresidue for all primes~$6n - 1$.
\[
\left(\frac{3}{p}\right)
  = \left(\frac{-1}{p}\right) \left(\frac{-3}{p}\right)
  = (-1)^{\efrac{p-1}{2}} \left(\frac{p}{3}\right).
\]
\end{Theorem}
All odd primes except $3$ are either of the form $12n ± 1$ or $12n ± 5$. By the equation above, for primes of the first kind we have
\[
\left(\frac{3}{p}\right) = (+1)(+1) \quad\text{or, respectively,}\quad
(-1)(-1)
\]
and so the symbol is always~$+1$; for primes $12n ± 5$, on the other hand, the same symbol is $(-1) (+1)$ or $(+1) (-1)$, and so is always~$-1$. \Pg{281}
\begin{Theorem}
\Item{III)} The number~$3$ is therefore a residue for all primes~$12n ± 1$ and a nonresidue for all primes~$12n ± 5$.
\end{Theorem}

The equation
\[
\biggl(\frac{5}{p}\biggr) = \biggl(\frac{p}{5}\biggr),
\]
likewise gives the following when we take $p = 10n ± 1$ or $10n ± 3$:
\begin{Theorem}
\Item{IV)} The number~$5$ is a residue for all primes~$10n ± 1$ and a nonresidue for all primes~$10n ± 3$.
\end{Theorem}
And in just the same way it follows easily from
\[
\biggl(\frac{-5}{p}\biggr) = (-1)^{\efrac{p-1}{2}} \biggl(\frac{5}{p}\biggr):
\]
\begin{Theorem}
\Item{V)} The number~$-5$ is a residue for all primes of the forms $20n + 1$, $3$,~$7$,~$9$, but a nonresidue for all primes $20n - 1$, $-3$,~$-7$,~$-9$.
\end{Theorem}

\Sect{11-5}{\S~5.}{The Jacobi–Legendre symbol $\left(\dfrac{Q}{P}\right)$.}{§ 5. The Jacobi–Legendre symbol (Q/P).}

The numerical examples worked out in the preceding section show what makes it harder to calculate the Legendre symbol by the means we have had so far: we have to factor into primes every number that comes up along the way, which is inconvenient with somewhat larger numbers. To avoid this, Jacobi found a wonderfully apt way to generalize the Legendre symbol, so that we can determine the quadratic character of a number without any factorization.

Let $Q$ and~$P$ be two relatively prime integers, with the second, $P = p p' p'' \dots$, assumed only to be positive and odd, that is, to consist entirely of odd prime factors $p$,~$p'$,~$\dots$, which may be the same or different. Jacobi then defines the symbol $\left(\dfrac{Q}{P}\right)$ by the equation: \Pg{282}
\[
\Tag{(1)}
\left(\frac{Q}{P}\right) = \left(\frac{Q}{p}\right) \left(\frac{Q}{p'}\right) \dots
  = \prod_{(p)} \left(\frac{Q}{p}\right),
\]
in which $\left(\dfrac{Q}{p}\right)$, $\left(\dfrac{Q}{p'}\right)$,~$\dots$ denote the ordinary Legendre symbols. Thus if $P = p$ is itself a prime, the Jacobi symbol coincides with the Legendre symbol. The general Jacobi symbol also always takes the value~$±1$; to begin with, however, it has no significance for quadratic congruences, for the equation $\left(\dfrac{Q}{P}\right) = \left(\dfrac{Q}{p}\right) \left(\dfrac{Q}{p'}\right) \dots = +1$ would tell us that the congruence $x^{2} \equiv Q\ (\mod.~P)$ has roots only if we had $\left(\dfrac{Q}{p}\right) = +1$ for every factor, whereas of course $\left(\dfrac{Q}{P}\right)$ is~$+1$ if and only if the number of factors for which $\left(\dfrac{Q}{p}\right) = -1$ is even.

This Jacobi–Legendre symbol has exactly the same properties as the Legendre symbol, and all the theorems that hold for the more general symbol can easily be derived from those proved earlier for the more special one: the defining equation~\Eq{(1)} alone shows that we always have
\[
\Tag{(I)}
\left(\frac{Q}{PP'}\right) = \left(\frac{Q}{P}\right) \left(\frac{Q}{P'}\right).
\]
The corresponding equation for factoring the ``numerator'' follows almost as easily:
\[
\Tag{(II)}
\left(\frac{QQ'}{P}\right) = \left(\frac{Q}{P}\right) \left(\frac{Q'}{P}\right);
\]
for by the fundamental rule \Eq{(11)} \aSeite{263} for the Legendre symbol we have
\[
\left(\frac{QQ'}{P}\right)
  = \prod_{(p)} \left(\frac{QQ'}{p^{(i)}}\right)
  = \prod \left(\frac{Q }{p^{(i)}}\right)
    \prod \left(\frac{Q'}{p^{(i)}}\right)
  = \left(\frac{Q}{P}\right) \left(\frac{Q'}{P}\right).
\]

If we factor both $Q$ and $P$ in $\left(\dfrac{Q}{P}\right)$ into primes, applying \Eq{(I)} and~\Eq{(II)} gives the equation
\[
\Tag{(2)}
\left(\frac{Q}{P}\right) = \prod_{(q_{i})} \prod_{(p_{k})} \left(\frac{q_{i}}{p_{k}}\right),
\]
\Pg{283} where the product runs over all the prime factors of both~$Q$ and~$P$, whether repeated or distinct.

Third, just as for the Legendre symbol, we have the theorem:
\[
\Tag{(III)}
\text{If}\quad Q \equiv Q'\ (\mod.~P), \quad\text{then}\quad \left(\frac{Q}{P}\right) = \left(\frac{Q'}{P}\right).
\]
For if this congruence holds, then for every prime factor~$p^{(i)}$ of~$P$ we also have $Q \equiv Q'\ (\mod.~p^{(i)})$, and hence $\left(\dfrac{Q}{p^{(i)}}\right) = \left(\dfrac{Q'}{p^{(i)}}\right)$. It follows that we do indeed have
\[
\left(\frac{Q}{P}\right)
  = \prod \left(\frac{Q}{p^{(i)}}\right)
  = \prod \left(\frac{Q'}{p^{(i)}}\right)
  = \left(\frac{Q'}{P}\right).
\]

The two supplementary theorems and the reciprocity law also hold for the general symbol. First, we again have the equation
\[
\Tag{(IV)}
\left(\frac{-1}{P}\right) = (-1)^{\efrac{P-1}{2}};
\]
that is, the symbol is $+1$ or~$-1$ according as $P$ is of the form $4n + 1$ or $4n + 3$. Indeed, by~\Eq{(1)} we have
\[
\left(\frac{-1}{P}\right)
  = \prod \left(\frac{-1}{p}\right) = (-1)^{\oldsum\efrac{p-1}{2}},
\]
and since
\[
P = pp' \dots
  = (1 + (p - 1)) (1 + (p' - 1)) \dots
  \equiv 1 + \sum (p - 1)\ (\mod.~4)
\]
because all the remaining products $(p - 1) (p' - 1) \dots$ are divisible by $4$ at the very least, we get the congruence
\[
\Tag{(3)}
\frac{P - 1}{2} \equiv \sum_{(p)} \frac{p - 1}{2}\ (\mod.~2)
\]
and with it equation~\Eq{(IV)}. The second supplementary theorem is just as easy to prove:
\[
\Tag{(V)}
\left(\frac{2}{P}\right) = (-1)^{\efrac{P^{2}-1}{8}},
\]
\Pg{284} by which $\left(\dfrac{2}{P}\right)$ is $+1$ or~$-1$ according as $P$ is $8n ± 1$ or $8n ± 3$. For here too it follows from~\Eq{(1)} that
\[
\left(\frac{2}{P}\right)
  = \prod \left(\frac{2}{p}\right) = (-1)^{\oldsum \efrac{p^{2}-1}{8}},
\]
and since in this case
\begin{align*}
P^{2} &= p^{2} p'^{2} \dots = (1 + (p^{2} - 1)) (1 + (p'^{2} - 1)) \dots \\
      &\equiv 1 + \sum (p^{2} - 1)\ (\mod.~16)
\end{align*}
because all the remaining products $(p^{2} - 1) (p'^{2} - 1) \dots$ are in fact divisible by $8^{2} = 64$ at the very least, we have here
\[
\Tag{(4)}
\frac{P^{2} - 1}{8} \equiv \sum \frac{p^{2} - 1}{8}\ (\mod.~2),
\]
which proves the second supplementary theorem.

Both supplementary theorems follow at once even more simply from the fact that by \Eq{(8)} on \Seite{262} we have
\[
\left(\frac{PP'}{2}\right) = \left(\frac{P}{2}\right) \left(\frac{P'}{2}\right);
\]
for this gives
\begin{align*}
\left(\frac{P}{2}\right)
  &= \prod \left(\frac{p}{2}\right)
   = \prod \left(\!\left(\frac{-1}{p}\right)\!,
                   \left(\frac{2}{p}\right)\!\right) \\
  &= \left(\prod \left(\frac{-1}{p}\right)\!,
           \prod \left(\frac{2}{p}\right)\!\right)
   = \left(\!\left(\frac{-1}{P}\right)\!, \left(\frac{2}{P}\right)\!\right),
\end{align*}
and since on the other hand by \Eq{(5)} on \Seite{261} we have
\[
\left(\frac{P}{2}\right) = \left((-1)^{\efrac{P-1}{2}},\ (-1)^{\efrac{P^{2}-1}{8}}\Sic{94}\right),
\]
comparing these two expressions for $\left(\dfrac{P}{2}\right)$ does indeed give both supplementary theorems at once.

Finally, if $P$ and~$Q$ are both positive and odd, the reciprocity law holds for the Jacobi symbol as well: \Pg{285}
\[
\Tag{(VI)}
\left(\frac{P}{Q}\right) \left(\frac{Q}{P}\right)
  = (-1)^{\efrac{P-1}{2}·\efrac{Q-1}{2}}.
\]
For if we use the complete factorization~\Eq{(2)} on the two symbols on the left and apply the reciprocity law for the Legendre symbol, we get the equation
\[
\left(\frac{P}{Q}\right) \left(\frac{Q}{P}\right)
  = \prod_{p_{i}} \prod_{q_{k}}
      \left(\!\left(\frac{p_{i}}{q_{k}}\right)
            \left(\frac{q_{k}}{p_{i}}\right)\!\right)
  = (-1)^{\oldsum\oldsum \efrac{p_{i}-1}{2}·\efrac{q_{k}-1}{2}}.
\]
But now {\small
\[
\sum_{p_{i}} \sum_{q_{k}} \frac{p_{i}-1}{2}·\frac{q_{k}-1}{2}
  = \left(\sum \frac{p_{i} - 1}{2}\right)\left(\sum \frac{q_{k} - 1}{2}\right)
  \equiv \frac{P - 1}{2}·\frac{Q - 1}{2}\ (\mod.~2),
\]
}, since by~\Eq{(3)} we have $\sum \dfrac{p_{i} - 1}{2} \equiv \dfrac{P - 1}{2}$, $\sum \dfrac{q_{k} - 1}{2} \equiv \dfrac{Q - 1}{2}\ (\mod.~2)$; so the reciprocity law holds for the Jacobi symbol.

\begin{Examples}
Examples:
\begin{align*}
\left(\frac{425}{907}\right)
  &= \left(\frac{907}{425}\right)
  = \left(\frac{57}{425}\right)
  = \left(\frac{425}{57}\right)
  = \left(\frac{26}{57}\right)  \\
  &= \left(\frac{2}{57}\right) \left(\frac{13}{57}\right)
  = +\left(\frac{13}{57}\right)
  = \left(\frac{57}{13}\right)
  = \left(\frac{5}{13}\right)
  = \left(\frac{3}{5}\right) = -1, \\
\left(\frac{427}{997}\right)
  &= +\left(\frac{997}{427}\right)
  = +\left(\frac{143}{427}\right)
  = -\left(\frac{427}{143}\right)
  = -\left(\frac{-2}{143}\right)\Sic{97} = +1.
\end{align*}
\end{Examples}

The definition given at the beginning of this section presents the Jacobi symbol as a generalization of the Legendre symbol that does not seem altogether natural. Kronecker and Schering found another definition of the same symbol, extremely simple in conception, which defines it by Gauss's lemma in just the same way as the Legendre symbol is defined.

\begin{Theorem}
For if $Q$ and~$P$ are any two positive relatively prime odd numbers and we again reduce the $\pi = \dfrac{P - 1}{2}$ products
\[
Q,\ 2Q,\ 3Q,\ \dots\ \pi Q
\]
modulo~$P$ to their least absolute residues, \Pg{286}
\[
\epsilon_{1} 1',\
\epsilon_{2} 2',\
\epsilon_{3} 3',\ \dots\
\epsilon_{\pi} \pi',
\]
where the $\epsilon_{i}$ are again~$±1$ and $1'$,~$2'$,~$\dots$~$\pi'$ obviously stand for the numbers $1$,~$2$,~$\dots$~$\pi$ in a different order, the equation
\[
\Tag{(5)}
\left(\frac{Q}{P}\right) = \epsilon_{1} \epsilon_{2} \dots \epsilon_{\pi} = (-1)^{\mu},
\]
holds for the Jacobi symbol too, where $\mu$ is again the number of negative least absolute residues.
\end{Theorem}

To prove this theorem, let us temporarily denote that product of signs~\Eq{(5)} by $\left\{\dfrac{Q}{P}\right\}$ and show that it is always equal to $\left(\dfrac{Q}{P}\right)$. First, if $P = p$ is a prime, then, since Gauss's lemma holds in this case, we certainly have
\[
\Tag{(6)}
\left\{\frac{Q}{p}\right\} = \left(\frac{Q}{p}\right).
\]
To prove in general both that $\left\{\dfrac{Q}{P}\right\}$ and $\left(\dfrac{Q}{P}\right)$ are identical and that the reciprocity law holds, it is enough to establish the following three equations for the new symbol:
\begin{align*}
\Tag{(I)}
\left\{\frac{Q'}{P}\right\} \left\{\frac{Q''}{P}\right\}
  &= \left\{\frac{Q'Q''}{P}\right\} \\
\Tag{(II)}
\left\{\frac{Q}{P'}\right\} \left\{\frac{Q}{P''}\right\}
  &= \left\{\frac{Q}{P'P''}\right\} \\
\Tag{(III)}
\left\{\frac{Q}{P}\right\}
  &= (-1)^{\efrac{P-1}{2}·\efrac{Q-1}{2}} \left\{\frac{P}{Q}\right\}.
\end{align*}

For by applying~\Eq{(II)} to the general symbol we get the equation
\[
\left\{\frac{Q}{P}\right\}
  = \prod \left\{\frac{Q}{p_{k}}\right\}
  = \prod \left(\frac{Q}{p_{k}}\right)
  = \left(\frac{Q}{P}\right).
\]

Once the two symbols have thus been shown to be identical, there is no need to prove the reciprocity law~\Eq{(III)} again \Pg{287} if the corresponding proof has already been given for the Jacobi symbol.

But if we prove those three equations directly for $\left\{\dfrac{Q}{P}\right\}$, we have a new proof for the Jacobi symbol~$\left(\dfrac{Q}{P}\right)$, and I will sketch it briefly here. We can confine ourselves to proving \Eq{(I)}~and~\Eq{(III)}, since theorem~\Eq{(II)} follows directly from them. Indeed, the equations
\begin{align*}
\left\{\frac{Q}{P'}\right\} \left\{\dfrac{Q}{P''}\right\}
  &= (-1)^{\efrac{Q-1}{2} \left(\efrac{P'-1}{2} + \efrac{P''-1}{2}\right)}
      \left\{\frac{P'}{Q}\right\} \left\{\dfrac{P''}{Q}\right\} \\
  &= (-1)^{\efrac{Q-1}{2}·\efrac{P'P''-1}{2}} \left\{\dfrac{P'P''}{Q}\right\} \\
  &= (-1)^{\efrac{Q-1}{2}·\efrac{P'P''-1}{2}} (-1)^{\efrac{Q-1}{2}·\efrac{P'P''-1}{2}}
       \left\{\frac{Q}{P'P''}\right\} \\
  &= \left\{\frac{Q}{P'P''}\right\}
\end{align*}
then plainly hold, and this proves theorem~\Eq{(II)} with the help of \Eq{(I)}~and~\Eq{(III)}.

To prove~\Eq{(III)}, we can write each of the $\pi$~congruences
\[
Qh \equiv \epsilon_{h} h'\ (\mod.~P),
\]
just as was done in \Eq{(7^{a})} and~\Eq{(7^{b})} \aSeite{275} for a prime~$P$, in the two forms
\[
Qh = \epsilon_{h} h' + sP,\quad
\frac{Qh}{P} = \epsilon_{h}·\frac{h'}{P} + s;
\]
that is, just as \aaO\ we again have
\[
\epsilon_{h} = \left(\!\left(\frac{Qh}{P}\right)\!\right),
\]
or
\[
\Tag{(7)}
Qh \equiv \left(\!\left(\frac{Qh}{P}\right)\!\right) h'\ (\mod.~P),
\]
because once again $\epsilon_{h} = ±1$ according as the fraction $\dfrac{Qh}{P}$ belongs to the first class~$K^{(+)}$ or to the second~$K^{(-)}$. For Schering's symbol, then, we have as well: \Pg{288}
\[
\Tag{(8)}
\left\{\frac{Q}{P}\right\}
  = \prod_{h=1}^{h=\pi} \left(\!\left(\frac{Qh}{P}\right)\!\right).
\]
Using exactly the same transformations as were applied \aSeite{276} to the same product when $P$ was a prime, we find that in this more general case too we must have
\[
\Tag{(9)}
\left\{\frac{Q}{P}\right\}
  = \sgn \prod \prod \left(\frac{k}{Q} - \frac{h}{P}\right)
       · \prod \prod \left(\frac{1}{2} - \frac{k}{Q} - \frac{h}{P}\right);
\]
for none of those transformations ever used the fact that $P$ was to be a prime. From this expression for Schering's symbol it follows just as \aaO\ that the reciprocity law~\Eq{(III)} holds for this symbol too.

All that remains, then, is to prove that the law~\Eq{(I)}
\[
\left\{\frac{Q'}{P}\right\} \left\{\frac{Q''}{P}\right\}
  = \left\{\frac{Q'Q''}{P}\right\}
\]
holds. If we replace each of the three symbols in this equation by the product of signs~\Eq{(8)} to which it is equal, what we have to show is that we always have
\[
\Tag{(10)}
\prod_{h'=1}^{\pi} \left(\!\left(\frac{h'Q'}{P}\right)\!\right)
  · \prod_{h''=1}^{\pi} \left(\!\left(\frac{h''Q''}{P}\right)\!\right)
  = \prod_{h  =1}^{\pi} \left(\!\left(\frac{h(Q'Q'')}{P}\right)\!\right).
\]
I prove this by showing that each of the $\pi$~factors on the right is the product of one uniquely determined factor from each of the first and second products on the left. Indeed, if $h'$ is any one of the numbers $1$,~$2$,~$\dots$~$\pi$, then
\[
h'(Q'Q'')
  = (h'Q')Q'' \equiv h''Q'' \left(\!\left(\frac{h'Q'}{P}\right)\!\right)\ (\mod.~P),
\]
where $h''$ is uniquely determined by $h'$ in the same sequence of numbers; and since in just the same way
\[
h''Q'' \equiv h \left(\!\left(\frac{h''Q''}{P}\right)\!\right)\ (\mod.~P),
\]
the congruence above gives
\[
h'Q'Q'' \equiv h · \left(\!\left(\frac{h'Q'}{P}\right)\!\right)
                   \left(\!\left(\frac{h''Q''}{P}\right)\!\right)\ (\mod.~P).
\]
\Pg{289} On the other hand, for the same product~$h'Q'Q''$ we have the congruence
\[
h'(Q'Q'') \equiv \bar{h}·\left(\!\left(\frac{h'Q'Q''}{P}\right)\!\right)\ (\mod.~P),
\]
so the two right-hand sides must be congruent modulo~$P$. And since $h$ and~$\bar{h}$ are both positive and less than $\dfrac{P}{2}$, while the other two factors can only be $±1$, we must have $h = \bar{h}$ and also
\[
\left(\!\left(\frac{h'Q'   }{P}\right)\!\right)
\left(\!\left(\frac{h'' Q''}{P}\right)\!\right) =
\left(\!\left(\frac{h'Q'Q''}{P}\right)\!\right).
\]
Finally, since $h''$ runs through the sequence $1$,~$2$,~$\dots$~$\pi$ together with $h'$, these $\pi$~equations do indeed give~\Eq{(10)}; that is, they prove~\Eq{(I)}.

\Sect{11-6}{\S~6.}{The algorithm for determining~$\sqrt{E}\ (p)$.}{§ 6. The algorithm for determining √E (p).}

If $\left(\dfrac{E}{p}\right) = +1\ (p)$, so that $E$~is a square in~$K(p)$, we actually find $\sqrt{E}$ in essentially just the same way as we extract the square root of an ordinary decimal fraction in elementary algebra. For the $p$-adic unit
\[
E = e_{0}\MathOrd{,}e_{1}\,e_{2}\,e_{3}\,e_{4} \dots\ (p)
\]
in question, we first find the initial digit~$x_{0}$ of
\[
\sqrt{E} = x_{0}\MathOrd{,}x_{1}\,x_{2}\,x_{3}\,x_{4} \dots\ (p)
\]
in one of the two possible ways, most simply by trial if $p$ is not too large, otherwise with the help of tables of indices, so that $x_{0}^{2} \equiv e_{0}\ (\mod.~p)$; we then subtract $x_{0}^{2}$ from~$E$. In the resulting difference,
\[
\begin{array}{r*{4}{>{\,}l}}
   & e_{0}\MathOrd{,}&e_{1}&e_{2}& \dots \\
-{}& x_{0}^{2} \\
\cline{2-5}
\multicolumn{1}{r|}{2x_{0}}&0\MathOrd{,}&e'_{1}&e'_{2}& \dots\Strut
\end{array}
\]
divide~$e'_{1}$ by~$2x_{0}$ to get the second digit~$x_{1}$; that is, \Pg{290} find the number~$x_{1}$, uniquely determined modulo~$p$, for which $2x_{0} x_{1} \equiv e'_{1}\ (\mod.~p)$, and then subtract $2x_{0} x_{1}p + x_{1}^{2} p^{2}$ from $0\MathOrd{,}e'_{1}\,e'_{2} \dots$, that is, subtract $2x_{0} x_{1}$ from~$e'_{1}$ and~$x_{1}^{2}$ from~$e'_{2}$. Now take the difference that results,
\[
\begin{array}{*{4}{r}*{4}{@{\,}l}}
 &0, &e'_{1} &      &e'_{2} &e'_{3} &e'_{4}& \dots \\
-&   &2x_{0} &\,x_{1}  &x_{1}^{2} \\
\hline\Strut
 &   &       &      &e''_{2} &e''_{3} &e''_{4}& \dots
\end{array}
\]
and go on in exactly the same way, continuing these operations as far as the problem requires. The method thus really is essentially the same as that for ordinary square-root extraction. Once one of the two values of~$\sqrt{E}$ has been found, the other, $-\sqrt{E}$, follows without further calculation.

The following example may show how simple this rule is. By the first supplementary theorem, a field~$K(p)$ contains the two roots $±i = ±\sqrt{-1}$ of the equation
\[
x^{2} = -1\ (p),
\]
if and only if $\left(\dfrac{-1}{p}\right) = +1$, that is, if $p$ has the form $4n + 1$. We will calculate one of the two values of~$i$ for the domain of~$5$, using what is known as \emph{contracted division} to find the last places. The method can of course be used here too, but as one can readily see, it is much easier to use here than with decimal fractions. This gives the following self-explanatory layout:
\[
\begin{array}{rc*{11}{>{\,}l}l}
i = \sqrt{-1} =&
  \multicolumn{13}{l}{
    \sqrt{4\MathOrd{,}4\,4\,4\,4\dots}
               = 2\MathOrd{,}1\,2\,1\,3\,4\,2\,3\,0\,3\dots\ (5)} \\
&\phantom{\sqrt{}}&
  4 \\
\cline{4-11}\Strut
&&\multicolumn{1}{r<{\,}|}{4}
   &4&4&4&4&\rlap{\dots} \\
&& &4&1& \\
\cline{5-11}\Strut
&& \multicolumn{2}{r<{\,}|}{42}
     &3&4&4&4&4&\rlap{\dots} \\
&& & &3&0&0&1 \\
\cline{6-12}\Strut
&&\multicolumn{3}{r<{\,}|}{424}
       &4&4&3&4&4&4&\rlap{\dots} \\
\Pg{291}
&&\multicolumn{4}{r}{4}
  &2&4&1&&\null \\
\cline{7-13}
&\multicolumn{5}{r<{\,}|}{4242}
  &2&4&2&4&4&4&\dots\Strut \\
&&&&&
  &2&3&3&3&0&2 \\
\cline{8-13}
&\multicolumn{6}{r<{\,}|}{42421}
    &1&4&0&4&2&\dots\Strut \\
&&&&&
  & &1&1&3&1&1&\dots \\
\cline{9-13}
&\multicolumn{7}{r<{\,}|}{4242}
      &3&2&2&1&\dots \\
&&&&&
  & & &3&0&4&0&\dots \\
\cline{10-13}
&\multicolumn{8}{r<{\,}|}{424}
        &2&3&0&\dots\Strut \\
&&&&&
  & & & &2&3&3&\dots \\
\cline{11-13}
&\multicolumn{9}{r<{\,}|}{4}
          &0&2&\dots\Strut \\
&&&&&
  & & & & &0&2&\dots \\
\cline{12-13}\Strut
&&&&&
  & & & & & &0&\dots
\end{array}.
\]

Simply squaring the value of~$i$ found here shows that it is indeed correct through the ninth place after the point. Finally, we have
\[
-i = 3\MathOrd{,}3\,2\,3\,1\,0\,2\,1\,4\,1 \dots\ (5).
\]

\setcounter{footnote}{0}\PaperStart{14}{Chapter Twelve. Quadratic forms.}
\PartTitle{\Pg{292}Chapter Twelve.}{Quadratic forms.}
\Sect{12-1}{\S~1.}{The field~$K(p_{\infty})$ of all real numbers.}{§ 1. The field K(p∞) of all real numbers.}

To study the arithmetic or divisibility properties of all rational numbers, we represented them as $p$-adic numbers, that is, we considered them as elements of the number fields~$K(p)$ corresponding to the individual primes $2$,~$3$,~$5$,~\dots. If, on the other hand, we want to find out how they compare with one another in magnitude, we must consider them in the domain of all real (positive and negative, rational and irrational) numbers. This domain too forms a field if we define addition and multiplication in the usual sense, because then the elementary arithmetic operations can be carried out without restriction and with unique results, and always lead back to real numbers.

Every real number~$A$ can always be expanded in descending powers of any base number $g \geqq 2$, for example $g = 10$. Thus for Ludolph's number~$\pi$ and for the base~$e$ of the natural logarithms, for example, we have
\begin{align*}
\pi &= 3, 1415\dots = 3 + \frac{1}{10} + \frac{4}{10^{2}} + \frac{1}{10^{3}} + \frac{5}{10^{4}} + \dots \\
  e &= 2, 7182\dots = 2 + \frac{7}{10} + \frac{1}{10^{2}} + \frac{8}{10^{3}} + \frac{2}{10^{4}} + \dots,
\end{align*}
just as the expansion of an analytic function of~$z$ in a neighborhood of the point at infinity $(z = \infty)$ proceeds in descending powers of~$z$ or of any linear factor $z - \alpha$.

Because of this analogy I will denote the field of all real quantities by $K(p_{\infty})$ and call the representation of these real quantities \Pg{293} by the corresponding positive or negative decimal fractions \so{their representation for the domain of~$p_{\infty}$}.

Every nonzero real number~$A$ can then be written in one and only one way in the form
\[
\Tag{(1)}
A = (-1)^{\beta} e^{\gamma}\quad (p_{\infty})
\]
in which $\beta = 0$ or~$1$ according as $A$ is positive or negative, and $\gamma$ likewise denotes a uniquely determined real number. Here too we will call $\beta$~\so{the index} and $\gamma$~\so{the principal logarithm of~$A$}, and we will call the system
\[
\Tag{(2)}
\lg A = (\beta, \gamma)\quad (p_{\infty})
\]
\so{the logarithm of~$A$ for the domain of~$p_{\infty}$}.

A number~$A$ is called a \Ord{$\mu$}{th}~\so{power residue for the domain of~$p_{\infty}$} if the equation
\[
\Tag{(3)}
x^{\mu} = A = (-1)^{\beta} e^{\gamma}\quad (p_{\infty})
\]
has at least one real root. If $\mu$ is odd, that equation always has a single real solution; if, on the other hand, $\mu$ is even, it has real solutions if and only if $\beta$ is even, that is, if $A$ is positive, and then it has two.

In particular, we call $A$ a \so{quadratic residue for the domain of~$p_{\infty}$} if the equation
\[
\Tag{(4)}
x^{2} = A\quad (p_{\infty})
\]
has real roots, that is, if $\sqrt{A}$ is real. Here too I will set the symbol $\left(\dfrac{A}{p_{\infty}}\right)$ equal to $+1$,~$-1$, or~$0$, according as $A \neq 0$ and the equation can or cannot be solved in $K(p_{\infty})$, or $A = 0$. Thus for this domain as well, provided $A \neq 0$, we have the equation
\[
\Tag{(5)}
\left(\frac{A}{p_{\infty}}\right) = (-1)^{\beta},
\]
\begin{Theorem}[\noindent]
that is, a real number~$A$ is a quadratic residue or a quadratic nonresidue for the domain of~$p_{\infty}$ according as its index is even \Pg{294} or odd; and here too the number of all roots of~\Eq{(4)} is always equal to
\[
1 + \left(\frac{A}{p_{\infty}}\right).
\]
\end{Theorem}

\Sect{12-2}{\S~2.}{Quadratic forms and their divisors.}{§ 2. Quadratic forms and their divisors.}

I now apply the theory of quadratic residues given in the preceding chapter to a brief investigation of quadratic forms for the domain of a prime~$p$ or of~$p_{\infty}$.

By a \so{quadratic form} we mean any homogeneous polynomial of degree two in several variables,
\[
\Tag{(1)}
f(x_{1}, x_{2}, \dots x_{n})
  = a_{11} x_{1}^{2} + 2 a_{12} x_{1} x_{2} + a_{22} x_{2}^{2} + \dots
  + a_{nn} x_{n}^{2},
\]
whose coefficients are ordinary rational numbers. We distinguish \so{binary}, \so{ternary},~\dots\ quadratic forms by the number~$n$ of these variables, according as $n = 2$,~$3$,~\dots. In what follows we will have to consider almost exclusively binary or ternary forms.

A prime~$p$ is called \so{a divisor of the form~$f(x_{i})$} if we can give the variables~$x_{i}$ $p$-adic numerical values $x_{i} = \xi_{i}$, not all zero, such that
\[
f(\xi_{1}, \xi_{2}, \dots \xi_{n}) = 0\ (p).
\]
Likewise, let $p_{\infty}$~be called \so{a divisor of the form~$f(x_{i})$} if the equation $f(\xi_{1}, \dots \xi_{n}) = 0\ (p_{\infty})$ can be satisfied by $n$ real numbers $\xi_{1}$,~$\dots$~$\xi_{n}$, not all zero. Let us set the symbol
\[
\left(\frac{f(x_{i})}{p}\right) \quad\text{or, respectively}\quad
\left(\frac{f(x_{i})}{p_{\infty}}\right)\quad
\text{equal to~$+1$ or equal to~$-1$}
\]
according as $p$ or~$p_{\infty}$, as the case may be, is a divisor of the quadratic form $f(x_{1}, \dots x_{n})$ or not. The main subject of the investigations that follow is the question of when a given prime~$p$ is a divisor of a given form.

We now consider the form~$f(x_{i})$ under study over one of the fields~$K(p)$ or~$K(p_{\infty})$. \Pg{295}

If we transform the variables~$x_{i}$ into other variables $y_{k}$ by the substitutions
\[
\Tag{(2)}
\begin{alignedat}{3}
x_{1} &= \alpha_{11} y_{1} &&+ \alpha_{12} y_{2} &&+ \dots + \alpha_{1n} y_{n} \\
x_{2} &= \alpha_{21} y_{1} &&+ \alpha_{22} y_{2} &&+ \dots + \alpha_{2n} y_{n} \\
\PadTo{x_{n}}{\vdots} \\
x_{n} &= \alpha_{n1} y_{1} &&+ \alpha_{n2} y_{2} &&+ \dots + \alpha_{nn} y_{n},
\end{alignedat}
\]
in which the $\alpha_{ik}$ belong to the field under consideration, then $f(x_{1}, \dots x_{n})$ goes over into a new form
\[
\Tag{(3)}
g(y_{1}, y_{2}, \dots y_{n})
  = b_{11} y_{1}^{2} + 2 b_{12} y_{1} y_{2} + \dots + b_{nn} y_{n}^{2}
\]
which is called \so{the quadratic form into which $f(x_{i})$ is transformed by the substitution~$(\alpha_{ik})$}. If we can solve equations~\Eq{(2)} for $y_{1}$,~$\dots$~$y_{n}$, then we can also express the $y_{i}$ in terms of the $x_{k}$ in the form
\[
\Tag{(2^{a})}
\begin{alignedat}{3}
y_{1} &= \alpha'_{11} x_{1} &&+ \alpha'_{12} x_{2} &&+ \dots + \alpha'_{1n} x_{n} \\
y_{2} &= \alpha'_{21} x_{1} &&+ \alpha'_{22} x_{2} &&+ \dots + \alpha'_{2n} x_{n} \\
\PadTo{y_{n}}{\vdots} \\
y_{n} &= \alpha'_{n1} x_{1} &&+ \alpha'_{n2} x_{2} &&+ \dots + \alpha'_{nn} x_{n}.
\end{alignedat}
\]
Then not only is $f(x_{i})$ transformed into $g(y_{i})$ by the substitution~$(\alpha_{ik})$, but conversely $g(y_{i})$ is transformed into $f(x_{i})$ by what is called the \so{inverse substitution~$(\alpha'_{ik})$}. Two such forms will be called \so{equivalent}.

To every system of values $(\xi_{1}, \dots \xi_{n})$, equations \Eq{(2)} and~\Eq{(2^{a})} assign a single system $(\eta_{1}, \dots \eta_{n})$, and conversely. In particular, the “zero system” $(0, 0, \dots 0)$ of the~$x_{i}$ corresponds to the zero system $(0, 0, \dots 0)$ of the~$y_{i}$, and conversely.

If $f(x_{i})$ and $g(y_{i})$ are equivalent forms, then $p$ is a divisor of the first if and only if $p$ is also a divisor of the second, and conversely. For if $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ is a nonzero solution of the equation $f(\xi_{i}) = 0$, then for the transformed form and the corresponding nonzero system $(\eta_{1}, \eta_{2}, \dots \eta_{n})$ we have $g(\eta_{i}) = 0$, and conversely.

To decide whether a form~$f(x_{i})$ has a divisor~$p$, we can therefore work with any equivalent form in its place. \Pg{296} We can of course also multiply or divide the form by an arbitrary nonzero number~$a$; after all, $af(\xi_{i})$ is zero if and only if $f(\xi_{i})$ vanishes.

Of the invertible transformations that take $f(x_{i})$ into an equivalent form~$g(y_{i})$, I single out the simplest ones below, which are the only ones we will use in what follows:
\[
\Tag{(I)}
x_{i} = \alpha_{i} y_{i},\quad
y_{i} = \frac{1}{\alpha_{i}} x_{i},\qquad
\begin{Conditions}
(i = 1, 2, \dots n)
\end{Conditions}
\]
where $\alpha_{1}$,~$\alpha_{2}$,~$\dots$~$\alpha_{n}$ are arbitrary nonzero numbers;
\[
\Tag{(II)}
x_{1} = y_{1'},\quad
x_{2} = y_{2'},\ \dots\quad
x_{n} = y_{n'},
\]
where the numbers $1'$,~$2'$,~$\dots$~$n'$ denote an arbitrary permutation of the numbers $1$,~$2$,~$\dots$~$n$. This transformation changes only the order of the variables.
\[
\Tag{(III)}
\begin{alignedat}{5}
x_{1} &= y_{1} + ty_{2} &&           && y_{1} &&= x_{1} - tx_{2} \\
x_{i} &=               &&\ y_{i}\quad && y_{i} &&=               &&\ x_{i}.
\end{alignedat}
\qquad
\begin{Conditions}
(i = 2, 3, \dots n)
\end{Conditions}
\]
This takes $f(x_{i})$ into
\begin{gather*}
\Tag{(4)}
\begin{gathered}
g(y_{1}, \dots y_{n})
  = a_{11} (y_{1} + ty_{2})^{2} + 2a_{12} (y_{1} + ty_{2}) y_{2} + a_{22} y_{2}^{2} + \dots \\
  = a_{11} y_{1}^{2} + 2(a_{12} + ta_{11}) y_{1}y_{2} + (t^{2} a_{11} + 2ta_{12} + a_{22}) y_{2}^{2} + \dots.
\end{gathered} \\
\Tag{(IV)}
\begin{alignedat}{4}
x_{1} &= y_{1} + \alpha y_{2} && && y_{1} &&= \frac{x_{1} + x_{2}}{2} \\
x_{2} &= y_{1} - \alpha y_{2} && && y_{2} &&= \frac{x_{1} - x_{2}}{2\alpha} \\
x_{i} &= &&\ y_{i}\quad && y_{i} &&= &&\ x_{i}.
\end{alignedat}
\qquad
\begin{Conditions}
(i = 3,\dots n)
\end{Conditions}.
\end{gather*}

With these invertible elementary transformations we can always transform the given form~$f(x_{i})$, by a substitution with ordinary rational coefficients, into an equivalent form
\[
\Tag{(5)}
g(y_{i}) = \alpha_{1} y_{1}^{2} + \alpha_{2} y_{2}^{2} + \dots + \alpha_{n} y_{n}^{2}
\]
with rational coefficients that contains only squares of the indeterminates. To begin with, we may assume that $a_{11}$ is nonzero. For if $a_{11} = 0$ but, say, the coefficient~$a_{ii}$ of~$x_{i}^{2}$ is nonzero, then the substitution \Pg{297}
\[
x_{1} = y_{i},\quad
x_{i} = y_{1},\quad
x_{k} = y_{k}\qquad
\begin{Conditions}
(k = 2, \dots n;\ k \neq i)
\end{Conditions}
\]
takes our form into an equivalent form
\[
g(y_{1}, \dots y_{n}) = a_{ii} y_{1}^{2} + \dots
\]
whose first entry is not zero. But if all the diagonal entries are zero, $a_{11} = a_{22} = \dots = a_{nn} = 0$, and, say, $a_{12} \neq 0$, then the substitution
\[
x_{1} = y_{1} + y_{2},\quad
x_{2} = y_{1} - y_{2},\quad
x_{i} = y_{i}\qquad
\begin{Conditions}
(i = 3, 4, \dots n)
\end{Conditions}
\]
gives an equivalent form
\[
g(y_{1}, \dots y_{n}) = 2a_{12} x_{1} x_{2} + \dots = 2a_{12} y_{1}^{2} - \dots,
\]
with the required property. So we can assume from the outset that $a_{11}$ is nonzero. But then we can first make all the entries $a_{12}$,~$a_{13}$,~$\dots$~$a_{1n}$ zero. For if, say, $a_{12}$ is nonzero, then by \Eq{(4)} substitution~\Eq{(III)} with $t = -\dfrac{a_{12}}{a_{11}}$ gives an equivalent form
\[
g(y_{1}, y_{2}, \dots y_{n}) = a_{11} y_{1}^{2} + 0·y_{1} y_{2} + \dots,
\]
and by the corresponding substitutions~\Eq{(III)}
\begin{align*}
y_{1} &= y'_{1} + \tau y'_{3} \\
\DotRow{2}
\end{align*}
the other coefficients $a_{13}$,~$\dots$~$a_{1n}$ can be made zero one after another.

In the form thus changed,
\[
h(z_{1}, \dots z_{n})
  = a'_{11} z_{1}^{2} + \sum_{2}^{n} \sum_{2}^{n} a'_{ik} z_{i} z_{k},
\]
the quadratic form in $z_{2}$,~$z_{3}$,~\dots~$z_{n}$ that is left after we split off the first term can now be transformed in exactly the same way, so that here too the second variable remains only in its square, provided that $a'_{ik} \neq 0$ for even one of the coefficients. We can go on in the same way until the transformed form contains nothing but the squares of the n variables. We can and will therefore assume from the outset that the form~$f(x_{i})$ is given as follows: \Pg{298}
\[
\Tag{(5)}
f(x_{i}) = \alpha_{1} x_{1}^{2} + \alpha_{2} x_{2}^{2} + \dots + \alpha_{n} x_{n}^{2},
\]
where the coefficients~$\alpha_{i}$ are ordinary rational numbers.

We now consider the form~\Eq{(5)} over one of the fields~$K(p)$ or~$K(p_{\infty})$ and ask when the divisor in question, $p$ or~$p_{\infty}$, is a divisor of that form. For simplicity, we assume once and for all that none of the numbers~$\alpha_{i}$ is zero. To begin with, we can take $\alpha_{1} = 1$ from the outset, since otherwise we can simply divide $f$ by the nonzero constant~$\alpha_{1}$. Now let
\[
\alpha_{i} = \epsilon_{i} a_{i}^{2}\ (p),\qquad
\begin{Conditions}
(i = 2, 3, \dots n)
\end{Conditions}
\]
where $a_{i}^{2}$ denotes the greatest square contained in $\alpha_{i}$ in the field~$K(p)$ in question. Then the transformation
\[
a_{i} x_{i} = y_{i}
\]
takes the form~$f(x_{i})$ into the equivalent form
\[
\Tag{(5^{a})}
\begin{aligned}
g(y_{i}) &= \sum \alpha_{i} x_{i}^{2} = \sum \epsilon_{i} (a_{i} x_{i})^{2} \\
         &= y_{1}^{2} + \epsilon_{2} y_{2}^{2} + \dots + \epsilon_{n} y_{n}^{2},
\end{aligned}
\]
and so we can assume from the outset that all the coefficients~$\alpha_{i}$ have been stripped of their square factors.

According as the domain under consideration is $K(p)$,~$K(2)$, or~$K(p_{\infty})$, every nonzero number~$\alpha$ can be written in one of the three forms
\[
\Tag{(6)}
\begin{alignedat}{2}
\alpha &= p^{2a+\delta} w^{2b+\epsilon} e^{2c} = p^{\delta} w^{\epsilon} (p^{a} w^{b} e^{c})^{2} &&(p) \\
\alpha &= 2^{2a+\delta} (-1)^{\epsilon} e^{4\zeta+8c} = 2^{\delta} (-1)^{\epsilon} e^{4\zeta} (2^{a} e^{4c})^{2}\quad && (2) \\
\alpha &= (-1)^{\epsilon} (e^{c})^{2} && (p_{\infty})
\end{alignedat}
\]
where $\delta$,~$\epsilon$,~$\zeta$ can be zero or one; and for the domain of~$2$ we may also replace $e^{4\zeta}$ by $5^{\zeta}$, since the two numbers differ by a dyadic square factor. This gives the theorem:
\begin{Theorem}
Every quadratic form with rational coefficients is, for the domain $K(p)$,~$K(2)$, or~$K(p_{\infty})$, equivalent to what is called a \so{reduced form}:
\[
f(x_{i}) = x_{1}^{2} + \epsilon_{2} x_{2}^{2} + \epsilon_{3} x_{3}^{2} + \dots + \epsilon_{n} x_{n}^{2},
\]
\Pg{299} where the reduced coefficients~$\epsilon$ can take the following forms in the three cases, in order:
\[
\Tag{(7)}
p^{\delta} w^{\epsilon},\quad
2^{\delta} (-1)^{\epsilon} 5^{\zeta},\quad
(-1)^{\epsilon}
\]
with $\delta$,~$\epsilon$,~$\zeta$ zero or one. Only these reduced forms, then, need to be tested for the divisors $p$,~$2$, and~$p_{\infty}$.
\end{Theorem}

We see at once that a form~$f(x_{i})$ has the divisor~$p_{\infty}$ if and only if at least one coefficient satisfies $\epsilon_{i} = -1$. For if, for example, $\epsilon_{2} = -1$, then the equation
\[
x_{1}^{2} - x_{2}^{2} + \epsilon_{3} x_{3}^{2} + \dots + \epsilon_{n} x_{n}^{2} = 0\ (p_{\infty})
\]
has the nonzero solution $(1, 1, 0, \dots 0)$. If, on the other hand, all $\epsilon_{i} = +1$, then for the sum
\[
x_{1}^{2} + x_{2}^{2} + \dots + x_{n}^{2} = 0
\]
the only solution in the domain of the real numbers is obviously $(0, 0, \dots 0)$. The other two cases, in which the divisor is $p$ or $2$, will be examined in detail for binary and ternary forms in the next two sections. Here I will add only one general remark that will be important for what follows.

If the equation
\[
f(x_{i}) = x_{1} ^{2} + \epsilon_{2} x_{2}^{2} + \dots + \epsilon_{n} x_{n}^{2} = 0\ (p)
\]
is to have a solution $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ in the field~$K(p)$, we may always assume that it is integral and that at least one of the quantities $\xi_{i}$ is a unit. Otherwise, after all, we can divide the whole equation $f(\xi_{i}) = 0$ by the square of the greatest common divisor $d$ of $\xi_{1}$,~$\xi_{2}$,~$\dots$~$\xi_{n}$, giving a new solution $\dfrac{\xi_{1}}{d}$,~$\dfrac{\xi_{2}}{d}$,~$\dots$~$\dfrac{\xi_{n}}{d}$ that meets the condition above.

I will now use the results found so far to investigate which prime factors can occur, and which cannot, in rational integers
\[
m = a_{11} \xi_{1}^{2} + 2a_{12} \xi_{1} \xi_{2} + \dots + a_{nn} \xi_{n}^{2}
  = f(\xi_{i})
\]
representable by an \emph{integral} quadratic form. I need consider only the so-called \Pg{300} \so{\Example{16}proper} representations, that is, the integer representations of~$m$ in which $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ have no common divisor. For if these numbers have greatest common divisor~$d$, so that in general $\xi_{i} = d\xi_{i}^{(0)}$, then $m = d^{2}·m_{0}$ must of course be divisible by $d^{2}$, and we get the proper representation
\[
m_{0} = a_{11} \xi_{1}^{(0)2} + 2a_{12} \xi_{1}^{(0)} \xi_{2}^{(0)} + \dots + a_{nn} \xi_{n}^{(0)2}
\]
of $m_{0}$ by the same form.

A prime~$p$ is said to be \so{contained} in a quadratic form $f(x_{1}, x_{2}, \dots x_{n})$ if the form takes a value $m$ divisible by $p$ at some system of values $(\xi_{1}, \xi_{2}, \dots \xi_{n})$ not divisible by $p$.

Here too, if we call two forms $f(x_{i})$~and~$g(y_{i})$ \so{equivalent modulo~$p$} when each can be transformed into the other by a substitution integral modulo~$p$ and by multiplication by an integer not divisible by $p$, we see, exactly as we did \aSeite{295} at the bottom, that equivalent forms contain the same primes.

\Sect{12-3}{\S~3.}{Binary quadratic forms and their divisors.}{§ 3. Binary quadratic forms and their divisors.}

With the simplifying assumptions on the form under study that we found in the previous section, we can now easily decide whether a binary or ternary quadratic form has a given divisor $p$,~$2$, or~$p_{\infty}$. If $f$ is a binary form to begin with, we can always assume that it is given as follows:
\[
\Tag{(1)}
f(x, y) = x^{2} + \epsilon y^{2},
\]
where, for an odd $p$, $\epsilon$ can take only the $4$~values
\[
\Tag{(2)}
1,\quad w,\quad p,\quad pw,
\]
but for $p = 2$ it can have one of the $8$~values
\[
\Tag{(2^{a})}
±1,\quad ±5,\quad ±2,\quad ±2·5,
\]
while for $p = p_{\infty}$ we have $\epsilon = ±1$. Now the equation
\[
x^{2} + \epsilon y^{2} = 0\ (p)
\]
is satisfied if and only if \Pg{301}
\[
\Tag{(3)}
\left(\frac{x}{y}\right)^{2} = -\epsilon\ (p),
\]
that is, if $\left(\dfrac{-\epsilon}{p}\right) = +1$, so that $-\epsilon$ is a $p$-adic square. It follows at once that $p$ certainly cannot be a divisor of the form~$f(x, y)$ if~$\epsilon$, and hence~$-\epsilon$, is divisible by $p$, that is, not a unit. But if $\epsilon$~is a unit, then for an odd~$p$ we must have
\[
\left(\frac{-\epsilon}{p}\right)
  = \left(\frac{-1}{p}\right) \left(\frac{\epsilon}{p}\right)
  = (-1)^{\efrac{p-1}{2}} \left(\frac{\epsilon}{p}\right)
  = +1,
\]
so $\left(\dfrac{\epsilon}{p}\right) = (-1)^{\efrac{p-1}{2}}$. Now since for $\epsilon$ equal to~$1$ or $w$, $\left(\dfrac{\epsilon}{p}\right)$\Sic{100} is~$+1$ or $-1$, respectively, the first or the second of the two forms $x^{2} + y^{2}$ and $x^{2} + wy^{2}$ has the divisor~$p$ according as $p = 4n + 1$ or $4n + 3$, and the other does not.

For $p = 2$, by the theorem \aSeite{260}, of the eight values~\Eq{(2^{a})} of~$-\epsilon$, only $-\epsilon = +1$ is a quadratic residue for~$2$; so only the form $x^{2} - y^{2}$ has the divisor~$2$. Finally, only the form $x^{2} - y^{2}$ has the divisor~$p_{\infty}$.

This gives us the following theorem:
\begin{Theorem}
Of the four, eight, and two binary quadratic forms reduced for the respective domains $p$,~$2$, and~$p_{\infty}$, just one in each case has the corresponding divisor: for an odd $p$, the form $x^{2} + y^{2}$ or $x^{2} + wy^{2}$ according as $p = 4n + 1$ or $4n + 3$; and for $p = 2$ and for $p = p_{\infty}$, the form~$x^{2} - y^{2}$ in both cases.
\end{Theorem}

Every binary quadratic form\footnote {For binary forms it is convenient to denote the middle coefficient by $b\Sic{101}$.}
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
can, provided the two outer coefficients $a$ and~$c$ are not both zero, and assuming, for example, that $a \neq 0$, be written as follows:
\[
\Tag{(4)}
4af(x, y) = (2ax + by)^{2} - (b^{2} - 4ac)y^{2} = \xi^{2} - D\eta^{2},
\]
where
\[
\Tag{(4^{a})}
D = b^{2} - 4ac
\]
\Pg{302} is called \so{the discriminant of the form~$f$}. Thus the form goes over, by the invertible substitution
\[
\Tag{(5)}
\begin{alignedat}{4}
 \xi &= 2ax + b&&y,\qquad & x &= \frac{1}{2a} \xi - \frac{b}{2a}&& \eta \\
\eta &=        &&y,       & y &=                                && \eta
\end{alignedat}
\]
and multiplication by the nonzero number~$4a$, into the form $\xi^{2} - D\eta^{2}$. If we put this in the reduced form $\bar{\xi}^{2} + \epsilon \bar{\eta}^{2}$ and note that $+\epsilon$ then differs from~$-D$ only by a square factor for the domain in question, so that $\left(\dfrac{-\epsilon}{p}\right) = \left(\dfrac{D}{p}\right)$, it follows that the original form has the divisor $p$,~$2$, or~$p_{\infty}$ if and only if for the corresponding symbol we have $\left(\dfrac{D}{p}\right) = +1$. In the case $a = c = 0$ that we excluded before, exactly the same holds: for then the form $f(x, y) = bxy$ has every prime~$p$ as a divisor, since it vanishes for $x = 0$, $y \neq 0$; and since in this case we also have
\[
\left(\frac{D}{p}\right) = \left(\frac{b^{2}}{p}\right) = +1,
\]
this case is no exception to our general result. Thus we have the theorem:
\begin{Theorem}
For the quadratic form $f(x, y) = ax^{2} + bxy + cy^{2}$ we always have the equation
\[
\Tag{(6)}
\left(\frac{f(x, y)}{p}\right) = \left(\frac{D}{p}\right),
\]
when $D = b^{2} - 4ac$ is its discriminant.
\end{Theorem}

Now let
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
be a binary quadratic form, and let $p$~be an odd prime that divides neither its discriminant $D = b^{2} - 4ac$ nor both of its outer coefficients $a$ and~$c$. It then follows from equations~\Eq{(5)} that modulo~$p$ too, $f(x, y)$ is equivalent to the reduced form $\xi^{2} - D\eta^{2}$. And since the congruence \Pg{303}
\[
\xi^{2} - D\eta^{2} \equiv 0\ (\mod.~p)
\]
has a solution besides the obvious one $\xi \equiv \eta \equiv 0$ if and only if $\left(\dfrac{\xi}{\eta}\right)^{2} \equiv D\ (\mod.~p)$, that is, if $\left(\dfrac{D}{p}\right) = +1$, and since exactly the same holds when $a \equiv c \equiv 0\ (\mod.~p)$, so that $f(x, y) \equiv bxy\Sic{102}\ (\mod.~p)$, as we prove in exactly the same way as on the preceding page, we get the theorem:
\begin{Theorem}
For every number properly representable by a binary quadratic form,
\[
m = ax^{2} + bxy + cy^{2}
\]
the only odd prime divisors~$p$, apart from any divisors of the discriminant $D = b^{2} - 4ac$, are primes for which $\left(\dfrac{D}{p}\right) = +1$; there is not a single one for which $\left(\dfrac{D}{p}\right) = -1$.
\end{Theorem}
An integer~$m$ can therefore be properly represented by a quadratic form $f(x, y)$ only if it contains not a single odd prime for which $D$ is a nonresidue.

\begin{Examples}
Examples: If, in particular, $b = 0$, the form $ax^{2} + cy^{2}$ contains only those odd primes~$p$ for which $\left(\dfrac{-4ac}{p}\right) = \left(\dfrac{-ac}{p}\right) = +1$. Thus, for example, the only numbers properly representable by the form $x^{2} + y^{2}$ are those for whose odd prime factors we have $\left(\dfrac{-1}{p}\right) = +1$, that is, those containing only prime factors of the form $4n + 1$. Apart from $2$, the form $x^{2} + 2y^{2}$ contains only primes~$p$ for which $\left(\dfrac{-2}{p}\right) = +1$, and which are therefore, by \Seite{280}~\Eq{(I)}, of the form $8n + 1$ or $8n + 3$. The form $x^{2} - 2y^{2}$ contains, apart from $2$, only prime divisors for which $\left(\dfrac{2}{p}\right) = +1$, hence only primes of the form $8n ± 1$. The form $x^{2} + 3y^{2}$ properly represents only numbers~$m$ for whose odd prime factors other than~$3$ we have $\left(\dfrac{-3}{p}\right) = +1$, so those prime factors are all of the form $6n + 1$, and so on.
\end{Examples}

These theorems allow us, in some cases, to prove with wonderful simplicity the theorem, already mentioned on \Seite{32}, that every arithmetic progression $ax + b$ with $(a, b) = 1$ contains infinitely \Pg{304} many primes; for in these cases we can prove this general theorem in exactly the same way as in Euclid's proof, given on \Seite{30}, that the number of \emph{all} primes is infinite. First I give two cases of this theorem that do not yet require the theory of quadratic forms:

\begin{Examples}
\Item{1)} There are infinitely many primes of the form~$4n - 1$.

For suppose that the number of these primes $3$,~$7$, $11$, $19$,~$\dots$~$p$ were finite and that $p$ were the last of them. The number formed from them,
\[
m = 4(3·7·11· \dots p) - 1
\]
is then odd and of the form~$4n - 1$, so it must have at least one prime factor of that same form. And since it always leaves the remainder~$-1$ when divided by $3$,~$7$,~$\dots$~$p$, there are certainly more primes of this form besides these; our assertion is thus proved.

\Item{2)} There are infinitely many primes of the form~$6n - 1$.

All primes except $3$ are of the form~$6n + 1$ or $6n - 1$. If the number of the latter were finite and $p$ were the last of them, the number formed from them,
\[
m = 6(5·11·17·23 \dots p) - 1
\]
would again be of that same form. So it would have at least one prime factor~$6n - 1$, and we conclude just as before that there must be at least one prime $q = 6n - 1$ larger than $p$.

\Item{3)} There are infinitely many primes $p = 4n + 1$.

For if the number of these primes $5$,~$13$, $17$, $29$,~$\dots$~$p$ were finite and $p$ were the last, then the number
\[
m = (2·5·13 \dots p)^{2} + 1^{2},
\]
being of the form $x^{2} + y^{2}$, would have only divisors of the form~$4n + 1$; and since it is not divisible by any of those listed above, there must certainly be others besides them.

\Item{4)} There are infinitely many primes of the form~$8n + 5$. \Pg{305}

The proof proceeds in exactly the same way as in~\Eq{(3)}. Suppose the number of these primes $5$,~$13$,~$\dots$~$p$ were finite and $p$ were the last of them. The number formed from them,
\[
m = (2·5·13 \dots p)^{2} + 1 = x^{2} + y^{2}
\]
has only divisors of the form~$4n + 1$; so all its prime factors have the form $8n + 1$ or~$8n + 5$. But since it is itself obviously of the form $8n + 5$, at least one of its prime factors must have that same form and must differ from those listed before.
\end{Examples}

In just the same way, by looking at the number
\[
m = (7·13·19 \dots p)^{2} + 3·1^{2},
\]
which by the result at the bottom of \Seite{303} has only prime divisors of the form $6n + 1$ apart from $2$, we see that there must be infinitely many such primes. If $m = (3·11·19·43\Sic{103} \dots p)^{2} + 2·1^{2}$, where the parentheses contain all the primes of the form $8n + 3$ up to a certain $p$, then by \Seite{303} the only prime divisors of $m$ are of the forms $8n + 1$ and $8n + 3$; but since it is itself of the latter form, at least one of its prime factors must have that same form. So there are infinitely many primes of the form $8n + 3$.

The same follows for the primes $8n - 1$ by considering the number $m = (7·23 \dots p)^{2} - 2·1^{2}$, which is itself of the form $8n - 1$ and by \Seite{303} has only prime divisors of the form $8n ± 1$. In the same way we show that there are infinitely many primes in the arithmetic progression $12n - 1$, because the number $m = (11·23·47·59 \dots p)^{2} - 3·1^{2}$, by \Seite{281}~III, has, apart from $2$, only prime factors $12n ± 1$ and must have at least one of the second form, since it is obviously congruent to~$-2$ modulo~$24$ and so is of the form $2(12n - 1)$.

There are infinitely many primes $10n - 1$, because
\[
m = (19·29·59 \dots p)^{2} - 5·1^{2},
\]
as we can easily see from \Seite{281}~IV, has, apart from $2$, only prime factors $10n ± 1$; and since $m$ is itself of the form $20n + 1 - 5 = 4(5n - 1)$, it must have at least one prime factor $q = 10n - 1$.

As already mentioned \aSeite{30}, no one has yet succeeded in proving Dirichlet's theorem on \Pg{306} arithmetic progressions, which we have just treated in special cases, by purely arithmetic means without help from analysis. Such a proof can, however, also be given for the special progressions $ax + 1$ and $ax - 1$, as Genocchi was the first to prove in full in Annali di matematica, Ser.~2, vol.~2, p.~256. More recently Mr. I.~Schur (Sitzungsber.\ d.\ Berl.\ math.\ Ges.\ 1912, p.~40) has given the same proof by elementary means for infinitely many further arithmetic progressions, for example for the progressions
\[
2^{n} x + (2^{n-1} ± 1),\quad
8ax + (2a + 1),\quad
8ax + (4a + 1),\quad
8ax + (6a + 1),
\]
where $a$ may be any squarefree odd number. In general, he proves the following theorem:
\begin{Theorem}
If $b^{2} \equiv 1\ (\mod.~a)$ and we know at least one prime in the progression $ax + b$ that is greater than $\dfrac{\phi(a)}{2}$, then we can conclude by elementary means that the progression $ax + b$ contains infinitely many primes.
\end{Theorem}

We will call a binary form $f(x, y) = ax^{2} + bxy + cy^{2}$ \so{definite} for the domain of a prime~$p$ if it represents only squares or only nonsquares; we will call it \so{indefinite} if it represents both squares and nonsquares. This property too is obviously unchanged under an arbitrary transformation and under multiplication by any unit modulo~$p$. But we consider only the case of an \emph{odd} prime~$p$ that is not a divisor of the discriminant~$D$. Then the following theorem holds:
\begin{Theorem}
An integral form $f(x, y)$, for any given prime~$p$ not dividing $D$, either contains that prime as a divisor or is indefinite for the domain of~$p$.
\end{Theorem}

So I need only show that if $\left(\dfrac{D}{p}\right) = -1$, then $f(x, y)$ represents both squares and nonsquares; and we can give the proof for the form $\xi^{2} - D\eta^{2}$ equivalent to $f(x, y)$. Suppose, for example, that this form represented only nonresidues. We would then get nothing but nonresidues if we took $\xi = 1$, $2$,~$\dots$~$\dfrac{p - 1}{2}$ and set $\eta$ equal to~$1$ each time. Since $\xi^{2}$ then runs through all the incongruent residues \Pg{307} $a_{1}$,~$\dots$~$a_{\efrac{p - 1}{2}}$, and since the $\dfrac{p - 1}{2}$ numbers $(a_{i} - D)$ are obviously all incongruent modulo~$p$, this gives us the $\dfrac{p - 1}{2}$ congruences
\[
a_{i} - D \equiv b_{i}\ (\mod.~p),\qquad
\begin{Conditions}
(i = 1, 2, \dots \frac{p - 1}{2})
\end{Conditions}
\]
where the $a_{i}$ are all the residues and the $b_{i}$ all the nonresidues. But if we add all these congruences and recall from the top of \Seite{267} that $\sum a_{i} \equiv \sum b_{i} \equiv 0\ (\mod.~p)$, we would get $-D·\dfrac{p - 1}{2} \equiv 0\ (\mod.~p)$, contrary to our assumption about~$D$. Since the assumption that the form represents only residues is refuted in exactly the same way, our theorem is completely proved. For $p = 3$, where this proof does not apply, the form $\xi^{2} + \eta^{2}$ also represents both $1$ and $2$, so it is indefinite.

\Sect{12-4}{\S~4.}{Ternary quadratic forms and their divisors.}{§ 4. Ternary quadratic forms and their divisors.}

I turn now to the study of ternary quadratic forms and their divisors. By \Seite{298}~\Eq{(5)} I can assume from the outset that they are given in the form
\[
f(x, y, z) = ax^{2} + by^{2} + cz^{2}
\]
where $a$,~$b$,~$c$ are arbitrary nonzero rational numbers. I will now also write the symbol defined in general \aSeite{294} in the following form:
\[
\Tag{(1)}
\left(\frac{f}{p}\right) = \left(\frac{a, b, c}{p}\right);
\]
it is thus~$±1$ according as the equation $ax^{2} + by^{2} + cz^{2} = 0\ (p)$ has a nonzero solution or not.

We will, and can, also take the same symbol to be equal to~$±1$, according to whether or not the equation $f = 0$ has a solution $(\xi, \eta, \zeta)$ in which \emph{all three} numbers are nonzero. Two of them obviously cannot be zero without the third vanishing as well. But if that equation has a solution $(0, \eta, \zeta)$ in which one of the unknowns vanishes, \Pg{308} for example $x = 0$, we can always derive from it a solution in which all three unknowns are nonzero.

Indeed, if $(\eta, \zeta)$ is a nonzero solution of the equation
\[
b\eta^{2} + c\zeta^{2} = 0,
\]
then both quantities $\eta$ and~$\zeta$ must obviously be nonzero. Now if we are to choose $x$,~$y$,~$z$ so that
\[
ax^{2} + by^{2} + cz^{2} = 0\ (p),
\]
then subtracting the previous equation gives
\[
ax^{2} + b(y^{2} - \eta^{2}) + c(z^{2} - \zeta^{2}) = 0.
\]

Now put $z = \zeta$ and try to choose $x$ and~$y$ so that
\[
ax^{2} + b(y^{2} - \eta^{2}) = 0,
\]
and thus
\[
ax^{2} = b(\eta - y) (\eta + y).
\]
To this end, split $b$ in any way into the product $b = b_{1} b_{2}$ of two integral or fractional factors, and choose $x$ and~$y$ so that
\[
ax = b_{1} (\eta - y),\quad
 x = b_{2} (\eta + y).
\]
Dividing these two equations gives
\[
a = \frac{b_{1}}{b_{2}}·\frac{\eta - y}{\eta + y}, \quad\text{hence}\quad
\frac{\eta - y}{\eta + y} = \gamma,
\]
where we have put
\[
\gamma = \frac{ab_{2}}{b_{1}} = \frac{ab}{b_{1}^{2}}.
\]
Now choose the divisor $b_{1}$ of $b$, which up to this point has been entirely arbitrary, subject only to $\gamma \neq ±1$. Then $y = \eta \dfrac{1 - \gamma}{1 + \gamma}$ is neither zero nor infinite, and the equation above therefore gives the values
\[
x = 2b_{2} \eta·\frac{1}{1 + \gamma},\quad
y = \eta \frac{1 - \gamma}{1 + \gamma},\quad
z = \zeta,
\]
which are all nonzero. \Pg{309}

To decide, just as with binary forms, which ternary forms contain a given prime~$p$, we now write these too in the reduced form
\[
\Tag{(1^{a})}
f = x^{2} + \epsilon_{1} y^{2} + \epsilon_{2} z^{2},
\]
where $\epsilon_{1}$ and $\epsilon_{2}$ are reduced numbers. Here we distinguish two cases: either $\epsilon_{1}$ and~$\epsilon_{2}$ are both units, or at least one of them is divisible by $p$. I will first prove the following theorem:
\begin{Theorem}
If $\epsilon_{1}$ and $\epsilon_{2}$ are both units, then the form~$f$, provided $p$ is odd, always has the divisor~$p$; that is, in this case we always have $\left(\dfrac{1, \epsilon_{1}, \epsilon_{2}}{p}\right) = +1$.
\end{Theorem}

For if we solve the equation $f = 0$ for $x^{2}$, we get
\[
x^{2} = (-\epsilon_{1}) y^{2} + (-\epsilon_{2}) z^{2},
\]
where $(-\epsilon_{1}, -\epsilon_{2})$ are units as well. Now by the theorem proved \aSeite{306}, the binary form on the right either has the divisor~$p$ or is indefinite, that is, it represents both squares and nonsquares. So in either case we can find two nonzero numbers $\eta$ and~$\zeta$ such that
\[
(-\epsilon_{1}) \eta^{2} + (-\epsilon_{2}) \zeta^{2} = \xi^{2}
\]
where $\xi$~is a $p$-adic number, possibly zero. But then
\[
x = \xi,\quad y = \eta,\quad z = \zeta
\]
is a solution of our equation, which proves the assertion above.

Since the coefficients $a$,~$b$,~$c$ differ from the reduced coefficients $1$,~$\epsilon_{1}$,~$\epsilon_{2}$ only by squares and a factor common to all of them, the theorem we have just proved can also be stated in the following more general form:
\begin{Theorem}
If $p$~is an odd prime, then
\[
\Tag{(2)}
\left(\frac{a, b, c}{p}\right) = +1,
\]
\Pg{310} when the coefficients are all of even order or all of odd order.
\end{Theorem}

We can decide the same question almost as easily for the case $p = 2$. If here too $\epsilon_{1}$ and~$\epsilon_{2}$ are units, then they have the form $(-1)^{\gamma_{i}} 5^{\delta_{i}}$, where the $\gamma_{i}$ and~$\delta_{i}$ can be zero or one. If the two indices satisfy $\gamma_{1} = \gamma_{2} = 0$, then $\epsilon_{1} \equiv \epsilon_{2} \equiv 1\ (\mod.~4)$, and for this modulus $f$ in~\Eq{(1^{a})} therefore satisfies the congruence
\[
f(x, y, z) = x^{2} + \epsilon_{1} y^{2} + \epsilon_{2} z^{2}
  \equiv x^{2} + y^{2} + z^{2} \equiv 0\ (\mod.~4).
\]
But since a square $x^{2}$ is congruent to zero or one modulo~$4$ according as $x$ is even or odd, $f(x, y, z)$ can be divisible by $4$ only if $x$,~$y$, and~$z$ are all even; otherwise $x^{2} + y^{2} + z^{2}$ would be congruent to $1$,~$2$, or~$3$. However, by \Seite{299} one of these numbers can always be assumed to be a unit modulo~$2$, and hence odd. This proves that the form~$f$ does not have the divisor $2$ if the indices of $\epsilon_{1}$ and~$\epsilon_{2}$ are both zero. As before, it follows that the general form
\[
f = ax^{2} + by^{2} + cz^{2}
\]
does not have $2$ as a divisor if $a$,~$b$,~$c$ have order numbers that are all even or all odd, and also all have the same index.

If, on the other hand, $\epsilon_{1}$~and~$\epsilon_{2}$ do not both have index zero, so that $a$,~$b$,~$c$ do not all have the same index but their order numbers are all even or all odd, then $2$ is always a divisor of the form~$f$. Indeed, we can then always assume that the coefficients $\epsilon_{1}$~and~$\epsilon_{2}$ do not \emph{both} contain the root of unity~$(-1)$ and do not \emph{both} contain the factor~$5$; for if either were the case, we could multiply $f$ by~$-1$ or by~$5$, as the case may be, and so get an equivalent form that meets our last requirement. But then, by interchanging the variables and multiplying by~$-1$ if necessary, we can bring the reduced forms to one of the three forms
\begin{align*}
&x^{2} + y^{2} - 5z^{2} \\
&x^{2} - y^{2} + 5z^{2} \\
&x^{2} - y^{2} + z^{2},
\end{align*}
all of which have the divisor $2$, since the first vanishes for \Pg{311} the system of values $(1, 2, 1)$ and the last two for $(1, 1, 0)$. When we pass back from the reduced form to the original one, we can state this result in the following theorem:
\begin{Theorem}
If the coefficients $a$,~$b$,~$c$ are all of even order or all of odd order, we have
\[
\Tag{(3)}
\left(\frac{a, b, c}{2}\right) = -1,
\]
if and only if these three numbers have the same indices, that is, if their odd parts $a_{0}$,~$b_{0}$,~$c_{0}$ are congruent modulo~$4$.
\end{Theorem}

If, secondly, for an arbitrary prime~$p$ the coefficients $a$,~$b$,~$c$ are neither all of even order nor all of odd order, we can always assume that one of them, say~$c$, is of odd order and the other two, $a$~and~$b$, are of even order, since in the opposite case the form~$pf$ would meet this requirement. So in this case we can assume that the corresponding reduced form~$f$ has the shape
\[
f(x, y, z) = x^{2} + \epsilon_{1} y^{2} + p \epsilon_{2} z^{2}
\]
where $\epsilon_{1}$~and~$\epsilon_{2}$ are again units. If the equation $f = 0\ (p)$ has any nonzero solution at all, then, as was proved on \Seite{299}, it also has a solution $\xi$,~$\eta$,~$\zeta$ in which these numbers are integral and at least one of them is a unit. Here we see that $\xi$~and~$\eta$ must then both be units. For if, say, $\xi$ were divisible by the prime~$p$, it would follow from the equation
\[
\xi^{2} + \epsilon_{1} \eta^{2} + p \epsilon_{2} \zeta^{2} = 0\ (p)
\]
that $\eta$ too was divisible by $p$, and then the same would have to hold for $\zeta$, since the first two terms would be divisible by $p^{2}$. Now if we first take $p$ to be any odd prime and, on that assumption, read the equation above as a congruence modulo~$p$, we get
\begin{align*}
\xi^{2} + \epsilon_{1} \eta^{2}   &\equiv 0\ (\mod.~p) \\
\left(\frac{\xi}{\eta}\right)^{2} &\equiv -\epsilon_{1}\ (\mod.~p),
\end{align*}
that is, we must then have $\left(\dfrac{-\epsilon_{1}}{p}\right) = +1$. But if this condition \Pg{312} is met, then by the theorem proved \aSeite{301}, $p$ is a divisor of the form $x^{2} + \epsilon_{1} y^{2}$ and hence of the form $x^{2} + \epsilon_{1} y^{2} + p \epsilon_{2} z^{2}$ as well. For if the first has the solution $(\xi, \eta)$, the second has the solution $(\xi, \eta, 0)$.

\begin{Theorem}
Thus the reduced quadratic form $x^{2} + \epsilon_{1} y^{2} + p \epsilon_{2} z^{2}$ has the divisor~$p$ if and only if $\left(\dfrac{-\epsilon_{1}}{p}\right) = +1$.
\end{Theorem}
The general theorem now follows just as before:
\begin{Theorem}
If the coefficients of the form $ax^{2} + by^{2} + cz^{2}\Sic{105}$ are neither all of even order nor all of odd order with respect to the odd prime~$p$, then the form has the divisor~$p$ if and only if
\[
\Tag{(4)}
\left(\frac{-ab}{p}\right) = +1
\]
provided $a$~and~$b$ are the two elements whose order numbers are congruent modulo~$2$.
\end{Theorem}

If, say, $a$~and~$c$ have incongruent order numbers modulo~$2$, then of course $-ac$ is not a square, since this product is of odd order. So we can state the same result in the following symmetric form:
\begin{Theorem}
If $a$,~$b$,~$c$ are neither all of even order nor all of odd order, the odd prime~$p$ is a divisor of~$f$ if and only if at least one of the three symbols
\[
\Tag{(4^{a})}
\left(\frac{-ab}{p}\right),\quad
\left(\frac{-bc}{p}\right),\quad
\left(\frac{-ca}{p}\right)
\]
is equal to $+1$.
\end{Theorem}

Finally, I will look at the conditions under which the corresponding reduced form for the domain of~$2$ has the divisor $2$, that is, when the equation
\[
f = x^{2} + \epsilon_{1} y^{2} + 2\epsilon_{2} z^{2} =0\ (2)
\]
has a solution. Here too it must then have a solution $(\xi, \eta, \zeta)$ in which $\xi$~and~$\eta$ are both odd. But since then
\[
-(\epsilon_{1} \eta^{2} + 2\epsilon_{2} \zeta^{2}) = \xi^{2},
\]
\Pg{313} $f$ has the divisor~$2$ if and only if a unit~$\eta$ and an even or odd number~$\zeta$ can be chosen so that $-(\epsilon_{1} \eta^{2} + 2\epsilon_{2} \zeta^{2})$ is of the form $8n + 1$. But then we have
\[
\eta^{2} \equiv 1,\quad
2\zeta^{2} \equiv 2 \text{ or } 0\ (\mod.~8),
\]
according as $\zeta$ is odd or even; so our condition is met if and only if either $1 + \epsilon_{1}$ or $1 + \epsilon_{1} + 2\epsilon_{2}$ is divisible by $8$. We can also combine these two conditions into the single requirement that
\[
\frac{(1 + \epsilon_{1}) (1 + \epsilon_{1} + 2\epsilon_{2})}{8}
\]
be an even number. Indeed, that quotient is always an integer, since the two even factors in the numerator differ by~$2\epsilon_{2}$, twice an \emph{odd} number. Thus one of these two factors must be divisible by a power of~$2$ higher than the first; the other is then divisible by $2$ but by no higher power. So if the former is divisible by $4$ but by no higher power of two, the highest power of two dividing the whole numerator is exactly~$8$, and the fraction is therefore odd; if, on the other hand, that factor is divisible by $8$ or a higher power of two, the fraction is even. This proves our assertion.

We can now state the result of our investigation in the equation
\[
\Tag{(5)}
\left(\frac{1, \epsilon_{1}, 2\epsilon_{2}}{2}\right)
  = (-1)^{\efrac{(1+\epsilon_{1}) (1+\epsilon_{1}+2\epsilon_{2})}{8}}
\]
or in the following theorem:
\begin{Theorem}
The form $x^{2} + \epsilon_{1} y^{2} + 2\epsilon_{2} z^{2}$ has the divisor~$2$ if and only if $\epsilon_{1}$ or $\epsilon_{1} + 2\epsilon_{2}$ is of the form $8n - 1$.
\end{Theorem}

Here too let us consider the most general case, in which the order numbers of $a$,~$b$,~$c$ in the form
\[
f = ax^{2} + by^{2} + cz^{2}\ (2)
\]
are not all congruent modulo~$2$. If necessary, we can multiply by~$2$ and interchange the variables to make $a$~and~$b$ of even order and $c$ of odd order with respect to~$2$. If $a_{0}$,~$b_{0}$,~$c_{0}$ are then the units belonging to $a$,~$b$,~$c$, $f$ is equivalent to $a_{0} x^{2} + b_{0} y^{2} + 2c_{0} z^{2}$ and hence also to \Pg{314}
\[
x^{2} + \frac{b_{0}}{a_{0}} y^{2} + 2\frac{c_{0}}{a_{0}} z^{2}.
\]
So if we replace $\epsilon_{1}$~and~$\epsilon_{2}$ in~\Eq{(5)} by $\dfrac{b_{0}}{a_{0}}$~and~$\dfrac{c_{0}}{a_{0}}$ and multiply the exponent of~$-1$ by the odd number~$a_{0}^{2}$, we get the general equation
\[
\Tag{(5^{a})}
\left(\frac{a, b, c}{2}\right)
  = (-1)^{\efrac{(a_{0}+b_{0}) (a_{0}+b_{0}+2c_{0})}{8}};
\]
that is, we have the following theorem:
\begin{Theorem}
If in the ternary form $f = ax^{2} + by^{2} + cz^{2}\ (2)$ the order numbers of the three coefficients are not all congruent modulo~$2$, and $a_{0}$,~$b_{0}$,~$c_{0}$ are the units belonging to $a$,~$b$,~$c$, then $f$ has the divisor~$2$ if and only if either $a_{0} + b_{0}$ or $a_{0} + b_{0} + 2c_{0}$ is divisible by $8$, provided $a$~and~$b$ denote the two coefficients whose order numbers are congruent modulo~$2$.
\end{Theorem}

\Sect{12-5}{\S~5.}{The representation of $p$-adic numbers by binary principal forms. The Hilbert symbol. The general decomposition theorem.}{§ 5. The representation of p-adic numbers by binary principal forms. The Hilbert symbol. The general decomposition theorem.}

I now use the theorems derived for ternary forms to settle completely the question of whether a given $p$-adic number~$e$ is representable by what is called the binary \so{principal form} of a given determinant~$d$,
\[
x^{2} - dy^{2}.
\]
If we replace $x$~and~$y$ in the equation
\[
\Tag{(1)}
e = x^{2} - dy^{2}\ (p)
\]
by $\dfrac{x}{z}$~and~$\dfrac{y}{z}$, we see at once that this equation has a solution if and only if the homogeneous equation
\[
\Tag{(1^{a})}
f(x, y, z) = -x^{2} + dy^{2} + ez^{2} = 0\ (p)
\]
\Pg{315} has one too, that is, if the ternary quadratic form~$f(x, y, z)$ has the divisor~$p$, or $\left(\dfrac{-1,d,e}{p}\right) = +1$.

Extending a notation due to Hilbert, we will set the symbol
\[
\Tag{(2)}
\left(\frac{d, e}{p}\right) \quad\text{equal to}\quad \text{$+1$~or~$-1$},
\]
according to whether or not $e$ is representable by the principal form $x^{2} - dy^{2}$ for the domain of~$p$; this notation is to apply both when $p$ is a prime and when $p = p_{\infty}$. The argument we have just made then gives us this equation for the symbol:
\[
\Tag{(2^{a})}
\left(\frac{d, e}{p}\right) = \left(\frac{-1, d, e}{p}\right),
\]
and since we have learned how to find the latter symbol in every case, this completely determines the Hilbert symbol as well.

First, if $p = p_{\infty}$, then by \Seite{299} we have
\[
\Tag{(3)}
\left(\frac{d, e}{p_{\infty}}\right)
  = \left(\frac{-1, d, e}{p_{\infty}}\right)
  = +1 \text{ or } -1,
\]
according as at least one of the two numbers $d$~and~$e$ is positive or both are negative. In the first case, as we can also see directly, the equation $e = x^{2} - dy^{2}$ has a solution in real numbers, and in the second it does not. So here we have the simple equation
\[
\Tag{(3^{a})}
\left(\frac{d, e}{p_{\infty}}\right)
  = (-1)^{\efrac{\sgn d-1}{2}·\efrac{\sgn e-1}{2}};
\]
for the exponent on the right is equal to~$1$ if and only if $d$~and~$e$ are both negative, and is always zero otherwise.

It follows at once that the decomposition equation always holds for the domain of~$p_{\infty}$:
\[
\Tag{(4)}
\left(\frac{d, ee_{1}}{p_{\infty}}\right)
  = \left(\frac{d, e}{p_{\infty}}\right) \left(\frac{d, e_{1}}{p_{\infty}}\right).
\]
For by \Eq{(3^{a})} it corresponds to the equation \Pg{316}
\[
(-1)^{\efrac{\sgn d-1}{2}·\efrac{\sgn (ee_{1})-1}{2}}
  = (-1)^{\left(\efrac{\sgn e-1}{2}+\efrac{\sgn e_{1}-1}{2}\right) \efrac{\sgn d-1}{2}},
\]
which is indeed correct by \Seite{283}~\Eq{(3)}.

Next, if $p$ is an \emph{odd} prime, the results of the preceding section give us the following theorems at once:
\begin{Theorem}
If $d$ and $e$ are both exactly divisible by even powers of the odd prime~$p$, we always have
\[
\Tag{(5)}
\left(\frac{d, e}{p}\right) = \left(\frac{d_{0}, e_{0}}{p}\right) = +1,
\]
where $d_{0}$ and $e_{0}$, here as throughout what follows, denote the units belonging to $d$~and~$e$. That is, in this case $e$ is always representable by the principal form $x^{2} - dy^{2}$.
\end{Theorem}
Indeed, under these assumptions the symbol $\left(\dfrac{-1, d, e}{p}\right)$ is equal to~$+1$ by theorem \Eq{(2)}~\aSeite{309}.

Now for the second case, suppose that $d$~and~$e$ are not both of even order. One of these numbers, or both, may then be of odd order. Since we always have the equation
\[
\Tag{(6)}
\left(\frac{e, d}{p}\right) = \left(\frac{d, e}{p}\right),
\]
it makes no difference which of the two numbers we take to be of odd order and which of even order; in what follows we will always assume that if only one of the two numbers is of odd order, it is $e$.

First, if only $e$ is of odd order, the theorem proved \aSeite{312}~\Eq{(4)} gives
\[
\Tag{(7)}
\left(\frac{d, e}{p}\right)
  = \left(\frac{-1, d, e}{p}\right)
  = \left(\frac{-1, d_{0}, pe_{0}}{p}\right)
  = \left(\frac{d_{0}}{p}\right).
\]

If, on the other hand, $d$~and~$e$ are both of odd order, we get from the same theorem
\[
\Tag{(8)}
\left(\frac{d, e}{p}\right)
  = \left(\frac{-1, d, e}{p}\right)
  = \left(\frac{-1, pd_{0}, pe_{0}}{p}\right)
  = \left(\frac{-d_{0} e_{0}}{p}\right).
\]

\Pg{317} We can sum up what we have found so far in the following theorem:
\begin{Theorem}
If $p$ is an odd prime, the symbol $\left(\dfrac{d, e}{p}\right)$ is equal to~$1$, $\left(\dfrac{d_{0}}{p}\right)$, $\left(\dfrac{-d_{0} e_{0}}{p}\right)$, according as neither, one—namely~$e$—or both of the two numbers $d$ and~$e$ are of odd order with respect to~$p$.
\end{Theorem}

Finally, if $p = 2$, let us first take $d$~and~$e$ to be exactly divisible by even powers of~$2$. Then by theorem \Eq{(3)}~\aSeite{311},
\[
\left(\frac{d, e}{2}\right)
  = \left(\frac{-1, d, e}{2}\right)
  = \left(\frac{-1, d_{0}, e_{0}}{2}\right)
\]
is equal to~$-1$ if and only if $-1$,~$d_{0}$,~$e_{0}$ are congruent modulo~$4$, that is, if $d_{0}$~and~$e_{0}$ are both of the form $4n - 1$. This gives the following theorem:
\begin{Theorem}
If $d$ and $e$ are both of even order modulo~$2$, we always have
\[
\Tag{(9)}
\left(\frac{d, e}{2}\right)
  = \left(\frac{d_{0}, e_{0}}{2}\right)
  = (-1)^{\efrac{d_{0}-1}{2}·\efrac{e_{0}-1}{2}};
\]
for the exponent on the right is odd if and only if $d_{0}$~and~$e_{0}$ are both of the form $4n + 3$.
\end{Theorem}

If, secondly, $e$ is of odd order but $d$ is of even order, then by \Eq{(5^{a})}~\aSeite{314} we have
\[
\Tag{(10)}
\begin{aligned}
\left(\frac{d, e}{2}\right)
  &= \left(\frac{d_{0}, 2e_{0}}{2}\right)
   = \left(\frac{-1, d_{0}, 2e_{0}}{2}\right) \\
  &= (-1)^{\efrac{(d_{0}-1)(d_{0}+2e_{0}-1)}{8}}
   = (-1)^{\efrac{d_{0}^{2}-1}{8}+\efrac{(d_{0}-1)(e_{0}-1)}{4}} \\
  &= \left(\frac{d_{0}, e_{0}}{2}\right) \left(\frac{2}{d_{0}}\right).
\end{aligned}
\]
Finally, if $d\Sic{107}$ and $e\Sic{108}$ are both of odd order, then by the same theorem and by \Eq{(4)}~\aSeite{284} we have
\[
\Tag{(11)}
\begin{aligned}
\left(\frac{d, e}{2}\right)
  &= \left(\frac{2d_{0}, 2e_{0}}{2}\right)
   = \left(\frac{-1, 2d_{0}, 2e_{0}}{2}\right) \\
  &= (-1)^{\efrac{(d_{0}+e_{0})(d_{0}+e_{0}-2)}{8}}
   = (-1)^{\efrac{d_{0}^{2}-1}{8}+\efrac{e_{0}^{2}-1}{8}+\efrac{(d_{0}-1)(e_{0}-1)}{4}} \\
  &= \left(\frac{d_{0}, e_{0}}{2}\right)\! \left(\frac{2}{d_{0} e_{0}}\right).
\end{aligned}
\]

\Pg{318} We can state the result of this last discussion in the following simple theorem:
\begin{Theorem}
The symbol $\left(\dfrac{d, e}{2}\right)$ is equal to
\[
\Tag{(11^{a})}
\left(\frac{d_{0}, e_{0}}{2}\right),\quad
\left(\frac{d_{0}, e_{0}}{2}\right) \left(\frac{2}{d_{0}}\right),\quad
\left(\frac{d_{0}, e_{0}}{2}\right) \left(\frac{2}{d_{0} e_{0}}\right)
\]
according as neither, one—namely $e$—or both of the two numbers $d$~and~$e$ are of odd order with respect to~$2$; and here
\[
\Tag{(11^{b})}
\left(\frac{d_{0}, e_{0}}{2}\right) = (-1)^{\efrac{d_{0}-1}{2}·\efrac{e_{0}-1}{2}}.
\]
\end{Theorem}

With these theorems I can now prove very easily the following main theorem on the decomposition of the Hilbert symbol:
\begin{Theorem}
Whatever the numbers $d$,~$e$,~$e'$ may be, for every domain~$K(p)$ we always have the equation
\[
\Tag{(12)}
\left(\frac{d, ee'}{p}\right)
  = \left(\frac{d, e}{p}\right) \left(\frac{d, e'}{p}\right);
\]
and by the symmetry of the symbol we of course also have the other equation
\[
\Tag{(12^{a})}
\left(\frac{dd', e}{p}\right)
  = \left(\frac{d, e}{p}\right) \left(\frac{d', e}{p}\right).
\]
\end{Theorem}

These theorems are just another way of expressing the following beautiful and simple theorem:
\begin{Theorem}
If $e$,~$e'$,~$e''$ are any three numbers for which
\[
ee'e'' = 1\ (p)
\]
holds, then we always have the equation
\[
\Tag{(13)}
\left(\frac{d, e}{p}\right) \left(\frac{d, e'}{p}\right) \left(\frac{d, e''}{p}\right) = 1.
\]
\end{Theorem}

Indeed, multiplying this equation by $\left(\dfrac{d, e''}{p}\right)$ gives \Pg{319}
\[
\left(\frac{d, e}{p}\right) \left(\frac{d, e'}{p}\right)
  = \left(\frac{d, e''}{p}\right)
  = \raisebox{1ex}{\Bigg(}
      \frac{d, \dfrac{1}{ee'}}{p}
    \raisebox{1ex}{\Bigg)}
  = \raisebox{1ex}{\Bigg(}
      \frac{d, \dfrac{(ee')^{2}}{ee'}}{p}
    \raisebox{1ex}{\Bigg)}
  = \left(\frac{d, ee'}{p}\right).
\]
Conversely, applying~\Eq{(12)} twice gives
\[
\left(\frac{d, e}{p}\right)
\left(\frac{d, e'}{p}\right)
\left(\frac{d, e''}{p}\right)
  = \left(\frac{d, ee'e''}{p}\right)
  = \left(\frac{d, 1}{p}\right) = +1;
\]
for the last symbol is~$+1$, since the equation $-x^{2} + dy^{2} + z^{2} = 0$ always has the solution $(1, 0, 1)$.

So we need only prove \Eq{(13)}. To do this we must distinguish the cases in which $d$ and $e$,~$e'$,~$e''$ are of even or odd order with respect to $p$. I first note that either none or two of the three factors $e$,~$e'$,~$e''$ are of odd order, since their product is equal to~$1$.

Now let $p$ first be an \emph{odd} prime. If $d$ is then of even order, and we first take $e$,~$e'$,~$e''$ all to be of even order as well, our equation holds, for by \Eq{(5)} it becomes
\[
\Tag{(14)}
(+1)(+1)(+1) = +1.
\]
If, on the other hand, with the same assumption on~$d$, $e$ is of even order but $e'$~and~$e''$ are both of odd order, then by \Eq{(7)}~\aSeite{316} the second and third symbols in our equation are equal to~$\left(\dfrac{d_{0}}{p}\right)$, so here the equation reads
\[
\Tag{(14^{a})}
(+1) \left(\frac{d_{0}}{p}\right) \left(\frac{d_{0}}{p}\right)
  = \left(\frac{d_{0}^{2}}{p}\right) = +1.
\]

Next, if $d$ is of odd order but $e$,~$e'$,~$e''$ are of even order, \Eq{(13)} becomes, by the same theorem,
\[
\Tag{(14^{b})}
\left(\frac{e_{0}}{p}\right)
\left(\frac{e'_{0}}{p}\right)
\left(\frac{e''_{0}}{p}\right)
  = \left(\frac{e_{0}e'_{0}e''_{0}}{p}\right)
  = \left(\frac{1}{p}\right) = 1;
\]
and if, finally, $d$ is again of odd order, while we assume that $e$ is of even order and $e'$~and~$e''$ are of odd order, applying \Eq{(8)}~\aSeite{316} to the equation in question gives
\[
\Tag{(14^{c})}
\left(\frac{e_{0}}{p}\right)
\left(\frac{-e'_{0}d_{0}}{p}\right)
\left(\frac{-e''_{0}d_{0}}{p}\right)
  = \left(\frac{e_{0}e'_{0}e''_{0}·d_{0}^{2}}{p}\right) = +1,
\]
\Pg{320} and that completes the proof of our claim for an arbitrary odd prime~$p$.

Second, let $p = 2$. Then by \Eq{(11^{a})}~and~\Eq{(11^{b})}, the first part of the left side of~\Eq{(13)} is the product
\begin{align*}
\left(\frac{d_{0}, e_{0}}{2}\right)
\left(\frac{d_{0}, e'_{0}}{2}\right)
\left(\frac{d_{0}, e''_{0}}{2}\right)
  &= (-1)^{\efrac{d_{0}-1}{2}
            \left(\efrac{e_{0}-1}{2}+\efrac{e'_{0}-1}{2}+\efrac{e''_{0}-1}{2}\right)} \\
  &= (-1)^{\efrac{d_{0}-1}{2}\, \efrac{e_{0} e'_{0} e''_{0}-1}{2}} = +1,
\end{align*}
since the product of the units corresponding to $e$,~$e'$,~$e''$ is of course also equal to~$1$. So we need only show that the product of the additional factors that still enter into~\Eq{(13)},
\[
\Tag{(15)}
1,\quad \left(\frac{2}{d_{0}}\right),\quad \left(\frac{2}{d_{0} e_{0}}\right),
\]
is also equal to~$+1$ on its own. This last proof, however, is word for word the same as the one we gave before for an odd $p$, for there, in the same cases, the values of all the symbols appearing in~\Eq{(13)} were
\[
\Tag{(15^{a})}
1,\quad \left(\frac{d_{0}}{p}\right),\quad \left(\frac{-d_{0} e_{0}}{p}\right),
\]
and since exactly the same theorems hold for multiplying the symbols in~\Eq{(15^{a})} as for those listed in~\Eq{(15)}, our equation holds here too in the four cases we distinguished. In fact, just as in \Eq{(14)},~\Eq{(14^{a})},~\Eq{(14^{b})} and~\Eq{(14^{c})}, we get the following for the product of the additional factors in each case:
\begin{Theorem}
\Item{1.} $d$ of even order and $e$,~$e'$,~$e''$ of even order:
\[
\Tag{(16)}
(+1)(+1)(+1) = +1.
\]

\Item{2.} $d$ of even order, $e$ of even order, $e'$,~$e''$ of odd order:
\[
\Tag{(16^{a})}
(+1) \left(\frac{2}{d_{0}}\right) \left(\frac{2}{d_{0}}\right) = +1.
\]

\Item{3.} $d$ of odd order, $e$,~$e'$,~$e''$ of even order:
\[
\Tag{(16^{b})}
\left(\frac{2}{e_{0}}\right) \left(\frac{2}{e'_{0}}\right) \left(\frac{2}{e''_{0}}\right) = +1.
\]

\Pg{321} \Item{4.} $d$ of odd order, $e$ of even order, but $e'$~and~$e''$ of odd order:
\[
\left(\frac{2}{e_{0}}\right)
\left(\frac{2}{e'_{0} d_{0}}\right)
\left(\frac{2}{e''_{0} d_{0}}\right) = +1.
\]
\end{Theorem}

Since we have already proved \Eq{(12)} for the domain of~$p_{\infty}$ \aSeite{315} in~\Eq{(4)}, we have now established the decomposition equation~\Eq{(13)} completely for the domains of $p$,~$2$,~$p_{\infty}$.

\Sect{12-6}{\S~6.}{A fundamental theorem for the theory of ternary quadratic forms.}{§ 6. A fundamental theorem for the theory of ternary quadratic forms.}

We can now prove a fundamental theorem in the theory of ternary quadratic forms that contains the reciprocity law together with its supplementary theorems as a special case and is one of the most important foundations of the theory of quadratic number fields. It also shows the close connection among the domains $K(2)$,~$K(p)$,~$K(p_{\infty})$, which have been introduced into arithmetic here for the first time. The theorem can be stated as follows:
\begin{Theorem}
Every ternary quadratic form
\[
f(x_{1}, x_{2}, x_{3})
  = a_{11} x_{1}^{2} + 2a_{12} x_{1} x_{2} + \dots + a_{33} x_{3}^{2}
\]
with rational coefficients always has a finite, and indeed an even, number of nondivisors. Or, what amounts to the same thing, the product
\[
\prod_{(p)} \left(\frac{f(x_{1}, x_{2}, x_{3})}{p}\right)
\]
taken over all places $p$,~$2$,~$p_{\infty}$ is always equal to~$+1$.
\end{Theorem}

In proving this theorem we may assume that by an invertible transformation and multiplication by a nonzero rational number the form~$f$ has been brought to the form
\[
f = -x^{2} + dy^{2} + ez^{2},
\]
\Pg{322} whose coefficients $d$~and~$e$ are rational integers. So for the product all we need to show is that
\[
\prod_{(p)} \left(\frac{d, e}{p}\right) = +1.
\]
I first note that all the factors in this product for which $p$ is odd and divides neither~$d$ nor~$e$ are certainly equal to~$+1$, so they can be left out. Thus only finitely many factors need be considered in any given case, namely the odd prime factors of $d$~or~$e$, and possibly also $2$~and~$p_{\infty}$.

The proof of this theorem rests solely on the decomposition theorem for the symbol $\left(\dfrac{d, e}{p}\right)$ that we discussed before. Indeed, if $d = d_{1} d_{2}$ is any factorization of~$d$ into two integer factors, one of which may also be $-1$, then
\[
\prod_{(p)} \left(\frac{d_{1} d_{2}, e}{p}\right)
  = \prod_{(p)} \left(\frac{d_{1}, e}{p}\right)
  · \prod_{(p)} \left(\frac{d_{2}, e}{p}\right).
\]
So our theorem is proved for $d = d_{1} d_{2}$ once we know it holds for $d = d_{1}$ and $d = d_{2}$. Now we can keep factoring both $d$ and $e$ until all the factors are either primes or~$-1$, so we see that the theorem will be proved for every pair~$(d, e)$ once we have shown that the following seven simplest products
\begin{gather*}
\prod_{(p)} \left(\frac{-1, -1}{p}\right),\quad
\prod_{(p)} \left(\frac{-1,  2}{p}\right),\quad
\prod_{(p)} \left(\frac{-1,  q}{p}\right),\\
\prod_{(p)} \left(\frac{ 2,  2}{p}\right),\quad
\prod_{(p)} \left(\frac{ 2,  q}{p}\right),\\
\prod_{(p)} \left(\frac{ q,  q}{p}\right),\quad
\prod_{(p)} \left(\frac{ q,  r}{p}\right)
\end{gather*}
are all equal to $+1$, where $q$~and~$r$ are arbitrary odd primes. But those seven special cases follow at once from the supplementary theorems and the reciprocity law, once we bear in mind that, apart from the symbols with “denominator” $2$~and~$p_{\infty}$, we need consider only the symbols for which $p$ divides $d$~or~$e$. Only in the first product does~$p_{\infty}$ \Pg{323} need to be considered, for here by \Eq{(3^{a})} \aSeite{315} we have $\left(\dfrac{-1, -1}{p_{\infty}}\right) = -1$; for all the others the corresponding factor is~$+1$, since in every one of these cases at least one of the two numbers $d$~and~$e$ is positive. Recall once more that for two odd numbers $a$~and~$b$ the symbol $\left(\dfrac{a, b}{2}\right)$ is equal to~$+1$ if at least one of these numbers is of the form $4n + 1$, and to~$-1$ otherwise. So from the formulas \aSeite{317} we readily get the equations
\begin{alignat*}{2}
\tag*{(1)} &
\prod \biggl(\frac{-1, -1}{p}\biggr)
  &&= \biggl(\frac{-1, -1}{p_{\infty}}\biggr)
      \biggl(\frac{-1, -1}{2}\biggr) = (-1)(-1) = +1 \\
\tag*{(2)} &
\prod \biggl(\frac{-1, 2}{ p}\biggr)
  &&= \biggl(\frac{-1, 2}{ 2}\biggr)
    = \biggl(\frac{-1,+1}{ 2}\biggr) \biggl(\frac{2}{-1}\biggr)
    = (+1)(+1) = +1 \\
\tag*{(3)} &
\prod \biggl(\frac{-1, q}{p}\biggr)
  &&= \biggl(\frac{-1, q}{2}\biggr)
      \biggl(\frac{-1, q}{q}\biggr)
    = (-1)^{\efrac{q-1}{2}} \biggl(\frac{-1}{q}\biggr) = +1 \\
\tag*{(4)} &
\prod \biggl(\frac{2, 2}{p}\biggr)
  &&= \biggl(\frac{2, 2}{2}\biggr)
    = \biggl(\frac{1, 1}{2}\biggr) \biggl(\frac{2}{1}\biggr) = +1 \\
\tag*{(5)} &
\prod \biggl(\frac{2, q}{p}\biggr)
  &&= \biggl(\frac{2, q}{2}\biggr)
      \biggl(\frac{2, q}{q}\biggr)
    = \biggl(\frac{1, q}{2}\biggr)
      \biggl(\frac{2}{q}\biggr)
      \biggl(\frac{2}{q}\biggr) = +1 \\
\tag*{(6)} &
\prod \biggl(\frac{q, q}{p}\biggr)
  &&= \biggl(\frac{q, q}{2}\biggr)
      \biggl(\frac{q, q}{q}\biggr)
    = (-1)^{\bigl(\efrac{q-1}{2}\bigr)^{2}} \biggl(\frac{-1}{q}\biggr) = +1 \\
\tag*{(7)} &
\prod \biggl(\frac{q, r}{p}\biggr)
  &&= \biggl(\frac{q, r}{2}\biggr)
      \biggl(\frac{q, r}{q}\biggr)
      \biggl(\frac{q, r}{r}\biggr)
    = (-1)^{\efrac{q-1}{2}·\efrac{r-1}{2}} \biggl(\frac{r}{q}\biggr) \biggl(\frac{q}{r}\biggr)
    = +1.
\end{alignat*}

This completes the proof of this fundamental theorem. We see that, besides the \Example{14}decomposition theorem for the symbol $\left(\dfrac{d, e}{p}\right)$, it presupposes the supplementary theorems and the reciprocity law in full.

Conversely, this theorem gives a new proof of the two supplementary theorems and of the reciprocity law for the Jacobi–Legendre \Pg{324} symbol. We will generalize it further by allowing the “denominator” as well as the “numerator” to be positive or negative; we will then always take
\[
\Tag{(8)}
\left(\frac{Q}{-P }\right) =
\left(\frac{Q}{ P }\right) =
\left(\frac{Q}{|P|}\right)
\]
to hold, so that in general, when $P = ±pp' \dots$, we have
\[
\left(\frac{Q}{P}\right) = \prod_{p} \left(\frac{Q}{p}\right).
\]

Now if
\[
P = ±pp' \dots,\quad
Q = ±qq' \dots
\]
are two arbitrary odd, relatively prime numbers, applying our fundamental theorem to the three quadratic forms
\begin{alignat*}{2}
&-x^{2} - \PadTo[r]{Qy^{2}}{ y^{2}} &&+ Pz^{2} \\
&-x^{2} + \PadTo[r]{Qy^{2}}{2y^{2}} &&+ Pz^{2} \\
&-x^{2} +                   Qy^{2}  &&+ Pz^{2}
\end{alignat*}
gives the three equations
\begin{align*}
1 &= \prod_{(p)} \left(\frac{-1,P}{p}\right)
   = \left(\frac{-1, P}{p_{\infty}}\right) \left(\frac{-1, P}{2}\right)
   \prod_{p/P} \left(\frac{-1, P}{p}\right) \\
  &= (-1)^{\efrac{\sgn P-1}{2}+\efrac{P-1}{2}}
   · \prod_{p/P} \left(\frac{-1}{p}\right)
   = (-1)^{\efrac{|P|-1}{2}} \left(\frac{-1}{P}\right), \dbrk
1 &= \prod_{(p)} \left(\frac{2, P}{p}\right)
   = \left(\frac{2, P}{2}\right) \prod_{p/P} \left(\frac{2, P}{p}\right)
   = (-1)^{\efrac{P^{2}-1}{8}} \left(\frac{2}{P}\right), \dbrk
1 &= \prod_{(p)} \left(\frac{Q, P}{p}\right)
   = \left(\frac{Q, P}{p_{\infty}}\right) \left(\frac{Q, P}{2}\right)
     \prod_{p/P} \left(\frac{Q, P}{p}\right)
     \prod_{q/Q} \left(\frac{Q, P}{q}\right) \\
  &= (-1)^{\efrac{\sgn P-1}{2}·\efrac{\sgn Q-1}{2}+\efrac{P-1}{2}·\efrac{Q-1}{2}}
     \left(\frac{Q}{P}\right) \left(\frac{P}{Q}\right);
\end{align*}
that is, for this generalized Jacobi–Legendre symbol we have the equations \Pg{325}
\[
\Tag{(9)}
\begin{alignedat}{2}
&\left(\frac{-1}{P}\right) &&= (-1)^{\efrac{|P|-1}{2}}  \\
&\left(\frac{ 2}{P}\right) &&= (-1)^{\efrac{P^{2} -1}{8}} \\
&\left(\frac{ Q}{P}\right)
  &&= (-1)^{\efrac{\sgn P-1}{2}·\efrac{\sgn Q-1}{2}+\efrac{P-1}{2}·\efrac{Q-1}{2}}
 \left(\frac{ P}{Q}\right).
\end{alignedat}
\]

So for this general symbol the ordinary reciprocity law holds if at least one of the two numbers $P$~and~$Q$ is positive. But if both are negative, the sign that otherwise applies must also be multiplied by~$-1$. For example,
\[
\left(\frac{-13}{-7}\right) = -\left(\frac{-7}{-13}\right),\quad
\left(\frac{ 13}{-7}\right) = +\left(\frac{-7}{ 13}\right),
\]
since $(-7)$ is of the form $4n + 1$.

\Sect{12-7}{\S~7.}{On the representation of rational numbers by binary forms.}{§ 7. On the representation of rational numbers by binary forms.}

I apply the fundamental theorem proved in the preceding section to the question of whether a rational number~$m$ is representable by an arbitrary binary form
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
with nonzero discriminant $D = b^{2} - 4ac$, for an arbitrary domain~$K(p)$.

Now the equation
\[
\Tag{(1)}
m = f(x, y) = ax^{2} + bxy + cy^{2}\ (p)
\]
has a solution if and only if the corresponding equation
\[
\Tag{(1^{a})}
f(x, y, z) = ax^{2} + bxy + cy^{2} - mz^{2} = 0\ (p)
\]
has one, that is, if the ternary form $f(x, y, z)$ has the divisor~$p$. For every solution $(\xi, \eta)$ of~\Eq{(1)} gives a solution $(\xi, \eta, 1)$ of~\Eq{(1^{a})}, and conversely every triple of values $(\xi, \eta, \zeta)$ \Pg{326} that satisfies \Eq{(1^{a})} and in which, by the theorem \aSeite{308}, we may assume that $\zeta \neq 0$, gives a solution $x = \dfrac{\xi}{\zeta}$, $y = \dfrac{\eta}{\zeta}$ of~\Eq{(1)}.

Now if we apply our fundamental theorem \aSeite{321} to the ternary form~\Eq{(1^{a})}, we get the following simple theorem:
\begin{Theorem}
The number of fields~$K(p)$ in which a given rational number~$m$ cannot be represented by a given binary form with nonzero discriminant is finite and always even.
\end{Theorem}

The condition
\[
\Tag{(2)}
\left(\frac{f(x, y, z)}{p}\right) = +1
\]
for $m$ to be representable by $f(x, y)$ can now easily be expressed in terms of the Hilbert symbol. To begin with, we may assume that at least one of the two outer coefficients $a$~and~$c$ of $f(x, y)$ is not zero. For otherwise we could use the substitution \Eq{(IV)} \aSeite{296}, $x = \xi + \eta$, $y = \xi - \eta$, to transform $f(x, y) = bxy$ into the equivalent form $b\xi^{2} - b\eta^{2}$. Now if, say, $a \neq 0$, then
\begin{align*}
-4a f(x, y, z)
  &= -(2ax + by)^{2} + (b^{2} - 4ac)y^{2} + 4amz^{2} \\
  &= -\xi^{2} + D\eta^{2} + 4am\zeta^{2},
\end{align*}
if we set
\[
2ax + by = \xi,\quad y = \eta,\quad z = \zeta.
\]
So by \Eq{(2)} the necessary and sufficient condition for $m$ to be representable by $f(x, y)$ for the domain of~$p$ is
\[
\Tag{(2^{a})}
\left(\frac{D, 4am}{p}\right) = \left(\frac{D, am}{p}\right) = +1
\]
or
\[
\Tag{(2^{b})}
\left(\frac{D, m}{p}\right) = \left(\frac{D, a}{p}\right).
\]

All rational numbers~$m$, whether integers or fractions, that are representable by a given form $f(x, y)$ for a given domain $K(p)$ form \Pg{327} a self-contained domain $(m, m', \dots)$. So by \Eq{(2^{b})} the symbol $\left(\dfrac{D, m}{p}\right)$ has one and the same value for all and only these numbers, and this value can be $±1$. I denote it by $C_{p}$ and call it \so{the character of the form~$f(x, y)$ with respect to~$p$}. For $p_{\infty}$,~$2$, and every odd prime~$p$, each form~$f$ has a uniquely determined character. In each case it is easy to find it by choosing a suitable number~$\bar{m}$ representable by $f$ and calculating the symbol $\left(\dfrac{D, \bar{m}}{p}\right)$. In particular, for example, we may take $\bar{m}$ to be one of the following three numbers:
\[
\Tag{(3)}
a = f(1, 0),\quad a + b + c = f(1, 1),\quad c = f(0, 1).
\]

For any given form~$f(x, y)$, its characters are equal to~$-1$ in only a finite, and indeed an even, number of domains~$K(p)$. For if $m$ is any rational number representable by $f(x, y)$, then in every domain $\left(\dfrac{D, m}{p}\right) = C_{p}$, so the fundamental theorem for the Hilbert symbol gives the equation
\[
\Tag{(4)}
\prod_{p} \left(\frac{D, m}{p}\right) = \prod C_{p} = +1,
\]
which proves our claim.

Since the value of the symbol $\left(\dfrac{D, m}{p}\right)$ is unchanged if either $D$ or~$m$ is multiplied or divided by a $p$-adic square, we can replace $D$~and~$m$ in the symbol by their corresponding reduced values \Eq{(7)} \aSeite{299}. Indeed, if we write, according as the domain in question is $K(p_{\infty})$,~$K(p)$ or~$K(2)$,
\[
\Tag{(5)}
\begin{alignedat}{3}
D &= (-1)^{\beta} D_{0}^{2},                            &m &= (-1)^{\beta'} m_{0}^{2}                         &&(p_{\infty}) \\
D &= p^{\alpha} w^{\beta} D_{0}^{2},                    &m &= p^{\alpha'} w^{\beta'} m_{0}^{2}                &&(p) \\
D &= 2^{\alpha} (-1)^{\beta} 5^{\gamma} D_{0}^{2},\quad &m &= 2^{\alpha'} (-1)^{\beta'} 5^{\gamma'}m_{0}^{2}\ &&(2),
\end{alignedat}
\]
where in each case $\alpha$,~$\beta$,~$\gamma$ as well as $\alpha'$,~$\beta'$,~$\gamma'$ can be either $0$~or~$1$, we get the following equations in the three cases: \Pg{328}
\[
\Tag{(6)}
\begin{aligned}
\left(\frac{D, m}{p_{\infty}}\right) &= \left(\frac{(-1)^{\beta}, (-1)^{\beta'}}{p_{\infty}}\right) \\
\left(\frac{D, m}{p}\right)          &= \left(\frac{p^{\alpha} w^{\beta}, p^{\alpha'} w^{\beta'}}{p}\right)\\
\left(\frac{D, m}{2}\right)          &= \left(\frac{2^{\alpha} (-1)^{\beta} 5^{\gamma}, 2^{\alpha'} (-1)^{\beta'} 5^{\gamma'}}{2}\right).
\end{aligned}
\]
Finally, if we apply the decomposition theorem to these symbols, bearing in mind that by the formulas \aSeite{317} we have the equations
\[
\tag*{(7)}
\begin{gathered}
\makebox[0pt][c]{$\displaystyle
\left(\frac{-1, -1}{p_{\infty}}\right) = -1,\quad
\left(\frac{p, p}{p}\right) = \left(\frac{-1}{p}\right),\quad
\left(\frac{p, w}{p}\right) = -1,\quad
\left(\frac{w, w}{p}\right) = +1$,} \\
\left(\frac{2, 2}{2}\right) = +1,\quad
\left(\frac{2, -1}{2}\right) = +1,\quad
\left(\frac{-1, -1}{2}\right) = -1, \\
\left(\frac{-1, 5}{2}\right) = +1,\quad
\left(\frac{2, 5}{2}\right) = -1,\quad
\left(\frac{5, 5}{2}\right) = +1,
\end{gathered}
\]
then from~\Eq{(6)} we get the following equations:
\[
\tag*{(8)}
\begin{aligned}
\left(\frac{D, m}{p_{\infty}}\right)
  &= \left(\frac{-1, -1}{p_{\infty}}\right)^{\beta\beta'} = (-1)^{\beta\beta'} \\
\left(\frac{D, m}{p}\right)
  &= \left(\frac{p, p}{p}\right)^{\alpha\alpha'}
     \left(\frac{p, w}{p}\right)^{\alpha\beta'+\alpha'\beta}
     \left(\frac{w, w}{p}\right)^{\beta\beta'} \\
  &= \left(\frac{-1}{p}\right)^{\alpha\alpha'} (-1)^{\alpha\beta'+\beta\alpha'}
   = (-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'} \\
\left(\frac{D, m}{2}\right)
  &= \left(\frac{2, 2}{2}\right)^{\alpha\alpha'}
   · \left(\frac{2, -1}{2}\right)^{\alpha\beta'+\beta\alpha'}
     \left(\frac{-1, -1}{2}\right)^{\beta\beta'}
   · \left(\frac{2, 5}{2}\right)^{\alpha\gamma'+\alpha'\gamma} \\
  &{}· \left(\frac{-1, 5}{2}\right)^{\beta\gamma'+\beta'\gamma}
     \left(\frac{5, 5}{2}\right)^{\gamma\gamma'}
   = (-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}.
\end{aligned}
\]
We see at once from these equations that in all three cases our symbol is equal to~$+1$ for \so{every}~$m$, that is, for every system of exponents~$(\beta')$ or~$(\alpha', \beta')$ or~$(\alpha', \beta', \gamma')$, if and only if the exponents~$(\beta)$ or~$(\alpha, \beta)$ or~$(\alpha, \beta, \gamma)$ belonging to $D$ are all zero, that is, if $D = D_{0}^{2}$ is a square for the domain in question.

If, on the other hand, even one of the exponents in the systems $(\beta)$,~$(\alpha, \beta)$,~$(\alpha, \beta, \gamma)$ belonging to~$D$ is not zero and so is equal to~$1$, it is easy to see \Pg{329} that among all possible systems of values $(\beta')$,~$(\alpha', \beta')$,~$(\alpha', \beta', \gamma')$ for $m$, the powers
\[
(-1)^{\beta\beta'},\quad
(-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'},\quad
(-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}
\]
are equal to~$+1$ for exactly half, and to $-1$ for the other half. Indeed, suppose, for example, that for the domain~$K(2)$ one of the exponents of~$D$, say~$\gamma$, is equal to~$1$, while $\alpha$~and~$\beta$ can be arbitrary, and that we want
\[
\left(\frac{D, m}{2}\right) = (-1)^{\beta\beta'+\alpha\gamma'+\alpha'} = (-1)^{\epsilon}
\]
where $\epsilon = 0$ or~$1$. Then the congruence
\[
\beta\beta' + \alpha\gamma' + \alpha' \equiv \epsilon\ (\mod.~2)
\]
determines $\alpha'$ uniquely from $\beta'$~and~$\gamma'$, since it gives
\[
\alpha' \equiv \epsilon + \beta\beta' + \alpha\gamma'\ (\mod.~2).
\]
Thus the systems of exponents $(\alpha', \beta', \gamma')$ corresponding to each of the two values $0$~and~$1$ of~$\epsilon$ are precisely
\[
(\alpha', \beta', \gamma') = (\epsilon + \beta\beta' + \alpha\gamma', \beta', \gamma'),
\]
where $\beta'$ and $\gamma'$ can be either $0$~or~$1$. This does indeed give four different systems of exponents for $\epsilon = 0$ and four for $\epsilon = 1$.

Now by the theorem just proved in \Eq{(2^{b})}~\aSeite{326}, the symbol $\left(\dfrac{D, m}{p}\right)$ has one and the same value~$C_{p}$ for all and only those numbers~$m$ that are representable by $f(x, y)$ within $K(p)$. So if $D = D_{0}^{2}$ is a square for $K(p)$, the symbol is equal to~$+1$ for every number~$m$. In this case, then, we certainly have $C_{p} = +1$, and every rational number~$m$ is representable by $f(x, y)$ for $K(p)$. If, on the other hand, $D$ is not a square within $K(p)$, then by the theorem just proved the symbol $\left(\dfrac{D, m}{p}\right)$ is equal to~$+1$ for one half of all the number classes and to~$-1$ for the other half. So according as the corresponding $C_{p}$ has one value or the other, only one half or only the other half of all rational numbers~$m$ are representable by the form~$f(x, y)$. To find the value of~$C_{p}$ in any case, we take any \Pg{330} number~$\bar{m}$ representable by $f(x, y)$, say $a$,~$c$, or $a + b + c$, find its system of exponents $(\bar{\beta})$,~$(\bar{\alpha}, \bar{\beta})$, or $(\bar{\alpha}, \bar{\beta}, \bar{\gamma})$, and then read off from~\Eq{(8)} the value of
\[
C_{p} = \left(\frac{D, \bar{m}}{p}\right).
\]

I will call a form $f(x, y)$ \so{indefinite} for a domain $K(p)$ if it can represent all rational numbers rationally within $K(p)$; on the other hand, $f(x, y)$ is to be called \so{definite} for $K(p)$ if it can represent only half of all rational numbers. We can then state the result of our last investigation in the following simple theorem:
\begin{Theorem}
A form $f(x, y)$ is indefinite for $K(p)$ if and only if its discriminant $D = b^{2} - 4ac$ is a square for that domain. Thus it is indefinite for $K(p_{\infty})$ if $D$ is positive, and for $K(p)$ or for~$K(2)$ if the corresponding symbol $\left(\dfrac{D}{p}\right)$ or $\left(\dfrac{D}{2}\right)$ is equal to~$+1$. If this condition is not met, then $f(x, y)$ is definite, that is, of the numbers~$m$ in all $2$,~$4$,~$8$ number classes it always represents only half, namely those in $1$,~$2$,~$4$ number classes, respectively.
\end{Theorem}

We will say that a number~$D$ or~$m$ belongs for the domain~$K(p_{\infty})$, $K(p)$~or~$K(2)$ to the number class $(\beta)$,~$(\alpha, \beta)$ or $(\alpha, \beta, \gamma)$, or to $(\beta')$, $(\alpha', \beta')$, or $(\alpha', \beta', \gamma')$, respectively, if it has the corresponding system of exponents for that domain. In each case we will express this relation by an equation, for example by
\[
\Tag{(9)}
D = (\alpha, \beta, \gamma)  \quad\text{or}\quad
m = (\alpha', \beta', \gamma')\quad (2).
\]
The three general equations \aSeite{328},
\[
\Tag{(10)}
\begin{aligned}
\left(\frac{D, m}{p_{\infty}}\right) &= (-1)^{\beta\beta'} \\
\left(\frac{D, m}{p}\right) &= (-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'} \\
\left(\frac{D, m}{2}\right) &= (-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'},
\end{aligned}
\]
can then be specialized as follows: \Pg{331}

\Item{I)} For the domain $K(p_{\infty})$ we have, if
\begin{alignat*}{2}
D &= (0) \text{ , then}\quad &\left(\frac{D, m}{p_{\infty}}\right) &= +1 \\
  &= (1),                  &                                     &= (-1)^{\beta'},
\end{alignat*}
for any given $m = (\beta')$.

\Item{II)} For a domain $K(p)$ we have, if
\begin{alignat*}{2}
D &= (0, 0) \text{ , then}\quad &\left(\frac{D, m}{p}\right) &=  +1                                \\
  &= (0, 1),                  &                            &= (-1)^{\alpha'}                     \\
  &= (1, 0),                  &                            &= (-1)^{\efrac{p-1}{2}\alpha'+\beta'} \\
  &= (1, 1),                  &                            &= (-1)^{\efrac{p+1}{2}\alpha'+\beta'},
\end{alignat*}
when $m = (\alpha', \beta')$.

\Item{III)} For the domain $K(2)$ we have, if
\begin{alignat*}{2}
D &= (0, 0, 0) \text{ , then}\quad &\left(\frac{D, m}{2}\right) &= +1                            \\
  &= (0, 0, 1),                  &                            &= (-1)^{\alpha'}                \\
  &= (0, 1, 0),                  &                            &= (-1)^{\beta'}                 \\
  &= (1, 0, 0),                  &                            &= (-1)^{\gamma'}                \\
  &= (0, 1, 1),                  &                            &= (-1)^{\alpha'+\beta'}         \\
  &= (1, 0, 1),                  &                            &= (-1)^{\alpha'+\gamma'}        \\
  &= (1, 1, 0),                  &                            &= (-1)^{\beta' +\gamma'}        \\
  &= (1, 1, 1),                  &                            &= (-1)^{\alpha'+\beta'+\gamma'},
\end{alignat*}
for any given $m = (\alpha', \beta', \gamma')$.

If in these equations we take for $m$ any \emph{number~$\bar{m}$ representable by~$f(x, y)$}, it determines the value of the corresponding character~$C_{p}$, and the numbers~$m$ representable by~$f(x, y)$ are exactly those for which
\[
\left(\frac{D, m}{p}\right) = C_{p}
\]
holds. \Pg{332}

In finding these individual characters we can and will confine ourselves to the simplest case, in which $f(x, y)$ is what is called a \so{primitive form}. For let
\[
f(x, y) = ax^{2} + bxy + cy^{2}
\]
first be an arbitrary form with rational coefficients, and let
\[
\delta = (a, b, c)
\]
be their greatest common divisor. We give it a negative sign if and only if $a$~and~$c$~and~$a + b + c$ are all negative. If, then,
\[
\Tag{(11)}
\begin{gathered}
a = \delta a_{0},\quad b = \delta b_{0},\quad c = \delta c_{0}, \\
f(x, y) = \delta f_{0}(x, y) = \delta(a_{0} x^{2} + b_{0} xy + c_{0} y^{2}),
\end{gathered}
\]
then $f_{0}(x, y)$ is a form with relatively prime integer coefficients in which at least one of the three numbers $a_{0}$,~$c_{0}$, $a_{0} + b_{0} + c_{0}$ is positive. We will call such a form \so{primitive}. If $D^{(0)} = b_{0}^{2} - 4a_{0} c_{0}$ is its discriminant, then
\[
D = D^{(0)} \delta^{2}.
\]

Now let $m = f(\xi, \eta)$ be a number representable by $f(x, y)$ for some domain~$K(p)$. Substituting $(x = \xi, y = \eta)$ in the equation~\Eq{(11)} above gives
\[
m = f(\xi, \eta) = \delta f_{0} (\xi, \eta) = \delta m_{0},
\]
where $m_{0} = f_{0} (\xi, \eta)$ is a number representable by the corresponding primitive form. If $C_{p}$~and~$C_{p}^{(0)}$ are the characters of $f(x, y)$ and $f_{0}(x, y)$ for the domain~$K(p)$, they are always related by
\[
\Tag{(12)}
\begin{aligned}
C_{p}
  &= \biggl(\frac{D, m}{p}\biggr)
   = \biggl(\frac{D^{(0)}\delta^{2}, m_{0}\delta}{p}\biggr) \\
  &= \biggl(\frac{D^{(0)}, \delta}{p}\biggr)
     \biggl(\frac{D^{(0)}, m_{0}}{p}\biggr)\Sic{109}
  = \biggl(\frac{D^{(0)}, \delta}{p}\biggr) C_{p}^{(0)}.
\end{aligned}
\]
So in what follows we really need only examine the characters of arbitrary primitive forms, since we get those for forms with divisor~$\delta$ by multiplying these by $\left(\dfrac{D^{(0)}, \delta}{p}\right)$. \Pg{333}

Now let $f(x, y)$ be a primitive form. We can always choose from the numbers~$m$ it represents a number~$\bar{m}$ that is positive if the domain is $K(p_{\infty})$, or that is not divisible by the prime in question if the domain is $K(p)$ or~$K(2)$. Indeed, of the three integers representable by $f(x, y)$,
\[
(f(1, 0), f(1, 1), f(0, 1)) = (a, a + b + c, c)
\]
at least one is positive by the definition of primitive forms, and at least one is not divisible by any given prime~$p$, since for their greatest common divisor we have $(a, a + b + c, c) = (a, b, c) = 1$. So for the domain in question, $K(p_{\infty})$,~$K(p)$ or~$K(2)$, we choose as $\bar{m}$ one of the numbers $a$,~$a + b + c$,~$c$ that is positive or that is not divisible by $p$ or~$2$, as the case may be. That meets our requirement in every case. Thus for the number~$\bar{m}$ representable by $f(x, y)$ and chosen in this way, we have in the three cases
\[
\bar{m} = (0)\quad (p_{\infty}),\qquad
\bar{m} = (0, \bar{\beta})\quad (p),\qquad
\bar{m} = (0, \bar{\beta}, \bar{\gamma})\quad (2),
\]
where $\bar{\beta}$, or the pair $\bar{\beta}$, $\bar{\gamma}$, is determined by this particular~$\bar{m}$. Now if we put this $\bar{m}$ in place of $m$ in \Iref{I)},~\Iref{II)},~\Iref{III)} and bear in mind at the same time that for an odd~$p$ we have
\[
(-1)^{\bar{\beta}} = \left(\frac{\bar{m}}{p}\right),
\]
while for $p = 2$, as at the bottom of \Seite{271}, we have
\[
(-1)^{\bar{\beta}}  = (-1)^{\efrac{\bar{m}-1}{2}} = \left(\frac{-1}{\bar{m}}\right),\quad
(-1)^{\bar{\gamma}} = (-1)^{\efrac{\bar{m}^{2}-1}{8}} = \left(\frac{2}{\;\bar{m}\;}\right),
\]
then we get the following values for the characters $C_{p_{\infty}}$,~$C_{p}$,~$C_{2}$ we are looking for:

\Item{I')} For the domain $K(p_{\infty})$ we have, when
\[
D = (\beta) \text{ , then}\quad
C_{p_{\infty}} = \left(\frac{D, \bar{m}}{p_{\infty}}\right) = +1.
\]

\Item{II')} For a domain $K(p)$ we have, when \Pg{334}
\begin{alignat*}{2}
D &= (0, \beta) \quad\text{, then}\quad & C_{p} &= \left(\frac{D, \bar{m}}{p}\right) = +1, \\
  &= (1, \beta) \quad\Ditto{ist},& C_{p} &= (-1)^{\bar{\beta}} = \left(\frac{\bar{m}}{p}\right).
\end{alignat*}

\Item{III')} For the domain $K(2)$ we have, for
\begin{alignat*}{4}
D &= (0, 0, \gamma) \quad & C_{2} &=  +1 \\
  &= (0, 1, \gamma)       &       &= (-1)^{\bar{\beta}}              &&= \left(\frac{-1}{\bar{m}}\right) &&= (-1)^{\efrac{\bar{m}-1}{2}}    \\
  &= (1, 0, \gamma)       &       &= (-1)^{\bar{\gamma}}             &&= \left(\frac{2}{\;\bar{m}\;}\right) &&= (-1)^{\efrac{\bar{m}^{2}-1}{8}} \\
  &= (1, 1, \gamma)       &       &= (-1)^{\bar{\beta}+\bar{\gamma}}
                                                                     &&= \left(\frac{-2}{\bar{m}}\right) &&= (-1)^{\efrac{(\bar{m}-1)(\bar{m}-3)}{8}},
\end{alignat*}
where in each case $\beta$ or~$\gamma$, as the case may be, can be chosen arbitrarily.

We can sum up all these results on primitive forms in the following simple theorem:
\begin{Theorem}
For any primitive form $f(x, y)$ we always have $C_{p_{\infty}} = +1$. Furthermore, for every odd prime~$p$ we have
\begin{alignat*}{3}
\Tag{(13)}
C_{p} &= \left(\frac{\bar{m}}{p^{\alpha}}\right),   &&\text{if}\quad
D = p^{\alpha} w^{\beta} D_{0}^{2}                    &&(p),
\intertext{and}
\Tag{(13^{a})}
C_{2} &= \left(\frac{2^{\alpha} (-1)^{\beta}}{\bar{m}}\right),\quad &&\text{if}\quad
D = 2^{\alpha} (-1)^{\beta} 5^{\gamma} D_{0}^{2}\quad &&(2)
\end{alignat*}
where in each case $\bar{m}$ denotes any unit representable by $f$.
\end{Theorem}

Only for finitely many domains $K(p)$ can we have $C_{p} = -1$. To describe these domains more precisely, I set
\[
\Tag{(14)}
D = \bar{D} Q^{2},
\]
where $Q^{2}$ is the largest rational square contained in $D$, so that the integer~$\bar{D}$ has only simple prime factors. We will call $\bar{D}$ \so{the kernel of the discriminant~$D$}. Since \Pg{335} $D$~and~$\bar{D}$ differ by a square factor, $\bar{D}$ has the same system of exponents $(\beta)$,~$(\alpha, \beta)$ or $(\alpha, \beta, \gamma)$ as~$D$ for every domain $K(p)$, and $\alpha = 1$ for all and only the prime divisors of the kernel~$\bar{D}$, while $\alpha = 0$ for all others.

Now it follows from equations \Iref{I')},~\Iref{II')},~\Iref{III')} that for a primitive form~$C_{p}$ \emph{can} be equal to $-1$ only if $\alpha = 1$, that is, if $p$ or~$2$ is one of the primes contained in the kernel~$\bar{D}$; the only other possibility is $p = 2$ with $\alpha = 0$, $\beta = 1$, that is, when $\bar{D} = (-1) 5^{\gamma} D_{0}^{2} \equiv -1\ (\mod.~4)$. In all other cases $C_{p} = +1$, as we see at once from \Eq{(13)}~and~\Eq{(13^{a})}.

We can now easily say which number classes of rational numbers~$m$ are in each case representable by a given primitive form $f(x, y)$ of discriminant~$D$ or, what is just the same, of discriminant kernel~$\bar{D}$. For if a number~$m$, which we again write in the form appropriate to the field $K(p_{\infty})$,~$K(p)$ or~$K(2)$ under consideration,
\begin{alignat*}{2}
m &= (-1)^{\beta'} m_{0}^{2} && (p_{\infty}), \\
m &= p^{\alpha'} w^{\beta'} m_{0}^{2} && \PadTo{(p_{\infty})}{(p),} \\
m &= 2^{\alpha'} (-1)^{\beta'} 5^{\gamma'} m_{0}^{2}\quad && \PadTo{(p_{\infty})}{(2),}
\end{alignat*}
is to be representable by $f(x, y)$, then we must have
\[
\left(\frac{D, m}{p}\right) = C_{p};
\]
that is, in the three cases
\[
(-1)^{\beta\beta'},\quad
(-1)^{\efrac{p-1}{2}\alpha\alpha'+\alpha\beta'+\beta\alpha'},\quad
(-1)^{\beta\beta'+\alpha\gamma'+\gamma\alpha'}
\]
must equal the value $(-1)^{\epsilon}$ of $C_{p}$, as expressed in \Iref{I')},~\Iref{II')},~\Iref{III')} in terms of the exponents $0$,~$\bar{\beta}$,~$\bar{\gamma}$ of a unit~$\bar{m}$ representable by $f(x, y)$. So if we solve the resulting congruences modulo~$2$,
\begin{gather*}
\beta\beta' \equiv 0, \qquad
\frac{p - 1}{2} \alpha\alpha' + \alpha\beta' + \beta\alpha'
  \equiv \alpha\bar{\beta}, \\
\beta\beta' + \alpha\gamma' + \gamma\alpha'
  \equiv \beta\bar{\beta} + \alpha\bar{\gamma},
\end{gather*}
as we did \aSeite{329}, we readily get the following complete table of all rational numbers representable by $f(x, y)$ for the domain $K(p_{\infty})$,~$K(p)$ or~$K(2)$: \Pg{336}

\Item{I'')} For the domain $K(p_{\infty})$: If
\begin{alignat*}{3}
D&=(0), \quad&&\text{then}\quad   &m &= (\beta') \\
 &=(1),      &&\Ditto{so}\ \Ditto{ist}   &m &= (0).
\end{alignat*}

\Item{II'')} For a domain $K(p)$: If
\begin{alignat*}{3}
D &= (0, 0),\quad&&\text{then}\quad            &m &= (\alpha', \beta') \\
  &= (0, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (0, \beta') \\
  &= (1, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \frac{p - 1}{2}\alpha' + \bar{\beta}) \\
  &= (1, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \frac{p + 1}{2}\alpha' + \bar{\beta}).
\end{alignat*}

\Item{III'')} For the domain $K(2)$: If
\begin{alignat*}{3}
D &= (0, 0, 0),\quad&&\text{then}\quad            &m &= (\alpha', \beta', \gamma') \\
  &= (0, 0, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (0, \beta', \gamma') \\
  &= (0, 1, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \bar{\beta}, \gamma') \\
  &= (1, 0, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \beta', \bar{\gamma}) \dbrk
  &= (0, 1, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\beta'+ \bar{\beta}, \beta', \gamma') \\
  &= (1, 0, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\gamma'+\bar{\gamma}, \beta', \gamma') \\
  &= (1, 1, 0),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \gamma'+\bar{\beta}+\bar{\gamma}, \gamma') \\
  &= (1, 1, 1),     &&\Ditto{so}\ \Ditto{ist} &&= (\alpha', \alpha'+\gamma'+\bar{\beta}+\bar{\gamma}, \gamma'),
\end{alignat*}
where $\bar{\beta}$, $\bar{\gamma}$ are in each case the exponents of the fixed unit~$\bar{m}$ we have chosen, while $\alpha'$,~$\beta'$,~$\gamma'$ can independently take the values zero and one. We see directly that every indefinite form, for which $D$ is accordingly equal to $(0)$,~$(0, 0)$, or $(0, 0, 0)$, does indeed represent all $2$,~$4$,~$8$ possible number classes for the domains $K(p_{\infty})$,~$K(p)$,~$K(2)$, but that every definite primitive form can represent only half, namely $1$,~$2$,~$4$ such number classes, respectively.

I now turn to the question of when a given rational number~$m$ is representable \so{everywhere} by a given primitive form $f(x, y)$, that is, for each of the infinitely many domains $K(p)$,~$K(2)$ and~$K(p_{\infty})$. If again $D$ is its discriminant and
\[
\bar{D} = ±2^{\alpha} p_{1} p_{2} \dots p_{\mu}\qquad
\begin{Conditions}
(\alpha=0 \text{ or } 1)
\end{Conditions}
\]
\Pg{337} is its discriminant kernel, then $m$ is representable everywhere by $f(x, y)$ if and only if the infinitely many equations
\[
\left(\frac{\bar{D}, m}{p}\right) = C_{p}
\]
hold for every domain $K(p)$. If, as we did for~$D$, we write
\[
m = \bar{m}k^{2}, \quad\text{where}\quad
\bar{m} = ±2^{\alpha'} \bar{p}_{1} \bar{p}_{2} \dots \bar{p}_{\nu},
\]
with the kernel of~$m$ again containing only simple prime factors, then those conditions reduce to the simpler ones
\[
\left(\frac{\bar{D}, \bar{m}}{p}\right) = C_{p}.
\]
We will assume from the outset that $\bar{m}$ is relatively prime to $2\bar{D}$, and so that
\[
\bar{m} = ±\bar{p}_{1} \bar{p}_{2} \dots \bar{p}_{\nu}
\]
is odd and the $p_{i}$ are distinct from the $\bar{p}_{k}$. The most general case can easily be reduced to this one because the Hilbert symbol can be decomposed. So the question we are asking now is this:
\begin{Theorem}
What must be true of a number~$m$ whose kernel is relatively prime to $2\bar{D}$ if it is to be representable, for every domain $K(p)$, by a given primitive form with kernel~$\bar{D}$?
\end{Theorem}

First, if $\bar{D}$ is positive, then $\bar{m}$ can be positive or negative; if $\bar{D}$ is negative, then $\bar{m}$ must be positive.

Second, if $\bar{p}_{k}$ is a divisor of the kernel of~$m$, that is, any of the prime divisors of~$\bar{m}$, the fundamental property of the Hilbert symbol given \aSeite{317} shows that
\[
\Tag{(15)}\
\left(\frac{\bar{D}, \bar{m}}{\bar{p}_{k}}\right)
  = \left(\frac{\bar{D}}{\bar{p}_{k}}\right) = +1
\]
must hold, since by hypothesis $\bar{D}$ is not divisible by $\bar{p}_{k}$ and since by \Eq{(II')} \aSeite{334} $C_{\bar{p}_{k}} = +1$. If, on the other hand, $p_{i}$ is one of the $\mu$ prime divisors of the kernel~$\bar{D}$, then for it we must have \Pg{338}
\[
\Tag{(15^{a})}
\left(\frac{\bar{D}, \bar{m}}{p_{i}}\right) = \left(\frac{\bar{m}}{p_{i}}\right) = C_{p_{i}},
\]
where these characters can be equal to $+1$~or~$-1$, depending on the nature of~$f(x, y)$. Each of these $\mu$ equations
\[
\Tag{(15^{b})}
\left(\frac{\bar{m}}{p_{i}}\right) = ±1
\]
leaves exactly $\dfrac{p_{i} - 1}{2}$ possibilities for the kernel $\bar{m}$ modulo~$p_{i}$, for it must be congruent either to one of the $\dfrac{p_{i} - 1}{2}$ residues or to one of the $\dfrac{p_{i} - 1}{2}$ nonresidues modulo~$p_{i}$.

Finally, if $p = 2$, it follows from \Eq{(III'')} \aSeite{336} that we must have, if
\begin{alignat*}{3}
\bar{D} &= (0, 0, \gamma)\quad &&\text{, then}\quad &\bar{m}&= (0, \beta', \gamma') \\
        &= (0, 1, \gamma)      &&\Ditto{ist},     &       &= (0, \bar{\beta}, \gamma') \\
        &= (1, 0, \gamma)      &&\Ditto{ist},     &       &= (0, \beta', \bar{\gamma}) \\
        &= (1, 1, \gamma)      &&\Ditto{ist},     &       &= (0, \gamma' + \bar{\beta} + \bar{\gamma}, \gamma').
\end{alignat*}
Thus in the first case, where $\bar{D} = (0, 0, \gamma)$ and hence
\[
\bar{D} \equiv 1\ (\mod.~4),
\]
we have $\bar{m} \equiv 1$, $3$,~$5$,~$7\ (\mod.~8)$, that is, there are four possibilities for it modulo~$8$; if, on the other hand, we are in one of the last three cases,
\[
\bar{D} \equiv -1\ (\mod.~4),\quad
\bar{D} \equiv +2\ (\mod.~8),\quad
\bar{D} \equiv -2\ (\mod.~8),
\]
then there are only two possibilities for $\bar{m}$ modulo~$8$ in each case.

Finally, if $p$ is an odd prime that divides neither $\bar{D}$ nor $\bar{m}$, then the corresponding equation
\[
\left(\frac{\bar{D}, \bar{m}}{p}\right) = C_{p} = +1
\]
holds automatically by the theorem \aSeite{317}.

Taken together, conditions \Eq{(15)}~and~\Eq{(15^{a})} thus specify exactly $r$ possibilities for the kernel~$\bar{m}$ of~$m$ modulo \Pg{339}
\[
\Delta = 8p_{1} p_{2} \dots p_{\mu},
\]
where
\[
r = 4 \prod \frac{p_{i} - 1}{2} \quad\text{or}\quad
r = 2 \prod \frac{p_{i} - 1}{2}
\]
according as $\bar{D}$ is of the form $4n + 1$ or not. That is, the kernels of all numbers~$m$ that can possibly be represented by $f(x, y)$ always lie in $r$ arithmetic progressions
\[
\Tag{(16)}
\bar{m} = \bar{m}_{0} + \Delta l,
\]
whose initial terms~$\bar{m}_{0}$ are the $r$ least positive, mutually incongruent solutions modulo~$\Delta$ of the equations
\[
\left(\frac{\bar{m}_{0}}{p_{i}}\right) = C_{p_{i}},\quad
\left(\frac{\bar{D}, \bar{m}_{0}}{2}\right) = C_{2}.
\]

Of these numbers~$\bar{m}$ in~\Eq{(16)}, by the remark made \aSeite{337} at the bottom, either both the positive and the negative terms or only the positive terms can be represented by $f(x, y)$, according as~$\bar{D}$ is positive or negative.

Finally, by the conditions~\Eq{(15)}, an integer~$\bar{m}$ lying in the arithmetic progressions $\bar{m}_{0} + \Delta l$ restricted in this way is the kernel of a number $m = \bar{m} k^{2}$ representable everywhere by $f(x, y)$ if and only if the kernel $\bar{D}$ is a quadratic residue for all the prime factors~$\bar{p}$ of that integer, that is, if the kernel of~$D$ is a quadratic residue of the kernel of~$m$.

\Sect{12-8}{\S~8.}{Classification of binary quadratic forms into genera.}{§ 8. Classification of binary quadratic forms into genera.}

We will call two forms $f(x, y)$ and $f'(x, y)$ with the same kernel~$\bar{D}$ \so{equivalent} and put them in one and the same \so{genus of forms~$G$} if they represent the same rational numbers $(m, m', m'', \dots)$ everywhere, that is, if for all the domains $K(p)$,~$K(p')$,~$\dots$ they have the same characters $C_{p}$,~$C_{p'}$,~$\dots$. If the forms in question are primitive and $(p_{1}, p_{2}, \dots p_{\mu})$ are again the odd prime divisors of the kernel, then $f(x, y)$ and $f'(x, y)$ are equivalent if and only if the $\mu$ or $(\mu + 1)$ equations \Pg{340}
\begin{align*}
C_{p_{1}} &= C'_{p_{1}},\quad C_{p_{2}} = C'_{p_{2}},\ \dots\quad C_{p_{\mu}} = C'_{p_{\mu}}
\intertext{or}
C_{2} = C'_{2},\quad
C_{p_{1}} &= C'_{p_{1}},\quad C_{p_{2}} = C'_{p_{2}},\ \dots\quad C_{p_{\mu}} = C'_{p_{\mu}}
\end{align*}
all hold, according as $\bar{D}$ is of the form $4n + 1$ or not, since for all other domains~$K(p)$ we always have $C_{p} = C'_{p} = +1$. A genus in which all the other characters are~$+1$ will be called \so{a primitive genus of forms with kernel~$\bar{D}$}, although it may very well also contain nonprimitive forms. We will concern ourselves in the following brief discussion only with such primitive genera. We will call the complete system
\[
(C_{p_{i}}) \quad\text{or}\quad (C_{2}, C_{p_{i}})
\]
of characters that all forms of such a genus have for the domains $(K(p_{i}))$ or $(K(2), K(p_{i}))$, respectively, the \so{primitive total character of this genus}, and denote it by
\[
\Tag{(1)}
\frakC = (C_{p_{i}}) = (C_{p_{1}}, \dots C_{p_{\mu}}) \quad\text{or}\quad
(C_{p_{0}}, C_{p_{1}}, \dots C_{p_{\mu}}),
\]
setting $p_{0} = 2$ if this prime needs to be considered in the characters. Thus two forms $f$~and~$f'$, primitive or not, belong to the same primitive genus if and only if they have the same primitive total characters $\frakC(f)$~and~$\frakC(f')$ and all their other characters are equal to~$+1$.

The total number of primitive genera is at most $2^{\mu-1}$ in the first of the two cases distinguished above and at most $2^{\mu}$ in the second, since by the theorem proved \aSeite{327}~\Eq{(4)}, the product $\prod C_{p_{i}}$ is equal to~$+1$ and so one of those characters is uniquely determined by the others, while each of these other characters can take either of the two values $+1$ or $-1$.

If for a given kernel~$\bar{D}$ we can exhibit a system of $N = 2^{\mu-1}$ or $N = 2^{\mu}$ rational forms with kernel~$\bar{D}$ whose total characters run through all admissible systems of values $(±1, ±1, \dots ±1)$ of $\mu$ or $\mu + 1$ elements, respectively, while all the other characters are $C_{p} = +1$, then we have proved that the number of primitive genera with kernel~$\bar{D}$ really does take this greatest possible value. And this system of representatives \Pg{341}
\[
\Tag{(2)}
(f_{1}(x, y), f_{2}(x, y), \dots f_{N}(x, y))
\]
then has the important property that every rational number~$m$ that is representable everywhere by any primitive form with kernel~$\bar{D}$ is representable everywhere by one and only one form in this system of representatives.

I will now give a simple procedure for constructing such a complete system of forms~\Eq{(2)} for a given kernel~$\bar{D}$, and I will then illustrate it with a few examples.

The forms in the system of representatives we are considering are most simply written as
\[
\Tag{(3)}
f_{a}(x, y) = a(x^{2} - \bar{D} y^{2}).
\]
For an arbitrary divisor~$a$, this form has kernel~$\bar{D}$, since its discriminant is plainly $4a^{2} \bar{D}$. For an arbitrary domain~$K(p)$ its character is
\[
C_{p}^{(a)} = \left(\frac{\bar{D}, a}{p}\right),
\]
since $a = f_{a}(1, 0)$ is representable by $f_{a}(x, y)$. In particular, for what is called the principal or unit form $f_{1}(x, y) = x^{2} - \bar{D} y^{2}$, which represents the number~$1$, all the characters are $C_{p}^{(1)} = \left(\dfrac{\bar{D}, 1}{p}\right) = +1$. A form $f_{a}(x, y)$ belongs to a primitive genus of forms if and only if for every prime~$p$ other than the $(p_{i}\Sic{110})$ or the $(p_{0}, p_{i})$, as the case may be, we have $C_{p}^{(a)} = +1$. In what follows we will assume that these divisors~$a$ of the forms have been chosen this way. For such a form, then, the total character is
\[
\tag*{(4)}
\frakC(f_{a}) = \frakC(a)
  = \left(\!\left(\frac{\bar{D}, a}{p_{0}}\right),
          \left(\frac{\bar{D}, a}{p_{1}}\right), \dots
          \left(\frac{\bar{D}, a}{p_{\mu}}\right)\!\right)
  = \left(\!\left(\frac{\bar{D}, a}{p_{i}}\right)\!\right);
\]
all the other characters are equal to~$+1$. In particular, for the unit form $f_{1}(x, y)$ the character~$\frakC(1)$ is the so-called unit system $(+1, +1, \dots +1)$, or, more briefly, $(+, +, \dots +)$. As we proved above, the number of distinct primitive total characters is at most $2^{\mu-1}$ or $2^{\mu}$, respectively. \Pg{342}

If $a$ and $a'$ are any two rational numbers, then for every domain $K(p)$ the characters of the three forms $f_{a}(x, y)$, $f_{a'}(x, y)$, and $f_{aa'}(x, y)$ are related by
\[
C_{p}^{(aa')} = C_{p}^{(a)}·C_{p}^{(a')},
\]
since of course
\[
\left(\frac{\bar{D},aa'}{p}\right) =
\left(\frac{\bar{D},a  }{p}\right)·
\left(\frac{\bar{D}, a'}{p}\right).
\]
So if $f_{a}$ and $f_{a'}$ belong to primitive genera, so does~$f_{aa'}$, and the following important and simple relation holds between their total characters $\frakC(a)$,~$\frakC(a')$, and~$\frakC(aa')$:
\[
\Tag{(5)}
\frakC(a)·\frakC(a') = \frakC(aa'),
\]
where, here too, as before \aSeite{201} \Eq{(2)}, by the product of two systems $(C_{p_{i}}^{(a)})$ and $(C_{p_{i}}^{(a')})$ we mean the system $((C_{p_{i}}^{(a)}C_{p_{i}}^{(a')}))$. It follows first of all that the set of primitive characters $(\frakC(a), \frakC(a'), \dots)$ of all forms~$f_{a}(x, y)$ forms a group when we define the multiplication of two total characters as we have just done. For then we can both multiply and divide these characters without restriction and with a unique result. Indeed, the equation
\[
\frakC(a)\,\frakC(x) = \frakC(a')
\]
has the unique solution $\frakC(x) = \frakC(a) \frakC(a')$, since
\[
\frakC(a)^{2} = \frakC(a^{2})
  = \left(\!\left(\frac{\bar{D}, a^{2}}{p_{i}}\right)\!\right)
  = (+1),
\]
where the unit system $(+1) = (+, +, \dots +)$ defined above is the identity element for this domain of all total characters.

I will now give a simple step-by-step procedure for setting up a complete system of forms
\[
f_{a}(x, y) = a(x^{2} - \bar{D} y^{2})
\]
with kernel~$\bar{D}$, having all the $2^{\mu-1}$ or $2^{\mu}$ possible primitive total characters. It then follows \Pg{343} at once that the number of all primitive genera of forms with kernel~$\bar{D}$ really is exactly this value.

For this I first prove the following lemma. Let
\[
\Tag{(6)}
f_{a_{1}}(x, y),\quad
f_{a_{2}}(x, y),\ \dots\quad
f_{a_{r}}(x, y)
\]
be a system of $r$ forms $f_{a}(x, y) = a(x^{2} - \bar{D} y^{2})$ whose total characters
\[
\Tag{(6^{a})}
\frakC(a_{1}),\quad
\frakC(a_{2}),\ \dots\quad
\frakC(a_{r})
\]
are all primitive and distinct from one another and also form a group in their own right, so that the product $\frakC(a_{i}) \frakC(a_{k}) = \frakC(a_{i} a_{k})$ of two such characters again belongs to the same list~\Eq{(6^{a})}. Now if $p$ is~$-1$ or any prime, chosen subject only to the condition that its character~$\frakC(p)$ is also primitive and does not occur in the list~\Eq{(6^{a})}, then the $2r$ forms
\[
\Tag{(7)}
f_{a_{i}}(x, y) \quad\text{and}\quad f_{pa_{i}}(x, y)
\]
make a new system of the same kind, whose $2r$ characters
\[
\Tag{(7^{a})}
\frakC(a_{i}) \quad\text{and}\quad \frakC(pa_{i})
\]
are likewise primitive and all distinct from one another.

First, these $2r$ total characters really do form a group, since every product
\begin{align*}
&\frakC(a_{i})  \frakC(pa_{k}) = \frakC(pa_{i} a_{k}) \\
&\frakC(pa_{i}) \frakC\Sic{111}(pa_{k}) = \frakC(p^{2} a_{i} a_{k}) = \frakC(a_{i} a_{k})
\end{align*}
occurs in~\Eq{(7^{a})}. They are all primitive too, since by hypothesis $\frakC(p)$ is primitive. Finally, all these $2r$ total characters are distinct, for each equality in the first line would imply the one beneath it:
\begin{alignat*}{3}
\frakC(pa_{i}) &= \frakC(a_{k})       &&\text{or}\quad   &\frakC(pa_{i}) &= \frakC(pa_{k}) \\
\frakC(p)      &= \frakC(a_{i} a_{k})\quad&&\Ditto{bzw.}   &\frakC(a_{i})  &= \frakC(a_{k}).
\end{alignat*}
Both conclusions contradict our assumptions. \Pg{344}

With this theorem we can build up, step by step, a complete system of forms $f_{a}(x, y)$ for all primitive total characters as follows. We start with the principal form $f_{1}(x, y) = x^{2} - \bar{D} y^{2}$ with total character $\frakC(1) = (+1)$. If $f_{p}(x, y) = p(x^{2} - \bar{D} y^{2})$ is any form whose divisor is a prime and whose total character~$\frakC(p)$ is primitive and different from $\frakC(1)$, then in $(\frakC(1), \frakC(p))$ we have a system of two distinct primitive total characters. If, further, $p'$ is another prime for which $\frakC(p')$ is again primitive and different from $\frakC(1)$ and $\frakC(p)$, the four forms
\[
f_{1}(x, y),\quad
f_{p}(x, y),\quad
f_{p'}(x, y),\quad
f_{pp'}(x, y)
\]
have distinct primitive characters $\frakC(1)$,~$\frakC(p)$, $\frakC(p')$,~$\frakC(pp')$. Continuing in the same way, and assuming that there are always further primes of this kind, we reach at last, after $(\mu - 1)$ or~$\mu$ steps, a system of primes
\[
p,\ p',\ p'',\ \dots\ p^{(\mu-2)}  \quad\text{or}\quad
p,\ p',\ \dots\ p^{(\mu-1)},
\]
chosen so that for the $2^{\mu-1}$ or~$2^{\mu}$ numbers formed from them,
\[
a = p^{\epsilon} p'^{\epsilon'} \dots p^{(\mu-2)^{\epsilon^{(\mu-2)}}} \quad\text{or}\quad
a = p^{\epsilon} p'^{\epsilon'} \dots p^{(\mu-1)^{\epsilon^{(\mu-1)}}},
\]
in which the exponents~$\epsilon^{(i)}$ can be zero or one, the corresponding forms $f_{a}(x, y)$ have just as many distinct primitive total characters. So these forms really do make a complete system of forms for all possible primitive genera.

So all that remains to be proved is, first, that primes~$P$ can always be chosen so that the total character~$\frakC(P)$ is primitive and, second, that $P$ can be chosen so that $\frakC(P)$ equals any given primitive total character $(\epsilon_{1}, \epsilon_{2}, \dots \epsilon_{\mu})$ or $(\epsilon_{0}, \epsilon_{1}, \dots \epsilon_{\mu})$, respectively.

Now if we first choose $P = p_{r}$, that is, one of the numbers $(p_{1}, \dots p_{\mu})$ for $\bar{D} = 4n + 1$ or one of the numbers $(p_{0}, p_{1}, \dots p_{\mu})$ for $\bar{D} = 4n + 2$,~$3$, then the corresponding total character~$\frakC(p_{r})$ is automatically primitive. For in the second case all primes~$p$ other than the $(p_{0}, p_{i})$ are certainly \Pg{345} odd, so all their characters $C_{p} = \left(\dfrac{\bar{D}, p_{r}}{p}\right)$ are equal to~$+1$; in the first case, for $p = 2$ the corresponding character is $C_{2} = \left(\dfrac{\bar{D}, p_{r}}{2}\right) = (-1)^{\efrac{\bar{D}-1}{2}·\efrac{p_{r}-1}{2}} = +1$, since $\bar{D} = 4n + 1$.

If, on the other hand, $P$ is different from the $(p_{i})$ or the $(p_{0}, p_{i})$, as the case may be, then the only characters that can come in besides the characters~$C_{p_{i}}$ are the two characters
\[
C_{P} = \left(\frac{\bar{D}, P}{P}\right) \quad\text{and}\quad
C_{2} = \left(\frac{\bar{D}, P}{2}\right).
\]
The latter can come in only if $\bar{D} = 4n + 1$ and at the same time $P$ is odd, for when $P = 2$ the two characters coincide. But since we then again have $C_{2} = (-1)^{\efrac{\bar{D}-1}{2}·\efrac{P-1}{2}} = +1$, in any case only the one character~$C_{P}$ can come in that might not be equal to~$+1$. Now if $P$ is chosen so that for all the other $\mu$ or $\mu + 1$ characters
\[
C_{p_{i}} = \epsilon_{i}
\]
holds, where $(\epsilon_{1}, \epsilon_{2}, \dots \epsilon_{\mu})$ or $(\epsilon_{0}, \epsilon_{1}, \dots \epsilon_{\mu})$, as the case may be, is any given primitive total character, then this one additional character must also be $C_{P} = +1$. For by the main theorem \aSeite{327} \Eq{(4)}, the number of negative characters must be even both in the system $(C_{P}, \epsilon_{i})$ and in the system~$(\epsilon_{i})$, so we must indeed have $C_{P} = +1$.

Finally, we may also choose $P = -1$ if and only if $\bar{D} > 0$, that is, if the forms $f_{a}(x, y)$ are indefinite for $K(p_{\infty})$, since for a negative~$\bar{D}$ the only additional character would then be $\left(\dfrac{\bar{D}, -1}{p_{\infty}}\right) = -1$.

So we can apply our procedure for setting up a complete system of forms for all primitive classes with kernel~$\bar{D}$ if and only if we can always find a prime~$P$ not dividing $\bar{D}$ or~$2\bar{D}$, as the case may be, whose total character~$\frakC(P)$ is equal to a given primitive character~$(\epsilon_{i})$, that is, for which the $\mu - 1$ or~$\mu$ equations \Pg{346}
\[
\left(\frac{\bar{D}, P}{p_{i}}\right) = \epsilon_{i}\qquad
\begin{Conditions}
\left(
\begin{alignedat}{2}
& i = {} &&1, 2, \dots \mu \\
& \text{or} \\
& i = 0, &&1, 2, \dots \mu
\end{alignedat}
\right)
\end{Conditions}
\]
all hold. By the proof \aSeite{339}, for this to happen the prime~$P$ must lie in one of the $r$ arithmetic progressions $\bar{m}_{0} + \Delta l$ whose initial terms are the least positive solutions of the equations
\[
\left(\frac{\bar{D}, m}{p_{i}}\right) = \epsilon_{i}.
\]
But by Dirichlet's theorem on arithmetic progressions, each such progression in fact contains infinitely many primes $P$. And that completes the required proof, though it does assume that theorem of Dirichlet.

\Sect{12-9}{\S~9.}{Examples.}{§ 9. Examples.}

The forms $f_{d}(x, y) = d(x^{2} - \bar{D} y^{2})$ that we are to set up for a given kernel~$\bar{D}$ can always be taken in the form
\[
\delta (ax^{2} + cy^{2}),
\]
where
\[
ac = -\bar{D}
\]
is one of the factorizations of $-\bar{D}$ into two complementary factors and $\delta$ is a number relatively prime to~$\bar{D}$ with no repeated factors. For if we write the divisor~$d$ of~$f_{d}(x, y)$ in the form $d = \delta a$, where $a = (d, \bar{D})$ contains all the prime factors of~$d$ that occur in~$\bar{D}$, and if $\bar{D} = -ac$, then we do indeed have
\[
d(x^{2} - \bar{D} y^{2})
  = \delta(ax^{2} + a^{2}cy^{2})
  = \delta(ax'^{2} + cy'^{2}),
\]
when we set $x' = x$, $y' = ay$. This is the form in which we will write the forms of our system in each case.

In doing this I always start by choosing all the primitive forms $ax^{2} + cy^{2}$ whose total characters are distinct, and I add to them those nonprimitive forms $p(ax^{2} + cy^{2})$ for which the divisor~$p$ \Pg{347} is a prime and whose total character~$\frakC(p)$ does not yet occur among the preceding ones.

First let
\[
\Tag{(I)}
\bar{D} = -105 = -3·5·7.
\]

Since here $\bar{D} = 4n + 3$, the primitive total characters for the forms $f_{d}(x, y)$ are
\[
\frakC(d) = (C_{2}, C_{3}, C_{5}, C_{7}),
\]
where
\begin{align*}
C_{2} &= \left(\frac{-105, m_{0}}{2}\right)
       = \left(\frac{-1}{m_{0}}\right)
       = (-1)^{\efrac{m_{0}-1}{2}}, \\
C_{3} &= \left(\frac{-105, m_{0}}{3}\right)
       = \left(\frac{m_{0}}{3}\right),\quad
C_{5}  = \left(\frac{m_{0}}{5}\right),\quad
C_{7}  = \left(\frac{m_{0}}{7}\right)
\end{align*}
and where $m_{0}$ in each case denotes a unit representable by the form for the prime in question. Since the product of the four characters must be equal to~$+1$, there are exactly $2^{4-1} = 8$ distinct total characters here. Now first, as we can easily calculate, the four primitive forms $ax^{2} + cy^{2}$, namely
\[
x^{2} + 105y^{2},\quad
3x^{2} + 35y^{2},\quad
5x^{2} + 21y^{2},\quad
7x^{2} + 15y^{2},
\]
all have different characters. Indeed, for the principal form $x^{2} + 105y^{2}$ we have, as always, $\frakC(1) = (+ + + +)$; for the other forms with divisors $3$,~$5$ and~$7$, for the last of which we may also use $15 = 3·5$, we get
\begin{align*}
\frakC(3) = \left(\!\left(\frac{-1}{3}\right),
                  \left(\frac{35}{3}\right),
                  \left(\frac{3}{5}\right),
                  \left(\frac{3}{7}\right)\!\right) &= (- - - -) \\
\frakC(5) = \left(\!\left(\frac{-1}{5}\right),
                  \left(\frac{5}{3}\right),
                  \left(\frac{21}{5}\right),
                  \left(\frac{5}{7}\right)\!\right) &= (+ - + -) \\
\frakC(7) = \frakC(3)·\frakC(5) = (- - - -)(+ - + -) &= (- + - +).
\end{align*}
Finally, for the prime $\delta = 2$ not dividing $\bar{D}$, the total character is
\[
\frakC(2) = \left(\!\left(\frac{-105, 2}{2}\right),
                  \left(\frac{2}{3}\right),
                  \left(\frac{2}{5}\right),
                  \left(\frac{2}{7}\right)\!\right) = (+ - - +),
\]
since here $C_{2} = \left(\dfrac{2}{-105}\right) = +1$. Since this total character \Pg{348} does not occur among the preceding four, we get four forms with the still missing total characters by multiplying the preceding ones by $2$. This gives the following table:
\[
\begin{array}{@{\quad}r<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} & \ColHead{Total character} \\
\hline\Strut
\Z x^{2} +  105y^{2}\phantom{)} & \frakC(1)\Z = (+ + + +) \\
  3x^{2} + \Z35y^{2}\phantom{)} & \frakC(3)\Z = (- - - -) \\
  5x^{2} + \Z21y^{2}\phantom{)} & \frakC(5)\Z = (+ - + -) \\
  7x^{2} + \Z15y^{2}\phantom{)} & \frakC(7)\Z = (- + - +) = \frakC(3) \frakC(5) \\
\hline\Strut
2(\Z x^{2}+  105y^{2}) & \frakC(2)\Z = (+ - - +) \\
2(3x^{2} + \Z35y^{2}) & \frakC(6)\Z = (- + + -) = \frakC(2) \frakC(3) \\
2(5x^{2} + \Z21y^{2}) & \frakC(10)  = (+ + - -) = \frakC(2) \frakC(5) \\
2(7x^{2} + \Z15y^{2}) & \frakC(14)  = (- - + +) = \frakC(2) \frakC(3) \frakC(5).
\end{array}.
\]
As we can see from the representation on the right, all and only these forms can also be written in the form $d(x^{2} - \bar{D} y^{2})$, where
\[
d = 2^{\epsilon} 3^{\epsilon'} 5^{\epsilon''}
\]
and $\epsilon$,~$\epsilon'$,~$\epsilon''$ can independently take the values $0$~and~$1$.

Finally, let us list all the numbers relatively prime to $2|\bar{D}| = 2·3·5·7$ that are representable everywhere by these eight forms. Now if such a number~$m$ is to be representable everywhere by one of these forms $d(x^{2} - \bar{D} y^{2})$, we must have
\begin{align*}
\frakC(m) &= \left(
             \left(\frac{\bar{D}, m}{2}\right),
             \left(\frac{\bar{D}, m}{3}\right),
	     \left(\frac{\bar{D}, m}{5}\right),
	     \left(\frac{\bar{D}, m}{7}\right)\!\right)  \\
    &= \left((-1)^{\efrac{m-1}{2}},
             \left(\frac{m}{3}\right),
             \left(\frac{m}{5}\right),
             \left(\frac{m}{7}\right)\!\right)
  = (C_{2}, C_{3}, C_{5}, C_{7})
\end{align*}
while for every divisor~$p$ of~$m$ we have $\left(\dfrac{\bar{D}}{p}\right) = +1$. So according to the total character of the form in question, in each case we get a system of four congruences: \Pg{349}
\begin{gather*}
m \equiv \Congr{1}{3}\ (\mod.~4),\quad
m \equiv \Congr{1}{2}\ (\mod.~3),\quad
m \equiv \Congr{1, 4}{2, 3}\ (\mod.~5), \\
m \equiv \Congr{1, 2, 4}{3, 5, 6}\ (\mod.~7),
\end{gather*}
where on the right the upper row corresponds in each case to the character~$C_{p}$ being equal to $+1$, and the lower row to its being equal to~$-1$.

So we see that $m$ can be specified modulo $4·3·5·7 = 420$ in $1·1·2·3 = 6$ different ways, and hence that all numbers representable everywhere by that form lie in six arithmetic progressions $420l + m_{0}$, where $m_{0}$ has six different values.

Carrying out that simple calculation gives the following table for the eight forms:
\[
\begin{array}{@{\quad}r<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} & \ColHead{Corresponding arithmetic progressions} \\
\hline\Strut
\Z x^{2} +  105y^{2}\phantom{)} & 420l + \Z1,  109, 121, 169, 289, 361 \\
  3x^{2} + \Z35y^{2}\phantom{)} & 420l +  47, \Z83, 143, 167, 227, 383 \\
  5x^{2} + \Z21y^{2}\phantom{)} & 420l +  41, \Z89, 101, 209, 269, 341 \\
  7x^{2} + \Z15y^{2}\phantom{)} & 420l +  43, \Z67, 127, 163, 247, 403 \\
\hline\Strut
2(\Z x^{2} +  105y^{2})         & 420l +  53,  113, 137, 197, 233, 317 \\
2(3x^{2}   + \Z35y^{2})         & 420l +  19, \Z31, 139, 199, 271, 391 \\
2(5x^{2}   + \Z21y^{2})         & 420l +  13, \Z73,\Z97, 157, 313, 397 \\
2(7x^{2}   + \Z15y^{2})         & 420l +  11, \Z71, 179, 191, 239, 359. \\
\end{array}.
\]
All and only the numbers~$m$ in these arithmetic progressions are representable at all by a form with kernel~$-105$ and primitive total character, provided in each case that $\bar{D}$ is a residue for every prime divisor of~$m$. This last condition, as the proof \aSeite{345} shows, is automatically satisfied for every prime in those progressions. Finally, all those numbers~$m$ are distributed evenly among the eight forms of our system, according to which of the progressions listed beside the forms contain them.

The following examples are treated in exactly the same way, so we need only give them briefly now:
\[
\Tag{(II)}
\bar{D} = -55 = -5·11 = 4n + 1.
\]
\Pg{350} Thus for the forms $f_{d}(x, y) = d (x^{2} - \bar{D} y^{2})$ we have
\[
\frakC(d) = (C_{5}, C_{11})
  = \left(\!\left(\frac{\bar{m}_{0}}{5}\right), \left(\frac{\bar{m}_{0}}{11}\right)\!\right).
\]
So here there are only the two total characters $(++)$~and~$(--)$, which plainly belong to the forms $x^{2} + 55y^{2}$ and $2(x^{2} + 55y^{2})$.

So all numbers~$m$ relatively prime to $2|\bar{D}| = 110$ that are representable everywhere by a form with kernel~$-55$ must satisfy one of the two conditions
\[
\frakC(m) = \left(\!\left(\frac{m}{5}\right), \left(\frac{m}{11}\right)\!\right)
  = (++) \quad\text{or}\quad = (--);
\]
that is, they must satisfy
\[
m \equiv \Congr{1, 4}{2, 3}\ (\mod.~5),\quad
m \equiv \Congr{1, 3, 4, 5, \Z9}{2, 6, 7, 8, 10}\ (\mod.~11).
\]
This gives the following table for the forms with kernel~$-55$:
\begin{gather*}
\begin{array}{r<{\;}|>{\;}c<{\;}|>{\;}l}
\hline
\hline
\ColHeadB{\small Form} &
\ColHeadB{\small \;Total character\;} &
\ColHead{\small Corresponding arithmetic progressions} \\
\hline\Strut
  x^{2} +55y^{2}\phantom{)} & (++) & 110l +1, \Z9, 31, 49, 59, 69, 71, 81, 89, \Z91   \\
2(x^{2} +55y^{2})           & (--) & 110l +7,  13, 17, 43, 57, 63, 73, 83, 87,  107.
\end{array} \\
\Tag{(III)}
\bar{D} = -42\Sic{114} = -2·3·7 = 8n + 6.
\end{gather*}
Here, by \Eq{(III')} \aSeite{334}, the total character of the forms $f_{d}(x, y)$ is given by
\[
\frakC(d) = (C_{2}, C_{3}, C_{7})
  = \left((-1)^{\efrac{(\bar{m}_{0}-1)(\bar{m}_{0}-3)}{8}},
          \left(\frac{\bar{m}_{0}}{3}\right),
          \left(\frac{\bar{m}_{0}}{7}\right)\!\right),
\]
and corresponding to the four possible total characters we get the four primitive forms
\[
 x^{2} + 42y^{2},\quad
3x^{2} + 14y^{2},\quad
2x^{2} + 21y^{2},\quad
6x^{2} +  7y^{2}.
\]

Here, for the numbers~$m$ relatively prime to $|\bar{D}| = 42$ and representable by a form with kernel~$-42$, the congruences
\[
m \equiv \Congr{1, 3}{5, 7}\ (\mod.~8),\quad
m \equiv \Congr{1}{2}\ (\mod.~3),\quad
m \equiv \Congr{1, 2, 4}{3, 5, 6}\ (\mod.~7)
\]
\Pg{351} must hold; from them we readily get the following table:
\begin{gather*}
\begin{array}{@{\quad}r<{\ }|>{\quad}c<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} &
\ColHeadB{\ Total character\ } &
\ColHead{\ Corresponding arithmetic progressions} \\
\hline\Strut
 x^{2} +  42y^{2} & (+++) & 168l + \Z1, 25, 43, 67,  121, 163  \\
3x^{2} +  14y^{2} & (+--) & 168l +  17, 41, 59, 83, \Z89, 131 \\
2x^{2} +  21y^{2} & (--+) & 168l +  23, 29, 53, 71, \Z95, 149 \\
6x^{2} + \Z7y^{2} & (-+-) & 168l +  13, 31, 55, 61,  103, 157.
\end{array} \\
\Tag{(IV)}
\bar{D} = -78 = -2·3·13 = 8n + 2. \\
\frakC(d) = (C_{2}, C_{3}, C_{13}\Sic{115})
  = \left((-1)^{\efrac{\bar{m}_{0}^{2}-1}{8}},
          \left(\frac{\bar{m}_{0}}{3}\right),
          \left(\frac{\bar{m}_{0}}{13}\right)\!\right).
\end{gather*}
Here too we get four possible total characters, which again correspond to the four primitive forms $ax^{2} + cy^{2}$ with kernel~$-78$. All numbers~$m$ relatively prime to $78$ that are representable by such forms must here satisfy the congruences
\begin{gather*}
m \equiv \Congr{1, 7}{3, 5}\ (\mod.~8),\quad
m \equiv \Congr{1}{2}\ (\mod.~3), \\
m \equiv \Congr{1, 3, 4, 9, 10, 12}{2, 5, 6, 7, \Z8, 11}\ (\mod.~13).
\end{gather*}
For each of those four forms we thus get $12$ arithmetic progressions with common difference $8·3·13 = 312$; we readily get the following table:
\[
\begin{array}{@{\quad}r<{\ }|>{\ }c<{\quad}|>{\quad}l@{\quad}}
\hline
\hline
\ColHeadB{Form} &
\ColHeadB{\ Total character\ } & \ColHead{\ Corresponding arithmetic progressions} \\
\hline\Strut
 x^{2} + 78y^{2} & (+++) & 312l + \Z\Z1, \Z25, \Z49, \Z55, \Z79, 103,\\
          &\qquad = \frakC(1) & \phantom{312l +{}}121, 127, 199, 217\Sic{116}, 289, 295 \\
2x^{2} + 39y^{2} & (+--) & 312l +  \Z41, \Z47, \Z71, \Z89, 119, 137,\\
          &\qquad = \frakC(2) & \phantom{312l +{}}161, 167, 215, 239, 281, 305 \\
3x^{2} + 26y^{2} & (--+) & 312l +  \Z29, \Z35, \Z53, \Z77, 101, 107,\\
          &\qquad = \frakC(3) & \phantom{312l +{}}131, 155, 173, 179, 251, 269 \\
6x^{2} + 13y^{2} & (-+-) & 312l +  \Z19, \Z37, \Z67, \Z85, 109, 115,\\
          & = \frakC(2)·\frakC(3) & \phantom{312l +{}}163, 187, 229, 253, 301, 307.
\end{array}.
\]

All the forms considered so far are definite; thus in those arithmetic progressions they always represent only the positive numbers~$m$ \Pg{352} for which $D$ is a quadratic residue. Finally, I will give a simple example with a positive kernel~$\bar{D}$, for which, then, all the positive and negative numbers in the corresponding arithmetic progressions are represented by the forms in question and for which $P = -1$ may also be used as the divisor of a form.
\begin{gather*}
\Tag{(V)}
\bar{D} = + 70 = 2·5·7 = 8n + 6. \\
\frakC(d)
  = (C_{2}, C_{5}, C_{7})
  = \left((-1)^{\efrac{(\bar{m}_{0}-1)(\bar{m}_{0}-3)}{8}},
          \left(\frac{\bar{m}_{0}}{5}\right),
          \left(\frac{\bar{m}_{0}}{7}\right)\!\right).
\end{gather*}
To match the four possible characters, we may choose the forms that come from the principal form $x^{2} - 70y^{2}$ by multiplication by $-1$~and~$2$, since the corresponding characters
\[
\frakC(-1) = (-+-) \quad\text{and}\quad \frakC(2) = (--+)
\]
are distinct from one another. The conditions for representability of all positive or negative numbers relatively prime to $70$ now become
\[
m \equiv \Congr{1, 3}{5, 7}\ (\mod.~8),\quad
m \equiv \Congr{1, 4}{2, 3}\ (\mod.~5),\quad
m \equiv \Congr{1, 2, 4}{3, 5, 6}\ (\mod.~7).
\]

Thus here these numbers~$m$ can be specified modulo $8·5·7 = 280$ in $2·2·3 = 12$ distinct ways. This gives the following table:
\[
\begin{array}{@{\ }r<{\ }|>{\ }c<{\quad}|>{\quad}l@{\ }}
\hline
\hline
\ColHeadB{Form} &
\ColHeadB{\ Total character\ } &
\ColHead{Corresponding arithmetic progressions} \\
\hline\Strut
 x^{2} -     70y^{2} & (+++) & 280l + \Z1, \Z9, 11, 51, 81, 99, 121, \\
                     & \qquad= \frakC(1)  & \phantom{280l-{}}169, 179, 211, 219, 249 \\
70x^{2} - \Z\Z y^{2} & (-+-) & 280l - \Z1, \Z9, 11, 51, 81, 99, 121, \\
                     & \qquad= \frakC(-1) & \phantom{280l-{}}169, 179, 211, 219, 249 \\
2x^{2} -     35y^{2} & (--+) & 280l +  23,  37, 53, 93, 127, 183, \\
                     & \qquad= \frakC(2)  & \phantom{280l-{}}197, 207, 247, 253, 263, 277 \\
35x^{2} -   \Z2y^{2} & (+--) & 280l -  23,  37, 53, 93, 127, 183, \\
                     & \qquad= \frakC(-2) & \phantom{280l-{}}197, 207, 247, 253, 263, 277.
\end{array}.
\]

\setcounter{footnote}{0}\PaperStart{15}{Index and errata}
\HEAD{\Pg{353}Index.}
{\centering\small (The numbers give the page on which the word in question is explained, mostly in spaced type.)\par}\medskip
\AtKey{en-p-354}\AtKey{en-p-355}\begin{multicols}{2}\small\raggedright
\IxM{absolute value}{}
\IxS{of a $g$-adic number}{\Go{\Here-p-197}{197}}
\IxS{of a number}{\Go{\Here-p-18}{18}}
\IxS{of a $p$-adic number}{\Go{\Here-p-108}{108}}
\IxM{addition}{}
\IxS{of $g$-adic numbers}{\Go{\Here-p-63}{63}}
\IxS{of logarithms}{\Go{\Here-p-165}{165}}
\IxM{antilogarithm}{\Go{\Here-p-165}{165}}
\IxM{approximate values}{}
\IxS{of $g$-adic numbers}{\Go{\Here-p-55}{55}, \Go{\Here-p-58}{58}}
\IxS{of infinite series}{\Go{\Here-p-117}{117}}
\IxS{of power series}{\Go{\Here-p-119}{119}}
\IxM{Archimedean axiom}{\Go{\Here-p-114}{114}}
\IxM{arithmetic progression, primes in an}{\Go{\Here-p-32}{32}, \Go{\Here-p-303}{303}, \Go{\Here-p-346}{346}}
\IxM{associative law}{}
\IxS{of addition}{\Go{\Here-p-1}{1}}
\IxS{of multiplication}{\Go{\Here-p-2}{2}}
\IxGap
\IxM{base number, reduced, belonging to~$g$}{\Go{\Here-p-198}{198}}
\IxM{basis of a module}{\Go{\Here-p-10}{10}}
\IxM{binary quadratic forms}{\Go{\Here-p-294}{294}}
\IxGap
\IxM{character of a form with respect to~$p$}{\Go{\Here-p-327}{327}}
\IxM{Chebyshev's theorem on primes}{\Go{\Here-p-31}{31}}
\IxM{circle of convergence of a power series}{\Go{\Here-p-121}{121}}
\IxM{class of one modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{commutative law}{}
\IxS{of addition}{\Go{\Here-p-2}{2}}
\IxS{of multiplication}{\Go{\Here-p-2}{2}}
\IxM{complementary divisor of an index system}{\Go{\Here-p-213}{213}}
\IxM{component, $p$-adic, of a $g$-adic number}{\Go{\Here-p-88}{88}}
\IxM{conditionally convergent series}{\Go{\Here-p-118}{118}}
\IxM{congruence}{}
\IxS{modulo~$g^{\rho}$}{\Go{\Here-p-51}{51}}
\IxS{of $g$-adic numbers}{\Go{\Here-p-59}{59}, \Go{\Here-p-63}{63}}
\IxM{congruence classes of integers modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{congruent}{}
\IxS{numbers}{\Go{\Here-p-183}{183}}
\IxS{numbers modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{continuous functions}{\Go{\Here-p-130}{130}}
\IxM{convergence}{\Go{\Here-p-114}{114}}
\IxM{convergent $p$-adic series}{\Go{\Here-p-117}{117}}
\IxGap
\IxM{decomposition theorem for the Hilbert symbol}{\Go{\Here-p-318}{318}}
\IxM{definite and indefinite forms for~$K(p)$}{\Go{\Here-p-330}{330}}
\IxM{derivative}{}
\IxS{of a function}{\Go{\Here-p-130}{130}}
\IxS{of a power series}{\Go{\Here-p-126}{126}}
\IxM{derived series}{\Go{\Here-p-126}{126}}
\IxM{difference}{}
\IxS{of logarithms}{\Go{\Here-p-166}{166}, \Go{\Here-p-215}{215}}
\IxS{of two power series}{\Go{\Here-p-124}{124}}
\IxM{differentiable function}{\Go{\Here-p-130}{130}}
\IxM{differential quotient}{\Go{\Here-p-130}{130}}
\IxM{differentiation}{\Go{\Here-p-126}{126}}
\IxM{discriminant of binary forms}{\Go{\Here-p-302}{302}}
\IxM{distributive law}{\Go{\Here-p-2}{2}}
\IxM{divisibility of rational numbers modulo~$g$}{\Go{\Here-p-39}{39}}
\IxM{division, law of unrestricted and unique}{\Go{\Here-p-3}{3}}
\IxM{divisor}{}
\IxS{of a congruence class modulo~$g$}{\Go{\Here-p-96}{96}}
\IxS{of an index system}{\Go{\Here-p-213}{213}}
\IxS{of a quadratic form}{\Go{\Here-p-294}{294}}
\IxS{of the principal logarithm of a $g$-adic number}{\Go{\Here-p-217}{217}}
\IxS{of zero}{\Go{\Here-p-92}{92}}
\IxM{divisors of zero}{\Go{\Here-p-92}{92}}
\IxM{double series}{\Go{\Here-p-118}{118}}
\IxGap
\IxM{element of an order number}{\Go{\Here-p-200}{200}}
\IxM{equality}{}
\IxS{for the domain of~$g$}{\Go{\Here-p-75}{75}}
\IxS{of $g$-adic numbers}{\Go{\Here-p-60}{60}, \Go{\Here-p-63}{63}}
\IxS{of logarithms}{\Go{\Here-p-165}{165}}
\IxS{of the indices of $g$-adic roots of unity}{\Go{\Here-p-211}{211}}
\IxS{of the indices of units}{\Go{\Here-p-177}{177}}
\IxS{of two order numbers}{\Go{\Here-p-202}{202}}
\IxS{of two rings with different base numbers}{\Go{\Here-p-76}{76}}
\IxM{equivalent}{}
\IxS{forms with the same kernel}{\Go{\Here-p-339}{339}}
\IxS{$g$-adic numbers}{\Go{\Here-p-202}{202}}
\IxS{quadratic forms}{\Go{\Here-p-295}{295}}
\IxS{quadratic forms modulo~$p$}{\Go{\Here-p-300}{300}}
\IxM{Euclidean algorithm}{\Go{\Here-p-22}{22}}
\IxM{Euler's criterion}{\Go{\Here-p-262}{262}}
\IxM{exponential function}{}
\IxS{for the domain of~$g$}{\Go{\Here-p-205}{205}}
\IxS{for the domain of~$p$}{\Go{\Here-p-139}{139}}
\IxM{exponent of an element in a group}{\Go{\Here-p-105}{105}}
\IxGap
\IxM{factorization, unique, of numbers into primes}{\Go{\Here-p-33}{33}}
\IxM{Fermat's (little) theorem}{\Go{\Here-p-103}{103}}
\IxM{field}{}
\IxS{$K(a, b, \dots c)$}{\Go{\Here-p-6}{6}}
\IxS{$K(1)$ of the rational numbers}{\Go{\Here-p-40}{40}}
\IxS{$K(p)$ of the $p$-adic numbers}{\Go{\Here-p-107}{107}}
\IxS{of the congruence classes modulo~$p$}{\Go{\Here-p-47}{47}}
\IxM{function}{\Go{\Here-p-129}{129}}
\IxM{fundamental laws of addition and multiplication (after E.~Steinitz)}{\Go{\Here-p-1}{1}, \Go{\Here-p-2}{2}, \Go{\Here-p-3}{3}}
\IxM{fundamental theorem for ternary forms}{\Go{\Here-p-321}{321}}
\IxGap
\IxM{$g$-adic numbers}{}
\IxS{general}{\Go{\Here-p-57}{57}, \Go{\Here-p-63}{63}}
\IxS{integral and fractional}{\Go{\Here-p-58}{58}, \Go{\Here-p-61}{61}}
\IxM{$g$-adic representation of rational numbers}{\Go{\Here-p-49}{49}}
\IxM{Gauss's function~$\phi(g)$}{\Go{\Here-p-97}{97}}
\IxM{Gauss's lemma}{\Go{\Here-p-266}{266}}
\IxM{genera of binary forms}{\Go{\Here-p-339}{339}}
\IxM{Goldbach's theorem}{\Go{\Here-p-29}{29}}
\IxM{greatest common divisor}{\Go{\Here-p-20}{20}}
\IxM{groups}{\Go{\Here-p-10}{10}}
\IxGap
\IxM{half-system}{\Go{\Here-p-265}{265}}
\IxM{Hilbert symbol~$\left(\dfrac{d, e}{p}\right)$}{\Go{\Here-p-315}{315}}
\IxGap
\IxM{identity element}{}
\IxS{for addition}{\Go{\Here-p-3}{3}}
\IxS{for multiplication}{\Go{\Here-p-5}{5}}
\IxM{index}{}
\IxS{of a $g$-adic number}{\Go{\Here-p-215}{215}}
\IxS{of a $g$-adic root of unity}{\Go{\Here-p-211}{211}}
\IxS{of a $p$-adic number}{\Go{\Here-p-163}{163}}
\IxS{of a real number, for~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxS{of a unit modulo~$g$}{\Go{\Here-p-221}{221}}
\IxS{of a unit modulo~$2^{k}$}{\Go{\Here-p-177}{177}}
\IxS{of a unit modulo~$p^{k}$}{\Go{\Here-p-176}{176}}
\IxM{index divisor}{}
\IxS{of a $g$-adic number}{\Go{\Here-p-217}{217}}
\IxS{of a $p$-adic number}{\Go{\Here-p-167}{167}}
\IxM{infinitely small values}{\Go{\Here-p-129}{129}}
\IxM{integral and fractional rational numbers modulo~$g$}{\Go{\Here-p-36}{36}}
\IxM{integral solutions of congruences}{\Go{\Here-p-185}{185}}
\IxM{invariant of a congruence class modulo~$p$}{\Go{\Here-p-160}{160}}
\IxM{inverse substitution}{\Go{\Here-p-295}{295}}
\IxGap
\IxM{Jacobi--Legendre symbol~$\left(\dfrac{P}{Q}\right)$}{\Go{\Here-p-281}{281}}
\IxGap
\IxM{kernel of a discriminant}{\Go{\Here-p-334}{334}}
\IxGap
\IxM{least common multiple}{\Go{\Here-p-26}{26}}
\IxM{Legendre symbol~$\left(\dfrac{p}{q}\right)$}{\Go{\Here-p-250}{250}}
\IxM{limit}{\Go{\Here-p-114}{114}}
\IxM{logarithm}{}
\IxS{of a $g$-adic number}{\Go{\Here-p-215}{215}}
\IxS{of a $g$-adic principal unit}{\Go{\Here-p-206}{206}}
\IxS{of a $p$-adic number}{\Go{\Here-p-164}{164}}
\IxS{of a $p$-adic principal unit}{\Go{\Here-p-143}{143}}
\IxS{of a real number, for~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxGap
\IxM{magnitude}{}
\IxS{of $g$-adic numbers}{\Go{\Here-p-202}{202}}
\IxS{of $p$-adic numbers}{\Go{\Here-p-112}{112}}
\IxM{minuend}{\Go{\Here-p-3}{3}}
\IxM{module~$M(a, b, c, \dots)$}{\Go{\Here-p-8}{8}}
\IxM{modulus of a congruence}{\Go{\Here-p-40}{40}}
\IxM{multiple roots of an equation}{\Go{\Here-p-147}{147}}
\IxM{multiplication of $g$-adic numbers}{\Go{\Here-p-63}{63}}
\IxGap
\IxM{negative order numbers}{\Go{\Here-p-202}{202}}
\IxM{neighborhood of a number}{\Go{\Here-p-129}{129}}
\IxM{normal form of a $g$-adic number}{}
\IxS{additive}{\Go{\Here-p-88}{88}}
\IxS{multiplicative}{\Go{\Here-p-89}{89}}
\IxM{normalized representation of a rational number}{\Go{\Here-p-38}{38}}
\IxM{number of divisors of a number}{\Go{\Here-p-35}{35}}
\IxM{number ray of the rational units}{\Go{\Here-p-39}{39}}
\IxM{number systems}{\Go{\Here-p-200}{200}}
\IxGap
\IxM{ordering of $p$-adic numbers by magnitude}{\Go{\Here-p-112}{112}}
\IxM{order number}{}
\IxS{for the domain of~$g$}{\Go{\Here-p-199}{199}}
\IxS{for the domain of~$p$}{\Go{\Here-p-107}{107}}
\IxGap
\IxM{$p$-adic numbers, integral and fractional}{\Go{\Here-p-108}{108}}
\IxM{period of the indices of $g$-adic roots of unity}{\Go{\Here-p-212}{212}}
\IxM{power residues for the domain~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{prime divisors of zero}{\Go{\Here-p-92}{92}}
\IxM{prime numbers}{\Go{\Here-p-28}{28}}
\IxM{primitive}{}
\IxS{forms}{\Go{\Here-p-332}{332}}
\IxS{roots modulo~$p$}{\Go{\Here-p-161}{161}}
\IxS{roots modulo~$p^{k}$}{\Go{\Here-p-173}{173}}
\IxS{roots of unity}{\Go{\Here-p-152}{152}}
\IxM{principal class modulo~$g$}{\Go{\Here-p-103}{103}}
\IxM{principal form, binary}{\Go{\Here-p-314}{314}}
\IxM{principal logarithm}{}
\IxS{of a $g$-adic number}{\Go{\Here-p-207}{207}}
\IxS{of a $p$-adic number}{\Go{\Here-p-164}{164}}
\IxS{of a real number, for~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxM{principal unit}{}
\IxS{belonging to a $g$-adic number}{\Go{\Here-p-197}{197}}
\IxS{belonging to a $p$-adic number}{\Go{\Here-p-163}{163}}
\IxS{modulo~$g$}{\Go{\Here-p-103}{103}}
\IxM{product of two power series}{\Go{\Here-p-124}{124}}
\IxM{proper representation of an integer by a form}{\Go{\Here-p-300}{300}}
\IxGap
\IxM{quadratic}{}
\IxS{form}{\Go{\Here-p-214}{214}}
\IxS{residues for~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxS{residues modulo~$p$}{\Go{\Here-p-260}{260}}
\IxM{quotient}{\Go{\Here-p-3}{3}, \Go{\Here-p-15}{15}}
\IxS{of $g$-adic numbers}{\Go{\Here-p-189}{189}}
\IxS{of $p$-adic numbers}{\Go{\Here-p-109}{109}}
\IxS{of unit classes modulo~$g$}{\Go{\Here-p-100}{100}}
\IxGap
\IxM{radius of the circle of convergence of a power series}{\Go{\Here-p-121}{121}}
\IxM{rays}{\Go{\Here-p-10}{10}}
\IxM{reciprocal unit}{\Go{\Here-p-100}{100}}
\IxM{reciprocity law}{\Go{\Here-p-272}{272}}
\IxS{for the Jacobi--Legendre symbol}{\Go{\Here-p-282}{282}, \Go{\Here-p-324}{324}}
\IxM{reduced}{}
\IxS{and non-reduced $g$-adic numbers}{\Go{\Here-p-54}{54}, \Go{\Here-p-58}{58}}
\IxS{form}{\Go{\Here-p-296}{296}}
\IxS{part of a $g$-adic number}{\Go{\Here-p-251}{251}}
\IxM{relatively prime numbers}{\Go{\Here-p-24}{24}}
\IxM{representation}{}
\IxS{of numbers for the domain~$K(p_{\infty})$}{\Go{\Here-p-293}{293}}
\IxS{of rational numbers by binary forms}{\Go{\Here-p-325}{325}}
\IxM{residue system, complete, modulo~$g$}{\Go{\Here-p-43}{43}}
\IxM{ring}{\Go{\Here-p-13}{13}}
\IxS{composed of two fields}{\Go{\Here-p-15}{15}}
\IxS{of all numbers integral modulo~$g$}{\Go{\Here-p-37}{37}}
\IxS{of the congruence classes modulo~$g$}{\Go{\Here-p-47}{47}}
\IxM{root of unity}{}
\IxS{belonging to a $g$-adic number}{\Go{\Here-p-197}{197}}
\IxS{belonging to a $p$-adic number}{\Go{\Here-p-163}{163}}
\IxM{roots of equations in the ring~$R(g)$}{\Go{\Here-p-208}{208}}
\IxGap
\IxM{sieve of Eratosthenes}{\Go{\Here-p-28}{28}}
\IxM{subdomain of a ring}{\Go{\Here-p-76}{76}}
\IxM{subgroups}{\Go{\Here-p-12}{12}}
\IxM{subtraction}{}
\IxS{law of unrestricted and unique}{\Go{\Here-p-2}{2}}
\IxS{of $g$-adic numbers}{\Go{\Here-p-68}{68}}
\IxM{subtrahend}{\Go{\Here-p-3}{3}}
\IxM{sum}{}
\IxS{of a $p$-adic series}{\Go{\Here-p-117}{117}}
\IxS{of logarithms}{\Go{\Here-p-165}{165}, \Go{\Here-p-215}{215}}
\IxS{of the divisors of a number}{\Go{\Here-p-35}{35}}
\IxS{of two power series}{\Go{\Here-p-124}{124}}
\IxM{supplementary theorems to the reciprocity law}{\Go{\Here-p-270}{270}}
\IxGap
\IxM{Taylor expansion}{\Go{\Here-p-131}{131}}
\IxM{ternary quadratic forms}{\Go{\Here-p-294}{294}}
\IxM{total character of a primitive genus}{\Go{\Here-p-340}{340}}
\IxGap
\IxM{unconditionally convergent series}{\Go{\Here-p-118}{118}}
\IxM{unit}{}
\IxS{modulo~$g$}{\Go{\Here-p-96}{96}}
\IxS{rational, for the domain of~$g$}{\Go{\Here-p-38}{38}}
\IxM{unit classes modulo~$g$}{\Go{\Here-p-41}{41}, \Go{\Here-p-96}{96}}
\IxGap
\IxM{value}{}
\IxS{of a $g$-adic number for the domain of a divisor of~$g$}{\Go{\Here-p-70}{70}, \Go{\Here-p-77}{77}}
\IxS{of a quotient modulo~$M$}{\Go{\Here-p-186}{186}}
\IxM{variable quantity}{\Go{\Here-p-129}{129}}
\IxGap
\IxM{zero class modulo~$g$}{\Go{\Here-p-40}{40}}
\IxM{zero field~$K(0)$}{\Go{\Here-p-7}{7}}
\IxM{zero module~$M(0)$}{\Go{\Here-p-9}{9}}
\end{multicols}
\HEAD{\Pg{356}Errata.}
\ErrLine{138}{Line 14 from the top: for $\bar{\alpha}_{0}, \bar{\alpha}_{1}, \dots \bar{\alpha}_{\nu}$ read $\bar{a}_{0}, \bar{a}_{1}, \dots \bar{a}_{\nu}$.}
\ErrLine{164}{Line 10 from the bottom: for \foreignlanguage{ngerman}{st} read \foreignlanguage{ngerman}{ist}.}
\ErrLine{238}{Line 10 from the bottom: for $p^{\efrac{k}{}}$ read $p^{\efrac{k}{\mu}}$.}
\ErrLine{263}{In the running head, § 1 is to be added.}
\ErrLine{299}{Line 11 from the bottom: for \foreignlanguage{ngerman}{m} read \foreignlanguage{ngerman}{im}.}
\ErrLine{301}{Line 1 from the bottom: for $2b$ read $b$.}
\ErrLine{317}{Line 6 from the top: for \foreignlanguage{ngerman}{sind} read \foreignlanguage{ngerman}{ist}.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand the works in English that use the word; the \Go{sources}{list of these works} follows the notation guide. A few words are our own rendering, because Hensel's ideas had no established English name in these works.\par
\medskip
\TermHeading
\TermRow{1}{abgeleitete Reihe; Ableitung; Differentialquotient}{derived series; derivative; differential quotient}{\Go{ref-8}{Goursat I}, \Go{ref-12}{Harkness--Morley 1893}}
\TermRow{2}{absoluter Betrag; absoluter Wert}{absolute value}{\Go{ref-2}{Reid}, \Go{ref-10}{Whittaker--Watson}}
\TermRow{3}{additive Normalform; multiplikative Normalform}{additive normal form; multiplicative normal form}{in common use}
\TermRow{4}{Anfangsglied}{initial term}{\Go{ref-7}{Forsyth}, \Go{ref-11}{Hancock}}
\TermRow{5}{äquivalent; Klasse; Geschlecht, Geschlechter}{equivalent; class; genus, genera}{\Go{ref-3}{Smith}, \Go{ref-4}{Mathews}}
\TermRow{6}{arithmetische Reihe (Primzahlen in ihr)}{arithmetic progression}{\Go{ref-3}{Smith}, \Go{ref-5}{Carmichael}}
\TermRow{7}{assoziatives, kommutatives, distributives Gesetz}{associative, commutative, distributive law}{\Go{ref-4}{Mathews}}
\TermRow{8}{Basis (eines Moduls; einer Potenz)}{basis (of a module); base (of a power)}{\Go{ref-2}{Reid}}
\TermRow{9}{bedingt (unbedingt, gleichmäßig) konvergent}{conditionally (unconditionally, uniformly) convergent}{\Go{ref-10}{Whittaker--Watson}}
\TermRow{10}{Bereich; Zahlbereich; Teilbereich}{domain; number domain; subdomain}{\Go{ref-2}{Reid}, \Go{ref-8}{Goursat I}}
\TermRow{11}{binäre, ternäre quadratische Form}{binary, ternary quadratic form}{\Go{ref-3}{Smith}, \Go{ref-4}{Mathews}}
\TermRow{12}{Charakter; Gesamtcharakter; Hauptform}{character; total character; principal form}{\Go{ref-3}{Smith}, \Go{ref-4}{Mathews}}
\TermRow{13}{definite, indefinite Form; primitive Form}{definite, indefinite form; primitive form}{\Go{ref-3}{Smith}, \Go{ref-6}{Dickson}}
\TermRow{14}{Dekompositionssatz; Vertauschungssatz}{decomposition theorem; interchange theorem}{our rendering; no established English word was found}
\TermRow{15}{Diskriminante; Kern einer Diskriminante}{discriminant; kernel of a discriminant}{\Go{ref-3}{Smith}, \Go{ref-6}{Dickson}; \emph{kernel}: our rendering}
\TermRow{16}{eigentliche Darstellung; darstellbar}{proper representation; representable}{\Go{ref-3}{Smith}, \Go{ref-4}{Mathews}}
\TermRow{17}{eingliedriger Modul; Grundelement}{single-generator module; generator}{our rendering; no established English word was found}
\TermRow{18}{Einheit; reziproke Einheit; Einheitsklasse}{unit; reciprocal unit; unit class}{\Go{ref-3}{Smith}, \Go{ref-6}{Dickson}; \emph{unit class}: our rendering}
\TermRow{19}{Einheitselement, Einselement; Nullelement}{identity element; zero element}{in common use}
\TermRow{20}{Einheitswurzel; primitive Einheitswurzel}{root of unity; primitive root of unity}{\Go{ref-3}{Smith}, \Go{ref-4}{Mathews}}
\TermRow{21}{Euklidisches Teilerverfahren}{Euclidean algorithm}{in common use}
\TermRow{22}{Eulersches Kriterium; Gausssches Lemma}{Euler's criterion; Gauss's lemma}{\Go{ref-2}{Reid}, \Go{ref-6}{Dickson}}
\TermRow{23}{Exponentensystem}{system of exponents}{in common use}
\TermRow{24}{Exponentialfunktion; Exponentialdarstellung}{exponential function; exponential representation}{\Go{ref-8}{Goursat I}; \emph{exponential representation}: our rendering}
\TermRow{25}{Fermatscher, Wilsonscher Satz}{Fermat's theorem; Wilson's theorem}{\Go{ref-2}{Reid}, \Go{ref-6}{Dickson}}
\TermRow{26}{Fundamentalsatz; Satz; Hilfssatz; Lemma}{fundamental theorem; theorem; lemma; lemma}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}}
\TermRow{27}{für den Bereich von $p$}{for the domain of $p$}{our rendering; no established English word was found; said of equations and properties of $p$-adic numbers, as against \emph{modulo~$p$}}
\TermRow{28}{$g$-adische Darstellung}{$g$-adic representation}{our rendering; no established English word was found}
\TermRow{29}{$g$-adische Zahl; $p$-adische Zahl}{$g$-adic number; $p$-adic number}{\Go{ref-1}{MacDuffee}}
\TermRow{30}{ganze $g$-adische Zahl; gebrochene $g$-adische Zahl}{integral $g$-adic number; fractional $g$-adic number}{our rendering; no established English word was found}
\TermRow{31}{ganze Zahl; gebrochene Zahl}{integer; fraction}{\Go{ref-2}{Reid}, \Go{ref-6}{Dickson}}
\TermRow{32}{Grenzwert; Grenze}{limit; bound}{\Go{ref-10}{Whittaker--Watson}, \Go{ref-8}{Goursat I}}
\TermRow{33}{Größe; Größenanordnung; veränderliche Größe}{magnitude, quantity; ordering by magnitude; variable quantity}{in common use}
\TermRow{34}{größter gemeinsamer Teiler; kleinstes gemeinsames Vielfaches}{greatest common divisor; least common multiple}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}}
\TermRow{35}{Grundgesetze}{fundamental laws}{in common use}
\TermRow{36}{Grundzahl}{base number}{our rendering; no established English word was found; the number $g$ or $p$ in whose powers the numbers are expanded}
\TermRow{37}{Gruppe; Untergruppe}{group; subgroup}{\Go{ref-6}{Dickson}, \Go{ref-3}{Smith}}
\TermRow{38}{Halbsystem}{half-system}{our rendering; no established English word was found}
\TermRow{39}{Haupteinheit; Hauptklasse}{principal unit; principal class}{in common use}
\TermRow{40}{Index, Indizes; Indexsystem; Indexteiler}{index, indices; index system; index divisor}{\Go{ref-2}{Reid}, \Go{ref-3}{Smith}; \emph{index divisor}: our rendering}
\TermRow{41}{komplementärer Teiler}{complementary divisor}{\Go{ref-6}{Dickson}}
\TermRow{42}{komplementäres Element}{complementary element}{our rendering; no established English word was found}
\TermRow{43}{Komponente ($p$-adische, einer $g$-adischen Zahl)}{component}{in common use}
\TermRow{44}{komponieren; komponierter Ring; Komposition; Dekomposition}{to compose; composed ring; composition; decomposition}{in common use}
\TermRow{45}{kongruent; inkongruent; Kongruenz}{congruent; incongruent; congruence}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}}
\TermRow{46}{Kongruenzklasse; Zahlklasse; Nullklasse; Einsklasse}{congruence class; number class; zero class; class of one}{our rendering; no established English word was found}
\TermRow{47}{Konvergenzbereich}{domain of convergence}{\Go{ref-10}{Whittaker--Watson}}
\TermRow{48}{Konvergenzkreis}{circle of convergence}{\Go{ref-10}{Whittaker--Watson}}
\TermRow{49}{Körper; Zahlkörper; Nullkörper}{field; number field; zero field}{\Go{ref-1}{MacDuffee}, \Go{ref-6}{Dickson}; \emph{zero field}: our rendering}
\TermRow{50}{Legendresches Zeichen (Symbol); Jacobi-Legendresches Symbol; Hilbertsches Symbol}{Legendre symbol; Jacobi–Legendre symbol; Hilbert symbol}{\Go{ref-5}{Carmichael}, \Go{ref-3}{Smith}}
\TermRow{51}{Logarithmus; Hauptlogarithmus; Numerus}{logarithm; principal logarithm; antilogarithm}{\Go{ref-13}{Harkness--Morley 1898}}
\TermRow{52}{Minuendus; Subtrahendus}{minuend; subtrahend}{in common use}
\TermRow{53}{Modul (einer Kongruenz)}{modulus}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}; the number of a congruence}
\TermRow{54}{modulo $g$ ganz; modulo $g$ gebrochen}{integral modulo $g$; fractional modulo $g$}{our rendering; no established English word was found}
\TermRow{55}{Modul (Zahlensystem)}{module}{\Go{ref-3}{Smith}; a system of numbers closed under addition and subtraction}
\TermRow{56}{Näherungswert}{approximate value}{in common use}
\TermRow{57}{Nullmodul}{zero module}{our rendering; no established English word was found}
\TermRow{58}{Ordnungszahl; Ordnung; von gerader (ungerader) Ordnung}{order number; order; of even (odd) order}{our rendering; no established English word was found; the exponent of $p$ in a $p$-adic number}
\TermRow{59}{primitive Wurzel; Kongruenzwurzel}{primitive root; congruence root}{\Go{ref-6}{Dickson}, \Go{ref-3}{Smith}}
\TermRow{60}{Primzahl; Primzahlpotenz; zusammengesetzte Zahl}{prime number, prime; prime power; composite number}{\Go{ref-2}{Reid}, \Go{ref-6}{Dickson}}
\TermRow{61}{quadratischer Rest; Nichtrest; Potenzrest}{quadratic residue; nonresidue; power residue}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}}
\TermRow{62}{Quadratzahl}{square number, square}{\Go{ref-3}{Smith}}
\TermRow{63}{Rechenoperation; elementare Rechenoperationen}{arithmetic operation; elementary arithmetic operations}{in common use}
\TermRow{64}{reduzierte Form; reduzierte Zahl; reduzierter Bestandteil}{reduced form; reduced number; reduced part}{in common use}
\TermRow{65}{reduzierte Grundzahl}{reduced base number}{our rendering; no established English word was found}
\TermRow{66}{Reihe; Doppelreihe; Partialreihe; Potenzreihe}{series; double series; partial series; power series}{\Go{ref-10}{Whittaker--Watson}, \Go{ref-8}{Goursat I}, \Go{ref-7}{Forsyth}}
\TermRow{67}{reine Gleichung; reine Kongruenz}{pure equation; pure congruence}{in common use}
\TermRow{68}{relativ prim}{coprime}{kept apart from \emph{teilerfremd}, as in the original}
\TermRow{69}{Restsystem; vollständiges Restsystem; Divisionsrest}{residue system; complete residue system; remainder of the division}{\Go{ref-2}{Reid}}
\TermRow{70}{Reziprozitätsgesetz; Ergänzungssätze}{reciprocity law; supplementary theorems}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}}
\TermRow{71}{Ring; Zahlring; Zahlenring}{ring; number ring}{\Go{ref-1}{MacDuffee}; \emph{number ring}: our rendering}
\TermRow{72}{Strahl; Zahlstrahl}{ray; number ray}{our rendering; no established English word was found; Hensel's second word for a group, after Fueter}
\TermRow{73}{Taylorsche Entwicklung}{Taylor expansion}{\Go{ref-10}{Whittaker--Watson}}
\TermRow{74}{Teiler der Null; Divisor der Null; Nullteiler; Primteiler der Null}{divisor of zero; prime divisor of zero}{in common use}
\TermRow{75}{Teiler des Hauptlogarithmus}{divisor of the principal logarithm}{our rendering; no established English word was found}
\TermRow{76}{Teiler; Divisor; Primteiler; Primfaktor}{divisor; divisor; prime divisor; prime factor}{\Go{ref-3}{Smith}, \Go{ref-2}{Reid}}
\TermRow{77}{teilerfremd}{relatively prime}{\Go{ref-2}{Reid}, \Go{ref-3}{Smith}}
\TermRow{78}{Umgebung}{neighborhood}{\Go{ref-9}{Goursat II}, \Go{ref-8}{Goursat I}, \Go{ref-11}{Hancock}}
\TermRow{79}{Verknüpfungsoperation}{operation of combination}{our rendering; no established English word was found}
\TermRow{80}{Vielfaches; Multiplum}{multiple}{\Go{ref-6}{Dickson}}
\TermRow{81}{vier Spezies}{four species}{the old name of the four arithmetic operations}
\TermRow{82}{Zahlensystem; Ziffer; Stelle}{number system; digit; place}{\Go{ref-5}{Carmichael}, \Go{ref-2}{Reid}, \Go{ref-6}{Dickson}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep the notation of the book. The entries below explain the signs that recur, and those that are now written in another way. The links on the right open the printed page on which the sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent Words that the print stresses by spaced letters stand in italics, and names of persons in ordinary type. The numbers of the formulas stand on the right, in the print on the left. References in the text keep the page numbers of the print and lead to them. A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint can be seen there. The mark ,, in a column repeats the word above it.\par\smallskip
\noindent The German capitals are \(\mathfrak A\)~(A), \(\mathfrak B\)~(B), \(\mathfrak C\)~(C), \(\mathfrak E\)~(E), \(\mathfrak L\)~(L) and \(\mathfrak P\)~(P), the small letters \(\mathfrak c\)~(c), \(\mathfrak f\)~(f) and \(\mathfrak x\)~(x).\par
\Subhead{Domains of numbers}
\Sym{7}{\(K(0),\ K(1)\)}{\(K(1)\) is the field of the rational numbers. \(K(0)\) is the zero field, which contains the number~0 alone.}
\Sym{8}{\(M(a, b, \dots)\)}{The module of all numbers that arise from \(a, b, \dots\) by addition and subtraction. Two moduli are equal when they contain the same numbers.}
\Sym{57}{\(R(g)\)}{The ring of all \(g\)-adic numbers for the base number~\(g\). The base number may be composite; then the ring contains divisors of zero.}
\Sym{107}{\(K(p)\)}{The field of the \(p\)-adic numbers, for a prime number~\(p\). The usual sign today is \(\mathbf Q_p\).}
\Sym{292}{\(K(p_\infty)\)}{The field of all real numbers, placed beside the fields \(K(p)\) as the one that belongs to an infinite prime~\(p_\infty\).}
\Subhead{\texorpdfstring{\(g\)-adic numbers}{g-adic numbers}}
\Sym{52}{\(a_0,\,a_1\,a_2\,a_3 \dots\ (g)\)}{The \(g\)-adic number \(a_0 + a_1 g + a_2 g^2 + a_3 g^3 + \dots\). The comma stands after the digit of \(g^0\), and the powers of \(g\) rise from left to right. Further digits before it belong to the negative powers.}
\Sym{75}{\(A = B\ (g)\)}{\(A\) and \(B\) are equal \emph{for the domain of~\(g\)}: their approximate values are congruent modulo every power of~\(g\), however high.}
\Sym{79}{\(1_P,\ 1_Q\)}{For \(g = PQ\) with \(P\) and \(Q\) relatively prime, \(1_P\) is the \(g\)-adic number that equals 1 for the domain of~\(P\) and 0 for the domain of~\(Q\). \(1_Q\) is defined in the same way, and \(1_P + 1_Q = 1\).}
\Sym{88}{\(A_p\)}{The additive component of \(A\) that belongs to the prime factor \(p\) of~\(g\). It equals \(A\) for the domain of~\(p\) and 0 for the domains of the other prime factors, so that \(A = A_p + A_q + \dots + A_r\).}
\Sym{90}{\(\mathfrak A_p\)}{The multiplicative component. It equals \(A\) for the domain of~\(p\) and 1 for the domains of the other prime factors, so that \(A = \mathfrak A_p \mathfrak A_q \dots \mathfrak A_r\).}
\Sym{196}{\(\bar p,\ \bar w_p,\ \bar E_p\)}{The \(g\)-adic numbers that equal \(p\), \(w_p\), \(E_p\) for the domain of~\(p\) and 1 for the domains of the other prime factors of~\(g\).}
\Sym{97}{\(\varphi(g)\)}{The number of classes of units modulo~\(g\), that is, of the integers incongruent modulo~\(g\) and prime to~\(g\).}
\Subhead{\texorpdfstring{Magnitude, exponential function and logarithm for \(p\)}{Magnitude, exponential function and logarithm for p}}
\Sym{108}{\(|A|\)}{The absolute value of a \(p\)-adic number \(A = p^\alpha E\), where \(E\) is a unit: \(|A| = p^\alpha\). It is the power of \(p\) contained in~\(A\), so that it grows with the divisibility of~\(A\), whereas today \(|A|_p = p^{-\alpha}\) is usual. For \(g\)-adic numbers see p.~197.}
\Sym{112}{\(\gamma \lesssim \delta\ (p)\)}{\(\gamma\) is divisible by \(\delta\) for the domain of~\(p\): \(\gamma = \delta g\) with an integral \(p\)-adic number~\(g\). In the order of magnitude used here, \(\gamma\) is then smaller than \(\delta\) or equivalent to it.}
\Sym{141}{\(\mathit{lg}\,\varepsilon\)}{In italics: the principal logarithm of a principal unit~\(\varepsilon\), that is, the \(p\)-adic number \(\zeta\) with \(e^\zeta = \varepsilon\).}
\Sym{164}{\(\operatorname{lg} A = (\alpha, \beta, \gamma)\)}{In upright letters: the logarithm of any \(p\)-adic number \(A = p^\alpha w^\beta e^\gamma\), a system of three numbers. \(\alpha\) is the order number, \(\beta\) the index and \(\gamma\) the principal logarithm of~\(A\); \(w\) is a primitive \((p-1)\)th root of unity, for \(p = 2\) the number~\(-1\).}
\Sym{176}{\(\operatorname{Ind.} E\)}{The index of the unit~\(E\) modulo~\(p^k\). For the modulus~\(2^k\) it is a system of two numbers (p.~177).}
\Subhead{Congruences and residues}
\Sym{230}{\(n((\delta)),\ \prod_{p/g}\)}{\(n((\delta))\) is the product of all elements of a system \((\delta) = (\delta_p, \delta_q, \dots \delta_r)\). The letters \(p/g\) below a product say that \(p\) runs through the different prime factors of~\(g\).}
\Sym{237}{\(\psi(A, g)\)}{The number of roots of the congruence \(x^\mu \equiv A\ (\text{mod.}~g)\) that are incongruent modulo~\(g\).}
\Sym{238}{\(\{g^{\frac{1}{\mu}}\}\)}{The least positive integer whose \(\mu\)th power is divisible by~\(g\). The exponent of each prime factor, \(\{\frac{k}{\mu}\}\), is the least integer that is not less than \(\frac{k}{\mu}\).}
\Sym{250}{\(\left(\frac{A}{p}\right)\)}{\(+1\) when the \(p\)-adic number \(A \neq 0\) is a square in \(K(p)\), \(-1\) when it is not, and 0 when \(A = 0\). Hensel extends Legendre's symbol in this way to all \(p\)-adic numbers.}
\Sym{251}{\(A_0\)}{The reduced part of~\(A\), in the decomposition \(A = A_0 A_1^2\ (g)\).}
\Sym{273}{\([\alpha],\ \{\alpha\},\ ((\alpha))\)}{\([\alpha]\) is the next smaller and \(\{\alpha\}\) the next larger integer beside the number~\(\alpha\). The symbol \(((\alpha))\) is \(+1\) or \(-1\), according as \(\alpha\) lies nearer to \([\alpha]\) or to \(\{\alpha\}\).}
\Sym{274}{\(\operatorname{sgn}(a)\)}{The sign of the number~\(a\): \(+1\) or \(-1\).}
\Sym{281}{\(\left(\frac{P}{Q}\right)\)}{The Jacobi--Legendre symbol for relatively prime integers \(P\) and~\(Q\), the product of the symbols for the prime factors of~\(Q\).}
\Sym{286}{\(\left\{\frac{Q}{P}\right\}\)}{A second definition of the same symbol by means of the products of~§~4. It is shown on the following pages that the two agree.}
\Subhead{Quadratic forms}
\Sym{315}{\(\left(\frac{d,\,e}{p}\right)\)}{Hilbert's symbol for two \(p\)-adic numbers: \(+1\) when \(e\) can be represented by the form \(x^2 - dy^2\) in \(K(p)\), otherwise \(-1\).}
\Sym{327}{\(C_p\)}{The character of a binary form with respect to~\(p\): the common value of \(\left(\frac{D,\,m}{p}\right)\) for all numbers \(m\) that the form represents, where \(D\) is its discriminant.}
\Sym{340}{\(\mathfrak C\)}{The total character of a genus, the system of its characters \(C_{p_1}, \dots C_{p_\mu}\) for the primes at which they need not be~\(+1\). For its signs with an argument, \(\mathfrak C(a)\), see p.~342.}
\Sym{349}{\(m \equiv \left\{{1 \atop 3}\right\}\ (\text{mod.}~4)\)}{The upper row holds when the character concerned is \(+1\), the lower row when it is \(-1\).}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Cyrus Colton MacDuffee, \emph{The $p$-adic numbers of Hensel}. American Mathematical Monthly 45 (1938), 500--508.}{\Go{g-29}{29}, \Go{g-49}{49}, \Go{g-71}{71}}
\GRef{2}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}. New York: Macmillan, 1910.}{\Go{g-2}{2}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-22}{22}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-31}{31}, \Go{g-34}{34}, \Go{g-40}{40}, \Go{g-45}{45}, \Go{g-53}{53}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-82}{82}}
\GRef{3}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.}{\Go{g-5}{5}, \Go{g-6}{6}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-26}{26}, \Go{g-34}{34}, \Go{g-37}{37}, \Go{g-40}{40}, \Go{g-45}{45}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-55}{55}, \Go{g-59}{59}, \Go{g-61}{61}, \Go{g-62}{62}, \Go{g-70}{70}, \Go{g-76}{76}, \Go{g-77}{77}}
\GRef{4}{George Ballard Mathews, \emph{Theory of Numbers}, Part~I. Cambridge: Deighton, Bell, 1892.}{\Go{g-5}{5}, \Go{g-7}{7}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-16}{16}, \Go{g-20}{20}}
\GRef{5}{Robert Daniel Carmichael, \emph{The Theory of Numbers}. New York: Wiley, 1914.}{\Go{g-6}{6}, \Go{g-50}{50}, \Go{g-82}{82}}
\GRef{6}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, vol.~I. Washington: Carnegie Institution, 1919.}{\Go{g-13}{13}, \Go{g-15}{15}, \Go{g-18}{18}, \Go{g-22}{22}, \Go{g-25}{25}, \Go{g-31}{31}, \Go{g-37}{37}, \Go{g-41}{41}, \Go{g-49}{49}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-80}{80}, \Go{g-82}{82}}
\GRef{7}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.}{\Go{g-4}{4}, \Go{g-66}{66}}
\GRef{8}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.}{\Go{g-1}{1}, \Go{g-10}{10}, \Go{g-24}{24}, \Go{g-32}{32}, \Go{g-66}{66}, \Go{g-78}{78}}
\GRef{9}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.}{\Go{g-78}{78}}
\GRef{10}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-2}{2}, \Go{g-9}{9}, \Go{g-32}{32}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-66}{66}, \Go{g-73}{73}}
\GRef{11}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.}{\Go{g-4}{4}, \Go{g-78}{78}}
\GRef{12}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.}{\Go{g-1}{1}}
\GRef{13}{James Harkness and Frank Morley, \emph{Introduction to the Theory of Analytic Functions}. New York: Macmillan, 1898.}{\Go{g-51}{51}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The German text follows the print, misprints included. A small circle in the text marks a misprint or a slip of calculation and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading. Every entry was looked up in the scan. The note says why the print is wrong there: a calculation, the sentence itself, or the same formula elsewhere in the book. Slips of spelling have no note. The places on pp.~138, 164, 238, 299, 301 and 317 are in the author's own list on p.~356. Misprints that concern only a point, a comma or a bracket are corrected without a mark.\par\medskip
\WideNotes\MisHead
\Mis{1}{10}{Verknüpfunsgoperation}{Verknüpfungsoperation}{}
\Mis{2}{13}{$a$}{$a'$}{The second list gives the operations in $K'$, where both operands carry a prime; the next items are $a'-b'$, $a'b'$, $a'/b'$.}
\Mis{3}{16}{befriedigt wird, dessen}{befriedigt werden, dessen}{}
\Mis{4}{21}{ganzahliges}{ganzzahliges}{}
\Mis{5}{26}{relativprim}{relativ prim}{}
\Mis{6}{30}{im ersten Hundert neun,}{im ersten Hundert acht,}{Below 100 the twin pairs begin with 3, 5, 11, 17, 29, 41, 59, 71, which makes eight; the count of seven for the second hundred is correct.}
\Mis{7}{31}{immer je vier Zahlen}{immer je drei Zahlen}{From 1 to 9 in the odd numbers one passes over 3, 5, 7, three numbers; likewise one number is skipped to get $1,5,9,\dots$}
\Mis{8}{46}{Grundgsetz}{Grundgesetz}{}
\Mis{9}{60}{nach ihre jede}{nach ihr jede}{}
\Mis{10}{61}{$A'$}{$\bar{A}'$}{The number with one more reduced digit is the one just defined as $\bar A'=a_0+\dots+a_kg^k+\dots$; an $A'$ without bar does not occur.}
\Mis{11}{61}{$A$}{$\bar{A}$}{The comparison is with the given unreduced number, which is called $\bar A$ from the first line of the proof on.}
\Mis{12}{61}{$A$}{$\bar{A}$}{Existence was just shown for a reduced number equal to $\bar A$; the uniqueness statement concerns the same number.}
\Mis{13}{63}{$p^{k+1}$}{$g^{k+1}$}{The numbers are $g$-adic series in powers of $g$ and no $p$ occurs here; the next sentence speaks of congruence modulo every power of $g$.}
\Mis{14}{63}{$p^{k+1}$}{$g^{k+1}$}{The approximations of order $k$ are series in $g$ broken off at $g^k$, so they are compared modulo $g^{k+1}$; no $p$ is defined here.}
\Mis{15}{71}{für ihre Summen und ihr Produkt}{für ihre Summe und ihr Produkt}{Two numbers $A_g$, $B_g$ have one sum and one product, and exactly two equations follow, one for each.}
\Mis{16}{75}{$(0)$}{$(2)$}{The terms are differences of successive approximations, so after $A^{(1)}-A^{(0)}$ comes the one that ends in $-A^{(1)}$ and begins with $A^{(2)}$.}
\Mis{17}{76}{Ein Ring~$R(g)$ von $g$-adischen Zahlen soll ein \so{Teilbereich} eines andern Ringes~$R(g')$ von $g'$-adischen Zahlen heißen}{Ein Ring~$R(g')$ von $g'$-adischen Zahlen soll ein \so{Teilbereich} eines andern Ringes~$R(g)$ von $g$-adischen Zahlen heißen}{The next sentence calls $R(g')$ the Teilbereich, and on p. 77 $R(P)$ is a proper Teilbereich of $R(g)$ because every number of $R(g)$ has an equal one in $R(P)$.}
\Mis{18}{80}{für einen bestimmten Wert $i = k$ schon bewiesen}{für einen bestimmten Wert $i = k - 1$ schon bewiesen}{By (2) the index $i$ belongs to $\xi^{g^i}\equiv1$ (mod. $P^{i+1}$); the assumed formula (3) has exponent $g^{k-1}$ and modulus $P^k$.}
\Mis{19}{93}{$P$-teilbar}{$P$ teilbar}{The sentence says that $a_p^{(0)}=\alpha_pP$ is divisible by $P$ (“durch $P$ teilbar”); the hyphen makes no sense after “durch”.}
\Mis{20}{97}{$\phi(q^{b})$}{$\phi(q^{l})$}{Here $g=p^kq^l\cdots r^m$, and (9a) has the factor $\phi(q^l)$; an exponent $b$ is not defined.}
\Mis{21}{97}{$q^{b}$}{$q^{l}$}{The power of $q$ in $g=p^kq^l\cdots r^m$ has the exponent $l$, and the residues $\epsilon_q$ are taken modulo that power.}
\Mis{22}{97}{$-$}{$\dots$}{$\phi(g)$ is the product of all factors $1-1/p,\dots,1-1/r$, as the end of the line $g\prod(1-1/p)$ shows; a difference would be wrong.}
\Mis{23}{98}{$p$}{$q$}{The divisor $d$ of $g=p^kq^l\cdots r^m$ has one power for each prime; (11a) names it $p^{k_0}q^{l_0}\cdots r^{m_0}$.}
\Mis{24}{99}{$d_{0}$}{$d$}{The same sentence calls the greatest common divisor $d$, and $d=p^{k_0}q^{l_0}\cdots r^{m_0}$; no $d_0$ is defined.}
\Mis{25}{100}{$x_{1}$}{$x_{2}$}{The coefficient of $g^2$ in the product is $e_2x_0+e_1x_1+e_0x_2$, as the third equation of (2b) has it.}
\Mis{26}{100}{$g$}{$g^{2}$}{The bracket $e_2x_0+e_1x_1+\dots$ has index sum 2 and is the third term, matched below by $0\cdot g^2$.}
\Mis{27}{103}{$e_{2}g$}{$e_{2}g^{2}$}{A $g$-adic number $1,e_1e_2\dots$ is $1+e_1g+e_2g^2+\dots$; with $g$ twice the digits would not have their place value.}
\Mis{28}{104}{$1$,~$e'_{1}$,~$e'_{2}$~\dots}{$1$,~$e'_{1}\,e'_{2} \dots$}{A Haupteinheit is one $g$-adic number with first digit 1, written $1,e_1e_2\dots$ on p. 103 and like $E=e,e_1e_2\dots$ just before; commas between the digits make it a list.}
\Mis{29}{105}{$o$}{$0$}{$r$ is an exponent, and the argument shows that the first repeated power is $E^0=1$, so the number zero is meant and not a letter.}
\Mis{30}{121}{$\dfrac{a_{i}}{a_{m}}$}{$\dfrac{a_{m+i}}{a_{m}}$}{The terms of $\phi(x)$ are $\frac{a_{m+1}}{a_m}x,\ \frac{a_{m+2}}{a_m}x^2,\dots$, so the coefficient of $x^i$ has the index $m+i$.}
\Mis{31}{121}{$\frac{a_{i}}{a_{m}}$}{$\frac{a_{m+i}}{a_{m}}$}{The formula is for each term of $\phi(\xi)$, and there the coefficient of $\xi^i$ is $a_{m+i}/a_m$ by the definition of $\phi$.}
\Mis{32}{121}{$\frac{a_{i}}{a_{m}}$}{$\frac{a_{m+i}}{a_{m}}$}{This is the same term of $\phi$ taken at $x_0$; the coefficient of $x_0^i$ in $\phi$ is $a_{m+i}/a_m$.}
\Mis{33}{124}{$a_{i} x^{i}$}{$\alpha_{i} x^{i}$}{The series in question is $1+\alpha_1x+\alpha_2x^2+\dots$, and the same sentence goes on with $\alpha_ix^i$.}
\Mis{34}{125}{$\bar{\alpha}^{i} x^{i}$}{$\bar{\alpha}_{i} x^{i}$}{The terms of the reciprocal series are $\bar\alpha_ix^i$, as in $\lim(\bar\alpha_ix^i)=0$ in the same sentence; $i$ is an index there.}
\Mis{35}{126}{$2·3a_{2}$}{$2·3a_{3}$}{Differentiating $3a_3x^2$ gives $2\cdot3\,a_3x$; the coefficient $a_2$ occurs only in the constant term $1\cdot2a_2$.}
\Mis{36}{127}{$B_{1} B_{2} \dots B_{n}$}{$B_{0} B_{1} B_{2} \dots B_{n}$}{The product (1) is $P=B_0B_1B_2\cdots$; without $B_0$ the approximations would tend to $P/B_0$ and not to $P$.}
\Mis{37}{128}{$\nu=0$}{$\nu=\infty$}{The condition derived just before is that $A_\nu$ is divisible by any power of $p$ for sufficiently large $\nu$, so $\nu$ tends to infinity.}
\Mis{38}{131}{Funktionalgeichung}{Funktionalgleichung}{}
\Mis{39}{136}{mit Ausnahme der ersten, also}{mit Ausnahme des ersten, also}{Only one term, the 1 at the start of (8a), is excepted, since those with $m=2,3,\dots$ have order at least 1; “Glied” is neuter.}
\Mis{40}{138}{$\alpha$}{$a$}{In the author's own list. The congruence is the $i$-th power of the line before, where the constant coefficient of $\bar\phi(\xi)$ is $\bar a_0$.}
\Mis{41}{138}{$\alpha$}{$a$}{In the author's own list. The congruence is the $i$-th power of the line before, where the coefficient of $\xi$ in $\bar\phi(\xi)$ is $\bar a_1$.}
\Mis{42}{138}{$\alpha$}{$a$}{In the author's own list. The congruence is the $i$-th power of the line before, where the coefficient of $\xi^\nu$ in $\bar\phi(\xi)$ is $\bar a_\nu$.}
\Mis{43}{143}{$\zeta$}{$\zeta'$}{Since $\epsilon=e^{\zeta}$ and $\epsilon'=e^{\zeta'}$, the product $\epsilon\epsilon'$ is $e^{\zeta+\zeta'}$; the next formula has $\zeta-\zeta'$.}
\Mis{44}{144}{$0\MathOrd{,}1\,0\,0\,0\,2\,2\,1 \dots$}{$0\MathOrd{,}1\,0\,0\,0\,2\,2\,0 \dots$}{Computing the series modulo $3^8$ gives the digits 1000220; they are also the sum of the logarithms of $7$ and $-2$.}
\Mis{45}{144}{$0\MathOrd{,}2\,1\,2\,2\,2\,1\,1 \dots$}{$0\MathOrd{,}2\,1\,2\,2\,1\,0\,1 \dots$}{The series for $x=-12$ gives $474=2\cdot3+3^2+2\cdot3^3+2\cdot3^4+3^5$ modulo $3^6$, so the fifth digit is 1; modulo $3^8$ the digits are 2122101.}
\Mis{46}{145}{$0\MathOrd{,}2\,0\,2\,2\,0\,2\,1 \dots$}{$0\MathOrd{,}2\,0\,2\,2\,0\,1\,0 \dots$}{The series for $x=6$ gives $951=2\cdot3+2\cdot3^3+2\cdot3^4+3^6$ modulo $3^7$, so the sixth digit is 1; modulo $3^8$ the digits are 2022010.}
\Mis{47}{145}{$0\MathOrd{,}1\,0\,2\,0\,1\,1\,0 \dots$}{$0\MathOrd{,}1\,0\,1\,2\,1\,2\,0 \dots$}{Modulo $81$ the series is $12-72+576\equiv30=3+27$, so the digits begin 1,0,1; modulo $3^8$ they are 1012120.}
\Mis{48}{145}{$0\MathOrd{,}1\,1\,2\,1\,0\,0\,2 \dots$}{$0\MathOrd{,}1\,1\,0\,0\,0\,2\,1 \dots$}{Modulo $81$ the series for $x=21$ is $21-18+9=12=3+9$, so the third digit is 0; modulo $3^8$ the digits are 1100021.}
\Mis{49}{145}{$0\MathOrd{,}0\,0\,1\,0\,0\,1\,2 \dots$}{$0\MathOrd{,}0\,0\,1\,0\,0\,1\,1 \dots$}{Since $28=(-14)(-2)$, adding the digits 1000220 and 2200110 with carrying gives 0010011; the series modulo $3^8$ agrees.}
\Mis{50}{146}{$F^{n}(\xi)$}{$F^{(n)}(\xi)$}{The last Taylor term $A_0(x-\xi)^n$ needs the $n$-th derivative $n!A_0$; without brackets $F^n$ would be the $n$-th power.}
\Mis{51}{164}{st}{ist}{in the author's list of errata}
\Mis{52}{167}{$1$~oder~$2$}{$2$~oder~$1$}{For even $\beta$ one has $(\beta,2)=2$, for odd $\beta$ it is 1; the text below also gives $\delta=2$ when $\beta$ is a multiple of 2.}
\Mis{53}{168}{der Hauptlogarithmus von $\gamma$}{der Hauptlogarithmus $\gamma$}{In $E=(-1)^\beta e^\gamma$ the principal logarithm is $\gamma$ itself, and it is $\gamma$ that is divisible by 4.}
\Mis{54}{169}{$\equiv$}{$=$}{$E$ is given exactly by its index and logarithm, as $E'$ beside it is, no modulus is named, and the quotient $E/E'$ is then written with an equality.}
\Mis{55}{172}{ebenfalls zur $2^{\kappa'}$}{ebenfalls zu $2^{\kappa'}$}{“Komplementär” takes “zu” without an article, as in “komplementär bzw. zu $\delta'$ und zu $p^{\kappa'}$” in the same sentence.}
\Mis{56}{172}{zu diesen Exponenten gehörigen}{zu diesem Exponenten gehörigen}{Only one exponent, $d=1$, is spoken of, and the sentence goes on with “in diesem Falle $d=2^0$”; the singular is needed.}
\Mis{57}{173}{Für, sie}{Für sie}{}
\Mis{58}{177}{$g^{k}$}{$2^{k}$}{Here $p=2$, and the proof that follows shows incongruence modulo $2^k$; $g$ is the primitive number $e^{4\gamma_0}$ and not the modulus.}
\Mis{59}{183}{$g$}{$p$}{The section treats $p$-adic numbers with a $p$-adic modulus $M$, and the next lines call $\bar G=EG$ a whole $p$-adic number.}
\Mis{60}{184}{\Eq{(1)}}{\Eq{(3)}}{The solution $X\equiv A'/A$ modulo $|M/A|$ comes from $AX\equiv A'$ (mod. $M$), which has the number (3).}
\Mis{61}{184}{\Eq{(1)}}{\Eq{(3)}}{The condition $X=x_0+|M/A|G$ is the solution of $AX\equiv A'$ (mod. $M$), and this congruence is numbered (3).}
\Mis{62}{185}{\Eq{(1)}}{\Eq{(3)}}{The solutions $\frac{A'}{A}+|M/A|G$ belong to the general linear congruence $AX\equiv A'$ (mod. $M$), numbered (3).}
\Mis{63}{188}{der multiplikativon Normalform darstellbar sind}{der multiplikativen Normalform darstellbar sind}{A letter is wrong in the adjective; the theorem that follows has “in der sogen. multiplikativen Normalform darstellbar”.}
\Mis{64}{191}{$\frakB$}{$B$}{The number is paired with $A$ and its quotient is written $B/A$ in (4); Fraktur letters denote the components $\mathfrak B_p,\dots,\mathfrak B_r$ only.}
\Mis{65}{200}{$A$}{$\alpha$}{The passage is about the elements $\alpha_p,\dots,\alpha_r$ of the order $\alpha$, which may be $+\infty$ but not $-\infty$; $A$ is the number itself.}
\Mis{66}{202}{$\frakA$}{$\frakA_{r}$}{The components are $\mathfrak A_p,\dots,\mathfrak A_r$, one for each of the fields $K(p),\dots,K(r)$ named next; the last lacks its index.}
\Mis{67}{207}{$\gamma$}{$\eta$}{The line before gives $\gamma\sim\eta$, so $\gamma$ is divisible by $G$ exactly when $\eta$ is; with $\gamma$ twice the sentence says nothing.}
\Mis{68}{211}{$\beta_{r}$}{$\beta'_{r}$}{The last component of $(\beta)\pm(\beta')$ is $\beta_r\pm\beta'_r$, like the first, $\beta_p\pm\beta'_p$; with $\beta_r$ twice it would be $2\beta_r$ or 0.}
\Mis{69}{213}{Einheitwurzel}{Einheitswurzel}{}
\Mis{70}{221}{$\phi(p_{r}^{k})$}{$\phi(p^{k})$}{A few words earlier $b_p$ is reckoned modulo $\phi(p^k)$, where $p^k$ is the power of $p$ in $g$; an index $r$ on $p$ has no meaning.}
\Mis{71}{222}{(missing)}{$0$}{The right side is empty; $\operatorname{Ind}(E^\delta)=(0,\dots,0)$ requires $\delta b_r\equiv0$ modulo $\phi(r^m)$, as for the other components.}
\Mis{72}{224}{ausgepsochen}{ausgesprochen}{}
\Mis{73}{224}{$E_{q}$}{$\frakE_{q}$}{The factors are the components in $E=\mathfrak E_p\mathfrak E_q\cdots\mathfrak E_r$, which the passage writes in Fraktur; $E$ is the whole unit.}
\Mis{74}{224}{$E_{r}$}{$\frakE_{r}$}{This is the last component of the product $\mathfrak E_q\cdots\mathfrak E_r$ from the normal form of $E$, written in Fraktur there.}
\Mis{75}{224}{$E_{p}$}{$\frakE_{p}$}{The same sentence counts how often the component $\mathfrak E_p$ occurs, and the formula after it has $(\prod\mathfrak E_p)^{\phi(P)}$.}
\Mis{76}{225}{Eponentialfaktor}{Exponentialfaktor}{}
\Mis{77}{230}{eines Systems~$(\delta)$ bedeuten.}{eines Systems~$(\delta)$ bedeutet.}{The subject is the single symbol $n((\delta))$, which denotes the product of the elements, so the verb must be singular.}
\Mis{78}{232}{\Eq{(11)}}{\Eq{(8)}}{“Mithin” leads from the reduced congruence (11) to the original one, $(\mu)(\eta)\equiv(\beta)$ (mod. $(P)$), which is (8) and is used in the next line.}
\Mis{79}{237}{dem Produkte der modulo}{dem Produkte der Anzahlen der modulo}{A number of roots can equal only a product of numbers; each pair of roots $x_1,x_2$ gives one $x$, so the two numbers of solutions are multiplied.}
\Mis{80}{238}{$p^{\efrac{k}{}}$}{$p^{\efrac{k}{\mu}}$}{In the author's own list. $g=p^kq^l\cdots r^m$, so $g^{1/\mu}$ has the factor $p^{k/\mu}$, like $q^{l/\mu}$ beside it; the denominator is missing.}
\Mis{81}{243}{Kongurenzwurzeln}{Kongruenzwurzeln}{}
\Mis{82}{243}{te}{-te}{}
\Mis{83}{248}{$w_{r}^{\efrac{\beta_{r}}{2}}$}{$\bar{w}_{r}^{\efrac{\beta_{r}}{2}}$}{The other factors of the root are $\bar w_p^{\beta_p/2}$, $\bar w_q^{\beta_q/2}$; the last component of the root of unity has the same form.}
\Mis{84}{251}{Teiler des Null}{Teiler der Null}{}
\Mis{85}{252}{$\partial$}{$\rho$}{The number of prime factors of $g$ is $\rho$ on p. 248, and the sentence goes on with $2^{2\rho}$ and $2\rho$ indices.}
\Mis{86}{257}{$q$}{$g$}{The theorem is about the modulus $g=4g_u$, and $\rho$ counts its odd prime factors; no $q$ occurs in the statement.}
\Mis{87}{257}{$\delta = +1$}{$\epsilon = +1$}{Congruence (8) is $\epsilon^2\equiv1$ (mod. $g$), so the solution named is a value of $\epsilon$; no $\delta$ occurs here.}
\Mis{88}{257}{$(-1)^{\psi(1, g)}$}{$(-1)^{\efrac{1}{2}\psi(1, g)}$}{The theorem before gives $\prod\epsilon\equiv(-1)^{\frac12\psi(1,g)}$; for $g=3$, $\psi=2$ and $1\cdot2\equiv-1$, while $(-1)^2=1$.}
\Mis{89}{258}{$(-1)^{\psi(1, g)}$}{$(-1)^{\efrac{1}{2}\psi(1, g)}$}{For $g=3$ the product of the units is $2\equiv-1$ and $\psi(1,3)=2$, so the exponent must be half of $\psi(1,g)$.}
\Mis{90}{263}{$w$}{$\bar{w}$}{The unit tested is $\bar w=w^{2\alpha+\epsilon}$, a residue for $\epsilon=0$; the primitive root $w$ itself is always a nonresidue.}
\Mis{91}{265}{$w w^{(1)}$}{$\bar{w} w^{(1)}$}{The new half-system is the old one multiplied by $\bar w$, as in the other members and in the first equation of (16).}
\Mis{92}{265}{$w w^{(i)}$}{$\bar{w} w^{(i)}$}{Cancelling $\bar w$ from $\bar w w^{(i)}=\pm\bar w w^{(k)}$ gives $w^{(i)}=\pm w^{(k)}$; with $w$ on the left this would not follow.}
\Mis{93}{269}{$\dots \left(\frac{r}{p}\right)$}{$\dots \left(\frac{s}{p}\right)$}{From $P=\pm qr\cdots s$ the product of symbols runs over $q,r,\dots,s$, so the last factor belongs to $s$.}
\Mis{94}{284}{$(-1)^{\efrac{P-1}{2}} (-1)^{\efrac{P^{2}-1}{2}}$}{$(-1)^{\efrac{P-1}{2}},\ (-1)^{\efrac{P^{2}-1}{8}}$}{The symbol for 2 is the pair $\left(\left(\frac{-1}{P}\right),\left(\frac2P\right)\right)$, with $\left(\frac2P\right)=(-1)^{(P^2-1)/8}$; $\frac{P^2-1}{2}$ is always even.}
\Mis{95}{284}{st}{ist}{}
\Mis{96}{284}{Ergängssätze}{Ergänzungssätze}{}
\Mis{97}{285}{$= -\left(\frac{997}{427}\right) = -\left(\frac{143}{427}\right) = +\left(\frac{427}{143}\right) = \left(\frac{2}{143}\right)$}{$= +\left(\frac{997}{427}\right) = +\left(\frac{143}{427}\right) = -\left(\frac{427}{143}\right) = -\left(\frac{-2}{143}\right)$}{$997\equiv1$ modulo 4, so the first sign is $+$; $143$ and $427$ are both $\equiv3$, so there it changes; $427=3\cdot143-2$ and $\left(\frac{-2}{143}\right)=-1$.}
\Mis{98}{290}{und}{(missing)}{}
\Mis{99}{299}{m}{im}{in the author's list of errata}
\Mis{100}{301}{$w\left(\dfrac{\epsilon}{p}\right)$}{$w$, $\left(\dfrac{\epsilon}{p}\right)$}{For $\epsilon=1$ or $\epsilon=w$ the symbol $\left(\frac\epsilon p\right)$ is $+1$ or $-1$; as a product with $w$ the clause would have no subject.}
\Mis{101}{301}{$2b$}{$b$}{In the author's own list. The form in the text is $ax^2+bxy+cy^2$ with discriminant $b^2-4ac$, so the middle coefficient is called $b$ here.}
\Mis{102}{303}{$D \equiv bxy$}{$f(x, y) \equiv bxy$}{If $a\equiv c\equiv0$, the form reduces to $bxy$, while the discriminant becomes $b^2$; the same case on p. 302 reads $f(x,y)=bxy$.}
\Mis{103}{305}{$11·19·43$}{$3·11·19·43$}{3 is a prime $8n+3$, and without it $m$ is a square prime to 3 plus 2, so divisible by 3; then no new prime $8n+3$ need follow.}
\Mis{104}{309}{Formeln}{Formen}{}
\Mis{105}{312}{$x$}{$z$}{A ternary form with coefficients $a,b,c$ needs three variables; the reduced form before it is $x^2+\epsilon_1y^2+p\epsilon_2z^2$.}
\Mis{106}{317}{sind}{ist}{in the author's list of errata}
\Mis{107}{317}{$d_{0}$}{$d$}{$d_0$ is the odd part of $d$ and has order 0; the case treated is $d=2d_0$, $e=2e_0$ up to squares, as (11) shows.}
\Mis{108}{317}{$e_{0}$}{$e$}{$e_0$ is the odd part of $e$ and never of odd order; in (11) $e$ is replaced by $2e_0$, so $e$ has odd order.}
\Mis{109}{332}{$\biggl(\frac{D^{(0)}, m^{(0)}}{p}\biggr)$}{$\biggl(\frac{D^{(0)}, m_{0}}{p}\biggr)$}{The number represented by the primitive form was defined as $m_0=f_0(\xi,\eta)$, and the symbol before it has $m_0\delta$.}
\Mis{110}{341}{$p$}{$p_{i}$}{The excepted primes form a system $(p_i)$, or $(p_0,p_i)$ with $p_0$, as in the character (4); a single $p$ is the variable prime.}
\Mis{111}{343}{$C$}{$\frakC$}{The total characters are written $\mathfrak C$ in both products and on the right side $\mathfrak C(p^2a_ia_k)$; $C$ denotes a single character.}
\Mis{112}{343}{Veraussetzungen}{Voraussetzungen}{}
\Mis{113}{345}{Charakter}{Charaktere}{}
\Mis{114}{350}{$D = -42$}{$\bar{D} = -42$}{The Kern is $\bar D=-42$, as in the text after it ($|\bar D|=42$) and in (IV); a form $a(x^2-\bar Dy^2)$ has the discriminant $4a^2\bar D$.}
\Mis{115}{351}{$\frakC_{2}, \frakC_{3}, \frakC_{13}$}{$C_{2}, C_{3}, C_{13}$}{The single characters for 2, 3, 13 are written $C_2,C_3,C_{13}$, as in case (III); $\mathfrak C$ is the total character made of them.}
\Mis{116}{351}{$207$}{$217$}{$207=9\cdot23$ is divisible by 3 and so excluded; $217$ is $\equiv1$ modulo 8 and 3 and $\equiv9$ modulo 13, which fits $(+++)$.}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Kurt Hensel's \emph{Zahlentheorie}, published in Berlin and Leipzig by G.~J.~Göschen in 1913, with its preface, table of contents, index and the author's list of errata. Hensel (1861--1941) had introduced the \(p\)-adic numbers in 1897. This book builds the elementary theory of numbers on them, up to the genera of binary quadratic forms.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each part in both languages. The letters at the head of a page open the same part in the other language. The author's table of contents, in \Go{de-2}{German} and \Go{en-2}{English}, leads to the sections, and the index, in \Go{de-15}{German} and \Go{en-15}{English}, to the pages of the print. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. The English index is arranged by the English words.\par

\Subhead{The printed text}
\noindent The German text goes back to the \LaTeX{} transcription that Andrew D.~Hwang, R.~Stefan, Joshua Hutchinson and the Online Distributed Proofreading Team made for \href{https://www.gutenberg.org/ebooks/38986}{Project Gutenberg} in 2012, from page images of the Cornell University Library. For this edition the whole of it was compared with a \href{https://archive.org/details/zahlentheorie00hens}{scan of the print}, page by page and formula by formula. 106~errors were corrected, and 40~changes that the volunteers had made on purpose and marked (multiplication dots, brackets, the form of some numbers and words) were taken back, because the German text follows the print. Full stops and commas at the end of displayed formulas were not compared. Misprints of the book are kept and \Go{misprints}{listed}; the transcribers had already marked 39 of the 116. The table of contents is set from the headings of the chapters and sections, with the wording of the print where the two differ. The page and line breaks follow the layout of this reader.\par\smallskip
\noindent The English text is an AI translation of the whole book. The formulas were carried over from the German by a program and compared with it again afterwards. The English was read whole beside the German, paragraph by paragraph. To see how much such a reading catches, 18~errors had been put into the readers' copies on 24~December; they found all 18.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-6.2 Sol at reasoning effort max translated the book in December 2026 (Batch API) and pointed out many of the doubtful places in the German. On 22~December 2026 seven readers, Anthropic Claude Opus 5.6 at effort high, compared the German with the scan, and four further readers, the same model at the same effort, compared the English with the German. Claude Opus 5.6 at effort max looked at every place they found, corrected both texts, compiled the glossary, the notation guide and the list of misprints, translated the index, and set the reader. On 23~December 2026 GPT-6.2 Sol at reasoning effort max translated the prose in which the author speaks anew (the foreword, the openings of the chapters and the remarks between the proofs, 224 paragraphs), with a description of the author's way of writing, and Claude Opus 5.6 at effort xhigh read the new paragraphs beside the German. On 24~December 2026 it translated all other paragraphs anew as well, 1,004 in number, and four readers, Claude Opus 5.6 at effort medium, read them beside the German. Every paragraph of the English is thus the second translation.\par\smallskip
\noindent Kurt Hensel died in 1941, and the book appeared in 1913. It is in the public domain in the European Union and in the United States. The transcription of Project Gutenberg is in the public domain as well. The project dedicates its rights in the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}